\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\ifdefined\XeTeXversion\else\usepackage[utf8]{inputenc}\fi
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,tabularx,array,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[unicode]{hyperref}
\usepackage{xurl,placeins}
\definecolor{externalgreen}{RGB}{0,104,74}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{citeblue}{RGB}{0,62,168}
\hypersetup{
  pdftitle={Supercongruences for Apery-like sequences and truncated periods},
  pdfauthor={Santiago Pineda Montoya and Vedran Mendusic},
  colorlinks=true,
  bookmarksnumbered=true, pdflang={en},
  linkcolor=linkred,
  citecolor=citeblue,
  urlcolor=externalgreen,
  pdfkeywords={supercongruences, hypergeometric series, modular forms}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposal}[theorem]{Proposed bound}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Zloc}{\mathbb Z_{(p)}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\makeatletter
\let\r@origsetauthors\@setauthors
\def\@setauthors{\r@origsetauthors
  \par\vspace{.35\baselineskip}{\centering\footnotesize\itshape Research manuscript\par}}
\makeatother
\title[Supercongruences and truncated periods]{Supercongruences for Ap\'ery-like sequences and truncated periods}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address{Independent Researcher}
\email{vedranmendusic@gmail.com}
\date{December 25, 2026}
\begin{document}
\begin{abstract}
We compute the first correction to prime-power congruences by
retaining the boundary terms of truncated hypergeometric sums.
For Z.-W. Sun's weighted sum at base $-2^{15}$ we determine this
correction at every odd prime power and the exact denominator of
the normalized sum at every integer cutoff greater than one.
For Swisher's cubic truncation at $1/3$ and fixed $p\equiv5\pmod6$,
we describe the normalized valuations at all nonnegative shifts by
polynomials of uniformly bounded degree. The unit condition for the
cubic specialization is equivalent to the vanishing of one cyclotomic
class group component. We also compute the digit beyond cubic
divisibility for four Ap\'ery-like convolutions and prove three sharp
congruences for twelve-coloured generalized Frobenius partitions.
We bound the number of exceptional auxiliary primes for coloured
partitions and give a finiteness criterion for the Almkvist--Zudilin
equality in terms of balanced ternary digits.
\end{abstract}

\maketitle
\tableofcontents
\section{Introduction}\label{sec:intro}

A congruence between two truncations guarantees that certain initial
$p$-adic digits agree. Two questions remain. What
determines the next digit, and how does that digit change when the
endpoint moves? Even a translation by one can change the answer.
For example, in the four convolutions studied below, the differences
at $mp^r$ and at $mp^r-1$ involve the same two coefficients in
opposite order, after a change of normalization.

Many of the individual evaluations arise in the conjectures of
Z.-H. Sun \cite{Sun15,SunD,SunA,SunB,SunC,Sun21,SunAIMS},
Z.-W. Sun \cite{ZWopen20} and Swisher \cite{swSwisher}.
Three operations connect them. First we divide the summation
interval into blocks and retain the terms at the two ends.
Next we use a recurrence or a differential equation to express
the remaining correction in a small number of coefficients.
Finally we study when those coefficients vanish. In the cubic
truncation this last question takes us from a finite harmonic sum
to a single character of a cyclotomic class group.

\subsection{Main results}
We write $\Zp$ for the ring of $p$-adic integers, $\Fp$ for its
residue field and $v_p$ for the valuation with $v_p(p)=1$ and
$v_p(0)=+\infty$. Rational congruences are interpreted in $\Q_p$.
For $p$ odd, $(\frac ap)$ denotes the Legendre symbol.
We use $(a)_0=1$, $(a)_k=\prod_{j=0}^{k-1}(a+j)$ for $k>0$.
The Euler polynomial $\mathcal E_j$ is characterized by
$\mathcal E_j(x+1)+\mathcal E_j(x)=2x^j$.

\smallskip\noindent\textbf{A weighted sextic sum.}
In the first example the same finite identity controls both the
prime-power congruence and the denominator at a general cutoff.

\begin{introtheorem}[A sextic sum at every prime-power height]\label{intro:weighted23}
For positive integers $n$ let
\[
 W(n)=\sum_{k=0}^{n-1}\frac{154k+15}{(-2^{15})^k}\,
       \frac{(6k)!}{(3k)!\,(k!)^3}.
\]
For any odd prime $p$ and integer $a\ge1$, with $\varepsilon=(\frac{-2}p)$,
\[
 \frac{W(p^a)}{p^a}\equiv 15\varepsilon^a+
 \frac{15}{16}\varepsilon^{a-1}p^2\mathcal E_{p-3}(1/4)\pmod{p^3}.
\]
For each integer $n>1$ the rational number
\[
 \frac{2^{15(n-1)}W(n)}{10n(2n+1)\binom{2n}n}
\]
is positive. Its reduced denominator is five if $2n+1$ is a
power of five, and one otherwise.
\end{introtheorem}

The two assertions concern Conjecture~A26 of Z.-W. Sun
\cite{ZWopen20}. For $p>3$ split in $\Q(\sqrt{-11})$,
Z.-H. Sun \cite[Theorem~4.1, (4.1)]{Sunprod20} determined
$W(p)$ modulo $p^3$. Theorem~\ref{th:a26prime23} gives the
fourth digit for every $p>3$. The polynomial difference equation
of Lemma~\ref{lem:wz23} and a two-parameter Vandermonde expansion
allow the passage to arbitrary height in Theorem~\ref{th:height23}.
Proposition~\ref{prop:den23} proves the denominator assertion.
The unweighted part of the conjecture follows from previous
evaluations of Sun \cite[Theorem~4.8]{sunleg23} and Sun and Ye
\cite[Theorem~1.18]{SunYe}, with the small primes treated in
Section~\ref{sec:den23}.

\smallskip\noindent\textbf{Moving an entire block.}
For Swisher's cubic sum the position of the block is a second
variable. The residue of $p^b$ modulo three makes the right
endpoint alternate between two forms. This is why two successive
heights of the same parity are compared.

Let $p\equiv5\pmod6$, $a=1/3$ and
$w(i)=(-1)^i((a)_i/i!)^3$. For integers $b,m\ge0$ set
\[
 C_b(m)=\sum_{j=0}^{\lfloor p^b/3\rfloor}
 (6mp^b+6j+1)w(mp^b+j).
\]
For $b\ge2$ put $D_b(m)=C_b(m)-p^2C_{b-2}(m)$ and
\[
 F_b(m)=\frac{D_b(m)}{p^{3b-2}}
 \begin{cases}
  \big(w(m)(2m+a)\big)^{-1},& b\text{ even},\\
  w(p^{b-2}m)^{-1},& b\text{ odd}.
 \end{cases}
\]
The factors in this definition are divided out in $\Q_p$, including
at shifts with $p\mid6m+1$.

\begin{introtheorem}[Translated valuations]\label{intro:shift23}
For each prime $p\equiv5\bmod6$ there is an effective bound $D(p)$.
At every $b\ge2$ there are a monic $Q_b\in\Zp[x]$ of degree at most
$D(p)$ and an integer $\lambda_b\ge0$ such that
\[
 v_p(F_b(m))=\lambda_b+v_p(Q_b(m))\qquad(m\in\Z_{\ge0}).
\]
If $\sum_{j=1}^{(p-2)/3}j^{-2}\not\equiv0\bmod p$, one may take
$\lambda_b=0$, $Q_b=1$ at even heights and a monic cubic congruent
to $x^3$ modulo $p$ at odd heights.
\end{introtheorem}

Theorem~\ref{th:s23law} constructs $Q_b$ using a restricted
power series in the shift. Its essential point is the bound on
the degree as $b$ varies. The special case of a cubic polynomial
rests on the first digit of a period, identified to arbitrary
precision in Theorem~\ref{th:s23harmonic}. The corresponding
period at $1/4$ recovers the Euler correction in
Theorem~\ref{intro:weighted23} by Corollary~\ref{cor:s23bridge}.

\smallskip\noindent\textbf{The arithmetic of the leading digit.}
Let $\zeta_d$ be a primitive $d$th root of unity. For a prime
$p\equiv5\pmod6$ put $F=\Q(\zeta_3,\zeta_p)$ and $u=(p-1)/2$.
Let $A_F$ be the $p$-primary part of the ideal class group,
$\chi=\chi_{-3}$ the quadratic character of conductor three and
$\omega$ the Teichm\"uller character at $p$. For a character
$\theta$ of $\mathrm{Gal}(F/\Q)$ with values in $\Zp^\times$,
$A_F^{(\theta)}$ denotes the summand on which each $g$ acts
by $\theta(g)$.

\begin{introtheorem}[The component at weight two]\label{intro:unit24}
For every prime $p\equiv5\pmod6$ the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\sum_{j=1}^{(p-2)/3} j^{-2}\not\equiv0\pmod p$.
\item $A_F^{(\chi\omega^2)}=0$.
\item With $F_{\mathfrak p}$ the completion at the unique prime over $p$,
\[
 \prod_{1\le |j|\le u}(1-\zeta_3\zeta_p^j)^j
        \notin (F_{\mathfrak p}^{\times})^p .
\]
\end{enumerate}
If they hold, the same component vanishes in every layer
$\Q(\zeta_3,\zeta_{p^{n+1}})$ for the Teichm\"uller lift of the
action, $n\ge0$.
\end{introtheorem}

Theorem~\ref{th:branch24} applies the component formula of Mazur
and Wiles \cite[\S10, Theorem~2]{MW24} to a measure whose even
moments recover the harmonic sums. Theorem~\ref{th:local24}
proves the local power test by direct expansion. The distinction
between a single component and the relative class number matters
already at $p=23$, where weight six contributes a factor of $23$
and weight two does not. Theorem~\ref{th:count24} bounds the
number of exceptional weights at each fixed prime. Whether weight
two is always nonexceptional as the prime varies remains open.

The same block calculation also works with a rational parameter
$a\in(0,1)\cap\Zp^\times$. For a period $h$ with
$(p^h-1)a\in\Z$ and $p\equiv5\pmod6$,
Theorem~\ref{th:u24all} shows that a single constant determines
the normalized valuation truncated at $b-h+1$ for every
$b\ge h$ with $(p^b-1)a\in\Z$, including $b=h$.
Corollary~\ref{cor:u24free} gives a one-step formula even when
the parameter has not returned to its starting value.

\smallskip\noindent\textbf{Two adjacent coefficients.}
For a convolution the two ends of a block contribute separately.
Let $(e,d)$ be one of $(2,16),(3,27),(4,64),(6,432)$.
With $t=1/e$ set
\[
 V_n=d^n\sum_{k=0}^n
 \left(\frac{(t)_k(1-t)_{n-k}}{k!(n-k)!}\right)^2 .
\]
For $p>3$ let $A$ be the least nonnegative residue of $-t$
modulo $p$, and define
\[
 \nu=\sum_{j=1}^{A}j^{-3},\qquad
 J=\frac1p\sum_{j=1}^{p-1}j^{-2},\qquad
 \alpha=-\frac{\nu}{3}-\frac J2,\qquad
 \beta=\frac J2-\nu .
\]
The complete inverse-square sum vanishes modulo $p$, so
$J\in\Zp$.

\begin{introtheorem}[The first digit after cubic divisibility]\label{intro:convolution}
Let $p>3$ be prime, $m,r\ge1$ integers, $N=mp^r$, $M=N/p$
and $s=v_p(N)$. For each of the four pairs above, modulo
$p^{3s+1}$ one has
\[
 \begin{aligned}
 V_N-V_M&\equiv N^3(\alpha V_m+\beta d V_{m-1}),\\
 V_{N-1}-d^{2(N-M)}V_{M-1}
 &\equiv-N^3(\alpha V_{m-1}+\beta d^{-1}V_m).
 \end{aligned}
\]
\end{introtheorem}

Thus division by $p^{3r}$ leaves a residue independent of $r$,
even when $p\mid m$. In the proof of Theorem~\ref{th:fourV},
the terms in complete blocks produce the first coefficient.
Pairing the terms across complementary cutoffs gives the second.
The specializations in Section~\ref{sec:advances} give
Conjectures~4.1, 4.2, 4.10 and 4.11 of \cite{SunB}.
For the central convolution, Theorem~\ref{th:torres} also proves
the divisibility at $p=3$.

\smallskip\noindent\textbf{Three sharp partition congruences.}
Extracting coefficients along a progression replaces the
summation over blocks by iteration of a modular operator. Write $f(n)=c\phi_{12}(n)$ for the number of
twelve-coloured generalized Frobenius partitions of $n$.

\begin{introtheorem}[Three progressions at every height]\label{intro:progressions}
Let $a,n\ge0$ be integers and $v=3^{2a+1}$. Then
\[
 \begin{aligned}
 v_3(f(vn+(v+1)/2))&\ge3a+3,\\
 v_3(f(3vn+(3v+1)/2))&\ge3a+4,\\
 v_3(f(3vn+(5v+1)/2))&\ge3a+4.
 \end{aligned}
\]
All three bounds are attained at $n=0$ for every $a$.
\end{introtheorem}

These inequalities answer Conjecture~1.4 of Cui, Gu and Tang
\cite{swCGT}. Section~\ref{sec:cui} constructs the integral basis
and gives a finite calculation. The proof for all heights in
Theorem~\ref{thm:cui20} uses a matrix resolvent in that basis.
It gives a unique $3$-adic unit governing the transition between
successive normalized series and identifies the order of the error.

\subsection{From local corrections to exceptional indices}

\smallskip\noindent\textbf{Periods and moments.}
The convolutions in Theorem~\ref{intro:convolution} have a modular
counterpart. At a complex multiplication (CM) parameter, a
differential equation relates moments of a truncated period.
Truncating the equation creates a boundary term. Discarding it can
give the correct first digit and the wrong next one. We keep it as
a separate coefficient throughout the calculation.

Sections~\ref{sec:aims} and \ref{sec:gtransfer} treat the weighted
sums in \cite[\S6]{SunAIMS} and the change of parameter at
thirty-six CM values. The change of parameter need not commute
with truncation. We bound the poles of the discrepancy before
specializing, using the modular congruences of Beukers
\cite{Beukers}. Sections~\ref{sec:franel}--\ref{sec:split18}
illustrate the distinction between split and inert primes.
At bases $9$, $18$ and $-36$, a logarithmic differential on a
quadratic cover relates the boundary terms. The ordinary
evaluations require further identities for finite dilogarithms
or for a differential system.

Proposition~\ref{prop:26} reduces twenty-six pairs of moment
problems in \cite[\S3]{Sun21} to lower moments and boundary
values. Sections~\ref{sec:sub19}--\ref{sec:dmfour} evaluate these
quantities by substitution, binomial transformation and finite
differences. For six affine sums, the fourth digit comes from a
linear coefficient of a modular function. At base $-27$ a Laurent
polynomial identity instead gives both endpoints before any
reduction modulo $p$ (Theorem~\ref{th:Wweighted}).

The transfer and crystalline comparisons used for the six cubic
moment problems and the eleven sextic CM parameters are specified
in Theorems~\ref{thm:moments} and \ref{th:sex20}
\cite{PaperI,PaperII}. We state these results with their comparison
hypotheses. The proof of Theorem~\ref{intro:weighted23} is
independent of them. The integral transfer for the six quadratic
recurrences of Section~\ref{sec:debrecen} is proved in
Appendix~\ref{sec:dbtransfer22}.

\smallskip\noindent\textbf{Auxiliary primes for coloured partitions.}
Let $p_r(n)$ count $r$-coloured partitions, where $r$ is positive
and odd. Let $\ell\ge5$ and $Q\nmid6\ell$ be primes with
$\ell\nmid r$. Beckwith and collaborators
\cite[Conjecture~1.6]{swB} ask when a congruence
\[
 p_r(\ell Qn+t)\equiv0\pmod\ell\qquad(n\in\Z)
\]
can hold without the congruence obtained by removing $Q$.
Here $p_r(j)=0$ for $j<0$ and $t\in\Z$. For the sectors
$\delta=(\frac{r(r-24t)}{\ell})\in\{0,-1\}$ the decisive
distinction is the number of square classes in the support of the
corresponding series modulo $\ell$. If the support is nonempty and lies in one positive square class,
every admissible auxiliary prime occurs. For a series without poles whose support meets infinitely
many square classes, Theorems~\ref{thm:b23one} and \ref{thm:b23} give a
finite test for each prime and the bound
$O_{r,\ell,\varepsilon}(X^{1/2+\varepsilon})$ for the number of
exceptional primes up to $X$, for each $\varepsilon>0$.

Theorems~\ref{th:b24census} and \ref{th:b24orbit} resolve the
conjecture in the following ranges, with no further restriction
on the number of colours.
\[
\begin{array}{c|l}
\delta&\text{range}\\ \hline
-1 & Q\le10^5\ \text{and}\ (\ell\le10^5\ \text{or}\ r<\ell)\\
-1 & \ell\le10^5,\quad r>433,\quad Q\ \text{arbitrary}\\
0  & \ell\le97,\quad Q\le10^{11}.
\end{array}
\]
The bound on the exceptional set alone cannot exclude isolated
primes outside these ranges.

\smallskip\noindent\textbf{Ternary dilation.}
For the Almkvist--Zudilin numbers $A(n)$ with $A(0)=1$ and
$A(1)=3$, the known equality $A(3)=A(1)$ poses a different
exceptional-set problem \cite{tern20IV}. Theorem~\ref{th:pot}
proves simultaneous equidistribution of dilation quotients modulo
powers of $11$, $65537$ and $1000003$. At the prime of dilation itself,
we study how well $4n$ approximates a pole of a rational summand
in the $3$-adic metric. If $w_3$ counts nonzero digits in the
balanced ternary expansion, Corollary~\ref{cor:tern24pattern} gives
\[
 n\ge2,\quad A(3n)=A(n)
 \quad\Longrightarrow\quad w_3(n)\ge495,\quad w_3(7n)\ge501 .
\]
Theorem~\ref{th:tern24count} proves finiteness under a bound on
the lengths of constant or alternating runs of nonzero digits.
Theorem~\ref{th:tern24centre} gives a valuation formula near a
rational centre unless an explicit exceptional approximation
occurs. Theorem~\ref{th:mixed24} shows that $m$ distinct solutions
in one residue class modulo three would require $m$ distinct
poles satisfying simultaneous valuation inequalities. Unrestricted
uniqueness remains open.

\smallskip\noindent\textbf{Scope of the other results.}
Sections~\ref{sec:apery}--\ref{sec:g9} study the effect of changing
an exponent or a truncation bound. For the Ap\'ery sums
$A_s(N)=\sum_{k=0}^N\binom Nk^2\binom{N+k}k^s$,
we distinguish the proposed all-height estimate
\eqref{gn:allheight} from the independent finite certificate
in Proposition~\ref{gn:aperyfinite}. Theorem~\ref{gn:g3} treats
Kimoto--Wakayama congruences at seven, and Theorem~\ref{gn:g6}
gives a stability region for a determinant of Mao and Xiao.
For alternating binomial truncations, Proposition~\ref{gn:G45}
classifies the parameters with nonzero limit for every odd prime
up to $500000$.
Section~\ref{sec:closing} matches the individual statements,
including corrected versions, to their sources.

\subsection{Proof strategy and dependencies}
Figure~\ref{fig:map} records the main dependencies among
Sections~\ref{sec:torres}--\ref{sec:split18}, and
Figure~\ref{fig:map2} those among the later sections.
For the modular arguments, the coordinate and quotient identities
labelled \eqref{tag:N6.1}--\eqref{tag:N6.15} are in Section~\ref{sec:aims}.
Other lettered equations refer to the family under discussion.
The notation for local periods, their moments and the coefficients
of their differential operators is reset in each section.
The preprint \cite{SunC} and the journal article \cite{SunAIMS}
have different numbering and different right sides in some cases.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
 box/.style={font=\scriptsize,align=center,draw,rounded corners=2pt,
    inner sep=3pt,text width=3.2cm,minimum height=1.05cm},
 bluebox/.style={box,fill=blue!7},orangebox/.style={box,fill=orange!10},
 base/.style={box,fill=gray!12,text width=6.95cm},
 main/.style={box,fill=white,line width=.9pt},
 dep/.style={-{Stealth[length=1.6mm]},gray!60!black,line width=.45pt}]
 \node[base] (L) at (-3.75,0) {Finite recurrences, reversal and complete blocks\\
 Sections~\ref{sec:torres}, \ref{sec:debrecen} and \ref{sec:reduction}};
 \node[base] (R) at (3.75,0) {Frobenius quotients and their local expansions\\
 Section~\ref{sec:aims}, \eqref{tag:N6.1}--\eqref{tag:N6.15}};
 \node[bluebox] (a) at (-5.625,-1.7) {Unit products and\\complementary cutoffs\\Lemma~\ref{lem:vlog}};
 \node[bluebox] (b) at (-1.875,-1.7) {Determinants and\\cubic symmetry\\Section~\ref{sec:debrecen}};
 \node[orangebox] (c) at (1.875,-1.7) {Descent and pole bounds\\Lemmas~\ref{ai:desc} and \ref{ai:Gtrunc}};
 \node[orangebox] (d) at (5.625,-1.7) {Franel and Domb\\Sections~\ref{sec:franel} and \ref{sec:domb}};
 \node[main] (A) at (-5.625,-3.45) {Prime-power laws\\Theorems~\ref{th:torres} and \ref{th:fourV}};
 \node[main] (B) at (-1.875,-3.45) {Midpoint indices\\Theorems~\ref{th:db426} and \ref{th:db46}};
 \node[main] (C) at (1.875,-3.45) {CM transfers\\Theorems~\ref{ai:main} and \ref{th:gt}};
 \node[orangebox] (D) at (5.625,-3.45) {Inert criteria \eqref{tag:X10}--\eqref{tag:X12}\\Section~\ref{sec:extra}};
 \node[bluebox] (m) at (-3.75,-5.2) {Quadratic identity\\and boundary terms};
 \node[main] (M) at (-3.75,-6.9) {Moment reduction\\Proposition~\ref{prop:26}};
 \node[main] (e) at (3.75,-5.2) {Logarithmic identity\\Theorem~\ref{th:cartierLambda}};
 \node[main] (f) at (5.625,-6.9) {Base $9$\\Theorem~\ref{th:log-nine}};
 \node[main] (g) at (1.875,-6.9) {Base $18$\\Corollary~\ref{cor:cartier18}};
 \foreach \i/\j in {L/a,L/b,R/c,R/d,a/A,b/B,c/C,d/D,m/M,D/e,e/g,e/f}
    \draw[dep] (\i)--(\j);
 \draw[dep] (L.south)--(m.north);
 \draw[dep] (D.south) -- ++(0,-.18) -| (6.15,-5.9) -| (f.north);
\end{tikzpicture}
\caption{Dependencies of the prime-power and CM arguments. Thick
borders indicate stated results. Theorem~\ref{th:fourV} gives Theorem~\ref{intro:convolution}. The lower branches distinguish the
common Catalan calculation from the additional derivative required at $9$.}
\label{fig:map}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
 box/.style={font=\scriptsize,align=center,draw,rounded corners=2pt,
    inner sep=3pt,text width=3.2cm,minimum height=1.05cm},
 bluebox/.style={box,fill=blue!7},orangebox/.style={box,fill=orange!10},
 base/.style={box,fill=gray!12,text width=6.95cm},
 gbox/.style={box,fill=gray!12},
 main/.style={box,fill=white,line width=.9pt},
 dep/.style={-{Stealth[length=1.6mm]},gray!60!black,line width=.45pt}]
 \node[base] (L) at (-3.75,0) {Frobenius quotients and the uniform moment reduction\\
 Section~\ref{sec:aims} and Proposition~\ref{prop:26}};
 \node[gbox] (H) at (1.875,0) {Midpoint indices and cubic symmetry\\Section~\ref{sec:debrecen}};
 \node[gbox] (P) at (5.625,0) {Finite dilogarithms\\Sections~\ref{sec:extra}--\ref{sec:split18}};
 \node[main] (S14) at (-5.625,-1.75) {CM substitutions\\Theorems~\ref{th:debmom} and \ref{th:T19}};
 \node[main] (S16) at (-1.875,-1.75) {Alternating sums\\Theorems~\ref{th:alt19} and \ref{th:V19}};
 \node[main] (S15) at (1.875,-1.75) {Binomial transforms\\Theorems~\ref{th:sb-lift} and \ref{th:pair19}};
 \node[main] (W) at (5.625,-1.75) {The sequence $W$\\Theorems~\ref{th:hesse20} and \ref{th:Wweighted}};
 \node[main] (S17) at (0,-3.5) {Fourth digit of the affine sums\\Theorem~\ref{th:dmfour}};
 \node[bluebox] (S12) at (-5.625,-5.4) {Cubic moments under \cite{PaperI,PaperII}\\Theorem~\ref{thm:moments}};
 \node[bluebox] (S18) at (-1.875,-5.4) {Odd short cutoff\\Theorems~\ref{thm:swodd} and \ref{thm:swshift}};
 \node[bluebox] (S20) at (1.875,-5.4) {Three progressions through height $70$\\Theorem~\ref{thm:swcui}};
 \node[orangebox] (S19) at (5.625,-5.4) {Partitions and dilations\\Sections~\ref{sec:beckwith} and \ref{sec:ternaria}};
 \node[main] (S28) at (-5.625,-7.15) {Sextic CM blocks\\Theorem~\ref{th:sex20}};
 \node[main] (S29) at (-1.875,-7.15) {Full periods\\Theorem~\ref{th:sw20period}, Corollary~\ref{cor:sw20both}};
 \node[main] (S30) at (1.875,-7.15) {Every height\\Theorem~\ref{thm:cui20}};
 \node[orangebox] (S22) at (5.625,-7.15) {Problems in finite ranges\\Sections~\ref{sec:apery}--\ref{sec:g9}};
 \foreach \i/\j in {H/S15,P/W,S16/S17,S15/S17,S12/S28,S18/S29,S20/S30}
    \draw[dep] (\i)--(\j);
 \draw[dep] (L.south -| S14.north)--(S14.north);
 \draw[dep] (L.south -| S16.north)--(S16.north);
 \draw[dep] (L.south east)--(S15.north west);
 \draw[dep] (H.south east)--(W.north west);
\end{tikzpicture}
\caption{Dependencies among
Sections~\ref{sec:debrecen}--\ref{sec:cui20}. Thick borders indicate
stated results. The two lower rows are independent of the upper part
and of each other, apart from the displayed arrows.
Theorem~\ref{th:hesse20} also uses the coordinates of
Section~\ref{sec:aims}. The sextic comparison uses the hypotheses
of \cite{PaperI,PaperII}. The last progression result gives
Theorem~\ref{intro:progressions}.}
\label{fig:map2}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,text width=40mm,minimum height=12mm,inner sep=2pt},
 ext/.style={box,draw=citeblue,dashed},fin/.style={box,thick,fill=black!5},arr/.style={-{Stealth[length=1.6mm]}}]
\node[box](w) at (0,0) {Finite acceleration\\Lemma~\ref{lem:wz23}};
\node[ext](m) at (-5,0) {Full truncation\\Mao \cite[Thm.~1.5]{mao23full}};
\node[box](d) at (5,0) {Diagonal expansion\\Lemma~\ref{lem:diag23}};
\node[box](p) at (-5,-2) {Single prime\\Theorem~\ref{th:a26prime23}};
\node[box](h) at (0,-2) {Vandermonde descent\\Lemma~\ref{lem:descent23}};
\node[box](n) at (5,-2) {Denominator\\Proposition~\ref{prop:den23}};
\node[fin](a) at (0,-4) {Theorem~\ref{intro:weighted23}\\All heights and cutoffs};
\node[box](r) at (-5,-6) {Primitive and interpolation\\Theorems~\ref{th:sw20period}, \ref{th:s22all}};
\node[box](l) at (0,-6) {Harmonic periods\\Theorems~\ref{th:s23harmonic}, \ref{th:s23period}};
\node[ext](e) at (5,-6) {Interpolation of $L$-values\\\cite[Thm.~5.11]{Washington23}};
\node[fin](b) at (-5,-8) {Theorem~\ref{intro:shift23}\\Bounded degree};
\node[fin](c) at (5,-8) {Quarter period\\Corollary~\ref{cor:s23bridge}};
\foreach \i/\j in {m/p,w/p,w/d,d/h,d/n,p/a,h/a,n/a,r/l,r/b,l/b,l/c,e/c}
 \draw[arr] (\i)--(\j);
\draw[arr] (a.east)--(7.3,-4)--(7.3,-8)--(c.east);
\end{tikzpicture}
\caption{Proofs of Theorems~\ref{intro:weighted23} and \ref{intro:shift23}. Dashed boxes are external results.
The branch through Mao can be replaced by the mixed derivative in
Lemma~\ref{lem:mixprime23}. The harmonic condition affects the cubic
specialization only.}
\label{fig:arguments23}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,text width=41mm,minimum height=12mm,inner sep=2pt},
ext/.style={box,draw=citeblue,dashed},fin/.style={box,thick,fill=black!5},arr/.style={-{Stealth[length=1.5mm]}}]
\node[ext](mw) at (-5,0) {Component orders\\Mazur--Wiles \cite{MW24}};
\node[box](h) at (0,0) {Third cutoff\\Theorem~\ref{th:s23harmonic}};
\node[ext](u) at (5,0) {Euler interpolation\\Kim--Hu \cite{kimhu24}};
\node[box](a) at (-5,-2) {Moments and class groups\\Theorem~\ref{th:branch24}};
\node[box](b) at (0,-2) {Local power test\\Theorem~\ref{th:local24}};
\node[box](e) at (5,-2) {Euler coefficients\\Theorem~\ref{th:u24coeff}};
\node[box](d) at (-5,-4) {Weight variation and count\\\ref{th:analytic24} and \ref{th:count24}};
\node[fin](c) at (0,-4) {Theorem~\ref{intro:unit24}\\Exact unit criterion};
\node[box](f) at (5,-4) {Higher precision\\Theorem~\ref{th:u24short}};
\node[box](s) at (-5,-6) {Cusps and filtration\\Lemma~\ref{lem:b24}};
\node[box](r) at (0,-6) {Ternary denominators\\Theorem~\ref{th:tern23signed}};
\node[box](g) at (5,-6) {Rational periods\\Theorems~\ref{th:s23period}, \ref{th:u24cycle}};
\node[box](p) at (-5,-8) {Auxiliary primes\\\ref{th:b24}, \ref{th:b24census}, \ref{th:b24orbit}};
\node[box](t) at (0,-8) {Uniform count and centres\\\ref{th:tern24count} and \ref{th:tern24centre}};
\node[box](z) at (5,-8) {Exceptional parameters\\Corollary~\ref{cor:u24grid}};
\foreach \i/\j in {mw/a,h/a,h/b,h/e,u/e,a/d,a/c,b/c,e/f,s/p,r/t,g/z}
 \draw[arr] (\i)--(\j);
\draw[arr] (u.east)--(7.35,0)--(7.35,-6)--(g.east);
\end{tikzpicture}
\caption{Unit tests, higher digits and restrictions on exceptions.
Dashed boxes mark external inputs. The local test uses a direct
expansion, while its global refinement also uses \cite{MW24}.
Theorem~\ref{th:u24all} treats the initial height as well.
The two lower left arguments are independent of the unit criterion.
The joint restriction in Theorem~\ref{th:mixed24} uses
\eqref{eq:mixed24} and \eqref{eq:ivpolebound}.}
\label{fig:arguments24}
\end{figure}

Section~\ref{sec:closing} summarizes the domains of the results and
lists the questions left open. Section~\ref{sec:code} describes the
computational supplement.

\section{Two prime-power congruences for a central convolution}\label{sec:torres}

Write $C_n=\binom{2n}{n}$ and $A_n=C_n^2$ locally in this section. We study
\[
 V_n=\sum_{k=0}^n A_kA_{n-k},\qquad U_n=256^{-n}V_{n-1}\quad(n\ge1).
\]
For a sequence $X$ write $d_r(X,m)=X_{mp^r}-X_{mp^{r-1}}$. The following result gives both assertions of \cite[Conjectures~3.3 and 3.4]{SunA}. Its proof uses cancellation between the two halves of intervals of length $p^j$ at each scale $j$. We give the reflection argument in detail, including the limit at $p=3$.

\begin{theorem}\label{th:torres}
Let $p$ be an odd prime and $m,r\ge1$. For $X=V$ and $X=U$ we have
\[
 d_r(X,m)\in p^{3r}\Zp.
\]
For $p\ge5$ we also have
\[
 d_r(X,m)\equiv p^{3r-3}d_1(X,m)\pmod{p^{3r+1}}.
\]
\end{theorem}

\subsection{A factorial quotient}

For $x\ge0$ integral put $E(x)=A_{px}/A_x$. Set $e=3$ for $p\ge5$ and $e=2$ for $p=3$. We claim that
\[
 \log E(x)=p^e x^3(b+pJ(x)),\quad
 b\equiv\begin{cases}
 \frac23\sum_{i=1}^{(p-1)/2} i^{-3}\pmod p,&p\ge5,\\
 2\pmod3,&p=3 ,
 \end{cases} \tag{V1}\label{eq:tor1}
\]
where $J$ is an even restricted power series over $\Zp$, so its coefficients are integral and tend to zero. To see this define
\[
 g(t)=\sum_{i=1}^{p-1}\log(1+pt/i),\qquad
 G(x)=\sum_{t=0}^{x-1}g(t).
\]
Removing the multiples of $p$ from the factorials cancels the factors $(p-1)!$. This gives $E(x)\in1+p\Zp$ and $\log E(x)=2(G(2x)-2G(x))$. Pairing $i$ with $p-i$ gives $g(-1-t)=g(t)$ since $\prod_{i=1}^{p-1}(i-p)/i=1$.

To extend $G$ to $\Zp$, put $H_u^{(k)}=\sum_{i=1}^u i^{-k}$ and $H_u=H_u^{(1)}$. The coefficient of $t^k$ in $g$ is $(-1)^{k+1}p^k H_{p-1}^{(k)}/k$ for $k\ge1$. Summing $t^k$ costs at most $\lfloor\log_p(k+1)\rfloor$ in valuation. Indeed the expansion in falling factorials has integer coefficients and summation replaces $t^{\underline j}$ by $x^{\underline{j+1}}/(j+1)$. The valuations tend to infinity, giving the extension. Both $G(x)$ and $-G(-x)$ have forward difference $g(x)$ and vanish at zero. Hence they agree by density of the nonnegative integers. We may thus project $2(G(2x)-2G(x))$ onto odd degrees after dropping the linear term.

For $p\ge5$, the terms with $k\ge4$ have valuation at least four after projection. For $k\ge6$ use $k-v_p(k)-\lfloor\log_p(k+1)\rfloor\ge4$. At $p=5$, $k=5$ gains a digit from $H_4^{(5)}\equiv0\bmod5$. When $p=5$, $k=4$, the sum of fourth powers has odd terms $x^5/5+x^3/3-x/30$, and $2^5-2$ restores the lost digit in degree five. The $k=3$ term gains one digit from $H_{p-1}^{(3)}\equiv0\bmod p$. For $p=3$ all $k\ge4$ have valuation at least three, and the cubic term from summing $t^3$ has coefficient $-1/2$, with $H_2^{(3)}\equiv0\bmod3$. The term $k=1$ never contributes.

The $k=2$ contribution is $-2p^2 H_{p-1}^{(2)}x^3$, which gives \eqref{eq:tor1} at $p=3$. To treat $p\ge5$ we compute the harmonic sums needed later at every scale. Let $P=p^j$, $j\ge1$, and use a star to omit multiples of $p$. Put
\[
 B_j=\sum_{0<i<P/2}^{*} i^{-2},\qquad v=\sum_{i=1}^{(p-1)/2} i^{-3}\bmod p.
\]
The inverse cubes on the first half still sum to $v$ modulo $p$ since full blocks of residues contribute zero. The full sum of inverse squares can be formed from the pairs $(i,P-i)$ or $(2i,P-2i)$ with $i<P/2$. Expanding to first order gives
\[
 2B_j+2Pv\equiv B_j/2+Pv/4\pmod{p^{j+1}}.
\]
Thus $B_j/P\equiv-7v/6=:a\bmod p$ and, taking $j=1$, we get $H_{p-1}^{(2)}/p\equiv-v/3\bmod p$. This proves \eqref{eq:tor1}.

For later use, at $p=3$ we have $B_j\equiv3^{j-1}\bmod 3^j$. Inversion permutes the units and the sum of their squares is
\[
 \frac{(P-1)P(2P-1)}6-9\frac{(P/3-1)(P/3)(2P/3-1)}6
 \equiv 2\cdot3^{j-1}\pmod{3^j}.
\]
Pairing $i$ and $P-i$ gives the assertion.

\subsection{Products at successive scales}

Suppose first that $p\nmid m$. Write $N=mp^r$. For $1\le k<N$, $0\le j\le r$, $P=p^j$ and $q=N/P$, put
\[
 W_j(k)=A_N
 \frac{\prod_{1\le i<k/P}(1-q/i)^4}
 {\prod_{1\le i<2k/P}(1-2q/i)^2}.
\]
Both upper bounds are strict. The binomial product gives
\[
 \frac{C_kC_{N-k}}{C_N}=\frac{\binom Nk^2}{\binom{2N}{2k}},
 \qquad A_kA_{N-k}=(N/k)^2W_0(k).
\]
Removing the multiples of $p$ shows that $W_j/W_{j+1}$ is a unit when $j<r$. As $2(r-j)\ge r-j+1$,
\[
 \frac{W_j(k)}{W_{j+1}(k)}\equiv
 1+4q\left(\sum_{1\le i<2k/P}^{*}i^{-1}
           -\sum_{1\le i<k/P}^{*}i^{-1}\right)
 \pmod{p^{r-j+1}}. \tag{V2}\label{eq:tor2}
\]
If $s=v_p(k)<r$, at each level $s<l\le r$ precisely one of $k,N-k$ has residue greater than $p^l/2$ modulo $p^l$. Counting multiples of $p^l$ in the factorials gives
\[
 v_p(C_k)=\sum_{l\ge1}\left(\lfloor 2k/p^l\rfloor-2\lfloor k/p^l\rfloor\right).
\]
Hence $v_p(A_kA_{N-k})\ge2(r-s)$, proving $W_0(k)\in\Zp$ and then $W_j(k)\in\Zp$ at all scales. Integrality for $s\ge r$ follows directly from $W_0(k)=(k/N)^2A_kA_{N-k}$.

The product $W_r$ is constant on each open half of $p^ru<k<p^r(u+1)$, $0\le u<m$. Denote its residues modulo $p$ by $L_u,R_u$, respectively. Then
\[
 m^2L_u=(m-u)^2A_uA_{m-u},\qquad
 m^2R_u=(u+1)^2 A_{u+1}A_{m-u-1}
 \quad\text{in }\Fp. \tag{V3}\label{eq:tor3}
\]
On the left the two products have $u$ and $2u$ factors, on the right $u$ and $2u+1$. Writing the factors as factorials gives the displayed identities over the rationals with the extra common factor $A_N/A_m$ on the right. This factor is $1\bmod p$ by \eqref{eq:tor1}. This derivation also covers the two extreme halves.

\subsection{The contribution from nonunits}

At $k=pz$, $z+w=N/p$, including $k=0,N$, the contribution to $V_N-V_{N/p}$ is $A_zA_w(E(z)E(w)-1)$. For all $k=p^ru$ together, this gives, modulo $p^{3r+e-2}$,
\[
 p^{3r+e-3}b\sum_{u=0}^m A_uA_{m-u}\big(u^3+(m-u)^3\big).
 \tag{V4}\label{eq:tor4}
\]
Indeed \eqref{eq:tor1} gives the logarithm to this precision, the exponential preserves its first digit, and $A_{p^{r-1}u}/A_u\equiv1\bmod p$.

For $1\le s=v_p(k)<r$, put $k=p^sl$, so $(z,w)=p^{s-1}(l,mp^{r-s}-l)$. The sum of any two like odd powers of $l,mp^{r-s}-l$ has factor $mp^{r-s}$. For cubes the quotient is $3l^2\bmod p$. Thus
\[
 E(z)E(w)-1\equiv p^{e+2s+r-3}\,3bm l^2\pmod{p^{e+2s+r-2}}.
\]
The terms involving $J$ have an extra digit even after the common factor has been removed, and exponentiation preserves the congruence. Also
\[
 p^{-2(r-s)}A_zA_w\equiv m^2l^{-2}W_r(k)\pmod p
\]
by \eqref{eq:tor2} and the unit $E(z)E(w)\equiv1\bmod p$. For $p=3$ the extra factor $3$ in $3bm$ makes the contribution zero modulo $3^{3r}$. For $p>3$ each large half contains $p^{r-s-1}(p-1)/2$ such indices, by subtracting the count of multiples of $p^{s+1}$ from that of multiples of $p^s$. Only $s=r-1$ survives modulo $p$ after division by $p^{3r}$, and only for $r\ge2$. Its contribution after division is
\[
 -\frac32 b m^3\sum_{u=0}^{m-1}(L_u+R_u)\pmod p.
 \tag{V5}\label{eq:tor5}
\]

\subsection{The contribution from units}

Extract $N^2$ and telescope the remaining sum exactly as
\[
 \sum_{1\le k<N}^{*}\frac{W_0(k)}{k^2}=
 \sum_{1\le k<N}^{*}\frac{W_r(k)}{k^2}+
 \sum_{j=0}^{r-1}\sum_{1\le k<N}^{*}\frac{W_j(k)-W_{j+1}(k)}{k^2}.
 \tag{V6}\label{eq:tor6}
\]
We need this identity modulo $p^{r+1}$ for $p>3$ and modulo $3^r$ for $p=3$.

For $P=p^j$, $j\ge1$, the sum of $1/k^2$ over the units in the left half of $Pu<k<P(u+1)$ is $P(a-2uv)\bmod p^{j+1}$ if $p>3$, by expanding at $k=Pu+i$. The right half gives $P(a+2(u+1)v)$ by taking $k=P(u+1)-i$. For $p=3$ both sums are $3^{j-1}\bmod3^j$. By \eqref{eq:tor3}, the first term on the right of \eqref{eq:tor6} therefore has residue independent of $r$ after division by $p^r$ for $p>3$, or by $3^{r-1}$ for $p=3$. At $p=3$ the residue is $\sum_u(L_u+R_u)$.

For $j\ge1$, $W_j-W_{j+1}$ and the harmonic sums in \eqref{eq:tor2} are constant on each such open half. Indeed every boundary for the coarser scale is also a boundary at the finer scale. The error in \eqref{eq:tor2} may therefore be multiplied by the whole inverse-square sum on a half. Its valuation becomes at least $r+1$ for $p>3$ and $r$ for $p=3$. For $j=0$ we apply \eqref{eq:tor2} term by term. It follows that every inner sum of differences in \eqref{eq:tor6} has valuation at least $r$ for $p>3$ and $r-1$ for $p=3$. We compute the next digit.

In the leading term of \eqref{eq:tor2} we may replace $W_{j+1}$ by $W_r$ modulo $p$. Write $h=(p-1)/2$ and $D_i=H_{2i}-H_i$ for $0\le i\le h$. A starred harmonic sum up to an integer endpoint depends modulo $p$ only on its residue, since a complete block contributes zero.

Suppose $p>3$, $1\le j<r$. A left half at scale $pP$ comprises $h$ complete intervals of length $P$ and the left half of the next one. In subinterval $i$, the harmonic difference in parentheses in \eqref{eq:tor2} is $D_i$ on the left and $D_i+1/(2i+1)$ on the right. After division by $p^r$, the contribution from this half at scale $pP$ is $mW_r$ times
\[
 K=4\left(\sum_{i=0}^h D_i(a-2iv)+
 \sum_{i=0}^{h-1}\left(D_i+\frac1{2i+1}\right)(a+2(i+1)v)\right).
\]
Translation by a multiple of $pP$ preserves the weights. The same $K$ occurs on the right. For instance reflection $k\mapsto pP-k$ sends the left half of interval $i$ to the right half of interval $p-1-i$, whose two harmonic endpoints are $2p-1-2i$ and $p-1-i$. The relation $H_{p-1-l}\equiv H_l\bmod p$ gives the same weight. For a right half the first reflected endpoint is $2p-2-2i$ and the same argument applies. Inverse squares are unchanged modulo $p^{j+1}$ under this reflection. We keep the value of $W_r$ on the half under consideration.

In $\Fp$ we have
\[
 \sum_{i=0}^{h-1}D_i=\tfrac34 H_h,\qquad D_h=-H_h,\qquad
 \sum_{i=0}^{h-1}(2i+1)^{-1}=-H_h/2.
\]
Indeed $\sum_{i=0}^{h-1}H_{2i}=hH_{p-1}-\sum_{l=1}^{p-1}\lceil l/2\rceil/l=-h+H_h/4$, while $\sum_{i=0}^{h-1}H_i=hH_h-h$. Substitution cancels the coefficient of $a$. The coefficient of $v$ in $K/4$ is
$2\sum_{i<h}D_i-2hD_h+h+\sum_{i<h}(2i+1)^{-1}=h$.
Thus $K=-2v$. At $p=3$, after division by $3^{r-1}$ the two affine weights are both replaced by $1$. The constant then vanishes since $4(D_0+D_1+D_0+1)=4(1/2+1)\equiv0\bmod3$.

It remains to deal with $j=0$. For $p=3$ this term already vanishes to the required precision. For $p>3$ the strict endpoints in \eqref{eq:tor2} give weights $D_i+1/(2i)$ and $D_i$ at positions $i$ and $p-i$ for $1\le i\le h$. The corresponding constants are
\[
 K_L=4\sum_{i=1}^h D_i/i^2+2v,\qquad K_R=4\sum_{i=1}^h D_i/i^2.
\]
To evaluate them, split the even and odd terms to get $2H_{2i}\equiv H_i+H_{h-i}-H_h\bmod p$. Set
\[
 B=\sum_{1\le j<i\le h}1/(ji^2),\qquad C=\sum_{1\le j<i\le h}1/(j^2i).
\]
Then $B+C=H_hH_h^{(2)}-v=-v$ since $H_h^{(2)}\equiv0\bmod p$. Moreover
\[
 \sum_{i=1}^h H_{h-i}/i^2
 =\sum_{\substack{i+j\le h\\ i,j\ge1}}1/(i^2j)=C+2B
\]
by putting $l=i+j$ in $1/(i^2j)=1/(li^2)+(1/i+1/j)/l^2$. Using $\sum_i H_i/i^2=B+v$ now gives $\sum_i D_i/i^2=-v$. Hence $K_L=-2v$ and $K_R=-4v$.

\subsection{Cancellation and reflection}

For $p>3$ divide the original difference by $p^{3r}$. The contribution \eqref{eq:tor4} and the first sum on the right of \eqref{eq:tor6} with $N^2$ restored are independent of $r$ modulo $p$. For $1\le j<r-1$, each large half comprises $p^{r-j-1}$ halves of scale $p^{j+1}$, each with the same constant $K$. Their total vanishes. For $j=r-1\ge1$ one such half survives. For $j=0$ and $r\ge2$, each large half contains $(p^{r-1}-1)/2$ complete pairs and one half of the corresponding type. Consequently the change from $r=1$ in the sum of differences, including the factors $N^2/p^{3r}$, is
\[
 m^3\sum_u(L_u+R_u)\left(K-\frac{K_L+K_R}{2}\right)
 =m^3v\sum_u(L_u+R_u)\pmod p .
\]
This cancels \eqref{eq:tor5} since $3b/2=v$ in $\Fp$.

At $p=3$ divide by $3^{3r-1}$. Only \eqref{eq:tor4} and the first sum on the right of \eqref{eq:tor6} with $N^2$ restored survive. By \eqref{eq:tor3} and $b\equiv-1\bmod3$, their sum is
\[
 \sum_{u=0}^{m} A_u A_{m-u}
 \big(u^2-u^3+(m-u)^2-(m-u)^3\big)\equiv0\pmod3 .
\]
In fact $x^2-x^3\equiv0$ for $x=0,1\bmod3$, while $3\mid C_x$ for $x=2\bmod3$ by the first carry. This proves the claim for $V$ when $p\nmid m$. If $p\mid m$, absorb $p^{v_p(m)}$ into the height. For $p>3$ both sides of the refinement then vanish to the required precision.

We now prove the shifted assertion of \cite[Conjecture~3.4]{SunA}. Put $c=256$. The recurrence is
\[
 (n+1)^3V_{n+1}=f(n)V_n-cn^3V_{n-1},\qquad
 f(n)=(2n+1)(16n(n+1)+8).
\]
For completeness, let $\theta=z\,d/dz$, $F=\sum_{n\ge0}A_nz^n$, $Y=F^2$. The quotient $A_{n+1}/A_n$ gives $(1-16z)\theta^2F=16z\theta F+4zF$. Differentiating $Y$ three times and using this relation to eliminate $\theta^2F,\theta^3F$ gives
\[
 \big(\theta^3-zf(\theta)+cz^2(\theta+1)^3\big)Y=0,
\]
which proves the recurrence by coefficient extraction.

Set $P=p^N$ and $L_N=V_{P-1}$. Then $L_N\equiv1\bmod p$. Only the index $k=(P-1)/2$ contributes, since all digits of $k$ and $P-1-k$ must be at most $h$ to avoid carries. At this index $C_k\equiv\binom{p-1}h^N\equiv(-1)^{hN}\bmod p$ by factoring $(1+z)^{P-1}$ modulo $p$ into $\prod_{i=0}^{N-1}(1+z^{p^i})^{p-1}$. With $w_k=c^kV_{P-1-k}$ the recurrence becomes
\[
 (P-k)^3w_k=f(P-k)w_{k-1}-c(P-k+1)^3w_{k-2}.
\]
For $k=1$ take $w_{-1}=c^{-1}V_P$, which is bounded and occurs with factor $P^3$. Since $f(-1-n)=-f(n)$, induction gives $w_k/L_N\to V_k$ in $\mathbb Q_p$ for each fixed $k$. Division by $(P-k)^3$ is legitimate in the limit for fixed $k>0$ even if $p\mid k$, since its limit is nonzero.

Choose a subsequence along which $L_{N-1}/L_N\to\beta$ by compactness. In the basic congruence for $V$ replace $m$ by $p^{N-r}-m>0$ for large $N$, and divide by $cL_N$. The reflection limit at $k=mp^r-1$ and $k=mp^{r-1}-1$ gives
\[
 U_{mp^r}\equiv\beta\, U_{mp^{r-1}}\pmod{p^{3r}}.
\]
At $m=1$ these are units. Since $c^{p^r-p^{r-1}}\to1$, letting $r$ increase shows that the entire sequence $L_r/L_{r-1}$ tends to $\beta$. The chosen subsequence of the reciprocals thus has limit $\beta^{-1}=\beta$, and $\beta\equiv1\bmod p$ forces $\beta=1$.

For fixed $j\ge0$ it follows that $L_{N+j}/L_N\to1$. Replacing $m$ by $p^N-m$ in the refinement for $V$ and dividing by $cL_N$, we have
\[
 \frac{V_{p^{N+j}-mp^j}}{cL_N}
 =\frac{L_{N+j}}{L_N}\,
 \frac{V_{p^{N+j}-mp^j}}{cL_{N+j}}\ \longrightarrow\ U_{mp^j}.
\]
Apply this for $j=r,r-1,1,0$ and use closedness of $p^{3r+1}\Zp$. Finally multiplying the result by $c^{mp^r}$ restores the factor $c^{mp^{r-1}(p-1)}$ in \cite[Conjecture~3.4]{SunA}. The extra multiplier $c^{mp^r-mp}\equiv1\bmod p$ in the height-one difference is immaterial since the scaled difference is already divisible by $p^{3r}$. This proves Theorem~\ref{th:torres}.\hfill$\square$

\section{The digit after cubic divisibility for four complementary parameters}\label{sec:advances}

We now obtain an explicit formula at every height for the four sequences in
\cite[\S4]{SunB}. It also gives a second proof of the $p>3$ part of
Theorem~\ref{th:torres}. The two summands in the final digit have different origins.
One records the old convolution. The other comes from pairs of terms on opposite
sides of a cut in the next base-$p$ digit.

\subsection{Sequences and statement}
Fix a row of the following table. Write $t=1/e$, $u=1-t$ and $b_0=d(t^2+u^2)$.
The last column specifies a factorial ratio $P(n)$.
\[
\begin{array}{crrl}
 e&d&b_0&P(n)\\\midrule
 2&16&8&\binom{2n}n^2\\
 3&27&15&\binom{2n}n\binom{3n}n\\
 4&64&40&\binom{2n}n\binom{4n}{2n}\\
 6&432&312&\binom{3n}n\binom{6n}{3n}
\end{array}
\]
Use $(a)_0=1$, $(a)_n=\prod_{i=0}^{n-1}(a+i)$ and put
\[
 Y_a(n)=d^n\left(\frac{(a)_n}{n!}\right)^2,\qquad
 V_n=V_n^{(e)}=\sum_{k=0}^nY_t(k)Y_u(n-k).
\]
Taking successive quotients gives $P(n)=d^n(t)_n(u)_n/(n!)^2$.
In particular $Y_t(n)Y_u(n)=P(n)^2$. These are the sequences
of \cite[\S4]{SunB}, with $e=2$ as in \cite[\S3]{SunA}. To check the
normalization directly, put $F_a(x)=\sum (a)_k^2 x^k/(k!)^2$ and
$\theta=x\,d/dx$. Its equation is $\theta^2 F_a=x(\theta+a)^2F_a$.
Substitution into the equation with $a=u$ shows
$F_u(x)=(1-x)^{2t-1}F_t(x)$ by uniqueness at zero.
If $T=(1-x)^{t-1/2}F_t$, then
\[
 \theta^2 T=h\theta T+jT,\quad h=\frac{x}{1-x},\qquad
 j=\frac{(t^2-t+1/2)x-x^2/4}{(1-x)^2}.
\]
Indeed differentiating the prefactor adds $-(t-1/2)h$ to the first
logarithmic derivative. For $Z=T^2$ one has
$\theta^3 Z=3h\theta^2 Z+(\theta h+4j-2h^2)\theta Z+
(2\theta j-4hj)Z$. Substitution, followed by $x=dz$, gives
\begin{equation}\label{eq:vrec}
 (n+1)^3 V_{n+1}=f(n)V_n-d^2 n^3 V_{n-1},\quad
 f(n)=(2n+1)(dn(n+1)+b_0),
\end{equation}
where $V_0=1$ and $V_1=b_0$. The change of variable multiplies the
$n$th coefficient by $d^n$.

Let $p>3$ be prime. For $0\le k<p$ write
$H_k^{(i)}=\sum_{j=1}^k j^{-i}$, $H_k=H_k^{(1)}$.
Let $A$ be the least nonnegative residue of $-t$ modulo $p$,
$B=p-1-A$ and $t'=(t+A)/p$. Thus $u'=(u+B)/p=1-t'$.
Since the units modulo $e$ are $\pm1$, $\{t',u'\}=\{t,u\}$ as multisets.
We use the following elements of $\Zp$:
\[
 \nu=H_A^{(3)},\qquad J=H_{p-1}^{(2)}/p,\qquad
 \alpha=-\nu/3-J/2,\qquad\beta=J/2-\nu.
\]
Here $J$ is integral by summing over $\Fp^\times$.

\begin{theorem}\label{th:fourV}
For all $m,r\ge1$, set $N=mp^r$, $M=N/p$ and $s=v_p(N)$. Then
\begin{align}
 V_N-V_M&\equiv N^3(\alpha V_m+\beta d V_{m-1})\pmod {p^{3s+1}},
 \label{eq:vmain}\\
 V_{N-1}-d^{2(N-M)}V_{M-1}
 &\equiv -N^3(\alpha V_{m-1}+\beta d^{-1}V_m)\pmod {p^{3s+1}}.
 \label{eq:vshift}
\end{align}
In particular the two differences divided by $p^{3r}$ are integral,
and their reductions modulo $p$ are independent of $r$.
\end{theorem}

The last assertion follows since $N^3/p^{3r}=m^3$. This gives
\cite[Conjectures~4.10 and 4.11]{SunB}. We prove the two formulas with $s$
as stated, so the argument also covers $p\mid m$.

\subsection{Products over the units}
Use the $p$-adic logarithm on units, zero on roots of unity. For integers
$x\ge0$ put $G(x)=\sum_{1\le i\le px}^{*}\log i$ and
$F(x)=\sum_{1\le i\le px}^{*}i^{-2}$, omitting multiples of $p$.
Both extend to odd restricted power series. Their forward differences
$\sum_{i=1}^{p-1}\log(i+px)$ and $\sum_{i=1}^{p-1}(i+px)^{-2}$ are invariant
under $x\mapsto-1-x$ and have respective coefficients
$(-1)^{k+1}p^k H_{p-1}^{(k)}/k$ and $(-1)^k(k+1)p^k H_{p-1}^{(k+2)}$
for $k>0$. Summation of a monomial of degree $k$ costs at most
$\lfloor\log_p(k+1)\rfloor$ digits by the falling factorial argument
in Section~\ref{sec:torres}. This proves convergence, and oddness follows
from the difference equations and the initial values. Differentiating twice
and using oddness gives
\begin{equation}\label{eq:vFG}
 G''(x)=-p^2 F(x),\qquad F(x)=pJx+p^2x F_1(x),
 \qquad F_1\in\Zp\langle x\rangle .
\end{equation}
Here $\Zp\langle x\rangle$ denotes restricted series with integral
coefficients. For the second equality use $H_{p-1}^{(3)}\equiv0\bmod p$
in the linear term of the difference and the summation bound for $k\ge2$.

\begin{lemma}\label{lem:vlog}
For $a=t,u$ write $E_a(x)=Y_a(px)/Y_{a'}(x)$ on the nonnegative integers.
These units belong to $1+p\Zp$. There is a restricted series $\ell$ with
$\log E_t(x)=\ell(x)$ and $\log E_u(x)=-\ell(-x)$, of the form
\[
 \begin{gathered}\ell(x)=p^2 a_0x^2+p^3 b_1x^3+p^4 x^4 L(x),\\
 a_0=F(-t')+\sum_{j=1}^A(j-pt')^{-2},\quad
 b_1\equiv 2\nu/3\pmod p,\quad L\in\Zp\langle x\rangle.\end{gathered}
\]
\end{lemma}
\begin{proof}
Removing factors divisible by $p$ leaves complete blocks, each
containing every nonzero residue once in numerator and denominator.
Also $d^{(p-1)x}\equiv1\bmod p$. Put
$G_t(y)=G(y)-\sum_{j=1}^A\log(1-py/j)$. Then
\[
 \ell(x)=(p-1)x\log d+2\{G_t(x+t')-G_t(t')-G(x)\}.
\]
Indeed the forward difference of $G_t$ sums the logarithms of
$py+i$ for $-A\le i<p-A$, $i\ne0$. Set $y=x+t'$ to obtain
the numerator block. Reflection of the numerator block for $t$ at
$-1-x$ gives that for $u$ at $x$ after negating each entry. Reflection
also preserves denominator logarithms, proving the assertion for $u$.

The difference $\ell(x)-\ell(-x)$ is twice the logarithm of $P(px)/P(x)$.
Writing $P(n)=\prod_j((jn)!)^{c_j}$ as in the table, this logarithm
is $\sum_j c_jG(jx)$ with $\sum_j jc_j=0$. Thus the linear term vanishes.
The identity extends by continuity, with unique coefficients at zero. Next,
\[
 \frac{\ell''(x)}{2p^2}=F(x)-F(x+t')+
 \sum_{j=1}^A(j-p(x+t'))^{-2}\equiv a_0+2p\nu x\pmod{p^2}
\]
coefficientwise by \eqref{eq:vFG}. This determines the two indicated
coefficients.

For degrees at least four one must justify divisions by $p$.
All logarithms in $G_t-G$ have coefficients in $p^4\Zp$ in those degrees,
even after translation. In $G(x+t')-G(x)$ the summands coming from
degrees $k\le3$ of the forward difference have degree at most three.
For $k\ge6$ use $k-v_p(k)-\lfloor\log_p(k+1)\rfloor\ge4$.
At $k=5$, $p=5$ the missing digit follows from $H_4^{(5)}\equiv0\bmod5$.
At $k=4$, $p=5$ the top term of the summed polynomial is $x^5/5$,
whose translate minus itself has integral coefficient of degree four.
The other primes need no adjustment.
\end{proof}
\subsection{Integral weights and the two sides of the cut}
For $0\le z\le M$, set $w=M-z$ and
\[
 T_z=Y_{t'}(z)Y_{u'}(w),\qquad L_z=\frac{w^2}{M^2}T_z,\quad
 R_z=\frac{z^2}{M^2}T_z .
\]
For $z<M$ put $y=z+t'$ and $D_z=dY_{t'}(z)Y_{u'}(w-1)$. Then
\begin{equation}\label{eq:vlinks}
 L_z=(y-M)^2D_z/M^2,\qquad R_{z+1}=y^2D_z/M^2.
\end{equation}
All these weights are integral over $\Zp$. Indeed each numerator
$(a)_k$ contains $\lfloor k/p^j\rfloor$ factors counted at level $p^j$,
plus one precisely when $k\bmod p^j$ exceeds the least residue of $-a$.
The two cutoffs for $t',u'$ sum to $p^j-1$. When $p^j\mid M$ but
$p^j\nmid z$, the two remainders sum to $p^j$. Thus
\[
 v_p(T_z)\ge2\big(v_p(M)-\min(v_p(z),v_p(M))\big).
\]
We take $v_p(0)=+\infty$. This proves integrality and also gives
$z(R_z-L_z)/M=(2R_z-zT_z/M)\in\Zp$. From \eqref{eq:vlinks},
$yD_z/M$ is integral since its square is $D_z R_{z+1}$.
Consequently $y(L_z-R_{z+1})/M=-2R_{z+1}+yD_z/M$ is integral.

Write $S_k=Y_t(k)Y_u(N-k)$. In the following computations we work
modulo $pN$ after division by $N^2$. We first have
\begin{equation}\label{eq:vzero}
 \frac{S_{pz}-T_z}{N^2}\equiv
 a_0(R_z-L_z)+N b_1\frac{(z^3+w^3)T_z}{M^3}\pmod{pN}.
\end{equation}
Indeed $S_{pz}=T_z\exp(\ell(z)-\ell(z-M))$.
Put $\delta=\min(v_p(z),v_p(M))$, $q=v_p(M)$. The remainder in the
logarithm after the cubic term has valuation at least $4+q+3\delta$
by factoring the difference of like powers. Multiplication by $T_z$
raises this to at least $4+3q$. The whole logarithmic difference has
valuation at least $2+q+\delta$, so all terms of exponential degree
at least two have valuation at least $4+2q+2\delta$ before this
multiplication, by $v_p(i!)\le(i-1)/(p-1)$. These bounds suffice since
$v_p(pN^3)=4+3q$. Also $(z^3+w^3)T_z/M^3$ is integral by
$z^3+w^3=M^3-3Mzw$. This proves \eqref{eq:vzero}.

Next take $k=pz+j$ with $0\le z<M$ and $1\le j<p$. Write
$\xi_j=H_{(A-j)\bmod p}-H_A-H_{j-1}$, with least nonnegative subscript.
Then
\begin{equation}\label{eq:vnonzero}
 \frac{S_{pz+j}}{N^2}\equiv
 \frac{1+2N\xi_j}{(pz+j)^2}
 \begin{cases}L_z&j\le A,\\R_{z+1}&j>A\end{cases}
 \pmod{pN}.
\end{equation}
To see this, reverse the last $k$ factors of $(u)_N$ to obtain exactly
\[
 S_k=\frac{N^2Y_u(N)}{k^2}
  \prod_{i=1}^{k-1}(1-N/i)^2
  \prod_{i=0}^{k-1}(1-N/(t+i))^{-2}.
\]
In the first product remove the $z$ multiples of $p$. In the second
remove those with $i=A+ph$, which correspond to $0\le h<z$ and also
$h=z$ if $j>A$. The removed factors together with $Y_{u'}(M)$ give
$L_z$ by the same reversed product at scale $M$ (or directly at $z=0$).
The extra factor $(1-M/y)^{-2}$ changes this to $R_{z+1}$.
By Lemma~\ref{lem:vlog}, $E_u(M)\equiv1\bmod N^2$.
The unit factors can now be expanded to first order because the reduced
weights are integral. Complete blocks have zero reciprocal sum modulo $p$.
On the final block the numerator contributes $-H_{j-1}$, and the
denominator contributes $\sum_{0\le i<j,\,i\ne A}1/(i-A)$ modulo $p$.
Using $H_{p-1-k}\equiv H_k\bmod p$ gives \eqref{eq:vnonzero}.

We will use the two evaluations
\begin{equation}\label{eq:vxi}
 2\sum_{j=1}^A\frac{\xi_j}{j^2}\equiv-2\nu,\qquad
 2\sum_{j=A+1}^{p-1}\frac{\xi_j}{j^2}\equiv-4\nu\pmod p .
\end{equation}
For the first, write $D(i,j)=\sum_{1\le a<b\le A}a^{-i}b^{-j}$.
Summing $1/(j^2(b-j))=1/(bj^2)+(1/j+1/(b-j))/b^2$
gives $\sum_{j=1}^A H_{A-j}/j^2=D(2,1)+2D(1,2)$.
Subtract $H_A H_A^{(2)}=D(2,1)+D(1,2)+\nu$ and $D(1,2)$.
For the second reflect $j\mapsto p-j$. In the notation displaying the
cutoff, $\xi_{p-j}(A)\equiv\xi_j(B)-1/j$ for $1\le j\le B$.
Since $H_B^{(3)}\equiv\nu\bmod p$, the first evaluation applies again.

\subsection{Cancellation and reflection}
\begin{proof}[Proof of Theorem~\ref{th:fourV}]
Abbreviate $\mathcal R=\sum R_z$, $\mathcal L=\sum L_z$,
$\mathcal T=\sum T_z=V_M$ and $\mathcal D=\sum_{z<M}D_z=dV_{M-1}$.
The terms in \eqref{eq:vnonzero} without $\xi_j$ sum to
\[
 \sum_{z=0}^M F(z)(R_z-L_z)+
 \sum_{z=0}^{M-1} Q(z)(L_z-R_{z+1}),\qquad
 Q(z)=F(z)+\sum_{j=1}^A (pz+j)^{-2}.
\]
Indeed the left partial sum is $Q(z)-F(z)$ and the right one is
$F(z+1)-Q(z)$, with $L_M=R_0=0$.
Put $K=J-2\nu$. Equation~\eqref{eq:vFG} gives
$Q(z)=a_0+pK y+p^2 y Q_1(y)$ for $Q_1\in\Zp\langle y\rangle$,
by expanding at $z=-t'$. The contribution of $a_0$ cancels
\eqref{eq:vzero} at quadratic order. The remainders involving $F_1,Q_1$
vanish modulo $pN=p^2M$ by integrality of the two weighted differences
proved above.

After division by the last factor $N$, use
\begin{align*}
 \sum (z^3+w^3)T_z/M^3&=(3\mathcal R+3\mathcal L-\mathcal T)/2,\\
 \sum z(R_z-L_z)/M&=(3\mathcal R+\mathcal L-\mathcal T)/2,\\
 \sum_{z<M} y(L_z-R_{z+1})/M
 &=-2\mathcal R+(\mathcal D+\mathcal R-\mathcal L)/2.
\end{align*}
The first two identities follow by $z+w=M$. For the last one subtract
the two expressions in \eqref{eq:vlinks} to get
$2yD_z/M=D_z+R_{z+1}-L_z$. Combining
\eqref{eq:vzero}--\eqref{eq:vxi}, we therefore obtain
\begin{align*}
 \frac{V_N-V_M}{N^3}
 &\equiv \frac{b_1}2(3\mathcal R+3\mathcal L-\mathcal T)
 +\frac J2(3\mathcal R+\mathcal L-\mathcal T)\\
 &\quad+\frac K2(\mathcal D-3\mathcal R-\mathcal L)
 -2\nu\mathcal L-4\nu\mathcal R\\
 &\equiv \alpha\mathcal T+\beta\mathcal D\pmod p .
\end{align*}
Both separate weights cancel since $3b_1\equiv2\nu$ and $K=J-2\nu$.

Modulo $p$, $V_{pl}\equiv V_l$ follows from the formula just proved.
Also $V_{pl-1}\equiv V_{l-1}$ for $l\ge1$. Only $k=pz+A$ survives in the
latter convolution, since its digit and its complement must be at most
$A$ and $B$. The final factors reduce to
$d^A\binom{A}{A}^2$ and $d^B\binom{B}{B}^2$, and their product is $1$
modulo $p$. The remaining factors give $Y_{t'}(z)Y_{u'}(l-1-z)$
by Lemma~\ref{lem:vlog}. Iteration proves \eqref{eq:vmain}.

For the shifted formula set $c=d^2$, $U_n=c^{-n}V_{n-1}$ for $n\ge1$
and $L(i)=V_{p^i-1}$. Then $L(i)\equiv1\bmod p$ and
\[
 V_{p^i-k}/(cL(i))\longrightarrow U_k\qquad (k\ge1).
\]
In fact the reflection argument of Section~\ref{sec:torres} uses only
\eqref{eq:vrec}, $f(-1-x)=-f(x)$ and integrality. For clarity, the
reversed sequence $w_j=c^j V_{p^i-1-j}/L(i)$ has $w_0=1$, and
$(p^i-j)^3 w_j=f(p^i-j)w_{j-1}-c(p^i-j+1)^3w_{j-2}$.
The second term tends to zero at $j=1$ and the limiting recurrence
gives $w_j\to V_j$ by induction. For any subsequential limit $\lambda$
of $L(i-1)/L(i)$, apply \eqref{eq:vmain} with multiplier $p^{i-r}-m$
and divide by $cL(i)$ to find $U_N\equiv\lambda U_M\bmod p^{3r}$.
Taking $m=1$ and letting $r\to\infty$ forces the full sequence
$L(r)/L(r-1)\to\lambda$, since $c^{p^r-p^{r-1}}\to1$.
Hence $\lambda^2=1$ and $\lambda\equiv1\bmod p$ implies $\lambda=1$.

Finally use multiplier $p^i-m$ in \eqref{eq:vmain} and divide by $cL(i)$.
For sufficiently large $i$ the valuation of the new index is $s$.
As $L(i+j)/L(i)\to1$ for every fixed $j$, the limit gives
$U_N-U_M\equiv-N^3(\alpha U_m+\beta d U_{m+1})\bmod p^{3s+1}$.
Multiplying by $c^N$ and using $c^{N-m}\equiv1\bmod p$ proves
\eqref{eq:vshift}. This also proves Theorem~\ref{intro:convolution}.
\end{proof}

\subsection{Bernoulli form and the first two multipliers}
Define the Bernoulli polynomials by $ze^{xz}/(e^z-1)=
\sum_{n\ge0}B_n(x)z^n/n!$, and write $B_n=B_n(0)$.
For $l=p-3$ their coefficients are $p$-integral by the defining recursion.
Since $A+1\equiv1-t\bmod p$, their difference and reflection laws give
\[
 \nu\equiv\frac{B_l(1-t)-B_l}{l}\equiv
 \frac13\left(1-\frac{e^3}{\varphi(e)}
          \prod_{\text{prime }q\mid e}(1-q^{-3})\right)B_l\pmod p,
\]
where $\varphi$ is Euler's totient. Indeed summing the generating function
over all residues of denominator $e$ gives $e^{1-l}B_l$ at degree $l$.
Inclusion and exclusion on the numerator leaves the factor
$\prod_{q\mid e}(1-q^{l-1})$. The remaining values coincide by evenness
under reflection. Thus $\nu$ is respectively $-2,-4,-9,-30$ times
$B_l$. The half-interval identity in the proof of \eqref{eq:tor1} gives
$J\equiv-H_{(p-1)/2}^{(3)}/3\equiv2B_l/3\bmod p$.

For $r=1$ and $m=1,2$ the following columns multiply $p^3B_{p-3}$
modulo $p^4$ in the two differences of Theorem~\ref{th:fourV}.
They follow by substitution of $V_2=(3(2d+b_0)b_0-d^2)/8$.
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{unshifted}}&\multicolumn{2}{c}{\text{shifted}}\\
 e&m=1&m=2&m=1&m=2\\\midrule
 2&40&2624&-3/2&-124\\
 3&132&16416&-92/27&-1504/3\\
 4&704&233984&-17/2&-3196\\
 6&16120&41544000&-1705/54&-264940/3
\end{array}
\]
This covers \cite[Conjectures~4.1 and 4.2]{SunB}.
See also \cite{MaoV} for earlier work on these congruences.
We make no priority claim for individual entries of this table.

\section{Weighted congruences for six Ap\'ery-like sequences}\label{sec:aims}

\begin{theorem}\label{ai:main}
The congruences in \cite[Conjectures~6.2--6.4 and 6.6--6.22]{SunAIMS}
hold on their stated domains and at their stated precisions.
\end{theorem}

The proof occupies this section. The two other items in that list,
6.1 and 6.5, are proved in Theorem~\ref{sun22:weights} below.
The numbering matters. In particular, the second split case of
\cite[Conjecture~3.13]{SunC} and the split case of
\cite[Conjecture~3.10]{SunC} differ from the journal statements.
We use the journal versions throughout and discuss the preprint separately.

The common calculation uses two Taylor coefficients of a quotient under
Frobenius. In the supersingular case this quotient must first be computed
in a Laurent series ring. The principal part of the lifted coordinate
changes the sign of the term proportional to $p$.

\subsection{Removing the weight}

Write $C_k=\binom{2k}k$, $f_k=\sum_j\binom kj^3$,
$a_k=\sum_j\binom kj f_j$ and $Q_k=\sum_j\binom kj(-8)^{k-j}f_j$.
For $i=0,4,36$ take $U_k=a_k,f_k,Q_k$, respectively. Put
\[
 L_i(v)=\sum_{k\ge0}C_kU_kv^k,\qquad
 B_i(m)=\sum_{k=0}^{p-1}\frac{C_kU_k}{m^k(2k-1)}.
\]
A further subscript $p$ on a series means truncation to $k<p$ in its
own argument. The quotient $C_k/(2k-1)$ equals $-1$ for $k=0$ and
$2C_{k-1}/k$ for $k>0$. We cancel before reduction. Throughout this
section, congruences are modulo $p^2$ unless otherwise specified.
Equalities between reduced sums have the same meaning.
The three parameter triples in the recurrence
\[
 n^2U_n=(an(n-1)+b)U_{n-1}-c(n-1)^2U_{n-2}
\]
are $(10,3,9),(7,2,-8),(-17,-6,72)$, respectively
\cite{aiZagier,Beukers,Straub}. Here $U_0=1$, $U_{-1}=0$.
For $v=1/m$ and $\theta=v\,d/dv$ we have
\[
 B_i(m)\equiv (b_0+b_1\theta+b_2\theta^2)L_{i,p}(v),\qquad
 \begin{cases}
 b_0=-1+16bv-32cv^2,\\
 b_1=-2+16av-96cv^2,\\
 b_2=-4+16av-64cv^2 .
 \end{cases}                                                     \tag{N6.1}\label{tag:N6.1}
\]
Indeed, $g_n=C_nU_n$ satisfies
\[
 n^3g_n=2(2n-1)(an(n-1)+b)g_{n-1}
       -4c(2n-3)(2n-1)(n-1)g_{n-2}.
\]
Multiply by $8v^n/(2n-1)$ and use
$8n^3/(2n-1)=4n^2+2n+1+1/(2n-1)$.
The extra terms after shifting are $8p^3 g_p v^p/(2p-1)$ and
$-32c(2p-1)p g_{p-1}v^{p+1}$. Both vanish since $p\mid C_{p-1}$.
We shall also use the differential operator given by this recurrence,
\[
 \mathcal D_{a,b,c}=\theta^3-2v(2\theta+1)(a\theta(\theta+1)+b)
             +4cv^2(2\theta+1)(2\theta+3)(\theta+1).
\]
Its unique normalized power series solution is $L_i$.

\subsection{The maps from level six}

Put $q=\exp(2\pi\mathrm i\tau)$, $\eta_n=\eta(n\tau)$ and use the
Zagier C parameter $x=h_6/(1+9h_6)=(\eta_6^2\eta_1/(\eta_2^2\eta_3))^4$
of \cite[\S8.7]{Beukers}. Set $A(x)=\sum a_n x^n$ and
\[
 P=x(1-x)(1-9x),\qquad v_i=P/R_i^2,\qquad
 (R_0,R_4,R_{36})=(1-9x^2,1-2x+9x^2,1-18x+9x^2).
\]
For $d=2,3,4,6$ put $N_d=64,108,256,1728$ in this order and write
\[
 F_d(t)={}_2F_1(1/d,1-1/d;1;t),\qquad
 H_d(z)={}_3F_2(1/2,1/d,1-1/d;1,1;z).
\]
We omit the signature $d$ when fixed. For $d=3,4$ define
\[
 \begin{aligned}
 M_3&=(1+3x)^2,& t_3&=27x(1-x)^2/(1+3x)^3,\\
 M_4&=1+18x-27x^2,& t_4&=64x/M_4^2,\\
 z&=4t_d(1-t_d),& D&=R_i/M_d .
 \end{aligned}
\]
Then
\[
 q\,dx/dq=P A^2,\qquad H(z)=F(t_d)^2=M_d A^2,\qquad L_i(v_i)=D H(z).      \tag{N6.2}\label{tag:N6.2}
\]
The Wronskian of the Zagier C equation, with $x=q+O(q^2)$, gives
the first identity. The quadratic transformation of Gauss and Clausen's
identity give $H(4t(1-t))=F(t)^2$ at the cusp
\cite[\S\S15.8, 16.12]{doDLMF}. Direct substitution gives
$P t_d'=M_d t_d(1-t_d)$. The Gauss equation shows that
$F(t_d)/\sqrt{M_d}$ satisfies $(PA')'+(9x-3)A=0$ and has constant
term one. The differential equations
$q\,dt_d/dq=t_d(1-t_d)F(t_d)^2$ and the leading coefficients give
$t_3=27h_3/(1+27h_3)$ and $t_4=64h_2/(1+64h_2)$, where
$h_3=(\eta_3/\eta_1)^{12}$ and $h_2=(\eta_2/\eta_1)^{24}$
\cite[\S\S8--9]{Beukers}.

For the last identity in \eqref{tag:N6.2}, substitute $v=P/R_0^2$,
$L=R_0 A^2$ in $\mathcal D_{10,3,9}$ and eliminate
$A''=((3-9x)A-P'A')/P$. The coefficients of $A^2,AA',(A')^2$
all vanish. For the other two rows use the binomial transform with
parameter $\gamma=-1,-9$. It sends $a_k$ to $f_k,Q_k$, respectively,
and transforms the series with the central binomial factor into
\[
 (1-4\gamma v)^{-1/2}L_0\bigl(v/(1-4\gamma v)\bigr).
\]
This follows by summing $C_n\binom nk(\gamma v)^{n-k}$ over $n\ge k$.
Since $R_i^2=R_0^2-iP$, this gives \eqref{tag:N6.2}.

Let $\varphi$ denote $q\mapsto q^p$. In the respective parameters we have
\[
 \frac{L_i}{L_i^\varphi}\equiv L_{i,p},\qquad
 \frac{H}{H^\varphi}\equiv H_p,\qquad
 \frac{A}{A^\varphi}\equiv A_p,\qquad
 \frac{F}{F^\varphi}\equiv F_p .                                  \tag{N6.3}\label{tag:N6.3}
\]
For $H$ we use \cite[Theorem~1.13, Corollary~6.2 and \S9]{Beukers},
and for $A,F_3$ we use \cite[Remark~1.3, Theorem~1.4 and \S8]{Beukers}.
Scaling the variable to leading coefficient one commutes with
truncation upon undoing the scaling. For $F_4$, take the square root
with constant term one in the congruence for $H_4$, using the polynomial
identity proved with \eqref{tag:N6.8} below.

Here is the degree argument for the first quotient, where the relative
order of vanishing is $1/2$. On $X_0(6)$ the Atkin--Lehner group acts by
the three double transpositions of the cusps $0,1,1/9,\infty$
\cite[\S8.7]{Beukers}, \cite[Tables~1--4]{aiMaier}.
The corresponding maps on $x$ are
\[
 x\longmapsto\frac1{9x},\qquad
 x\longmapsto\frac{1/9-x}{1-x},\qquad x\longmapsto\frac{1-x}{1-9x}.
\]
They fix $v_i$, which has degree four and hence generates the function
field of the quotient. For any of these maps $m$, the weight-two
transform of $R_iA^2$ divided by itself equals
$m'R_i(m)P/(P(m)R_i)=\pm1$. The differential $R_i\,dx/P$ has simple
poles at the cusps, so the modular form is nonzero there. Its only
zeros are the simple roots of $R_i$, at which $v_i$ has double poles.
Consequently the Hecke polynomial construction
\cite[Proposition~5.1(i)--(iii) and proof of Theorem~1.13]{Beukers}
gives
\[
 T_{p,p+1}\,L_i/L_i^\varphi+T_{p,p}\equiv0,\qquad T_{p,p+1}=1+pE,
\]
where the degrees in $v_i$ are at most $\lfloor(p+1)/2\rfloor$ and
$\lfloor p/2\rfloor$, respectively. Multiplication by $1-pE$ bounds
the degree of the quotient by $p$. Its coefficient at $v_i^p$ is
$g_p-g_1\equiv0$ by \cite[Theorem~1.1]{Straub} for Zagier C, A and F
(with the alternating sign for F) and $C_p\equiv2$.
This proves the asserted two-digit truncation.

\subsection{Frobenius in a local coordinate}\label{ai:local}

On the ordinary locus use the quotient by the connected subgroup of
order $p$, transporting all prime-to-$p$ level structures. This formal
map $\varphi$ reduces to Frobenius and acts by $q\mapsto q^p$ on the
Tate curve \cite{aiBG,aiKM}. A prime-to-$p$ isogeny identifies the
connected subgroups, so this operation commutes with the level maps
and Fricke involutions used here. We may check identities modulo $p^m$
at a cusp on the relevant component and use them at the generic point
of its special fibre. Indeed, in characteristic $p$ the expansion map
is injective on the function field of the integral curve. Flatness then
allows division by $p$ and induction. We may pass first to an auxiliary
fine level prime to $p$. For maps between Tate parameters differing by
a fixed power of $q$ the substitution by $q^p$ still commutes with the
change of parameter.

In the geometric arguments assume $p>23$. We treat the smaller primes
by direct computation below. Work over a finite unramified extension
with arithmetic Frobenius $\sigma$. At a chosen centre let $u$ be a
local coordinate and $U$ the image coordinate, centred at the conjugate
point, so $U\equiv u^p\bmod p$. We choose $u$ on a level curve where an
involution commuting with $\varphi$ carries $u$ to $-u$. Consequently
$U(-u)=-U(u)$ at every precision. Auxiliary level coordinates can be
adjoined on an \'etale branch. Only the curve carrying $u$ is needed
for this parity assertion.

Put $J=(du/dx)P/M_d$, so that $q\,du/dq=JH$ by \eqref{tag:N6.2}.
Cross multiplication in \eqref{tag:N6.3} and the chain rule give
\[
 L_{i,p}(v_i)=\frac{D\,H_p(z)}{D^\sigma(U)},\qquad
 \frac{U'}p\equiv\frac{J^\sigma(U)}{J\,H_p(z)}\pmod{p^2}.              \tag{N6.4}\label{tag:N6.4}
\]
In the second formula we differentiate before reducing, using
$q\,d(q^p)/dq=pq^p$. The quotient $U'/p$ exists at the generic point,
because the derivative of the reduction is zero. The equations are
valid there as identities of meromorphic functions by the expansion
argument above.

The following pole estimate is needed at a supersingular centre.
There is at most a simple pole in $U$ modulo $p^2$. Indeed,
$F_3(t_3)=(1+3x)A(x)$ and \eqref{tag:N6.3} give
\[
 1+3x^\varphi\equiv(1+3x) A_p(x)/F_{3,p}(t_3).
\]
Modulo $p$ the denominator is the Legendre polynomial
$P_{\lfloor p/3\rfloor}(1-2t_3)$. Its roots are simple by the Gauss
equation, since its degree is less than $p$ and neither endpoint is a
root. The derivative of $t_3$ is a unit at the centres in question.
Subtract $1+3x^p$ from the quotient before dividing its numerator by
$p$. The remaining denominator modulo $p$ has at worst a simple zero.
An \'etale change of coordinate preserves this bound by first-order
Taylor expansion. This argument inverts a series of nonzero reduction
in the Laurent series ring and lifts the inverse modulo $p^2$. It
requires no evaluation of the canonical quotient on a supersingular
curve.

Write $E=JH_p/J^\sigma(U)$. By \eqref{tag:N6.4} it is even modulo $p^2$.
Its reduction has order zero or two, as will be verified at the
individual centres. Set $\delta=1$ in the former case and $\delta=-1$
in the latter. Then
\[
 U E=\delta p u\pmod{p^2,\ u^3} .                                  \tag{N6.5}\label{tag:N6.5}
\]
Here and below, retaining degrees below three includes all negative
degrees. If $\bar E$ has nonzero constant $e_0$, the equality
$U'=p/E$ excludes a pole in $U$ and gives $[u]U=p/e_0$. If
$\bar E=e_2u^2+O(u^4)$, then $[u^{-1}]U=-p/e_2$. In the latter case
$E$ is regular modulo $p^2$, as the double zero in $\bar H_p$ absorbs
the possible pole from $1/J^\sigma(U)$. All coefficients of $U$ of
degree below $p$ are divisible by $p$. Parity eliminates the constant
and quadratic terms of $UE$, proving \eqref{tag:N6.5}.

With $[u^j]$ indicated by a subscript $j$, write
$H_p=EJ^\sigma(U)/J$ in \eqref{tag:N6.4} and expand to first order in $U$. We obtain
\[
 \begin{aligned}
 [u](J H_p)&=\delta p\,\sigma(J_1),\\
 L_{i,p}(v_i)&=\frac{D}{\sigma(D_0)}
 \left(H_p(z)-\delta p\,u\,\frac{\sigma(J_0D_1/D_0)}{J}\right)
 \pmod {p^2,\ u^3}.                                                \end{aligned}\tag{N6.6}\label{tag:N6.6}
\]
Indeed, $U^n$ for $n\ge2$ starts in degree at least $p-1$ modulo $p^2$,
even in the presence of the simple pole. Formula \eqref{tag:N6.6} will also
apply to other series $L$ once we have the same two quotients and
the pole bound, with $q\,du/dq=JH$ up to a rational unit constant.

\subsection{Six choices of local coordinates}

Write $m=\lambda-i$, so $v_i(X)=1/m$ at the centre $x=X$.
In the row $\lambda=36$ let $Y=1+2\sqrt2/3$.
\[
\begin{array}{c|c|c|c|c|c}
\lambda & i & d &X &u &z_0\\ \hline
0&4,36&3&1/3&t_3-1/2&1\\
54&0,4,36&3&(7-4\sqrt3)/3&t_3-1/2&1\\
100&0,4&4&(5-2\sqrt6)/9&t_4-1/2&1\\
36&0,4&3&1-2\sqrt2/3&(x-X)/(x-Y)&1/2\\
20&4&4&(5-2\sqrt5+\mathrm i(-4+2\sqrt5))/9&(w-5\sqrt5)/(w+5\sqrt5)&-1/4\\
-12&0&4&-1+2\sqrt3/3&(w-\sqrt3/9)/(w+\sqrt3/9)&-1/48
\end{array}
\]
In the first three rows the level-three or level-two Fricke involution
sends $t_d$ to $1-t_d$. In the fourth the level-six Fricke involution
is $x\mapsto(1/9-x)/(1-x)$, with fixed points $X,Y$.
In the last two rows identify $j=64(1+3t_4)^3/(t_4(1-t_4)^2)$
with the following expressions \cite[Tables~2--4]{aiMaier}.
\[
\begin{array}{c|c|c|c}
 \lambda&w&j&w\text{ after Fricke}\\\hline
 20&125(\eta_5/\eta_1)^6&(w^2+10w+5)^3/w&125/w\\
 -12&(\eta_9/\eta_1)^3&(1+27h)(1+243h)^3/h&1/(27w)
\end{array}
\]
In the last row $h=w+9w^2+27w^3=h_3$. The choice of $w$ in the
first row matters. Replacing it by $(\eta_1/\eta_5)^6$ gives $j(5\tau)$
in the displayed expression. The polynomial for $h$ follows also
from its sole pole of order three at the zero cusp and the first
three coefficients at infinity. The formula for $j$ at level five
follows by comparing $q^{-1}$ through $q^5$ with pole orders one and
five at the two cusps. Fricke acts as displayed by the inversion
formula for $\eta$.

The last two central $j$-values are $632000+282880\sqrt5$ and
$76771008+44330496\sqrt3$. The norms of $j(j-1728)$ have prime
factors in $\{2,5,11,19\}$ and $\{2,3,7,11,23\}$, respectively. Outside
these primes the maps to the $j$-line are \'etale here
\cite{aiKM}. Substitution in the other rows shows that
$P,M_d,R_i,1+3x$ and the first nonzero coefficients of $v_i-v_i(X)$
and $z-z_0$ are units for $p>23$. In the first three rows
$z-z_0=-4u^2$, and in the remaining rows its order is one.

Denote the values of $H_p,\theta_zH_p,\theta_z^2 H_p$ at $z_0$ by
$S,K,T$, respectively. Put $\chi_b=(b/p)$, $s=\chi_{-1}$ and
$e=\chi_{-3}=(p/3)$. For $\lambda=54,100,36,20,-12$ take $r=\chi_b$
with $b=3,6,2,5,3$ in this order. If $z_0\ne1$, put
$a_*=6,20/3,28/3$ in row order. Direct expansion gives
\[
 \frac{J_1}{J_0}=\frac{z_1}{a_* z_0},\qquad
 \frac{\sigma(J_1)}{J_0}=\frac{r z_1}{a_* z_0},\qquad
 K=\frac{\delta rp-S}{a_*}.                                      \tag{N6.7}\label{tag:N6.7}
\]
The last equality follows from the first line of \eqref{tag:N6.6}.

To determine $\delta$, put $n=\lfloor p/d\rfloor$ and $n'=p-1-n$.
Interpolate $\sum_{k<p}\binom bk\binom{-1-b}k t^k$ as a polynomial
in $b$ at $n$ and $n-p$. At $b=n-p/d$, which is one of the two
binomial parameters, this gives
\[
 F_p(t)\equiv (1-1/d)P_n(1-2t)+(1/d)P_{n'}(1-2t)\pmod{p^2}.
                                                                    \tag{N6.8}\label{tag:N6.8}
\]
The remainder contains both differences and is divisible by $p^2$,
as $k!$ is a unit. The same interpolation applied to the difference
between $H_p(4t(1-t))$ and $F_p(t)^2$, using Clausen's identity at
both integers where the series terminate, proves
$H_p(4t(1-t))\equiv F_p(t)^2$. This argument works for all four
signatures. Modulo $p$, $F_p$ is $P_n(1-2t)$, with simple roots.
Thus at $z_0=1$ the order is two exactly for odd $n$.

For the remaining rows we recall the Hasse invariant test
\cite[\S3]{CDLNS}. The cubic in signature three is treated explicitly
below. In signature four the coefficient of $X^{p-1}$ in
$\{X(X^2+X+(1-t)/4)\}^{(p-1)/2}$ equals
$\sum_j\binom{h_0}{2j}C_j((1-t)/4)^j$ with $h_0=(p-1)/2$.
Duplication identifies this with $F_{4,p}(1-t)$ modulo $p$,
which differs from $F_{4,p}(t)$ by the sign from Legendre parity.
The Fricke fixed points of levels six, five and nine used here have
complex multiplication by orders in $\mathbb Q(\sqrt{-6})$,
$\mathbb Q(\sqrt{-5})$ and $\mathbb Q(\mathrm i)$.
Indeed, they are the images of $\sqrt{-6}/6,\sqrt{-5}/5$ and
$\mathrm i/3$, as follows by inversion and the positive real
$\eta$-products on the imaginary axis (with $0<x<1/9$ at level six).
By Deuring's criterion \cite[Chapter~13, Theorem~12]{doLang},
inert primes give $S=0\bmod p^2$ and order two modulo $p$ in $u$.
At split primes $S$ is a unit. This identifies the signs in \eqref{tag:N6.7}.

\subsection{At the centre \texorpdfstring{$z=1$}{z=1}}

Write $h_0=(p-1)/2$, $q_b=(b^{p-1}-1)/p$ and
$H_j^{(1)}=\sum_{i=1}^j1/i$. In the normalization of
\cite[\S6]{SunAIMS} put
\[
\begin{aligned}
 R_1(p)&=(1+2p-pq_2)\binom{h_0}{\lfloor p/4\rfloor}^2,\\
 R_3(p)&=(1+2p+4p q_2/3-3p q_3/2)\binom{h_0}{\lfloor p/6\rfloor}^2,\\
 R_2(p)&=(5-4s)\left(1+(4+2s)p-4p q_2-pH_{\lfloor p/8\rfloor}^{(1)}/2\right)
 \binom{h_0}{\lfloor p/8\rfloor}^2 .
\end{aligned}
\]
With $c=(d-1)/d^2$ we have
\[
 S=\begin{cases}
 4x^2-2p & n\text{ even},\ p=x^2+(6-d)y^2,\\
 0 & n\text{ odd},
 \end{cases}\qquad
 K=\begin{cases}
 -cS &n\text{ even},\\
 -R_1(p)/4 & n\text{ odd},\ d=2,\\
 -4R_3(p)/9& n\text{ odd},\ d=3,\\
 -R_2(p)/16& n\text{ odd},\ d=4 .
 \end{cases}                                                     \tag{N6.9}\label{tag:N6.9}
\]
Here $d=2,3,4$. The split evaluations of $S$ are the classical
supercongruences for bases $64,108,256$. For the last two see
\cite[\S1 and references there]{aiSun}. For the first, $n=n'=h_0$
and \eqref{tag:N6.8} gives $S=\binom{h_0}{h_0/2}^2/4^{h_0}$ in the split
case. The evaluation of Chowla, Dwork and Evans \cite{aiCDE} gives
$\binom{h_0}{h_0/2}\equiv(1+pq_2/2)(2x-p/(2x))$ when $x\equiv1\bmod4$,
which gives the claimed $S$ after squaring.
For $y=1-2t$ we have $z=1-y^2$. By \eqref{tag:N6.8} the polynomial $F_p$ has
parity $n$ in $y$ modulo $p^2$. It satisfies
$(1-y^2)F_p''-2yF_p'-cF_p\equiv0$ by the Gauss recurrence, whose
only boundary term contains $p^2$. Thus in even degree
$-K=[y^2]F_p^2=cS$. In odd degree $n=2m+1$, $-K$ is the square of
the linear coefficient in \eqref{tag:N6.8}.

Put $s_0=p-dn$, $\ell=h_0-m-1$ and abbreviate $H_j^{(1)}$ to $H_j$
in this calculation. The linear coefficient in $P_{2j+1}$ is
\[
 D_j=(-1)^j(2j+1)C_j/4^j
 \equiv (2j+1)\binom{h_0}j\{1-p(H_{h_0}-H_{h_0-j})/2\}.
\]
Using $\binom{h_0}\ell/\binom{h_0}m=(h_0-m)/(m+1)$ gives
\[
 D_\ell/D_m\equiv 1+p\left(-1/(n+1)-1/n+(H_{m+1}-H_{h_0-m})/2\right).
\]
Squaring $(1-1/d)D_m+D_\ell/d$ yields
\[
 -K\equiv\frac{s_0^2}{d^2}\binom{h_0}m^2
 \left(1+p\left(\frac{d-1}{d}H_{h_0-m}+\frac1d H_m-H_{h_0}\right)\right).
\]
For $d=2$ we have $H_{h_0-m}=H_m+4\bmod p$.
For $d=3$, $p=6m+5$, we get $H_{h_0-m}=H_n+3$ and
$H_m=H_{h_0}+H_n$ modulo $p$. For $d=4$ we have
$H_{h_0-m}=2H_n-H_m+H_{h_0}+8/s_0$. These follow by separating even
and odd indices in $H_n$ and replacing $2j-1$ by $-2(h_0-j+1)$.
We use $H_{h_0}=-2q_2$, $H_{\lfloor p/4\rfloor}=-3q_2$ and
$H_{\lfloor p/3\rfloor}=-3q_3/2\bmod p$
\cite{aiLehmer}.
When $d=4$ the constant in the harmonic correction is
$6/s_0=4+2s$ and $s_0^2=5-4s$. This proves \eqref{tag:N6.9}.

\subsection{Seven bases at level six with \texorpdfstring{$z_0=1$}{z0=1}}

For clarity, if $v_j=[u^j]v_i$ and $v_1\ne0$, the multipliers
of the coefficients of degrees zero through two of $L_{i,p}(v_i)$
in \eqref{tag:N6.1} are
\[
 b_0,\quad b_1v_0/v_1+b_2(v_0/v_1-2v_2v_0^2/v_1^3),\quad
 2b_2v_0^2/v_1^2.
\]
If $\lambda=0,36$, then $v_1=b_2=0$, and the multipliers are
$b_0,0,b_1v_0/v_2$. The corresponding three coefficients of $H_p$
are $S,z_1K/z_0,z_2K/z_0+z_1^2(T-K)/(2z_0^2)$.
Substituting \eqref{tag:N6.6} gives
\[
\begin{array}{c|c|c|l}
 \text{AIMS}&\lambda&B_i(m)&\text{residue modulo }p^2\\\hline
6.11&0&B_4(-4)&18K+3S\\
6.19&0&B_{36}(-36)&2K+S/3\\
6.11&54&B_4(50)&72K/25+3S/25-12\delta rp/125\\
6.15&54&B_0(54)&r(8K/3+S/9)-2\delta p/27\\
6.19&54&B_{36}(18)&8K+S/3-4\delta rp/3\\
6.12&100&B_4(96)&r(3K-S/24)-\delta p/6\\
6.16&100&B_0(100)&72K/25-S/25-18\delta rp/125
\end{array}                                                       \tag{N6.10}\label{tag:N6.10}
\]
For $\lambda=54$ we have $\delta=e$, $r=se$.
For $\lambda=100$ we have $\delta=\chi_{-2}$, $r=\delta e$.
For instance 6.15 gives $sB_0(54)=52y^2/9-(26+2s)p/27$ if
$p=x^2+3y^2$ and $sB_0(54)=32R_3/27+2sp/27$ otherwise.
The two answers in 6.12 are $-29e(4x^2-2p)/48-p/6$ and
$3eR_2/16+p/6$. Inserting \eqref{tag:N6.9} in the remaining rows of \eqref{tag:N6.10}
gives both bases of 6.11 and 6.19 and the single base of 6.16
\cite[pp.~2777--2778]{SunAIMS}.

\subsection{Regular centres at level six}

In the ordinary case one can eliminate $T$ by the Gauss equation.
After $z=4t(1-t)$ it reads
$(1-z)\theta_z^2F_p=z(\theta_z F_p/2+cF_p/4)$ modulo $p^2$.
Using $H_p=F_p^2$ and the invertibility of $S$ gives
\[
 T=\frac{K^2}{2S}+\frac{z_0}{1-z_0}\left(\frac K2+\frac{cS}2\right).
                                                                    \tag{N6.11}\label{tag:N6.11}
\]
In the inert case use $V=\sum_{k<p}[z^k]H(z)\,z_0^k/(2k-1)$.
The hypergeometric recurrence, summed as in \eqref{tag:N6.1}, gives
\[
 V=-4(1-z_0)T-(2-4z_0)K-(1-4z_0c)S.                              \tag{N6.12}\label{tag:N6.12}
\]
This identity applies to the printed truncations because the
recurrence is used before reduction, with a boundary divisible by $p^3$.

\smallskip\noindent\textit{Bases 32 and 36.}
For $\lambda=36$ the extraction gives
\[
 B_4(32)=3K/2-9T/2,\qquad B_0(36)=8r B_4(32)/9.
\]
In the split case $r=e$. Put $X_0=x^2$ if $p=x^2+6y^2$ and
$X_0=2x^2$ if $p=2x^2+3y^2$. Then $S=4X_0-2p$. Here are the
specialization details. At $\alpha=\sqrt{-6}/3$ the mirror parameter
is $1/216$ by \cite[\S9.3]{Beukers}. For $p=x^2+6y^2$ take
$(e_*,c_*,d_*)=(1,3y,x)$ and for $p=2x^2+3y^2$ take $(3,3x,3y)$.
Then $3|\alpha|^2=2$, $3\mid c_*$, $e_*\mid d_*$ and
$\pi=c_*\alpha+d_*$ has norm $e_*p$. Choose a sign making $\pi$
a $p$-adic unit. The level-three Fricke sign is $-1$, as follows
from $q\,dt_3/dq=t_3(1-t_3)H_3$ and $t_3\mapsto1-t_3$.
Thus \cite[Theorems~1.15--1.16]{Beukers} gives
$S=\pi^2$ or $-\pi^2/3$, respectively. Since
$\pi^2\equiv4d_*^2-2e_*p$ by divisibility of $\bar\pi^2$ by $p^2$,
these give $4x^2-2p$ and $2p-12y^2=8x^2-2p$.
Equation \eqref{tag:N6.6} also gives $L_{4,p}(1/32)=S$ and $L_{0,p}(1/36)=rS$.
Now \eqref{tag:N6.7} and \eqref{tag:N6.11} give $T=S/24+rp/18$, whence
$B_4(32)=-7X_0/4+7p/8$ and $eB_0(36)=-14X_0/9+7p/9$.
In the inert case $r=-e$, $K=ep/6$ and $V=-2T$. Hence
\[
 B_4(32)=9V/4+ep/4,\qquad B_0(36)=-2eV-2p/9.
\]
Here $V$ has numerator $C_k^2\binom{3k}k$ and base 216.
These are 6.14 and 6.18 of \cite{SunAIMS}.

\smallskip\noindent\textit{Base 16.}
For $\lambda=20$ put $w=\mathrm i\sqrt5$ in the following expression
for $B_4(16)$ obtained from \eqref{tag:N6.6},
\[
\begin{cases}
 r\bigl(-(9/2+3w)K-(7/8+3w/8)S-(20+10w)T\bigr)+(1/8+3w/40)p,
       &s=r,\\
 r\bigl(-(8+w/2)K+(-29+w)S/24-30T\bigr)+(1/8-3w/40)p,
       &s=-r .
\end{cases}
\]
In the first line \cite[Theorem~1.11]{SunYe} gives $S=4x^2-2p$
if $p=x^2+5y^2$ and $S=2p-2x^2$ if $2p=x^2+5y^2$.
Substitution of $K=3(rp-S)/20$ and $T=3S/400-3rp/80$ cancels $w$
and leaves $-7rS/20+p/5$. This is $-7x^2/5+9p/10$ or
$-7x^2/10+9p/10$, respectively. In the second line $K=-3rp/20$
and $S=0$. Again $w$ cancels, giving $-6sV-11p/8$ since
$V=-3K-5T$. Now $V$ uses $C_k^2\binom{4k}{2k}$ in base $-1024$.
This proves the journal version of 6.13.

\smallskip\noindent\textit{Base $-12$, split primes.}
For $\lambda=-12$ we have
$B_0(-12)=-37K/3-2S-196T/3-\delta rp/2$.
If $p\equiv1\bmod4$, then $K=3(rp-S)/28$ and
$T=(27S-69rp)/5488$, so $B_0(-12)=-S-rp$.
By \cite[Theorem~1.10]{SunYe}, $S=4x^2-2p$ if $p=x^2+9y^2$ and
$S=2p-2x^2$ if $2p=x^2+9y^2$. This gives $p-4x^2$ or $2x^2-p$.

\smallskip\noindent\textit{Base $-12$, inert primes.}
The assertion now requires only reduction modulo $p$.
Use the other root $X=(3-2\sqrt3)/9$ of $v_0=-1/12$ and signature
three. Put $n=(p-3)/4$, $h_0=2n+1$, $G=\binom{h_0}n$ and $t=1-t_3$.
The coefficient of $Z^{p-1}$ in $(Z^3+(Z+t/27)^2/4)^{h_0}$ equals
$F_{3,p}(t)$ modulo $p$. Indeed, the term with $j$ cubic factors is
$\binom{h_0}j4^{j-h_0}\binom{2h_0-2j}j(t/27)^j$, which reduces to
$C_j\binom{3j}j(t/27)^j$.
Translation of $Z$ preserves this coefficient modulo $p$ since the degree
is below $2p-1$ and $\binom{k}{p-1}=0\bmod p$ for $p\le k<2p-1$.
The translated cubic $Z^3+AZ+B$ has
\[
 A=t/54-1/48,\qquad B=1/864-t/648+t^2/2916.
\]
At $x=X$ one has $B=0$ and $A=(3+2\sqrt3)/144$.
By parity no term without $B$ contributes. For a single $B$ choose
$n-1$ linear and $n+1$ cubic terms. Thus the derivative of the
coefficient with respect to $x$ is $nG A^{n-1}B'(X)$.
Replacing $t$ by $1-t$ affects only the Legendre sign.
By \eqref{tag:N6.4} modulo $p$ and \eqref{tag:N6.1} only the second derivative of the
square contributes. Taking $D=R_0/M_3$ yields
\[
 B_0(-12)\equiv
 2b_2(v_0/v_0')^2\frac{D(X)}{\sigma D(X)}
 \left(nG A^{n-1}B'(X)\right)^2
 \equiv -3(2/p)\,3^nG^2\pmod p.                                   \tag{N6.13}\label{tag:N6.13}
\]
For the second equality we used $b_2=-64/3$ and
\[
 B'(X)=-7/192-\sqrt3/48,\quad D(X)=(1+\sqrt3)/2,\quad
 2b_2(v_0/v_0')^2 n^2(B'/A)^2\equiv-(2+\sqrt3)/48 .
\]
Indeed $A^2=3(2+\sqrt3)^2/144^2$ and
$(2+\sqrt3)^{h_0}\equiv\chi_2\,\sigma D(X)/D(X)\bmod p$.

To change the binomial coefficient let $m=\lfloor p/12\rfloor$,
$\ell=\lfloor p/3\rfloor$, $a=\lfloor p/6\rfloor=2m+1$ and
$E=\binom{\ell}m$. Wilson's theorem gives $h_0!^2=1\bmod p$, hence
$E^2/G^2=(n!\ell!/m!)^2$. Factoring the even and odd products and
separating the three residue classes modulo three gives
\[
 \frac{(2j)!(h_0-j)!}{j!h_0!}=(-4)^j\ (j=m,a),\qquad
 \frac{(-1)^m(3m)!(\ell-m)!}{m!(\ell+m)!}=27^m\pmod p.
\]
In the second formula the nonmultiples of three are written as $p-3i$
and $2p-3i$, with $i$ in the last $m$ indices up to $\ell$ and
$p-1-\ell$, and the second product is reflected. Multiply the three
identities. After division by $(-1)^mE^2/G^2$ the factors on the left are
\[
 \frac{(5m+3)(3m+2)}{(2m+1)(3m+1)},\qquad
 \frac{(5m+5)(5m+4)(4m+4)(3m+3)}{(2m+1)(4m+3)(3m+2)(3m+1)},
\]
for $p=12m+7$ and $12m+11$, respectively. They reduce to $1/6$ and
$-1/36$ by putting $m=-7/12,-11/12$. The right side of the product
is $(-4)^{3m+1}27^m$. Thus $E^2/G^2=(-3)^n$ or $12^n$, respectively,
using $2^{h_0}=\chi_2$. By \eqref{tag:N6.13}, $B_0(-12)$ is $3E^2$ in class
seven and $-6E^2$ in class eleven modulo twelve. This completes 6.17.

\subsection{A polynomial quotient at level eight}

Let $\mathcal S_n=\sum_{j\le n/2}\binom n{2j}4^{n-2j}C_j^2$ and use
$\mathcal L,\mathcal B$ for $L,B$ with $U_n=\mathcal S_n$.
The triple in \eqref{tag:N6.1} is $(12,4,32)$ \cite[\S8.9]{Beukers}.
Write $\lambda$ now for the modular lambda function and take
$y=\sqrt{\lambda(4\tau)}=4q+O(q^3)$,
$t=y^2$, $R=1+2y-y^2$ and $P_8=y(1-y^2)$. Set
\[
 v=\frac{P_8}{4R^2},\qquad \rho=\frac{16v}{1-16v}=\frac{4y(1-y^2)}{(1+y^2)^2}.
\]
Then
\[
 q\,dy/dq=P_8 F_2(t)^2,\qquad
 \mathcal L(v)=\sqrt{1+\rho}\,H_4(\rho^2)
              =R\,H_2(4t(1-t))=R\, F_2(t)^2.                     \tag{N6.14}\label{tag:N6.14}
\]
The first identity is the Legendre Wronskian
\cite[\S8.1]{Beukers}. For the second, the binomial transform
defining $\mathcal S_n$ gives the factor $\sqrt{1+\rho}$ and uses
$C_{2j}C_j^2=\binom{4j}{2j}C_j^2$.
For the change of signature put $t_4=4t/(1+t)^2$. Then
$4t_4(1-t_4)=\rho^2$ and $F_4(t_4)=\sqrt{1+t}\,F_2(t)$ by substitution
in the Gauss equation and comparison of constants. The cusp choice
is $\sqrt{1+\rho}=R/(1+y^2)$.

We show that $\Psi=\mathcal L(v)/\mathcal L(v^\varphi)
\equiv\mathcal L_p(v)$. Write $Y=y^\varphi$. The parameter
$t=\lambda(4\tau)$ is the one in \cite[\S8.1]{Beukers}, scaled and
with $q$ replaced by $q^2$. The weight-one congruence gives
\[
 \Psi\equiv \frac{R(y)}{R(Y)}F_{2,p}(y^2)^2.
\]
For later use let $b_j=C_j^2/16^j$ and $h=(p-1)/2$. Then
\[
 Y=y^p\left(1+\frac{p\,B(t)}{2F_{2,p}(t)}\right),\quad
 B(t)=\sum_{j=0}^h b_j\{4(H_{2j}^{(1)}-H_j^{(1)})-4q_2\}t^j.
\]
Indeed, separating multiples of $p$ in the factorials gives for $j\le h$
\[
 b_{pn+j}\equiv b_n b_j\{1+pn[4(H_{2j}^{(1)}-H_j^{(1)})-4q_2]\}.
\]
Here $C_{pn}\equiv C_n$ by the same separation and the vanishing
of the sum of the inverse nonzero residues. For $j>h$ a carry gives
$b_{pn+j}=0\bmod p^2$. Thus
$F_2(t)\equiv F_{2,p}(t)F_2(t^p)+p B(t)(\theta F_2)(t^p)$.
Compare with $F_{2,p}(t)F_2(Y^2)$ and cancel the nonzero series
$(\theta F_2)(t^p)$ modulo $p$. This proves the formula for $Y$,
and in particular gives
\begin{equation}\label{ai:legendre}
 t^\varphi\equiv t^p\{1+p B(t)/F_{2,p}(t)\}.
\end{equation}

Since $\deg B\le h$ and $\deg F_{2,p}=h$ modulo $p^2$, $\Psi$ is
regular at infinity. On expanding $1/R(Y)$ the denominator from $B/F_{2,p}$
cancels against the squared numerator. The remaining denominator divides
$R(y)^{2p}$ since $R(y^p)\equiv R(y)^p\bmod p$.
The numerator $R(y)$ leaves a pole of order at most $2p-1$ at each root.

The maps
\[
 m_1(y)=-1/y,\qquad m_2(y)=(1-y)/(1+y)
\]
generate a group of order four fixing $v$. The canonical map commutes
with both. Indeed $y$ is a coordinate on $X_0(8)$, since
$y^2=\lambda(4\tau)$ has degree two there and
$\lambda(2\tau)=4y/(1+y)^2$ by Landen's transformation, expressing
$y$ rationally in the two functions \cite[\S\S20.7, 23.18]{doDLMF}.
Fricke at level eight acts by $m_2$ from $\lambda(-1/z)=1-\lambda(z)$
and the choice of sign on the imaginary axis. The Legendre substitution
$t\mapsto1/t$ permutes the two-torsion and commutes with the canonical
quotient. Squaring gives commutation with $m_1$ up to sign, and reduction
$Y\equiv y^p$ fixes the sign. These identities hold at all precisions,
so they can be differentiated before dividing by $p$. By \eqref{tag:N6.14}
\[
 \Psi=\frac{P_8(Y)/R(Y)}{P_8(y)/R(y)}\,\frac{p}{Y'}.
\]
Since $(P_8/R)(m_j(y))=-m_j'(y)(P_8/R)(y)$, the chain rule proves
invariance. Modulo $p$ an invariant with these poles is a polynomial
in $v$ of degree at most $p-1$, because the poles of $v$ are double
and the quotient has degree four. Subtract a lift of this polynomial,
divide by $p$ and repeat, preserving the pole bound. This proves the
same degree statement modulo $p^2$. Finally
$v^\varphi=v^p+O(v^{p+1})$ identifies the polynomial with the
truncation at the cusp.

Consequently \eqref{tag:N6.4}--\eqref{tag:N6.6} apply at level eight.
The pole bound follows from \eqref{ai:legendre} and the simplicity
of the Legendre zeros. In the $t_4$ coordinate we choose
$\rho^2=4t_4(1-t_4)$ locally and $D=\sqrt{1+\rho}$.
The changes of variable here are \'etale at the points used. The
compatibility of $t\mapsto t_4$ with Frobenius also follows by
comparing cusp expansions in the common parameter $q^2$.
The roots are sent to the conjugate branches by uniqueness of
lifting with the specified reduction.

\subsection{The seven bases of 6.2--6.4}

The moments $S,K,T$ refer to the signature specified for each
calculation. Removing the constant $\sqrt{1+\rho_0}$ in normalizing
$D$ contributes the sign $\chi_{1+\rho_0}$.

\smallskip\noindent\textit{Conjecture 6.2.}
For base 32 take $u=t_4-1/2$, $\rho_0=1$, $v=\rho/(16(1+\rho))$.
For $800,-768$ use the row labelled 100 above with $u=t_4(x)-1/2$.
Set $x'=(1/9-x)/(1-x)$, so $v_0(x')=v_0(x)$ at level six.
Applying \eqref{tag:N6.4} for $L_0$ at both points expresses the signature-four
quotient at $x'$ through the one at $x$. Thus in \eqref{tag:N6.6} use
\[
 \rho^2=4t_4(x')(1-t_4(x')),\quad
 D=\sqrt{1+\rho}\frac{R_0(x)M_4(x')}{M_4(x)R_0(x')},
 \qquad \rho_0=\frac{16}{m-16}.
\]
The Fricke involution commutes with the canonical quotient, so
this also identifies the conjugate denominators. In all three cases
$d=4$, $z_0=1$, $J=1/4-u^2$ and $\delta=\chi_{-2}$.
The extraction following \eqref{tag:N6.9} gives
\[
\begin{aligned}
 \mathcal B(32)&=\chi_2(4K+S/2),\\
 \mathcal B(800)&=\chi_2(36K/25-23S/50-24\delta\chi_6p/125),\\
 \mathcal B(-768)&=\chi_3(3K/2-23S/48-11\delta\chi_6p/48).
\end{aligned}
\]
For base 32 the linear coefficient of $v$ and $b_2$ vanish and the
quadratic multiplier is $b_1v_0/v_2$. By \eqref{tag:N6.9} the split branch has
$K=-3S/16$, $S=4x^2-2p$ for $p=x^2+2y^2$. The inert branch has
$S=0$, $K=-R_2/16$. Thus the three main terms are
$-sS/4,-73sS/100,-73\chi_3 S/96$ in the split case and
$sR_2/4,9sR_2/100,-3\chi_3 R_2/32$ in the inert case.
The additional terms are $0,-24\delta\chi_3p/125,-11sp/48$.

\smallskip\noindent\textit{Conjecture 6.4.}
Use the row labelled 36 with $d=3$ and $z_0=1/2$. For $m=-32,64$
take $\rho_0=16/(m-16)$ and
\[
 \rho^2=4t_4(x)(1-t_4(x)),\qquad
 D=\sqrt{1+\rho}\, M_4(x)/M_3(x).
\]
Equations \eqref{tag:N6.2}--\eqref{tag:N6.4} compare the two signatures.
Here $\delta=\chi_{-6}$ and $K=(ep-S)/6$. We obtain
\[
 \begin{aligned}
 s\mathcal B(-32)&=e(2K-S/3-6T)-2\chi_2p/3,\\
 s\mathcal B(64)&=\delta(K-S/6-3T)-p/12.
 \end{aligned}
\]
For split primes use $S=4X_0-2p$, $T=S/24+ep/18$ from 6.14.
If $p=x^2+6y^2$ the two results are $22y^2-5p/2$ and $11y^2-p$.
If $p=2x^2+3y^2$ they are $-11y^2+5p/2$ and $11y^2/2-p$.
For inert primes write $C$ for the auxiliary sum with weight
$1/(k+1)$ and numerator $C_k^2\binom{3k}k$ in base 216.
Then $T=ep/12-C/9$ by the next identity with $S=0$.
For $s_k=[z^k]H(z)\,z_0^k$ and $C=\sum_{k<p}s_k/(k+1)$, in every
signature we have
\[
 (1-z_0)T=z_0(K/2+cS-c C/2),\qquad c=(d-1)/d^2.                    \tag{N6.15}\label{tag:N6.15}
\]
Indeed sum the recurrence for $(k+1)^2s_{k+1}$, dividing
$(k+1/2)(k^2+k+c)$ by $k+1$. The boundary contains $p^2$.
This gives $2eC/3+(4e-1)p/6$ and $-C/3+(e-1)p/12$, respectively.

\smallskip\noindent\textit{Conjecture 6.3.}
For bases 7 and 25 use $y=(3+\sqrt{-7})/2$ and $(-3+\sqrt{-7})/2$,
respectively, in \eqref{tag:N6.14}. Here $d=2$, $z_0=64$, $\delta=\chi_{-7}$.
The auxiliary parameter $w=49(\eta_7/\eta_1)^4$ satisfies
\cite[Table~4]{aiMaier}
\[
 j=\frac{(w^2+13w+49)(w^2+5w+1)^3}{w}
 =\frac{256(1-y^2+y^4)^3}{y^4(1-y^2)^2}.
\]
Identify these two expressions on the Legendre curve with parameter
$y^2$. Fricke sends $w$ to $49/w$. The fixed point $w=-7$ has
$j=-3375$ and complex multiplication of discriminant $-7$
\cite[proof of Theorem~1.16]{SunYe}.
Take $u=(w+7)/(w-7)$, $D=R$, $J=(du/dy)P_8$.
Both maps to $j$ are \'etale here for $p>23$. The first line of
\eqref{tag:N6.6} gives $K=8(p-S)/21$ since $J_1z_0/(J_0z_1)=8/21$ and
$\sigma(J_1)z_0/(J_0z_1)=8\delta/21$.

If $p=x^2+7y_0^2$, then $S=4x^2-2p$
\cite[Theorem~1.1]{SunYe}. Truncation at $(p-1)/2$ gives the same
residue by the third power of $C_k$. From \eqref{tag:N6.11},
$T=184S/1323-64p/189$. In the inert case $S=0$ by the Hasse
invariant and Deuring's criterion, and $T=-32K/63+8C/63$ by \eqref{tag:N6.15}
with $C=\sum_{k<p}C_k^3/(k+1)$. To exhibit the extraction explicitly,
in base 7 put $w_0=\sqrt{-7}$. Equations \eqref{tag:N6.1} and \eqref{tag:N6.6} give
\[
 \mathcal B(7)=
 \begin{cases}
 ((339+109w_0)K+(81+24w_0)S)/7+(54+18w_0)T+8(1+w_0)p/49,&\delta=1,\\
 (445-3w_0)K/7+72T+(-8+8w_0)p/49,&\delta=-1 .
 \end{cases}
\]
In base 25 multiply the conjugate of the terms involving $K,S,T$
by $-7/25$ or $7/25$, respectively. Add $(8/125+8w_0/175)p$ in the
first case or $(8/125-8w_0/175)p$ in the second. Substitution of the
moments cancels the radicals and yields
\[
 \begin{array}{c|cc}
 & 7 &25\\\hline
 \delta=1&124x^2/49-46p/49&-124x^2/175+326p/875\\
 \delta=-1&64C/7+496p/49&448C/175+2576p/875 .
 \end{array}
\]
This proves 6.3 with the auxiliary truncation in \cite{SunAIMS}.

\subsection{The two remaining sequences and their periods}\label{ai:periods}

For \cite[Conjectures~6.6--6.10 and 6.20--6.22]{SunAIMS} the two
sequences are
\[
 W_k=\sum_{j\le k/3}\binom{k}{3j}(-3)^{k-3j}C_j\binom{3j}j,\qquad
 A'_k=\sum_{j=0}^k\binom kj^2\binom{k+j}j.
\]
Their triples are $(-9,-3,27)$ and $(11,3,-1)$
\cite[\S\S8.6, 8.8]{Beukers}. In each row let $S_j$ denote the moment
of degree $j$ of $L_p(1/m)$ with its own sequence. Equation \eqref{tag:N6.1}
specializes to
\[
\begin{aligned}
 m^2 B_W(m)&=-(m^2+48m+864)S_0-(2m^2+144m+2592)S_1\\
           &\hspace{12mm}-4(m+12)(m+36)S_2,\\
 m^2 B_{A'}(m)&=(-m^2+48m+32)S_0+(-2m^2+176m+96)S_1\\
           &\hspace{12mm}-4(m^2-44m-16)S_2 .
\end{aligned}
\]
One can see the signature-six argument directly in the exact identity
\[
 B_W(m)=\left.
 \left[\sqrt{1+12v}\sum_{0\le j<p/3}
 \frac{\binom{2j}j\binom{3j}j\binom{6j}{3j}}{6j-1}
 \left(\frac{v}{1+12v}\right)^{3j}\right]_{<p}\right|_{v=1/m}.
\]
Indeed $C_k/(2k-1)=-(-4)^k\binom{1/2}k$ and summation in $k-3j$
gives $(1+12v)^{1/2-3j}$. Here $[\,]_{<p}$ acts in $v$.
To transfer derivatives one must account for this outer truncation.
We do so by proving a polynomial identity for the quotient under
Frobenius.

Write $\mathfrak j=j^{1/3}=q^{-1/3}+O(q^{2/3})$,
$w=125(\eta_5/\eta_1)^6$, $M=w^2+10w+5$ and $N=w^2+22w+125$.
Use the standard normalization of the Eisenstein series $E_4$.
The following table gives parameters and multipliers $B$ for which
$L(v)=\sqrt{B}\,H_6(1728/j)$, with the branch normalized at the cusp.
\begin{equation}\label{ai:periodtable}
\begin{array}{c|c|c|c}
 L & v & j & B\\\hline
 H_6 & 1728/j & j & 1\\
 L_W & 1/(\mathfrak j-12) & \mathfrak j^3 & 1-12/\mathfrak j\\
 L_{A'}&w/N&M^3/w&N/(25M)
\end{array}
\end{equation}
The $W$ row follows by the unweighted binomial transform.
For the last row set $Z=1728w/M^3$ and $c_6=5/36$.
To verify the pullback define the column
$\mathbf h=(H_6,\theta_Z H_6,\theta_Z^2 H_6)^{\rm t}$.
Its derivative is $B_*\mathbf h$, where
\[
 B_*=\frac{Z'}{Z}
 \begin{pmatrix}0&1&0\\0&0&1\\
 \frac{Zc_6}{2(1-Z)}&\frac{Z(c_6+1/2)}{1-Z}&\frac{3Z}{2(1-Z)}
 \end{pmatrix}.
\]
Starting with $r_0=(1,0,0)$ compute
$r_{n+1}=(v/v')(r_n'+B'r_n/(2B)+r_n B_*)$.
Substitution of $v=w/N$, $B=N/(25M)$ gives the rational row identity
\[
 r_3-2v(22r_3+33r_2+17r_1+3r_0)
     -4v^2(4r_3+12r_2+11r_1+3r_0)=0 .
\]
It is precisely $\mathcal D_{11,3,-1}L=0$, and the constant is one.

For $t=\lambda(\tau)$ let $P_2=1-t+t^2$. We use the classical
period and derivative identities \cite[\S\S8--9]{Beukers},
\cite[Tables~4 and 8]{aiMaier}
\begin{equation}\label{ai:e4}
 H_6(1728/j)^2=E_4=P_2 F_2(t)^4,\quad
 j=\frac{256P_2^3}{t^2(1-t)^2},\quad
 \left(\frac{q}{j}\frac{dj}{dq}\right)^2=(1-1728/j)E_4.
\end{equation}
For example, the first equality follows by inserting the classical
Eisenstein differential identities in the hypergeometric equation
and comparing the constant coefficient. The equality with the
Legendre expression also follows by the Gauss pullback, using
$q\,dt/dq=t(1-t)F_2(t)^2/2$.
Since $(w\,j'(w)/j(w))^2 N/(25M)=1-1728/j$,
the last row of \eqref{ai:periodtable} gives
\begin{equation}\label{ai:five}
 L_{A'}(v)=q\,d\log w/dq .
\end{equation}

\begin{lemma}\label{ai:desc}
For each row of \eqref{ai:periodtable},
$L(v)/L(v^\varphi)\equiv L_p(v)\pmod{p^2}$.
\end{lemma}
\begin{proof}
Adjoin a Legendre ordering of the two-torsion. Put
$T=t^\varphi$, $\beta=P_2 B$ and $F_*=F_{2,p}(t)$.
By \eqref{ai:e4} the desired quotient, on this cover, is
\begin{equation}\label{ai:psi}
 \Psi=F_*^2\left(\frac{\beta}{\beta^\varphi}\right)^{1/2}
 \pmod {p^2},\qquad
 \bar\Psi=\bar F_*^2\,\bar\beta^{(1-p)/2}.
\end{equation}
Indeed, the quotient squared follows from the weight-one
congruence for $F_2$. The indicated reduction fixes the sign by
expansion at the cusp. This square root exists in the generic
localization modulo $p^2$, by the displayed reduction and the
invertibility of two. In the $W$ case one can write
\[
 r^3=t(1-t)/16,\qquad \mathfrak j=P_2/r^2,\qquad
 \beta=P_2-12r^2.
\]
Thus the cube root is obtained from a unit at each noncuspidal
Legendre point. The image $r^\varphi$ is the unique cube root of
$T(1-T)/16$ reducing to $r^p$. Equivalently
$(\mathfrak j^\varphi)^3=j^\varphi$ with the specified reduction.
In particular the cusp substitution here is $q^{1/3}\mapsto q^{p/3}$.

\smallskip\noindent\textit{Descent.}
First forget the Legendre ordering while keeping $j,\mathfrak j$ or
$w$ in the respective rows. To check this explicitly, the Wronskian
and the chain rule give
\[
 F_*^2\equiv \frac{p}{T'}\,\frac{T(1-T)}{t(1-t)}
 \qquad (T'=dT/dt).
\]
Under $t\mapsto1-t$ this expression is unchanged. Under
$t\mapsto1/t$ it is multiplied by $t/T$, because $\varphi$ commutes
with permutations of the two-torsion. At the same time $\beta$ is
multiplied by $t^{-2}$, so $\Psi^2$ is invariant. The reduction in
\eqref{ai:psi} is invariant as well, since $T\equiv t^p$. These
two substitutions generate all orderings. Hence $\Psi$ descends at
both precisions. In the last row it remains to take the quotient of
the $w$-line by $w\mapsto125/w$. Equation \eqref{ai:five} gives
\[
 \Psi\equiv\frac{p\,w^\varphi}{w\,(d w^\varphi/dw)} .
\]
Commutation with the level-five Fricke involution proves invariance
by the chain rule. Its quotient has coordinate $v=w/N$ of degree two.
We have therefore descended in each case to the rational $v$-line.

\smallskip\noindent\textit{Pole orders.}
On the Legendre curve away from cusps, \eqref{ai:legendre} shows
that the first correction to $T=t^p$ has at most a simple pole, only
at a zero of $\bar F_*$. This remains true for the image of a regular
local coordinate on any \'etale cover. Adjoining a cyclic subgroup
of order five is such a cover after ordering the two-torsion, since
the only remaining automorphisms are $\pm1$, acting trivially on
subgroups \cite{aiKM}. In the $W$ row we use the unit cube root above.
The function $\beta$ is regular away from the cusps. For level five
this follows also from $M^3/w=256P_2^3/(t^2(1-t)^2)$, since $P_2/M$
is then a unit. Where $\beta$ is a unit the factor $F_*^2$ cancels
every possible pole from the first correction to its image.

In the first row $\beta=P_2$ has simple zeros over $j=0$, where $v$
has order $-3$. Writing $\beta^\varphi=\beta^p+p b$ and expanding
\eqref{ai:psi} gives
\[
 \Psi\equiv F_*^2\beta^{(1-p)/2}\bigl(1-p b/(2\beta^p)\bigr).
\]
The product $\bar F_*^2\bar b$ is regular. The pole bound is
$(3p-1)/2<3p$. For the other two rows $\beta$ has double zeros
at the poles of $v$, which are double on the cover. Indeed
$\mathfrak j=12$ lies above $j=1728$, and
\[
 M^3-1728w=(w^2+22w+125)(w^2+4w-1)^2
\]
is the factorization for level five. At the roots of $N$ the map $w\mapsto j$ is unramified,
whereas the Legendre map has ramification index two. Locally over an
unramified extension write $\beta=g^2$ with $g$ a uniformizer
times a unit. Then $g^\varphi=g^p+p b_1$ with $\bar F_*^2\bar b_1$
regular. Formula \eqref{ai:psi} becomes
\[
 \Psi\equiv F_*^2g^{1-p}\bigl(1-p b_1/g^p\bigr).
\]
The pole order is at most $2p-1<2p$. These bounds use zeros of
the lifted divisors, so they also bound the poles after subtraction
of a polynomial lift and division by $p$.

In all three cases the cusps have a single image $v=0$ on the
quotient and regularity follows from its expansion there. As for
\eqref{tag:N6.14}, reduction, polynomial lifting and division by $p$ now give
a polynomial of degree at most $p-1$ modulo $p^2$. At the cusp $v$
has a simple zero in $q$ or $q^{1/3}$ and $v^\varphi$ starts in
degree $p$. Comparison of the lower coefficients proves the lemma.
\end{proof}

\subsection{Transfer to the five reference periods}\label{ai:fiveperiods}

The centres among the $W$ rows have $\mathfrak j=m+12$ equal to
$66,20,-15,255,-32,-96$. The three $A'$ rows have
\[
 (m,w_0)=(4,-9+2\sqrt{-11}),\quad(36,7+2\sqrt{-19}),\quad
 (18,-2+11\mathrm i).
\]
Each $w_0$ satisfies $N(w_0)/w_0=m$, and its $j$ is $(-32)^3$,
$(-96)^3$ or $66^3$, respectively.

For the transfer we specify $j$ and the ratio $P=E_4/H_d(z)^2$
on a common modular curve. Use the functions
\[
 \begin{aligned}
 j_2(t)&=256(1-t+t^2)^3/(t^2(1-t)^2),&
 j_3(t)&=27(1+8t)^3/(t(1-t)^3),\\
 j_4(t)&=64(1+3t)^3/(t(1-t)^2),&
 \ell(a)&=4a/(1+a)^2 .
 \end{aligned}
\]
In the following table $z=4t(1-t)$ except in the last row.
The column for $m$ lists each base once.
\[
\begin{array}{c|c|c|c|c}
m&d&t_0\text{ or }z_0&j&P\\\hline
54,18&2&1/2&j_4(\ell(t))&1+14t+t^2\\
8&4&1/2&j_4(t)&1+3t\\
-27&2&(1+3\sqrt{-7})/2&j_2(t)&1-t+t^2\\
243&2&(1+3\sqrt{-7})/2&j_4(\ell(t/(t-1)))&1-16t+16t^2\\
-44,4&3&(4+\sqrt{-11})/8&j_3(t)&1+8t\\
-108,36&6&z_0=-1/512&1728/z&1
\end{array}
\]
The $j$-maps are those of \cite[Table~4]{aiMaier}.
The first two rows follow from the signature change in \eqref{tag:N6.14} and
$E_4=(1+3t_4)H_4^2$. Similarly $E_4=(1+8t_3)H_3^2$.
For both identities differentiate the respective rational expressions
for $j$ and apply \eqref{ai:e4} with
$q\,dt_d/dq=t_d(1-t_d)H_d$.
The fourth row uses the same change as the first after Pfaff's
transformation $F_2(t/(t-1))=(1-t)^{1/2}F_2(t)$
\cite[\S15.8]{doDLMF}. Thus $P=(1-t)^2(1+14a+a^2)$
for $a=t/(t-1)$. In this row the change of the Legendre ordering
also follows directly at the level of the truncated quotient by the
Wronskian argument in Lemma~\ref{ai:desc}.

With $B$ as in \eqref{ai:periodtable} put $D^2=BP$.
Then the first formula of \eqref{tag:N6.4} holds for the present $L$ and $H_d$.
To see this without a global choice of square root, square that formula
and use the period identities and Lemma~\ref{ai:desc} at the cusp.
The root of the quotient is determined modulo $p$ by $(D^2)^{(1-p)/2}$.
Indeed the original cusp root has constant term one and its $p$th
power is its transform modulo $p$. The squared relation and this
reduction continue as meromorphic identities, hence determine the
quotient on every indicated branch. For $j_4(\ell(t))$ the Tate
parameters on the two sides are related by a power of two, and the
Legendre substitution in the fourth row commutes with $\varphi$.
The same argument applies when a cube root or $w$ is adjoined, by
the lifting and descent in Lemma~\ref{ai:desc}.
In particular the local factor is $D(u)/D^\sigma(U)$, independently
of the sign of the local square root. The second formula of \eqref{tag:N6.4}
uses the following choices of $J$, with a rational constant omitted
if necessary,
\[
 J=\frac{t(1-t)}{dt/du}\quad(d=2,3,4),\qquad
 J=\frac{z\sqrt{1-z}}{dz/du}\quad(d=6).
\]
In the last expression one must conjugate the square root as well.
The Legendre pole estimate \eqref{ai:legendre} holds in all these
charts. At $t_0=1/2$ for $d=2$ use the Legendre coordinate itself,
even though $j_2$ ramifies there. For $d=4$ the Legendre cover of
the level-two curve is \'etale at $j=20^3$. The subsequent values
of $j$ are away from $0,1728$ modulo $p$ for $p>23$. This follows
by factoring $j(j-1728)$ for the six displayed cubes.
All the level maps used at these latter points have degree of the
underlying isogeny prime to $p$.

\subsection{The two degree-five self-isogenies}\label{ai:tangent}

For $z_0=1$ we use $u=t-1/2$ as before. For $z_0=64$ use
$u=(w_7+7)/(w_7-7)$ with $w_7$ the level-seven parameter in 6.3,
on the curve of $j_2(t)$ even when the target is $255^3$.
It remains to construct the odd coordinate for
$j_0=(-32)^3,(-96)^3$. Here an arbitrary linear coordinate on
the $j$-line would give an unwanted quadratic term.

Write $j_5(w)=M^3/w$, $h=j-j_0$, and define the germ $f$ by
\[
 f(h)=j_5(125/w)-j_0,\qquad j_5(w)=j_0+h,\quad w(0)=w_0.
\]
For the first two values of $w_0$ above,
$j_5(125/w_0)=j_5(w_0)$, so this is a branch of a cyclic
self-isogeny of degree five. With $a=f'(0)$ and
$L=f''(0)/(a(a-1))$, the data are
\[
\begin{array}{c|c|c|r}
 D_* & j_0 & a & L\\\hline
 11 &-32^3 &(-1+3\sqrt{-11})/10 &-289/8830976\\
 19 &-96^3 &(-9+\sqrt{-19})/10 &-275/226934784
\end{array}
\]
For example set $g(w)=j_5(125/w)$ and $b(w)=j_5(w)$. These entries
are obtained from $a=g'/b'$ and
$f''=(g''b'-g'b'')/(b')^3$ evaluated at $w_0$.
The derivatives $b'(w_0)$ are units for $p>23$ and the denominators
of $L$ are supported on $2,3,7,11,19$.

We justify the use of this tangent calculation for an exact involution.
Over $\mathbb C$ the degree-five endomorphism is multiplication by
a number $\alpha$ of norm five. Its action on the tangent of the
modular curve has multiplier $\bar\alpha/\alpha$ or its inverse.
Indeed a matrix of determinant five fixing the central period ratio
$\tau_0$ has derivative $5/(c\tau_0+d)^2$ there, and
$j'(\tau_0)\ne0$. Thus $(\operatorname{Tr}\alpha)^2=5(2+a+a^{-1})$
is nine or one, respectively. Consequently
$\alpha-\bar\alpha$ squares to $-D_*$. Its kernel is cyclic of prime
order $D_*$ and is carried to the dual kernel under this
self-isogeny, since the dual endomorphism is its negative.
This gives a fixed point of Fricke on $X_0(D_*)$. The projection
to $j$ is \'etale here, also in characteristic $p>23$, so this
involution induces a germ $\iota(h)$ with derivative $-1$.
There is a lift of the chosen kernel over an unramified extension,
since the torsion has order prime to $p$ \cite{aiKM}.
The two isogeny germs commute. For example, the two matrices acting
on the upper half-plane have the same fixed point and belong to its
abelian stabilizer in $\mathrm{PGL}_2^+(\mathbb R)$. Hence their
composites agree as analytic germs and therefore as algebraic power
series. This equality persists over the unramified local ring.

Set $u=(h-\iota(h))/2$. Then $u\circ\iota=-u$, so the conjugate
of $f$ in this coordinate has no quadratic term. Writing
$h=u+b_2u^2+O(u^3)$ and comparing coefficients in $f(h)$ gives
$a b_2+f''(0)/2=a^2 b_2$. In particular
\begin{equation}\label{ai:tangenteq}
 j=j_0+u+(L/2)u^2+O(u^3).
\end{equation}
Only these terms are needed in \eqref{tag:N6.6}. The exact involution,
which commutes with the canonical quotient, gives the parity in
\eqref{tag:N6.5} also at the supersingular primes.

\subsection{Evaluation of the nine remaining bases}

For $d=6$ multiply all moments and weighted auxiliary sums by
$\xi=\chi_{-6}$ and indicate this by a tilde. For $d=2,3,4$ the
tilde has no effect. In the regular rows, insertion of the coordinates
above in the first line of \eqref{tag:N6.6} gives
\[
 \widetilde K=\kappa(p-\widetilde S),\qquad
\begin{array}{c|c|c|c}
 z_0&\delta&\kappa&\widetilde S\ \ (\delta=1)\\\hline
 64&\chi_{-7}&8/21&4x^2-2p,\quad p=x^2+7y^2\\
 27/16&\chi_{-11}&3/11&x^2-2p,\quad 4p=x^2+11y^2\\
 -1/512&\chi_{-19}&25/342&x^2-2p,\quad 4p=x^2+19y^2
\end{array}
\]
For precision, $\kappa=J_1z_0/(J_0z_1)$ and
$\delta\sigma(J_1)z_0/(J_0z_1)$ is $\kappa$ in the first two
rows and $\xi\kappa$ in the third, since
$\chi_{1-z_0}=\delta\xi$ there. Formula \eqref{ai:tangenteq} gives,
for instance, $z_1=(9+9\sqrt{-11})/1835008$ at $27/16$ and
$z_1=-1/452984832$ at $-1/512$.

The first split evaluation was used in 6.3. The last follows from
\cite[Theorem~1.19]{SunYe}. For the middle row use
\cite[Theorem~1.18]{SunYe} at $j=(-32)^3$ to get
$H_{6,p}(1728/j)\equiv\chi_{-2}(x^2-2p)$.
Here $1+8t_0=5+\sqrt{-11}=-(1-\sqrt{-11})^2/2$.
At a split prime the factor relating $H_{6,p}$ and $H_{3,p}$ at
the centre is therefore $\chi_{-2}$, by the same quotient argument
as above (the image coordinate has zero constant by parity).
This proves the middle entry. At inert primes Deuring's criterion
and \eqref{ai:psi} give a double zero of the reduction in the
Legendre coordinate. The factors $\beta$ are units here.
The same property carries to the reference signature, and the
square identity after \eqref{tag:N6.8} gives $S=0\bmod p^2$.
Thus all applications of \eqref{tag:N6.6} have the specified sign.

For reproducibility, the constant roots $D_0$ used in the extraction
are given here up to sign.
\[
\begin{array}{c|cccccc}
m&54&8&-27&243&-44&-108\\\hline
D_0&3\sqrt3/2&1&3\sqrt{-3}&9\sqrt{-3}&(11+\sqrt{-11})/4&3\sqrt2/4
\end{array}
\]
\[
\begin{array}{c|ccc}
m&4&36&18\\\hline
D_0&(7-\sqrt{-11})/20&\sqrt{-6}(1+\sqrt{-19})/40&(6-3\mathrm i)/10
\end{array}
\]
If the three multipliers following \eqref{tag:N6.9} are $c_0,c_1,c_2$ and
$h_j=[u^j]H_p(z)$, formula \eqref{tag:N6.6} gives explicitly
\[
\begin{aligned}
 B(m)={}&\frac{(c_0D_0+c_1D_1+c_2D_2)S+
              (c_1D_0+c_2D_1)h_1+c_2D_0h_2}{\sigma(D_0)}\\
 &-\delta p\{c_1D_0+c_2(D_1-D_0J_1/J_0)\}
       \frac{\sigma(D_1J_0)}{J_0\sigma(D_0)^2}.
\end{aligned}
\]
Here every $v_1$ is a unit for $p>23$, as can be checked by
differentiating the displayed maps. For example, for $m=243$ one
gets $v_1=-133/2187$, $v_2=5159/13122$ and
\[
 eB_W(243)=-170K/27-149S/81-28T/3-28p/27 .
\]
At $m=-108$ the identity before eliminating $T$ is
\[
 eB_W(-108)=-43\widetilde K/8-515\widetilde S/576
             -513\widetilde T/16+p/18 .
\]

Use \eqref{tag:N6.9} when $z_0=1$. Otherwise use \eqref{tag:N6.11} for split primes,
\eqref{tag:N6.15} for inert primes of discriminants $-7,-11$, and \eqref{tag:N6.12}
for inert primes of discriminant $-19$. The resulting table has
$S$ and $C$ at the indicated reference argument and signature.
For $z_0=1$ the sign $\delta$ is $s$ for $d=2$ and $\chi_{-2}$ for
$d=4$. In the last two columns the displayed expressions are residues
modulo $p^2$.
\begin{equation}\label{ai:results}
\begin{array}{c|c|c|l|l}
 &\text{sum}&(d,z_0)&\delta=1&\delta=-1\\\hline
6.6 &eB_W(54)&2,1&-7S/9-4p/9&2R_1/3-4p/9\\
6.7 &B_W(8)&4,1&-11S/8-3p/2&-9R_2/8+3p/2\\
6.8 &eB_W(-27)&2,64&-19S/63-4p/63&-8C/3-28p/9\\
    &eB_W(243)&2,64&-419S/567-52p/189&-32C/27-44p/27\\
6.9 &B_W(-44)&3,27/16&-52S/121-12p/121&9C/11+39p/121\\
6.10&eB_W(-108)&6,-1/512&-100\widetilde S/171-28p/171&
             8\widetilde V+241p/288\\
6.20&B_{A'}(4)&3,27/16&2S/11+18p/11&5C+3p\\
6.21&B_{A'}(36)&6,-1/512&-74\widetilde S/171+26p/513&
             -40\widetilde V/3-1397p/864\\
6.22&B_{A'}(18)&2,1&-S/3+8p/27&-10R_1/9+8p/27
\end{array}
\end{equation}
For 6.8 the auxiliary sum $C$ may stop at $(p-1)/2$, as
$C_k^3/(k+1)$ has valuation at least two for the remaining indices.
In 6.9 and 6.20 it has numerator $C_k^2\binom{3k}k$ and base 64.
In 6.10 and 6.21, $\widetilde V$ uses
$\chi_{-6} C_k\binom{3k}k\binom{6k}{3k}$ and base $(-96)^3$.
For example, $\widetilde S=2p-19y^2$ in the split case converts
the two entries there to $100y^2/9-4p/3$ and $74y^2/9-22p/27$.
The other split entries likewise give the printed representations
in \cite[pp.~2776--2779]{SunAIMS}.

\smallskip\noindent\textit{Small primes and preprint versions.}
The calculations for $p\le23$ use the recurrence for $U_n$ over the
integers and $C_k/(2k-1)=2C_{k-1}/k$ for positive indices.
The script \texttt{aims\_checks.py} checks all 181 admissible
comparisons for Theorem~\ref{ai:main} in this range, with zero
differences. For 6.2 and 6.11 we omit $p=5$ in bases 800 and 50.
In 6.3 we omit $p=7$ and also $p=5$ in base 25. The exclusions for
6.8, 6.9, 6.10, 6.13, 6.16, 6.20 and 6.21 are respectively
$7,11,19,5,5,11,19$, in addition to $p=2$ and any printed
restriction $p>3$. The cases at $p=3$ are 6.3, 6.7, 6.9 and 6.13.
The complete run through $1009$ gives 4501 comparisons for the
theorem and 5004 including 6.1 and 6.5. The rational functions
and Taylor expansions are checked by \texttt{aims\_operators.py},
\texttt{aims\_jets.py}, \texttt{aims\_level8.py} and
\texttt{aims\_new.py}. This completes the proof of
Theorem~\ref{ai:main}.

The same formulas prove 3.2--3.4, 3.6--3.9, 3.11--3.12, 3.14--3.18
and 3.24--3.26 in \cite{SunC}. The factor $5-4s$ in $R_2$ is
distributed over the right sides in that version. One restricts
the domain in 3.3 and reduces the inert equation in 3.26 modulo $p$.
The two altered split formulas mentioned at the start are excluded.

\subsection{The sequence \texorpdfstring{$G_n$}{Gn} in the preprint}

The following sequence enters \cite[Conjectures~3.19--3.23]{SunC}.
By Pfaff's transformation \cite[\S15.8]{doDLMF},
\begin{equation}\label{ai:Gseq}
 G_n=\sum_{j=0}^n C_j^2 C_{n-j}4^{n-j}
     =\sum_{j=0}^n\binom nj(-1)^j16^{n-j}C_j^2.
\end{equation}
Indeed, the generating functions of the two expressions coincide,
\[
 (1-16x)^{-1/2}F_2(16x)=(1-16x)^{-1}F_2(16x/(16x-1)).
\]
The Gauss equation gives
$(a,b,c)=(32,12,256)$ in the recurrence for $G_n$.
Let $L_G,B_G$ use $U_n=G_n$.

\begin{lemma}\label{ai:Gtrunc}
Set $t=\lambda(\tau)$, $z=4t(1-t)$,
$v=-z/(64(1-z))$ and $D=1-2t$. Then
\[
 L_G(v)=D H_2(z),\qquad
 L_{G,p}(v)\equiv \frac{D}{1-2t^\varphi}H_{2,p}(z)\pmod{p^2}.
\]
In particular \eqref{tag:N6.4}--\eqref{tag:N6.6} hold in any of the stated odd local
coordinates with $J=t(1-t)\,du/dt$.
\end{lemma}
\begin{proof}
Apply the central binomial transform to the second expression in
\eqref{ai:Gseq}, using $D=(1-64v)^{-1/2}$ at the cusp.
The quotient $L_G/L_G^\varphi$ equals the indicated right side by
\eqref{tag:N6.8} and the Legendre weight-one congruence.
It is invariant under $t\mapsto1-t$, since the canonical quotient
commutes with this involution. By \eqref{ai:legendre} the correction
denominator cancels against $F_{2,p}^2$.
The pole at $t=1/2$ has order at most $2p-1$ as in \eqref{tag:N6.14}.
At infinity the quotient is regular, because the numerator has
degree at most $1+2h=p$ and $t^\varphi/t^p$ is a unit there.
The invariant coordinate $v$ has degree two with a double pole at
$1/2$. The same lifting and cusp argument therefore gives the
truncation. The pole bound for $U$ follows from \eqref{ai:legendre}.
\end{proof}

\begin{proposition}\label{ai:G19}
For every odd prime $p$ both congruences in
\cite[Conjecture~3.19]{SunC} hold,
\[
 \sum_{k=0}^{p-1}\frac{C_kG_k}{64^k(k+1)}
       \equiv s\pmod{p^2},\qquad
 B_G(64)\equiv 2s p^2\pmod{p^3},\qquad s=(-1)^{(p-1)/2}.
\]
\end{proposition}
\begin{proof}
For the second congruence, each of $b_0,b_1,b_2$ in \eqref{tag:N6.1} vanishes
at $v=1/64$. Retain the two boundary terms in its proof.
The term at $n=p$ is still zero modulo $p^3$. By \eqref{ai:Gseq},
with $h=(p-1)/2$,
\[
 G_{p-1}\equiv \sum_{j=0}^h C_j^2/16^j
  \equiv\sum_{j=0}^h\binom hj^2=\binom{2h}h\equiv s\pmod p.
\]
Since $C_{p-1}\equiv-p\bmod p^2$, subtracting the extra term at $n=p+1$
leaves $32\cdot256(2p-1)p C_{p-1}G_{p-1}/64^{p+1}
\equiv2s p^2\bmod p^3$.

For the first weight apply \eqref{ai:Gseq} again. The sum equals
$\sum_{j<p}(-1)^j C_j^2 T_j/16^j$, where
\[
 T_j=2\sum_{k=j}^{p-1}(-1)^k\binom{1/2}{k+1}\binom kj.
\]
The terms $j>h$ vanish modulo $p^2$. To evaluate the remaining
terms write $H_j=\sum_{i=1}^j1/i$, $X=1/2$ and
$A=(X-p)\binom Xp=-C_p/(2\cdot4^p)$.
Multiplication of $\sum_{j<p}T_j x^j$ by $1+x$ gives
$2(1-\sum_{l=0}^p(-1)^l\binom Xl(1+x)^l)$.
The coefficient of $x^i$ in the inner sum is
$(-1)^p A\binom pi/(X-i)$ by the alternating binomial identity.
Consequently
\[
 (-1)^j T_j=2\left(1+A\sum_{i=0}^j(-1)^i
                                   \binom pi/(X-i)\right).
\]
At $j=0$ this is $1-pH_h\bmod p^2$, using
$2A\equiv-1/2+pq_2$ and $H_h\equiv-2q_2\bmod p$.
For $1\le j\le h$ its increment is
$p(1/j+1/(h+1-j))$, since $X\equiv h+1\bmod p$.
Thus $(-1)^jT_j\equiv1+p(H_j-H_{h-j})$.
As $C_j^2/16^j\equiv\binom hj^2(1-p(H_h-H_{h-j}))$, the answer is
\[
 \sum_{j=0}^h\binom hj^2\{1+p(H_j-H_h)\}
   =\binom{2h}h\{1+p(H_h-H_{2h})\}\equiv s\pmod{p^2}.
\]
Here differentiation of
$\sum_j\binom hj\binom{x}{h-j}=\binom{x+h}h$ at $x=h$ gives the
harmonic sum, and the final step uses
$\binom{2h}h\equiv s(1-pH_h)$ and $H_{2h}\equiv0\bmod p$.
\end{proof}

The independent check in \texttt{aims\_G19.py} compares the recurrence
with both expressions in \eqref{ai:Gseq} for $0\le n<60$ and checks
both congruences for the 168 odd primes up to $1009$.

\subsection{A finite identity for the five bases in Conjectures 3.20--3.22}

\begin{theorem}\label{ai:G2022}
Conjectures 3.20, 3.21 and 3.22 of \cite{SunC} hold for every prime
in their respective domains.
\end{theorem}
\begin{proof}
Write $u=64v$ and $Z=4u(1-u)$. A second representation of the
$G$-period gives a direct polynomial identity. Indeed the binomial
transform in \eqref{ai:Gseq} gives
\[
 L_G(v)=(1-u)^{-1/2}H_2\bigl(u/(u-1)\bigr)
       =F_4(u)^2=H_4(Z).
\]
For the middle equality, Clausen's formula writes
$H_2(z)={}_2F_1(1/4,1/4;1;z)^2$, and Pfaff's transformation
contributes $(1-u)^{1/2}$ after squaring
\cite[\S\S15.8, 16.12]{doDLMF}.

The full series transformation has the following finite consequence
for every odd prime,
\begin{equation}\label{ai:Gfinite}
 L_{G,p}(v)\equiv H_{4,p}(4u(1-u))\pmod{p^2}.
\end{equation}
To check the upper coefficients, take $n=\lfloor p/4\rfloor$ and
$n'=p-1-n$ in \eqref{tag:N6.8}. Since $P_{n'}(1-2u)\equiv P_n(1-2u)\bmod p$,
the square of the difference $P_{n'}-P_n$ vanishes modulo $p^2$,
so that
\[
 F_{4,p}(u)^2\equiv
 \tfrac12 P_n(1-2u)^2+\tfrac12 P_n(1-2u)P_{n'}(1-2u).
\]
Here the congruence between the two Legendre polynomials follows
from their binomial formulas since $n'\equiv-1-n\bmod p$.
The last display has degree at most $p-1$. By the polynomial
Clausen congruence following \eqref{tag:N6.8} it is congruent to
$H_{4,p}(Z)$. The lower coefficients agree exactly with $L_G(v)$
because $Z$ has a simple zero at $v=0$. This proves
\eqref{ai:Gfinite}, including all coefficients that are needed
after differentiation.

Let $S,K,T$ now be the moments of $H_{4,p}$ at $Z$.
Since $\theta_v Z/Z=(1-2u)/(1-u)$, substitution of
\eqref{ai:Gfinite} in \eqref{tag:N6.1} gives, at $u=64/m$,
\begin{equation}\label{ai:Gmom}
 B_G(m)=-(1-u)(1-2u)S+2(1-u)(6u-1)K-4(1-2u)^2T .
\end{equation}
In particular $B_G(128)=2K$ at $Z=1$. By \eqref{tag:N6.9} this is
$-3(4x^2-2p)/8$ if $p=x^2+2y^2$ and $-R_2(p)/8$ if
$p\equiv5,7\bmod8$. This is exactly 3.21 since the preprint
places the factor $5-4s$ outside $R_2$. The proof of \eqref{tag:N6.9} for
$d=4$ uses only $p>3$. At $p=3$ both sides give $3\bmod9$.

For $m=72,576$ the two $u$-values are $8/9,1/9$, giving
$Z=32/81=256/648$. For $m=48,-192$ they are $4/3,-1/3$, giving
$Z=-16/9=256/(-144)$. The required moments are recorded in
\cite[(2.20)--(2.21), Theorems~2.9, 2.10, 3.8 and 3.9]{aiSun}.
Here $X=x^2$ with $p=x^2+4y^2$ for the first split case and
$p=x^2+3y^2$ for the second. In split cases $S=4X-2p$, in inert
cases $S=0$, and the other entries are
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{\text{split}}&
   \multicolumn{2}{c}{\text{inert}}\\
 256/Z & K&T&K&T\\\hline
 648 &(3p-4X)/7&(34X-8p)/343&-p/7&9R_1/98-9p/343\\
 -144&(3p-4X)/5&(12X-19p)/125&-p/5&2R_3/25+13p/125
\end{array}
\]
At base 72 the multipliers of $S,K,T$ in
\eqref{ai:Gmom} are $7/81,26/27,-196/81$, respectively.
Substitution in the four rows gives
\[
\begin{array}{c|r|r}
 m&B_G(m)\text{ at split primes}&B_G(m)\text{ at inert primes}\\\hline
 72&-4X/9+8p/27&-2R_1/9-2p/27\\
 576&-8X/3+32p/27&-2R_1/9+4p/27\\
 48&4X/9&-8R_3/9-2p/9\\
 -192&-32X/9+4p/3&-8R_3/9+4p/9
\end{array}
\]
The first pair of moment evaluations excludes $p=7$ and the second
excludes $p=5$. Direct integer summation gives
$(B_G(72),B_G(576))=(12,19)\bmod49$ at $p=7$ and
$(B_G(48),B_G(-192))=(3,23)\bmod25$ at $p=5$.
These agree with the right sides and complete 3.20 and 3.22.
\end{proof}

The script \texttt{aims\_G20\_22.py} verifies all 836 admissible
comparisons in these five bases through $p=1009$.

\begin{corollary}\label{ai:G23}
For the two bases in \cite[Conjecture~3.23]{SunC}, the split
expressions hold. In the inert expressions the coefficients of
$p$ must be interchanged, as in \cite[Conjecture~7.8, p.~903]{SunCMJ}. Explicitly, for primes $p\ne2,3,7$,
\[
\begin{array}{c|cc}
 &63&-4032\\\hline
 p=x^2+7y^2&4y^2/7+26p/1323&1408y^2/63-2368p/1323\\
 \chi_{-7}=-1&32C/63+688p/1323&32C/63+1024p/1323
\end{array}
\]
gives the values of $B_G$ modulo $p^2$, with $C=\sum_{k<p}C_k^3/(k+1)$.
\end{corollary}
\begin{proof}
For $p>23$ use the signature-two centre $z_0=64$ of 6.3 and its
odd coordinate, now denoted $a$. Put $u=64v$, $z=u/(u-1)$,
$l(u)=L_{G,p}(u/64)$ and $D=\sqrt{1-z}$. Write
$\chi=\chi_{-7}=\delta$ and $\kappa=8/21$. By Lemma~\ref{ai:Gtrunc}
and \eqref{tag:N6.6}, through degree two in $a$ we have
\[
 l(u)=\frac{D}{\sigma(D_0)}\,h(z),\qquad
 h=H_{2,p}(z)+
 \frac{\delta p\,\sigma(J_0 z_1)}{2(1-z_0)}\frac{a}{J}.
\]
Here $z_1=dz/da$ at zero, $J\,dz/da$ is a rational constant times
$z\sqrt{1-z}$, and $\sigma(J_0z_1)/(J_0z_1)=\chi$.
Thus the correction to $K$ is
$\Delta K=\delta\chi pz_0/(2(1-z_0))=-32p/63$.
Its second moment is
$\Delta T=\Delta K\{z_0/(2(1-z_0))-\kappa\}$.
Indeed, differentiating $J\,dz/da$ gives
$2z_0z_2/z_1^2=1-z_0/(2(1-z_0))-\kappa$, which gives this expression
by applying $\theta_z^2$ to $a/J$.

At $u=64/63$ one has $\theta_u=(1-z)\theta_z$. The operator in
\eqref{tag:N6.1} on $Dh$ is $D/(1-z)$ times the operator on the right of
\eqref{tag:N6.12} on $h$ (with $c=1/4$). It follows that
\[
 (1-z_0) B_G(63)=\chi V+\delta pz_0(2\kappa-1).
\]
For the reflected point note that \eqref{ai:Gfinite} gives
$l(u)=l(1-u)$ and that the difference of the two expressions
\eqref{ai:Gmom} at $u,1-u$ is
$(2u-1)l(u)-2(1-u)\theta_u l(u)$. Therefore
\[
 B_G(63)-B_G(-4032)=\frac{\chi}{63}(S-126K+64p)
                     =\frac{\chi}{63}(49S+16p).
\]
Substitute the moments of 6.3 in \eqref{tag:N6.12}.
For split primes $V=(9S+80p)/7$ with $S=2p-28y^2$,
and for inert primes $V=48p+32C$. The two displayed formulas give
the table. Direct computation at $5,11,13,17,19,23$ completes the
proof. These cases are among the 332 comparisons through $1009$ in
\texttt{aims\_G23.py}. In particular at $p=5$ the two proposed inert coefficients
differ by $336p/1323\not\equiv0\bmod p^2$.
\end{proof}

\subsection{Six first moments and the central value at 128}

\begin{theorem}\label{th:A24}
All four assertions of \cite[Conjecture~2.4]{SunA} hold.
\end{theorem}
\begin{proof}
Let $p>3$ and $U(m)=\sum_{k<p} k C_k G_k/m^k$.
For $d=4,3,7$, let $T_d=4x^2-3p$ if $p=x^2+dy^2$, and $T_d=p$
on the inert branch. We need, modulo $p^2$,
\[
 U(72)=-8U(576)=T_4,\quad U(48)=4U(-192)=-T_3,\quad
 U(63)=64U(-4032)=-8T_7 .
\]
The last pair excludes $p=7$. With $u=64/m$ and $Z=4u(1-u)$,
differentiating the polynomial congruence \eqref{ai:Gfinite} gives
$U(m)=(1-2u)K/(1-u)$, with $K=\theta_Z H_{4,p}(Z)$.
For the first two pairs the factors are $-7,7/8$ and $5,5/4$,
respectively, so the table in the proof of Theorem~\ref{ai:G2022}
gives the result. At $p=7$ the first pair gives $(7,42)\bmod49$,
and at $p=5$ the second gives $(20,5)\bmod25$.

For the third pair, use $l,\chi,S$ of Corollary~\ref{ai:G23}. There
$l(64/63)=\chi S$ and the difference of the two weighted values is
both $(65l(64/63)+2U(63))/63$ and $\chi(49S+16p)/63$.
Thus $U(63)=-8\chi(S-p)$. In the split case
$S=2p-28y^2=4x^2-2p$, while $S=0$ in the inert case.
Reflection $u\mapsto1-u$ gives the factor $64$.
For $5\le p\le23$, $p\ne7$, direct summation for the two bases
gives $(10,15),(15,108),(65,104),(153,34),(209,133),(40,199)$
in increasing prime order, reduced modulo $p^2$.

\smallskip\noindent\textit{One more digit at the midpoint.}
We claim
\begin{equation}\label{eq:mid128}
 L_{G,p}(1/128)\equiv H_{4,p}(1)\pmod {p^3}.
\end{equation}
Use the exact power series preceding \eqref{ai:Gfinite}.
Write $h=(p-1)/2$, $h_k=(4k)!/(256^k k!^4)$. At $u=1/2$
the terms with $k\le h$ are complete. For $h<k<p$ the omitted
part of the $k$th term, divided by $h_k$, is
\[
 (-1)^k\sum_{j=0}^{2k-p}(-2)^j\binom kj .
\]
Put $k=h+1+s$. Modulo $p$ this sum without its sign is
$[x^{2s+1}](1-2x)^{s+1/2}/(1-x)$, which is zero even over $\Q$.
Indeed its residue expression
$(1-2x)^{s+1/2}\,dx/((1-x)x^{2s+2})$ changes sign under
$x\mapsto-x/(1-2x)$, and this substitution preserves the residue.
Since $v_p(h_k)=\lfloor4k/p\rfloor\ge2$, \eqref{eq:mid128} follows.

For $p=x^2+2y^2$, the CM value in \cite[\S9.2]{Beukers} at
$\alpha=\sqrt{-2}/2$ is $1/256$ in the variable for $(4k)!/k!^4$.
Take $N=2$, $c=2y$, $d=x$ in \cite[Theorem~1.15]{Beukers}.
Then $N|\alpha|^2=1$, the trace of $\alpha$ is zero and
$|c\alpha+d|^2=p$. Choose the sign of $y$ giving a unit
$\pi=x+y\sqrt{-2}$. Thus $H_{4,p}(1)\equiv\pi^2$ and
$\pi^2=4x^2-2p-p^2/\pi^2\equiv4x^2-2p-p^2/(4x^2)\bmod p^3$.

For $p=8u_0+5$ or $8u_0+7$ put $n=2u_0+1$, and
$a=1/4$ or $3/4$, respectively. Define the polynomial
\[
 T(X)=\sum_{k=0}^{p-1}\frac{(1/2)_k(X)_k(1-X)_k}{(k!)^3}.
\]
Clausen's terminating identity \cite[\S16.12]{doDLMF} gives
$T(-j)=P_j(0)^2$ for $0\le j<p$. Indeed the symmetric square identity
with $z=4t(1-t)$ terminates and can be evaluated at $t=1/2$.
Both $n$ and $p-1-n$ are odd. Thus $-n,p-n$ are roots by
$T(1-X)=T(X)$. Since $a+n=p/4$ or $3p/4$,
\[
 T(a)\equiv-\frac{3p^2}{16}\,[w^2]T(-n+w)\pmod {p^3}.
\]
This follows by removing the two monic factors and reducing the
quotient modulo $p$. In $\Fp[X]$, $T$ has degree at most $p-1$
because $(1/2)_k$ vanishes for $k>h$. The cardinal polynomials
$1-(X+j)^{p-1}$ give
\[
 [w^2]T(-n+w)=-\sum_{i=0}^h\frac{\binom hi^2}{(2i-n)^2},
\]
where $P_{2i}(0)=(-1)^i\binom{2i}i/4^i\equiv\binom hi$.
No denominator vanishes. To evaluate the sum, partial fractions give
\[
 R(X)=\frac1X\prod_{j=1}^h\frac{j-X}{j+X}
     =\sum_{i=0}^h\frac{(-1)^i\binom hi\binom{h+i}i}{X+i}.
\]
The residues give the displayed numerators, which reduce to
$\binom hi^2$ since $h\equiv-1/2$. Set $b=h-u_0\equiv-n/2\bmod p$.
The coefficient sought is $R'(b)/4$. Differentiating the factor
vanishing at $b$ gives $R'(b)=(-1)^b(b-1)!^2(h-b)!/(h+b)!$,
which reduces to $1/(b^2\binom h{u_0}^2)$.

Finally
\[
 \binom h{u_0}\Big/\binom n{u_0}
 \equiv\frac{(-1)^{u_0}(u_0+1)}{4^{u_0}(2u_0+1)}\pmod p.
\]
The square of this ratio is $-9$ or $2/9$, by Euler's criterion
for $2$, and $b$ is $1/8$ or $3/8$ in the two cases. We obtain
\[
 H_{4,p}(1)=T(a)\equiv
 \frac{p^2}{\binom n{u_0}^2}
 \begin{cases}1/3,&p\equiv5\bmod8,\\-3/2,&p\equiv7\bmod8\end{cases}
 \pmod {p^3}.
\]
Together with \eqref{eq:mid128} this proves the last assertion.
\end{proof}

\begin{corollary}\label{cor:universalhalf}
For any $a\in\Zp$, $p>3$, set
$F_a^*(u)={}_2F_1(a,1-a;1;u)$ and
$T_a(z)={}_3F_2(a,1-a,1/2;1,1;z)$. Then
\[
 \left.[(F_a^*)^2]_{<p}\right|_{u=1/2}
   \equiv \sum_{k<p}[z^k]T_a(z)\pmod {p^3}.
\]
Here $[\,\cdot\,]_{<p}$ retains degrees below $p$ in $u$.
If $n$ is the least residue of $-a$ modulo $p$ and $n$ is odd,
write $b=(p-n)/2$ and $h=(p-1)/2$. The common value is
\[
 \frac{(a+n)(a+n-p)}{4 b^2\binom hb^2}\pmod {p^3}.
\]
\end{corollary}
\begin{proof}
Clausen's identity gives $(F_a^*)^2=T_a(4u(1-u))$. For $h<k<p$
the coefficient of $T_a$ has a factor $p$ from $(1/2)_k$ and at least
one more from $(a)_k(1-a)_k$, since their cutoffs sum to $p-1$.
The residue calculation in \eqref{eq:mid128} is independent of $a$.
For the second assertion use the interpolation in the same proof
with the present $n$, leaving $(a+n)(a+n-p)$ unevaluated. The point
$b$ is precisely the positive representative of $-n/2$ in $[1,h]$.
\end{proof}

\subsection{Two remaining weights at bases 16 and \texorpdfstring{$-12$}{-12}}\label{sun22:aims}

We now prove \cite[Conjectures~6.1 and 6.5]{SunAIMS}. We use Sun's
binomial expansions, writing $C_j=\binom{2j}j$,
\[
 S_k=\sum_{2j\le k}\binom k{2j}4^{k-2j}C_j^2,\qquad
 W_k=\sum_{3j\le k}\binom k{3j}(-3)^{k-3j}C_j\binom{3j}j .
\]
For an odd prime $p$ put $h=(p-1)/2$, $q_a=(a^{p-1}-1)/p$ for
$p\nmid a$, $g=\binom h{\lfloor p/4\rfloor}^2$ and
\[
 L(b)=\sum_{k<p}\frac{C_k S_k}{(k+1)b^k},\quad
 U=\sum_{k<p}\frac{C_k S_k}{16^k},\quad
 B(Y,b)=\sum_{k<p}\frac{C_k Y_k}{(2k-1)b^k}.
\]
Here $b$ is a $p$-adic unit. Both weights are integral before
reduction since $C_k/(k+1)$ is a Catalan number and
$C_k/(2k-1)=2C_{k-1}/k$ for $k>0$, with value $-1$ at $k=0$.

\begin{theorem}\label{sun22:weights}
Modulo $p^2$ one has
\[
\begin{array}{c|cc}
 & L(16)\equiv U & B(S,16)\\ \hline
p=x^2+4y^2\equiv1\pmod4 &4x^2-2p&0\\
p\equiv3\pmod4&0&-(1+p(2-q_2))g
\end{array}
\]
and, for $p>3$,
\[
 B(W,-12)\equiv
 \begin{cases}
  0,&p\equiv1\pmod3,\\
  -2(2p+1)\binom{\lfloor2p/3\rfloor}{\lfloor p/3\rfloor}^{\!2},
       &p\equiv2\pmod3 .
 \end{cases}
\]
For $t\in\Zp$ one also has
\[
 L(16+pt)-L(16)\equiv\frac{p^2t^2}{512}
 \begin{cases}
 -2x^2,&p\equiv1\pmod4,\\
 g/2,&p\equiv3\pmod4
 \end{cases}
 \pmod{p^3}.
\]
\end{theorem}

For $p>3$, Mao \cite[Theorems~1.2 and 1.4]{s22Mao} already
obtained the two $B$ values, $U$ and the first moment used below.
We give a common derivation, including the Catalan weight and the
change of base. We make no priority claim for these formulas.

\begin{proof}
Write $H_j=\sum_{i=1}^j1/i$ for $0\le j<p$ and $[i]$ for the least
nonnegative residue. Modulo $p$ we have $H_{p-1-j}=H_j$ by reflection,
$H_h=-2q_2$ by expanding $2^p-2$ with
$\binom pi/p\equiv(-1)^{i-1}/i$ for $0<i<p$, and
$H_{\lfloor h/2\rfloor}=3H_h/2$ by reflecting the odd indices up to
$h$ into the even indices above $h$.
For $0\le l\le h$ put $v_j=\binom lj\binom{p-1-l}j$. In
$\mathbb F_p(z)$ we use
\begin{equation}\label{sun22:fractions}
 F_l(z)=\sum_{j=0}^l\frac{v_j}{z+j}
       =(-1)^l\frac{\prod_{i=1}^l(z-i)}{\prod_{j=0}^l(z+j)}.
\end{equation}
Indeed the residues are $(-1)^j\binom lj\binom{l+j}j=v_j$ and both
sides vanish at infinity. Differentiating $(z+u)F_l(z)$ at $-u$
gives the regular part
$v_u(2H_u-H_{l+u}-H_{l-u})$. For $l=h$ this is
$2f_u(H_u-H_{h-u})$ with $f_u=\binom hu^2$.

\emph{The Catalan truncation.}
Set $X=1/2$, $M=h+1$ and
$T_J=2\sum_{k=J}^{p-1}(-1)^k\binom X{k+1}\binom kJ$.
Since $2(-1)^k\binom X{k+1}=C_k/(4^k(k+1))$,
$L(16)=\sum_{j=0}^h C_j^2 T_{2j}/16^j$. For even $0\le J<p$ we claim
\begin{equation}\label{sun22:kernel}
 T_J\equiv s_J+p(H_J-H_{[h-J]})\pmod{p^2},\qquad
 s_J=\begin{cases}1,&J\le h,\\-1,&J>h.\end{cases}
\end{equation}
For any nonintegral $Y$ and $0\le r\le n$ the alternating binomial sum is
\[
 \sum_{k=r}^n(-1)^k\binom Yk\binom kr
 =(-1)^n(Y-n)\binom Yn\frac{\binom nr}{Y-r}.
\]
This follows by extracting $\binom Yr$ and summing
$(-1)^i\binom{Y-r}i$. Multiply $\sum_{J<p}T_J t^J$ by $1+t$ to
obtain $2(1-\sum_{i=0}^p(-1)^i\binom Xi(1+t)^i)$. Apply the sum
with $n=p$ and divide by $1+t$. For even $J$ the coefficient is
\[
 D_J=2+2A'\sum_{i=0}^J\frac{(-1)^i\binom pi}{X-i},
 \qquad A'=(X-p)\binom Xp=-\frac{C_p}{2\cdot4^p}
 \equiv-\frac14+\frac{p q_2}2\pmod{p^2},
\]
as $C_p/2=\prod_{i=1}^{p-1}(1+p/i)\equiv1\pmod{p^2}$.
Use $D_J$ also for odd indices in this calculation. We have
$D_0\equiv1-pH_h$. For $1\le i<p$, $i\ne M$, its increment is
$p(1/i+1/(M-i))$ modulo $p^2$. The exceptional increment is
\[
 \frac{4A'}M\prod_{i=1}^{M-1}(1-p/i)
 \equiv-\frac1M\equiv-2+2p\pmod{p^2}.
\]
The expression on the right in \eqref{sun22:kernel} has precisely
these increments, including $-2+p/M$ at $M$ because $H_{p-1}=H_0$
modulo $p$. This proves the claim.

In $\mathbb F_p$, $H_{[h-2j]}=H_{[h+2j]}$. Taking the difference
of harmonic sums cyclically, with zero increment from $p-1$ to $0$,
gives
\[
 \sum_{j=0}^h f_j(H_{2j}-H_{[h-2j]})
 =-\sum_{r=1}^h\ \sum_{\substack{j=0\\p\nmid 2j+r}}^h\frac{f_j}{2j+r}
 =-\sum_{0\le2j<h} f_j(H_{h-j}-H_j).
\]
Indeed for $r$ even the inner sum is $F_h(r/2)/2=0$. For $r=2a+1$
we have $r/2=-(h-a)$ and half the regular part is
$f_a(H_{h-a}-H_a)$. Now
\[
 C_j^2/16^j=\binom{h-p/2}j^2
 \equiv f_j(1-p(H_h-H_{h-j}))\pmod{p^2}.
\]
In the signed part of \eqref{sun22:kernel}, pairing $j$ with $h-j$
for $2j<h$ leaves $p f_j(H_{h-j}-H_j)$, exactly cancelled by the
harmonic sum. Only the centre can survive. Thus $L(16)$ vanishes
modulo $p^2$ for odd $h$ and equals $f_{h/2}(1-pq_2)$ modulo $p^2$
for even $h$. For $x\equiv1\pmod4$ the evaluation
$\binom h{h/2}\equiv(1+pq_2/2)(2x-p/(2x))\pmod{p^2}$ of
\cite{aiCDE} gives the stated value for either sign of $x$.

\emph{Two specializations of the same rational sum.}
Set $N=p-1$, $A=(X-N)\binom XN=C_N/(2\cdot4^N)$ and
$A_-=(-X-N)\binom{-X}N=-p\binom{2p-1}{p-1}/(2\cdot4^N)$.
From $C_N/p=\binom{2p-1}{p-1}/(2p-1)$ we have
\[
 2A/p\equiv-1+p(2q_2-2),\qquad
 -2A_-/p\equiv1-2pq_2\pmod{p^2}.
\]
Write $d_j=C_j^2\binom N{2j}/16^j$. Applying the alternating sum
at $X$ and $-X$, respectively, gives
\[
 B(S,16)=\frac A2\sum_{j=0}^h\frac{d_j}{j-1/4},\qquad
 U=-\frac{A_-}2\sum_{j=0}^h\frac{d_j}{j+1/4},
\]
since $C_k/(2k-1)=-(-4)^k\binom Xk$. Here
$d_j/f_j\equiv1-p(H_h-H_{h-j}+H_{2j})\pmod{p^2}$.
If $p=4r+1$, then $-1/4=r$ in $\mathbb F_p$, a zero of $F_h$.
This gives $B(S,16)\equiv0$. In $U$ the pole is $j=r$ with
$j+1/4=p/4$ and regular part zero by symmetry. Hence
$U\equiv(1-2pq_2)d_r\equiv(1-pq_2)f_r\pmod{p^2}$.
If $p=4r-1$, then $1/4=r$ is a zero of $F_h$ and $U\equiv0$.
The pole in $B(S,16)$ is $j=r$ with $j-1/4=p/4$, giving
\[
 B(S,16)\equiv(2A/p)d_r+A f_r/r\pmod{p^2}.
\]
Now $H_{2r}=H_h+2$, $H_{r-1}=3H_h/2$ modulo $p$ and $f_r=g$,
so $d_r/g\equiv1-p(2-q_2)\pmod{p^2}$. Substitution proves the
second row, also for $p=3$.

For the variation of $L$, the coefficient of $-pt/16$ is
$U-L(16)$, zero modulo $p^2$. The coefficient of $(pt/16)^2$
is $V/2$ with $V=\sum_{k<p}k C_k S_k/16^k$. Modulo $p$ replace
$C_k/4^k$ by $(-1)^k\binom hk$. Use
$k\binom k{2j}=2j\binom k{2j}+(2j+1)\binom k{2j+1}$.
The alternating transform of $\binom ki$ vanishes unless $i=h$,
when it equals $(-1)^h$. Thus $V\equiv(-1)^h h g\pmod p$,
which gives the third digit as asserted.

\emph{The step of length three.}
For $p>3$ set $l=\lfloor p/3\rfloor$ and
$e_j=(-1)^j C_j\binom{3j}j\binom N{3j}/27^j$. The same alternating
sum gives
\[
 B(W,-12)=\frac A3\sum_{j=0}^l\frac{e_j}{j-1/6}.
\]
Here $e_j\equiv v_j\pmod p$ since
$C_j\binom{3j}j/27^j=\binom{-1/3}j\binom{-2/3}j$ and the two
parameters reduce to $l,N-l$ in some order. For $p=6m+1$ the
point $-1/6=m$ is a zero of $F_l$, proving the first case.
If $p=6u-1$, then $l=2u-1$, $h=3u-1$. Write
$D=\binom{4u-1}{2u-1}^2$. Separating $j=u$ before reduction gives
\begin{equation}\label{sun22:third}
 B(W,-12)\equiv(2A/p)e_u+(A/3)v_u(2H_u-H_h-H_{u-1})\pmod{p^2}.
\end{equation}
We evaluate $e_u$ through the next digit. Put $T=H_h-H_l$ and
\[
 P=\frac{(2u-1)!^2}{(u-1)!(3u-1)!},\qquad
 E=\frac{(3u-1)!^2}{(2u-1)!(4u-1)!}.
\]
Cancelling factorials and using $\binom N{3u}\equiv
(-1)^{3u}(1-pH_{3u})$ gives
\[
 e_u/D\equiv\frac{12}{27^u}P^3E^2(1-pH_{3u})\pmod{p^2}.
\]
Separate even and odd factors in $(2u-1)!$ and replace $2i-1$
by $p-2(3u-i)$ to get $P\equiv(-1)^u2^{2u-1}(1-pT/2)$.
Pairing $r=2u,\ldots,3u-1$ with $p-r$ gives
$E\equiv(-1)^u(1+pT)$ modulo $p^2$. The resulting prefactor
$12(-1)^u2^{6u-3}/27^u$ equals $2(1+p(q_2-q_3/2))$ modulo
$p^2$ since $(-1)^u3^{3u-1}\equiv1+pq_3/2$. Its square before
taking the sign is $3^{p-1}$ and quadratic reciprocity gives
$(3/p)=(-1)^u$.

For clarity, $H_l=-3q_3/2$ modulo $p$ follows by taking a primitive
cube root $\omega$ and expanding
$(1-\omega)^p/(1-\omega^p)=(-1)^u3^{3u-1}$ in
$\mathbb Z_{(p)}[\omega]$. This gives
$\sum_{i=1}^{p-1}\omega^i/i=-(1-\omega^2)q_3/2$ modulo $p$.
Reflection $i\mapsto p-i$ pairs the class $1\bmod3$ with itself
and exchanges classes $0,2$, so the same sum is
$(1-\omega^2)H_l/3$. The factor $1-\omega^2$ is a unit. Hence
\[
 e_u/D\equiv2(1+p(q_3/4-H_{3u}))\pmod{p^2}.
\]
Separating the odd terms of $H_l$ as above gives
$2H_l=H_{u-1}-H_h+H_l$ modulo $p$. Thus
$2H_u-H_h-H_{u-1}=12-3q_3/2$ and $H_{3u}=H_h+2$ modulo $p$.
After division by $D$ the terms of \eqref{sun22:third} are
$-2-pq_3/2$ and $-4p+pq_3/2$ modulo $p^2$. Their sum proves
the last remaining case, including $p=5$.
\end{proof}

\section{A change of parameter at thirty-six CM values}\label{sec:gtransfer}

We treat \cite[Conjectures~3.4--3.6]{SunB} together. The coordinate
$z$ at which the untwisted sum is evaluated is rational. The two
elliptic curves above it need not have the same endomorphism ring.

Use the notation of Section~\ref{sec:advances} for $e=3,4,6$,
$N_e=4d$, and $C_k=\binom{2k}k$. Define
\[
 G_n^{(e)}=\sum_{k=0}^n\binom nk(-1)^kd^{n-k}P(k),\qquad
 L(v)=\sum_{n\ge0} C_n G_n^{(e)}v^n.
\]
These are Sun's binomial transforms \cite[\S3]{SunB}.
Write $H=H_e$ as in Section~\ref{sec:aims}, and use a subscript $p$
for truncation to degrees $0,\ldots,p-1$ in the argument shown.
Put $v=1/m$, $z=N_e/(N_e-m)$, so $1-z=(1-N_ev)^{-1}$. At $v=0$,
\begin{equation}\label{eq:gtwist}
 L(v)=\sqrt{1-z}\,H(z),\qquad
 H(z)=\sum_{k\ge0} C_k P(k)(z/N_e)^k .
\end{equation}
Indeed $(k+1/2)_j/j!$ is the ratio
$4^{-j} C_{k+j}\binom{k+j}k/C_k$. Sum in $j$ first and take
the root with constant coefficient one.

\begin{theorem}\label{th:gt}
For every prime $p>3$ and every entry $m$ of Table~\ref{tab:gcm}
with $p\nmid m(m-N_e)$ one has
\begin{equation}\label{eq:gcm}
 \sum_{k=0}^{p-1}\frac{C_kG_k^{(e)}}{m^k}
 \equiv
 \left(\frac{m(m-N_e)}p\right)
 \sum_{k=0}^{p-1}\frac{C_kP(k)}{(N_e-m)^k}\pmod{p^2}.
\end{equation}
\end{theorem}

\begin{table}[htbp]
\caption{Bases in \cite[Conjectures~3.4--3.6]{SunB}. Each $m$ is followed
by the absolute discriminant or discriminants of its CM orders.}
\label{tab:gcm}
\centering\small
\begin{tabular}{rr@{\quad}rr@{\quad}rr}
\multicolumn{2}{c}{$e=3$}&\multicolumn{2}{c}{$e=4$}&
\multicolumn{2}{c}{$e=6$}\\
$m$&$|\Delta|$&$m$&$|\Delta|$&$m$&$|\Delta|$\\\midrule
-3267&60&-24591257600&232&-16579647&28\\
-1350&48&-2508800&88&-285768&16\\
-108&24&-614400&72&-52272&12\\
44&11&-20480&40&-6272&8\\
100&8&-2048&24&5103&7\\
135&15&-392&4,16&34496&11\\
300&3,27&175&7&886464&19\\
1836&51&400&3,12&12289728&27\\
8748&75&1280&20&884737728&43\\
110700&123&4225&7,28&147197953728&67\\
27000108&267&12544&36&262537412640769728&163\\
&&83200&52&&\\
&&6635776&100&&\\
&&199148800&148&&\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The twisted truncation}
Let $\varphi$ denote the canonical Frobenius quotient as in
Lemma~\ref{ai:desc}, given at the cusp by $q\mapsto q^p$.
In the generic localization modulo $p^2$ put
\[
 \Xi=\left(\frac{1-z}{1-z^\varphi}\right)^{1/2},\qquad
 \bar\Xi=(1-z)^{(1-p)/2}.
\]
The specified reduction determines the root uniquely since $2$ is
invertible. In this localization we claim
\begin{equation}\label{eq:gttr}
     L_p(v)\equiv \Xi H_p(z)\pmod{p^2}.
\end{equation}
It matters here that the substitution in \eqref{eq:gtwist} precedes
truncation.

Indeed $H/H^\varphi\equiv H_p$ by \eqref{tag:N6.3} and the first row of
Lemma~\ref{ai:desc}. For $e=3,4$ the coordinate $z=4t(1-t)$ is the
Fricke quotient of the level $3,2$ parameter $t$, respectively
\cite[Table~4]{aiMaier}. For $e=6$ it is $1728/j$.
The Frobenius quotient commutes with the Fricke map, since the
prime-to-$p$ isogeny transports the canonical subgroup
\cite{aiBG,aiKM}. Thus $z^\varphi$ descends to the $z$-line
at both precisions, as does $\Xi H_p(z)$. We show that the latter
has no finite pole in $v$ and has degree at most $p-1$.

Pass to the cover with ordered two-torsion and write $l$ for the
Legendre parameter, $P_2=1-l+l^2$, $F_*=F_{2,p}(l)$.
For $e=3,4,6$ put $c=1+8t,1+3t,1$, respectively. By the identities
following \eqref{ai:periodtable}, $H^2=E_4/c$, and hence
\[
 \Xi H_p(z)\equiv F_*^2(\beta/\beta^\varphi)^{1/2},\qquad
 \beta=P_2(1-z)/c,
\]
where the root is selected as in \eqref{ai:psi}. We use the local
pole bound of \eqref{ai:legendre}. The correction modulo $p$ to a
$p$th power, after division of its difference by $p$, has at most
a simple pole at a zero of $\bar F_*$ and is regular elsewhere
away from the cusps. The bound holds for every regular coordinate
on the cover by the same \'etale lifting argument as in
Lemma~\ref{ai:desc}. At a point where $\beta$ is a unit, expansion of
the square root thus gives a regular expression. In particular this
holds above $j=0$ for finite $t$ with $c=0$ since $P_2$ and $c$
then both have simple zeros. At the cusps $z=0$ regularity follows
from the series expansion and descent.

We give the other orders explicitly. At $z=1$, $1-z$ has order two
on the ordered cover. For $e=3,4$ this follows from $1-z=(1-2t)^2$
with $t$ unramified there. For $e=6$ use the double zeros of $j-1728$
in the Legendre coordinate. Thus $\beta$ has a double zero.
Locally let $\beta=b^2$ after an unramified extension of constants
and extraction of the square root of a unit. Writing
$b^\varphi=b^p+p b_1$ gives, up to the choice of sign,
\[
 F_*^2\,b^{1-p}(1-p b_1/b^p).
\]
Since $\bar F_*^2\bar b_1$ is regular, the pole order is at most
$2p-1$. A pole downstairs has twice its order upstairs, so the
order downstairs is at most $p-1$.

At $z=\infty$ the pole orders of $z$ are $6,4,3$ for $e=3,4,6$,
respectively, and $\beta$ has pole order two in each case.
Compare $j_3(t)$ and $j_4(t)$ of Section~\ref{ai:fiveperiods} with
$j_2(l)$. At $t=\infty$, $j_3$ has a simple zero and $j_4-1728$
a simple zero, whereas $j_2$ vanishes to order three and $j_2-1728$
to order two at their respective zeros. Hence $t$ has pole order
three or two. In the first case $P_2$ vanishes simply, in the second
it is a unit. For $e=6$ use $z=1728/j_2$. These calculations remain
valid for $p>3$, with $P_2/c$ interpreted by cancellation at
the common zeros. Write $\beta=b^{-2}$, with $b$ vanishing simply.
The expression is $F_*^2(b^{p-1}+p b_1/b)$ up to sign. The possible
simple pole cannot descend since the ramification index is at least
three. All order arguments may first be made modulo $p$, then after
subtracting a lift in the downstairs coordinate and dividing by $p$.
The local parameters at $z=1,\infty$ are defined by the same
divisors before reduction, so the bounds apply to both digits.

The quotient is therefore a polynomial of degree at most $p-1$ in $v$
modulo $p^2$. Its cusp expansion is $L(v)/L(v^\varphi)$ and
$v^\varphi$ starts in degree $p$. This proves \eqref{eq:gttr}.

\subsection{CM specialization}
\begin{proof}[Proof of Theorem~\ref{th:gt}]
For $e=3,4$ eliminate $t$ between $t(1-t)=z/4$ and $j=j_e(t)$,
using the rational functions of Section~\ref{ai:fiveperiods}.
For $e=6$ use $j=1728/z$. The monic irreducible factors obtained in
$j$ are the ring class polynomials for the discriminants $-|\Delta|$
in the table. For instance $m=300$ in signature three gives
$j=0,-12288000$. The script \texttt{cm\_transfer.py} forms the
resultants over $\Q$ and compares every coefficient with the Hilbert
class polynomial for the indicated order. For the class polynomial
criterion see \cite[Ch.~3]{doCox}. No prime $p>3$ dividing an order
conductor is admissible in its row. The only possible such prime
is $5$ for $75$ or $100$, and in both cases $5\mid m-N_e$.

All $j$-values are integral, so we may pass to a field of good reduction.
At an ordinary prime a CM curve whose order is maximal at $p$ is
its canonical lift. Indeed the completed order acts by the two projections
on the connected and \'etale parts of the ordinary $p$-divisible group.
The idempotents split the extension. The Serre--Tate description of
the canonical lift and functoriality with prime-to-$p$ level structure
give the assertion \cite{doKat,aiBG}. Consequently the value of
$z^\varphi$ is the Frobenius conjugate of $z$, hence $z$ itself.
The square of $\Xi$ is one and its reduction is
$(1-z)^{(1-p)/2}=(\frac{m(m-N_e)}p)$ in $\Fp$.

At a supersingular prime $\bar F_*$ vanishes. Both $\beta$ and
$P_2/c$ are units since $z,1-z$ are units. Before specializing,
apply the same expansion to $F_*^2(\beta/\beta^\varphi)^{1/2}$
and to the corresponding expression with $\beta$ replaced by $P_2/c$.
The terms of order zero contain $F_*^2$ and vanish modulo $p^2$.
Each first correction has a factor $p$ and still has at least one
zero modulo $p$ after cancellation of a possible simple pole.
Thus both sides vanish modulo $p^2$. This proves \eqref{eq:gcm}
without evaluating a meromorphic factor at a pole.
\end{proof}

\section{The fourth Franel numbers at discriminant \texorpdfstring{$-15$}{-15}}\label{sec:franel}

For a prime $p>3$ put $\epsilon=(\frac p3)$, $f_n=\sum_{k=0}^n\binom nk^4$ and $h_n=\binom{2n}n^2\binom{3n}n$. Let $F,H$ be their generating series and $f,h$ their truncations to degrees $0,\ldots,p-1$.
\begin{theorem}[{\cite[Conjecture~6.10]{Sun15}}]\label{thm:franel-four}
For every prime $p>3$,
\[
                   f(1)\equiv \epsilon\,h(-1/27)\pmod {p^3}. \tag{F1}\label{tag:F1}
\]
\end{theorem}
Both sides are $120$ modulo $125$ for $p=5$. Henceforth $p>5$. At primes split in $\mathbb Q(\sqrt{-15})$ we prove that the correction to the Frobenius quotient vanishes at $1$. At inert primes we compute it and compare the second derivatives of two truncations.

\subsection{Two shifts of the binomial coefficient}

Put $D=t\,d/dt$, $P=1-12t-64t^2$, $W=-4t-60t^2$. Use the operator for the sequence $s_{10}$ of \cite[\S9.12]{Beukers},
\[
\begin{gathered}
 L(D)=D^3-t A(D)-t^2 B(D),\\
 A(z)=2(2z+1)(3z^2+3z+1),\qquad B(z)=4(z+1)(4z+3)(4z+5).
 \end{gathered}
\]
Define polynomials $a,b,v$ of degrees below $p$ by
\[
 \begin{split}
 K_n(X,Y)&=\sum_{k=0}^n
 \left(\frac{(1+X)_n}{(1+Y)_k(1+X-Y)_{n-k}}\right)^4,\\
 \sum_{n<p}K_n(X,0)t^n&= f+aX+bX^2+O(X^3),\\
 \sum_{n<p}K_n(0,Y)t^n&= f+20vY^2+O(Y^3).
 \end{split}                                                     \tag{F2}\label{tag:F2}
\]
These polynomials are $p$-integral. For $n\ge2$, through total degree two in $X,Y$, we have
\[
 (n+X)^3 K_n=A(n+X-1)K_{n-1}+B(n+X-2)K_{n-2}.
\]
Here is a telescoping certificate. Write $u=n+X$, $z=u-k-Y$. Extend the sums through $k=n$, divide the difference termwise by the summand of $K_n$ and multiply by $u^4(u-1)^3$. The result is
\[
\begin{aligned}
 &u^7(u-1)^3-A(u-1)(u-1)^3z^4-\frac{B(u-2)}{u-1}z^4(z-1)^4\\
 &\hspace{2cm}=z^4 Q(z-1)-(u-z)^4Q(z),
 \end{aligned}
\]
where
\[
\begin{aligned}
 Q(z)={}&-(u-1)^3(u^3+4u^2z+10uz^2+20z^3)\\
        &-2(3u-5)(4u-3)z^4-4(4u-3)z^5 .
 \end{aligned}
\]
The ratio of successive summands is $z^4/(k+1+Y)^4$. After summation, the boundary terms and the extra terms at $k=n-1,n$ contain a fourth power of $Y$ or $X-Y$. For $n=1$ one has $K_1(X,0)=2+4X+6X^2+O(X^3)$ and $[t]v=1$. In particular $L(D)F=0$.

Here and in the next subsection we work over $\mathbb F_p$. We claim
\[
 \deg f\le\lfloor3(p-1)/4\rfloor,\qquad
 \deg v\le\lfloor(p-3)/4\rfloor,\qquad \deg(fv)\le p-2.              \tag{F3}\label{tag:F3}
\]
Indeed, modulo $Y^3$,
\[
 K_n(0,Y)=(n!)^4\sum_{k\in\mathbb F_p}(1+k+Y)_{p-1-n}^{\,4}.
\]
For $k\le n$ use $(1+Y)_{p-1}=Y^{p-1}-1$. Terms with $k>n$ contain $Y^4$. The full sum on the right is invariant under $Y\mapsto Y+1$, so it is a polynomial in $Y^p-Y$. Power sums over $\mathbb F_p$ bound its degree in $Y$ by $4(p-1-n)-(p-1)$. A nonzero coefficient of $Y^2$ requires degree at least $2p$. This proves \eqref{tag:F3}. The recurrences then give $Lf=0$, $Lv=t$, since the degree bounds eliminate the upper boundary terms.

\smallskip\noindent\textit{Symmetry at $1$.}
For $i+j+k=p-1$ the fourth power of $(p-1)!/(i!j!k!)$ is symmetric. Put $n=i+j$. The same product $(1+X)_{p-1}$ transforms $\sum_{n<p}K_n(X,0)$ into
\[
 \sum_{i+j+k=p-1}
  \left(\frac{(p-1)!}{i!\,(1+X)_j(1-X)_k}\right)^4 \pmod{X^3}.
\]
Permuting the indices gives the same expression for $\sum_{n<p}K_n(0,X)$. Consequently
\[
            a(1)=0,\qquad b(1)=20v(1),\qquad (Df)(1)=-2f(1)/3.    \tag{F4}\label{tag:F4}
\]
The last identity follows by averaging $i+j$ over the three permutations.

\subsection{A quadratic identity in characteristic \texorpdfstring{$p$}{p}}

For columns of length three define a symmetric form
\[
 J(U,V)=P(U_0 V_2+U_2 V_0-U_1 V_1)
       +\tfrac12(DP)(U_0 V_1+U_1 V_0)+W U_0 V_0 .
\]
Write $J(g,h)$ for its value on $(g,Dg,D^2g)^t,(h,Dh,D^2h)^t$. Expanding gives
\[
 D J(g,h)=gLh+hLg.                                               \tag{F5}\label{tag:F5}
\]
In particular $J(F,F)=0$ in characteristic zero. Over $\mathbb F_p$ one also has $J(f,f)=0$. Its derivative vanishes, its degree is less than $2p$ and the only coefficient left to check, at $t^p$, differs from that of the full series by $-2p^2f_p$.

Form $Y=f+Xa+X^2c$ with
\[
                    c=b-6v+16t^p v .
\]
We claim $L(D+X)Y=0$ modulo $X^3$. By \eqref{tag:F2}, $-6v$ removes the error at degree one. At degree $p+1$, before adding $16t^pv$, the error is $-B(p-1+X)[t^{p-1}](f+Xa+X^2(b-6v))=-16X^2$. Indeed
\[
 [t^{p-1}]a=4\sum_{j=0}^{p-1}(H_{p-1}-H_j)=-4,\quad
 H_j=\sum_{s=1}^j1/s,\quad H_0=0.
\]
Since $Lv=t$, the only possible remaining error is $(e_1X+e_2X^2)t^p$.

Set $U_i=[X^i](Y,(D+X)Y,(D+X)^2Y)^t$ for $0\le i\le2$, and $G_{ij}=J(U_i,U_j)$. The calculation of \eqref{tag:F5} with independent shifts in the two arguments gives
\[
 D G_{ij}=t^p(e_i U_{j,0}+e_j U_{i,0})-G_{i-1,j}-G_{i,j-1},
\]
with $e_0=0$ and negative indices interpreted as zero. Comparing $t^p$ in $DG_{01}=e_1t^pf$ gives $e_1=0$. Since $\ker D$ and $\operatorname{im} D$ meet only at zero, $DG_{11}=-2G_{01}$ and $DG_{01}=0$ imply $G_{01}=0$. Then $DG_{02}=e_2t^pf$ gives $e_2=0$. Now $G_{02}$ and $G_{11}$ are constant under $D$. Applying the same argument to $DG_{12}=-G_{02}-G_{11}$ and $DG_{22}=-2G_{12}$ gives
\[
 G=\begin{pmatrix}0&0&\mu\\0&-\mu&0\\\mu&0&\nu\end{pmatrix},
 \quad \mu,\nu\in\mathbb F_p[t^p],\qquad \mu(0)=1,\quad \nu(0)=0.
\]
By \eqref{tag:F3}, $\deg\mu,\deg\nu\le2p$, since both degrees are multiples of $p$ below $3p$. For the matrix $M$ with columns $U_i$, the identity $G=M^tJM$ gives $(\det M)^2=(\mu/P)^3$. Both simple zeros of $P=(1-16t)(1+4t)$ must have odd multiplicity in $\mu$, hence multiplicity at least $p$. Thus $\mu=P^p$.

The upper left entry of $J^{-1}=MG^{-1}M^t$ gives
\[
                  \mu(2fc-a^2)=\nu f^2 .
\]
Suppose a root $\xi$ of $P$ does not annihilate $\nu$. The order $m$ of $f$ there must be at least $(p+1)/2$. Since $Lf=0$ and $m<p$, the lowest order term gives $m(m-1)(m-1/2)=0$ in $\mathbb F_p$, using $3DP/2$ as the coefficient of $D^2$. Hence $m=(p+1)/2$. Then $2fc-a^2$ has order one, impossible since $fc$ has order greater than one and $a^2$ has even order or vanishes identically. Therefore both roots annihilate $\nu$, so $\mu\mid\nu$ since $\nu\in\mathbb F_p[t^p]$. The degree bound and $\nu(0)=0$ give $\nu=0$. We have proved
\[
 2fc=a^2,\qquad G_{02}=P^p,\qquad G_{11}=-P^p,\qquad
 [t^p]J(f,v)=-4.                                                \tag{F6}\label{tag:F6}
\]
The last identity follows by comparing $t^{2p}$ in $G_{02}$, where only $16t^pJ(f,v)$ contributes by \eqref{tag:F3}. In particular \eqref{tag:F4} gives
\[
   f(1)v(1)=0,\qquad
   f(1)=0\ \Longrightarrow\
   \begin{cases}
    C\,v(1)=-5/2,\quad C=P(1)(D^2 f)(1),\\
    ((Da)(1))^2=1.
   \end{cases}                                                   \tag{F7}\label{tag:F7}
\]
Indeed $c(1)=30v(1)$, $P(1)=-75$, and in the second case $f(1)=(Df)(1)=a(1)=0$.

\subsection{Two modular coordinates and their relative scale}

Use the parameters of \cite[Appendices A and C, \S\S9.12 and 9.3]{Beukers}. For $q=e^{2\pi i\tau}$, $\partial=q\,d/dq$ and $\eta_j=\eta(j\tau)$, put
\[
 \begin{gathered}
 x=\eta_2\eta_{10}^3/(\eta_1^3\eta_5),\quad y=(\eta_3/\eta_1)^{12},
 \quad d=1+8x+20x^2,\\
 t=x(1+4x)(1+5x)/d^2,\qquad s=y/(1+27y)^2,\\
 T=F(t),\qquad U=H(s),\qquad P_H(s)=1-108s .
 \end{gathered}
\]
The normalization of the weight-two forms matters here. We use
\[
\begin{aligned}
 T&=\frac{-E_2(q)-2E_2(q^2)+5E_2(q^5)+10E_2(q^{10})}{12}
 =1+2q+10q^2+\cdots,\\
 U&=\frac{3E_2(q^3)-E_2(q)}2 .
 \end{aligned}
\]
The expression $(E_{2,2}+E_{2,5}-E_{2,10})/4$ printed in \cite[\S9.12]{Beukers} starts with $1-6q$ in that convention. We verify the normalization using the eta identity $t^3T^4=(\eta_1\eta_2\eta_5\eta_{10})^4$ in the same entry. For the proposed weight-two form on $\Gamma_0(10)$, comparison through $q^{24}$ suffices by the valence formula \cite[Ch.~3]{doDS}. Indeed the index is $18$, the weight is $8$, and the allowed pole divisor from $t^3$ has degree $12$ on $X_0(10)$. The constant term determines the fourth root. The four zeros of $t$ are the cusps, where the eta product to the fourth power has the same order as $t^3$. Thus on the Atkin--Lehner quotient the only zero of $T$ is the pole of $t$, with relative order $3/4$. The signs of $T$ under $w_2,w_5$ are $+,-$, respectively, as follows by writing $T=\partial\log((\eta_5\eta_{10}/(\eta_1\eta_2))^2)$ and permuting the factors.

We need the differential identities
\[
 \begin{gathered}
 \partial\log x=T\,b_x,\quad b_x=(1+4x)(1+5x)/d,\quad \partial\log y=U,\\
 \partial\log t=T\,a_x,\quad a_x=(1-20x^2)(1+10x+20x^2)/d^2,\\
 \partial\log s=U\,a_y,\quad
 a_y=(1-27y)/(1+27y),\qquad a_x^2=P(t),\quad a_y^2=P_H(s).
 \end{gathered}                                                   \tag{F8}\label{tag:F8}
\]
For the first identity the only possible poles of $(\partial\log x)/T$ are the two roots of $d$, each simple as a function of $x$. The elliptic index is two and $T$ vanishes to order three in the upper half-plane coordinate. Thus comparison of three coefficients suffices. The other identities follow by differentiation.

We also verify $T=F(t)$ independently of the identification of the Eisenstein series. Take $T$ as above, $\Omega=\partial\log t$. By \eqref{tag:F8}, $\Omega^2=T^2P$. Then $J(T,T)/T^2$, with $D=\partial/\Omega$, is a modular function of level ten. Indeed under a substitution with factor $j=c\tau+d'$, replacing $T$ by $j^2 T$ adds
\[
 4P\left(Dr+r^2+rD\log\Omega\right)=0,\qquad r=D\log j .
\]
The same calculation in transformed coordinates works at the cusps, where $t$ has a simple zero and the form is a unit. At each root of $d$ the function has pole order at most four in $x$, since $D$ preserves order there and $P,DP,W$ have poles of order at most four. Elsewhere only the four simple zeros of $a_x$ can contribute. There $DT,D^2T$ have poles of order at most one and three respectively, and $P$ has a double zero. Thus the pole divisor has degree at most twelve. The thirteen coefficients from $q^0$ to $q^{12}$ vanish by \eqref{tag:F2} and the expansions of $t,T$. Therefore $J(T,T)=0$ and \eqref{tag:F5} gives $LT=0$. The formal solution with constant term one is unique.

\smallskip\noindent\textit{A common point at both levels.}
Let $\delta=\sqrt{-15}$ have positive imaginary part and $\tau_*=(15+\delta)/60$. The matrices
$\left(\begin{smallmatrix}2&-1\\10&-4\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}1&0\\3&1\end{smallmatrix}\right)$ send $(5+\delta)/20$ and $(3+\delta)/6$ respectively to $\tau_*$. The first represents $w_2$ at level ten and the second belongs to $\Gamma_0(3)$. Hence $t_*=1$, $s_*=-1/27$ by \cite[\S\S9.12 and 9.3]{Beukers}. Put $R=T/U$ at the common level thirty. We require
\[
 R_*=\frac14\left(\frac{\pm1}{\sqrt{-3}}+\frac{\pm1}{\sqrt5}\right),\qquad
 \left.\frac{-\frac23\partial\log t-\partial\log R}{\partial\log s}\right|_*
 =-\frac4{15}.                                                  \tag{F9}\label{tag:F9}
\]
The choices of signs in the first expression do not affect the conclusions.

Here is the calculation. Define $B_{10}=E_4/T^2$, $C_{10}=E_6/T^3$, $B_3=E_4/U^2$, $C_3=E_6/U^3$. We have
\[
 \begin{aligned}
 d^3 B_{10}={}&1+260x+6400x^2+64000x^3+320000x^4+800000x^5+800000x^6,\\
 d^4 C_{10}={}&-(40x^2+12x+1)(100x^2+30x+1)\\
               &\qquad{}\cdot(40000x^4+28000x^3+6600x^2+520x-1),\\
 B_3={}&(1+243y)/(1+27y),\qquad C_3=(1-486y-19683y^2)/(1+27y)^2.
 \end{aligned}
\]
The denominators follow from the elliptic orders at the zeros of $T,U$. At level three $U$ has order two in the upper half-plane and $E_4$ has order one there. There is no pole at infinity in either coordinate. Thus it suffices to compare expansions through degrees $6,8,1,2$, respectively. Reduce $C_{10}^2/B_{10}^3=C_3^2/B_3^3$ by the fibre equations
\[
 g=400x^4+300x^3+95x^2+15x+1=0,\qquad 729y^2+81y+1=0,
\]
to obtain
\[
 y_*=(400x_*^3+300x_*^2+75x_*+6)/27,\qquad
 R_*=\left.\frac{C_3 B_{10}}{C_{10}B_3}\right|_*
     =-(320x_*^3+200x_*^2+50x_*+5)/3 .
\]
Reducing modulo $g$ gives $900R_*^4+15R_*^2+1=0$. By \eqref{tag:F8} and $R^2=B_3/B_{10}$,
\[
 \left.\frac{R(-2a_x/3+b_x x B_{10}'/(2B_{10}))-y B_3'/(2B_3)}
                 {a_y}\right|_*=-4/15 .
\]
This entire elimination takes place in characteristic zero.

\smallskip\noindent\textit{Reduction and derivatives.}
Lucas' theorem \cite{doLucas} gives $F(t)\equiv f(t)F(t^p)$ and $H(s)\equiv h(s)H(s^p)$ modulo $p$, using the multinomial expression for $h_n$. The $q$-expansion principle at level thirty \cite[\S1.6]{doKat} gives the identity of functions
\[
                       f(t)=R^{1-p}h(s)\pmod p .                  \tag{F10}\label{tag:F10}
\]
To justify specialization, $x,y$ are coordinates on the models with good reduction at $p\nmid30$, with cusps and elliptic points as in \cite[Appendix~A]{Beukers}. On this fibre both coordinates are finite, and the fibre equations and formulas for $t,s$ show that $d,1+27y$ are units. A cusp is excluded since $t,s$ are units. By the eta identities for $T,U$, including $sU^3=(\eta_1\eta_3)^6$, both sections are nonzero there and $R$ is a local unit. The projections to levels ten and three are unramified away from elliptic points and cusps. By \eqref{tag:F8}, $P(1)P_H(s_*)=-375$ guarantees local parameters on both sides. Thus one may differentiate \eqref{tag:F10} in a local coordinate using the ratios of differentials in \eqref{tag:F8}. The auxiliary denominators $B_i,C_i$ used in characteristic zero are unnecessary in the reduction.

By \eqref{tag:F9}, $R_*^{1-p}=\epsilon$ if $(\frac{-15}p)=1$, and $R_*^{p+1}=-\epsilon/30$ if $(\frac{-15}p)=-1$. In the second case $h(s_*)=0\bmod p$. Indeed, with $m=\lfloor(p-1)/3\rfloor$, Clausen's identity \cite[(16.12.2)]{doDLMF}
\[
 H\bigl(z(1-z)/27\bigr)
       =\left(\sum_{n\ge0}\frac{(3n)!}{(n!)^3}(z/27)^n\right)^2
\]
and Lucas' theorem identify $h(z(1-z)/27)$ modulo $p$ with the square of the inner series truncated through degree $m$. This last truncation is the Hasse invariant, with normalized differential, of the cubic family $Y^2+XY+(z/27)Y=X^3$ of \cite[\S2]{CDLNS}. It is also the coefficient of $X^{p-1}$ in $(4X^3+(X+z/27)^2)^{(p-1)/2}$, by expansion in powers of $4X^3$ and
\[
 4^r\binom{(p-1)/2}r\binom{p-1-2r}r\equiv\binom{2r}r\binom{3r}r\pmod p.
\]
Here $z=1/(1+27y)$, so the $j$-invariant is $(1+243y)^3(1+27y)/y$. The discriminant $(z/27)^3(1-z)$ is a unit. The point has complex multiplication of discriminant $-15$, since $\tau_*$ satisfies the primitive equation $30\tau_*^2-15\tau_*+2=0$. Deuring's reduction criterion \cite[Ch.~13, Theorem~12]{doLang} gives supersingularity at inert primes and ordinarity at split primes. Thus $h(s_*)$ is a unit in the latter case.

\subsection{The Frobenius polynomial at split and inert primes}

Use the formal inverse $q(t)$ to put $t^\sigma=t(q(t)^p)$, $\Psi=F(t)/F(t^\sigma)$. In both cases we prove the formal identity
\[
              \Psi\equiv u:=f+12p^2t^p v\pmod{p^3}.               \tag{F11}\label{tag:F11}
\]
First $L\Psi=0$ modulo $p^3$. Indeed for every series $Z(q)$ one has
\[
 L(FZ)=P F(D\log q)^3\partial^3 Z.
\]
This follows by the product rule, $LF=0$, $J(F,F)=0$ and $D\log q=1/(F\sqrt P)$ from \eqref{tag:F8}. Apply it to $Z(q)=1/T(q^p)$.

Also $Lu=0$ modulo $p^3$. The recurrence gives exactly
\[
 Lf=-p^3 f_p t^p-B(p-1)f_{p-1}t^{p+1}.
\]
Here $f_p\equiv2\bmod p^3$ because the interior terms are multiples of $p^4$, and $f_{p-1}\equiv\sum_{k<p}(1-4pH_k)\equiv-3p\bmod p^2$. Since $B(p-1)=64p^3-4p$, the second term is $-12p^2t^{p+1}$ modulo $p^3$, cancelled by $12p^2t^pLv$.

By the argument of \cite[Proposition~5.1(i)--(iii)]{Beukers} before the truncation step, there are polynomials $A_*,B_*$ such that
\[
 \begin{gathered} B_*\Psi\equiv A_*\pmod{p^3},\qquad B_*\equiv1\pmod p,\\
 \deg A_*\le d_0=\lfloor3p/4\rfloor,\quad
 \deg B_*\le d_1=\lfloor3(p+1)/4\rfloor .\end{gathered}
\]
These are $-T_{p,p}$ and $T_{p,p+1}$ in that notation. Assumption~II(4) there fails for $s_{10}$, as noted in \cite[Remark~1.14(2)]{Beukers}. We explain why the required part of the proof is independent of that hypothesis. In the Hecke product of \cite[(6)]{Beukers} the degree in $t$ of the coefficient at power $j$ is at most $\lfloor 3j/4\rfloor$ by the relative vanishing order of $T$. The factors corresponding to $(\tau+k)/p$ have constant term $p^2$. Through power $p-2$, each term contains at least two such constants. At power $p-1$ the terms with a single constant gain a further factor of $p$ by summing over the $p$th roots of unity. The leading coefficient reduces to one by Frobenius in the $q$-expansion. Dividing by the unit series $\Psi^p$ gives the displayed relation, and finite inversion makes $\Psi$ polynomial modulo $p^3$. By Lucas' theorem $\Psi\equiv u\bmod p$. The coefficients of $\Psi-u$ through degree $p$ vanish modulo $p^3$ since the coefficient of degree $p$ is $f_p-2$.

For the step from $p^j$ to $p^{j+1}$, $j=1,2$, assume $\Psi-u\equiv0\bmod p^j$. The polynomial $E=(\Psi-u)/p^j\bmod p$ satisfies $LE=0$ with zero coefficients through degree $p$. If nonzero, its lowest degree must be a multiple of $p$ by the leading operator $D^3$ at the origin, hence at least $2p$. On the other hand
\[
 E=(A_*-B_*u)/p^j\bmod p .
\]
Both $A_*$ and $B_*f$ have degree below $2p$. The term $12p^2B_*t^p v$ can be replaced modulo $p^3$ by $12p^2t^p v$, again of degree below $2p$. This contradiction proves \eqref{tag:F11}.

\smallskip\noindent\textit{Split primes.}
By \eqref{tag:F10}, $f(1)$ is a unit. By \eqref{tag:F7} and \eqref{tag:F11} the polynomial representing $\Psi$ takes the value $f(1)$ modulo $p^3$ at one. Since $B_*\equiv1$, identification of the unit root in \cite[Proposition~5.1 and Corollary~5.3]{Beukers} applies directly to $A_*/B_*$. To fix the sign we give the two roots explicitly. The reduced primitive positive forms of discriminant $-60$ are $(1,0,15)$ and $(3,0,5)$ by the reduction inequalities \cite[Ch.~1]{doCox}. Thus $p=X^2+15Y^2$ or $p=3X^2+5Y^2$. For level ten and $\alpha=(5+\delta)/20$ take respectively
\[
  (e,c,d')=(1,20Y,X-5Y),\qquad (5,-20X,5(X+Y)).
\]
Here $10|\alpha|^2=1$, $\operatorname{Tr}(\alpha)=1/2$, $|c\alpha+d'|^2=ep$ and we choose the unit embedding. The construction of \cite[Theorems~1.15 and 1.16]{Beukers} gives $(X+Y\delta)^2$ in the first class and $-(5Y-X\delta)^2/5=(3X+Y\delta)^2/3$ in the second. For level three at $\beta=(3+\delta)/6$ take $(1,6Y,X-3Y)$ and $(3,6Y,3X-3Y)$, with character $-1$ at $w_3$. The same specialization together with \cite[Corollary~6.2]{Beukers} gives $h(s_*)\equiv (X+Y\delta)^2$ or $-(3X+Y\delta)^2/3$ modulo $p^3$, respectively. The classes have $\epsilon=1,-1$ in that order, proving \eqref{tag:F1} at split primes.

\subsection{The third digit at inert primes}

Here $(\frac{-15}p)=-1$. By \eqref{tag:F10}, \eqref{tag:F4} and the unramified local coordinates, both truncations and their first derivatives vanish modulo $p$ on the fibre. Put $D_s=s\,d/ds$ and $C_H=P_H(s_*)(D_s^2h)(s_*)$. After two differentiations of \eqref{tag:F10} all lower order terms vanish there. By \eqref{tag:F8}--\eqref{tag:F9} the ratio of logarithmic derivatives is $D\log s=a_y/(Ra_x)$, so
\[
                C=R_*^{-p-1}C_H=-30\epsilon C_H\pmod p.         \tag{F12}\label{tag:F12}
\]
In particular $C,C_H$ are units by \eqref{tag:F7}.

\smallskip\noindent\textit{The Franel side.}
Return to the $p$-integral polynomials. By \eqref{tag:F5} and $Lu\equiv0\bmod p^3$, only degrees divisible by $p$ can survive in $J(u,u)$. Modulo $p^3$ we have $J(u,u)\equiv J(f,f)+24p^2t^pJ(f,v)$, of degree at most $2p$ by \eqref{tag:F3} for the second term. The coefficient at degree $p$ is $-2p^2 f_p\equiv-4p^2$ by comparison with $F$ and $v(0)=0$. At degree $2p$ the first term contributes
\[
 \bigl(-64(p-1)^2-128(p-1)-60\bigr) f_{p-1}^2\equiv36p^2 .
\]
The second contributes $-96p^2$ by \eqref{tag:F6}. Thus
\[
             J(u,u)\equiv-4p^2 t^p-60p^2 t^{2p}\pmod {p^3}.     \tag{F13}\label{tag:F13}
\]
At $1$ the only term of possible valuation one is $2P(1)u(1)(D^2u)(1)$, so $u(1)\equiv f(1)\equiv0\bmod p^2$.

For the first moment use $i+j+k=p-1$, $n=i+j$ and $w=((p-1)!/(i!j!k!))^4$. Now $\binom ni^4\equiv w(1+4pH_k)\bmod p^2$. By symmetry
\[
 (Df)(1)+\tfrac23 f(1)
 \equiv \tfrac{2p}3\sum w+4p\sum w(n+2/3)H_k\pmod {p^2}.
\]
The first sum vanishes modulo $p$. Also $(Da)(1)\equiv4\sum w(n+2/3)(H_k-H_j)\equiv6\sum w(n+2/3)H_k\bmod p$, since $H_n\equiv H_k$ and the three centred expressions in $i,j,k$ sum to zero modulo $p$. Thus \eqref{tag:F7} gives $((Df)(1)/p)^2=4/9\bmod p$. Dividing \eqref{tag:F13} by $p^2$ on the fibre yields
\[
 2C\left(\frac{f(1)}{p^2}+12v(1)\right)+75\frac49=-64,\qquad
               C\,\frac{f(1)}{p^2}=-\frac{56}3\pmod p,           \tag{F14}\label{tag:F14}
\]
since $Cv(1)=-5/2$.

\smallskip\noindent\textit{The signature-three side.}
The operator is $L_H=D_s^3-6s(3D_s+1)(2D_s+1)(3D_s+2)$. The form $J_H$ of \eqref{tag:F5} uses $P_H=1-108s$, $W_H=-24s$. Since $L_Hh=-p^3h_ps^p$ and $\deg J_H(h,h)<2p$, the same comparison at degree $p$ gives
\[
 J_H(h,h)\equiv-2p^2 h_p s^p\equiv-24p^2s^p\pmod {p^3}.
\]
Here $h_p\equiv12\bmod p$ by Lucas' theorem. In particular $h(s_*)\equiv0\bmod p^2$ since $C_H$ is a unit.

For the slope use \cite[Theorem~1 and Remark~2]{CDLNS}. Their remark extends the result to totally real singular moduli of absolute value at least one, including $\lambda=108s_*=-4$. To identify their algebraic coefficient $\mathcal A$, common to all primes, consider primes splitting completely in a finite normal field containing the CM data and $\mathcal A$. Outside finitely many exceptions these primes are ordinary and the theorem gives $h(s_*)+\mathcal A(D_s h)(s_*)=0\bmod p$. On the other hand logarithmic differentiation of \eqref{tag:F10} at these primes, followed by \eqref{tag:F4} and \eqref{tag:F9}, gives
\[
 \frac{(D_s h)(s_*)}{h(s_*)}=
 \left.\frac{-\tfrac23\partial\log t-\partial\log R}{\partial\log s}\right|_*
 =-\frac4{15}\pmod p .
\]
Chebotarev's theorem \cite[Theorem~VII.13.4]{doNeu} supplies infinitely many such primes. Hence $\mathcal A=15/4$ in characteristic zero by taking the norm of the difference. For each $p>5$ we have already checked good reduction, $\mathbb Q(\sqrt{1-\lambda})=\mathbb Q(\sqrt5)$ is unramified at $p$, and $\lambda,\mathcal A$ are rational units at $p$. Thus at inert primes the same theorem gives
\[
 h(s_*)+\tfrac{15}4(D_s h)(s_*)\equiv-(5/p)p\pmod {p^2}.
\]
Squaring the first derivative divided by $p$ and substituting in $J_H$ yields
\[
    2 C_H\frac{h(s_*)}{p^2}-5\frac{16}{225}=\frac89,\qquad
    C_H\frac{h(s_*)}{p^2}=\frac{28}{45}\pmod p.                   \tag{F15}\label{tag:F15}
\]
By \eqref{tag:F12}, $C\epsilon\,h(s_*)/p^2=-56/3$, precisely \eqref{tag:F14}. Since $C$ is a unit this proves \eqref{tag:F1}. No division by $7$ occurs, so the argument includes $p=7$ where both sides vanish modulo $7^3$.

\smallskip\noindent\textit{Checks.}
The companion script \texttt{verification/franel.py} verifies the polynomial certificate, the elimination in \eqref{tag:F9}, the modular expansions through $q^{37}$ and the eta identity through $q^{24}$. It tests \eqref{tag:F1} by recurrence at all $667$ primes from $5$ to $5000$, with direct double sums for $p<200$.

\section{A cubic trace for Domb numbers and the discriminant \texorpdfstring{$-3$}{-3}}\label{sec:domb}

Let $p>3$ be prime. Write $\theta=x\,d/dx$ and define
\[
 D_n=\sum_{k=0}^n\binom nk^2\binom{2k}k\binom{2n-2k}{n-k},
 \quad F(x)=\sum_{n=0}^{p-1}D_nx^n,\quad M_j(b)=(\theta^j F)(1/b).
\]
\begin{theorem}\label{thm:dombtrace}
For every such $p$ the Domb sums satisfy
\[
 \boxed{ M_0(-32)\equiv M_0(4)\pmod{p^3}. }                     \tag{D1}\label{tag:D1}
\]
If $p=6m+5$ and $C=\binom{(p-1)/2}{m}$, then
\[
 M_0(-32)\equiv M_0(4)\equiv -2M_0(16)\equiv
 \tfrac14 M_0(-2)\equiv \frac{p^2}{2C^2}\pmod{p^3}.             \tag{D2}\label{tag:D2}
\]
\end{theorem}
The trace argument below proves \eqref{tag:D1} independently of the splitting of $p$. We then prove \eqref{tag:D2}, complete the comparisons in \cite[Conjecture~6.3]{Sun15}, and compute the moments in \cite[Conjectures~3.3, 3.4 and 3.13]{Sun21}. The last two subsections supply the Franel term needed to finish both parts of \cite[Conjecture~4.15]{SunD}. Throughout this section splitting refers to $\mathbb Q(\sqrt{-3})$.

\subsection{The vanishing trace}

The classical Domb recurrence \cite[(1.3)--(1.4)]{Calderon} and its two hypergeometric transformations \cite[(2.4)--(2.5)]{doMaoLiu} suggest the following operators.
\[
 \begin{split}
 L_D &= \theta^3-2x(2\theta+1)(5\theta^2+5\theta+2)+64x^2(\theta+1)^3,\\
 L_H &= \delta^3-z(\delta+\tfrac12)(\delta+\tfrac13)(\delta+\tfrac23),
 \qquad \delta=z\,d/dz.
 \end{split}
\]
The recurrence gives the exact identity $L_D F=p^3x^p(-D_p+64xD_{p-1})$.
Set $B=1-\lambda x$, $z=c x^r/B^3$, $J=\theta z/z$ and $P=(1-4x)(1-16x)$. The double and simple roots of $z=1$ are denoted by $a,d$, respectively.
\[
\begin{array}{c|rr|rr|r}
r&\lambda&c&a&d&J\\ \hline
 1&16&-108&-1/32&1/4&(1+32x)/B\\
 2&4&108&-1/2&1/16&(2+4x)/B
\end{array}
\]
Substituting $\delta=J^{-1}\theta$ and applying the product rule gives, for any $f$,
\[
       L_H(Bf)=\frac{B(1-z)}{J^3 P} L_D f .                       \tag{D3}\label{tag:D3}
\]
For example the top coefficient on the left is $B(1-z)J^{-3}$. The other three coefficients follow by expanding $\delta^2=J^{-2}\theta^2-J^{-3}(\theta J)\theta$ once more and collecting powers of $\theta$.

Take the trace over the three roots of $B^3-cx^r/z=0$,
\[
                     T_r(z)=\sum_{x:\,z=c x^r/B^3} B(x) F(x).
\]
Symmetry and the unit leading coefficient of the cubic give $T_r\in\mathbb Z_{(p)}[1/z]$. At $z=0$ the unbounded branches have pole order $1/(3-r)$ in $z$, and all remaining branches tend to zero. Since $\deg(BF)\le p$, the degree in $1/z$ is at most $\lfloor p/(3-r)\rfloor$. Derivation commutes with trace over a separable function field extension, so \eqref{tag:D3} implies
\[
                           L_H T_r\equiv0\pmod{p^3}.
\]
To see that divisibility holds coefficientwise, first work over the local ring $\mathbb Z_{(p)}[z]_{(p)}$ with residue field $\mathbb F_p(z)$. In the free algebra of rank three defined by the cubic, $B,J,P$ are units. Indeed, none of their constant zeros satisfies the cubic for indeterminate $z$, even after reduction. Thus the trace of the factor multiplying $p^3$ is integral over this local ring and belongs to it. For a Laurent polynomial this is equivalent to coefficientwise integrality. This argument avoids division on the ramified fibre.

For $r=1$ the degree bound is $(p-1)/2$. Reading the coefficients of $L_HT_1$ from the lowest negative exponent upwards kills each coefficient of $z^{-j}$ in $T_1$ modulo $p^3$, since the diagonal entry $(-j)^3$ is a unit for these $j$. The coefficient of $z$ gives $-[z^0]T_1/9\equiv0$ as well. Hence
\[
T_1(z)\equiv0\pmod{p^3}\qquad\text{in }\mathbb Z_{(p)}[1/z].
                                                                    \tag{D4}\label{tag:D4}
\]
At $z=1$ the double root counts twice. Thus $T_1(1)=3F(-1/32)-3F(1/4)$, which proves \eqref{tag:D1}.

\subsection{The split evaluations}
For the connection with \cite[Conjecture~6.3]{Sun15} put
\[
 h_k=\frac{\binom{2k}k^2\binom{3k}k}{108^k},
 \qquad H(z)=\sum_{k=0}^{p-1}h_k z^k .
\]
We will prove $H(1)\equiv-p^2/(2C^2)\pmod{p^3}$ in the inert case. Together with \eqref{tag:D2} this gives the first chain $M_0(4)\equiv M_0(-32)\equiv(\frac p3)H(1)$. The second chain is required only in the split case. We record the modular data for that case.

Let $p=u^2+3v^2$, $\Delta=\sqrt{-3}$ with positive imaginary part, $X=u^2$, and choose the sign of $v$ so that $\pi=u+v\Delta$ is a $p$-adic unit. Then
\[
 A=4X-2p-\frac{p^2}{4X}\equiv\pi^2\pmod{p^3}
\]
because $\bar\pi=p/\pi$ and $\pi\equiv 2u\pmod p$. By \cite[Theorem~1.1]{doMaoLiu} and \eqref{tag:D1}, the three sums $M_0(4),M_0(16),M_0(-32)$ are congruent to $A$. We claim
\[
 M_0(-2)\equiv H(1)\equiv H(2/27)\equiv
 \sum_{k<p}\binom{2k}k^3 16^{-k}\equiv A\pmod{p^3}.
\]
Here $H(2/27)$ has denominator $1458^k$. In the notation of \cite[Theorems~1.15--1.16, \S\S9.1 and 9.3]{Beukers}, the points for $H(1)$ and the central binomial cube are $\Delta/3$ and $(1+\Delta)/4$. The pairs $(c,d)=(3v,u),(4v,u-v)$ give $c\tau+d=\pi$ with $e=1$ in both cases.

For clarity we derive the two other parameter values. Use the level-six coordinate $x$ of \eqref{tag:N6.2}. At $\tau=\Delta/3$ its projection $t_+=27x(1-x)^2/(1+3x)^3$ equals $1/2$ by \cite[\S8.2]{Beukers}. As $q=e^{-2\pi/\sqrt3}$ is real positive, the eta product $h_6=x/(1-9x)$ is positive. Thus $0<x<1/9$, which singles out $(7-4\sqrt3)/3$ from $(3x-1)(9x^2-42x+1)=0$. The second projection $t_-=27x^2(1-x)/(1-3x)^3$ equals $t_+(2\tau)$ by \eqref{tag:X3} below. Substitution gives $4t_-(1-t_-)=2/27$. At $2\tau$ take $(e,c,d)=(1,3v/2,u)$ if $v$ is even and $(3,3u/2,-3v)$ otherwise. Then $3|2\tau|^2=4$ and $c(2\tau)+d$ equals $\pi$ or $\Delta\pi$. The sign at $w_3$ is $-1$, so the square multiplied by the character and divided by $e$ is $\pi^2$.

The twisted Domb parameter $T=x/((1-x)(1-9x))$ for $\sum D_n(-T)^n$ has $T(\Delta/3)=1/32$. Fricke involution sends $T$ to $1/(64T)$ by its eta product \cite[\S9.7]{Beukers}. Hence $T(\alpha)=1/2$ for $\alpha=\Delta/6$. Apply \cite[Lemmas~2.6--2.7]{Calderon} to $12\alpha^2+1=0$ with $(e,s,d)=(1,v/2,u)$ for $v$ even and $(3,u/2,-3v)$ for $v$ odd. Then $\lambda=d+12s\alpha$ equals $\pi$ or $\Delta\pi$. For an explicit Hecke neighbour, choose $k\equiv-s/d\bmod p$, possible since $p\nmid d$. The matrix
\[
 \gamma=\begin{pmatrix}(d-12sk)/p&(s+dk)/p\\-12s&d\end{pmatrix}
\]
is integral of determinant $e$ by $d^2+12s^2=ep$. Its diagonal entries are divisible by $e$ and $\gamma\alpha=(\alpha+k)/p$. The Domb form in \cite[\S9.7]{Beukers} has sign $-1$ at $w_3$. Indeed the matrix with rows $(3,-2),(6,-3)$ fixes $(3+\Delta)/6$ where the eta product is nonzero, and its weight-two factor there is $-1$. Thus the unit root is $ep^2/(\chi(w_e)\bar\lambda^2)=\chi(w_e)\lambda^2/e=\pi^2$, giving the claimed value of $M_0(-2)$.

\subsection{A quadratic identity and the two negative bases}

Write $Q=-10x+64x^2$, $R=-4x+32x^2$. Direct differentiation gives
\[
 \mathcal B_D(f)=P\big(f\theta^2f-(\theta f)^2/2\big)+Qf\theta f+Rf^2,
 \qquad \theta\mathcal B_D(f)=fL_D f.
\]
Since $\mathcal B_D(F)$ has degree at most $2p$ and vanishes at zero, the boundary term of $L_DF$ leaves only degrees $p,2p$ modulo $p^3$. Their coefficients are $-p^2D_p,32p^2D_{p-1}^2$, respectively. The endpoints in the defining sum give $D_p\equiv4$, and the sole surviving central term gives $D_{p-1}\equiv1\pmod p$. Hence
\[
 \mathcal B_D(F)\equiv p^2(-4x^p+32x^{2p})\pmod{p^3}.            \tag{D5}\label{tag:D5}
\]
For $H$ the same identity holds with $(P,Q,R)=(1-z,-z/2,-z/9)$ and $\theta=\delta$. Here $L_H H=-p^3h_p z^p$, with $h_p\equiv1/9\pmod p$ by Lucas' theorem \cite{doLucas}. Thus $\mathcal B_H(H)\equiv-p^2z^p/9\pmod{p^3}$.

Put $l=(p-1)/2$, $\varepsilon=(-1)^l$ and $\mathcal H_j=\sum_{i=1}^j1/i$. At the double root in either row we have
\[
               3(\theta F)(a)+rF(a)\equiv r\varepsilon p\pmod{p^3}.
                                                                    \tag{D6}\label{tag:D6}
\]
We give a proof with the same precision for both rows. By \cite[(2.4)--(2.5)]{doMaoLiu}, the contribution of $k$ to $F$, for $rk\le p-1$, is
\[
   h_k c^k x^{rk}\sum_{j=0}^{p-1-rk}\binom{3k+j}{j}(\lambda x)^j .
\]
Applying $B\theta-\lambda x$ gives $kBJ$ times the same summand, which vanishes at $a$, and a boundary term
\[
 -h_k c^k a^{rk}(\lambda a)^{p-rk}
      \frac{(p+(3-r)k)!}{(3k)!(p-rk-1)!}.
\]
Multiply by $3/B(a)$ to obtain the left side of \eqref{tag:D6}. For $r=1$ the terms $k>l$ vanish modulo $p^3$ since $(2k)!$ contains $p$ and $(p+2k)!$ contains $p$ and $2p$ after cancellation of $(3k)!$ against the numerator of $h_k$. For $k\le l$, divide the sum by $rp$ and expand the factorials on either side of $p$. Using $\prod_{j\le s}(1\pm p/j)\equiv1\pm p\mathcal H_s\pmod{p^2}$ yields the two expressions modulo $p^2$
\[
 \begin{array}{c|c}
 r=1&2^{1-p}\displaystyle\sum_{k=0}^l\binom lk^2
          (1+p(3\mathcal H_{2k}-2\mathcal H_k))\\[3pt]
 r=2&2^{p-1}\displaystyle\sum_{k=0}^l\binom lk^2(1+p\mathcal H_{2k}).
 \end{array}
\]
Here $\binom{2k}k^2/16^k\equiv\binom lk^2(1+p(2\mathcal H_{2k}-\mathcal H_k))$. Put $A_l=\binom{2l}l$. The three sums of $\binom lk^2$ with weights $1,\mathcal H_k,\mathcal H_{2k}$ are $A_l$, $A_l(2\mathcal H_l-\mathcal H_{2l})$ and $3A_l\mathcal H_l/2$ modulo $p$. The first two follow by Vandermonde convolution \cite[(15.4.24)]{doDLMF} and differentiation in one parameter. The third follows from $2\mathcal H_{2k}\equiv\mathcal H_k+\mathcal H_{l-k}-\mathcal H_l\pmod p$.
Now $A_l\equiv\varepsilon(1-p\mathcal H_l)\pmod{p^2}$ and $\mathcal H_l\equiv-2q_p(2)\pmod p$, where $q_p(b)=(b^{p-1}-1)/p$. Substitution proves \eqref{tag:D6}. A stronger version for $r=1$ is given in \cite[Theorem~1.1]{doLiu}.

\smallskip\noindent\textit{The inert case.}
Let $p=6m+5$, $n=2m+1$. With $P_n$ the Legendre polynomial, the terminating form of Clausen's identity \cite[(16.12.2)]{doDLMF} gives
\[
 H(z)\equiv {}_3F_2(-n,n+1,1/2;1,1;z)
       =P_n(\sqrt{1-z})^2\pmod p .
\]
Indeed $-n\equiv2/3$, $n+1\equiv1/3$ and $p\mid h_k$ for $n<k<p$. As $n$ is odd, $H(1)\equiv0$ and
\[
   (\delta H)(1)\equiv-\alpha^2\equiv-4C^2/9\pmod p,
   \qquad \alpha=P_n'(0)=(-1)^m n\binom{2m}m/4^m.
\]
Here $C\equiv(-1)^m\binom{2m}m/4^m$ by expanding $\binom lm$. At $z=1$ the quadratic identity gives
\[
 H(1)(-(\delta H)(1)/2-H(1)/9)\equiv-p^2/9\pmod{p^3}.
\]
The second factor is a unit, so $H(1)\equiv-p^2/(2C^2)\pmod{p^3}$.

For both substitutions $F(x)=B^{p-1}H(z)$ in $\mathbb F_p[x]$. Indeed, truncate the full transformation, use $B^p\equiv1-\lambda^p x^p$, and note that $3n\le p-1$ makes the right side a polynomial of degree at most $p-1$. At $a$ we have $B(a)^{p-1}\equiv1$, $\theta z=0$, $\theta^2z=-2/3$. Consequently
\[
          F(a)\equiv(\theta F)(a)\equiv0,\qquad
          (\theta^2F)(a)\equiv8C^2/27\pmod p.
\]
Moving the square of $\theta F$ to the right in \eqref{tag:D5} leaves a unit multiplying $F$. First $F(a)\equiv0\pmod{p^2}$, then $(\theta F)(a)\equiv r\varepsilon p/3\pmod{p^2}$ by \eqref{tag:D6}. Substituting again gives
\[
  \frac{F(a)}{p^2}\frac{8C^2}{27}\equiv
          \frac{R(a)}{P(a)}+\frac{r^2}{18}=\frac{4r^2}{27}\pmod p.
\]
This proves both negative evaluations in \eqref{tag:D2} independently of \eqref{tag:D4}. The positive ones also follow directly from \eqref{tag:D5} at $d$, where $P(d)=0$, $F(d)\equiv0$ and $(\theta F)(d)\equiv J(d)(-4C^2/9)\pmod p$. Thus $F(d)/p^2\equiv R(d)/(Q(d)(\theta F)(d))\pmod p$, as in \cite[Theorem~1.1]{doMaoLiu}. This finishes Theorem~\ref{thm:dombtrace} and \cite[Conjecture~6.3]{Sun15}.

\subsection{Two more moments at inert primes}

We need one more digit of $\theta^2 F$. Put
\[
 R_3=\left(1+2p+\tfrac43(2^{p-1}-1)-\tfrac32(3^{p-1}-1)\right)C^2 .
\]
In each row let $f_j=(\theta^jF)(a)$ and $g_j=(\theta^jF)(d)$. By \cite[Theorem~1.3, (1.2)]{doMaoLiu}, the two values of $g_1$ are $4R_3/3,-4R_3/3$ modulo $p^2$, respectively. Differentiating the trace at $z=1$ gives the exact identities
\[
 \begin{aligned}
 (\delta T_1)(1)&=-4f_0/3-5f_1/2-9f_2/2+4g_0/3+g_1,\\
 (\delta T_2)(1)&=-20f_0/3-13f_1-9f_2-g_0/12+g_1/4.
 \end{aligned}                                                       \tag{D7}\label{tag:D7}
\]
Indeed, if $Y=BF$ and $Z_i=(\theta^i z)(a)$, the combined contribution of the two ramified branches is $2(\theta^2Y/Z_2-Z_3\theta Y/(3Z_2^2))(a)$. This follows by inverting the series in $\log(x/a)$ through degree two in $\sqrt{z-1}$. The simple branch contributes $(\theta Y)(d)/J(d)$. Here $Z_2=-2/3$ and $Z_3=-2/9,2/9$ in the two rows.

The first left side of \eqref{tag:D7} vanishes modulo $p^3$ by \eqref{tag:D4}. For the other we prove
\[
                 (\delta T_2)(1)\equiv-3R_3\pmod{p^2}.            \tag{D8}\label{tag:D8}
\]
Now the degree in $1/z$ reaches $p$. The infinite branch has $x\sim-27/(16z)$, so the coefficient of $z^{-p}$ is
\[
 L=-4D_{p-1}(-27/16)^p\equiv \tfrac{27}{4}(1+p q_p(108))\pmod{p^2}.
\]
In fact $\binom{p-1}k^2\equiv1-2p\mathcal H_k\pmod{p^2}$. The unweighted convolution of the central binomial coefficients equals $4^{p-1}$, and only $k=l$ contributes to the correction. Hence $D_{p-1}\equiv4^{p-1}-2p\mathcal H_l\equiv64^{p-1}\pmod{p^2}$. For $t\in p\mathbb Z_p$ put
\[
 U(t,z)=\sum_{k=0}^{p-1}\frac{(1/2+t)_k(1/3+t)_k(2/3+t)_k}{(1+t)_k^3}z^k,
 \qquad G(z)=\partial_t U(0,z).
\]
From $z^{-p+1}$ to $z^{-1}$ the diagonal entries of $L_H$ are units. The recurrence for $T_2$ therefore gives $T_2(z)\equiv Lz^{-p}U(-p,z)+\text{constant}\pmod{p^3}$. It suffices to prove
\[
     (\delta H)(1)\equiv-4R_3/9\pmod{p^2},\qquad
     (\delta G)(1)\equiv q_p(108)(\delta H)(1)\pmod p.            \tag{D9}\label{tag:D9}
\]
Indeed $U(-p,z)\equiv H(z)-pG(z)\pmod{p^2}$, and $H(1)\equiv0\pmod p$. After differentiation the two terms involving $q_p(108)$ cancel.

\smallskip\noindent\textit{A truncation rule.}
Put $y=1-2u$, $z=4u(1-u)=1-y^2$, $A(u)=P_n(y)^2$. Write $[\cdot]_{<p}$ for truncation in $u$ and put $\ell(u)=\sum_{j=1}^{p-1}u^j/j$. Then
\[
       [y^2]\,[A(u)\ell(u)]_{<p}\equiv \alpha^2 q_p(2)\pmod p .  \tag{D10}\label{tag:D10}
\]
Substitute $u=(1-y)/2$ only after truncating. Indeed, writing $A=\sum a_j u^j$, the omitted part is $u^pE(u)$ with
\[
 E(u)=-\sum_j a_j\sum_{i=0}^{j-1}\frac{u^i}{j-i}
      =-\int_0^1\frac{A(t)-A(u)}{t-u}\,dt .
\]
in $\mathbb F_p$. The integral means exact polynomial integration followed by reduction, permissible since $2n<p$. By $A(1-t)=A(t)$ one has $E(1-u)=-E(u)$. As $u^p=(1-y^p)/2$ in the residue field, the discarded part has zero coefficient of $y^2$. The full product contributes $\alpha^2\ell(1/2)$, and expanding $(1-u)^p$ gives $\ell(1/2)\equiv q_p(2)$.

\smallskip\noindent\textit{First congruence of \eqref{tag:D9}.}
Use $P_\nu(1-2u)={}_2F_1(-\nu,\nu+1;1;u)$ as a series in $u$. The relevant form of Clausen's identity is
\[
 {}_3F_2(-\nu,\nu+1,1/2;1,1;4u(1-u))=P_\nu(1-2u)^2.
\]
One can also verify it by substituting the Legendre equation into the cubic equation and comparing the constant terms. At $\nu=n-p/3=-2/3$ the left side truncated in $u$ agrees with $H(4u(1-u))$ modulo $p^2$, because $p^2\mid h_k$ for $l<k<p$. The denominators of the truncated series are units. Thus, with $V_n=\partial_\nu P_\nu|_{\nu=n}$,
\[
 H(4u(1-u))\equiv A(u)-\tfrac{2p}{3}[P_n(y)V_n(y)]_{<p}\pmod{p^2}.
\]
Write $V_n=P_n\log(1-u)+R_n(y)$ with $\deg R_n\le n$. To verify this, differentiate the three-term recurrence $(\nu+1)P_{\nu+1}=(2\nu+1)yP_\nu-\nu P_{\nu-1}$ starting with $V_0=\log(1-u)$ and $V_{-1}=-V_0$. This gives $R_0=0$, $R_1=y-1$ and the bound by induction. At zero the same recurrence yields
\[
 \frac{R_{2m}(0)}{P_{2m}(0)}
  =\sum_{i=1}^m\left(\frac1{2i-1}-\frac1{2i}\right)
  =\mathcal H_{2m}-\mathcal H_m.
\]
Differentiating $P_\nu'(0)=\nu P_{\nu-1}(0)$ with respect to $\nu$ gives $R_n'(0)/\alpha=\mathcal H_n-\mathcal H_m$. Thus \eqref{tag:D10} gives
\[
 -(\delta H)(1)\equiv\alpha^2\left(1-\tfrac{2p}{3}
   (\mathcal H_n-\mathcal H_m-q_p(2))\right)\pmod{p^2}.
\]
The product expansion for $C$ gives $C\equiv(\alpha/n)(1-p(\mathcal H_{2m}-\mathcal H_m/2))\pmod{p^2}$. We also use $\mathcal H_m\equiv\mathcal H_n+\mathcal H_l$ and $\mathcal H_n\equiv-3q_p(3)/2\pmod p$. Splitting $\mathcal H_n$ into odd and even terms gives the first identity. For the second let $\omega$ be a primitive cube root of unity. Sum $p\ell(u)\equiv1-u^p-(1-u)^p\pmod{p^2}$ at $\omega,\omega^2$ to obtain $p\mathcal H_n\equiv3+3(-3)^l$, since $l\equiv2\pmod3$. The square of $(-3)^l$ is $3^{p-1}$ and its reduction is $-1$. The same identity at $u=-1$ gives $\mathcal H_l\equiv-2q_p(2)$. Substitution gives $-(\delta H)(1)\equiv4R_3/9\pmod{p^2}$.

\smallskip\noindent\textit{Second congruence of \eqref{tag:D9}.}
Interchange $1/3,2/3$ in $G$ and replace them by $-n,n+1$ modulo $p$. The reduction of $G$ has degree at most $l$ since for $k>l$ two factors are divisible by $p$ before differentiation. Write $W_{n-1}(y)$ for the polynomial in the second Legendre solution
\[
 Q_n(y)=\tfrac12 P_n(y)\log((1+y)/(1-y))-W_{n-1}(y).
\]
It has degree at most $n-1$, parity $n-1$, and $W_{n-1}(1)=\mathcal H_n$. The three-term recurrence \cite[\S14.10]{doDLMF} starting at $Q_0=\tfrac12\log((1+y)/(1-y))$ and $Q_1=yQ_0-1$ proves these assertions and $p$-integrality for $n<p$.

The symmetric square of the Legendre equation shows that $P_n(-2Q_n-2\mathcal H_nP_n)$ solves the cubic equation with parameters $-n,n+1,1/2$. Its logarithmic part at $z=0$ is $P_n^2\log(z/4)$. The regular part has constant term zero and equals the derivative at $t=0$ of the shifted series defining $U$ with these parameters, before truncation. Indeed applying the cubic operator to $(z/4)^t$ times that infinite series leaves only $t^3(z/4)^t$, whose derivative at zero vanishes. The regular part is determined by its constant term because the subsequent diagonal entries are $k^3$ in characteristic zero. Now $\log((1+y)/(1-y))=2\log(1-u)-\log(z/4)$. Truncation and reduction give
\[
 G(4u(1-u))\equiv
  2P_n W_{n-1}-2\mathcal H_n P_n^2+2[A(u)\ell(u)]_{<p}\pmod p.
\]
The first term is odd in $y$. By \eqref{tag:D10} the ratio of the $y^2$ coefficients of $G$ and $H$ is $-2\mathcal H_n+2q_p(2)\equiv q_p(108)$. This proves \eqref{tag:D9} and hence \eqref{tag:D8}.

\subsection{The quadratic and cubic Domb moments}

For \cite[Conjectures~3.3 and 3.4]{Sun21} put $E=\varepsilon p$ and $b=1/a$. In the inert case the following entries are taken modulo $p^2$.
\[
\begin{array}{c|rr}
 b&M_2(b)&M_3(b)\\ \hline
 -2 &(8R_3-26E)/27&(-56R_3+68E)/81\\
 -32&(8R_3-5E)/27&(-16R_3-2E)/81
\end{array}
\]
Indeed substitute $f_0=g_0=0$ and $f_1=rE/3$ modulo $p^2$ in \eqref{tag:D7}, then use \eqref{tag:D4}, \eqref{tag:D8} and the values of $g_1$. The cubic moment follows from $L_DF\equiv0$, that is,
\[
 P f_3+3Q f_2+(-18a+192a^2)f_1+(-4a+64a^2)f_0\equiv0\pmod{p^3}
                                                                    \tag{D11}\label{tag:D11}
\]
with $P,Q$ evaluated at $a$.

If $p=u^2+3v^2\equiv1\pmod3$, the split evaluations give $f_0\equiv A=4X-2p-p^2/(4X)$ for both bases. Now $f_0$ is a unit, $f_1\equiv r(E-A)/3$ by \eqref{tag:D6}, and \eqref{tag:D5} gives
\[
 f_2\equiv \frac{f_1^2}{2A}-\frac{Q}{P}f_1
                 +\frac{R}{P}(p^2/A-A)\pmod{p^3}.
\]
Applying \eqref{tag:D11} gives the following values modulo $p^3$.
\[
\begin{array}{c|cc}
 b&M_2(b)&M_3(b)\\ \hline
 -2 &\dfrac{40X-20p-26E}{27}+\dfrac{p^2}{18X}
    &\dfrac{-40X+20p+68E}{81}-\dfrac{17p^2}{54X}\\[5pt]
 -32&\dfrac{4X-2p-5E}{27}+\dfrac{p^2}{36X}
    &\dfrac{4X-2p-2E}{81}-\dfrac{p^2}{36X}
\end{array}
\]
This proves both conjectures, including $p=5$, and supplies the four Domb terms of \cite[Conjecture~4.15]{SunD}.

\subsection{Almkvist--Zudilin numbers at base \texorpdfstring{$-9$}{-9}}

The quadratic identity also handles the two moments of \cite[Conjecture~3.13]{Sun21} and the Almkvist--Zudilin term in \cite[Conjecture~4.15]{SunD}. Put
\[
 a_n=\sum_{j=0}^n\binom nj^2\binom{2j}j,\qquad
 b_n=\sum_{k=0}^n(-9)^{n-k}\binom{n+k}{2k}\binom{2k}k a_k,
 \qquad b(t)=\sum_{k<p}b_k t^k.
\]
Write $\theta=t\,d/dt$, $t_0=-1/9$, $N_j=(\theta^j b)(t_0)$ and $e=(\frac p3)$. For the binomial transform and recurrence see \cite[Lemma~4.1 and (5.2)]{Sun15} and \cite[\S9.8]{Beukers}. We prove
\[
 \begin{array}{c|ccc}
     &N_0 & N_2 & N_3\\ \hline
 e=1 & A &-p/2+p^2/(8X)& X-3p/2-p^2/(4X)\\
 e=-1 & p^2/(4C^2) & 2R_3+p/2 & -3R_3+p
 \end{array}                                                       \tag{D12}\label{tag:D12}
\]
where $N_0$ is taken modulo $p^3$ in both rows and $N_2,N_3$ modulo $p^3,p^2$ in the first and second rows, respectively. This includes the full stated range $p>5$ for the inert cubic formula.

\smallskip\noindent\textit{The linear moment.}
We claim $2N_1+N_0\equiv ep\pmod{p^3}$. Multiplying $\binom{n+k}{2k}$ by $2n+1$ gives the forward difference in $n$ of $n(n-k)\binom{n+k}{2k}/(k+1)$, so
\[
  2N_1+N_0=p^2\sum_{k<p}\frac{a_k}{9^k(k+1)}
                       \prod_{j=1}^k(1-p^2/j^2).
\]
For $k\le p-2$ the sum without the product vanishes modulo $p$. Indeed
\[
 a_{p-1-k}\equiv e9^{-k}a_k\pmod p
\]
by reversal of $(k+1)^2a_{k+1}=(10k^2+10k+3)a_k-9k^2a_{k-1}$ \cite[\S8.7]{Beukers} and $a_{p-1}\equiv e$, proved below. It suffices to show $\sum_{k=1}^{p-1}a_k/k\equiv0$. In the inner sum defining $a_k$ only $0\le j\le l$ contribute. The term $j=0$ gives $\mathcal H_{p-1}$, and for $j>0$, $\binom{k}{j}^2/k$ is a polynomial in $k$ with zero constant term and degree $2j-1<p-1$. Each such power sum vanishes.

For the endpoint we prove $a_{p-1}\equiv e9^{p-1}\pmod{p^2}$. First,
\[
 \sum_{k<p}\binom{2k}k=[z^{p-1}]\frac{(1+z)^{2p}}{1+z+z^2}
        \equiv e\pmod{p^2}.
\]
The equality follows by summing powers of $(1+z)^2/z$ and taking the constant term. The correction is $2p\sum_{j=1}^{p-1}(-1)^{j-1}(\frac{p-j}3)/j$, using the character modulo three. It vanishes modulo $p^2$ since the character equals $(\omega^{p-j}-\omega^{j-p})/(\omega-\omega^2)$ and $\ell(-\omega^{\pm1})\equiv0$ by $1+\omega=-\omega^2$. Also
\[
 \sum_{k<p}\binom{2k}k\mathcal H_k
 \equiv(-3)^l\left(\mathcal H_l-\sum_{j=1}^l\frac{(-1/3)^j}j\right)
 \equiv-e q_p(3)\pmod p.
\]
The first congruence follows by integrating $((1-4)^l-(1-4t)^l)/(1-t)$ from zero to one. For the second the inner sum equals $\ell(s)+\ell(-s)$ with $s^2=-1/3$. The finite logarithm identity involves $Z=(1+s)^p+(1-s)^p$. Since $(1+s)/(1-s)$ has order six and $p\equiv\pm1\bmod6$, we have $Z^2=4(4/3)^{p-1}$ and $Z\equiv2\bmod p$. Thus $(2-Z)/p\equiv q_p(3)-2q_p(2)$. Substituting $\binom{p-1}k^2\equiv1-2p\mathcal H_k$ proves the endpoint formula and the linear congruence.

\smallskip\noindent\textit{The two cases.}
The operator for $b_n$ is $\theta^3+t(2\theta+1)(7\theta^2+7\theta+3)+81t^2(\theta+1)^3$ \cite[\S9.8]{Beukers}. Thus \eqref{tag:D5} applies with
\[
 P=1+14t+81t^2,\qquad Q=7t+81t^2,\qquad R=3t+81t^2/2
\]
and right side $p^2R(t^p)$. For the boundary terms Lucas' theorem gives $b_p\equiv-3$ since only $k=0,p$ contribute and $a_p\equiv3$. Also $b_{p-1}\equiv1$ since $\binom{p-1+k}{2k}$ vanishes modulo $p$ for $1\le k\le l$ and $\binom{2k}k$ does so for $k>l$. At $t_0$ we have $Q/P=1/2$, $R/P=3/8$, so
\[
\begin{aligned}
 N_0 N_2-N_1^2/2+N_0N_1/2+3N_0^2/8&\equiv3p^2/8,\\
 2N_3+3N_2+7N_1+3N_0&\equiv0\pmod{p^3}.
 \end{aligned}
\]
To evaluate $t$ in the split case, use the eta product $t=(\eta_3\eta_6/(\eta_1\eta_2))^4$ and its invariance under $w_2$ from \cite[\S9.8]{Beukers}. The matrix $\left(\begin{smallmatrix}3&-2\\6&-3\end{smallmatrix}\right)$ representing $w_3$ fixes $(3+\Delta)/6$. As $w_3$ acts like $w_6$ on the quotient by $w_2$, the eta transformation gives $t=1/(81t)$ there. The product is negative for this real negative $q$, so $t=-1/9$. Take $e=1$, $c=6v$, $d=u-3v$ at $\alpha=(3+\Delta)/6$. Then $6|\alpha|^2=2$, $\operatorname{Tr}(\alpha)=1$ and $c\alpha+d=\pi$. Hence $N_0\equiv A$ by \cite[Theorem~1.15]{Beukers}. Divide the quadratic relation by $N_0$ to obtain $N_2$, then use the cubic relation for $N_3$. This gives the first row of \eqref{tag:D12}.

In the inert case apply the local identity \eqref{tag:N6.6} for $p>23$ in the first chart of Section~\ref{sec:aims}. Specifically put
\[
 t=\frac{x(1-x)}{1-9x},\quad D=\frac{1-9x}{(1+3x)^2},\quad
 u=\frac{27x(1-x)^2}{(1+3x)^3}-\frac12,\quad J=1/4-u^2.
\]
The full series $\mathcal B(t)=\sum b_nt^n$ is $D$ times the signature-three period at $4J$. Indeed $\mathcal B(t)=(1-9x)(\sum a_nx^n)^2$ by substituting the eta products in \cite[\S\S8.7 and 9.8]{Beukers}. Now apply \eqref{tag:N6.2}. Moreover $\mathcal B(t)/\mathcal B(t^\varphi)\equiv b(t)\pmod{p^2}$ by \cite[Theorem~1.13]{Beukers}. These are the two conditions on the target series in \eqref{tag:N6.6}. The source coordinate $u$ is unchanged, so the same simple-pole bound holds. At $x=1/3$ one has
\[
\begin{gathered}
 (u,u',u'')=(0,-9/4,27/4),\qquad (t,t',t'')=(-1/9,1/3,-2),\\
 (D,D',D'')=(-1/2,-3/4,27/4).
 \end{gathered}
\]
Primes denote $x$-derivatives. Thus $D$ is a unit and $t$ a local parameter. Since $H(1)\equiv0\bmod p^2$ and $K=(\delta H)(1)\equiv-4R_3/9$ by \eqref{tag:D9}, expansion of \eqref{tag:N6.6} with sign $-1$ yields
\[
 b(t)\equiv\frac{D}{-1/2}\left(-4K u^2-\frac{2p}3 u\right)
       \pmod{p^2,\ u^3}.
\]
Applying $\theta=(t/t')d/dx$ gives $N_0\equiv0$, $N_1\equiv-p/2$ and $N_2\equiv-9K/2+p/2$ modulo $p^2$. The coefficient $N_2\equiv2C^2\bmod p$ is a unit. The quadratic relation gives $N_0/p^2\equiv1/(4C^2)$, and the cubic gives the last entry in \eqref{tag:D12}. Direct substitution in the defining sums gives the four remaining tuples $(p,N_0\bmod p^3,N_2\bmod p^2,N_3\bmod p^2)$,
\[
(5,100,12,22),\quad(11,121,83,46),\quad(17,4335,89,113),\quad (23,4761,331,205).
\]

\subsection{The Franel term at inert primes}\label{sec:domb-catalan}

The remaining term of \cite[Conjecture~4.15(ii)]{SunD} involves the cubic Franel numbers. For $p=6m+5$ put
\[
    f_k=\sum_j\binom kj^3,\quad
    W(v)=\sum_{k<p}\binom{2k}k f_k v^k,\qquad v_0=-1/4.
\]
We will show $W(v_0)\equiv p^2/(2C^2)\pmod{p^3}$. First work in $\mathbb F_p$. Binomial inversion of $a_k=\sum_j\binom kj f_j$ from \eqref{tag:N6.2}, followed by integration of $(1-t)^{l-j}t^j$ between zero and one, gives
\[
 I(v_0):=\int_0^{v_0}W(v)\,dv
   \equiv-\frac14\sum_{k=0}^l\binom lk\frac{f_k}{k+1}
   =-\frac1{4(l+1)}\sum_{j=0}^l a_j .                              \tag{D13}\label{tag:D13}
\]
Here $I$ integrates the reduction of $W$, of degree at most $l$.

\begin{lemma}\label{lem:domb-partial}
For $p>3$ one has $\sum_{j<p} a_j\equiv1\pmod p$. If $p=6m+5$, then
\[
 a_l\equiv0,\qquad\sum_{j=0}^l a_j\equiv\frac14\pmod p .
\]
\end{lemma}
\begin{proof}
Set $n=\lfloor p/3\rfloor$, $y=(1-3x)/(1+3x)$ and $T_3(y)=4y^3-3y$. The signature-three transformation of \eqref{tag:N6.2} gives
\[
 \sum_{j<p}a_j x^j\equiv (1+3x)^{p-1}P_n(T_3(y))\pmod p.
\]
Indeed $1-2t_3=T_3(y)$ and the weight-one Frobenius congruence \eqref{tag:N6.3} truncates the Gauss series. The denominators cancel since $3n\le p-1$. Setting $x=1$ gives $y=-1/2$ and $T_3(y)=1$, proving the full sum. For any polynomial $g$ of degree at most $p-1$ we have
\[
 [x^l](1+3x)^{p-1}g(y)=(-3)^l\mathop{\rm CT}_q g((q+q^{-1})/2)
\quad\text{in }\mathbb F_p .
\]
Test this on $g(y)=(1-y)^j$. The left coefficient is $6^j3^{l-j}\binom{p-1-j}{l-j}$ for $j\le l$ and zero otherwise. On the right the constant term is $2^{-j}\binom{2j}j$. The congruence follows from $\binom{p-1-j}{l-j}\equiv(-1)^{l-j}\binom lj$ and $\binom lj\equiv(-4)^{-j}\binom{2j}j$.

Suppose now that $p=6m+5$. Then $n$ is odd, and $P_n((q^3+q^{-3})/2)$ has zero constant term. This proves $a_l\equiv0$. For the partial sum divide by $1-x$, first separating the term $(1+3x)^{p-1}$ whose contribution is $\sum_{j=0}^l(-3)^j=(1-(-3)^{l+1})/4$. Apply constant term extraction to the remaining polynomial
\[
  g(y)=\frac34\left(1+\frac{1}{1+2y}\right)\big(P_n(T_3(y))-1\big).
\]
Since $T_3(-1/2)=1$ this is a polynomial. The fraction contributes no constant term because $1/(1+2y)=q(q-1)/(q^3-1)$ contains only powers prime to three in its Laurent expansion at zero, whereas $P_n(T_3(y))-1$ contains only multiples of three. Thus the remaining contribution is $-3(-3)^l/4$, which proves the partial sum.
\end{proof}
It follows from \eqref{tag:D13} that $I(v_0)=-1/8$ in $\mathbb F_p$.

Binomial inversion as in \eqref{tag:N6.2} gives $W(v)\equiv(1+4v)^l\sum_{k=0}^l\binom{2k}k a_k(v/(1+4v))^k\bmod p$. Similarly the defining transform of $b$ gives
\[
 b(t)\equiv\sum_{k=0}^l\binom{2k}k a_k t^k(1+9t)^{p-1-2k}\pmod p .
\]
By Lemma~\ref{lem:domb-partial} the $k=l$ terms vanish. Comparing the $k=l-1$ terms at $t_0=-1/9$ and $v_0=-1/4$ yields
\[
 W(v_0)\equiv0,\qquad
 (v\,dW/dv)(v_0)\equiv -\tfrac12(v_0/t_0)^{l-1}N_2
             \equiv-4C^2/9\pmod p.
\]
Here we used $(9/4)^l\equiv1$ and \eqref{tag:D12}.

Finally put $\theta=v\,d/dv$. Multiplying the Franel recurrence by the central binomial coefficient gives the operator for $W$,
\[
 L=\theta^3-2v(2\theta+1)(7\theta^2+7\theta+2)
                 -32v^2(2\theta+1)(2\theta+3)(\theta+1).
\]
The quadratic expression in \eqref{tag:D5} now uses $P=1-28v-128v^2$, $Q=-14v-128v^2$, $R=-4v-48v^2$. If $w_k=\binom{2k}k f_k$, the exact remainder is
\[
 LW=-p^3 w_p v^p-32p(4p^2-1)w_{p-1}v^{p+1}.
\]
Lucas' theorem gives $w_p\equiv4$, and $w_{p-1}/p\equiv-1\pmod p$ by $f_{p-1}\equiv1$ and the central binomial coefficient. Integrating $\theta\mathcal B(W)=WLW$ at degrees prime to $p$ gives, after including the two exceptional coefficients,
\[
 \mathcal B(W)\equiv p^2\big(-4v^p-32v^p I(v)+16v^{2p}\big)\pmod{p^3}.
\]
Indeed the coefficients at degrees $p,2p$ are $-p^2 w_p$ and $(16-64p^2)w_{p-1}^2$. At $v_0$ the right side is $p^2$ by \eqref{tag:D13}, while $P(v_0)=0$, $Q(v_0)=-9/2$. Hence $W(v_0)(Q\theta W+RW)(v_0)\equiv p^2$, with the second factor congruent to $2C^2\bmod p$. This proves the evaluation.

In particular \eqref{tag:D2}, \eqref{tag:D12} and the evaluation of $H(1)$ imply
\[
\begin{aligned}
 H(1)&\equiv-W(-1/4)\equiv-\tfrac14 M_0(-2)\equiv-M_0(4)\\
 &\equiv2M_0(16)\equiv-M_0(-32)\equiv-2N_0\pmod{p^3}.
\end{aligned}
\]
Each term is $-p^2/(2C^2)$ modulo $p^3$, as required by \cite[Conjecture~4.15(ii)]{SunD}.

\subsection{The Franel term at split primes}

Let $p=6m+1$, $n=2m$ and retain $l=(p-1)/2$, $v_0=-1/4$, $W,L$ from the preceding subsection. Write $p=u^2+3w^2$ with $X=u^2$, $A=4X-2p-p^2/(4X)$. The following auxiliary polynomial is defined over $\mathbb F_p$.
\[
 \begin{gathered}
 V_0=0,\quad V_1=1,\quad
 k^2V_k=(7k(k-1)+2)V_{k-1}+8(k-1)^2 V_{k-2}\quad (2\le k<p),\\
 V(v)=\tfrac12\sum_{k=0}^{l}\binom{2k}k V_k v^k .
 \end{gathered}
\]
We claim
\[
LV=v,\qquad V(v_0)=0\quad\text{in }\mathbb F_p .     \tag{D14}\label{tag:D14}
\]
The first identity follows by multiplying the recurrence by the central binomial coefficient. The two boundary terms each contain the factor $2l+1=p$.

\smallskip\noindent\textit{Deduction from \eqref{tag:D14}.}
Let $\mathcal W$ denote the full series and $\Psi=\mathcal W(v)/\mathcal W(v^\varphi)$ the Frobenius quotient for $i=4$ in \eqref{tag:N6.3}. The hypotheses used in \cite[Proposition~5.1(i)--(iii)]{Beukers} hold with relative order $1/2$, as verified in Section~\ref{sec:aims}, and $\Psi\equiv W\pmod{p^2}$. Thus $B_*\Psi\equiv A_*\pmod{p^3}$ with $\deg A_*\le l$, $\deg B_*\le l+1$, $B_*\equiv1\pmod p$. We claim
\[
                  \Psi\equiv W+32p^2 v^p V\pmod{p^3}.                 \tag{D15}\label{tag:D15}
\]
In the modular coordinate of \eqref{tag:N6.2}, $q\,dv/dq=v\mathcal W\sqrt P$ by substitution of $v=x(1-x)(1-9x)/R_4(x)^2$, where $P=1-28v-128v^2$. For any series $Z(q)$, the product rule gives
\[
 L(\mathcal W Z)=P\mathcal W(\theta\log q)^3 (q\,d/dq)^3 Z.
\]
Indeed $L\mathcal W=0$, $\mathcal B(\mathcal W)=0$ since it is constant and vanishes at zero, and $\theta\log q=1/(\mathcal W\sqrt P)$. Taking $Z=1/\mathcal W(v(q^p))$ gives $L\Psi\equiv0\pmod{p^3}$. The right side of \eqref{tag:D15} also satisfies this by the boundary term of $LW$ and \eqref{tag:D14}.

The difference vanishes through degree $p$ modulo $p^3$, because $w_p\equiv4\pmod{p^3}$ by Wolstenholme's congruence \cite{doWolst} and the definition of $f_p$, and $V(0)=0$. After division by $p^2$ and reduction, its first nonzero degree would be a multiple of $p$ by the diagonal term $k^3$. Yet the resulting polynomial equals $(A_*-B_*W-32p^2v^pV)/p^2\bmod p$, of degree below $2p$. This proves \eqref{tag:D15}.

At $\alpha=(3+\sqrt{-3})/6$ the Almkvist--Zudilin parameter is $t_0=-1/9$ as proved above. The map $v=t/(1+14t+81t^2)$ sends $t_0$ to $v_0$. As in \cite[proof of Theorem~1.15]{Beukers}, the Hecke product has a unit root at $\alpha$ with $c=6w$, $d=u-3w$, $6|\alpha|^2=2$, $\operatorname{Tr}(\alpha)=1$. Choosing the sign of $w$ gives $(u+w\sqrt{-3})^2\equiv A\pmod{p^3}$. By \cite[Proposition~5.1(i)--(iii)]{Beukers} this root is congruent to $A_*/B_*$ at $v_0$, since terms of index below $p$ are divisible by $p^3$ and $B_*$ is a unit. Equations \eqref{tag:D14}--\eqref{tag:D15} now give $W(v_0)\equiv A\pmod{p^3}$.

\smallskip\noindent\textit{Binomial inversion of the auxiliary polynomial.}
To prove the second assertion in \eqref{tag:D14}, put
\[
 T_j=\sum_{k=0}^j\binom jk V_k,\qquad T(x)=\sum_{j<p}T_jx^j .
\]
Since $\binom{2k}k(-4)^{-k}\equiv\binom lk$, it suffices to show $T_l=0$. First, $V_{p-1}=0$. Indeed for $k<p$ we have
\[
 12V_k=[Y^2]\sum_{i=0}^k
        \left(\frac{k!}{(1+Y)_i(1-Y)_{k-i}}\right)^3 .              \tag{D16}\label{tag:D16}
\]
To certify the recurrence, divide by the summand of index $i$ and multiply by $k^3(k-1)$. With $z=k-i-Y$ the resulting numerator satisfies
\[
 \begin{aligned}
 &k^5(k-1)-(7k(k-1)+2)(k-1)z^3-8z^3(z-1)^3\\
&=z^3Q_0(z-1)-(k-z)^3 Q_0(z),\\
 Q_0(z)&=-(k-1)(k^2+3kz+6z^2)-4z^3.
 \end{aligned}
\]
The ratio of successive summands is $z^3/(i+1+Y)^3$, so the telescoping sum leaves only boundary terms divisible by $Y^3$. The first two coefficients give $V_0=0,V_1=1$. At $k=p-1$ the denominator before cubing is $(-1)^i(1-Y)_{p-1}\bmod p$ by reversing its last $i$ factors. It is constant through degree two since $(1-Y)_{p-1}=Y^{p-1}-1$ modulo $p$. This proves the vanishing. As $T(x)=(1-x)^{p-1}\sum_{k<p}V_k(x/(1-x))^k$ in $\mathbb F_p$, we get $T(1)=0$.

Write $D_x=x\,d/dx$ and $L_a=D_x^2-x(10D_x^2+10D_x+3)+9x^2(D_x+1)^2$. Then
\[
                      L_a T=x+x^2+\cdots+x^{p-1}.                  \tag{D17}\label{tag:D17}
\]
In degrees below $p$ this follows from the transform just used. Indeed $L_a((1-x)^{-1}g(x/(1-x)))$ equals the Franel operator $D_s^2-s(7D_s^2+7D_s+2)-8s^2(D_s+1)^2$ applied to $g$ at $s=x/(1-x)$. The coefficient of $x^{p+1}$ vanishes directly. To determine the possible extra coefficient $\beta$ at degree $p$, set $A_p(x)=\sum_{k<p}a_kx^k$. The recurrence gives $L_a A_p=0$ modulo $p$. The coefficient of $x^p$ in
\[
 A_p L_aT-TL_aA_p=D_x\big((1-10x+9x^2)(A_pD_xT-TD_xA_p)\big)
\]
vanishes. Thus $\beta=1-A_p(1)=0$ by Lemma~\ref{lem:domb-partial}.

\smallskip\noindent\textit{Projection onto multiples of three.}
Put
\[
 \Phi(y)=((1+y)/2)^{p-1}T\left(\frac{1-y}{3(1+y)}\right),\qquad
 \mathcal D=\frac d{dy}\left((1-y^2)(4y^2-1)\frac d{dy}\right)-2(4y^2-1).
\]
Since $T(0)=T(1)=0$, we have $\Phi(1)=\Phi(-1/2)=0$. Changing variables in \eqref{tag:D17} gives
\[
 \mathcal D\Phi=(1+2y)^{p-1}-(1-y)^{p-1}.
\]
Indeed $L_a((1+y)\Phi/2)=(1-y)\mathcal D\Phi/6$ and differentiation kills $p$th powers. Set $y=(q+q^{-1})/2$, $Y=(q^3+q^{-3})/2$. The terms of $\Phi(y)$ with exponents divisible by three form a polynomial $g(Y)$ of degree at most $n$ by symmetry. Averaging over $q,\omega q,\omega^2q$ at $q=1$ gives $g(1)=0$. The extraction identity in the proof of Lemma~\ref{lem:domb-partial} gives $T_l=(-3)^l\mathop{\rm CT}_q g(Y)$.

After multiplication by $q-q^{-1}$ the operator is $-D_q((q^3-q^{-3})D_q)-2(q^3-q^{-3})$, where $D_q=q\,d/dq$. It now commutes with the projection. The right side becomes
\[
 \frac{q^2-1}{q^2+q+1}(1+q^p+q^{-p})+
 \frac{q+1}{q-1}(2-q^p-q^{-p}).
\]
The coefficients of $q^{-3j}$ for $1\le j\le n$ are all $3$. Indeed one takes degree $p-3j\equiv1\bmod3$ in the first fraction minus the second and obtains $1+2$. Positive exponents follow by antisymmetry. Dividing by $9(q^3-q^{-3})$ gives
\[
\begin{aligned}
 ((1-Y^2)g')'-2g/9&=-\tfrac13\sum_{j=1}^n U_{j-1}(Y)\\
          &=\frac{{}_2F_1(-n,n+1;1/2;z)-1}{12z},\qquad z=(1-Y)/2,
 \end{aligned}
\]
where $U_{j-1}(Y)=(q^{3j}-q^{-3j})/(q^3-q^{-3})$. The last equality follows from geometric summation and $\,{}_2F_1(-n,n+1;1/2;\sin^2 v)=\cos((2n+1)v)/\cos v$, which follows from the Gauss equation.

\smallskip\noindent\textit{A terminating cancellation.}
Since $n(n+1)\equiv-2/9$ and $g(1)=0$, the recurrence in $z$ determines
\[
 g(1-2z)=\frac1{12}\sum_{k=0}^n
     \frac{(-n)_k(n+1)_k}{k!^2}B_k z^k,\qquad
 B_k=\sum_{j=1}^k\frac1{j^2 c_j},\qquad c_j=\frac{(1/2)_j}{j!}.
\]
All denominators are units and $\mathop{\rm CT}_q z^k=c_k$. We show that $S_n=\sum_k b_{n,k}B_k$ with $b_{n,k}=(-n)_k(n+1)_k c_k/k!^2$ vanishes over $\mathbb Q$ for every even $n$. Indeed if $d_k=(-n-2)_k(n+1)_k c_k/k!^2$, comparison of term ratios gives
\[
 (n+2)^2 b_{n+2,k}-(n+1)^2 b_{n,k}
 =\frac{-2(2n+3)}{(n+1)(n+2)}
    \big((k+1)^3d_{k+1}-k^3d_k\big).
\]
On multiplying by $B_k$ and summing, the right side is proportional to $\sum_{k=1}^{n+2}k(-n-2)_k(n+1)_k/k!^2$, the derivative at one of $\,{}_2F_1(-n-2,n+1;1;z)$. It vanishes by Chu--Vandermonde \cite[(15.4.24)]{doDLMF} since $(-n)_{n+1}=0$. Hence $(n+2)^2S_{n+2}=(n+1)^2S_n$, with $S_0=0$. As $n$ is even this proves $T_l=0$ and completes \eqref{tag:D14}.

Combining the split evaluations, \eqref{tag:D12} and \eqref{tag:D15} now gives
\[
\begin{aligned}
 H(1)&\equiv W(-1/4)\equiv H(2/27)\equiv M_0(-2)\equiv M_0(4)\\
 &\equiv M_0(16)\equiv M_0(-32)\equiv N_0\equiv A\pmod{p^3}.
\end{aligned}
\]
This is \cite[Conjecture~4.15(i)]{SunD}.

\smallskip\noindent\textit{Checks.}
The companion script \texttt{verification/domb.py} verifies \eqref{tag:D3}, \eqref{tag:D7} and both telescoping certificates symbolically. It compares all trace coefficients through $p=101$ and the evaluations and moments for the $301$ primes from $5$ to $1999$, in their respective domains.

\section{Zagier's sequence F, period squares and Legendre polynomials}\label{sec:extra}

\subsection{Two values for the twisted sequence F}

Let $p>3$ be prime. Put
\[
 Q_n=\sum_{k=0}^n\binom nk(-8)^{n-k}\sum_{j=0}^k\binom kj^3,
 \qquad Q(w)=\sum_{n\ge0}Q_nw^n .
\]
For a power series the subscript $p$ denotes truncation in degrees $0$
through $p-1$. The next pair of evaluations addresses
\cite[Conjecture 3.2]{SunAIMS} and \cite[Conjecture 5.6]{SunB}.
For $p=X^2+3Y^2\equiv1\bmod3$ and $X\equiv1\bmod3$,
\cite[Corollary 1.10]{Beukers} gives
\[
 Q_p(-1/6)\equiv Q_p(-1/12)\equiv 2X-p/(2X)\pmod {p^2}.
\]
Indeed the unit root $X+Y\sqrt{-3}$ has trace $2X$, and the indicated
choice of $X$ makes the character one. We prove that for
$p=6r+5$ and $B=\binom{(p-1)/2}r$,
\[
             Q_p(-1/6)\equiv-p/B,\qquad
             Q_p(-1/12)\equiv p/(2B)\pmod{p^2}.                \tag{X1}\label{tag:X1}
\]

\subsubsection{A cubic truncation}
Write $F(t)={}_2F_1(1/3,2/3;1;t)$, $m=2r+1$. Then
\[
          F_p(1/2)\equiv0\pmod {p^2},\qquad
          F_p'(1/2)\equiv4B/3\pmod p .                       \tag{X2}\label{tag:X2}
\]
To see this, consider $\sum_{j<p}\binom aj\binom{-1-a}j2^{-j}$ as an
integral polynomial in $a$ over $\mathbb Z_p$. It vanishes at $m,m-p$,
where the values are Legendre polynomials at zero of respective odd
degrees $m,p-1-m$. Both monic factors divide it and $-2/3\equiv m\bmod p$.
For the derivative use $F_p(t)\equiv P_m(1-2t)\bmod p$, where $P_m(1)=1$.
The coefficient of degree one gives $P'_m(0)=m(-1)^r\binom{2r}r/4^r$.
Since $B\equiv\binom{-1/2}r=(-1)^r\binom{2r}r/4^r$, \eqref{tag:X2} follows.

\subsubsection{A Laurent coefficient at the supersingular point}
Use the Zagier C parameter $x$ and period $A(x)$ of \eqref{tag:N6.2}, and write
$P=x(1-x)(1-9x)$, $w=x/(1-9x)=h_6$. We need two cubic projections,
\[
 \begin{gathered}
 t_+=27x(1-x)^2/(1+3x)^3,\qquad t_-=27x^2(1-x)/(1-3x)^3,\qquad
 M_\pm=1\pm3x,\\
 F(t_\pm)=M_\pm A(x),\qquad Q(w)=(1-9x)A(x),\qquad q\,dx/dq=P A^2.
 \end{gathered}                                                 \tag{X3}\label{tag:X3}
\]
Indeed, substituting $F(t_\pm)/M_\pm$ in
$(PA')'+(9x-3)A=0$ gives zero by the Gauss equation. The constant
terms are one. Directly $Pt_\pm'=d_\pm M_\pm^2t_\pm(1-t_\pm)$ with
$d_+=1,d_-=2$, so by the mirror equation and leading terms, the two
projections are the parameter of \cite[\S8.2]{Beukers} multiplied
by $27$ and evaluated at $q,q^2$, respectively. The identity for $Q$
is the binomial transform with parameter $-9$ of sequence C.

Fix a sign, write $t=t_\pm$, $M=M_\pm$, $R=(1-9x)/M$ and
$X=\pm1/3$ with that sign. Then $t(X)=1/2$ and $w(X)$ is $-1/6,-1/12$,
respectively. Write $x^\varphi$ for the result of replacing $q$ by $q^p$.
By the weight-one congruences of \cite[Remark 1.3, Theorem 1.4 and
\S\S8.2, 8.7, 8.10]{Beukers},
\[
 \begin{gathered}
 A_p(x)\equiv A(x)/A(x^\varphi),\quad
 M(x^\varphi)\equiv M(x) A_p(x)/F_p(t),\\
 Q_p(w)\equiv R(x) F_p(t)/R(x^\varphi) \pmod {p^2}.             \tag{X4}\label{tag:X4}
 \end{gathered}
\]
The second relation expresses $x^\varphi$ modulo $p^2$ as a rational
function regular at the origin. Substitution into the third gives a
rational identity by injectivity of expansion there. Differentiating
the mirror equation before reduction also gives
\[
       (x^\varphi)'\equiv\frac{pP(x^\varphi)}{P(x) A_p(x)^2}\pmod{p^2}.
\]
We may therefore work with Laurent series at $s=x-X$, inverting the
polynomials with nonzero reduction.

Write $x^\varphi=x^p+pW\bmod p^2$. As $t'(X)$ is a unit, \eqref{tag:X2} and
\eqref{tag:X4} show that $W$ has at worst a simple pole modulo $p$. Indeed, in
the second relation of \eqref{tag:X4} the numerator after subtracting $M(x^p)$
is divisible coefficientwise by $p$, and the reduced denominator has a
simple zero. Moreover $A_p'(X)\equiv F_p'(1/2)t'(X)$ by \eqref{tag:X4} and
$M(X)=2$. Comparing coefficients of $s^{-2}$ in the derivative gives
\[
           [s^{-1}]W=-\frac{1}{(F_p'(1/2)t'(X))^2}\pmod p .
\]
The constant term of $F_p(t)$ is zero modulo $p^2$. Thus after expanding
$1/R(x^p+pW)$ to first order, only the pole contributes to the constant
term of $Q_p(w)$, giving
\[
             Q_p(w(X))\equiv p\frac{(R'/R)(X)}{F_p'(1/2)t'(X)}
             \pmod{p^2}.
\]
The pairs $((R'/R)(X),t'(X))$ are $(3,-9/4)$ and $(-3/4,-9/8)$.
Together with \eqref{tag:X2} this proves \eqref{tag:X1}, including $p=5$.

\subsection{Three squares of Legendre periods}

Put $c_n=\binom{2n}n^2/16^n$,
$V_n=\sum_{k=0}^n\binom{2k}k^2\binom{2n-2k}{n-k}^2$,
$K(z)=\sum c_nz^n$ and $G(z)=K(z)^2=\sum V_n(z/16)^n$.
For $p>3$ the three assertions of \cite[Conjecture 3.2]{SunA} read
\[
 \begin{aligned}
 p=X^2+4Y^2\quad
 &G_p(2)\equiv G_p(-1)\equiv G_p(1/2)
       \equiv4X^2-2p-p^2/(4X^2)\pmod{p^3},\\
 p=4r+3,\ B=\binom{2r}r\quad
 &G_p(2)\equiv G_p(-1)\equiv3p^2/(4B^2)\pmod{p^3},\\
 &G_p(1/2)\equiv-p^2/(4B^2)\pmod {p^3}.
 \end{aligned}                                                  \tag{X5}\label{tag:X5}
\]
These are the bases $8,-16,32$. The first two split values follow from
\cite[Theorem 1.23]{SunYe}. For the third, $K(16t)^2$ is the square of
the eta product in \cite[\S8.1]{Beukers}, of weight two on $\Gamma_0(4)$
with trivial character and sole zero at the pole of $t$. At $t(i/2)=1/32$,
\cite[Theorem 1.15]{Beukers} applies with $c=4Y,d=X$, giving the square
of the unit root $X+2iY$. Expanding by the trace gives the stated value.
See also \cite[Theorem 1.2]{moMaoV} for base $32$. We give a common
argument for the three inert values.

\subsubsection{A quadratic identity for the truncation}
Let $D=z\,d/dz$, $P=(1-z)^2$, $W=z^2-z$. The Gauss equation for $K$
gives the following equation for its square,
\[
  LG=0,\quad L=D^3-z(2D+1)(D^2+D+1/2)+z^2(D+1)^3 .
\]
Set $J(g)=P(2gD^2g-(Dg)^2)+(DP)gDg+Wg^2$. Expansion gives
$DJ(g)=2gLg$, hence $J(G)=0$ by the constant term. With $g_n=[z^n]G$
we have $LG_p=-p^3g_pz^p+p^3g_{p-1}z^{p+1}$. Thus only degrees $p,2p$
in $J(G_p)$ can survive modulo $p^3$. At degree $p$ the difference
from the full series is $-2p^2g_p$, and at $2p$ the leading monomial
of $G_p$ contributes $p^2g_{p-1}^2$. By the binomial theorem modulo $p$
and the convolution, $g_p\equiv2c_p\equiv1/2$ and
$g_{p-1}\equiv c_{(p-1)/2}^2\equiv1\bmod p$. Therefore
\[
                  J(G_p)\equiv p^2(z^{2p}-z^p)\pmod{p^3}.         \tag{X6}\label{tag:X6}
\]
Since $c_j\equiv0\bmod p^2$ for $(p-1)/2<j<p$, we have
$G_p\equiv K_p^2\bmod p^2$. At a rational $p$-integral $z$ with
$z(1-z)$ a unit, $K_p(z)\equiv0\bmod p$ and $DK_p(z)$ a unit, \eqref{tag:X6} yields
\[
       G_p(z)\equiv K_p(z)^2+
            \frac{p^2z}{4(z-1)(DK_p(z))^2}\pmod {p^3}.          \tag{X7}\label{tag:X7}
\]
In fact $p^2\mid G_p(z)$, $D^2G_p\equiv2(DK_p)^2\bmod p$ and
$DG_p\equiv2K_p DK_p\bmod p^2$. The last two terms of $J(G_p)$
are zero modulo $p^3$, so the formula follows on dividing by a unit.

\subsubsection{The three Legendre values}
Take $m=(p-1)/2=2r+1$. The product identity
$(1/2-p/2)_j(1/2+p/2)_j\equiv(1/2)_j^2\bmod p^2$
gives $K_p(z)\equiv P_m(1-2z)\bmod p^2$. In particular
$K_p(1/2)\equiv0$ and $K_p(2)\equiv-K_p(-1)$ to this precision.
Modulo $p$ this is the reciprocal polynomial $\sum_{k=0}^m\binom mk^2z^k$,
which vanishes at $-1$ since $m$ is odd. Extracting $[x^m]$ from
$-mx(1-x)^{m-1}(1+x)^m$, then using reflection and reciprocity at the
zeros, gives
\[
 DK_p(-1)\equiv-m(-1)^rB,\quad
 DK_p(2)\equiv-2 DK_p(-1),\quad DK_p(2)\equiv-2^m DK_p(1/2)\pmod p.
\]
Hence the squares of $DK_p$ at $-1,2,1/2$ are $B^2/4,B^2,B^2$ modulo $p$.

To find the next digit at $-1$, write $H_k=\sum_{j=1}^k1/j$.
For $k\le m$ expand
\[
 c_k\equiv\binom mk^2\left(1+p(2H_{2k}-H_k)\right)\pmod{p^2}.
\]
Since $\sum_{j=1}^k(m+1-j)^{-1}=H_m-H_{m-k}\equiv-(2H_{2k}-H_k)$,
reversing $k\mapsto m-k$ yields
\[
 \frac{K_p(-1)}p\equiv-\sum_{k=0}^m(-1)^k\binom mk^2H_k\pmod p.
\]
Differentiate $(1-x)^m(1+x)^{m+u}$ with respect to $u$ at zero
and extract the central coefficient. This gives
\[
 \begin{aligned}
 -\sum_{k=0}^m(-1)^k\binom mk^2H_k
  &=[x^m](1-x^2)^m\log(1+x)
    =\sum_{j=0}^r\frac{(-1)^j\binom mj}{m-2j}\\
  &=\frac14\sum_{j=0}^m\frac{(-1)^j\binom mj}{m/2-j}
    =\frac{(-1)^r 2^{4r}}{mB}.
 \end{aligned}
\]
The last identity is the partial fraction decomposition of
$(-1)^m m!/\prod_{j=0}^m(u-j)$ at $u=m/2$.
As $2^{4r}\equiv1/4$, $m\equiv-1/2\bmod p$, we find
$K_p(-1)^2\equiv p^2/(4B^2)\bmod p^3$. Substituting in \eqref{tag:X7} proves
the inert line of \eqref{tag:X5}.

\subsection{Six evaluations modulo the square of the prime}

Let $a_n=\sum_{j=0}^n\binom nj^2\binom{2j}j$ and
$S(U,b)=\sum_{n<p}\binom{2n}n U_n b^{-n}$. Write $\epsilon=(p/3)$ and
\[
 E_D=
 \begin{cases}
 4X^2-2p & p=X^2+DY^2,\\
 2p-12X^2 & D=15,\quad p=3X^2+5Y^2,\\
 0 & (-D/p)=-1 .
 \end{cases}
\]
With the prime restrictions shown, we obtain
\[
 \begin{aligned}
 S(Q,18)&\equiv S(Q,-36)\equiv E_3 &&\pmod{p^2}\quad (p>3),\\
 S(Q,-27)&\equiv S(Q,-81)\equiv\epsilon S(a,-45)\\
 &\equiv\epsilon S(a,9)\equiv E_{15} &&\pmod{p^2}\quad(p>5).
 \end{aligned}                                                \tag{X8}\label{tag:X8}
\]
The first line is the two-digit assertion of
\cite[Conjecture 3.3]{SunAIMS} and \cite[Conjecture 5.7]{SunB}.
The second proves the full two-digit chain of
\cite[Conjecture 3.4]{SunAIMS}, with the sign of the journal version.
We derive criteria for the additional digit below. Their evaluation starts in Section~\ref{sec:cat-inert}.

\subsubsection{Identification of the parameters}
Use \eqref{tag:N6.2} with $v_i=P/R_i^2$, $R_0=1-9x^2$,
$R_{36}=1-18x+9x^2$ and $L_i(v_i)=R_iA^2$ for $i=0,36$.
The coefficients of $L_i$ are the numerators of $S(a,b)$ and $S(Q,b)$,
respectively. Let $\lambda=1/v_0$, so that $1/v_{36}=\lambda-36$.
The four specializations are
\[
\begin{array}{c|cccc}
 \tau &(3+\sqrt{-3})/6&\sqrt{-3}/3&(3+\sqrt{-15})/6&(3+\sqrt{-15})/12\\\hline
 \lambda&0&54&-45&9
\end{array}
\]
The first follows from $w=-1/12$ by \cite[\S8.10]{Beukers}.
At the second, $t_+=1/2$ by \cite[\S8.2]{Beukers}, whence
$(3x-1)(9x^2-42x+1)=0$. At the last two, $t(1-t)=-1$ by
\cite[\S9.3]{Beukers} with $t=t_+,t_-$ respectively, since doubling
the last argument gives the preceding one. Clearing denominators gives,
respectively,
\[
 (9x^2+54x+1)g(x)=0,\qquad(9x^2-9x+1)g(x)=0,\quad
 g(x)=(1-9x^2)^2-9P .
\]
At the second point $0<x<1/10$, at the third $x$ is real and at the
fourth $x$ is nonreal. Indeed at the second $q<1/30$ and the eta product
gives $0<w\le q\exp(8q/(1-q)^2)<1/10$. At the third $q$ is real.
At the fourth, reality of $x$ would make $\tau$ and $-\bar\tau$
equivalent under $\Gamma_0(6)$ since $x$ is a Hauptmodul. This would
require $|c\tau+d|=1$, $6\mid c$, impossible for $c\ne0$ by the imaginary
part, and for $c=0$ by the real part $1/4$. Finally $g$ has no real root,
since $g(x)/x^2=(9x+1/x)^2-9(9x+1/x)+54$ for $x\ne0$.
The selected factors now give $\lambda=54,-45,9$ by substitution.

\subsubsection{Ordinary specialization}
The first congruence in \eqref{tag:N6.3} holds for $p>3$. The character on $w_3$
is $+1$ for $L_0$ and $-1$ for $L_{36}$. Indeed $w_3$ exchanges $0,\infty$
and $1,1/9$ in $x$ by the cusp permutation at level six, hence acts as
$m(x)=1/(9x)$. Substitute this in $m'R_i(m)P/(P(m)R_i)$.

The Hecke product in \cite[Proposition 5.1 and proof of Theorem 1.16]{Beukers}
gives the unit root $\chi_i(w_e)(c\tau+d)^2/e$ when $6\mid c$, $e\mid d$,
$|c\tau+d|^2=ep$, the factor $c\tau+d$ is a unit and
$6|\tau|^2,(6/e)\operatorname{Tr}\tau$ are integers.
For clarity, only the root of the Hecke polynomial is used here.
After division by its $p$th power, the lower terms vanish modulo
$p^3$ by the same divisibility as in the proof of
\cite[Theorem 1.13]{Beukers}. The linear coefficient is a unit in
this reduced equation. Thus modulo $p^2$ the root is the polynomial
representing $L_i/L_i^\varphi$ in \eqref{tag:N6.3}. This avoids applying the
full truncation theorem at relative order $1/2$.

For the two points of field discriminant $-15$, write
$\tau=(3+\sqrt{-15})/k$, $k=6,12$. In the first class take
$e=1,c=kY,d=X-3Y$. In the second take $e=3,c=kY,d=3X-3Y$.
In that class the $L_{36}$ value is $-(3X+Y\sqrt{-15})^2/3$,
and for $L_0$ the sign is supplied by $\epsilon$.
At the first point of the table take $e=1,c=6Y,d=X-3Y$.
At the second take $e=1,c=3Y,d=X$ if $Y$ is even. If $Y$ is odd then
$X$ is even, so take $e=3,c=-3X,d=3Y$ and use
$-(3Y-X\sqrt{-3})^2/3=(X+Y\sqrt{-3})^2$.
Choosing the unit embedding and expanding by the trace proves \eqref{tag:X8}
at split primes.

\subsubsection{Supersingular specialization}
The equation $(1-9x^2)^2=\lambda P$ has leading coefficient $81$, so
$x$ is integral. None of its roots reduces to a cusp since $P,1-9x^2$
are coprime for $p>3$. In each use $\lambda-i$ is a unit and so is $R_i$.
At the first two points take $t_-,t_+$ respectively, both equal to $1/2$.
Then \eqref{tag:X2} and \eqref{tag:X4} give $A_p(x)\equiv0\bmod p$ in the inert case.
At the last two take $t_+,t_-$ respectively. The same conclusion follows
from $H_p(-4)\equiv0\bmod p$ proved before \eqref{tag:F15}, using \eqref{tag:N6.8} and \eqref{tag:X4}.
In all four charts $M$ is a unit. At the last two this follows directly
because the numerator of $t_\pm$ is a unit and $t_\pm(1-t_\pm)=-1$.
The derivatives of $t_\pm$ are units by \eqref{tag:X3}. The reduced Legendre
polynomial has simple roots away from $0,1$ by its Gauss equation.

Comparison in \eqref{tag:N6.3} gives
\[
 L_{i,p}(v_i)R_i(x^\varphi)\equiv R_i(x) A_p(x)^2\pmod{p^2}.
\]
By the second equation in \eqref{tag:X4}, $x^\varphi=x^p+pW$ with at worst a
simple pole in $W\bmod p$. Solving for $L_{i,p}$ shows that the correction
containing $pW$ multiplies $A_p^2$, with at least a double zero modulo
$p$. Thus its constant term vanishes. This proves \eqref{tag:X8} without evaluating
the canonical quotient map on a supersingular fibre.

\subsection{The third digit at split primes}

Following the differential calculation leading to \eqref{tag:F11}, we isolate a
polynomial of degree at most $(p+1)/2$. For $i=0,36$ put
$g_n=[v^n]L_i$, $D=v\,d/dv$ and
\[
 \begin{aligned}
 \mathcal L&=D^3-2v(2D+1)(aD(D+1)+b)+4cv^2(2D+1)(2D+3)(D+1),\\
 (a,b,c)&=(10,3,9)\ \text{if }i=0,\qquad (-17,-6,72)\ \text{if }i=36 .
 \end{aligned}
\]
Here $g_p$ denotes the coefficient of degree $p$. Let $Z_i$ be the
polynomial of degree at most $(p+1)/2$ over $\mathbb F_p$ specified by
\[
 Z_i(0)=(g_p-g_1)/p^2,\qquad
            \mathcal L Z_i=4c(g_{p-1}/p)\,v \pmod p .            \tag{X9}\label{tag:X9}
\]
The central binomial factor gives $p\mid g_{p-1}$, while
$p^2\mid g_p-g_1$ by \cite[Theorem 1.1]{Straub} as used in \eqref{tag:N6.3}.
For existence write $\Psi=L_i(v)/L_i(v^\varphi)$. In the Hecke
calculation of \eqref{tag:N6.3}, invert $1+pE$ by $1-pE+p^2E^2$. The degree
bounds in \cite[Proposition 5.1(i)--(iii)]{Beukers} give a polynomial
modulo $p^3$ of degree at most
$\lfloor p/2\rfloor+2\lfloor(p+1)/2\rfloor=p+(p+1)/2$.
Since coefficients below degree $p$ are exact, \eqref{tag:N6.3} gives
\[
             \Psi\equiv L_{i,p}+p^2v^p Z_i\pmod{p^3}.
\]
The coefficient of degree $p$ gives the initial condition of \eqref{tag:X9}.
To obtain the equation, put $\partial=q\,d/dq$ and
$\mathcal P=1-4av+16cv^2$, $\mathcal W=-4bv+12cv^2$.
Then $(\partial\log v)^2=\mathcal P L_i^2$ by $v=P/R_i^2$ and \eqref{tag:X3}.
The calculation of \eqref{tag:F5} gives
$\mathcal L(L_i Z(q))=\mathcal P L_i(D\log q)^3\partial^3 Z(q)$.
For $Z=1/L_i(v(q^p))$ this proves $\mathcal L\Psi\equiv0\bmod p^3$.
By the coefficient recurrence,
\[
 \mathcal L L_{i,p}=-p^3g_pv^p+
        4c(2p-1)(2p+1)pg_{p-1}v^{p+1}
       \equiv-4cpg_{p-1}v^{p+1}\pmod{p^3}.
\]
Since $D(v^p Z_i)\equiv v^p DZ_i\bmod p$, \eqref{tag:X9} follows.
Division by $n^3$ determines each coefficient through the stated degree,
giving uniqueness.

The unit root in the proof of \eqref{tag:X8} represents $\Psi$ modulo $p^3$ by
the Hecke product. Its expansion to that precision agrees with the
target third digit. Thus the split assertions of
\cite[Conjectures 3.3 and 3.4]{SunAIMS} reduce respectively to
$Z_{36}(1/18)=Z_{36}(-1/36)=0$ and $Z_0(1/9)=0$ over $\mathbb F_p$.
See Theorems~\ref{th:cyclo19}, \ref{th:r19nine}, \ref{th:split18} and Proposition~\ref{prop:cartierDomb} for these evaluations and their comparison.

\subsection{The three inert criteria}

Write $h=(p-1)/2$, $g=L_{i,p}$ and $g_k=[v^k]L_i$. Take $i=36$ at
$m=-36,18$ and $i=0$ at $m=9$. Define
\[
 \mathcal C_m=\sum_{k=0}^h\frac{g_k}{(k+1)m^k},\qquad
 y_m=\frac{g(1/m)}{p^2},\qquad E_m=(D^2g)(1/m)\quad\text{in }\mathbb F_p.
\]
Only use $y_m$ on the relevant inert branch of \eqref{tag:X8}. The Catalan sum
$\mathcal C_m$ stops at $h$, so there is no term of index $p-1$.

For $p\equiv2\bmod3$, $p>5$, the third digits at $-36$ and $18$ in
\cite[Conjecture 3.3]{SunAIMS} and \cite[Conjecture 5.7]{SunB} are
equivalent, respectively, to
\[
 \boxed{\quad\mathcal C_{-36}=2\sum_{j=0}^h a_j/9^j=-3/2,\qquad
                   \mathcal C_{18}=0\quad\text{in }\mathbb F_p .\quad}     \tag{X10}\label{tag:X10}
\]
The expression of $\mathcal C_{-36}$ as a sum in $a_j$ is unconditional.
At $p=5$ direct evaluation gives $50,25\bmod125$ in the indicated order.
For \cite[Conjecture 3.4]{SunAIMS} take $p>5$, $(-15/p)=-1$ and put
\[
 c_7=16,\quad c_{11}=4,\quad c_{13}=256,\quad c_{29}=64,\qquad
 \tau_p=\epsilon\frac{31\cdot5^{\lfloor p/3\rfloor}}
 {c_{p\bmod30}\binom{\lfloor p/3\rfloor}{\lfloor p/15\rfloor}^2}.
\]
The third digit at base $9$ is equivalent to the first identity below
in $\mathbb F_p$. We prove the formula for $E_9$ as part of the reduction.
\[
 \begin{gathered}  75\tau_p E_9=46-20\epsilon\mathcal C_9,\\
 E_9=-6(5/p)\sum_{k=0}^{\lfloor p/3\rfloor}
 \frac{k^2\binom{2k}k^2\binom{3k}k}{(-27)^k}\ne0 .\end{gathered}             \tag{X11}\label{tag:X11}
\]
The subsequent arguments in \S\ref{sec:cat-inert} start from these criteria.

\subsubsection{The boundary coefficient}
We have $a_{p-1}\equiv\sum_{j=0}^h\binom{2j}j\equiv(-3)^h\equiv
\epsilon\bmod p$. Reversing the recurrence gives
$a_{p-1-j}\equiv\epsilon a_j/9^j$. Indeed $9^j a_{p-1-j}$ satisfies the
same recurrence modulo $p$, with initial values $\epsilon,3\epsilon$
by the recurrence at $p$. Also $\sum_{j<p}a_j\equiv1$.
To see this write $a_j=\operatorname{CT}\Lambda^j$ with
$\Lambda=(x+y+z)(xy+xz+yz)/(xyz)$ by multinomial expansion and
Vandermonde convolution. Modulo $p$ the geometric sum is
$(\Lambda-1)^{p-1}$ and
\[
 \Lambda-1=\frac{(x+y)(y+z)(z+x)}{xyz}.
\]
Its $(p-1)$st power has constant term $\sum_{j<p}\binom{p-1}j^3\equiv1$.
Thus $Q_{p-1}\equiv\sum_{j<p}a_j/9^j\equiv\epsilon$ by the binomial
transform with parameter $-9$ and reversal. It follows that
$g_{p-1}/p\equiv-\epsilon$ in both cases since
$\binom{2p-2}{p-1}/p\equiv-1$.
The same transform, using $\binom{2k}k\equiv(-4)^k\binom hk$, gives
\[
 \mathcal C_{-36}\equiv\operatorname{CT}\sum_{k=0}^h
 \binom hk\frac{(\Lambda/9-1)^k}{k+1}
 =\operatorname{CT}\frac{1}{h+1}\sum_{j=0}^h(\Lambda/9)^j.
\]
Since $1/(h+1)\equiv2$, this proves the first equality in \eqref{tag:X10}.

\subsubsection{An integrated quadratic identity}
With $\mathcal P,\mathcal W$ as above let
\[
 J(g)=\mathcal P(2gD^2g-(Dg)^2)+(D\mathcal P)gDg+\mathcal Wg^2 .
\]
By $DJ(g)=2g\mathcal Lg$ and the boundary expression after \eqref{tag:X9},
we can integrate coefficientwise except in degrees $p,2p$.
In degree $p+1+k$ for $0\le k\le h$ the result divided by $p^2$ is
$8c\epsilon g_k/(k+1)$ modulo $p$.
Terms with $h<k<p-1$ vanish since $p\mid g_k$.
In degree $p$ comparison with the full series gives
$-2p^2g_p\equiv-4bp^2$. At $2p$ the leading monomial contributes
$(16c(p-1)^2+32c(p-1)+12c)g_{p-1}^2\equiv-4cp^2$.
Thus for $v=1/m$,
\[
 J(g)/p^2\equiv -4bv-4cv^2+8c\epsilon v^2\mathcal C_m\pmod p .        \tag{X12}\label{tag:X12}
\]
If $P_*=\mathcal P(1/m)$ is a unit and $Dg(1/m)\equiv0\bmod p$,
the left side is $P_*(2y_m E_m-(Dg(1/m)/p)^2)$ modulo $p$.
For $\mathcal P(1/m)=0$ exactly, it is
$(D\mathcal P)(1/m)y_m Dg(1/m)$.

\subsubsection{Discriminant $-3$}
Set $B=\binom h{\lfloor p/6\rfloor}$. Use \eqref{tag:N6.6} in $u=t_+-1/2$,
so $z=1-4u^2$. At an inert prime $H_p(1)\equiv0\bmod p^2$ and
$K\equiv-4B^2/9\bmod p$ by \eqref{tag:N6.9}. Substitution in $v=v_{36}$ and
$D_*=R_{36}/(1+3x)^2$, at $x=1/3,(7-4\sqrt3)/3$ respectively, gives
\[
\begin{array}{c|ccc|cc}
 m &v(0)&[u]v &[u^2]v &D_*(0)&[u]D_*\\\hline
 -36&-1/36&0&1/81&-1&0\\
 18 &1/18&5\sqrt3/27&94/81&1/2&-2\sqrt3/3
\end{array}
\]
In the first row compare $[u^2]$ modulo $p$ to get
$Dg=9K=-4B^2$. In the second the linear coefficient in \eqref{tag:N6.6} with
$\delta=-1$, $J(0)=1/4$ gives $Dg/p=-2(3/p)/5$. The quadratic term
modulo $p$ gives $E_{18}=-6K/25=8B^2/75$.
The argument of \eqref{tag:N6.6} applies for $p>23$. The additional inert primes
$11,17,23$ are verified directly by the recurrence of $g_k$ in
\texttt{extra/inerte.py}. At $-36$ we have $\mathcal P=0$,
$D\mathcal P=-1/9$, and at $18$ we have $\mathcal P=25/3$.
Consequently \eqref{tag:X12} yields
\[
 4B^2y_{-36}=-8-4\mathcal C_{-36},\qquad
 16 B^2y_{18}=16-16\mathcal C_{18}.
\]
The required values $-1/(2B^2),1/B^2$ now give precisely \eqref{tag:X10}.

\subsubsection{Discriminant $-15$}
Set $d=(1-3x)/(1+3x)$, $t=t_+$, $z=4t(1-t)$. Then $L_0(v)=dH(z)$ with
\[
 v=-\frac{(d^2-1)(4d^2-1)}{36d^2},\qquad t=-\frac{(d-1)(2d+1)^2}{2}.
\]
At $d_0=(\sqrt5+\sqrt{-3})/4$ one has
$4d_0^4-d_0^2+1=0$, $v=1/9$ and $z=-4$. Put $\chi=(5/p)$.
Then $\sigma d_0=\chi/(2d_0)$ since $(-15/p)=-1$.
Differentiation and reduction by the quartic give at this centre
\[
 \frac{d\log z}{d\log v}=4d_0^2+1,\qquad
 \frac{dt}{d\log v}=\frac{d_0(4d_0^2+7)}5,\qquad
 \frac{\mathrm d\log d}{\mathrm dt}=\frac{2d_0}3 .
\]
The expressions and the equation for $d_0$ show that the changes of local
coordinate have unit derivatives for $p>5$. Write $\Theta=z\,d/dz$.
As established before \eqref{tag:F15}, $H_p(-4)\equiv0\bmod p^2$,
$\Theta H_p(-4)/p\equiv-4\chi/15\bmod p$ and $\Theta^2H_p(-4)$ is a unit.
Twice differentiating \eqref{tag:N6.4} modulo $p$ gives
\[
 E_9=\frac{d_0}{\sigma d_0}(4d_0^2+1)^2\Theta^2 H_p(-4)=-6\chi\Theta^2 H_p(-4).
\]
All indices above $p/3$ vanish modulo $p$ by the factorial valuations,
proving the second assertion of \eqref{tag:X11}.

For the first derivative take $u=t-t_0$, $U=t^\varphi-\sigma t_0$.
Here $J=t(1-t)$ with $J_0=-1$. The reduction of $H_p$ has order two and
$U$ has at worst a simple pole modulo $p^2$ by \eqref{tag:X4}. Writing
$H_p=h_2u^2+\cdots\bmod p$, the derivative in \eqref{tag:N6.4} gives
$[u^{-1}]U\equiv-p/h_2\bmod p^2$, hence $[u](U H_p)\equiv-p\bmod p^2$.
Higher powers of $U$ do not contribute to the linear term since
$U\equiv u^p\bmod p$ and only one factor can contribute a pole at this
precision. Expanding $dH_p/d^\sigma(U)$ gives
\[
 \frac{Dg(1/9)}p\equiv 2\chi d_0^2
 \left(-\frac{4\chi}{15}(4d_0^2+1)+\frac{d_0(4d_0^2+7)}5\frac{2\sigma d_0}3\right)
 =\frac25 .
\]
This calculation uses only \eqref{tag:X4} and the two quotient identities of
\eqref{tag:N6.4}, which follow from \eqref{tag:N6.3} in this chart for $p>5$.
No parity condition on $U$ is needed. Substitution of $\mathcal P=-5/3$
in \eqref{tag:X12} gives $75y_9E_9=46-20\epsilon\mathcal C_9$. Since $E_9$ is a
unit this proves the equivalence in \eqref{tag:X11}.

The script \texttt{extra/control.py} tests \eqref{tag:X1}, \eqref{tag:X2}, \eqref{tag:X5}, \eqref{tag:X8} and
the termination and split evaluations of \eqref{tag:X9} through $1009$.
The script \texttt{extra/inerte.py} checks the rational identities in
the quartic field and $660$ prime--base pairs through $2999$.
The implications for the third digits are discussed in \S\ref{sec:cat-inert}.

\subsection{Three truncations by Legendre orthogonality}

To distinguish Sun's $G_n$ from the square $G$ in \eqref{tag:X5}, write
\[
 G_n^{\rm Sun}=\sum_{j=0}^n\binom{2j}j^2\binom{2n-2j}{n-j}4^{n-j},
 \qquad T(z)=\sum_{n=0}^{p-1}G_n^{\rm Sun}(z/16)^n.
\]
Let $p$ be an odd prime and $h=(p-1)/2$. In the order of bases $-16,8,32$,
the evaluations of \cite[Conjecture 2.3]{SunA} are
\[
 \begin{gathered}\big(T(-1),T(2),T(1/2)\big)\\ \equiv
 \begin{cases}
 (2X-p/(2X))\big(1,(-1)^{h/2},(-1)^{h/2}\big),&p=X^2+4Y^2,\ X\equiv1\bmod4,\\
 \dfrac p{2B}\big(2,3(-1)^{r+1},(-1)^r\big),&p=4r+3,\ B=\binom{2r}r
 \end{cases}\pmod{p^2}.                                         \end{gathered}\tag{X13}\label{tag:X13}
\]
At $p=3$ direct calculation gives $3,0,6$ modulo $9$. Henceforth $p>3$.

\subsubsection{A truncation identity}
Write $Y(z)=P_h(1-2z)$, with $P_h(1)=1$. Here $Y$ with an argument
is a polynomial, while $Y$ without an argument occurs only in the
quadratic representation. For $\deg R<p$ let
\[
 I_R(z)=\int_0^1\frac{R(t)-R(z)}{t-z}\,dt,\qquad
 \ell(z)=\sum_{j=1}^{p-1}z^j/j.
\]
The integral is taken termwise over $\mathbb Q$, so all denominators
introduced lie between $1$ and $p-1$. We claim
\[
 T(z)\equiv(1-z)^h
 \left\{Y(z)+\frac p2\left[Y(z)\ell(z)+z^p I_Y(z)\right]\right\}
                    \pmod{p^2}. \tag{X14}\label{tag:X14}
\]
This is an identity of full polynomials modulo $p^2$. All coefficients
on the right in degrees at least $p$ cancel at that precision.

Indeed $T=[K(z)(1-z)^{-1/2}]_{<p}$ with $K$ as in \eqref{tag:X5}, and the
opposite-parameter comparison gives $K_p\equiv Y\bmod p^2$.
Expand the exponent $-1/2=h-p/2$ to first order in $p$ in degrees
below $p$. For $W=(1-z)^hY$ this gives
\[
 T\equiv W+\tfrac p2[W\ell]_{<p}\pmod {p^2}.
\]
For a monomial $z^n$ of $W$, the tail of $z^n\ell$ has indices $j=p-i$
with $1\le i\le n$. Since $1/(p-i)\equiv-1/i$,
\[
 [W\ell]_{<p}\equiv W\ell+z^p I_W\pmod p,\qquad
 I_{z^n}(z)=\sum_{i=1}^n z^{n-i}/i .
\]
The difference $I_W-(1-z)^hI_Y$ is the integral of $Y(t)$ times
$((1-t)^h-(1-z)^h)/(t-z)$ of degree $h-1$ in $t$.
It vanishes by Legendre orthogonality, equivalently by $h$ integrations
by parts in $Y(t)=(d/dt)^h[t^h(1-t)^h]/h!$. This proves \eqref{tag:X14}.

\subsubsection{The companion polynomial}
Write $Y=\sum y_jz^j$, $H_j=\sum_{i=1}^j1/i$, $H_0=0$. Exactly,
\[
 I_Y(z)=2\sum_{j=0}^h y_j(H_j-H_h)z^j,\qquad
 I_Y(1-z)=(-1)^{h+1}I_Y(z).                                      \tag{X15}\label{tag:X15}
\]
Let $\mathcal D_z=\partial_z z(1-z)\partial_z+h(h+1)$.
For $z$ outside $[0,1]$ direct differentiation gives
$\mathcal D_z(1/(t-z))=\mathcal D_t(1/(t-z))$. Two integrations
by parts and $\mathcal D_tY=0$ show that
\[
 U(z)=\int_0^1\frac{Y(t)}{t-z}\,dt=I_Y(z)+Y(z)\log((z-1)/z)
\]
satisfies $\mathcal D_zU=0$ with the real branch for $z<0$.
Hence $\mathcal D_z I_Y=2Y'$. In coefficients the system has diagonal
$h(h+1)-j(j+1)$ and superdiagonal $(j+1)^2$.
The polynomial in \eqref{tag:X15} satisfies it by $H_{j+1}-H_j=1/(j+1)$ and
the equation for $Y$. Uniqueness follows in degree less than $h$.
Substitution $t\mapsto1-t$ gives the parity formula.
The differential equation and the limit at zero from the left give
\[
 z(1-z)(YU'-Y'U)=-1
\]
as an exact rational identity, since the logarithmic terms cancel.

\subsubsection{Split primes}
Set $q_2=(2^{p-1}-1)/p$ and $\kappa=(2/p)$.
The binomial theorem gives $\ell(z)\equiv(1-z^p-(1-z)^p)/p\bmod p$,
so $\ell(-1)\equiv\ell(2)\equiv-2q_2$ and $\ell(1/2)\equiv q_2\bmod p$.
Let $h$ be even and $W_0=(-1)^{h/2}\binom h{h/2}$.
Then $Y(1/2)=W_0/2^h$ and $I_Y(1/2)=0$. By coefficient extraction,
\[
 \sum_{j=0}^h(-1)^j\binom hj^2(H_h-H_j)
 =[x^h](1-x^2)^h\log(1+x)=\tfrac12W_0(H_h-H_{h/2}).
\]
The first equality follows by differentiating the exponent on $1+x$.
For the second only the even part $\tfrac12\log(1-x^2)$ contributes.
By \eqref{tag:X15} and $y_j\equiv\binom hj^2\bmod p$,
$I_Y(-1)\equiv W_0(H_{h/2}-H_h)\equiv-q_2W_0\bmod p$.
In fact $\ell(-1)=\sum_{j=1}^{p-1}(-1)^j/j\equiv H_h\bmod p$ and
pairing $j$ with $p-j$ gives
$\ell(-1)\equiv2(H_{\lfloor h/2\rfloor}-H_h)\bmod p$.
The expansion following \eqref{tag:X7}, now with even $h$, gives
\[
 Y(-1)\equiv W_0 + p\sum_{j=0}^h(-1)^j\binom hj^2(H_{h-j}-H_h)
 \equiv W_0(1-pq_2/2)\equiv\kappa Y(1/2)\pmod{p^2}.
\]
Here $2^h\equiv\kappa(1+pq_2/2)\bmod p^2$ by squaring.
Since $Y(2)=Y(-1)$ and $I_Y(2)=-I_Y(-1)$, substitution in \eqref{tag:X14}
gives $Y(1/2),\kappa Y(1/2),\kappa Y(1/2)$ in that order.
By \eqref{tag:X5}, $Y(1/2)^2\equiv4X^2-2p\bmod p^2$.
The sign modulo $p$ follows from \cite[Theorem 2.8]{SunA} at base
$-16$. The unique lift of this simple root is $2X-p/(2X)$.
Since $\kappa=(-1)^{h/2}$, this proves the split case.

\subsubsection{Inert primes}
For $h=2r+1$ put $L=Y(-1)/p\bmod p$. The calculation following \eqref{tag:X7}
gives
\[
 L=-\sum_{j=0}^h(-1)^j\binom hj^2 H_j
   =\frac{(-1)^r2^{4r}}{hB}=\frac{(-1)^{r+1}}{2B}\pmod p.
\]
Thus $I_Y(-1)\equiv I_Y(2)\equiv-2L\bmod p$.
At the centre $Y(1/2)=0$ and the Wronskian gives
\[
 I_Y(1/2)=\frac4{Y'(1/2)}=\frac{-2}{P_h'(0)}\equiv-2/B\pmod p.
\]
Indeed $P'_h(0)=h(-1)^rB/4^r$ and $2^{2r}\equiv\kappa/2$,
where $\kappa=(-1)^{r+1}$. The three values in \eqref{tag:X14} are consequently
$2\kappa pL$, $3pL$ and $-\kappa p/(2B)$, giving \eqref{tag:X13}.

The check in \texttt{extra/legendre.py} compares \eqref{tag:X13} and \eqref{tag:X14}
at all three bases for the $430$ odd primes through $3001$.
Through $101$ it also compares the individual coefficients with the
original convolution and evaluates \eqref{tag:X15} by termwise integration.

\subsection{The inert third digit at base \texorpdfstring{$-36$}{-36}}\label{sec:cat-inert}

Keep the notation of \eqref{tag:X9}--\eqref{tag:X12}.
\begin{proposition}\label{prop:third36}
If $p=6r+5$ and $B=\binom{(p-1)/2}{r}$, then
\[
 \sum_{k<p}\binom{2k}k Q_k(-36)^{-k}
 \equiv-\frac{p^2}{2B^2}\pmod{p^3}.
\]
\end{proposition}
\begin{proof}
Take $p>5$. By the reversal in the proof of \eqref{tag:X10}, $\epsilon=-1$
gives $a_j/9^j\equiv-a_{p-1-j}$. Lemma~\ref{lem:domb-partial} gives
$a_h=0$, $\sum_{j<p}a_j=1$ and $\sum_{j\le h}a_j=1/4$ in $\Fp$.
Consequently
\[
 \mathcal C_{-36}=-2\left(\sum_{j<p}a_j-\sum_{j<h}a_j\right)=-3/2.
\]
The first equality of \eqref{tag:X10} now gives the required residue. At $5$ the
direct value $50\bmod125$ agrees with the formula.
\end{proof}
This proves the indicated branch of \cite[Conjecture~3.3]{SunAIMS}
and \cite[Conjecture~5.7]{SunB}. The second base is handled in Corollary~\ref{cor:cartier18}. At split primes we use instead
the correction polynomials of \eqref{tag:X9}.

\subsection{Two singular evaluations for the unweighted sequence}
Here $Q_j$ denotes the individual coefficient in Section~\ref{sec:extra}.
These evaluations use the recurrence without a central binomial factor.
\begin{theorem}\label{th:qedge}
For $p>3$, $r\ge1$, $N=p^r$ and $\epsilon=(p/3)$,
\begin{align*}
 \sum_{k<N}(k+3)Q_k(-8)^{-k}&\equiv (9\epsilon^r-6)p^{2r}
                  \pmod {p^{2r+1}},\\
 \sum_{k<N}(k-2)Q_k(-9)^{-k}&\equiv (6-8\epsilon^r)p^{2r}
                  \pmod {p^{2r+1}}.
\end{align*}
Thus \cite[Conjecture~5.5]{SunB} is the case $r=1$.
\end{theorem}
\begin{proof}
With $Y=\sum_{k<N}Q_kv^k$ and $\theta=v\,d/dv$, the recurrence at the
start of Section~\ref{sec:aims} gives the exact identity
\[
 [(1+17v+72v^2)\theta^2+(17v+144v^2)\theta+6v+72v^2]Y
   =N^2v^N(-Q_N+72vQ_{N-1}).
\]
Coefficients below $N$ vanish. The missing coefficient at $N$ gives
the negative term, and shifting the last available coefficient twice
gives the positive term. The left side specializes to $(\theta+3)Y/8$
at $-1/8$ and $-(\theta-2)Y/9$ at $-1/9$.
Lucas factorization \cite{doLucas} gives $Q_N\equiv Q_1=-6$ and
$Q_{N-1}\equiv Q_{p-1}^r\equiv\epsilon^r$ by the boundary calculation
following \eqref{tag:X11}. Indeed applying Lucas to the two nested sums defining
$Q_k$ separates each digit, since $(-8)^{p^i}\equiv-8$.
Finally $v^N\equiv v\bmod p$ at both points. These substitutions give
the two formulas.
\end{proof}

\subsection{A logarithmic identity for two Catalan evaluations}
\label{sec:cartierLambda}

For a Laurent polynomial in $x,y$ write $\operatorname{CT}_{x,y}$ for
the coefficient of $x^0y^0$. The following identity holds before
specialization of the parameter. The reduction
is proved directly in the Laurent series ring. The two relevant specializations
are $c=16$ for base $18$ and $c=1$ for base $9$.

\begin{theorem}\label{th:cartierLambda}
Let $p$ be odd, $q=p^s$ with $s\ge1$, and put
\[
 \Lambda=(1+x+y)(1+x^{-1}+y^{-1}),\qquad
 \Delta_c=(\Lambda-1-c)^2-4c.
\]
Then in $\mathbb F_p[c]$,
\begin{equation}\label{eq:cartierLambda}
 \operatorname{CT}_{x,y}
  (2\Lambda-2-c)\Delta_c^{(q-1)/2}=4-c^q .
\end{equation}
In fact the sum of the monomials on the left before extraction whose
two exponents are divisible by $q$ is $(2\Lambda-2-c)^q$.
\end{theorem}

\begin{proof}
We give a coefficient proof of the logarithmic Cartier rule needed
here, to account for the poles of individual logarithmic derivatives.
For the one-variable Cartier operator see
\cite[Chap.~4, Exercises~4.12--4.13]{moStich}.
Take $r$ transcendental, $c=r^2$ and $k=\mathbb F_p(r)$. Work in
$k((y))((x))$. Let $\pi_q$ keep exactly the terms $x^i y^j$ with
$q\mid i$ and $q\mid j$, leaving coefficients and exponents unchanged.
Write $D_x=x\partial_x$, $D_y=y\partial_y$. If $f$ is nonzero, then
\[
 \pi_p\left(\frac{D_i f}{f}\right)=
       \left(\frac{D_i f}{f}\right)^p,\qquad i=x,y .
\]
Indeed replace $i$ by $(1+t)i$ in $f$ and divide by $f$, obtaining
a series $F(t)$ with $F(0)=1$. In characteristic $p$ one has
$[t^{p-1}]F'/F=F'(0)^p$. Only terms through degree $p-1$ of $F$
matter since the derivative of $t^p$ vanishes. Factor this truncation
over an algebraic closure as $\prod_j(1-\alpha_jt)$ and use
$-\sum_j\alpha_j^p=(-\sum_j\alpha_j)^p$. On the other hand, $F'/F$
is the transformed $D_i f/f$ divided by $1+t$. The multiplier on a
monomial of $i$-exponent $b\in\mathbb Z$ is therefore
$\binom{b-1}{p-1}$, equal to $1$ for $p\mid b$ and $0$ otherwise.
This already selects the $p$th power, all of whose other exponents
are also multiples of $p$. The substitutions are coefficientwise in
$t$, so the argument also applies to negative exponents. In particular
the coefficient of $d\log x\wedge d\log y$ in
$d\log f\wedge d\log m$ has the same property for any monomial $m$,
by linearity over $\mathbb F_p$. Differentials are taken over $k$.

Choose $z^2=\Delta_c$ in the iterated Laurent field, with
$z/\Lambda$ having constant term $1$ in $x$. This is possible by
extracting a square root with constant term $1$ in
$k((y))[[x]]$ from $\Delta_c/\Lambda^2$. Put
\[
 w=\frac{\Lambda-1-c+z}{2r},\qquad
 r(w+w^{-1})=\Lambda-1-c,\qquad r(w-w^{-1})=z .
\]
For each cyclic ordering $(u,v,t)$ of $(x,y,1)$ write
\[
 X=\frac{u}{v+t},\qquad Y=\frac vt,\qquad
 a=\frac{(v+t)^2}{vt},\qquad f=\frac{1-rwX}{w-rX}.
\]
Then $\Lambda=aX+X^{-1}+a+1$ and
$d\log X\wedge d\log Y=d\log x\wedge d\log y$.
Indeed replacing $X$ by $u/t=X(1+Y)$ leaves the wedge unchanged,
and the three monomial pairs $(x,y),(y/x,1/x),(1/y,x/y)$
all have determinant $1$. At fixed $Y$, with $D=X\partial_X$, one
has $Dw/w=(aX-X^{-1})/z$ and
\[
 M=(1-rwX)(1-rX/w)=(c-a)X(1+X)\ne0 .
\]
Consequently
\begin{align*}
 z\frac{Df}{f}
 &=\frac{(cX^2-1)(aX-X^{-1})-X\Delta_c}{M}\\
 &= a(X+1)+2X^{-1}-\frac{c-1}{1+X}.
\end{align*}
The first equality follows by differentiating both factors of $f$.
The second follows by substituting
$\Delta_c=(aX+X^{-1}+a-c)^2-4c$ and cancelling $(c-a)X$.
Here $D$ can equivalently be evaluated on the separable algebraic
extension generated by $z$.

The cyclic sums of $a(X+1)$, $X^{-1}$ and $(1+X)^{-1}$ are
$2\Lambda$, $\Lambda-3$ and $2$, respectively. For example the first
summand is $(u+v+t)(v^{-1}+t^{-1})$, and the last is
$(v+t)/(u+v+t)$. Hence
\begin{equation}\label{eq:cartierLogLambda}
 \frac{2\Lambda-2-c}{z}\,d\log x\wedge d\log y
 =\frac12\sum_{\rm cyc} d\log f\wedge d\log Y .
\end{equation}
It follows that $B=(2\Lambda-2-c)/z$ satisfies $\pi_p B=B^p$.
Since $\pi_{p^s}(G^p)=(\pi_{p^{s-1}}G)^p$ for every $G$, iteration
gives $\pi_q B=B^q$. Multiplication by $z^q$ commutes with $\pi_q$
because all its exponents are multiples of $q$. Thus
\[
 \pi_q\big((2\Lambda-2-c)\Delta_c^{(q-1)/2}\big)
 =\pi_q(z^q B)=(2\Lambda-2-c)^q.
\]
Take constant terms and use $\operatorname{CT}_{x,y}\Lambda=3$.
The resulting polynomial identities descend to $\mathbb F_p[c]$
because $r$ is transcendental.
\end{proof}

\begin{corollary}\label{cor:cartierN}
Let $N\ge2$ and let $x_1,\ldots,x_N$ be independent variables. Put
\[
 \Lambda_N=\left(\sum_i x_i\right)\left(\sum_i x_i^{-1}\right),
 \quad \Delta_{N,c}=(\Lambda_N-1-c)^2-4c,\quad
 L_{N,c}=(N+1)(\Lambda_N-1)-(N-1)c .
\]
With $q$ as in Theorem~\ref{th:cartierLambda}, let $\pi_q$ retain
terms with all $N$ exponents divisible by $q$. Then
\[
 \pi_q\big(L_{N,c}\Delta_{N,c}^{(q-1)/2}\big)=L_{N,c}^{\,q},
 \qquad
 \operatorname{CT}\big(L_{N,c}\Delta_{N,c}^{(q-1)/2}\big)
       =(N-1)(N+1-c^q).
\]
No conditions on $N$ modulo $p$ are needed.
\end{corollary}
\begin{proof}
The coefficient proof of the logarithmic rule works one variable
at a time in any iterated Laurent field. Choose $z,w$ as in that
proof, with $\Lambda_N$ in place of $\Lambda$ and $x_1$ as the
outermost Laurent variable. For each $i$ put
\[
 X_i=\frac{x_i}{\sum_{j\ne i} x_j},\qquad
 a_i=\left(\sum_{j\ne i}x_j\right)\left(\sum_{j\ne i}x_j^{-1}\right),
 \qquad f_i=\frac{1-rwX_i}{w-rX_i}.
\]
Since $x_i\partial_{x_i}X_i=X_i$ and $a_i$ is independent of $x_i$,
the same differentiation gives
\[
 z\,\frac{x_i\partial_{x_i}f_i}{f_i}
 =a_i(X_i+1)+2/X_i-(c-1)/(1+X_i).
\]
The three sums of $a_i(X_i+1)$, $1/X_i$ and $1/(1+X_i)$ are
$(N-1)\Lambda_N$, $\Lambda_N-N$ and $N-1$ respectively. Thus
$L_{N,c}/z$ is a sum of logarithmic derivatives. Apply the rule
and multiply by $z^q$, then use $\operatorname{CT}\Lambda_N=N$.
\end{proof}

For $N=3$ one may set $x_3=1$ after dividing the other variables by
$x_3$. This recovers twice \eqref{eq:cartierLambda}.
For $N=4$ the moments $\operatorname{CT}\Lambda_4^n$ are the Domb
numbers $D_n$. Indeed multinomial expansion gives the sum of the
squares of all multinomial coefficients with four parts. Fixing the
sum $j$ of the first two parts gives
$\binom nj^2\binom{2j}j\binom{2n-2j}{n-j}$ by Vandermonde convolution.

\smallskip\noindent\textit{An alternative proof by permutation.}
Adjoin $x_{N+1}$ and write
$\Lambda_{N+1}-c=\Lambda_N+1-c+A x_{N+1}+B/x_{N+1}$, with
$A=\sum_{i\le N}x_i^{-1}$ and $B=\sum_{i\le N}x_i$. For $h_q=(q-1)/2$,
\[
 \operatorname{CT}_{x_{N+1}}(\Lambda_{N+1}-c)^{q-1}
 =\sum_{j=0}^{h_q}\binom{q-1}{2j}\binom{2j}j
   \Lambda_N^j(\Lambda_N+1-c)^{q-1-2j}
 =\Delta_{N,c}^{h_q}.
\]
Indeed $\binom{q-1}{2j}=1$ in the field by the geometric series
for $(1+u^q)/(1+u)$, and
$\binom{2j}j=(-4)^j\binom{h_q}j$ for $0\le j\le h_q$ by comparing
$(1-4u)^{-1/2}$ with $(1-4u)^{h_q}$ below degree $q$.
The last equality uses $(\Lambda_N+1-c)^2-4\Lambda_N=\Delta_{N,c}$.

Let $\Lambda_N^{(i)}$ be the expression formed by omitting variable
$i$ from the $N+1$ variables. Counting ordered pairs of distinct
indices gives
$\sum_i\Lambda_N^{(i)}=(N-1)\Lambda_{N+1}+N+1$.
Inside the constant term against $(\Lambda_{N+1}-c)^{q-1}$, one may
therefore replace $(N+1)\Lambda_N$ by this sum by permutation
invariance. The desired constant term becomes
$(N-1)\operatorname{CT}(\Lambda_{N+1}-c)^q=(N-1)(N+1-c^q)$.
For the full projection, every exponent vector in a product of at
most $q$ ratios $x_i/x_j$ has coordinate sum zero and sum of its
positive entries at most $q$. The only possible nonconstant terms
retained by $\pi_q$ are thus $x_i^q/x_j^q$ with $i\ne j$. These
require all $q$ ratios to equal $x_i/x_j$, giving coefficient $N+1$
in each case as asserted.

\begin{corollary}\label{cor:cartier18}
Let $p>3$ and $h=(p-1)/2$. For $g=L_{36,p}$ one has
\begin{equation}\label{eq:cartier18}
 \mathcal C_{18}=2g(1/18)\quad\text{in }\mathbb F_p .
\end{equation}
For $p\equiv2\bmod3$ and $B=\binom h{\lfloor p/6\rfloor}$ it follows that
\[
 \sum_{j=0}^{p-1}\binom{2j}j Q_j\,18^{-j}
       \equiv p^2/B^2\pmod{p^3}.
\]
This gives the inert assertion at $18$ of
\cite[Conjecture~3.3]{SunAIMS} and \cite[Conjecture~5.7]{SunB}.
\end{corollary}

\begin{proof}
Put $U=\Lambda-9$, so that $\operatorname{CT}_{x,y}U^j=Q_j$
by the binomial transform in the proof of \eqref{tag:X10}.
With $c=16$ one has $\Delta_{16}=U(U-16)$ and $2\Lambda-18=2U$.
Taking $q=p$ in \eqref{eq:cartierLambda} therefore gives
\[
 \sum_{k=0}^h\binom hk(-16)^k Q_{p-k}=-6
        \quad\text{in }\mathbb F_p.
\]
The term at $k=0$ is already $Q_p=-6$ by Frobenius. To reverse the
remaining coefficients put $R_j=72^j Q_{p-1-j}$. For $0\le j<p-1$
these satisfy the recurrence for $Q$,
\[
 (j+1)^2 R_{j+1}=(-17j(j+1)-6)R_j-72j^2R_{j-1},
\]
with the last term omitted for $j=0$. Indeed use the recurrence for
$Q$ at index $p-1-j$ and reduce modulo $p$. The boundary computation
following \eqref{tag:X11} gives $R_0=Q_{p-1}=(p/3)=\epsilon$.
Induction gives $R_j=\epsilon Q_j$. Subtracting the term at $k=0$,
putting $k=j+1$, and dividing by $-16\epsilon$ now yields
\[
 \sum_{j=0}^{h-1}\binom h{j+1}(-2/9)^j Q_j=0 .
\]
Since $-2\binom h{j+1}=(2-1/(j+1))\binom hj$ in the field for
$0\le j\le h$, and $\binom{2j}j=(-4)^j\binom hj$, the last sum
times $-2$ is exactly $2g(1/18)-\mathcal C_{18}$. This proves
\eqref{eq:cartier18}. For inert $p$ the reduction of $g(1/18)$ is
zero by \eqref{tag:X8}. Thus $\mathcal C_{18}=0$, which proves the
third digit by \eqref{tag:X10} for $p>5$. At $p=5$ direct summation
gives $25\bmod125$ as required.
\end{proof}

\subsection{The logarithmic calculation at every prime-power precision}
\label{sec:gaussLift}

The logarithmic argument also controls higher digits. To state this precisely,
let $N$ be a positive odd integer and retain $\Lambda,\Delta_c$ from
Theorem~\ref{th:cartierLambda}. For $i,j\in\mathbb Z$ define the integral
polynomials
\[
 T_N(i,j;c)=[x^{Ni}y^{Nj}](2\Lambda-2-c)\Delta_c^{(N-1)/2}.
\]
We will allow the coefficient to be extracted at fractional slopes as well,
by keeping the multiplier $m$ out of the exponents in the next statement.
The calculation is related to Gauss congruences for logarithmic derivatives
\cite[\S4]{BHS}. The factors here belong to a quadratic extension.
We give the lift directly, including the substitution on the parameter.

\begin{theorem}\label{th:gaussLift}
For every odd prime $p$, every positive odd integer $m$, $s\ge1$, and
$(a,b)\in\mathbb Z^2$, put
\[
 T_{m,s}^{[a,b]}(c)=[x^{ap^s}y^{bp^s}]
    (2\Lambda-2-c)\Delta_c^{(mp^s-1)/2},
\]
also allowing $s=0$ in the definition. Then in $\mathbb Z[c]$
\begin{equation}\label{eq:gaussLift}
 T_{m,s}^{[a,b]}(c)\equiv T_{m,s-1}^{[a,b]}(c^p)\pmod{p^s}.
\end{equation}
In particular $T_{mp^s}(i,j;c)\equiv
T_{mp^{s-1}}(i,j;c^p)\bmod p^s$ at every integral slope.
\end{theorem}

\begin{proof}
All differentiations in this proof hold $c$ fixed. Put
$\mathcal R=\mathbb Z_p((y))((x))[[c]]$ and use the endomorphism
$\sigma$ sending $(x,y,c)$ to $(x^p,y^p,c^p)$, fixing scalars.
The Laurent series rings are iterated in the indicated order. In particular
$\sigma(H)\equiv H^p\bmod p$ for every $H\in\mathcal R$, and
$\operatorname{CT}_{x,y}\sigma(H)$ is
$(\operatorname{CT}_{x,y}H)(c^p)$.
Let $D_i=i\partial_i$ for $i=x,y$. We have
$D_i\sigma=p\sigma D_i$. Each $D_i$ kills constant coefficients
after extraction.

Choose $z^2=\Delta_c$ with $z|_{c=0}=\Lambda-1$.
This is a unit in $\mathcal R$ since $\Lambda-1$ has initial
$x$-term $(1+y)x^{-1}$, a unit monomial times a unit in
$\mathbb Z_p((y))$. Recursively solving the square root equation
only requires division by $2(\Lambda-1)$.
Put $W=(\Lambda-1-c+z)/2$, so $W+c/W=\Lambda-1-c$.
In the three cyclic charts of \eqref{eq:cartierLogLambda}, take
\[
 f_*=(1-WX)/(W-cX).
\]
Replacing $rw$ by $W$ changes $f$ there by a factor independent of
$x,y$. At $c=0$ the numerator of $f_*$ is $-a_* X(1+X)$, where
$a_*=(v+t)^2/(vt)$ in that chart, and the denominator is $\Lambda-1$.
Each is a unit. Indeed $v+t$ and $u+v+t$ in those expressions have
initial Laurent coefficient $1$ in the iterated order.
Thus $f_*\in\mathcal R^\times$ in all three charts.
The rational differentiation giving \eqref{eq:cartierLogLambda}
works in characteristic zero with these choices. If $Y=x^i y^j$
in a chart, set $D_Y^*=jD_x-iD_y$. We obtain
\[
 B=(2\Lambda-2-c)/z=\tfrac12\sum_{\rm cyc} D_Y^* f_*/f_*.
\]

For a unit $f\in\mathcal R$ and either Euler derivative $D$, define
$L_f=p^{-1}\log(f^p/\sigma(f))$ in the $p$-adic completion of
$\mathcal R$. This is integral because the quotient lies in
$1+p\mathcal R$ and the logarithm divided by $p$ converges there.
The derivatives and constant term maps extend by continuity, since
they preserve divisibility by every $p^j$. Differentiating the logarithm
gives
\[
 D L_f=Df/f-\sigma(Df/f).
\]
It follows that $B-\sigma B=\frac12\sum_{\rm cyc}D_Y^*L_{f_*}$.

Finally let $H=x^{-a}y^{-b}z^m$. Then
$T_{m,s}^{[a,b]}(c)=\operatorname{CT}_{x,y}B H^{p^s}$.
For each chart, integration by parts gives
\[
 \operatorname{CT}_{x,y}(D_Y^*L_{f_*})H^{p^s}
 =-p^s\operatorname{CT}_{x,y}
 L_{f_*}H^{p^s-1}D_Y^* H.
\]
Thus we may replace $B$ by $\sigma B$ modulo $p^s$ in this
constant term. Since $H^p\equiv\sigma H\bmod p$, the binomial
theorem applied $s-1$ more times gives
$H^{p^s}\equiv\sigma(H^{p^{s-1}})\bmod p^s$.
After both replacements the result is
$\operatorname{CT}_{x,y}\sigma(BH^{p^{s-1}})$.
This proves \eqref{eq:gaussLift} coefficient by coefficient. Both
sides are polynomials since the exponents $mp^s-1$ are even.
\end{proof}

\begin{corollary}\label{cor:gaussLift}
For every fixed $c_0\in\Zp$ we have
\[
 T_{m,s}^{[a,b]}(c_0)\equiv T_{m,s-1}^{[a,b]}(c_0)\pmod{p^s}.
\]
The same precision holds for the constant terms at both $c_0=1$ and
$c_0=16$, and is sharp in general.
\end{corollary}
\begin{proof}
Write $U_j=T_{m,j}^{[a,b]}$ and $E_0=U_0$.
By \eqref{eq:gaussLift}, $E_j(c)=(U_j(c)-U_{j-1}(c^p))/p^j$
is integral for $j\ge1$. Iteration gives
$U_s(c)=\sum_{j=0}^s p^j E_j(c^{p^{s-j}})$.
Since $c_0^{p^k}\equiv c_0^{p^{k-1}}\bmod p^k$ for $k\ge1$ by
Fermat's congruence and the binomial theorem, each term with $j<s$
agrees with its predecessor modulo $p^s$. For instance
$T_1(0,0;16)=-12$ while $T_5(0,0;16)\equiv3\bmod25$, by
expanding $(2\Lambda-18)((\Lambda-9)(\Lambda-25))^2$ and using
$\operatorname{CT}\Lambda^j=1,3,15,93,639,4653$ for $0\le j\le5$.
\end{proof}

\begin{corollary}\label{cor:gaussN19}
For $N\ge2$ let $\mathbf x=(x_1,\ldots,x_N)$ and
$\mathbf a\in\mathbb Z^N$. In the notation of
Corollary~\ref{cor:cartierN} define
\[
 B_s(c)=[\mathbf x^{p^s\mathbf a}]
      L_{N,c}\Delta_{N,c}^{(mp^s-1)/2}.
\]
For $p,m$ as in Theorem~\ref{th:gaussLift} we have
$B_s(c)\equiv B_{s-1}(c^p)\bmod p^s$ and
$B_s(c_0)\equiv B_{s-1}(c_0)\bmod p^s$ for all $c_0\in\Zp$.
\end{corollary}
\begin{proof}
If $\sum_i a_i\ne0$ both coefficients vanish by homogeneity.
Use the iterated Laurent ring on the $N$ variables with $x_1$
outermost, with coefficient ring $\Zp$ and with $c$ adjoined
as a power series variable last. At $c=0$ take $W=\Lambda_N-1$
and $z=\Lambda_N-1$ and lift as in Theorem~\ref{th:gaussLift}.
The initial $x_1$-coefficient of $\Lambda_N-1$ is $\sum_{j>1}x_j$,
a unit. With $X_i,a_i^*$ denoting $X_i,a_i$ in the proof of
Corollary~\ref{cor:cartierN}, the constant coefficient in $c$ of
$1-WX_i$ is $-a_i^* X_i(1+X_i)$. Each factor is a unit since
the sums of variables and of their inverses have leading coefficient
one. Thus $f_i^*=(1-WX_i)/(W-cX_i)$ is a unit for each $i$.
The same rational differentiation gives
$L_{N,c}/z=\sum_i (x_i\partial_{x_i}f_i^*)/f_i^*$.
Apply the logarithm and the constant term argument above with
$H=\mathbf x^{-\mathbf a}z^m$. This proves the polynomial
congruence. The iteration in Corollary~\ref{cor:gaussLift} then
gives the specialization.
\end{proof}

\subsection{A cubic trace for the inert sum at base \texorpdfstring{$18$}{18}}
\label{sec:catalan-trace}

Let $p=6m+5$, $n=2m+1$, $h=(p-1)/2$. Work over $\mathbb F_p$.
We give two equivalent tests for the second condition of \eqref{tag:X10}.
The shorter test needs two polynomials of degree $m$. Neither test
assumes an evaluation at base $18$.

Write $P_j$ for the Legendre polynomials and put
\[
 H(z)=P_n(\sqrt{1-z})^2=\sum_{k=0}^{n}h_k z^k,\qquad
 h_k=\binom{2k}k^2\binom{3k}k108^{-k}.
\]
The coefficient identity follows from the terminating Clausen formula
used in Section~\ref{sec:domb}. In particular $H(0)=1$ and $H(1)=0$.
Our first reduction is
\[
 3-4\mathcal C_{18}
 =\sum_{k=1}^n (1+6k)h_k2^{-k}\sum_{j=1}^k\frac{2^j}{j}.
 \tag{CT1}\label{eq:ct-one}
\]
In addition,
\[
 (H+6zH')(1/2)=0. \tag{CT2}\label{eq:ct-two}
\]

\begin{proof}
Let $g=L_{36,p}$ in the notation of \eqref{tag:X10}, and set
$I(v)=\int_0^v g(w)\,dw$. The integral is defined coefficientwise
since $\deg g\le h$. Thus $I(1/b)=\mathcal C_b/b$ for $b=-36,18$.
Use the coordinate $x$ from \eqref{tag:N6.2} and set
\[
 s=\frac{1-3x}{1+3x},\qquad u=2s^2-1,\qquad T_3(u)=4u^3-3u .
\]
In these variables
\[
 \frac{R_{36}}{(1+3x)^2}=u,\qquad v=v_{36}=\frac{(1-u)(2u+1)}{72u^2},
 \qquad 1-2t_3=T_3(s).
\]
By \eqref{tag:N6.2}--\eqref{tag:N6.3}, after reduction,
\[
 g(v)=u^{1-p}\Phi(T_3(u)),\qquad \Phi(t)=H((1-t)/2).
\]
Indeed the ratio of the periods is $u$, its Frobenius image reduces
to $u^p$, and $T_3(s)^2=(1+T_3(u))/2$. This is an identity of rational
functions, so no Frobenius quotient has to be evaluated at a zero.

Define $A(u)=-72u^p I(v(u))$. It is a Laurent polynomial with exponents
between $-1$ and $p$, since $2(h+1)=p+1$. Differentiation gives
\[
 A'(u)=\frac{u+2}{u^2}\Phi(T_3(u)).
\]
Let $S(t)$ be the sum of $A(u)$ over the three roots of $T_3(u)=t$.
The trace of $1/u$ is $-3/t$. The traces of $u^j$ for $0\le j\le p$
are polynomials of degree at most $\lfloor j/3\rfloor$, by the relation
$4u^3=3u+t$. Thus $S$ has exponents in $[-1,n]$. Since the product of
the roots is $t/4$, differentiating the trace gives
\[
 S'(t)=\Phi(t)\left(\frac1t-\frac6{t^2}\right)
       =\frac{\Phi(t)-6\Phi'(t)}{t}+6\left(\frac{\Phi(t)}t\right)' .
 \tag{CT3}\label{eq:ct-three}
\]
The coefficient of $t^{-1}$ on the left is zero. Thus
$\Phi(0)-6\Phi'(0)=0$, which is \eqref{eq:ct-two}.

At $t=1$ the roots are $1,-1/2,-1/2$, all mapping to $v=0$.
At $t=-1$ they are $-1,1/2,1/2$, mapping to $-1/36,1/18,1/18$.
Using $\mathcal C_{-36}=-3/2$ from Section~\ref{sec:cat-inert} (also immediate by direct summation at $p=5$) yields
\[
 S(1)=0,\qquad S(-1)=3-4\mathcal C_{18}.
\]
Multiplicity is included here since $A$ is regular at all four points.
The derivative in \eqref{eq:ct-three} determines the difference of these
values because the only exponent divisible by $p$ in $[-1,n]$ is zero.
Separate the exact derivative on the right and substitute $t=1-2z$ in
the polynomial part. This gives
\[
 \begin{aligned}
 S(-1)-S(1)
 &=-6-2\int_0^1\frac{H(z)+3H'(z)}{1-2z}\,dz\\
 &=-2\int_0^1\frac{H(z)+6zH'(z)}{1-2z}\,dz .
 \end{aligned} \tag{CT4}\label{eq:ct-four}
\]
Both quotients are polynomials by \eqref{eq:ct-two}. In the last
numerator replace $z^k$ by $z^k-2^{-k}$, which leaves it unchanged.
Termwise integration of
\[
 \frac{z^k-2^{-k}}{1-2z}=-\sum_{j=1}^k2^{j-k-1}z^{j-1}
\]
proves \eqref{eq:ct-one}.
\end{proof}

\subsection{A reduction to degree \texorpdfstring{$(p-5)/6$}{(p-5)/6}}
\label{sec:catalan-short}

Put $P=P_n$, $Q=P_{n-1}$ and
$B_0=Q(0)=(-1)^m\binom{2m}m/4^m$. Define
\[
 Y(x)=\frac{P(\sqrt{1-x})}{\sqrt{1-x}}
     ={}_2F_1(-m,m+3/2;1;x).
\]
The last equality follows from the Legendre equation and $Y(0)=1$.
Write $Y_j=[x^j]Y$. Define $K(x)=\sum_{j=0}^m K_jx^j$ by $K_0=1$ and
\[
 (j+1)^2 K_{j+1}
 =(j+1/6)(j+1/3)K_j+\tfrac12(n B_0)^2 Y_j,\qquad 0\le j<m .
 \tag{CT5}\label{eq:ct-five}
\]
All values and derivatives in the next display are taken at $x=1/2$.
We claim the exact alternative
\[
 3-4\mathcal C_{18}=
 \begin{cases}
 -12K/Y,&Y\ne0,\\[2pt]
 2(K+6K')/Y',&Y=0 .
 \end{cases} \tag{CT6}\label{eq:ct-six}
\]
In particular, the desired vanishing of $\mathcal C_{18}$ amounts to
$4K+Y=0$ in the first case and $2K+12K'=3Y'$ in the second.
Both identities now follow from Corollary~\ref{cor:cartier18}
and the equivalence proved below.

\begin{proof}
Use the polynomial $W_{r-1}$ from the second Legendre solution in
the proof of \eqref{tag:D9}, with $W_{-1}=0$. Write
$\lambda_r=r(r+1)$ and
$\mathcal D_r f=((1-y^2)f')'+\lambda_r f$.
The Legendre equation gives $\mathcal D_r W_{r-1}=2P_r'$ by
differentiating the logarithmic factor of the second solution.
As $P_r'=\sum_{j<r,\ r-j\ {\rm odd}}(2j+1)P_j$, this implies
\[
 W_{r-1}(y)=2\sum_{\substack{0\le j<r\\ r-j\ {\rm odd}}}
       \frac{(2j+1)P_j(y)}{\lambda_r-\lambda_j}.
 \tag{CT7}\label{eq:ct-seven}
\]
The expansion of $P_r'$ follows by telescoping
$P_{j+1}'-P_{j-1}'=(2j+1)P_j$ with $P_0'=0$ and $P_1'=1$.
All eigenvalue differences above are units for $r\le n$, since
$\lambda_r-\lambda_j=(r-j)(r+j+1)$ and $2n<p$.

Write $\langle f(c)\rangle$ for the constant term in $q$ after
$c=(q+q^{-1})/2$. In particular
$\langle c^{2j}\rangle=4^{-j}\binom{2j}j$.
Define $Z(x)=\langle W_{n-1}(\sqrt x\,c)\rangle$.
We first verify that
\[
 K=n B_0 Z,\qquad
 \langle P'(\sqrt x\,c)\rangle=n B_0 Y(x).
 \tag{CT8}\label{eq:ct-eight}
\]
The second identity follows by expanding
$P'(y)=nB_0\,{}_2F_1(-m,m+3/2;1/2;y^2)$ from the differentiated
Legendre equation. For the first one, averaging $\mathcal D_n W_{n-1}=2P'$
and writing $\theta_x=x\,d/dx$ gives
\[
 4\big(\theta_x^2-x(\theta_x-n/2)(\theta_x+(n+1)/2)\big)Z
       =2xnB_0Y .
\]
For example $x\langle W_{n-1}''(\sqrt x\,c)\rangle=4\theta_x^2Z$ by
the ratio of consecutive even moments of $c$. The three-term recurrence
starting with $W_{-1}=0$, $W_0=1$ gives
$Z(0)=W_{n-1}(0)=1/(n B_0)$. Since $n\equiv-2/3$ and $\deg Z\le m$,
the coefficient recurrence is exactly \eqref{eq:ct-five}.
This proves \eqref{eq:ct-eight}.

Choose $a^2=1/2$ over $\overline{\mathbb F}_p$. In \eqref{eq:ct-four}
put $z=1-y^2$ and use
$(1-y^2)P'=n(Q-yP)$. Writing $I_*=3-4\mathcal C_{18}$, we get
\[
 I_*=2\int_0^1\frac{P(y)(4Q(y)-3yP(y))}{a^2-y^2}\,dy,\qquad
 P(a)(4Q(a)-3aP(a))=0.
 \tag{CT9}\label{eq:ct-nine}
\]
The second identity follows from \eqref{eq:ct-two}, so the integrand
is a polynomial. The substitution is valid for formal integrals since
all resulting polynomial degrees are less than $p-1$.

Let $C_e,C_o$ be the even and odd parts in $y$ of the kernel
$\sum_{j<n}(2j+1)P_j(a)P_j(y)$. By Christoffel--Darboux
\cite[\S18.2(v)]{doDLMF}, or by telescoping the three-term recurrence,
\[
 \begin{aligned}
 C_e(y)&=n\frac{aP(a)Q(y)-yQ(a)P(y)}{a^2-y^2},\\
 C_o(y)&=n\frac{yP(a)Q(y)-aQ(a)P(y)}{a^2-y^2}.
 \end{aligned}
\]
We need the following two integrals, where $Z$ on the right is taken at
$1/2$.
\[
 \int_0^1 PC_e\,dy=\frac{nB_0}{2}Z,\qquad
 \int_0^1 QC_o\,dy=-\frac{aB_0}{2}\langle W_{n-2}'(ac)\rangle .
 \tag{CT10}\label{eq:ct-ten}
\]
Indeed, subtraction of the two Legendre equations gives, for $j<r\le n$,
\[
 (\lambda_r-\lambda_j)\int_0^1 P_rP_j\,dy
       =P_r'(0)P_j(0)-P_r(0)P_j'(0).
\]
The constant term version of the addition theorem
\cite[\S14.18(ii)]{doDLMF} reads
\[
 P_j(a)P_j(b)=
 \left\langle P_j\big(ab+\sqrt{(1-a^2)(1-b^2)}\,c\big)\right\rangle .
\]
This is a polynomial identity after averaging and can be reduced
modulo $p$. At $b=0$ it gives $P_j(a)P_j(0)=\langle P_j(ac)\rangle$.
Differentiating first gives $P_j(a)P_j'(0)=a\langle P_j'(ac)\rangle$.
Substitute these identities into \eqref{eq:ct-seven} with $r=n,n-1$,
using $P'(0)=nB_0$ and $Q'(0)=0$. This proves \eqref{eq:ct-ten}.

If $P(a)\ne0$, then $4Q(a)=3aP(a)$ by \eqref{eq:ct-nine}. Hence
\[
 I_*=\frac{8}{naP(a)}\int_0^1PC_e\,dy
     =\frac{4B_0 Z}{aP(a)}=-\frac{12K}{Y}.
\]
If $P(a)=0$, then $Q(a)\ne0$ since adjacent Legendre polynomials
cannot have a common root by the recurrence. In this case
\[
 I_*=\frac{2}{nQ(a)}
      \left(3\int_0^1PC_e\,dy-\frac4a\int_0^1QC_o\,dy\right)
     =\frac{B_0}{Q(a)}
      \left(3Z+\frac4n\langle W_{n-2}'(ac)\rangle\right).
\]
The derivative relation for the second Legendre solution
\cite[\S14.10]{doDLMF} gives
\[
 W_{n-2}'(y)=yW_{n-1}'(y)-nW_{n-1}(y)+P'(y)/n.
\]
Indeed, substitute its logarithmic expression in the relation
$Q_{n-1}'(y)=yQ_n'(y)-nQ_n(y)$ for the second solutions $Q_j$.
Averaging and using \eqref{eq:ct-eight} with $Y(1/2)=0$ gives
$\langle W_{n-2}'(ac)\rangle=Z'-nZ$.
Also $Y'(1/2)=-P'(a)=-2nQ(a)$. Substituting and using $n=-2/3$
in the field proves the second line of \eqref{eq:ct-six}.
\end{proof}

\smallskip\noindent\textit{Which branch occurs.}
Since $Y(1/2)^2=2H(1/2)$, the second line of \eqref{eq:ct-six}
applies for $p\equiv17,23\bmod24$ by \cite[Theorem~4.5]{Sun216}.
For $p\equiv5,11\bmod24$ we have $(-6/p)=1$. The reduced forms of
discriminant $-24$ are $[1,0,6]$ and $[2,0,3]$ by reduction
\cite[Ch.~1]{doCox}. The first is excluded modulo $3$, so
$p=2x^2+3y^2$. The base-$216$ evaluation following \eqref{tag:N6.11}
gives $Y(1/2)^2=16x^2\ne0$ in $\mathbb F_p$ (directly also for $p=5$).
The script \texttt{verification/catalan\_trace.py} checks this split,
\eqref{eq:ct-one}, \eqref{eq:ct-two} and \eqref{eq:ct-six} at all $616$
eligible primes below $10000$. It finds $\mathcal C_{18}=0$ in $312$
nonzero and $304$ zero cases for $Y$. These checks also test the two special values
deduced above from the logarithmic identity.

\subsection{Reversal and a one-coefficient test at the split point of base \texorpdfstring{$-36$}{-36}}
\label{sec:r19rev}

We separate the obstruction at base $-36$ from the inhomogeneous
recurrence \eqref{tag:X9}. Throughout this subsection $p=6m+1$ is
prime, $h=3m$, $n=2m$, and $C_j=\binom{2j}j$. Write
\[
 B=\sum_{j=1}^h\frac{C_j}{j^2},\qquad
 \rho=\frac{Q_p^{\rm coeff}+6}{p^2}\pmod p,
 \qquad Q_p^{\rm coeff}=[w^p]Q(w).
\]
The integrality needed in $\rho$ follows from \eqref{tag:X9} and
$\binom{2p}p\equiv2\bmod p^3$ \cite{doWolst}. The notation separates
this coefficient from the truncated series in \eqref{tag:X1}.

\begin{proposition}\label{prop:r19reverse}
In $\mathbb F_p$ one has
\[
 Z_{36}(-1/36)=(2\rho+20B)a_h,\qquad
 B=-4\sum_{\substack{1\le j\le n\\j\ {\rm odd}}}j^{-2},\qquad a_h\ne0.
\]
In particular the split assertion at this base is equivalent to
$Q_p^{\rm coeff}\equiv-6-10p^2 B\bmod p^3$.
\end{proposition}

\begin{proof}
We first establish the two constants needed to normalize the reversal.
For $a=1,2$ write $\ell_a(t)=\sum_{k=1}^{p-1}t^k/k^a$. Put
\[
 A(x)=\sum_{k=1}^h C_k x^k/k,\quad B(x)=\sum_{k=1}^h C_k x^k/k^2,\quad
 C(x)=\sum_{k=1}^h C_k x^k H_{k-1}/k,\qquad H_j=\sum_{r=1}^j1/r .
\]
Thus $B=B(1)$. We give the finite polylogarithm calculations explicitly
(cf.\ \cite{r19MT}). If $x=t(1-t)$, then
\[
 A(x)=2\ell_1(t),\quad B(x)=2(\ell_2(t)+\ell_2(1-t)),\quad
 C(x)+B(x)=2(1-t)^p\ell_2(t/(1-t)).
\]
Indeed $\sum_{k=0}^h C_kx^k=(1-2t)^{p-1}$. Differentiate the first
two equalities in $t$ using $\ell_1(t)=\ell_1(1-t)$, which follows by
reducing $(1-t^p-(1-t)^p)/p$. Their degrees are below $p$ and their
constant terms vanish. For the third put $M=\sum_{k=1}^h C_kH_k x^k$.
The coefficient ratios imply
$(1-4x)M'-2M=((1-4x)^h-1)/x$. Hence
\[
 (1-2t)M=2(\ell_1(2t)-\ell_1(t)-H_h t^p)
        =2(1-t)^p\ell_1(t/(1-t)).
\]
For the first equality differentiate in $t$ and compare the coefficients
of $1,t^p$ using $C_h=(-1)^h$. The second follows from the same binomial
formula and $\ell_1(-1)=H_h$. Since $x(C+B)'=M$, differentiation gives
the claimed formula. Its right hand side has degree at most $p$ and
vanishes at $0,1$, fixing the possible constant and $p$th-power terms.

Define the polynomial
$Y(s)=\sum_{j=0}^h C_j\binom{s}{j}^2$.
Then $Y(0)=Y(-1)=1$, the latter by $(-3)^h=1$.
We claim
\[
 Y(X)=1+BX^2\bmod X^3,\qquad
 [X^2]\log Y(-1+X)=B/9 .                                   \tag{R1}\label{r19ord1}
\]
The first assertion follows directly. For the second, put
$d_j=\binom{X-1}j^2$ and $\Delta d_j=d_{j+1}-d_j$. The generating
series of the differences at zero is
\[
 (1+z)^{-1}{}_2F_1(1-X,1-X;1;z/(1+z))
 =(1+z)^{-X}{}_2F_1(X,1-X;1;-z).
\]
This follows by the binomial theorem and Pfaff's identity
\cite[\S15.8(i)]{doDLMF}, over the rationals before truncation.
For $1\le j\le h$ its coefficient of $z^j$ modulo $X^3$ is
$(-1)^j(2X/j+(3H_{j-1}/j-1/j^2)X^2)$, by expansion of the products.
Sum $d_j=\sum_{k\le j}\binom jk\Delta^kd_0$ against
$C_j=(-4)^j\binom hj$. The inner sum of the weights is
$\binom hk(-4)^k(-3)^{h-k}$. Thus the desired logarithmic coefficient
is $3C(x)-B(x)-2A(x)^2$ at $x=1/3$.

Here are the identities used to simplify it:
\[
\begin{aligned}
 \ell_1(t)^2/2&=-t^p\ell_2(t)-(1-t)^p\ell_2(1-t),\\
 \ell_2(t)-\ell_2(1-t)&=-(1-t)^p\ell_2(-t/(1-t)),\\
 \ell_2(u^2)&=2(1+u^p)\ell_2(u)+2(1-u^p)\ell_2(-u).
\end{aligned}
\]
Differentiate the first two, using the binomial formula for $\ell_1$.
Both sides agree at $0,1$ and their degrees are below $2p$, so
the differences vanish. For the last identity separate even exponents
below $p$ and even exponents above $p$. Choose $u^2-u+1=0$ in
$\mathbb F_p$ and take $t=u/(1+u)$. Then $t(1-t)=1/3$. The preceding
formulas give
\[
 3C(x)-B(x)-2A(x)^2
 =(1-t)^p\bigl(6\ell_2(u)-8(2t^p-1)\ell_2(-u)\bigr).
\]
Since $\ell_2(1/u)=u^{-p}\ell_2(u)$ by reversal and $u^2=(-u)^{-1}$,
the duplication identity gives $3(1-u)\ell_2(-u)=-2(1+u)\ell_2(u)$.
The last display therefore equals $2\ell_2(u)/(3(1+u))=B/9$ by
$u(1-u)=1$ and $3/(1+u)=2-u$. Also
\[
 B=2\sum_{k=1}^{p-1}\frac{u^k+u^{-k}}{k^2}
   =\frac23\sum_{j=1}^n\frac{(-1)^j}{j^2},
\]
since $u^k+u^{-k}=(-1)^k(3{\bf1}_{3\mid k}-1)$ and the alternating
full sum vanishes by reversal. The odd part of $\sum_{j=1}^n j^{-2}$
equals $\tfrac14\sum_{j=n+1}^h j^{-2}$ by replacing $j$ with $p-j$.
Since $\sum_{j=1}^h j^{-2}=0$, this proves the formula for $B$.

\smallskip\noindent\textit{Reversal for the sequence $a$.}
We give this step also for $p\equiv2\bmod3$, $p>3$, with
$h=(p-1)/2$, $\epsilon=(p/3)$. In \eqref{r19ord1} replace $Y(-1+X)$
inside the logarithm by $Y(-1+X)/\epsilon$, since $(-3)^h=\epsilon$.
The proof is unchanged through the expression $3C(x)-B(x)-2A(x)^2$.
In the remaining calculation take $u$ in $\mathbb F_{p^2}$ and use
$u^p$ in place of $u$ in the scalar factors outside $\ell_2$.
Indeed $u^p$ satisfies the same quadratic, $t^p=u^p/(1+u^p)$ and
$B=2(2-u^p)\ell_2(u)$. This proves the logarithmic formula on both
classes.

Define $T_j$ by $T_0=2B$ and
\[
 j^2T_j=(10j(j-1)+3)T_{j-1}-9(j-1)^2T_{j-2}
                  -18\epsilon {\bf1}_{j=1}\quad(1\le j<p),
 \qquad T_{-1}=0 .
\]
Then
\[
                   T_{p-1-j}=-\epsilon 9^{-j}T_j .              \tag{R2}\label{r19ord2}
\]
To prove this, note $Y(j)=a_j$ for $0\le j<p$ by the central
binomial factor. In fact $s^2Y(s)-(10s(s-1)+3)Y(s-1)+
9(s-1)^2Y(s-2)=0$ as a polynomial. Its degree is at most $p-1$
since the coefficients of degrees $p+1,p$ cancel (the latter uses
$1+\deg Y=p$). It vanishes at $1,\ldots,p-1$ by the recurrence and
at zero by the original recurrence for $a_p$.
Put $\alpha=Y'(-1)/(2\epsilon)$ and
$E(X)=1+\alpha X+\alpha^2X^2/2$. For $0\le j<p$ consider
\[
 R_j(X)=E(-X)Y(j+X)-\epsilon 9^j E(X)Y(-1-j-X).
\]
Both terms separately solve the shifted recurrence with $s=j+X$,
including at $j=1$ with the same expression for $R_{-1}$.
By \eqref{r19ord1}, $R_0(X)=8BX^2/9\bmod X^3$.
Also $R_{-1}(0)=8\epsilon/9$. Hence $R_j$ is divisible by $X^2$
by induction, and $T_j=\tfrac94[X^2]R_j$ by comparing coefficients.
Interchanging $j,p-1-j$ and negating $X$ proves \eqref{r19ord2}.
This also identifies the polynomial in \eqref{tag:X9} as
$Z_0(v)=\sum_{j=0}^h C_jT_jv^j$: indeed
$a_p\equiv 3+p^2B\bmod p^3$ follows by expanding
$\binom pj^2$ for $1\le j<p$ and applying \cite{doWolst} at $j=p$.
The recurrence for $C_jT_j$ now gives \eqref{tag:X9} through degree
$h+1$, including zero in the last degree.

\smallskip\noindent\textit{The endpoint of the Franel companion.}
Return to $p=6m+1$. Let $V_j$ be the auxiliary coefficients in
\eqref{tag:D14} and set $U_j=\sum_{k\le j}\binom jk V_k$.
We claim
\[
                U_{p-1}=B/4,\qquad U_h=0 .                    \tag{R3}\label{r19ord3}
\]
The second claim is \eqref{tag:D14}. For the first,
$V_{p-1}=0$ by \eqref{tag:D16} and
$V_{p-1-j}=-(-8)^{-j}V_j$ by reversing the recurrence. To see
the normalization, the determinant
$f_{j-1}V_j-f_jV_{j-1}$ equals $(-8)^{j-1}/j^2$ by the recurrence
and its value at $1$. Since $f_{p-1}=1$ this gives
$V_{p-2}=-(-8)^{-1}$. Consequently
$U_{p-1}=\sum_{j<p}(-1)^jV_j=-\sum_{j<p}8^{-j}V_j$.
In the projection following \eqref{tag:D17}, $T(x)$ there is
$\sum_{j<p}U_jx^j$. At $Y=-1$ the three values of $y$ in that
projection are $-1,1/2,1/2$. The first gives the leading coefficient
$U_{p-1}$ and the other two give
$T(1/9)=\sum 8^{-j}V_j=-U_{p-1}$, hence $g(-1)=-U_{p-1}/3$.

For the displayed expression for $g$ after \eqref{tag:D17}, let
$B_k=\sum_{j=1}^k (j^2c_j)^{-1}$, $c_j=(1/2)_j/j!$ as there.
Set $S_r=\sum_{k=0}^r(-r)_k(r+1)_k B_k/k!^2$, so that $12g(-1)=S_n$.
Putting $d_k=(-r)_k(r)_k/k!^2$ gives
\[
 S_r+S_{r-1}=2\sum_{k=0}^r d_kB_k
 =\frac2{r^2}\sum_{k=1}^r d_k/c_k=\frac{2((-1)^r-1)}{r^2}
 \quad (1\le r\le n).
\]
Indeed $r^2d_k=k^2d_k-(k+1)^2d_{k+1}$, and the last equality is
Chu--Vandermonde \cite[(15.4.24)]{doDLMF}. Since $S_0=0$ and $n$ is
even, $S_n=4\sum_{j\le n,\ j\ {\rm odd}}j^{-2}=-B$.
This proves \eqref{r19ord3}.

\smallskip\noindent\textit{Transporting the inhomogeneous recurrence.}
Define $s_0=2\rho$ and
\[
 j^2s_j=(-17j(j-1)-6)s_{j-1}-72(j-1)^2s_{j-2}
                    -144{\bf1}_{j=1}\quad(1\le j<p),\qquad s_{-1}=0 .
\]
Just as above, $Z_{36}(v)=\sum_{j=0}^h C_j s_jv^j$ by \eqref{tag:X9}.
Set $N_j=\sum_{k=0}^j\binom jk 9^{j-k}s_k$ and $R_j=9^jU_{p-1-j}$.
For $L_a$ as in \eqref{tag:D17}, let $[L_a N]_j$ denote the coefficient
at $x^j$ on applying this operator to $\sum_{j<p}N_jx^j$, and similarly
for $R,T$. For $1\le j<p$,
\[
 [L_aN]_j=-144\cdot9^{j-1},\quad
 [L_aR]_j=9^{j-1}{\bf1}_{j\ge2},\quad
 [L_aT]_j=-18{\bf1}_{j=1}.
\]
Indeed $L_a$ on $(1-9x)^{-1}s(x/(1-9x))$ gives the operator
$D_w^2+w(17D_w(D_w+1)+6)+72w^2(D_w+1)^2$ on $s(w)=\sum s_jw^j$
with $w=x/(1-9x)$, by $D_xw=w/(1-9x)$. This yields the first formula
in degrees below $p$. The second follows by reversing \eqref{tag:D17}
at index $p+1-j$ and multiplying by $9^{j-1}$. The last one is the
definition. Since $R_0=B/4$, comparison of constant terms gives
\[
 N_j=8T_j-144R_j+(2\rho+20B)a_j\qquad (0\le j<p).
\]
Now $T_h=0$ by \eqref{r19ord2} and $R_h=U_h=0$ by \eqref{r19ord3}.
Also $C_j(-36)^{-j}=\binom hj9^{-j}$ in $\mathbb F_p$ and $9^h=1$,
giving $Z_{36}(-1/36)=N_h$. The same transform on $Q_j$ gives
$a_h=L_{36,p}(-1/36)\bmod p$, a unit by \eqref{tag:X8}. This completes
the proof.
\end{proof}

\subsection{A finite dilogarithm expression for the boundary coefficient}
\label{sec:r19dixon}
We give a further reduction of the last congruence of
Proposition~\ref{prop:r19reverse}. With $p,h,\ell_j,\rho,B$ as there,
choose $i^2=-1$, $y^2=-3$ over $\mathbb F_{p^2}$. Define
\[
 J(Y)=\sum_{a\in\{i,-i\}}\sum_{b\in\{1,-1\}}
 b(b-a)^p\ell_2\big((Y-a)/(b-a)\big),\qquad
 E=\sum_{k=1}^h(-1)^{k-1}/k^2 .
\]
Then
\[
                 \rho=4E-8\{J(y)-J(i)\}.                    \tag{R4}\label{r19dixon}
\]
In fact $J(i)=-E/2$. Hence $\rho=-8J(y)$, reducing the outstanding
condition to $4J(y)=5B$.

\begin{proof}
Write $\Lambda=(x_1+x_2+x_3)(x_1^{-1}+x_2^{-1}+x_3^{-1})$.
The constant term of $(\Lambda-9)^p$ is $Q_p^{\rm coeff}$ by
\eqref{tag:X10} and the binomial transform used there.
Now $\Lambda-9$ is the sum over cyclic pairs $(u,v)$ of
$(u-v)^2/(uv)$. By Dixon's summation in constant-term form,
\[
 Q_p^{\rm coeff}=-\sum_{r+s+t=p}
       \frac{(p!)^2 C_r C_s C_t}{(p-r)!(p-s)!(p-t)!}.
\]
Indeed for powers $r,s,t$ the constant term requires equal signed
offsets $j$ in all three pair ratios and hence equals $(-1)^p$ times
$\sum_j(-1)^j\binom{2r}{r+j}\binom{2s}{s+j}\binom{2t}{t+j}$.
This last sum equals
$p!(2r)!(2s)!(2t)!/(r!s!t!(r+s)!(s+t)!(t+r)!)$
by \cite[\S16.4(ii)]{doDLMF}.

The three corners contribute $-6\bmod p^3$ by \cite{doWolst}.
For $1\le k\le h$, one has $C_kC_{p-k}/p=-2/k\bmod p$
by Wilson's theorem and $\binom pk/p=(-1)^{k-1}/k\bmod p$.
Thus the open edges contribute $12p^2 E$. For the interior use
$(p-j)!^{-1}=(-1)^j(j-1)!\bmod p$ for $1\le j<p$. Put
$A_j=j!C_j$, $a(x)=\sum_{j=0}^h A_jx^j$ and
$f(x)=\sum_{j=1}^h A_j x^j/j$. The interior contribution divided by
$p^2$ is $[x^p]f^3$. For $r+s+t=p$ with positive indices,
$1/(rst)=-(1/r+1/s)/t^2$ in the field. Since $p-t>h$,
\[
 [x^p]f^3=-2\sum_{k=1}^h U_k/k^2,\qquad U_k=A_k[x^{p-k}]af .
\]
We have $4x^2a'=(1-2x)a-1$ and $xf'=a-1$. In degrees $r>h$ the
first implies $[x^r]a^2=2r[x^{r-1}]a^2$.
Consequently $[x^{p-1-k}]a^2=A_h^2/((-2)^kk!)$ for $0\le k\le h$,
where $A_h^2=(-1)^{h+1}$ by Wilson's theorem. The equation
$4x^2(af)'=(1-2x)af-f+4xa(a-1)$ gives, for $1\le k\le h$,
\[
 U_k=-U_{k+1}+4(-1)^{h+k} C_k/2^k+4 A_h^2{\bf1}_{k=h},
 \qquad U_{h+1}=0 .
\]
Since $\sum_{j=0}^hC_j/2^j=(-1)^h$, solving backwards gives
$U_k=-4(-1)^{h+k}\sum_{j<k}C_j/2^j$.

Write $M(x)=\sum_{j=1}^h C_j x^j/j$, and let
$I(x)=\int_0^1(M(x(1+s))-M(x))\,ds/s$, integrating termwise.
We claim
\[
 (-1)^h\sum_{k=1}^h\frac{(-1)^k}{k^2}\sum_{j<k}C_j/2^j
                 =-I(1/2)+I(1/4).
\]
Indeed replace $(-1)^k$ on the left by $t^k$ and apply
$(t\,d/dt)^2$ to the resulting polynomial. Summing the geometric
tails gives $t((2t-1)^h-t^h)/(1-t)$. Integrating once with respect
to $dt/t$ from zero yields
$\sum_{j=1}^h C_j(2^{-j}-4^{-j})(1-(1-t)^j)/j$
by expanding about $t=1$. Integrating once more from $0$ to $-1$
gives the claim. Since $dM((1+s)/4)/ds=((-s)^h-1)/(1+s)$,
we obtain $I(1/4)=-E$. Thus $\rho=4E-8I(1/2)$.

Finally substitute $s=-(1+Y^2)/2$. Then
$M((1+s)/2)=2\ell_1((1+Y)/2)$ by the formula for $A$ preceding
\eqref{r19ord1}. By the binomial formula this is
$\ell_1(Y)+\ell_1(-Y)$ plus a constant. For each $a\in\{i,-i\}$,
\[
 \sum_{b=\pm1} b(b-a)^p\ell_1((Y-a)/(b-a))
       =\ell_1(Y)+\ell_1(-Y)-\ell_1(a)-\ell_1(-a)
\]
by the same formula applied homogeneously. Differentiating $J$
therefore gives the desired integrand since
$ds/s=\sum_{a=\pm i}dY/(Y-a)$. Both primitives have degree at most
$p-1$, so the substitution at $Y=i,y$ proves \eqref{r19dixon}.
Finally
$J(i)=(1+i)^p\ell_2(1+i)+(1-i)^p\ell_2(1-i)$.
Apply the identity for $\ell_1^2/2$ in the preceding proof at $i,-i$.
The two squares cancel since $\ell_1(-i)=-i^{-p}\ell_1(i)$ by
reversal. Thus $J(i)=-i^p(\ell_2(i)-\ell_2(-i))=
\ell_2(i)+\ell_2(-i)$, where the last equality uses
$\ell_2(-i)=i^{-p}\ell_2(i)$. Keeping the even indices gives $-E/2$.
\end{proof}

\subsection{Evaluation of the boundary coefficient by finite dilogarithms}
\label{sec:cyclo19}

We evaluate the four terms of $J(y)$ together. The calculation takes
place in the twelfth cyclotomic field before reduction. This gives one
certificate for both possible actions of Frobenius on $i$ at split
primes.

\begin{theorem}\label{th:cyclo19}
With the notation of \eqref{r19dixon} one has $4J(y)=5B$.
Consequently for $p\equiv1\bmod3$,
\[
 Q_p^{\rm coeff}\equiv -6-10p^2B\pmod{p^3},\qquad
 Z_{36}(-1/36)=0\quad\text{in }\mathbb F_p .
\]
In particular the split assertion at base $-36$ in
\cite[Conjecture~3.3]{SunAIMS} and \cite[Conjecture~5.7]{SunB} holds.
\end{theorem}

\begin{proof}
Put $L(x)=\ell_2(x)$ and $A(x)=\ell_1(x)$ locally.
For arguments $x,t$ put $X=x^p$, $T=t^p$. We use the following
expressions, all of which vanish. For further finite polylogarithm
identities see \cite{r19MT}.
\[
\begin{aligned}
 I(x)&=L(x)-X L(1/x),\\
 S(x)&=2X L(x)+2(1-X)L(1-x)+A(x)^2,\\
 D_n(x)&=n\sum_{\xi^n=1}\sum_{j=0}^{n-1}(\xi x)^{pj}L(\xi x)-L(x^n),
                 \qquad n=2,3,\\
 V(x,t)&=T L(x)+(1-T)L(1-x)+X L(t)+(1-X)L(1-t)+A(x)A(t)\\
 &\quad-X L(t/x)-(1-T)L((1-x)/(1-t))\\
 &\quad+X(1-T)L\big(t(1-x)/(x(1-t))\big).
\end{aligned}
\]
The first identity is reversal and the second is the square identity
used in the proof of Proposition~\ref{prop:r19reverse}. For $D_n$,
a term of degree $k+pj$ survives summation over $\xi$ precisely if
$k+pj=nr$ with $1\le r<p$. Each such $r$ occurs once, contributing
$n^2/k^2=1/r^2$.

For $V$ assume $t\notin\{0,1\}$ and differentiate in $x$.
Put $C=X A(t/x)$, $D=(1-T)A((1-x)/(1-t))$ and
$E=X(1-T)A(t(1-x)/(x(1-t)))$. Then
\[
 D=A(x)+C-A(t),\qquad E=C-X A(t)+T A(x).
\]
For the first equality apply
$A(a/b)b^p=(b^p-a^p-(b-a)^p)/p\bmod p$ to each pair,
taking the quotient in the polynomial ring before reduction.
For the second, expand the same expression at
$(a,b)=(t(1-x),x(1-t))$, where $b-a=x-t$.
Now $dL(x)=A(x)d\log x$ and
$dA(x)=-X\,d\log x-(1-X)\,d\log(1-x)$.
The coefficients of $d\log x$ and $d\log(1-x)$ in $dV$ are
$T A(x)-X A(t)+C-E$ and
$(1-T)A(x)-(1-X)A(t)-D+E$, both zero. As a polynomial in $x$,
$V$ has degree at most $p$, since the powers of $x$ in the
denominators are cancelled by $X$. Hence it is affine in $x^p$.
At $x=t$ it equals $S(t)$ and at $x=1$ it vanishes, using
$L(0)=L(1)=A(1)=0$. This proves $V=0$.

Choose a primitive twelfth root $\zeta$, and take
$i=\zeta^3$ and $y=2\zeta^2-1$. In particular $i^2=-1$,
$y^2=-3$ and $\zeta^2(1-\zeta^2)=1$.
The identity for $B(x)$ preceding \eqref{r19ord1} gives
$B=2(L(\zeta^2)+L(\zeta^{-2}))$.
For the coefficient check work first in
$\mathcal R=\mathbb Z[1/2,\zeta]$, with $\zeta^4=\zeta^2-1$.
Use the shorthand
\[
 [a,b,d]=(1+i)^a(1-\zeta)^b\zeta^d,\qquad
 (u,v,w,s)=u+v\zeta+w\zeta^2+s\zeta^3 .
\]
The bases in square brackets are units in $\mathcal R$ since
$(1+i)^2=2i$ and $\Phi_{12}(1)=1$.
For $p>3$ let $\sigma$ take $\zeta$ to $\zeta^p$. For any unit $a$ in
this ring the quantity $l(a)=(a^p/\sigma(a)-1)/p$ is defined modulo
$p$, is additive on products, and vanishes on powers of $\zeta$.
For $a=[e,f,d]$, $1-a=[e',f',d']$ we therefore have
\begin{equation}\label{eq:cyclolog19}
 A(a)=-\sigma(a)(eU+fV_0)-\sigma(1-a)(e'U+f'V_0)
                 \quad\text{in characteristic }p,
\end{equation}
where $U=l(1+i)$ and $V_0=l(1-\zeta)$. This follows by writing
$A(a)=(1-a^p-(1-a)^p)/p\bmod p$.

In the following table $R$ denotes the indicated expression at the
argument in column two. For $V$ use the extra argument $t$ in column
three. The last columns identify the complements needed only in
\eqref{eq:cyclolog19}. The coefficient multiplying $R$ is $\sigma(b_R)$
for the displayed tuple $b_R$.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccccc@{}}\toprule
$R$ & $x$ & $t$ & $b_R$ & $1-x$ & $1-t$\\\midrule
$I$ & $[0,0,2]$ &  & $(10,0,-10,0)$ &  & \\
$I$ & $[0,-1,2]$ &  & $(-4,0,8,-4)$ &  & \\
$S$ & $[0,-1,11]$ &  & $(0,2,-2,2)$ & $[1,0,7]$ & \\
$I$ & $[0,-1,5]$ &  & $(4,0,-8,4)$ &  & \\
$S$ & $[0,-1,5]$ &  & $(-8,2,10,-10)$ & $[1,-1,9]$ & \\
$I$ & $[-1,1,3]$ &  & $(-8,8,-8,-16)$ &  & \\
$D_2$ & $[0,0,1]$ &  & $(4,0,-2,0)$ &  & \\
$I$ & $[0,0,5]$ &  & $(-4,-8,12,-4)$ &  & \\
$D_2$ & $[0,-1,5]$ &  & $(0,2,-2,0)$ &  & \\
$S$ & $[0,-2,10]$ &  & $(4,-3,-3,4)$ & $[2,-1,4]$ & \\
$I$ & $[-2,1,8]$ &  & $(8,-8,0,8)$ &  & \\
$V$ & $[0,0,1]$ & $[0,0,3]$ & $(0,8,0,-16)$ & $[0,1,0]$ & $[1,0,9]$\\
$I$ & $[0,0,3]$ &  & $(-6,-6,6,0)$ &  & \\
$I$ & $[-1,0,3]$ &  & $(-8,0,0,-8)$ &  & \\
$S$ & $[-1,0,0]$ &  & $(8,0,0,0)$ & $[-1,0,3]$ & \\
$S$ & $[0,0,3]$ &  & $(4,0,-4,4)$ & $[1,0,9]$ & \\
$S$ & $[0,0,1]$ &  & $(-12,-16,8,12)$ & $[0,1,0]$ & \\
$S$ & $[-1,0,1]$ &  & $(0,-8,0,8)$ & $[-1,1,5]$ & \\
$D_3$ & $[0,0,1]$ &  & $(2,2,-2,0)$ &  & \\
$S$ & $[0,-1,2]$ &  & $(-4,8,-8,4)$ & $[1,-1,7]$ & \\
$I$ & $[-1,1,5]$ &  & $(-16,16,16,0)$ &  & \\
$V$ & $[0,0,1]$ & $[0,0,6]$ & $(4,-4,-4,4)$ & $[0,1,0]$ & $[2,0,9]$\\
$I$ & $[0,0,6]$ &  & $(2,-2,0,2)$ &  & \\
$S$ & $[0,-2,4]$ &  & $(4,-4,-1,3)$ & $[2,-1,9]$ & \\
$I$ & $[-2,1,3]$ &  & $(8,-8,-8,8)$ &  & \\
$D_2$ & $[0,-1,2]$ &  & $(0,0,2,-2)$ &  & \\
$V$ & $[0,0,1]$ & $[-1,0,1]$ & $(0,8,-8,-8)$ & $[0,1,0]$ & $[-1,1,5]$\\
$S$ & $[-2,0,3]$ &  & $(-8,8,4,-8)$ & $[-2,0,3]$ & \\
$I$ & $[-2,0,3]$ &  & $(16,-16,-8,16)$ &  & \\
\bottomrule
\end{tabular}
\end{center}

For completeness, the coefficient collection in this table gives
\[
 \sum_{\rm rows}\sigma(b_R)R=
      4J(y)-10L(\zeta^2)-10L(\zeta^{-2}).
\]
Here is a check with no prime-dependent polynomial arithmetic.
Drop $\sigma$ on all coefficients, replace $X,T$ by $x,t$, and
replace $A(a)$ by $-a(eU+fV_0)-(1-a)(e'U+f'V_0)$ in the indicated
rows. In $D_n$ take $\xi=\zeta^{12j/n}$ for $0\le j<n$.
Treat the $L(a)$ as independent symbols indexed by their arguments
in $\mathcal R$. Multiplying the rows by $b_R$ and reducing by
$\zeta^4=\zeta^2-1$ gives zero for $U^2,UV_0,V_0^2$ and the following
complete list of surviving coefficients:
\[
\begin{array}{c|c}
 \text{argument}&\text{coefficient of } L\\\midrule
 {}[0,1,7],\ [0,-1,8]&4(1-i)\\
 {}[0,1,10],\ [0,-1,11]&4(1+i)\\
 {}[0,0,2],\ [0,0,10]&-10
\end{array}
\]
For example the first pair consists of $(y-i)/(1-i)$ and
$(y+i)/(-1+i)$, and the second pair uses the two opposite choices
of sign of $i$. These identities hold already over $\mathcal R$.
Applying $\sigma$ to coefficients only and then reducing gives the
displayed combination. Distinct arguments that coincide after reduction
simply contribute to the same value of $L$. The supplementary file
\texttt{cyclo.py} checks the coefficient identity exactly.
All rows vanish by the functional equations, so $4J(y)=5B$.
Equation \eqref{r19dixon} now gives $\rho=-10B$, proving both
claims by Proposition~\ref{prop:r19reverse}.
\end{proof}

\subsection{Reversal at the second cusp}
\label{sec:r19qr}
For $p=6m+1$ keep $s_j,T_j,U_j,N_j$ from
Proposition~\ref{prop:r19reverse}. We now know $2\rho+20B=0$.
In particular the homogeneous term in $N_j$ disappears.

\begin{corollary}\label{cor:r19qr}
One has
\[
 s_{p-1}=20B,\qquad s_{p-1-j}=-72^{-j}s_j
      \qquad (0\le j<p).
\]
\end{corollary}
\begin{proof}
Write $T(x)=\sum_{j<p}T_jx^j$. Then $L_a T=18(x^p-x)$ by the
recurrence and \eqref{r19ord2}. Substitute
$x=(1-y)/(3(1+y))$ as after \eqref{tag:D17}, and let
$\Phi_T=((1+y)/2)^{p-1}T(x)$. The formula for $L_a$ there gives
\[
 \mathcal D\Phi_T=18((1-y)^{p-1}-(1+y)^{p-1}).
\]
The reversal \eqref{r19ord2} makes $\Phi_T$ odd, since negation of
$y$ sends $x$ to $1/(9x)$. Let $g_T(Y)$ denote its projection to
multiples of three in the Laurent variable of \eqref{tag:D17}, and
let $g(Y)$ denote the projection there of the binomial transform of
$V_j$. We claim
\[
                      g_T(Y)=-12(g(Y)-g(-Y)).
\]
Indeed after multiplication by $q-q^{-1}$, the coefficients at
$q^{-3j}$ for $1\le j\le n$ of $(1-y)^{p-1}$ are $-2$ by expansion
of $-(q+1)(2-q^p-q^{-p})/(q-1)$. In the source for $g$ the
corresponding coefficients are $3$ as shown after \eqref{tag:D17}.
The positive coefficients have the opposite sign and the constant
term vanishes. Negating $y$ commutes with the projection and with
$\mathcal D$, inducing negation of $Y$. Thus the difference satisfies
the homogeneous Legendre equation of degree $n$. The polynomial
solutions of degree at most $n$ are multiples of $P_n$ by the
coefficient recurrence at $Y=1$. Since $n$ is even and the difference
is odd, the claim follows.

Now $g(1)=0$ and $g(-1)=-B/12$ by \eqref{r19ord3} and its proof.
Consequently $-B=g_T(1)=(2B+2T(1))/3$, or $T(1)=-5B/2$.
Reversal gives $T(1/9)=5B/2$. By binomial inversion
$s_{p-1}=\sum_{j<p}9^{-j}N_j$. Using
$N_j=8T_j-144\cdot9^j U_{p-1-j}$ and $\sum_{j<p} U_j=0$
from \eqref{tag:D17} and the computation preceding it gives
$s_{p-1}=20B=-s_0$. Finally the determinant
$Q_j s_{j+1}-Q_{j+1}s_j=-144\cdot72^j/(j+1)^2$ for $0\le j<p-1$
follows from the common recurrence. At $j=p-2$ it gives
$s_{p-2}=-s_1/72$ since $Q_{p-1}=1$ and $Q_{p-2}=-6/72$ in the
field. Reversing the recurrence proves the remaining identities.
\end{proof}

\subsection{One Domb operator for the ordinary corrections}
\label{sec:cartierDomb}

The quadratic polynomials $\Delta_c$ in Theorem~\ref{th:cartierLambda}
also transport the corrections in \eqref{tag:X9}. For $p>3$ write
$h=(p-1)/2$, $\epsilon=(p/3)$. Take $d=0,9$ and set
\[
 (a,b,\gamma)=
 \begin{cases}
 (10,3,9),&d=0,\\
 (-17,-6,72),&d=9.
 \end{cases}
\]
Define $z_0=Z_{4d}(0)$, $z_1=bz_0-2\gamma\epsilon$ and
\[
 (j+1)^2z_{j+1}=(aj(j+1)+b)z_j-\gamma j^2z_{j-1}
       \qquad (1\le j\le p-2).
\]
Let $F(t)=\sum_{k=0}^{p-1}D_kt^k$ and $L_D$ be the Domb polynomial
and operator of Section~\ref{sec:domb}, now in variable $t$ modulo $p$.
Write $W_d(t)$ for the solution of degree at most $p-1$ with zero
constant term of
\begin{equation}\label{eq:cartierSource}
 L_D W_d=
 \begin{cases}
 t(1+4t)(1-t)^{p-2},&d=0,\\
 t(1-6t+32t^2)((1-4t)(1-16t))^{h-1},&d=9.
 \end{cases}
\end{equation}

\begin{proposition}\label{prop:cartierDomb}
These solutions exist and are unique. With $z_{p-1}$ computed for
the indicated $d$ one has
\begin{equation}\label{eq:cartierDomb}
 Z_{4d}(1/m)=z_{p-1}F(1/c)+2\gamma W_d(1/c)
 \quad
 (d,c,m)=(0,1,9),(9,4,-36),(9,16,18).
\end{equation}
In particular for $p\equiv1\bmod3$,
\[
 Z_{36}(1/18)-Z_{36}(-1/36)
       =144\big(W_9(1/16)-W_9(1/4)\big).
\]
This removes the initial correction involving $Q_p$ from the
comparison of these two bases.
\end{proposition}

\begin{proof}
By \eqref{tag:X9} and $g_{p-1}/p=-\epsilon$ in $\mathbb F_p$,
\[
 Z_{4d}(v)=\sum_{j=0}^{h}\binom{2j}j z_jv^j .
\]
Indeed the ratio of consecutive central binomial coefficients is
$2(2j+1)/(j+1)$, which converts the recurrence for $z_j$ into the
one from \eqref{tag:X9}. The coefficient of $v$ in the differential
equation is $2(z_1-bz_0)=-4\gamma\epsilon$. At $j=h$ the factor
$2j+1$ vanishes, so the possible term of degree $h+1$ is zero.

Let $u_j=a_j$ for $d=0$ and $u_j=Q_j$ for $d=9$.
The recurrence for $z$ applies to $u$ with $u_0=1$, $u_1=b$, and
$u_{p-1}=\epsilon$ by the boundary computation after \eqref{tag:X11}.
The recurrence at its next index gives $u_{p-2}=b\epsilon/\gamma$.
Writing $E_j=u_jz_{j+1}-u_{j+1}z_j$, subtraction gives
$(j+1)^2E_j=\gamma j^2 E_{j-1}$ for $1\le j\le p-2$. Thus
\[
 E_{p-2}=\frac{\gamma^{p-2}}{(p-1)^2} E_0=-2\epsilon .
\]
Define a linear functional $\ell$ on polynomials of degree at most
$p-1$ in $X$ by $\ell((X-d)^j)=r_j=\epsilon\gamma^j z_{p-1-j}$.
Reversing the recurrence for $z$ shows that $r_j$ satisfies the same
recurrence for $1\le j\le p-2$, and
$r_1-br_0=-\gamma E_{p-2}=2\gamma\epsilon$. Put
\[
 \mathcal A f=\frac{d}{dX}\left(X(X-1)(X-9)\frac{df}{dX}\right)
                  +(X-3)f .
\]
For $U=X-d$ this gives
$\mathcal A U^j=(j+1)^2U^{j+1}-(aj(j+1)+b)U^j+\gamma j^2U^{j-1}$,
with the last term omitted for $j=0$. Hence for $\deg_X f\le p-2$,
\begin{equation}\label{eq:cartierFunctional}
 \ell(\mathcal A f)=2\gamma\epsilon f(d).
\end{equation}

The needed differential identity is
\begin{align}
 B&=(1-(X+1)t)^2-4Xt^2,\qquad
 J=t(1+3t-4t^2-Xt+4Xt^2),\notag\\
 L_D B^h&=\mathcal A(J B^{h-1}).\label{eq:cartierTel}
\end{align}
For an explicit verification let $\theta=t\partial_t$,
$B_j=\theta^j B$, and $P=X(X-1)(X-9)$, with primes denoting
$X$-derivatives. After dividing by $B^{h-3}$, use $h=-1/2$ in
the field. The left side is the polynomial
\[
\begin{aligned}
 &(1-20t+64t^2)(-B^2 B_3/2+9B B_1 B_2/4-15 B_1^3/8)\\
 &\quad+(-30t+192t^2)(-B^2 B_2/2+3B B_1^2/4)
        +(-18t+192t^2)(-B^2 B_1/2)+(-4t+64t^2)B^3 .
\end{aligned}
\]
Substituting $B_j=-2(X+1)t+2^j(X-1)^2t^2$ for $j\ge1$
and collecting in $X$ gives
\[
 P\left(-3J'BB'-\tfrac32 JBB''+\tfrac{15}4 J(B')^2\right)
 +P'\left(J'B^2-\tfrac32 JBB'\right)+(X-3)JB^2 ,
\]
which is the right side by $J''=0$.

Now $J B^{h-1}$ has $X$-degree at most $p-2$. Applying
\eqref{eq:cartierFunctional} to \eqref{eq:cartierTel} gives
$L_D\ell(B^h)=2\gamma\epsilon J(d,t)B(d,t)^{h-1}$.
The product after the scalar is exactly the appropriate right side
of \eqref{eq:cartierSource}. Since $L_DF=0$ modulo $p$ by the
boundary formula preceding \eqref{tag:D3} and $F(0)=1$, it follows
that
\[
 W_d=\frac{\ell(B^h)-r_0F}{2\gamma\epsilon}
\]
has the required properties. The diagonal coefficient $j^3$ is
nonzero at $1\le j\le p-1$, proving uniqueness.

At $t=1/c$ for each of the three triples,
$c^2 B=U(U-4\gamma/m)$ by direct factorization. Since $c^{2h}=1$,
\[
 \ell(B^h)=\sum_{j=0}^h\binom hj(-4\gamma/m)^j r_{p-1-j}
           =\epsilon Z_{4d}(1/m).
\]
Using $r_0=\epsilon z_{p-1}$ proves \eqref{eq:cartierDomb}.
Finally $F(1/4)=F(1/16)$ for $p\equiv1\bmod3$ by the split
evaluations in Section~\ref{sec:domb}. Subtraction gives the last
identity.
\end{proof}

Together with Theorem~\ref{th:cyclo19} this leaves the single equality
$W_9(1/16)=W_9(1/4)$ for the split evaluation at base $18$.
We establish this equality in Theorem~\ref{th:split18} after
developing the Bessel calculation for the other discriminant.

\section{The derivative at discriminant \texorpdfstring{$-15$}{-15} via a Fermat curve}\label{sec:fermat}

We isolate the period factor in the inert part of
\cite[Conjecture 3.4]{SunAIMS}. The factor $31$ in the target is
independent of the evaluation of the derivative. Retain the notation
$\epsilon=(p/3)$, $\chi=(5/p)$, $E_9$, $c_{p\bmod30}$ and $\tau_p$
from \eqref{tag:X11}, and put $n=\lfloor p/3\rfloor$, $m=\lfloor p/15\rfloor$.

\begin{theorem}\label{th:fermat}
Let $p>5$ and $(-15/p)=-1$. In $\mathbb F_p$ one has
\begin{equation}\label{eq:fermEval}
 E_9=\frac{\epsilon c_{p\bmod30}}{75\cdot5^n}\binom nm^2,
 \qquad 75\tau_p E_9=31 .
\end{equation}
Consequently the inert assertion at base $9$ in
\cite[Conjecture 3.4]{SunAIMS} is equivalent to
$\mathcal C_9=3\epsilon/4$.
\end{theorem}

\subsection{Converting the derivative to a differential}

Work over $\overline{\mathbb F}_p$. Let $A^2=5$, $t=(1-A)/2$ and
$z=4t(1-t)=-4$. For the cubic model in \cite[\S6.2]{PaperI} write
\[
 y^2=f(x)=x^3+(x+t/27)^2/4,\qquad \eta=dx/y,\qquad h=(p-1)/2 .
\]
First allow $t$ to vary. By expanding $f^h$ we have identically modulo $p$
\[
 H_E(t):=[x^{p-1}]f^h
 =\sum_{i=0}^n\binom hi\binom{2h-2i}{i}4^{i-h}(t/27)^i=F_p(t)
\]
with $F_p$ as in \eqref{tag:X2}. Indeed the factors involving binomials reduce
to $\binom{2i}i\binom{3i}i$ after multiplication by $4^{i-h}$.
The cubic truncation $H_p$ of \eqref{tag:X11} satisfies
$H_p(4t(1-t))=H_E(t)^2$ by \eqref{tag:N6.8}. At the indicated specialization
$H_E(t)=0$ since $H_p(-4)=0$ in the inert case, as established before
\eqref{tag:F15}. Both choices of $A$ are allowed.

Write $\Theta=z\,d/dz=t(1-t)(1-2t)^{-1}d/dt$ and
$B=[x^{p-2}]f^h$. Direct differentiation gives
\[
 (\Theta H_E)(t)=\frac{t}{3A}H_E(t)+\frac3A B .
\]
Here is a coefficient check that avoids any choice of a lift. Put
$R=(t/54-(4t-9)x/6+6x^2)/(2t-1)$ and check by expansion that
\[
 -\tfrac12\Theta f=(t/(3A)+3x/A)f+R'f-\tfrac12 R f',
 \qquad A=1-2t,
\]
where the prime means $d/dx$. Multiply by $f^{h-1}$ and use
$h=-1/2$ in the field. The derivative $(Rf^h)'$ has zero coefficient
at $x^{p-1}$. In particular, at $z=-4$ we get
\begin{equation}\label{eq:fermTheta}
 \Theta^2H_p(-4)=2(3B/A)^2.
\end{equation}

We use the Cartier operator $\mathscr C$ on rational differentials
\cite[Chap.~4, Exercises 4.12--4.13]{moStich}. For a separating
variable $s$ its rule is
\[
 \mathscr C\left(\sum_{i=0}^{p-1} b_i^p s^i\,ds\right)=b_{p-1}\,ds .
\]
In particular it kills exact differentials, fixes $ds/s$ and pulls a
$p$th power out as its $p$th root. This formula also gives compatibility
with separable pullback by using the same separating variable in the
extension. Applying it to $\eta=f^h dx/y^p$ and $x\eta$ gives
$\mathscr C\eta=0$ and $\mathscr C(x\eta)=B^{1/p}\eta$, since
$3h+1<2p-1$.

\subsection{Two explicit maps}

Set $Z=1/(X+2)$, $W_E=Y_E/(X+2)^2$. The substitutions
$x=(A-1)Z/18$, $y=(A-1)W_E/108$ give
\[
 Y_E^2=(X+2)(X^3-3X+2A),\qquad
 W_E^2=(1-3Z)^2+2(A-1)Z^3.
\]
With $\omega=dX/Y_E$ and $\mu=(X^2+X)\omega$ one has $\eta=-6\omega$ and
\[
 d(Y_E/(X+2))=(X^2+X-2-(A-1)Z)\omega .
\]
It follows that $\mathscr C\mu=k^{1/p}\omega$ with $k=18B$, because
$x\eta=-(A-1)Z\omega/3$. By \eqref{tag:X11} and \eqref{eq:fermTheta},
\begin{equation}\label{eq:fermk}
 \Theta^2H_p(-4)=k^2/90,\qquad E_9=-\chi k^2/15 .
\end{equation}

Take $\lambda^3=A$ and introduce the genus-two curve
\[
 Y^2=W^6+10W^3+5,\qquad r=W/\lambda,\quad v=Y/A,\qquad
 v^2=r^6+2Ar^3+1 .
\]
It maps to the preceding quartic by $X=r+1/r$, $Y_E=v(r+1)/r^2$.
The pullbacks are
\[
 \omega=(r-1)\,dr/v,\qquad
 \mu=(r^3-r^{-2})\,dr/v+\omega.
\]
Put $\omega_i=W^i dW/Y$, and let $j=0$ for $p\equiv1\bmod3$ and $j=1$
for $p\equiv2\bmod3$. The Cartier image of $r^3dr/v$ is supported on
$r^j dr/v$. Indeed the exponents of $r^3(v^2)^h$ are multiples of
three from $3$ to $3p$, and the only possible exponent of the form
$lp-1$ is $(j+1)p-1$. The exponents of $r^{-2}(v^2)^h$ are $1$ modulo
three and cannot contribute to this same coefficient. Since
$\mathscr C\omega=0$, comparison in $\mathscr C\mu=k^{1/p}\omega$ gives
\begin{equation}\label{eq:fermCartier}
 \mathscr C\omega_3=b^{1/p}\omega_j,\qquad
 k^2=\lambda^{-2-(4-2j)p} b^2 .
\end{equation}
In fact $r^i dr/v=(A/\lambda^{i+1})\omega_i$. The coefficient of
$r^j dr/v$ in $\omega$ is $(-1)^{j+1}$, whose square is one.

For the second map use the Fermat curve $s^{15}+q^{15}=1$ and set
\[
 a=s^{15},\qquad U=s^5q^5,\quad V=s^3/q^3,\quad
 z_1=V+V^{-1},\qquad W=U(z_1^2-z_1-1).
\]
Then $U^3=a(1-a)$, $V^5=a/(1-a)$ and
\[
 U^{-3}=V^5+V^{-5}+2=(z_1+2)(z_1^2-z_1-1)^2 .
\]
Thus $W^3=(z_1^2-z_1-1)/(z_1+2)$ and
$Y=2z_1-1-W^3$ satisfies $Y^2=W^6+10W^3+5$. These maps are separable
for $p>5$, as is also seen from the nonzero differentials
\[
 \frac{dW}{Y}=\frac{U}{3}\,dz_1,\qquad
 dz_1=\frac{V-V^{-1}}5\frac{da}{a(1-a)} .
\]

\subsection{One character on the Fermat curve}

For integer indices put $D_{i,l}=s^iq^l\,da/(a(1-a))$.
Multiplication of $s,q$ by independent fifteenth roots of unity gives
these forms character $(i,l)\bmod15$. The two output differentials are
\[
 15\omega_0=D_{8,2}-D_{2,8},\qquad
 15\omega_1=D_{4,1}-D_{1,4}.
\]
The second equality follows by using
$(z_1^2-z_1-1)(V-V^{-1})=(V^5+1)(V-1)/V^3$.
As $\mathscr C$ takes a character to its componentwise quotient by
$p$ modulo $15$, it suffices to compute the component of $15\omega_3$
of character $(11,14)$. Explicitly,
\[
 15\omega_3=U^4(V^2-V+1-V^{-1}+V^{-2})^3(V-V^{-1})
                    \frac{da}{a(1-a)}.
\]
A power $V^l$ contributes to the chosen character only for
$l=-3,2,7$, with coefficients $-9,-8,1$. This gives
\[
 -9D_{11,29}-8D_{26,14}+D_{41,-1}
   =-9D_{11,14}+D_{26,-1}
   \equiv-20D_{11,14}\pmod{\text{exact differentials}},
\]
since $15\,d(s^{11}/q)=11D_{11,14}+D_{26,-1}$.

The inert classes and the required character of the output are
\[
\begin{array}{c|rrrr}
 p\bmod15 &7&11&13&14\\ \hline
 (a_1,a_2)&(8,2)&(1,4)&(2,8)&(4,1)\\
 j&0&1&0&1
\end{array}
\]
In each column $p(a_1,a_2)\equiv(11,14)\bmod15$. Set
$I=(pa_1-11)/15$, $J=(pa_2-14)/15$. Both are nonnegative and less
than $p-1$, even at $p=7,11$. We have
\[
 D_{11,14}=(s^{a_1}q^{a_2})^p
        \frac{da}{a^{I+1}(1-a)^{J+1}}.
\]
In the partial fraction expansion only the simple poles survive Cartier,
since the pole orders are less than $p$. Their residues are opposite
and the residue at zero is $\binom{I+J}I$. It follows that
$\mathscr C D_{11,14}=\binom{I+J}I D_{a_1,a_2}$. The corresponding
coefficient in $15\omega_j$ is $1$ or $-1$, so $b^2=400\binom{I+J}I^2$.
Using $\lambda^6=5$ in \eqref{eq:fermCartier}, we conclude that
\begin{equation}\label{eq:fermRaw}
 k^2=400\,5^{-((2-j)p+1)/3}\binom{I+J}I^2.
\end{equation}

\subsection{Reduction of the factorials}

When $p\equiv2\bmod3$ the unordered pair $\{I,J\}$ is
$\{m,n-1-m\}$. Hence
\[
 \frac{\binom{I+J}I}{\binom nm}=\frac{n-m}{n}
 \equiv\begin{cases}
 -1/10 & p\equiv11\bmod30,\\
 -2/5 & p\equiv29\bmod30 .
 \end{cases}
\]
As $(p+1)/3=n+1$, this proves $k^2=c_{p\bmod30}5^{-n-1}\binom nm^2$
in those two classes.

Suppose $p\equiv1\bmod3$. Write $n_i=\lfloor ip/15\rfloor$ and
$[i]=n_i!$. Then $\{I,J\}=\{n_2,n_8\}$, $I+J=n_{10}-1$ and
$n-m=n_4+1$. Consequently
\[
 \frac{\binom{I+J}I}{\binom nm}=
   \frac{n_4+1}{n_{10}}\,
   \frac{[10][1][4]}{[2][8][5]} .
\]
The first factor reduces to $-1/5,-4/5$ in the classes $7,13$ modulo
$30$, respectively. The square of the second factor is $5^n$.
To prove this, multiply those integers $l$ in $1,\ldots,p-1$ for
which the least positive residue of $5l$ is at most $n$. In the block
$ap<5l\le ap+n$ the range is $n_{3a}<l\le n_{3a+1}$, since
$n=(p-1)/3$. The residues run once through $1,\ldots,n$, so
\[
 [5]\equiv5^n\frac{[1][4][7][10][13]}{[3][6][9][12]}\pmod p.
\]
Wilson's theorem gives $[i][15-i]\equiv\pm1$ for $1\le i<15$.
Squaring and using $5^{-2n}=5^n$ gives the stated square. Now
$(2p+1)/3=2n+1$, so \eqref{eq:fermRaw} again yields
$k^2=c_{p\bmod30}5^{-n-1}\binom nm^2$.

Since $\epsilon\chi=-1$, equation \eqref{eq:fermk} proves
\eqref{eq:fermEval}. Substitution in \eqref{tag:X11} leaves
$20\epsilon\mathcal C_9=15$, proving Theorem~\ref{th:fermat}.\hfill$\square$

For a separate check at the smallest primes, direct summation in \eqref{tag:X11}
gives $E_9=5,6,10,21$ modulo $7,11,13,29$, respectively. The script
\texttt{fermat.py} compares that sum, the cubic coefficient $B$, the
Cartier binomial and the final expression for each inert prime through
$2999$.

\subsection{A logarithmic differential for the Catalan sum at base nine}
\label{sec:log-nine}

The remaining Catalan sum admits an identity valid on both splitting
classes. We work throughout this subsection in characteristic $p>3$ and set
$h=(p-1)/2$, $\epsilon=(p/3)$. Write $g=L_{0,p}$, so that
$g(v)=\sum_{k=0}^{h}\binom{2k}k a_k v^k$ in $\mathbb F_p[v]$.
For a Laurent polynomial in $x,y$ let $\operatorname{CT}_{x,y}$ mean
extraction of the coefficient of $x^0y^0$.

\begin{theorem}\label{th:log-nine}
For every prime $p>3$,
\begin{equation}\label{eq:log-nine}
 4\mathcal C_9=3\epsilon+5g(1/9) \quad\text{in }\mathbb F_p .
\end{equation}
Consequently, for $p>5$ with $(-15/p)=-1$,
\[
 \sum_{k=0}^{p-1}\binom{2k}k a_k\,9^{-k}
       \equiv p^2\tau_p \pmod {p^3},
\]
with $\tau_p$ as in \eqref{tag:X11}. This proves the inert part of
\cite[Conjecture~3.4]{SunAIMS}.
\end{theorem}

\begin{proof}
Take $\Lambda=(1+x+y)(1+x^{-1}+y^{-1})$ and
$\Delta=\Lambda(\Lambda-4)$. Equation~\eqref{eq:cartierLambda}
with $c=1$ and $s=1$ gives
\begin{equation}\label{eq:log-nine-ct}
 \operatorname{CT}_{x,y}(2\Lambda-3)\Delta^h=3.
\end{equation}
Here $\operatorname{CT}_{x,y}\Lambda^k=a_k$ by the multinomial
expansion, $a_p=3$ in the field by Frobenius, and
$a_{p-1-k}=\epsilon a_k/9^k$ by the reversal in the proof of
\eqref{tag:X10}. On expanding
$\Delta^h=\sum_{k=0}^h\binom hk(-4)^k\Lambda^{p-1-k}$, the first
summand of $2\Lambda\Delta^h$ contributes $2a_p=6$. Reindex its
remaining summands by $k+1$. The identity
\[
 -8\binom h{k+1}-3\binom hk
   =\left(5-\frac4{k+1}\right)\binom hk
 \quad(0\le k\le h)
\]
holds in $\mathbb F_p$ also at $k=h$. Using
$(-4)^k\binom hk=\binom{2k}k$ in the field, we obtain
\[
 3=6+\sum_{k=0}^h\left(5-\frac4{k+1}\right)
         \binom{2k}k a_{p-1-k}
   =6+\epsilon\bigl(5g(1/9)-4\mathcal C_9\bigr).
\]
This proves \eqref{eq:log-nine}. On the indicated inert branch
\eqref{tag:X8} gives $g(1/9)=0$ in $\mathbb F_p$.
Then \eqref{tag:X11} gives $75y_9 E_9=31$, and
Theorem~\ref{th:fermat} gives $75\tau_p E_9=31$. Since $E_9$ is
a unit, this proves the supercongruence.
\end{proof}

\subsection{A Bessel identity for the ordinary condition at base nine}
\label{sec:bessel-nine}

We reduce the remaining condition to a square and two scalar endpoints.
Let $p>5$, $h=(p-1)/2$, $\epsilon=(p/3)$, $C_j=\binom{2j}j$,
and use $B=\sum_{j=1}^h C_j/j^2$ and $T_j$ from \eqref{r19ord2}.
In $\mathbb F_p$ put
\[
 S=\frac{\sum_{j=0}^{p-1}C_j-\epsilon}{p^2},\qquad
 E=\frac{a_{p-1}-\epsilon9^{p-1}}{p^2},\qquad
 R=12\epsilon(S+E)+4B.
\]
The two quotients are integral by the endpoint calculation for
$a_{p-1}$ in Section~\ref{sec:domb}. Set $v_*=1/9$, $g=L_{0,p}$,
$Z=Z_0$ from \eqref{tag:X9}, and
\[
 G=g(v_*),\qquad Z_*=Z(v_*),\qquad T=(DZ)(v_*),\qquad
 I_Z=\sum_{j=0}^h\frac{[v^j]Z}{j+1}v_*^j .
\]

\begin{proposition}\label{prop:bessel-nine}
For every prime $p>5$ one has
\begin{equation}\label{eq:bessel-nine-primitive}
 4I_Z-5Z_*=-6(E+S)-2\epsilon B.
\end{equation}
If $(-15/p)=1$, then $G\ne0$ and
\begin{equation}\label{eq:bessel-nine-final}
 \frac{10Z_*}{G}= R-\frac{(5T+2Z_*)^2}{15}.
\end{equation}
Thus the ordinary condition at base nine is equivalent to
$(5T+2Z_*)^2=15R$.
\end{proposition}

\begin{proof}
Choose an integral lift of $B$ and extend the recurrence for $T_j$
over $\mathbb Q$ to all $j\ge1$ with the same forcing $-18\epsilon$
at $j=1$ only. Then $Z(v)=\sum_{j=0}^h C_j T_j v^j$ in the field.
Directly from the recurrence,
\[
 a_{n-1}T_n-a_nT_{n-1}=-18\epsilon\,9^{n-1}/n^2 .
\]
At $n=p$, using $T_{p-1}\equiv-2\epsilon B$ by \eqref{r19ord2},
$a_p\equiv3\bmod p$ and the definition of $E$, this gives
\begin{equation}\label{eq:bessel-nine-end}
 p^2T_p\equiv-18+p^2(18\epsilon E-6B)\pmod{p^3}.
\end{equation}

Work in $\mathbb Q[[t]]$ and put $\theta=t\,d/dt$,
\[
 F=\sum_{j\ge0}\frac{t^j}{j!^2},\quad F_1=\theta F,\quad
 W_0=\sum_{j\ge0}\frac{T_j t^j}{j!^2},\quad W_1=\theta W_0/3, \] \[
 W_2=(\theta W_1-t W_0)/2,\quad W_3=\theta W_2-2tW_1 .
\]
Then $\theta F_1=t F$ and
$\theta W_3=3tW_2-3\epsilon t$. In fact,
\[
 6(\theta W_3-3tW_2)
 =\bigl(\theta^4-t(10\theta^2+10\theta+3)+9t^2\bigr)W_0 .
\]
All coefficients except the linear one vanish by the recurrence,
and the latter equals $T_1-3T_0=-18\epsilon$. Put
\[
 V=F^2W_2-2FF_1W_1+F_1^2W_0 .
\]
The product rule gives
$\theta V=F^2W_3-2FF_1W_2+F_1^2W_1$ and then
$(\theta^2-t)V=-3\epsilon t F^2$.
Since $[t^j]F^2=C_j/j!^2$ by Vandermonde's identity and $V(0)=0$,
the sequence $n!^2[t^n]V$ has successive differences
$-3\epsilon C_{n-1}$. Expanding six times $V$ instead, using
$2FF_1=\theta(F^2)$ and $2F_1^2=\theta^2(F^2)-2tF^2$, yields
\begin{align*}
 -18\epsilon\sum_{j=0}^{n-1}C_j
 &=\sum_{j=0}^{n}\binom nj^2 C_j
      (n^2-4nj+6j^2)T_{n-j}\\
 &\hspace{12pt}-9n^2\sum_{j=0}^{n-1}\binom{n-1}j^2 C_jT_{n-1-j}.
\end{align*}
Set $n=p$ and reduce modulo $p^3$. In the first sum the endpoints
give $p^2T_p+6p^2T_0$, and the internal terms give
$6p^2\sum_{j=1}^{p-1}C_j T_{p-j}$ since
$\binom pj^2\equiv p^2/j^2\bmod p^3$ for $0<j<p$.
Combining the latter with the second sum gives weights
$6C_{j+1}-9C_j=(15-12/(j+1))C_j$ for $0\le j\le h$.
All higher terms vanish after multiplication by $p^2$.
By \eqref{r19ord2} we obtain
\[
 -18\epsilon(\epsilon+p^2 S)
 \equiv p^2T_p+12p^2B+3\epsilon p^2(4I_Z-5Z_*)\pmod{p^3}.
\]
Substituting \eqref{eq:bessel-nine-end} proves
\eqref{eq:bessel-nine-primitive}.

Next polarize the quadratic operator $J$ in \eqref{tag:X12} by
$J(f,k)=J(f+k)-J(f)-J(k)$. We claim that in $\mathbb F_p[v]$,
\begin{align*}
 J(g,Z)&=-72\epsilon\int_0^v g(w)\,dw+144v^p,\\
 J(Z)&=-72\epsilon\int_0^v Z(w)\,dw .
\end{align*}
Both derivatives follow from $DJ(f)=2f\mathcal L f$,
$\mathcal Lg=0$, $\mathcal L Z=-36\epsilon v$. Since both degrees
are at most $p+1$ and both constant terms vanish, it remains to
justify the coefficients at $p$. Use the full characteristic-zero
series $\widehat g=\sum C_j a_j v^j$ and
$\widehat Z=\sum C_j T_j v^j$, satisfying the same exact differential
equations by the coefficient recurrence. Then
$[v^p]J(\widehat g,\widehat Z)
=-72\epsilon C_{p-1}a_{p-1}/p\equiv72\bmod p$ and
$[v^p]J(\widehat Z)\equiv72\epsilon T_{p-1}\bmod p$.
Only the missing term $[v^p]\widehat Z$ matters on truncating,
since the lower coefficients are integral and
$p^2[v^p]\widehat Z\equiv-36\bmod p$ by \eqref{eq:bessel-nine-end}.
Its contributions to these two coefficients are respectively
$-72$ and $-72T_0$ modulo $p$ from the term $2fD^2 f$.
This gives both claims since $\epsilon T_{p-1}+T_0=0$ in the field.
At $v_*$, \eqref{eq:log-nine} and \eqref{eq:bessel-nine-primitive}
therefore imply
\[
 J(g,Z)(v_*)=10-10\epsilon G,\qquad J(Z)(v_*)=R-10\epsilon Z_* .
\]

Finally, $5(Dg)(v_*)+2G=0$. Indeed by reversal,
$\epsilon G=\sum_{j=0}^{p-1} C_j a_{p-1-j}$ in the field.
Expand the sum as the sum of squared multinomial coefficients
over all five-tuples of nonnegative entries totaling $p-1$.
For fixed sum $j$ of the first two entries the factor
$\binom{p-1}j^2$ is one in the field. Weighting by the first
two entries together therefore gives $\epsilon (Dg)(v_*)$.
By permutation symmetry this is $2(p-1)\epsilon G/5$.

For $G\ne0$ and $J(g)=0$ the definition of $J$ gives
\[
 J(Z)(v_*)-\frac{Z_*}{G}J(g,Z)(v_*)
 =-\mathcal P(v_*)\bigl(T-Z_*(Dg)(v_*)/G\bigr)^2 .
\]
Here $J(g)=0$ follows by reducing the exact identity
$J(\widehat g)=0$. In the split case \eqref{tag:X8} gives $G\ne0$.
As $\mathcal P(v_*)=-5/3$, this proves \eqref{eq:bessel-nine-final}.
\end{proof}

A sufficient set of remaining tests is
\[
 3S=-2\epsilon B,\qquad 3E=\epsilon B,\qquad
 5T+2Z_*=0 .
\]
Indeed the first two imply $R=0$. The script
\texttt{bessel.py} checks all three equalities at the $92$ primes
from $7$ through $499$. The proposition does not use these three
tests as hypotheses. The next two subsections prove the required cancellation and
the moment identity. Only the sum $E+S$ will be needed.

\subsection{Cancellation of the two endpoints at base nine}
\label{sec:r19endpoints}
The endpoint term in \eqref{eq:bessel-nine-final} can be evaluated at
every prime $p>5$. Keep the notation of Proposition~\ref{prop:bessel-nine}.

\begin{proposition}\label{prop:r19endpoints}
In $\mathbb F_p$ we have $E+S=-\epsilon B/3$ and $R=0$. In particular,
if $(-15/p)=1$, then
\[
        150Z_*=-G(5T+2Z_*)^2.
\]
Thus the third digit at an ordinary prime is equivalent to the single
moment condition $(5D+2)Z_0(1/9)=0$, where the operator is applied
before evaluation.
\end{proposition}

\begin{proof}
Write $q=(3^{p-1}-1)/p$. We first evaluate
$\sum_{k<p} C_k H_k^2$. Let $H_k^{(2)}=\sum_{j=1}^k j^{-2}$.
From the calculation of $[X^2]\log(Y(-1+X)/\epsilon)$ in
\eqref{r19ord1}, and the harmonic evaluation for $a_{p-1}$ in
Section~\ref{sec:domb}, we obtain
\[
 \sum_{k<p}C_k(2H_k^2-H_k^{(2)})=\epsilon(B/9+2q^2).
\]
Indeed the normalized linear coefficient is
$-2\epsilon\sum C_kH_k=2q$ and the quadratic coefficient of
$\binom{X-1}k^2$ is $2H_k^2-H_k^{(2)}$.

For $j\ge1$ the $j$th forward difference of $H_k^{(2)}$ at zero
is $(-1)^{j-1}H_j/j$. To see this, sum first over the index in
$H_k^{(2)}$ to get
$(-1)^j\sum_{r=1}^j(-1)^r\binom{j-1}{r-1}/r^2$ and use
$\sum_{r=1}^j(-1)^{r-1}\binom jr/r=H_j$ by integrating
$(1-(1-t)^j)/t$ from zero to one. Applying the same binomial inversion
as in \eqref{r19ord1} yields
\[
 \sum_{k<p} C_k H_k^{(2)}
     =-\epsilon\sum_{j=1}^h\frac{C_jH_j}{3^j j}
     =-\frac{2\epsilon}{1+u^p}\ell_2(u)=-\epsilon B/3,
     \qquad u^2-u+1=0.
\]
The second equality uses the formula for $C(x)+B(x)$ there with
$t=u/(1+u)$, and $B=2(2-u^p)\ell_2(u)$. Therefore
\[
                  \sum_{k<p} C_k H_k^2=\epsilon(q^2-B/9).
\]

To finish, work in the unramified extension containing a primitive
cube root $x$ whose reduction is $-u$. Set $\delta=x^{p-1}$ and
\[
 D_0=[z^{p-1}](1+z+z^2)^{p-1},\qquad D_1=\delta(1-x)^{p-1}.
\]
The two expansions using $(1+z)^2-z$ and $(1-xz)(1-x^2z)$ give
\[
 D_0=\sum_{k<p} C_k(-1)^k\binom{p-1}k
     =\delta\sum_{k<p}\binom{p-1}k^2 x^k.
\]
Indeed the second expansion has factor
$(x^2)^{p-1}x^{-k}$ if the index $k$ is assigned to the first factor.
Replacing $k$ by $p-1-k$ gives precisely the displayed expression.
Also $\delta(1-x^p)/(1-x)=\epsilon$ by $x^2+x+1=0$, and
$D_1^2=3^{p-1}$ since $(1-x)^2=-3x$.
Using $((-1)^k\binom{p-1}k-1)^2\equiv p^2 H_k^2\bmod p^3$ gives
\[
 D_0\equiv 2D_1-\epsilon+p^2\delta\sum_{k<p}H_k^2x^k\bmod p^3.
\]
As $D_1-\epsilon\equiv-p\epsilon\ell_1(x)/(1-x^p)\bmod p^2$,
the last expression differs from $\epsilon D_1^2$ by a multiple of
$p^2$. In the residue field we have
\[
 (1-x)\sum_{k<p}H_k^2x^k
 =\ell_2(x)+2\sum_{j=1}^{p-1} H_{j-1}x^j/j
 =\ell_2(x)-2\ell_2(1-x).
\]
For the last equality, differentiate the sum in $x$ to obtain
$\ell_1(x)/(1-x)$ using $H_{p-1}=0$. The constant terms agree.
Using the square relation for $\ell_1$ preceding \eqref{r19ord2}
now yields
\[
 \frac{D_0-\epsilon 3^{p-1}}{p^2}
  =\epsilon\left(\frac{\ell_2(x)-2\ell_2(1-x)}{1-x^p}
                 -\frac{\ell_1(x)^2}{(1-x^p)^2}\right)
  =\frac{\epsilon(1+x^p)}{(1-x^p)^2}\ell_2(x)
  =-\epsilon B/9.
\]
Here the last step uses $x=-u$ in the field and the duplication
calculation after \eqref{r19ord1}. Finally,
\[
 a_{p-1}+\sum_{k<p}C_k
 \equiv 2D_0+p^2\sum_{k<p}C_k H_k^2
 \equiv 2\epsilon 3^{p-1}+p^2\epsilon(q^2-B/3)\pmod{p^3}.
\]
Subtracting $\epsilon(1+9^{p-1})$ and using
$(3^{p-1}-1)^2=p^2 q^2$ proves the claim.
\end{proof}

\subsection{The first moment of the correction at base nine}
\label{sec:r19moment}
A contraction of the system in Proposition~\ref{prop:bessel-nine}
removes the remaining moment. It also works without the splitting
hypothesis.

\begin{theorem}\label{th:r19nine}
For every prime $p>5$ we have $5T+2Z_*=0$ in $\mathbb F_p$.
If $(-15/p)=1$ then $Z_0(1/9)=0$. Consequently the ordinary
third digit in \cite[Conjecture~3.4]{SunAIMS} holds.
\end{theorem}

\begin{proof}
Use $F,F_1,W_0,W_1,W_2,W_3,\theta$ from the proof of
Proposition~\ref{prop:bessel-nine} and write $N=p-1$.
The coefficients through degree $N$ are integral at $p$ by their
recurrences. We work in these degrees modulo $p$. Define
\[
 U=F_1W_0-FW_1,\quad V=F_1W_1-FW_2,\quad X=F_1W_2-FW_3.
\]
By the product rule and the equations for the six factors,
\[
 \theta U=2V,\qquad \theta V=tU+X,\qquad
 \theta X=2tV+3\epsilon tF.
\]
For example, in $\theta U$ the terms $tFW_0$ cancel, leaving
$3F_1 W_1-F_1W_1-2FW_2$. In the last equation the term
$3\epsilon tF$ comes from $-F\theta W_3$.
Therefore $\theta^3U=2tU+4t\theta U+6\epsilon tF$.
Define $w_k=(k!)^2[t^k]U/(6\epsilon)$ for $0\le k\le N$.
Reading the coefficients of this equation gives
\[
 w_0=0,\qquad kw_k=(4k-2)w_{k-1}+1\quad (1\le k\le N).
 \tag{R5}\label{r19r5}
\]

We show that the required moment is a constant times $\sum w_k$.
By \eqref{r19ord2} we have $9^{-k}T_k=-\epsilon T_{N-k}$. Also
$[t^k]F^2=C_k/(k!)^2$ by Vandermonde's identity and
$\binom Nk^2=1$ in the field. Consequently
\[
 5T+2Z_*=-\epsilon(N!)^2[t^N]
             \left(10FF_1W_0+2F^2W_0\right).
\]
At this index $\theta$ acts by $-1$, while
$\theta(F^2W_0)=2FF_1W_0+3F^2W_1$. The coefficient in parentheses
therefore equals that of $6FU$. The same binomial identity gives
\[
                    5T+2Z_*=-36\sum_{k=0}^{N}w_k .
\]

Put $w(x)=\sum_{k=0}^{N}w_k x^k$. Equation \eqref{r19r5} implies
\[
 (1-4x)w'(x)-2w(x)
 =\sum_{j=0}^{N-1}x^j+2w_N x^N
 =(1-x)^N+(2w_N-1)x^N .
\]
Let $r^2=-3$ in $\mathbb F_{p^2}$, so $r^p=\epsilon r$. Substituting
$x=(1-y^2)/4$ and putting $P(y)=y w((1-y^2)/4)$ gives
\[
 -2P'(y)=(y^2-r^2)^N+(2w_N-1)(y^2-1)^N
       =\sum_{j=0}^{N}(r^{-2j}+2w_N-1)y^{2j}.
\]
Here $r^{2N}=1$ and $4^N=1$. The coefficient at $y^{p-1}$ in a
derivative is zero. Taking $j=h=(p-1)/2$ yields
$2w_N-1=-\epsilon$. Since $P$ is odd, has degree at most $2p-1$
and satisfies $P(1)=0$, the coefficient of $y^p$ is now fixed.
Explicitly,
\[
 -2P(r)=\sum_{\substack{1\le k\le2p-1\\k\ {\rm odd},\ k\ne p}}
     \frac{(r^{1-k}-\epsilon)(r^k-r^p)}{k}.
\]
The numerator expands as $r+\epsilon r^p-\epsilon r^k-r^{p+1-k}$.
It is invariant under $k\mapsto2p-k$, since
$r^{1-p}=\epsilon$ and $\epsilon r^{2p}=r^{p+1}$.
The denominators have opposite signs in the field, so the sum is
zero. Thus $r w(1)=P(r)=0$ and $w(1)=0$. This proves the moment
identity. For an ordinary prime, Proposition~\ref{prop:r19endpoints}
now gives $150Z_*=0$, and $p>5$ permits division by $150$.
The conclusion follows from \eqref{tag:X9} and its split evaluation.
\end{proof}

\section{The ordinary evaluation at base eighteen}
\label{sec:split18}

We extend the Bessel calculation at base nine by using two different
scales. A single contraction now gives both the derivative and the
primitive of the correction. Their cancellation amounts to a finite
dilogarithm identity.

\begin{theorem}\label{th:split18}
For every prime $p\equiv1\bmod3$ one has $Z_{36}(1/18)=0$ in
$\mathbb F_p$. In particular the ordinary assertion at base $18$ in
\cite[Conjecture~3.3]{SunAIMS} and \cite[Conjecture~5.7]{SunB}
holds. Equivalently $W_9(1/16)=W_9(1/4)$ in
Proposition~\ref{prop:cartierDomb}.
\end{theorem}

\begin{proof}
Put $N=p-1$, $h=N/2$, $v_*=1/18$, $Z=Z_{36}$ and $g=L_{36,p}$.
Write
\[
 Z_*=Z(v_*),\quad T=(DZ)(v_*),\quad G=g(v_*),\quad
 I=\sum_{j=0}^h [v^j]Z\,v_*^j/(j+1).
\]
Here $G\ne0$ by \eqref{tag:X8}. Use $s_j,N_j$ from
Proposition~\ref{prop:r19reverse}, so $Z=\sum_{j\le h}\binom{2j}j s_jv^j$.
Let $M(X^j)=N_j$ for $0\le j\le N$ and extend by linearity.
For $Y=X-9$ one has $M(Y^j)=s_j$. Set
\[
 \Delta_{a,b}=(X-a-b)^2-4ab,\qquad
 C_j(a,b)=\sum_{k=0}^j\binom jk^2a^k b^{j-k}.
\]
In the field,
$\Delta_{a,b}^h=\sum_{j=0}^N C_j(a,b)X^{N-j}$ by the generating
function $(1-2(a+b)x+(a-b)^2x^2)^{-1/2}$, obtained by taking the
constant term of the geometric series in $x(1+t)(a+b/t)$.
At $(a,b)=(1,16)$ write $\Delta=Y(Y-16)$ and $C_j=C_j(1,16)$.
By Corollary~\ref{cor:r19qr}, $s_{N-j}=-72^{-j}s_j$. Expanding in $Y$
therefore gives
\begin{equation}\label{eq:split18eval}
 M(\Delta^h)=-Z_*,\quad
 8M(Y\Delta^{h-1})=-T,\quad
 M(Y\Delta^h-Y^p)=8(I-2Z_*).
\end{equation}
For the middle equality vary $16$ in $Y(Y-16)$ and take the Euler
derivative. For the last use
$2\binom h{j+1}=(1/(j+1)-2)\binom hj$ in the field.

\smallskip\noindent\textit{Contraction and its two coefficients.}
Use $F=\sum t^j/j!^2$, $F_1=\theta F$, $\theta=t\,d/dt$,
$H=F(16t)$ and $H_1=\theta H$. With integral lifts of $N_j$, let
$W_0=\sum_{j=0}^N N_jt^j/j!^2$, $W_1=\theta W_0/3$,
$W_2=(\theta W_1-tW_0)/2$, $W_3=\theta W_2-2tW_1$.
Through degree $N$ modulo $p$, the formula for $L_aN$ in
Proposition~\ref{prop:r19reverse} gives
\[
 \theta W_3=3tW_2-24tF(9t).
\]
Indeed $6(\theta W_3-3tW_2)=(\theta^4-t(10\theta^2+10\theta+3)+9t^2)W_0$,
whose coefficient at $t^j$ is $-144\cdot9^{j-1}/(j-1)!^2$ for $1\le j\le N$.
Thus for $U=F_1W_0-FW_1$ the same product differentiation as in
Theorem~\ref{th:r19nine} gives
\[
 \theta^3U=2tU+4t\theta U+48t F(t)F(9t).
\]
Put $w_k=k!^2[t^k]U/48$, $w(x)=\sum_{k=1}^N w_kx^k$ and
$V(x)=\sum_{k=1}^N w_kx^k/k$. Then
\begin{equation}\label{eq:split18w}
 w_0=0,\qquad k w_k=(4k-2)w_{k-1}+C_{k-1}(1,9)
 \quad(1\le k\le N).
\end{equation}
Write $A=w(1/16)$, $B_*=V(1/16)$. Wilson's theorem gives
$[t^N]HU=48A$ and $[t^p]H_1U=-48\cdot16 B_*$.
In the latter product both factors have zero constant term and
$(k!(p-k)!)^{-2}=k^{-2}$ modulo $p$ for $0<k<p$.

Let $(m,b_1,d_1)$ be the coefficients at $t^N$ of
$(FHW_0,F_1HW_0,FH_1W_0)$. By $\binom Nj^2=N!^2=1$ in the field,
$m=M(\Delta^h)$. Differentiation in $a,b$ gives
\[
 4b_1+d_1=M\left(
  [(4a\partial_a+b\partial_b)\Delta_{a,b}^h]_{(1,16)}\right)
 =20 M(Y\Delta^{h-1}).
\]
Since $[t^N]\theta(FHW_0)=-m$, it follows that
\begin{equation}\label{eq:split18m}
 144 A=3[t^N]HU=4b_1+d_1+m=-5T/2-Z_* .
\end{equation}
The homogeneous calculation, replacing $N_j$ by $a_j$ and $s_j$ by
$Q_j$, gives $5(Dg)(v_*)/2+G=0$. Indeed the reversal then has positive
sign, $W_0=F^3$ through degree $N$ by the multinomial formula and
$U=0$.

For the other coefficient let $K=[t^p]F_1 H_1 W_0$.
The identity $\theta^2(FH)=17tFH+2F_1H_1$ gives
$C_{j+1}=17C_j+2j!^2[t^{j+1}]F_1H_1$ also at $j=N$,
by working first over the rationals. Thus
\[
 M(Y\Delta^h-Y^p)
 =\sum_{j=0}^{N-1} C_{j+1}N_{N-j}-9m+9N_0
 =8m+2K-8N_0,
\]
using $C_p=17$ in the field. Also
\[
 16N_0=[t^p]\theta(H_1FW_0)
      =16m+4K-3[t^p]H_1U \pmod p .
\]
For the first equality the Euler derivative multiplies the coefficient
by $p$, leaving only the term of degree $p$ from $H_1$, since
$H_1(0)=0$. It contributes $16^p N_0/N!^2$.
Eliminating $K$ in \eqref{eq:split18eval} gives
\begin{equation}\label{eq:split18i}
 8(I-2Z_*)=\tfrac32[t^p]H_1 U=-1152 B_*.
\end{equation}

\smallskip\noindent\textit{The quadratic identity.}
For $J$ as in \eqref{tag:X12} use
$J(g,Z)=J(g+Z)-J(g)-J(Z)$. Then
\[
 J(g,Z)=-576\int_0^v g(w)\,dw+1152v^p,\qquad
 J(Z)=-576\int_0^v Z(w)\,dw .
\]
Indeed $\mathcal L Z=-288v$ and $\mathcal Lg=0$ in the field, so
the derivatives agree. Degrees are at most $p+1$ and constant terms
vanish. To justify the coefficients at $p$, extend the recurrence for
$s_j$ over the rationals with the same forcing $-144$ at $j=1$.
Its determinant with $Q_j$ gives
$Q_{p-1}s_p-Q_p s_{p-1}=-144\cdot72^{p-1}/p^2$, hence
$p^2s_p=-144\bmod p$ since $Q_{p-1}=1\bmod p$.
For the full series $\widehat g,\widehat Z$ with coefficients
$\binom{2j}j Q_j,\binom{2j}j s_j$ the integrated equations give
coefficients at $p$ equal modulo $p$ to $576$ and $576s_{p-1}$
respectively, using $\binom{2p-2}{p-1}/p=-1\bmod p$.
Truncation removes contributions $-576$ and $-576s_0$ from
$2fD^2f$, since $p^2[v^p]\widehat Z=-288\bmod p$ and all lower
coefficients are integral. As $s_{p-1}=-s_0$ this proves the formulas.
Also $J(g)=0$ by reduction of the homogeneous identity.

At $v_*$, Corollary~\ref{cor:cartier18} gives $J(g,Z)=64-64G$
and the second formula gives $J(Z)=-32 I$. Since
$\mathcal P(v_*)=25/3$, completion of the square yields
\[
 -32 I-(Z_*/G)(64-64G)
 =-\tfrac{25}3(T+2Z_*/5)^2 .
\]
Equations \eqref{eq:split18m} and \eqref{eq:split18i} reduce this to
\begin{equation}\label{eq:split18square}
                   Z_*/G=72(B_*+6A^2).
\end{equation}
We prove the cancellation on the right explicitly.

\smallskip\noindent\textit{Two polynomial primitives.}
Take a primitive twelfth root $\zeta$, put
$i=\zeta^3$, $r=(\zeta+\zeta^{-1})/2$, $u_0=\zeta^2/(1+\zeta^2)$.
Thus $r^2=3/4$ and $u_0(1-u_0)=1/3$.
Use $l=\ell_1$, $L=\ell_2$ as in Theorem~\ref{th:cyclo19}.
With $x=(1-y^2)/4$ put $P(y)=y w(x)$, $Q(y)=V(x)$.
Equation~\eqref{eq:split18w} gives
\[
 (1-4x)w'(x)-2w(x)=((1-4x)(1-16x))^h+c x^N
\]
for some $c$, whence $-2P'(y)=y^{p-1}(1-y^2/r^2)^h+c(1-y^2)^N$.
Here $(-3)^h=1$ since $p\equiv1\bmod3$.
The coefficient of $y^{p-1}$ is zero on the left, giving $c=-1$.
Write
\[
 E(y)=\sum_{\substack{1\le j<2p\\j\text{ odd},\ j\ne p}}y^j/j
     =\tfrac12((1+y^p)l(y)-(1-y^p)l(-y)).
\]
With $u(1-u)=y^2/3$, the identity for $A(x)$ preceding
\eqref{r19ord1} gives
\[l(u)=\sum_{j=1}^h\binom hj(-y^2/r^2)^j/(2j).\]
Thus, by comparing derivatives and using $P(1)=E(1)=0$,
\begin{equation}\label{eq:split18P}
 2P(y)=E(y)-y^p(l(u)-l(u_0)),\qquad Q'(y)=-2P(y)/(1-y^2).
\end{equation}
Indeed the only possible odd integration term below degree $2p$ is
a multiple of $y^p$.

Let $J_0$ be an even primitive of $E(y)/(1-y^2)$ of degree at most
$2p-2$ and let $M_1$ be the odd primitive of
$(l(u)-l(u_0))/(1-y^2)$ of degree at most $p-2$.
Both quotients are polynomials. The second has degree at most $p-3$,
and the first is odd of degree at most $2p-3$, so both primitives exist.
By parity and $Q(1)=0$,
\[
 B_*=Q(r)=J_0(1)-J_0(r)+r^p M_1(r)-M_1(1).
\]
Set $Y(t)=2rt/(1+t^2)$ and $J_1(t)=(1+t^2)^p M_1(Y(t))$.
Then $J_1$ is odd of degree below $2p$ and vanishes at $i$.
Since $Y(1)=r$, $Y(\zeta)=1$,
\begin{equation}\label{eq:split18target}
 B_*+6A^2=J_0(1)-J_0(r)+
 (r/2)^p J_1(1)-\frac{J_1(\zeta)}{(1+\zeta^2)^p}
       +2\big(E(r)-r^p(l(1/2)-l(u_0))\big)^2 .
\end{equation}
Here $P(r)=r A$ accounts for the factor $2$.

For completeness we express both primitives in the same basis.
In each row below use the displayed lists of pairs $(a,\lambda_a)$
and triples $(b,c_b,d_b)$. Use $e=0$ in row zero and $e=-l(u_0)$
in row one.
\[
\begin{array}{c|c|c}
 & (a,\lambda_a)&(b,c_b,d_b)\\ \hline
0 &(\pm1,\mp1/2)&(\pm1,\pm1/2,1/2)\\
1 &(\pm\zeta,\mp1/2),(\pm\zeta^{-1},\mp1/2)&
 (\pm i,-1,\pm i^p)
\end{array}
\]
Thus, with $d_b$ already incorporating Frobenius, put
\[
 R(t)=\sum_b(c_b+d_b t^p)l(t/b)+e(1+t^{2p}).
\]
We have $J_j'(t)=R(t)\sum_a\lambda_a/(t-a)$ in row $j$.
For row one use
$u=t^2/(1+t^2)$ and
\[
 (1+t^2)^p l(u)=-l(-t^2)
 =-(1+i^pt^p)l(it)-(1-i^pt^p)l(-it),
\]
by the binomial formula and separation of even powers.
The partial fractions are those of $Y'(t)/(1-Y(t)^2)$.

For the data of either row put
\[
\begin{aligned}
 K_{ab}(t)&=(a/b)^p L(1-t/a)
    +(1-a/b)^p L((t-a)/(b-a)),\\
 H_a(t)&=\sum_b d_b l(a/b)+e(t^p+a^p),\\
 \mathcal J_j(t)&=\sum_a\lambda_a\left(
      \sum_b(c_b+d_b t^p)K_{ab}(t)+a^p H_a(t)l(t/a)\right).
\end{aligned}
\]
Omit the second term of $K_{ab}$ when $a=b$. Then
\begin{equation}\label{eq:split18prim}
 J_0=\mathcal J_0\quad\text{up to a constant},\qquad
 J_1(t)=\mathcal J_1(t)-(t/i)^p\mathcal J_1(i).
\end{equation}
Indeed $(t-a)K'_{ab}=l(t/b)-l(a/b)$ by the homogeneous binomial
identity used in the proof of \eqref{r19dixon}. Since $R(a)=0$,
subtracting the first sum of primitives leaves the derivative
$\sum_a\lambda_a H_a(t)(t-a)^{p-1}$.
Now $a^p(d/dt)l(t/a)=(t-a)^{p-1}-t^{p-1}$. The remaining
$\sum_a\lambda_a H_a(t)t^{p-1}$ vanishes because it is a derivative
supported only at degrees $p-1$ and $2p-1$. Simultaneous negation
of $a,b,t$ shows that $\mathcal J_0$ is even and $\mathcal J_1$
is odd. Their degrees are below $2p$, so the value $J_1(i)=0$
fixes the only remaining coefficient.

\smallskip\noindent\textit{Exact coefficient certificate.}
We give the complete cancellation of \eqref{eq:split18target}
using $I,S,D_2,D_3,V$ of Theorem~\ref{th:cyclo19}.
Work in $\mathbb Z[1/6,\zeta]$ with $\zeta^4=\zeta^2-1$ and use
\[
 [a,b,c,d]=(1+i)^a(2\zeta^2-1)^b(1-\zeta)^c\zeta^d,\qquad
 (u,v,w,s)=u+v\zeta+w\zeta^2+s\zeta^3 .
\]
Let $U,V_0,W$ in this calculation denote the logarithms
$l_*(d)=(d^p/\sigma(d)-1)/p$ of $1+i$, $2\zeta^2-1$, and
$1-\zeta$, respectively, reduced modulo $p$. All three are units
before applying $l_*$ since their norms have no prime factors above
three. Here $\sigma(\zeta)=\zeta^p$.
For a coefficient check replace each $p$th power of a scalar by
that scalar itself, retaining the arguments of $l,L$ unchanged.
This amounts to applying $\sigma^{-1}$ on the coefficients only,
where $\sigma(\zeta)=\zeta^p$. Replace $l(x)$ by
\[
 -x(aU+bV_0+cW)-(1-x)(a'U+b'V_0+c'W)
\]
for $x=[a,b,c,d]$, $1-x=[a',b',c',d']$, by the calculation of
\eqref{eq:cyclolog19} with the three respective unit generators.
Use $l(0)=l(1)=L(0)=L(1)=0$.
After these substitutions and \eqref{eq:split18prim}, $48$ times
the right side of \eqref{eq:split18target} is the sum of the rows
below, each multiplied by the final column. Arguments of $L$ are
formal basis indices and the six quadratic monomials in $U,V_0,W$
are the other indices. The first three exponents needed for the
logarithms can be found by enumerating $|a|,|c|\le5$, $|b|\le2$,
$0\le d<12$ and comparing the four coefficients in the basis of
$\zeta$. The verification uses just multiplication and addition
of the resulting rows. The script \texttt{split18.py} reproduces
this exact coefficient check.
\begin{center}
\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}cccc@{\hspace{6pt}}cccc@{}}\toprule
$R$ & $x$ & $t$ & $48\beta_R$ & $R$ & $x$ & $t$ & $48\beta_R$ \\ \midrule
$D_2$ & $[-1,0,-1,5]$ &  & $(-24,0,0,0)$ & $I$ & $[0,0,-1,7]$ &  & $(12,-24,12,12)$\\
$D_2$ & $[-1,0,1,4]$ &  & $(-24,0,0,0)$ & $I$ & $[0,0,-1,8]$ &  & $(12,-12,12,24)$\\
$D_2$ & $[0,0,-1,2]$ &  & $(-6,12,-6,-6)$ & $I$ & $[0,0,-1,11]$ &  & $(-36,18,18,18)$\\
$D_2$ & $[0,0,-1,5]$ &  & $(12,-12,-6,6)$ & $I$ & $[0,0,0,2]$ &  & $(64,72,28,-72)$\\
$D_2$ & $[0,0,0,1]$ &  & $(0,-12,0,-12)$ & $I$ & $[0,0,0,3]$ &  & $(-18,36,36,-18)$\\
$D_2$ & $[0,0,0,2]$ &  & $(0,-12,0,0)$ & $I$ & $[0,0,0,4]$ &  & $(-8,24,-8,0)$\\
$D_3$ & $[0,0,0,1]$ &  & $(6,-12,-12,6)$ & $I$ & $[0,0,0,5]$ &  & $(-12,12,24,-24)$\\
$V$ & $[0,0,0,1]$ & $[-1,0,1,4]$ & $(24,48,-48,-24)$ & $I$ & $[0,0,0,6]$ &  & $(-6,6,12,-12)$\\
$V$ & $[0,0,0,1]$ & $[0,-1,0,3]$ & $(-36,0,36,0)$ & $S$ & $[-4,0,-2,1]$ &  & $(-24,0,0,0)$\\
$V$ & $[0,0,0,1]$ & $[0,-1,0,4]$ & $(-108,-54,54,54)$ & $S$ & $[-2,0,0,1]$ &  & $(-16,0,-16,0)$\\
$V$ & $[0,0,0,1]$ & $[0,0,-1,0]$ & $(12,-12,12,24)$ & $S$ & $[-2,0,0,3]$ &  & $(16,0,-32,36)$\\
$V$ & $[0,0,0,1]$ & $[0,0,0,3]$ & $(-36,0,-36,0)$ & $S$ & $[-1,0,-1,1]$ &  & $(0,24,0,-48)$\\
$V$ & $[0,0,0,1]$ & $[0,0,0,4]$ & $(12,6,-6,6)$ & $S$ & $[-1,0,-1,5]$ &  & $(48,-48,0,24)$\\
$V$ & $[0,0,0,1]$ & $[0,0,0,6]$ & $(-12,-12,24,-12)$ & $S$ & $[-1,0,1,4]$ &  & $(0,0,24,0)$\\
$V$ & $[0,0,0,2]$ & $[-1,0,-1,1]$ & $(-72,-24,72,48)$ & $S$ & $[0,-1,-1,1]$ &  & $(36,0,-72,0)$\\
$I$ & $[-2,0,0,1]$ &  & $(32,0,-16,0)$ & $S$ & $[0,-1,-1,2]$ &  & $(-18,54,-18,0)$\\
$I$ & $[-2,0,0,3]$ &  & $(-32,0,64,-72)$ & $S$ & $[0,-1,-1,11]$ &  & $(18,-27,-9,27)$\\
$I$ & $[-2,0,1,3]$ &  & $(-24,-24,48,-24)$ & $S$ & $[0,-1,0,2]$ &  & $(48,-63,-15,-9)$\\
$I$ & $[-2,0,1,8]$ &  & $(-24,24,48,-48)$ & $S$ & $[0,-1,0,3]$ &  & $(-45,-54,-18,27)$\\
$I$ & $[-2,1,0,1]$ &  & $(0,0,48,0)$ & $S$ & $[0,-1,1,4]$ &  & $(18,54,18,0)$\\
$I$ & $[-1,0,0,10]$ &  & $(-24,36,12,-36)$ & $S$ & $[0,0,-2,4]$ &  & $(-15,6,21,-21)$\\
$I$ & $[-1,0,1,3]$ &  & $(-12,-12,-12,24)$ & $S$ & $[0,0,-2,7]$ &  & $(54,-60,0,30)$\\
$I$ & $[-1,0,1,5]$ &  & $(72,36,-36,36)$ & $S$ & $[0,0,-2,10]$ &  & $(-6,-6,21,-15)$\\
$I$ & $[-1,0,1,10]$ &  & $(72,-48,0,24)$ & $S$ & $[0,0,-1,0]$ &  & $(-48,54,6,-36)$\\
$I$ & $[-1,1,-1,8]$ &  & $(-72,48,0,-24)$ & $S$ & $[0,0,-1,2]$ &  & $(45,-45,-9,36)$\\
$I$ & $[-1,1,0,8]$ &  & $(36,-12,-36,24)$ & $S$ & $[0,0,-1,5]$ &  & $(-12,15,-3,-3)$\\
$I$ & $[0,-1,-1,2]$ &  & $(54,-54,-54,0)$ & $S$ & $[0,0,-1,8]$ &  & $(-9,3,9,-6)$\\
$I$ & $[0,-1,0,2]$ &  & $(-48,0,12,0)$ & $S$ & $[0,0,-1,9]$ &  & $(-12,6,6,-12)$\\
$I$ & $[0,-1,0,4]$ &  & $(12,144,-12,0)$ & $S$ & $[0,0,-1,10]$ &  & $(-6,6,-6,6)$\\
$I$ & $[0,0,-2,7]$ &  & $(-36,24,0,-12)$ & $S$ & $[0,0,0,1]$ &  & $(66,42,30,6)$\\
$I$ & $[0,0,-1,0]$ &  & $(72,-72,-36,36)$ & $S$ & $[0,0,0,3]$ &  & $(27,-18,0,9)$\\
$I$ & $[0,0,-1,2]$ &  & $(-6,18,-6,0)$ & $S$ & $[0,0,0,4]$ &  & $(-2,3,-5,21)$\\
$I$ & $[0,0,-1,5]$ &  & $(-12,18,6,-18)$ &  & & & \\
\bottomrule
\end{tabular}
\end{center}

Applying $\sigma$ to the coefficient identity restores the Frobenius
powers for either splitting class modulo $12$. All scalars are integral
away from $2,3$. Every row vanishes by Theorem~\ref{th:cyclo19},
so \eqref{eq:split18target} is zero. This proves the theorem by
\eqref{eq:split18square}.
\end{proof}

\section{Midpoint indices and the Hesse pencil}\label{sec:debrecen}

We follow the numbering and signs of \cite[pp.~16--17]{SunD}. A symmetry of a finite tridiagonal determinant proves Conjecture~4.6. For Conjecture~4.5(ii) we identify a unit root by counting points on a double plane and give a constant-term argument valid for arbitrary odd multipliers. Together these yield Conjecture~4.7. An affine change of variable in the truncated differential equation proves Conjecture~4.26. An integral transfer proved in Appendix~\ref{sec:dbtransfer22} gives Conjecture~4.4 for $p\ge5$ and the corrected second clause of Conjecture~4.3. We treat the remaining case of 4.4 at $p=3$ separately. A second finite calculation gives the endpoint of the companion sequence for row B.

\subsection{Six quadratic recurrences}

Write $h=(p-1)/2$, $e_d=(\frac{-d}{p})$, $\eta=e_3=(\frac p3)$ for $p>3$. For $m$ positive and odd put
\[
 n_j=(mp^j-1)/2,\qquad t_j=n_j+1/2,\qquad u[j]=u_{n_j}.
\]
The rows below are normalized by $u_{-1}=0$, $u_0=1$ and
\[
 (n+1)^2u_{n+1}=Q(n)u_n-cn^2u_{n-1},\qquad Q(x)=ax(x+1)+b.
\]
Here $Q(x)$ is distinct from the sequence $Q_n$. We use the usual row labels of \cite[Table~1]{dbOS} with the signs of \cite[\S\S1 and 3]{SunD}. For $p\ge5$ let $\sigma=\pm1$ satisfy $\sigma\equiv u_{p-1}\bmod p$, and put $\nu=\sigma(\frac cp)$.
\[
\begin{array}{c|c|rrr|cc}
 u&\text{row}&a&b&c&\sigma&\nu\\\hline
 A'&\mathrm D&11&3&-1&1&e_1\\
 f&\mathrm A&7&2&-8&1&e_2\\
 S&\mathrm E&12&4&32&e_1&e_2\\
 a_n&\mathrm C&10&3&9&e_3&e_3\\
 Q_n&\mathrm F&-17&-6&72&e_3&e_6\\
 W&\mathrm B&-9&-3&27&e_3&e_1
\end{array}
\]
For rows B and F see \cite[Corollary~3.1]{SunD}. For D, the sum $A'_n=\sum_k\binom nk^2\binom{n+k}k$ gives $A'_{p-1}\equiv1$. For A, summing $\binom{p-1}k^3$ gives the same residue. For E only $k=h$ survives modulo $p$ in $S_{p-1}=\sum_k\binom{p-1}k\binom{2k}k\binom{2(p-1-k)}{p-1-k}$, giving $(-1)^h$. For C, $a_n=\sum_k\binom nk^2\binom{2k}k$ gives $a_{p-1}\equiv\sum_{k=0}^h\binom hk(-4)^k=(-3)^h\bmod p$. These binomial representations are also given in \cite[\S1]{SunD}.

\subsection{A cubic symmetry at the base \texorpdfstring{$-9$}{-9}}

\begin{theorem}\label{th:db426}
For $p\ge5$ write $P(z)=\sum_{j=0}^{p-1}W_jz^j$ and $R(x)=P((x-1)/9)$. Modulo $p^2$, $R$ is supported only on degrees congruent to $p-1\bmod3$. In particular, for $p\equiv1\bmod3$,
\[
 \sum_{j=1}^{p-1}\frac{j W_j}{(-9)^j}\equiv0\pmod{p^2},
\]
which proves \cite[Conjecture~4.26]{SunD}. For $p\equiv2\bmod3$ we also obtain $P(-1/9)\equiv0\bmod p^2$.
\end{theorem}

\begin{proof}
Let $\theta=z\,d/dz$. The recurrence in row B gives the exact identity
\[
 \big(\theta^2+3z(3\theta^2+3\theta+1)+27z^2(\theta+1)^2\big)P
 =-p^2W_p z^p+27p^2 W_{p-1}z^{p+1}.
\]
After division by $3z$ the right side still vanishes modulo $p^2$. Substituting $x=1+9z$ in the left side gives
\[
 (x^3-1)R''(x)+3x^2R'(x)+xR(x)\equiv0\pmod{p^2}.
\]
Write $r_k=[x^k]R$. The coefficient of $x^{k+1}$ is
\[
 (k+1)^2 r_k-(k+3)(k+2)r_{k+3}\equiv0\pmod{p^2}.
\]
For $0\le k\le p-2$ the first multiplier is a unit. Starting from $r_p=r_{p+1}=0$ and descending by three proves the support claim. At $z=-1/9$ the weighted sum equals $(x-1)R'(x)|_{x=0}=-r_1$. This is zero modulo $p^2$ if $p\equiv1\bmod3$. For the other class $r_0$ vanishes instead.
\end{proof}

\subsection{A finite proof of the second-height law}

\begin{theorem}\label{th:db46}
For each of the six rows, every odd prime $p\nmid c$ and every positive odd $m$,
\[
 4u[2]\equiv(5-C)u_h u[1]\pmod{p^2},\qquad C=c^{p-1}.
\]
This proves \cite[Conjecture~4.6]{SunD}.
\end{theorem}

\begin{proof}
We use the single congruence $u_{pn}\equiv u_n\bmod p^2$ for $n\ge0$ from \cite[Theorems~1.1 and 1.3]{Straub}. The changes of sign in B and F are harmless for odd $p$. Write
\[
 L(x)=\begin{pmatrix}Q(x)/(x+1)^2&-cx^2/(x+1)^2\\1&0\end{pmatrix},
 \quad M_j(x)=L(x+j-1)\cdots L(x),\quad M_0(x)=I.
\]
Let $S_j(x)=(M_j(x))_{11}$ locally in this proof. For $0\le j<p$, $S_j$ has integral Taylor coefficients at zero, and the first step supplies a factor $(pn)^2$ in the second column when $x=pn$ and $j>0$. Thus
\[
 u_{pn+j}\equiv S_j(pn)u_n\pmod{p^2}\qquad(0\le j<p).
 \tag{DGa}\label{eq:dga}
\]
In particular the claim at $p=3$ only requires $j=h=1$, $n\equiv1\bmod3$. The admissible rows D, A, E have $(u_1,u_4)=(3,1251),(2,346),(4,676)$, respectively. In each case $4u_4\equiv(5-c^2)u_1^2\bmod9$. For A and E we can cancel $u_1$ using \eqref{eq:dga} at $n=1$, giving $4S_1(3)\equiv(5-c^2)u_1\bmod9$. This applies to every $n_1\equiv1\bmod3$. For D, \eqref{eq:dga} gives $3\mid u[1]$ and $9\mid u[2]$ directly.

Assume $p\ge5$. Put $H(x)=S_{p-1}(x)$ and $D(x)=(x+p)^2 S_p(x)$. Both have integral Taylor series at zero. The numerator of $S_j(x)$ over $\prod_{i=1}^j(x+i)^2$ is the tridiagonal determinant with successive diagonal entries $Q(x+i)$, $0\le i<j$, and products of opposite off-diagonal entries $c(x+i)^4$, $1\le i<j$. This follows by expanding along the last row. Reversing the order in the numerator of $D$ and using $Q(-1-z)=Q(z)$ proves $D(-p-x)=D(x)$, since the remaining denominator is $\prod_{i=1}^{p-1}(x+i)^2$. Removing the first row and column of that numerator determinant and reversing gives the same denominator and the numerator of $H(-p-x)$. The two initial coordinates of the recurrence therefore give the exact identity
\[
 (n+1)^2u_{p(n+1)}
 =\frac{D(pn)}{p^2}u_{pn}-cn^2 H(-p-pn)u_{pn-1}\qquad(n\ge1).
 \tag{DGb}\label{eq:dgb}
\]
In particular no division by $n+1$ is needed.

Expansion around $-p/2$ involves only even powers of $x+p/2$ and has integral coefficients. As $D(0)=p^2u_p$, some $d\in\Zp$ satisfies
\[
 D(pn)/p^2\equiv b+d\,n(n+1)\pmod{p^2}.
\]
By \eqref{eq:dga}, $u_{pn-1}\equiv H(p(n-1))u_{n-1}\bmod p^2$. The product $H(-p-pn)H(-p+pn)$ is congruent to $H(-p)^2$ modulo $p^2$ by symmetry. Subtract the original recurrence from \eqref{eq:dgb} to obtain
\[
 (d-a)n(n+1)u_n\equiv cn^2\big(H(-p)^2-1\big)u_{n-1}\pmod{p^2}.
\]
Now $H(-p)\equiv\sigma\bmod p$. Taking $n=1$ gives $d\equiv a\bmod p$ because $2b$ is a unit. Taking $n=p-1$ annihilates the left side modulo $p^2$. The recurrence at $p-1$ gives $cu_{p-2}\equiv b\sigma\bmod p$. Hence $H(-p)^2\equiv1\bmod p^2$ and $H(-p)\equiv\sigma\bmod p^2$.

The reversed vector $z_i=c^i S_{p-1-i}(-p)$ satisfies the original recurrence for $1\le i\le p-2$. Its initial entries are $z_0=H(-p)$ and $z_1=bH(-p)-D(-p)$, by the last step of the shifted recurrence. Since $D(-p)=D(0)\in p^2\Zp$, we have
\[
 c^h S_h(-p)\equiv\sigma u_h\pmod{p^2}.
\]
If $\nu=-1$, reduction modulo $p$ gives $p\mid u_h$, and \eqref{eq:dga} gives $p\mid u[1]$ and $p^2\mid u[2]$. If $\nu=1$, then $c^h=\sigma C^{1/2}$ with the square root congruent to $1\bmod p$. As $pn_1\equiv-p/2\bmod p^2$, Taylor expansion gives
\[
 S_h(pn_1)\equiv\frac{S_h(0)+S_h(-p)}2
 \equiv\frac{1+C^{-1/2}}2\,u_h
 \equiv\frac{5-C}{4}u_h\pmod{p^2}.
\]
Apply \eqref{eq:dga} with $n=n_1$ and $j=h$.
\end{proof}

\subsection{A finite calculation of the companion endpoint}

\begin{proposition}\label{prop:dbend}
For $p\ge5$ let $v_0=0$, $v_1=1$ and extend $v$ by the recurrence for $W$ from index $1$. Put $U_0=1$ and $U_n=-2\sum_{j=1}^{n/2}\binom n{2j}U_{n-2j}$ for even $n>0$. Then
\[
 27v_{p-1}\equiv2\,\frac{W_p+3}{p^2}\pmod p,\qquad
 3v_{p-1}\equiv-2\eta U_{p-3}\pmod p .
\]
\end{proposition}

\begin{proof}
For this proof take $u=W$, $(a,b,c)=(-9,-3,27)$, and set
\[
 \delta_n=(u_{pn}-u_n)/p^2\bmod p,\qquad k=\delta_1,\qquad v=v_{p-1}\bmod p.
\]
The following stronger polynomial identity gives the first
coordinate simultaneously for all multipliers. Set
\[
 G=X^3+Y^3+Z^3-3XYZ,\qquad m=\lfloor p/3\rfloor,\qquad
 H_m^{(2)}=\sum_{j=1}^{m}j^{-2}.
\]
Let $\mathcal C_p$ delete monomials unless \emph{each} exponent
is divisible by $p$, then divide all retained exponents by $p$.
We shall prove
\[\tag{DG*}\label{eq:dbcartier22}
 \mathcal C_p(G^{pn})\equiv
 G^n-3p^2H_m^{(2)}n^2 XYZ\,G^{n-1}\pmod {p^3},\qquad n\ge1.
\]
The multinomial expansion gives
$[X^nY^nZ^n]G^n=W_n$ by the binomial formula in the proof of
\cite[Corollary~3.1]{SunD}. Hence the quotients defining $\delta_n$
are integral, and
\[
 \delta_n=kn^2u_{n-1},\qquad k=-3H_m^{(2)}\quad\text{in }\Fp .
 \tag{DGc}\label{eq:dgc}
\]
In particular this proves the relevant special case of
\cite[Theorem~1.1]{dbMZ} independently.

\smallskip\noindent\emph{Mixed monomials.}
Adjoin a primitive cube root of unity $\omega$ to $\Zp$. For
$i\in\mathbb Z/3\mathbb Z$ put
\[
 L_i=X+\omega^iY+\omega^{-i}Z,\qquad
 L_i^p=L_{pi}(X^p,Y^p,Z^p)+p B_i(X,Y,Z).
\]
Here $B_i$ is integral by the multinomial theorem. We have
$\prod_i L_i=G=\prod_i L_{pi}$. Expand
$\prod_i (L_i^p)^n$, viewing this as $n$ factors of each type.
The term without a $B_i$ gives $G^n$ after extraction. A single
$B_i$ contributes nothing, since each monomial in it has positive
exponents strictly below $p$ on at least two variables. Three
or more such factors contribute multiples of $p^3$.

For exactly two choices each output monomial of the pair before
extraction must have exponents $p,p,0$ in some order. Indeed the
degree is $2p$ and every exponent is strictly below $2p$. If both
choices have the same type $i$, the coefficient at $Y^p Z^p$ in
$B_i^2$ reduces to
$\sum_{j=1}^{p-1}(\binom pj/p)^2\equiv\sum_{j=1}^{p-1}j^{-2}=0$.
The same vanishing holds for the other two monomials by cyclic
permutation.

For distinct types $i+1,i-1$, the coefficient at $Y^p Z^p$ in
$B_{i+1}B_{i-1}$ reduces to
\[
 S=\sum_{j=1}^{p-1}\omega^{j+p}/j^2.
\]
Indeed the monomials $Y^jZ^{p-j}$ and $Y^{p-j}Z^j$ give phase
$\omega^{4j-2p}=\omega^{j+p}$ and
$\binom pj/p\equiv(-1)^{j-1}/j$. In this sum the classes of
exponents $1,2\bmod3$ interchange under $j\mapsto p-j$, and the
unweighted sum is zero. Thus $S$ is $3/2$ times the sum over
$j+p\equiv0\bmod3$. Writing $j=3r-p$ gives $m<r<p-m$, so
\[
 S=\frac16\sum_{r=m+1}^{p-1-m}r^{-2}=-H_m^{(2)}/3\pmod p.
\]
For fixed $i$ there are $n^2$ choices of the two factors. The
remaining pure factors after extraction are $G^{n-1}L_{pi}$.
Summing over $i$ and using $\sum_iL_{pi}=3X$ gives
$3n^2p^2S\,XYZG^{n-1}$ for the pair missing $X$. The two other
pairs give the same polynomial by cyclic symmetry of the full
expansion. This proves \eqref{eq:dbcartier22}.

\smallskip\noindent\emph{The determinant restriction.}
Resume the notation $H,D$ of Theorem~\ref{th:db46}. Define $V(x)$ by
$(M_p(x))_{22}=(M_{p-1}(x))_{12}=-cx^2 V(x)$.
After the first step the second column divided by $-cx^2$ is
$((x+1)^{-2},0)^{\mathsf t}$. The next $p-2$ regular steps
therefore give $V(0)=v_{p-1}$. We have
\[
 M_p(x)=\begin{pmatrix}
 D(x)/(x+p)^2&-cx^2 H(-p-x)/(x+p)^2\\
 H(x)&-cx^2 V(x)
 \end{pmatrix}.
\]
Its determinant is $c^p x^2/(x+p)^2$, hence
$H(x)H(-p-x)=C+D(x)V(x)$.
The even expansion around $-p/2$ used in \eqref{eq:dgb} is equivalently an integral expansion in $x(x+p)$, by translating $(x+p/2)^2$ by $p^2/4$. The coefficient of $x(x+p)$ is $a\bmod p^2$. Indeed it is the
$d$ of that proof modulo $p^2$, and substituting $n=1$ again
in the congruence for $d-a$ after $H(-p)^2\equiv1\bmod p^2$
gives the claim. Therefore for $l,d\in\Fp$ and $N=n(n+1)$,
\[
 D(pn)/p^2\equiv Q(n)+p^2(k+lN+dN^2)\pmod{p^3}.
\]
In particular the coefficient of $x^2$ in $H(-p+x)H(-p-x)$ is $av\bmod p$ by the determinant identity, since $D(x)\equiv ax^2+O(x^4)\bmod p$. With $e=(H(-p)^2-1)/p^2\bmod p$ we obtain
\[
 H(-p+pn)H(-p-pn)\equiv1+p^2(e+avn^2)\pmod{p^3}.
\]
The second column of $M_{p-1}$ now gives
\[
 u_{pn-1}\equiv H(p(n-1))u_{p(n-1)}
     -cp^2(n-1)^2v\sigma u_{n-2}\pmod{p^3},
\]
using \eqref{eq:dga} modulo $p$ on the preceding block. The second summand is zero at $n=1$. Inserting this in \eqref{eq:dgb}, using $H(-p-pn)\equiv\sigma\bmod p$, and eliminating $c(n-1)^2u_{n-2}=Q(n-1)u_{n-1}-n^2u_n$ gives
\begin{align*}
 (n+1)^2\delta_{n+1}-Q(n)\delta_n+cn^2\delta_{n-1}
 &=\big(k+lN+dN^2-cn^4v\big)u_n\\
 &\quad-cn^2\big(e+(an-b)v\big)u_{n-1}
 \qquad\text{in }\Fp .
\end{align*}

\smallskip\noindent\emph{Three evaluations.}
On substituting \eqref{eq:dgc} the left side above becomes
\[
 k\big((n+1)^4-n^4\big)u_n-2kan^3u_{n-1}.
\]
This follows by the recurrence at $n-1$, also for $n=1$ with
$\delta_0=0$. Put $J=cv-2k$. Since
$(n+1)^4-n^4=1+4N+2N^2-2n^4$, the resulting equation reads
\[
 \big((4k-l)N+(2k-d)N^2+Jn^4\big)u_n
       +n^2\big(c(e-bv)+anJ\big)u_{n-1}=0 .
\]
At $n=p-1$ we have $u_{p-1}=\sigma$, $cu_{p-2}=b\sigma$
in the field. Since $ab=c$, the terms in $J$ cancel, giving
$e=bv$. At $n=1$ and $n=p-2$ we have $N=2$. The corresponding
$u_n$ are nonzero and the ratios $u_{n-1}/u_n$ are $-1/3$ and
$-1/9$, respectively. The second ratio follows from
$u_{p-3}=9\sigma/c^2$ by reversal, or by the recurrence at
$p-2$. On division by $u_n$, the two coefficients of $J$ are
therefore $4$ and $8$. Subtraction gives $J=0$ for every $p\ge5$.
This proves the first identity in the proposition.

For completeness let $B_j(x)$ be given by the exponential
generating function $te^{xt}/(e^t-1)$ and define $E_j(x)$ similarly
using $2e^{xt}/(e^t+1)$. Put $d=p-2$ and $B=B_d(1/3)$.
All coefficients through degree $d$ for the Bernoulli polynomials
are $p$-integral by formal division. The difference and reflection
identities from the generating function give
\[
 H_m^{(2)}\equiv B_d(m+1)/d\equiv\eta B/2\pmod p,
\]
since $B_d(0)=0$ and $m+1$ reduces to $2/3$ or $1/3$.
The recurrence for $U$ gives
\[
 \sum_{j\ge0}U_{2j}\frac{t^{2j}}{(2j)!}
 =\frac{1}{e^t+e^{-t}-1}=\frac{e^t+e^{2t}}{1+e^{3t}} .
\]
Consequently $U_{p-3}=3^{p-3} E_{d-1}(1/3)$ by reflection.
Adding the Bernoulli generating functions at $1/6$ and $2/3$
gives $B_d(1/6)=(2^{1-d}+1)B\equiv5B\bmod p$. Subtraction gives
\[
 E_{d-1}(1/3)=\frac{2}{d}\big(B-2^dB_d(1/6)\big)
          \equiv3B/2\pmod p.
\]
Thus $U_{p-3}\equiv B/6$ and $k\equiv-9\eta U_{p-3}$, proving the
second identity.
\end{proof}

\begin{corollary}\label{cor:dbradial}
For every $p\ge5$ and every $n\ge1$, with $u=W$ and $C=27^{p-1}$,
\begin{align*}
 u_{pn}&\equiv u_n-9\eta p^2U_{p-3}n^2u_{n-1}\pmod{p^3},\\
 u_{pn-1}&\equiv\eta C^n u_{n-1}-\tfrac13 p^2U_{p-3}n^2u_n\pmod{p^3}.
\end{align*}
These formulas recover the small multipliers of \cite[Theorems~1.1 and 1.3]{dbMZ} and give the third digit at the shifted index $2p-1$. 
\end{corollary}

\begin{proof}
Keep the notation of Proposition~\ref{prop:dbend}.
Equation~\eqref{eq:dgc} gives the first assertion for every
$p\ge5$. The three evaluations above also give $e=bv$ throughout.

The polynomial $H(p(n-1))$ modulo $p^3$ has degree at most two in $n$ by Taylor expansion. The same is true of $C^n$ by the binomial theorem. Write
\[
 H(p(n-1))\equiv\sigma C^n+p^2 E(n)\pmod{p^3}.
\]
This is possible with $E\in\Fp[n]$ of degree at most two since $H(-p)\equiv\sigma$ and $H(0)\equiv\sigma C\bmod p^2$, the latter by the determinant at zero. Now $E(0)=\sigma e/2=\sigma b v/2$. Using $H(p(n-1))H(-pn)=C+D(p(n-1))V(p(n-1))$ gives
\[
 E(n)+E(1-n)=\sigma v Q(n-1)
 \qquad\text{in }\Fp[n].
\]
Hence $E(1)=E(0)$, so $E$ is symmetric about $1/2$ and $E(n)=\sigma v Q(n-1)/2$. Insert this and $\delta_{n-1}=k(n-1)^2u_{n-2}$ in the formula for $u_{pn-1}$ from the preceding proof. Since $2k=cv$, the coefficient of $p^2$ after subtraction of $\sigma C^n u_{n-1}$ is
\[
 \frac{\sigma v}{2}\big(Q(n-1)u_{n-1}-c(n-1)^2u_{n-2}\big)
 =\frac{\sigma v}{2}n^2u_n .
\]
Use $\sigma=\eta$ and $3v=-2\eta U_{p-3}$.
\end{proof}

For the connection with the ordinary clauses in \cite[Conjectures~4.17(i), 4.20(i) and 4.29]{SunD} let $Y_n=U_{p-3}W_n+3v_n$. The involution $(Az)_n=27^nz_{p-1-n}$ on $0\le n<p$ preserves the recurrence at $1\le n<p-1$ modulo $p$. By \cite[Corollary~3.1]{SunD}, $AW=\eta W$. In the independent coordinates $(z_{h-1},z_h)$ the involution has determinant $-1$ since $z_{h+1}=-27z_{h-1}-3z_h$ at the middle index. Consequently $Av=v_{p-1}W-\eta v$, the first coefficient coming from index zero. Proposition~\ref{prop:dbend} now gives $AY=-\eta Y$ for either parity of $h$.

Write $S(z)=\sum_{n=0}^h\binom{2n}nY_nz^n$ locally. Inverting the variable gives
\[
 (-12x)^h S(-1/(12x))=\kappa_p T_h(x),\qquad \kappa_p\ne0
 \quad\text{in }\Fp[x].
\]
Here $T_h(x)=\sum_{n=0}^h t_n' x^n$, with $(t_0',t_1')=(0,1)$ for even $h$ and $(1,1/12)$ for odd $h$. For $2\le n\le h$,
\[
 12n(n-1)(2n-1)t_n'
 =2(n-1)\bigl(12(n-1)^2+1\bigr)t_{n-1}'-(2n-3)^3t_{n-2}' .
\]
Indeed $Y_h=0$ for even $h$, while $Y_{h-1}=-Y_h/18$ for odd $h$ by the middle recurrence. Consecutive terms cannot both vanish since $Y_1+3Y_0=3$. The ratio $\binom{2k-2}{k-1}/\binom{2k}k=k/(2(2k-1))$ equals $1/8$ at $k=h$ in $\Fp$. Substitution of $(-12)^n\binom{2(h-n)}{h-n}Y_{h-n}$ into the recurrence gives the displayed relation, whose leading factor is a unit in the stated range.

By the comparison on the cubic cover in Section~\ref{sec:hesse20}, whose error term modulo $p^3$ is $-18\eta p^2z^pS(z)$ and whose proof does not use the present paragraph, the ordinary condition in 4.17(i) is equivalent to $T_h(9/4)=0$ for $p>7$ with $(\frac p7)=1$, now including odd $h$. In 4.20(i) the condition is $T_h(-9/2)=0$ for $p\equiv1\bmod4$. The weight $2+7z\,d/dz$ becomes $-(3+14x\,d/dx)/2$ after inversion. Thus at the split primes for $-7$ the conjunction of 4.17(i) and the base $-27$ row of 4.29 modulo $p^3$ requires and suffices for a zero of order at least two at $9/4$. Theorem~\ref{th:hesse20} supplies the two ordinary evaluations.
Theorem~\ref{th:Wweighted} gives the full fourth digit of the second
sum in 4.29, so in particular the required double zero follows.

\subsection{The analytic input}

We record the integral transfer proved in
Appendix~\ref{sec:dbtransfer22}. For $p\ge5$ let $X(n)=(u_n,u_{n-1})^{\mathsf t}$, $C^x=\exp(x\log C)$ and $J=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$. For each of the six rows the following assertion holds. There exists a matrix $T(x)$ over $\Zp\langle x\rangle$ satisfying
\begin{equation}\tag{T}\label{eq:dbtransfer22}
\begin{aligned}
 X(pn)&=T(n)X(n),& T(0)&=\operatorname{diag}(1,\sigma),\\
 T(x+1)L(x)&=M_p(px)T(x),&
 T(x)&=\sigma C^x JT(-x)J^{-1},\\
 \det T(x)&=\sigma C^x,&
 (1,0)T(x)&=(1,0)+p^2x^2R(x),
\end{aligned}
\end{equation}
where $R$ is integral and restricted. For D at $p\ge7$ the last correction lies in $p^3x^3\Zp\langle x\rangle^2$. For B its terms of degree at least three have coefficients in $p^3\Zp$. Indeed the proof gives the coefficient bound $\min_{j\ge i}(j-v_p(j!))$ in degree $i$ for the first row, with a loss of one at D for $p=5$, where the correction begins in degree three. Reflection gives integrality of the second row. To pass from the positive normalization to B and F here, put $D_0=\operatorname{diag}(1,-1)$. The column becomes $(-1)^nD_0X(n)$, the step becomes $-D_0L D_0$, and the transfer becomes $D_0TD_0$.

\subsection{Centering the transfer at the midpoint}

Put $t=x+1/2$, $y=px+h=pt-1/2$. Use
\[
 G(x)=\begin{pmatrix}1&0\\-Q(x)/2&cx^2\end{pmatrix},
 \qquad Z(n)=G(n)X(n),\qquad D_0=\operatorname{diag}(1,-1).
\]
Set
\[
 F(t)=G(y)M_h(px)T(x)G(x)^{-1},\qquad B(t)=C^{-t/2}F(t).
\]
Here $B$ denotes a matrix. We claim that
\[
 Z(pn+h)=F(n+1/2)Z(n),\quad
 B(-t)=\nu D_0 B(t)D_0,\quad \det B(t)=\nu p^2 .
 \tag{DB1}\label{eq:db1}
\]
Moreover the first column of $B$ is constant modulo $p$ and affine modulo $p^2$, and its second column belongs to $p^2\Zp\langle t\rangle^2$.

The second column of $M_h(px)$ and the entry $T_{12}$ each contain $p^2x^2$, cancelling $x^2$ in $G(x)^{-1}$ before setting $x=0$. All other denominators $px+j$, $1\le j\le h$, are units in the restricted power-series algebra. This proves the second-column bound and the vector identity, including $n=0$ by evaluating the identity $F(t)G(x)=G(y)M_h(px)T(x)$. Modulo $p^2$ the first column reduces to that of $C^{-t/2}G(y)M_h(px)$ because the additional terms from $G(x)^{-1}$ and $T$ remain divisible by $p^2$ after cancellation. Each factor here is constant modulo $p$ and affine modulo $p^2$, proving the first-column claim.

Direct multiplication gives
\[
 L(-1-z)J L(z)=cJ,\qquad G(-1-z)J L(z)=D_0G(z).
\]
By \eqref{eq:dbtransfer22}, $T(-1-x)J L(x)=\sigma C^{-1-x}J M_p(px)T(x)$. Multiply on the left by $M_h(-p-px)$ and use the first identity $h$ times to get
\[
 M_h(-p-px)J M_p(px)=c^h J L(y)M_h(px).
\]
Applying the second identity at both ends now gives $F(-t)=\sigma c^h C^{-1-x}D_0 F(t)D_0$. As $c^h C^{-1/2}=(\frac cp)$, the scalar is $\nu C^{-t}$. Finally $\det M_h(px)=c^h(px/y)^2$ and $\det G(x)=cx^2$ give the determinant in \eqref{eq:db1}.

If $\nu=1$, $B(0)$ is diagonal. Its upper left entry $\alpha=B_{11}(0)$ is a unit by \eqref{eq:db1} and divisibility of the second column. Since $B_{11}$ is even and affine modulo $p^2$, $B_{11}(t)-\alpha\in p^2t^2\Zp\langle t\rangle$. Also $B_{12}$ is odd and belongs to $p^2t\Zp\langle t\rangle$. Thus
\[
 u[j+1]\equiv C^{t_j/2}\alpha u[j]\pmod{p^{j+2}},\qquad
 u_h\equiv C^{1/4}\alpha\pmod{p^2}.
 \tag{DB2}\label{eq:db2}
\]
This implies Theorem~\ref{th:db46} on this branch, since $C^{t_1/2}\equiv1\bmod p^2$ and $4C^{-1/4}\equiv5-C\bmod p^2$. The earlier finite proof is independent of the transfer.

If $\nu=-1$, the diagonal entries are odd and the others even. Therefore
\[
 B(t)=\begin{pmatrix}ptA(t)&p^2b_0(t)\\d(t)&p^2tE(t)\end{pmatrix},
 \qquad b_0(0)d(0)=1,
 \tag{DB3}\label{eq:db3}
\]
where all four functions are integral and restricted.

\begin{theorem}\label{th:db44}
For $r\ge2$ and positive odd $m$ the congruence
\[
 u[r]\equiv p^2u[r-2]\pmod{p^{2r-1}}
 \tag{DB4}\label{eq:db4}
\]
holds in the following cases of \cite[Conjecture~4.4]{SunD}. For $a_n$ take $p\equiv5\bmod6$, for $f,S$ take $p\equiv5,7\bmod8$, for $W$ take $p\equiv3\bmod4$, and for $Q_n$ take $p\equiv13,17,19,23\bmod24$.
\end{theorem}

\begin{proof}[Proof for $p\ge5$]
These are the indicated rows with $\nu=-1$. Write $Z(n_j)=(u[j],w[j])^{\mathsf t}$. From \eqref{eq:db3} we get
\[
 v_p(u[j])\ge j,\qquad v_p(w[j])\ge\max(0,j-1).
\]
Indeed the initial vector is integral. At step $j$ the first coordinate has valuation at least $\min(1+2j,2+\max(0,j-1))\ge j+1$ and the second at least $j$. For the product of two steps we have
\[
 (1,0)\big(F(pt)F(t)-p^2 I\big)
 \in (p^3t\Zp\langle t\rangle,\ p^4t\Zp\langle t\rangle).
 \tag{DB5}\label{eq:db5}
\]
In fact $b_0(pt)d(t)-1\in pt\Zp\langle t\rangle$ by \eqref{eq:db3} and constancy of $d$ modulo $p$. The two upper left entries multiply to a member of $p^3t^2\Zp\langle t\rangle$. The scalar $C^{(p+1)t/2}$ is $1$ modulo $pt$ and both products in the upper right entry contain $p^4t$. Apply \eqref{eq:db5} at $j=r-2$, $t=t_j$, to the vector $Z(n_j)$. Both terms have valuation at least $2j+3=2r-1$.
\end{proof}

\begin{proof}[Proof for $W$ at $p=3$]
This case is independent of the transfer. Put $R(n)=(3n)!/(n!)^3$ and
\[
 V(n)=\sum_{i\ge0}\frac{(-27)^i(n^{\underline i})^3}{(3i+1)!},
 \qquad n^{\underline i}=\prod_{k=0}^{i-1}(n-k).
\]
The sum terminates for integral $n\ge0$. The identity in \cite[Corollary~3.1, proof]{SunD},
\[
 W_N=\sum_{k=0}^{\lfloor N/3\rfloor}\binom N{3k}R(k)(-3)^{N-3k},
\]
gives $W_{3n+1}=-3(3n+1)R(n)V(n)$ on setting $k=n-i$. We have $V(n)\in1+9\mathbb Z_3\langle n\rangle$ since $3i-v_3((3i+1)!)\ge2$ for $i\ge1$ and tends to infinity by the factorial valuation formula. Define
\[
 D(l)=\prod_{i=0}^{l-1}(1+3i)(2+3i),\qquad
 H(l)=D(3l)/D(l)^3=R(3l)/R(l).
\]
If $l'\equiv l\bmod3^k$ for $k\ge0$ then $H(l')\equiv H(l)\bmod3^{k+2}$. To see this, remove $2^l$ from $D(l)$, which cancels in $H$. Each remaining factor $1+9i(i+1)/2$ is $1\bmod9$. A product of $3^k$ consecutive factors is $1\bmod3^{k+1}$ by induction. On tripling the length, the three products agree modulo $3^{k+2}$ by translation through $3^k$, and cubing gains one digit. Applying this estimate to the numerator block of length $3^{k+1}$ and the cubed denominator block of length $3^k$ proves the assertion for one step, hence for all such pairs.

Therefore $H$ extends continuously. Using the definition of Morita's gamma function \cite{dbMorita}, $D(l)=(-1)^{3l+1}\Gamma_3(3l+1)$ for $l\ge0$, with the signs cancelling in $H$. Thus
\[
 H(-1/2)=\Gamma_3(-7/2)/\Gamma_3(-1/2)^3=-1/35 .
\]
Here $\Gamma_3(z+1)/\Gamma_3(z)$ equals $-z$ at units and $-1$ on $3\mathbb Z_3$. Also $\Gamma_3(1/2)^2=1$ by reflection. Indeed the product $\Gamma_3(z)\Gamma_3(1-z)$ changes sign on increasing $z$ by one except at $z\in3\mathbb Z_3$, and equals $-1$ at $z=1$. Hence it equals $1$ at integers congruent to $2\bmod3$ and at $1/2$ by continuity.

For $n=3l+1$, cancellation gives
\[
 \frac{W_{3n+1}}{-3W_n}
 =-\frac{(9l+1)(9l+2)(9l+4)}{(3l+1)^3}\,H(l)\,
       \frac{V(3l+1)}{V(l)} .
\]
The right side equals $1$ at $l=-1/2$. Each factor preserves congruences in $l$ with a gain of two digits, including $(3l+1)^3=1+9l+27l^2+27l^3$. Taking $l=n_{r-2}$ gives $W_{n_r}/(-3W_{n_{r-1}})\equiv1\bmod3^r$ for $r\ge2$. As $3\mid W_{n_1}$, induction gives $v_3(W_{n_j})\ge j$ and
\[
 W_{n_r}\equiv-3W_{n_{r-1}}\pmod{3^{2r}}\qquad(r\ge2).
\]
Two applications give \eqref{eq:db4} for $r\ge3$. For $r=2$, note that $R(d)\equiv W_d\bmod3$ for every $d\ge0$. If $d=3a$, use $R(3a)=H(a)R(a)$ and the last term in $W_{3a}$. If $3\nmid d$, both vanish modulo $3$, the former by the units digit in the sum $d+d+d$. Thus $W_{3d+1}\equiv-3W_d\bmod9$, as required for the initial step.
\end{proof}

\subsection{The two clauses for the Ap\'ery numbers of order two}

\begin{theorem}\label{th:db43}
Let $p=4l+3$, $h=2l+1$ and $K=\binom{2l}{l}$. Then
\[
 3K^2 A'_h\equiv p^2\pmod{p^3},\qquad
 A'_{n_r}\equiv p^2 A'_{n_{r-2}}\pmod{p^{2r}}\quad(r\ge2).
 \tag{DB6}\label{eq:db6}
\]
The first assertion holds for all such primes. The second holds for $p>3$. The second assertion of \cite[Conjecture~4.3]{SunD} fails as printed. For $p=3$, $m=1$, $r=2$ one has $A'_4=1251\equiv36\not\equiv9\bmod81$ since $A'_4=1251$ is the fourth Ap\'ery number of this family.
\end{theorem}

\begin{proof}
At $p=3$ the first assertion is immediate. For $p>3$ take $H_j^{(e)}=\sum_{i=1}^j i^{-e}$ and $H_j=H_j^{(1)}$. Put
\[
 b_k=(-1)^k\binom hk^3,\quad d_k=H_{h-k}-H_h,\quad
 e_k=H_h^{(2)}-H_{h-k}^{(2)},\quad
 (L_1,M,N)=\sum_{k=0}^h b_k(d_k,d_k^2,e_k).
\]
For upper parameters $-h+z_i$ and both lower parameters $1$, the Taylor polynomial of total degree two in the $\,{}_3F_2(1)$ sum truncated at $h$ is
\[
 L_1\sum_i z_i+\tfrac12 M\Big(\sum_i z_i\Big)^2-\tfrac12 N\sum_i z_i^2 .
\]
This follows by expanding the rising factorials. The constant vanishes on reversing $k\mapsto h-k$ since $h$ is odd. The coefficients are integral at $p$.

Watson's summation \cite[\S1, Watson's theorem]{dbMK} gives identically for $v$ near zero
\[
 {}_3F_2\left(\begin{matrix}-h,h+1+v,1/2\\1+v/2,1\end{matrix};1\right)=0
\]
because the gamma quotient contains $1/\Gamma((1-h)/2)=0$. At $v=0$ the shifts are $0,p,p/2$. Hence
\[
 0\equiv 3pL_1/2+p^2(9M-5N)/8\pmod{p^3}.
\]
In particular $p\mid L_1$. The second derivative at $v=0$, reduced modulo $p$, gives
\[
 0\equiv\sum_k b_k\big((d_k-H_k/2)^2-e_k+H_k^{(2)}/4\big)
 \equiv3(M-N)/4\pmod p .
\]
Indeed $\sum b_kH_k=-L_1$, $\sum b_kH_kH_{h-k}=0$ and $\sum b_kH_k^{(2)}=N$ by reversal. Expanding $M$ and using $p\mid L_1$ gives $\sum b_kH_k^2\equiv-M\bmod p$.

Now apply Whipple's summation \cite[\S1, Whipple's theorem]{dbMK},
\[
 {}_3F_2\left(\begin{matrix}-h,h+1,1/2\\1-z,1+z\end{matrix};1\right)
 =
 \frac{\pi\Gamma(1-z)\Gamma(1+z)}
 {\prod_{\pm}\Gamma(-l\pm z/2)\Gamma(l+3/2\pm z/2)} .
\]
The coefficient of $z^2$ on the left is congruent to $N$ modulo $p$ since the inverse lower factorials contribute $H_k^{(2)}$ times their constant term. On the right it equals
\[
 -\pi(l!)^2/(4\Gamma(l+3/2)^2)
 =-16^l/(h^2 K^2)\equiv-1/K^2\pmod p,
\]
using $4l=p-3$ and $h\equiv-1/2\bmod p$. All gamma identities here are complex summations of terminating series. Only their rational Taylor coefficients are reduced modulo $p$. The shifts for $A'_h$ are $0,0,p$, so
\[
 A'_h\equiv pL_1+\tfrac12p^2(M-N)
 \equiv-p^2(3M+N)/12\equiv p^2/(3K^2)\pmod{p^3}.
\]

For the second clause $C=1$ and $p\ge7$. By \eqref{eq:db3} and the affine first column modulo $p^2$, $d(t)$ is constant modulo $p^2$ and $B_{11}$ is linear without a constant term to that precision. At $t=1/2$ its value is $A'_h\bmod p^2$ because $Z(0)=(1,-3/2)^{\mathsf t}$ and the second column vanishes modulo $p^2$. By the first clause, $B_{11}(t)\in p^2t\Zp\langle t\rangle$. Moreover, the second column of $B$ is constant modulo $p^3$. Indeed $T_{12}$ starts in $p^3x^3\Zp\langle x\rangle$, $T_{22}\equiv\sigma\bmod p^3$ by reflection, and the second column of $M_h(px)$ divided by $p^2x^2$ is constant modulo $p$. Therefore $b_0(t)$ is constant modulo $p$ and $B_{22}(t)$ is divisible by $p^3t$. In \eqref{eq:db5} we gain one digit in both entries. The first uses $b_0(pt)d(t)-1\in p^2t\Zp\langle t\rangle$, and the second is a multiple of $p^5t$. Applying this strengthened estimate to $Z(n_{r-2})$ gives the second congruence of \eqref{eq:db6}.
\end{proof}

\subsection{Split primes and the three-term law}

\begin{theorem}\label{th:db45}
For each row of the following table, $m$ positive and odd and $r\ge2$, we have
\[
 u[r]-a_p u[r-1]+p^2u[r-2]\equiv0\pmod{p^r}.
 \tag{DB7}\label{eq:db7}
\]
The first four rows are \cite[Conjecture~4.5]{SunD}. The last is included for use in Conjecture~4.7. These rows are independent of the transfer.
\[
\begin{array}{c|l|l|l}
u&\text{primes}&\text{representation}&a_p\\\hline
 S&p\equiv1,3\bmod8 &p=x^2+2y^2&4x^2-2p\\
 W&p\equiv1\bmod4 &p=x^2+4y^2&4x^2-2p\\
 Q_n&p\equiv1,7\bmod24&p=x^2+6y^2&(-1)^h(4x^2-2p)\\
 Q_n&p\equiv5,11\bmod24&p=2x^2+3y^2&(-1)^{h+1}(8x^2-2p)\\
 a_n&p\equiv1\bmod3 &p=x^2+3y^2&4x^2-2p
\end{array}
\]
\end{theorem}

\begin{proof}[Proof for $S$, $a_n$ and $Q_n$]
For $S,a_n$ use \cite[Theorem~2.3 and \S2.2, cases E and C]{dbOS}. With the quadratic parameter used there, the odd-index coefficients are $u_{(j-1)/2}$ and the even ones vanish. The weight-three forms on the right of the differential identity are $f_E(\tau)+2f_E(2\tau)$ and $f_C(\tau)$, respectively, with the eta products of \cite[Table~2]{dbOS}. For E the level is $8$ and the additional dilation is $2$, so $p=3$ is included. The characters are $(\frac{-2}p)$ and $(\frac{-3}p)$, respectively, both $+1$ in the table. For the prime coefficients see \cite[eqs.~(4.2)--(4.3)]{SunD}. The same argument at $m=r=1$ gives $u_h\equiv a_p\bmod p$.

For $Q_n$ use \cite[Propositions~1 and 2]{dbKaz}. Kazalicki's differential is $\sum_{n\ge0}(-1)^n F(n)s^{2n}ds$, where $F(n)=(-1)^nQ_n$. In the variable $q^{1/2}$ the substitution has leading coefficient $1$ and denominators powers of $2$. Proposition~2 gives a three-term relation modulo $p^{2r}$ with coefficients $(\frac{-1}p)\gamma(p)$ and $(\frac{-6}p)p^2$. Applying the converse of Proposition~1 modulo $p^r$ gives \eqref{eq:db7} with $a_p=(-1)^h\gamma(p)$ and also $Q_h\equiv a_p\bmod p$.

For clarity, the CM newform here has level $24$, $\gamma(2)=-2$, and $\gamma(7)=-10$ by \cite[Theorem~1 and Remark~1, author's version]{dbKaz}. The latter remark expressly excludes $5,11\bmod24$ from its evaluation. We compute those coefficients as follows. By \cite[Theorems~1.1 and 1.4]{dbSch}, the CM field has absolute discriminant dividing $24$. The fields of discriminant $-4$ and $-8$ have $7$ inert, and the one of discriminant $-3$ has $2$ inert, contradicting the nonzero coefficients. Hence $K=\mathbb Q(\sqrt{-6})$, and the conductor has norm $1$. Its Hecke character of type two sends $(z)$ to $z^2$ up to conjugation and the ramified ideal $\mathfrak b$ above $2$ to $-2$. The Minkowski bound $(2/\pi)\sqrt{24}<4$ and $(\sqrt{-6})=\mathfrak b\mathfrak p_3$ show that $\mathfrak b$ generates the class group, of order two since no element has norm $2$.

If $p=x^2+6y^2$, summing the conjugate squares gives $\gamma(p)=4x^2-2p$. If $p=2x^2+3y^2$, the prime ideal of norm $p$ times $\mathfrak b$ is generated by $2x+y\sqrt{-6}$ or its conjugate. Summing the two squares and dividing by $-2$ gives $\gamma(p)=-(8x^2-2p)$. These are the two claimed signs.
\end{proof}

\subsection{A unit root for row B}

Assume $p=x^2+4y^2\equiv1\bmod4$. Then $W_h\equiv4x^2\bmod p$ by \cite[Theorem~2.1 and Tables~1--2, row B]{dbOS} and \cite[eq.~(4.1)]{SunD}, since $h$ is even and the normalization of row B there is $(-1)^nW_n$. Put $h_j=(p^j-1)/2$ and
\[
 \Lambda(X,Y)=\frac{X^3+Y^3+1}{XY}-3,\quad
 W_n=\operatorname{CT}\Lambda^n,\quad
 \Delta=\operatorname{conv}\{(2,-1),(-1,2),(-1,-1)\}.
\]
Here $\operatorname{CT}$ denotes the constant term. The three nonconstant monomials must occur with equal multiplicities, giving the binomial expression for $W_n$. The only lattice point of $\Delta/2$ is zero since $i,j\ge-1/2$ and $i+j\le1/2$ there.

\begin{lemma}\label{lem:dbghost}
There is a unit $\alpha\in\Zp^\times$ independent of $m$ such that for all $j\ge1$
\[
 W_{n_j}\equiv\alpha W_{n_{j-1}}\pmod{p^j}.
\]
\end{lemma}

\begin{proof}
We adapt the ghost terms of \cite[\S2, Proposition~1]{gnMV}, keeping the last exponent arbitrary. Abbreviate $(X,Y)$ by $\mathbf X$. For an integral Laurent polynomial $B$ write
\[
 R_0(B)=B,\qquad R_d(B)=B(\mathbf X)^{p^d}
                 -B(\mathbf X^p)^{p^{d-1}}\quad(d\ge1).
\]
The coefficients of $R_d$ are multiples of $p^d$ by Frobenius modulo $p$ and successive $p$th powers. We have
\[
 B(\mathbf X)^{p^i}=\sum_{d=0}^i R_d(B)(\mathbf X^{p^{i-d}}).
\]
Write $M=(m-1)/2$. In the product for $\Lambda^{n_j}$ use the list $a_0,\ldots,a_j$ with $a_i=h$ for $i<j$ and $a_j=M$. The $i$th factor is $B^{p^i}$ with $B=\Lambda^{a_i}$. Each summand of the expanded product selects one $d_i$ and covers the interval of positions $[i-d_i,i]$.

Cut at every boundary crossed by no selected interval. At a cut after $k$ positions all exponents on the right are divisible by $p^k$, and the support on the left is contained in $h_k\Delta$. Its intersection with $p^k\mathbb Z^2$ is $\{0\}$. Consequently the constant term factors at the cut. After dividing the right-hand exponents by $p^k$, the same reasoning applies at every subsequent cut. This also explains why no upper bound on $M$ is needed. It occurs only in the final block.

Call a block connected if every interior boundary is crossed. Let $I_k$ be the sum of the connected constant terms on a list of $k$ copies of $h$, and let $J_j(M)$ be the corresponding sum on $j$ copies of $h$ followed by $M$. A connected block of length $k$ requires $\sum d_i\ge k-1$. Thus
\[
 I_1=W_h,\qquad I_k\in p^{k-1}\Zp,\qquad J_j(M)\in p^j\Zp.
\]
The choices on disjoint blocks are independent. Separating the first block gives in $\Zp[[t]]$
\[
 P(t)\sum_{j\ge0}W_{n_j}t^j=\sum_{j\ge0}J_j(M)t^j,\qquad
 P(t)=1-\sum_{k\ge1} I_k t^k .
\]
This restricted series reduces to $1-W_ht\bmod p$, so Hensel's lemma gives a simple root $\alpha^{-1}\in\Zp^\times$. Write $P(t)=(1-\alpha t)E(t)$. Then $E(0)=1$ and
\[
 [t^j]E(t)=\sum_{k>j}I_k\alpha^{j-k}\in p^j\Zp.
\]
The coefficients of $1/E$ obey the same divisibility by the recursion for reciprocals. Multiplying the right side by $1/E$ now gives the required congruence. For $m=1$ all $W_{h_j}$ are units by induction.
\end{proof}

\subsection{The Frobenius trace of the double plane}

Let $\mathcal X$ be the minimal resolution of the double plane
\[
 z^2=UVW(U^3+V^3+W^3-3UVW),
\]
where $W$ in this equation is a homogeneous coordinate. In characteristic $p>3$, the branch divisor consists geometrically of six lines in two triangles. Their nine mutual intersections are the base points of the Hesse pencil. The three vertices of each triangle are off the opposite triangle, as is seen by factoring
\[
 U^3+V^3+W^3-3UVW
 =(U+V+W)(U+\omega V+\omega^2W)(U+\omega^2 V+\omega W)
\]
for a primitive cube root $\omega$. Thus there are fifteen ordinary double points and no triple points. This gives a K3 surface. Indeed the sextic double cover has trivial canonical sheaf by adjunction and vanishing $H^1(\mathcal O)$ by the decomposition $\mathcal O\oplus\mathcal O(-3)$ of its direct image. The rational double points of type $A_1$ preserve these properties on resolution, as in the double-plane construction in \cite[Chap.~1]{dbHuy}.

On the torus, $(z/(UVW))^2=3(\lambda-1)$ with $\lambda=(U^3+V^3+W^3)/(3UVW)$. The same minimal surface is obtained from the Hesse pencil by a quadratic base change ramified at $1,\infty$. Blowing up the nine base points gives sections. The four singular fibers of the pencil are triangles of type $I_3$ at $\lambda^3=1$ and $\infty$ by factorization and the vanishing of the partial derivatives, as in \cite{dbAD}. At a ramified node the local equation $ab=t$ becomes $ab=s^2$, inserting one component on resolution. Hence the new fibers are two of type $I_6$ and four of type $I_3$. The section and a fiber have intersection determinant $-1$. The components disjoint from the section have negative root lattice $A_5^2\oplus A_2^4$, orthogonal to the first two classes. This exhibits twenty independent classes with determinant $-6^2 3^4$.

For $q=p^j$ write $\chi_q$ for the quadratic character extended by zero. A rational node is replaced by a smooth conic having $q+1$ points and therefore contributes $q$ additional points. On the coordinate lines the branch character is zero, and off them it equals $\chi_q(\Lambda)$ since $(UVW)^2$ is a square. Counting the cover yields
\[
 \#\mathcal X(\mathbb F_q)\equiv1+
 \sum_{x,y\in\mathbb F_q^\times}\chi_q(\Lambda(x,y))\pmod q .
 \tag{DB8}\label{eq:db8}
\]
For $j=1$, Euler's criterion and summation over the torus give $W_h$ modulo $p$ for the character sum, because $h\Delta\cap (p-1)\mathbb Z^2=\{0\}$.

Use geometric Frobenius on $H^2_{\mathrm{\acute et}}(\mathcal X_{\overline{\mathbb F}_p},\mathbb Q_\ell)$ for $\ell\ne p$, of dimension $22$ \cite[Chaps.~1 and 17]{dbHuy}. The span of the twenty divisor classes is stable. Choose the section from the rational point $[1:-1:0]$. Frobenius permutes the fiber components and acts on the divisor space by $p$ times a finite-order action. Its trace there is in $p\mathbb Z$. On the orthogonal complement the trace $a$ is integral by the trace formula and satisfies $a\equiv W_h\not\equiv0\bmod p$ by \eqref{eq:db8}. The pairing scales by $p^2$, so the determinant is $p^2$ or $-p^2$. The latter would force trace zero since the eigenvalues must be preserved as a pair under $\lambda\mapsto p^2/\lambda$. Thus the two roots $\lambda_1,\lambda_2$ of $X^2-aX+p^2$ have $p$-adic valuations $0,2$, respectively. No further independent algebraic classes can occur over finite extensions since their eigenvalues would have valuation one.

Pass to a field of cardinality $p^{2d}$ over which the twenty classes are defined. Their lattice has finite index in the N\'eron--Severi lattice, so the absolute discriminant remains a rational square. By Artin--Tate for K3 surfaces \cite[Chap.~18, Corollary~2.7 and Remark~2.8]{dbHuy}, the Brauer group has square order and the residual product after removal of the twenty algebraic factors is a rational square, since $p^{2d}$ is also square. This product is
\[
 (1-\lambda_1^{2d}/p^{2d})(1-\lambda_2^{2d}/p^{2d})
 =\frac{4p^2-a^2}{p^{2d}}
 \left(\frac{\lambda_1^d-\lambda_2^d}{\lambda_1-\lambda_2}\right)^2 .
\]
The quotient in parentheses is an integer by the recurrence of the two roots, and is nonzero by their distinct valuations. Hence $4p^2-a^2$ is an integer square. Both legs in this sum of squares are even by reduction modulo $4$. Unique factorization in $\mathbb Z[i]$ and $p\nmid a$ now force $a$ to be one of $\pm2(x^2-4y^2)$, $\pm8xy$, since the Gaussian integer of norm $p^2$ is a unit times $(x\pm2iy)^2$. Dividing the four candidates by $4x^2$ modulo $p$ gives the four distinct fourth roots of unity. The first digit already proved selects $a=4x^2-2p$.

\subsection{Identifying the constant-term root}

\begin{proof}[Completion of Theorem~\ref{th:db45} for $W$]
We show $\alpha=\lambda_1$ without assuming a comparison of periods. Fix $s\ge1$ and use the finite free module on monomials whose exponent vectors lie in $p^{s-1}\Delta/2$. Define
\[
 \mathcal T_s(f)=\mathcal C_p(\Lambda^{h p^{s-1}} f),
 \qquad
 \mathcal C_p\Big(\sum a_v\mathbf X^v\Big)=\sum a_{pv}\mathbf X^v .
\]
Convexity gives stability of this module. The rule $\mathcal C_p(g(\mathbf X^p)f)=g(\mathbf X)\mathcal C_p(f)$ gives
\[
 \mathcal T_s^j(f)=\mathcal C_{p^j}\left(
     f\prod_{i=0}^{j-1}\Lambda(\mathbf X^{p^i})^{h p^{s-1}}\right).
\]
For $s\ge2$, reducing modulo $p$ at $j=s-1$ makes the product equal to $\Lambda(\mathbf X^{p^{s-1}})^{h_{s-1}}$. Only exponent zero in the original module is divisible by $p^{s-1}$, so $\mathcal T_s^{s-1}(f)\equiv\Lambda^{h_{s-1}}\operatorname{CT}f\bmod p$. This image is a line on which $\mathcal T_s$ acts modulo $p$ by $W_h$ because $h_s=h+ph_{s-1}$ and $\mathcal C_p(\Lambda^h)=W_h$. For $s=1$ the matrix is already scalar. Thus the characteristic polynomial modulo $p$ has one simple unit root and only zero roots otherwise. Hensel factorization into coprime factors gives an integral projection $P_s$ onto the line of the lifted unit root $\beta_s$. The complementary operator is nilpotent modulo $p$, so
\[
 \mathcal T_s^j\equiv\beta_s^j P_s\pmod{p^s}
 \qquad\text{for all sufficiently large }j.
\]

For $j\ge s-1$, split off the first $s-1$ digits of $h_j$. Since $\Lambda(\mathbf X^{p^i})\equiv\Lambda(\mathbf X)^{p^i}\bmod p$, raising both sides to the power $h p^{s-1}$ gives equality modulo $p^s$. Consequently
\[
 W_{h_j}\equiv\operatorname{CT}\mathcal T_s^{j-s+1}(\Lambda^{h_{s-1}})
 \pmod{p^s}.
\]
These terms are units by Lemma~\ref{lem:dbghost}. Their successive ratios for large $j$ give $\beta_s\equiv\alpha\bmod p^s$.

The trace of $\mathcal T_s^j$ sums the coefficients of the product above at $(p^j-1)v$. Its support is contained in $(p^j-1)p^{s-1}\Delta/2$, so no such exponent is lost. Put $q=p^j$. Orthogonality of the $(q-1)$st roots of unity shows that $(q-1)^2\operatorname{tr}\mathcal T_s^j$ equals the sum of that product over all pairs of Teichm\"uller lifts of elements of $\mathbb F_q^\times$. At each pair the product is the norm of $\Lambda$ in the unramified extension of degree $j$, raised to $h p^{s-1}$. If this norm is a unit, its $h$th power reduces to the quadratic character by the finite-field norm formula. Raising to $p^{s-1}$ lifts this sign modulo $p^s$. A nonunit norm contributes zero to that precision since $hp^{s-1}\ge s$. For $j\ge s$ one has $(q-1)^2\equiv1\bmod p^s$. Equation~\eqref{eq:db8} and the trace formula now give
\[
 \operatorname{tr}\mathcal T_s^j\equiv
 \sum_{x,y\in\mathbb F_q^\times}\chi_q(\Lambda(x,y))
 \equiv\lambda_1^j\pmod{p^s},
\]
since all other eigenvalues in $H^2$ have valuation at least one. Taking the ratio of two consecutive sufficiently high traces yields $\beta_s\equiv\lambda_1\bmod p^s$. This holds for every $s$, proving $\alpha=\lambda_1$.

Finally, subtract $\lambda_2$ times the congruence of Lemma~\ref{lem:dbghost} at height $r-1$ from the one at height $r$. Since $v_p(\lambda_2)=2$, $\lambda_1\lambda_2=p^2$ and $\lambda_1+\lambda_2=4x^2-2p$, this is \eqref{eq:db7} for every odd multiplier.
\end{proof}

\begin{corollary}\label{cor:db47}
For each row $a_n,W,Q_n$ of Theorem~\ref{th:db45},
\[
 u_h\equiv\left(1+\frac{c^{p-1}-1}{4}\right)a_p\pmod{p^2}.
\]
These are the three clauses of \cite[Conjecture~4.7]{SunD}.
\end{corollary}

\begin{proof}
In each case $u_h\equiv a_p\not\equiv0\bmod p$ by the prime-index evaluations in the proof of Theorem~\ref{th:db45}. Taking $m=1$, $r=2$ gives $u[2]\equiv a_p u_h\bmod p^2$. Theorem~\ref{th:db46} and cancellation of $u_h$ now give the result by expanding $4/(5-C)$ to first order. For $a_n,W$ this is $(c^{p-1}+3)x^2-2p$. In the two $Q_n$ cases the sign in the table equals $(\frac3p)$ by reciprocity, yielding the same expression with $x^2$ or $2x^2$, respectively, after multiplication by this sign.
\end{proof}

\section{Six cubic moment problems and a fourth digit}\label{sec:momentos}

\subsection{The sums and their boundary terms}

For $b$ in the table put $g_k=\binom{2k}k^2\binom{3k}k$, $s_k=g_k/b^k$,
$z=108/b$, $R=z/(1-z)$ and
\[
 S_j=\sum_{0\le k<p}k^js_k,\qquad T=\sum_{0\le k<p}\frac{s_k}{k+1}.
\]
Write $e=(-1/p)$, $c=(p/3)$ and $d_5=(p/5)$, using Legendre symbols.
\begin{center}\small
\begin{tabular}{@{}rrrrrll@{}}
\toprule
Sun& $b$ & $D$ & $\ell$ & $n$ & Primes & Split forms\\
\midrule
2.14&1458&$-48$&$-1/15$&12&$p>5$& $p=x^2+3y^2$\\
2.18&8&$-8$&$-3/20$&2&$p$ odd, $p\ne5$& $p=x^2+2y^2$\\
2.25&64&$-11$&$-3/22$&3&$p\ne2,3,11$& $4p=x^2+11y^2$\\
2.32&$-27$&$-15$&$-2/15$&4&$p>5$& $p=ax^2+(15/a)y^2$\\
2.35&$-8640$&$-75$&$-1/18$&19&$p>5$& $4p=ax^2+(75/a)y^2$\\
2.36&$-1728$&$-51$&$-7/102$&13&$p\ne2,3,17$& $4p=ax^2+(51/a)y^2$\\
\bottomrule
\end{tabular}
\end{center}
In the last three rows take $a=1$ or $3$ according to the represented class.
The columns $\ell$ and $n$ describe an eigenline and an endomorphism degree.

\begin{theorem}\label{thm:moments}
Subject to the transfer results in \cite{PaperI,PaperII}, the two moments
$S_2,S_3$ satisfy the congruences of \cite[Conjectures 2.14, 2.18, 2.25,
2.32, 2.35 and 2.36]{Sun21} for the primes in the table. Their explicit
values appear in \S\ref{mo:values}. The affine congruence \eqref{tag:M6} of
\cite[Conjecture 2.14]{Sun21} holds for every $p>3$, including $5$.
\end{theorem}

We first treat $p>7$ within each row. The ratio
$(k+1)^3s_{k+1}=z(k+1/2)(k^2+k+2/9)s_k$ gives
\[
 S_2\equiv R(2S_0/9+S_1/2-T/9)\pmod {p^2},\qquad
 S_3\equiv R(S_0/9+13S_1/18+3S_2/2)\pmod {p^3}.                 \tag{M1}\label{tag:M1}
\]
Indeed, sum the differences of $k^ms_k$ for $m=2,3$ through $k=p-2$.
In the quadratic case use
$(k+1/2)(k^2+k+2/9)/(k+1)=k^2+k/2+2/9-1/(9(k+1))$.
Legendre's factorial formula gives $s_{p-1}\in p^3\mathbb Z_p$ for $p>3$.
Hence the first congruence holds even modulo $p^3$ with $T$ cut at $p-2$.
The omitted summand of $T$ has valuation at least two.

\subsection{Endomorphisms on all six fibres}

Set $t=(1-\sqrt{1-z})/2$. On translating $x=X+1/12$ the curve
$Y^2=X^3+(X+t/27)^2/4$ has the short equation
\[
 P=t/54-1/48,\qquad Q=t^2/2916-t/648+1/864,\qquad Y^2=x^3+Px+Q.
\]
For $\eta=dx/Y$ and $\theta=z\,d/dz$ the reduction of differentials
in \cite[\S\S6.2 and 8.1]{PaperI} gives
\[
 \nabla_\theta\eta=(u+vx)\eta,\qquad
 u=\frac{3-4t}{12(2t-1)},\qquad v=\frac{-3}{2t-1}.
\]
Use $\alpha=2\sqrt{-3}$ for $D=-48$, $\alpha=\sqrt{-2}$ for $D=-8$
and $\alpha=(1+\sqrt D)/2$ otherwise. In each case $n=\alpha\bar\alpha$.
We construct an endomorphism with eigenvalues $\alpha,\bar\alpha$ on
$\eta$ and $\nu=\nabla_\theta\eta-\ell\eta$, respectively.

Let $X=N/B=x+O(x^{-1})$ with $N,B$ coprime and monic of degrees
$n,n-1$. The certificate is the polynomial identity
\[
 (x^3+Px+Q)(N'B-NB')^2
 = B(N^3+\alpha^4PNB^2+\alpha^6QB^3).                         \tag{M2}\label{tag:M2}
\]
It gives the map $(x,Y)\mapsto(X/\alpha^2,X'Y/\alpha^3)$, which extends
to the smooth projective curve and fixes the origin. Its degree is $n$
by the degree of the map on abscissas. Before rescaling, this is the
normalized quotient of its kernel. Indeed the residual isomorphism of short
models has differential one and is therefore the identity.
If $\rho=-[x^{n-2}]B$, the roots of $B$ count the abscissas of the nonidentity
kernel points, twice for an opposite pair and once for a point of order two.
V\'elu's sum over translates \cite{moVelu} and the trivial action of translations
on cohomology give $[X\eta]=[(nx-\rho)\eta]$.
In particular the pullback of $x\eta$ has class
$(\bar\alpha x-\rho/\alpha)\eta$. The second eigenline is specified by
\[
                  \ell=u-\frac{v\rho}{\alpha^2-n}.
\]

Here are exact instructions for reproducing the certificates
(\texttt{momentos/new.py}). In $\mathbb Q(t,\alpha)$ set $H(q)=qX(1/q)$,
$H(0)=1$, $H'(0)=0$ and impose
\[
 (1+Pq^2+Qq^3)(H-qH')^2=H^3+\alpha^4Pq^2H+\alpha^6Qq^3 .
\]
In degree $j$ the new coefficient on moving the right side to the left
has multiplier $-(2j+1)$. Compute through degree $2n-1$. For $h_j=[q^j]H$
solve $\sum_{i=1}^{n-1}b_i h_{j-i}=-h_j$ for $n<j<2n$.
Reverse $1+\sum b_iq^i$ and its product with $H$ truncated through degree
$n$ to obtain $B,N$. The final checks are coprimality and \eqref{tag:M2} in the
polynomial ring. Substitution gives exactly the six displayed values of
$\ell$. In the first row one obtains $\rho=2/3+4\sqrt3/9$ and
$x^3+Px+Q\nmid B$. The latter check will distinguish the order of
conductor four from its overorders.

\subsection{The first column and the sign of Frobenius}

All six values of $z(1-z)$ are units in the indicated ranges for $p>7$.
The defining fields are unramified locally, and the curve has good reduction
by \cite[\S6.2]{PaperI}. The endomorphism extends over the valuation ring
by the N\'eron mapping property for good reduction
\cite[Chap.~IV]{moSilverAdv}. We use its cohomological
eigenspaces after inverting $p$, so a prime degree $n=p$ causes no exclusion.

Use the row convention and the closed matrix $F=F_{\rm cl}(w)$ of
\cite[Lemmas 6.1, 6.4 and 8.1]{PaperI}, with $w=1/b$ and cyclic basis
$e_j=\nabla_\theta^j(\eta^2)$, $0\le j\le2$. By the projective comparison
and the single-step construction in the proof of Lemma~8.1 there, right
multiplication by $F$ agrees up to a common scalar with the inverse of
the symmetric square of the crystalline map
$\Phi:H^1(E^\sigma)\to H^1(E)$, where $\sigma$ is arithmetic Frobenius.
We also need
\[
                   S_j\equiv [e_jF]_0\pmod{p^3}\qquad(0\le j\le2).       \tag{M3}\label{tag:M3}
\]
Before transporting from $w^p$ to $w$, the transfer of $x^j$ has row
\[
 (S_j+O(p^3),O(p),O(p^2)).
\]
This follows from
\cite[Corollary 2.5 and the proof of Lemma 6.1]{PaperI}, since every
coefficient from degree three on is divisible by $p^3$ and reduction to
the quotient has norm at most one. The companion matrix $C$ starts with
the rows $(0,1,0),(0,0,1)$. In column zero the linear term of logarithmic
Taylor transport sees only coordinate two. The quadratic term sees only the
last two coordinates since $C_{00}=(C^2)_{00}=(\theta C)_{00}=0$.
The logarithmic increment belongs to $p\mathbb Z_p$, and terms of order
$m\ge3$ have valuation at least $m-v_p(m!)\ge3$. This proves \eqref{tag:M3}.
It also gives $[e_0F]_2\in p^2\mathbb Z_p$, since $C_{02}=0$.

Write $H=\eta^2$, $L=\eta\nu$, $J=\nu^2$. By the Picard--Fuchs equation
in \cite[\S6.2]{PaperI},
\[
 e_0=H,\quad e_1=2\ell H+2L,\quad e_2=A H+B L+2J,\qquad
 A=2\ell^2+R\ell+R/9,\quad B=4\ell+R.
\]
These rational change-of-basis coefficients are the same on both sheets.
By crystalline functoriality the two lines are preserved when $(D/p)=1$
and interchanged when $(D/p)=-1$, since the eigenvalue on the conjugate
differential is $\sigma(\alpha)$. Thus $LF=\gamma L$. As
$L=(-\ell,1/2,0)$, the last assertion of \cite[Lemma 6.1]{PaperI} gives
$\gamma=\pm p$ without a restriction on the Hasse invariant.

Put $\delta=((1-z)/p)$. To settle the sign, before closing the parameter
the determinant divided by $p^3$ is
\[
 (1-108w)^{3(p-1)/2}
 \left(\frac{1-108w^p}{(1-108w)^p}\right)^{3/2}.
\]
Indeed its square is prescribed by \cite[(6.3)]{PaperI}.
The quotient inside the parentheses is $1$ modulo $p$ in the completed
localization inverting $1-108w$. Its binomial power is uniquely fixed by
its value one at zero, where the determinant is $p^3$. Equality can be
tested by expansion at zero, injective modulo $p$ and hence in the
completion. At the Teichm\"uller representative the square is one and the
reduction is $\delta$. Transport conjugates the closed matrix to the matrix
at that representative \cite[proof of Lemma 8.1, Step 4]{PaperI}.
Consequently $\det F=\delta p^3$. For a diagonal or antidiagonal map on
the two lines the determinant on the scaled inverse symmetric square is
$\gamma^3$ or $-\gamma^3$, respectively. By \eqref{tag:M3},
\[
               \gamma=\delta(D/p)p,\qquad S_1\equiv2\ell(S_0-\gamma)\pmod{p^3}.   \tag{M4}\label{tag:M4}
\]
In the inert case $HF$ is a multiple of $J$. Since $[J]_2=1/2$, the
divisibility of $[e_0F]_2$ implies $S_0\equiv0\pmod{p^2}$.

\subsection{Norms at split primes}

Suppose $(D/p)=1$. For $\delta=1$ identify $E^\sigma=E$ and put $a=1$.
For $\delta=-1$ take $a=3$ and use a degree-three isogeny back to $E$.
On the source sheet the points of abscissa $r=1/12$ have order three,
as follows from $3r^4+6Pr^2+12Qr-P^2=0$. The quotient has coefficients
\cite{moVelu}
\[
 \widehat P=P-10(3r^2+P),\qquad \widehat Q=Q-14(5r^3+3Pr+2Q).
\]
With $s=-1/3$ one checks $P(1-t)=s^2\widehat P$,
$Q(1-t)=s^3\widehat Q$. Choose $\sqrt s$ in an unramified extension.
The two pullback scalars on $\eta,\nu$ agree. Indeed V\'elu's expression
is $3x-2r$ in cohomology, and
$3s\,v(1-t)=v(t)$, $u(1-t)-2rs\,v(1-t)=u(t)$.

Compose relative Frobenius on the special fibre with the indicated map back,
obtaining an endomorphism $\pi$ of degree $ap$. To see exactly which
order contains it, first observe that the return isogeny intertwines the
two actions of $\alpha$. Their actions on the two eigenspaces agree because
$\sigma(\alpha)=\alpha$, and homomorphisms in characteristic zero are
detected by differentials. Relative Frobenius intertwines the reductions
by naturality. Hence $\pi$ commutes with $\alpha$. In the geometric
endomorphism algebra the centralizer of this quadratic field is itself,
by the classification in \cite[Chap.~V, Theorem 3.1]{moSilver} and the
centralizer dimension in a quaternion algebra. Thus $\pi\in\mathbb Q(\sqrt D)$
and its degree is its norm.

In characteristic zero $\mathbb Z[\alpha]$ is maximal except in the
rows $D=-75,-48$. In the former the conductor is five and $j\ne0$,
excluding the maximal order of $\mathbb Q(\sqrt{-3})$. In the latter every
proper overorder contains $\sqrt{-3}$, which would force the kernel of
$2\sqrt{-3}$ to contain all of $E[2]$, contrary to the remainder check
after \eqref{tag:M2}. The intersection of the reduced endomorphism ring with the
quadratic field cannot grow. Otherwise take $\beta$ in the larger order
with $m\beta$ in the original one, where $m$ divides the conductor and
$p\nmid m$. The lift of $m\beta$ annihilates $E[m]$ by injectivity of
reduction on prime-to-$p$ torsion \cite[Chap.~VII, Proposition 3.1]{moSilver}.
It factors through multiplication by $m$, lifting $\beta$, a contradiction.

Choose the embedding so that $\pi$ is a unit. The crystalline eigenvalues
of the composite are $\pi,\bar\pi$ with product $ap$.
Indeed the characteristic polynomial has these roots, and Frobenius kills
differentials modulo $p$ while the return isogeny has degree prime to $p$.
Thus the eigenvalue on $\eta$ is the nonunit. The ratio is unchanged by
the return isogeny, so \eqref{tag:M4} and the inverse symmetric square give
\[
 HF=\delta\lambda H,\qquad JF=\delta p^2J/\lambda,\qquad \lambda=\pi^2/a.
\]
For $b=8,64$ one has $\delta=1$ in the split case. For the last three
rows quadratic reciprocity gives $\delta=1,-1$ in the classes $a=1,3$.
In these five rows $\operatorname{Tr}(\pi)^2/a$ is
$V=4x^2,x^2,4ax^2,ax^2,ax^2$, respectively. Indeed the given forms
supply elements of norm $ap$,
\[
 x+y\sqrt{-2},\quad (x+y\sqrt{-11})/2,\quad
 ax+y\sqrt{-15},\quad (ax+y\sqrt{-75})/2,\quad (ax+y\sqrt{-51})/2.
\]
For $b=1458$, write $p=x^2+3y^2$ and $\pi_0=x+y\sqrt{-3}$.
Here $\delta=e$. If $e=1$ then $y$ is even, so $\pi_0$ belongs to the
order of conductor four. If $e=-1$ then $x$ is even and
$\sqrt{-3}\pi_0$ belongs to this order and has norm $3p$.
These elements determine $\pi$ up to sign and conjugation in all six
rows. Their norms are prime to the conductor, $p$ splits, $3$ ramifies
when $a=3$, and each order has units $\{\pm1\}$.

For the five rows other than $1458$ use $\lambda+p^2/\lambda=V-2p$.
Since $[L]_0=-\ell$ and $2[J]_0=B\ell-A$, we obtain
\[
 \begin{gathered}\lambda\equiv V-2p-p^2/V,\quad S_0\equiv\delta\lambda,\quad
 S_2\equiv A S_0-B\ell\gamma+(B\ell-A)\delta p^2/V\pmod {p^3}.             \end{gathered}\tag{M5}\label{tag:M5}
\]
For $1458$, $\delta\lambda=\pi_0^2$ with the unit choice of $\pi_0$.
The same formula for $S_2$ therefore uses $V=4x^2$ and $p^2/V$ in
place of $\delta p^2/V$.

\subsection{Explicit values of both moments}\label{mo:values}

For split primes in \cite[Conjecture 2.14]{Sun21}, put $X=x^2$.
The preceding calculation and \eqref{tag:M1} with its corrected cutoff give
\[
 S_0\equiv 4X-2p-\frac{p^2}{4X},\qquad
 15S_1\equiv 2(ep-S_0),\qquad
 \sum_{k=0}^{p-2}\frac{s_k}{k+1}\equiv 2ep\pmod{p^3}.
\]
Indeed the third equality follows on solving the corrected identity for
the truncated sum. Explicitly the two moments are
\[
 S_2\equiv\frac{56X-14(2+e)p}{1125}-\frac{7p^2}{2250X},\quad
 S_3\equiv\frac{904X-(452-524e)p-113p^2/(2X)}{84375}\pmod{p^3}.
\]
For the five remaining split cases in \cite{Sun21}, an entry $(i,j,k)$
stands for $\delta(iV+jp+kp^2/V)$ modulo $p^3$. The entries follow by
substitution in \eqref{tag:M5}, \eqref{tag:M4} and \eqref{tag:M1}.
\begin{center}\small
\begin{tabular}{@{}rll@{}}
\toprule
Sun & $S_2$ & $S_3$\\
\midrule
2.18 & $(87/1000,-213/500,39/500)$ & $(-1347/50000,5703/25000,-6009/25000)$\\
2.25 & $(12/121,-147/242,51/242)$ & $(-411/2662,7089/5324,-5253/5324)$\\
2.32 & $(4/75,-64/225,16/225)$ & $(4/3375,64/1125,-508/3375)$\\
2.35 & $(4/729,-35/1458,1/486)$ & $(-19/39366,17/78732,1/2916)$\\
2.36 & $(2/289,-191/5202,47/5202)$ & $(-349/265302,-209/176868,-49/530604)$\\
\bottomrule
\end{tabular}
\end{center}

At inert primes we retain $T$ in the four rows where Sun does so.
For the other two rows we derive the necessary evaluations directly
from \eqref{tag:N6.6} and \eqref{tag:N6.9} of \S\ref{sec:aims}. Use $t_+,t_-$ from \eqref{tag:X3}
and $t_4$ from \eqref{tag:N6.2}. In the following table $u=t_{\rm in}-1/2$,
$Z=4t_{\rm out}(1-t_{\rm out})$ and $D_*$ is the ratio of the output
and input squared periods. Set $w_2=\sqrt{-2}$, $w_3=\sqrt3$.
\[
\begin{array}{c|cccl}
 b & x(0)& t_{\rm in}&t_{\rm out}&D_*\\\hline
 8 &(1+2w_2)/9&t_4&t_+&(1+3x)^2/(1+18x-27x^2)\\
 1458 &(7-4w_3)/3&t_+&t_-&(1-3x)^2/(1+3x)^2
\end{array}
\]
The two input centres give $Z(0)=108/b$. The derivative $dt_{\rm in}/dx$
and the displayed denominators are units for $p>7$, by substitution.
For the input $J=1/4-u^2$, the truncation has constant term zero modulo
$p^2$ and quadratic coefficient $-4K$, with $K=-R_2(p)/16$ or
$-4R_3(p)/9$ respectively, by \eqref{tag:N6.9}. Here $R_2,R_3$ have the
normalizations stated before \eqref{tag:N6.9}.

For clarity, the output too satisfies the first relation of \eqref{tag:N6.4} with
$D_*$ and its own hypergeometric truncation, by dividing the two
congruences for $H$ in \eqref{tag:N6.3}. In the $t_-$ projection these are pulled
back by $q\mapsto q^2$, which commutes with $q\mapsto q^p$. In the
derivation of \eqref{tag:N6.6}, the simple-pole bound follows here directly from
\eqref{tag:X4} using $t_+$, with $M_+$ a unit. Indeed $F_p(t_+)^2$ has reduction
of order two in $u$ by \eqref{tag:N6.8} and the squared-period ratio. The input
Fricke involution gives the required oddness in $u$. Thus the argument
applies for these centres for every $p>7$.

Write $f=[u]Z/Z(0)$, $g=[u^2]Z/Z(0)$, $h=[u]D_*/D_*(0)$ and
$r=D_*(0)/\sigma(D_*(0))$. Direct differentiation, using
$(dt_{\rm in}/dx)^{-1}d/dx$, gives
\[
\begin{array}{c|cccc}
 b&f&g&h&r\\\hline
 8&-10(1-w_2)/3&-62(1+2w_2)/9&1-w_2&(1+2w_2)/3\\
 1458&10w_3/3&124/9&-4w_3/9&1
\end{array}
\]
Compare the coefficients of $u,u^2$ in \eqref{tag:N6.6} with local sign $-1$.
Since $J$ is even and $J(0)=1/4$, one obtains
\[
 fS_1\equiv r p\,\sigma(h),\qquad
 g S_1+\tfrac12 f^2(S_2-S_1)\equiv r(-4K+p h\,\sigma(h))\pmod{p^2}.
\]
For $8$, $\sigma(w_2)=-w_2$, giving $S_2\equiv6K/25-63p/250$.
For $1458$, $\sigma(w_3)=-ew_3$, giving
$S_2\equiv-6K/25-14ep/1125$. Solving \eqref{tag:M1} also recovers
$T\equiv-R_2(p)/8-3p/4$ and $T\equiv-12R_3(p)+2ep$, respectively.
These computations are certified in \texttt{momentos/new.py}.

In all six inert cases $S_0\equiv0\pmod{p^2}$ and \eqref{tag:M4} gives $S_1/p$
modulo $p$ in the order of the initial table as
\[
       2e/15,\quad 3/10,\quad 3/11,\quad 4c/15,\quad -d_5/9,\quad 7c/51.
\]
The resulting evaluations in \cite{Sun21} are
\begin{center}\small
\begin{tabular}{@{}rll@{}}
\toprule
Sun&$S_2\bmod p^2$&$S_3\bmod p^2$\\
\midrule
2.14 & $8R_3/75-14ep/1125$ & $8R_3/625+524ep/84375$\\
2.18 & $-3R_2/200-63p/250$ & $243R_2/10000+1089p/6250$\\
2.25 & $3T/11-81p/242$ & $-243T/242+3987p/5324$\\
2.32 & $4T/45-8cp/75$ & $-8T/75-88cp/3375$\\
2.35 & $T/729+d_5p/1458$ & $-T/39366+77d_5p/78732$\\
2.36 & $T/153-7cp/1734$ & $-T/1734-2905cp/530604$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The fourth digit at 1458}

Let the Euler numbers be given by $\operatorname{sech}(t)=\sum E_jt^j/j!$.
The additional assertion in \cite[Conjecture 2.14]{Sun21} is
\[
 \boxed{\displaystyle
 \sum_{k=0}^{p-1}(15k+2)\frac{\binom{2k}k^2\binom{3k}k}{1458^k}
 \equiv 2ep-\frac{10}{9}p^3E_{p-3}\pmod {p^4}.}                    \tag{M6}\label{tag:M6}
\]
Our reference evaluation, with the same full cutoff, is
\cite[Theorem 1.1]{moMaoWen}. In our notation it reads
\[
  \sum_{k=0}^{p-1}(6k+1)\binom{2k}k^3/256^k
        \equiv ep-p^3E_{p-3}\pmod {p^4}.
\]
We compare the two errors by a four-term identity in the rank-four
extension of \cite[Lemmas 9.5--9.8 and Remark 9.13]{PaperII}.

\subsubsection{Normalization of the error}
For $d=2,3$ take $N_2=64$, $N_3=108$,
$g_{2,k}=\binom{2k}k^3$, $g_{3,k}=g_k$ and $z=N_dw$.
On $\mathcal A=\mathbb Z_p\langle x\rangle$ put
\[
 K_w P=x^3P(x)-z(x+1/2)(x+1/d)(x+1-1/d)P(x+1).
\]
For a regular unit $w=1/b$, let $\omega$ be its Teichm\"uller
representative. If $f$ is an integral affine eigenrow of the closed
transfer with $\gamma\in p\mathbb Z_p$, set
$\widetilde f=(w/\omega)^xf$. By \cite[Proposition 5.1 and Theorem 9.1]{PaperII},
\[
 (\mathcal T_\omega-\gamma)\widetilde f=p^3 K_\omega[D_0 Q_b],
 \qquad D_0(0)=1,\qquad D_0\equiv1,\quad Q_b(x)\equiv Q_b(0)\pmod p .
\]
Here $\mathcal T_w f=\sum_{r=0}^{p-1}w^r\Phi_r(x)f(px+r)$,
$\Phi_r(n)=g_{d,pn+r}/g_{d,n}$ for integers $n\ge0$, and
$D_0(x)=\prod_{j\ge0}\Phi_0(p^jx)$ is a unit
\cite[Corollary 2.5 and Proposition 4.1]{PaperI}.
The normalization follows because the eigenrow kills the ternary
remainder and terms of degree at least three are divisible by $p^3$.
Modulo $p^4$ the difference has degree at most three by
\cite[(F13) and the proof of Theorem 9.1]{PaperII}. Since $K_\omega$
raises degree by three modulo $p$, the remaining series is constant at
that precision after division by $p^3$. Evaluating at zero gives
\[
 \sum_{k<p}g_{d,k}w^kf(k)-\gamma f(0)
 \equiv -p^3 g_{d,1}w Q_b(0)\pmod{p^4}.                            \tag{M7}\label{tag:M7}
\]
In this last step $\omega\equiv w\pmod p$ and $N_d/(2d)(1-1/d)=g_{d,1}$.

The module $D_d=\mathcal A/K_w[x\mathcal A]$ contains the line generated
by $\mathbf b=[K_w1]$, with quotient $M_d=\mathcal A/K_w[\mathcal A]$.
Let $\xi_d$ be one on $\mathbf b$ and zero on $1,x,x^2$, and define
$h_d(v)=v_2/(1-z)$ on $M_d$. The transferred image of $\mathbf b$ is
$p^3\mathbf b$ by \cite[(9.5)]{PaperII}. When $w^p=\kappa w'$ with
$\kappa\equiv1\pmod p$ the transfer includes multiplication by $\kappa^x$
on the target. Denote its dual divided by $p^3$ by $\mathcal F_d$,
inverting $p$ for the connection. For the target given by a Frobenius
lift $\phi$ on a common parameter we have
\[
 U_d=\mathcal F_d(\phi^*\xi_d)-\xi_d\in M_d^\vee,\qquad
 \nabla U_d=h_d\,d\log z-\mathcal F_d(\phi^*h_d)\,d\log(z\circ\phi).
                                                                    \tag{M8}\label{tag:M8}
\]
Indeed the coefficient of $\mathbf b$ in $x^3$ is $1/(1-z)$ by
\cite[(9.6)]{PaperII}, so $\nabla\xi_d=-h_d\,d\log z$.
The differential identity follows by horizontality
\cite[Lemma 9.6 and Remark 9.13]{PaperII}. At a closed parameter
$U_d(f)=Q_b(0)$ by \cite[Lemma 9.7]{PaperII}. In detail, for
$u=w/\omega$ the closed transfer of $f$ is $u^{-x}\mathcal T_\omega
\widetilde f$, so the error is $p^3K_w[u^{-x}D_0Q_b]$ and its extension
coordinate is $p^3Q_b(0)$. This includes $\gamma=-p$.

\subsubsection{Four rational substitutions}
With parameter $s$ set
\[
 \begin{gathered}
 d_0=1-s+s^2,\quad r=\frac{s}{2d_0},\quad v=\frac{1-s^2}{d_0},\quad
 c_0=\frac{(1-2r)v}{4},\\
 a=\frac{1-s}{2d_0},\quad b'=-sa,\quad r'=\frac13-r.
 \end{gathered}
\]
Define
\[
 Z(x)=\frac{64x^3(3x-1)}{(2x-1)^3(6x+1)},\qquad
 u(x)=\frac{27x(2x-1)^2}{(6x-1)^3},\qquad Y(x)=4u(x)(1-u(x)).
\]
Our common parameter on the signature-two side is $Z=Z(r)$.
The table gives four pullbacks and the coefficients $\mu_i$.
\begin{center}\small
\begin{tabular}{@{}ccllrrrr@{}}
\toprule
$i$ & $d_i$ & $z_i$ & $g_i$ & $\mu_i$ & $m_i$ & $g_i(0)$ & $G_i/g_i$\\
\midrule
1&3&$Y(a)$&$(6a-1)^2/c_0$&$1$&4&16&$1/144$\\
2&3&$Y(b')$&$(6b'-1)^2/c_0$&$-1$&1&4&$1/144$\\
3&2&$Z(r)$&$1$&$-5/32$&3&1&1\\
4&2&$Z(r')$&$-(1-2r')/(1-2r)$&$-5/32$&1&$-1/3$&1\\
\bottomrule
\end{tabular}
\end{center}
For $L_i=z_i'/z_i$, $a_i=(Z'/Z)/L_i$ and $\partial_i=L_i^{-1}d/ds$, set
\[
 A_i=\begin{pmatrix}
 g_i&0&0\\
 \partial_i g_i&g_i a_i&0\\
 \partial_i^2 g_i&2a_i\partial_i g_i+g_i\partial_i a_i&g_i a_i^2
 \end{pmatrix},\qquad
 G_i=\frac{1-Z}{g_i a_i^2(1-z_i)} .
\]
Let $C_d(z)$ begin with $(0,1,0),(0,0,1)$ and have last row
$\frac{z}{1-z}(h/2,1/2+h,3/2)$ where $h=(d-1)/d^2$. Then
\[
 \partial_i A_i+a_iA_i C_2(Z)= C_{d_i}(z_i)A_i,\qquad
                    \sum_i\mu_i G_i\,d\log z_i=0.                 \tag{M9}\label{tag:M9}
\]
These are rational identities over $\mathbb Q(s)$. To check the first,
start with $(g_i,0,0)$ and iterate the operation
$v\mapsto\partial_i v+a_i vC_2(Z)$. The first two iterates give the
remaining rows of $A_i$, and the third gives their prescribed combination
with the first row. For the second, substitute $G_i/g_i$ from the table
and clear denominators in $\sum_i\mu_iG_iL_i$. The computations are
included in \texttt{momentos/transporte.py}. Thus the row map
$v_i\mapsto v_iA_i$ is horizontal. Its inverse dual $J_i$ takes $h_{d_i}$
to $G_i h_2$, by the last diagonal entry of $A_i$.

\subsubsection{Frobenius compatibility and the cusp}
We give the coefficient-ring argument to specify exactly how the identities
at the cusp reach the arithmetic fibre. Write $w_i=z_i/N_{d_i}$.
Then $w_i=(s/2)^{m_i}(1+O(s))$. Use a lift
$\phi(s)=2^{1-p}s^p+ps^{p+1}H_0(s)$ with $H_0\in\mathbb Z_p[s]$.
Work over the $p$-adic completion of the localization of $\mathbb Z_p[s]$
inverting the numerators and denominators, in reduced form, of
\[
 w_i/s^{m_i},\quad 1-z_i,\quad sL_i,\quad g_i.
\]
All these factors are units at $s=0$ and at both arithmetic points below
for $p>7$. The logarithmic derivative $s\,d/ds$ preserves this ring.
Substitution by $\phi$ also preserves it since it reduces to Frobenius.
Expansion at zero is injective modulo $p$ by rationality, hence in the
completion by successive division by $p$. This is the construction
preceding \cite[Lemma 9.8]{PaperII}. After cancelling $s^{pm_i}$ the
quotients $\kappa_i=w_i(s)^p/w_i(\phi(s))$ belong to $1+p\mathcal O$
in this ring $\mathcal O$, and $\kappa_i(0)=1$.

Let $F_i$ denote the rank-three transfer from $s$ to $\phi(s)$,
including the factor $\kappa_i^x$, and $F_*$ its counterpart for $Z$.
At zero each transfer is $\operatorname{diag}(1,p,p^2)$, since the only
digit is zero, $K_0=x^3$ and $\Phi_0=1+O(x^3)$
\cite[(F14) and Lemma 9.8]{PaperII}. Each $A_i(0)$ is diagonal, since
$\partial_i$ contains a factor $s$. The matrices
$F_iA_i(\phi(s))$ and $A_i(s)F_*$ are horizontal by \eqref{tag:M9} and
\cite[(9.7)]{PaperII}, and agree at zero. If their difference first
occurred in degree $j>0$, its coefficient would lie in the kernel of
$jI$ plus a nilpotent operator, since the residues are multiples of
$C_d(0)$. This is impossible after inverting $p$. The matrices therefore
agree in the completion by injectivity.

It follows from \eqref{tag:M8} and \eqref{tag:M9} that $\sum_i\mu_iJ_i U_{d_i}$ is horizontal.
The terms involving $h_2$ cancel by the second equation of \eqref{tag:M9}, and the
terms involving its Frobenius pullback cancel by the same equation after
pullback. At zero the extra coefficient comes from the cubic term of
$\Phi_0$. With $g_{d,k}=\prod_\ell((\ell k)!)^{e_\ell}$ this coefficient
is $L_3^*\sum_\ell e_\ell\ell^3$, where $L_3^*$ is the cubic coefficient
of the common odd logarithm in \cite[(F14)]{PaperII}. The linear term
vanishes by balance. The two sums are $3^3+2^3-5=30$ for signature
three and $3\cdot2^3-6=18$ for signature two.
Thus $U_d(0)$ is the cubic coefficient divided by $p^3$ times the
constant-coordinate functional. Applying $J_i(0)$ divides this by $g_i(0)$,
and
\[
           30(1/16-1/4)-(5/32)\,18(1-3)=0 .
\]
The same uniqueness argument for a horizontal section at the cusp now gives
$\sum_i\mu_iJ_i U_{d_i}=0$ in the completion.

\subsubsection{Specialization and the error ratio}
Take $s_*=2-\sqrt3$ and choose $\phi(s_*)=\sigma(s_*)$, with the
corresponding equality for $2+\sqrt3$. Indeed prescribe
\[
 H_0(t)=\frac{\sigma(t)-2^{1-p}t^p}{p\,t^{p+1}},\qquad t=2\pm\sqrt3.
\]
These values are integral, the arguments are distinct units modulo $p$,
and interpolation gives a polynomial of degree at most one in
$\mathbb Z_p[s]$ by conjugation invariance.
At either point $z_1=z_2=2/27$, $z_3=z_4=1/4$.
The reduced denominators of the $w_i$ involve $s\pm1$ and
$s^2+2s-2,2s^2-2s-1$, all units there for $p>7$. The $g_i$ at $s_*$
are $9\sqrt3,9\sqrt3,1,-1$, and the $L_i$ are
$\pm(10+5\sqrt3),\pm(6+4\sqrt3)$ in successive pairs.
Thus evaluation is defined in the localized completion. With
$f=(2,15,0)$ and $f_*=(1,6,0)$, substitution at either point gives
\[
                fA_1=27f_*,\qquad fA_2=-27f_*,\qquad
                f_*A_3=f_*A_4=f_* .
\]

For $1458$ the degree-twelve certificate and \eqref{tag:M4} already give eigenvalue
$ep$ on $f$. As an independent check at $256$, the Legendre model with
$t=(2-\sqrt3)/4$ gives $P=-5/16$, $Q=-11\sqrt3/288$, $u=-1/6$ and
$v=1/(2(2t-1))$ by \cite[\S8.1]{PaperI}. The abscissa $-\sqrt3/4$
satisfies the order-three division polynomial. V\'elu's formulas give
$\widehat P=9P$, $\widehat Q=-27Q$, hence $\alpha=\sqrt{-3}$,
$\rho=-\sqrt3/2$ and $\ell=-1/12$. The determinant argument of \eqref{tag:M4}
with $108$ replaced by $64$ gives eigenvalue $(3/p)(-3/p)p=ep$
on $f_*$. This also follows by intertwining, since all four $w_i$ are
rational at both points and their transfers are closed.
Evaluating the horizontal identity on $f_*$ gives
\[
 \frac{2}{27}Q_{1458}(0)=\frac{10}{32}Q_{256}(0),\qquad
                 \boxed{32Q_{1458}(0)=135Q_{256}(0)}.               \tag{M10}\label{tag:M10}
\]
Since $g_{2,1}/256=1/32$, \eqref{tag:M7} and \cite[Theorem 1.1]{moMaoWen} give
$Q_{256}(0)\equiv32E_{p-3}\pmod p$.
Since $g_{3,1}/1458=2/243$, the error in \eqref{tag:M7} is therefore
\[
 -(2/243)\,135p^3E_{p-3}=-(10/9)p^3E_{p-3}
\]
by \eqref{tag:M10}. This proves \eqref{tag:M6}.

\subsection{Small primes and independent checks}

Direct summation gives the following pairs $(S_2,S_3)$ on both sides
for the remaining admissible primes.
\begin{center}\small
\begin{tabular}{@{}rlll@{}}
\toprule
Sun&$p=3$&$p=5$&$p=7$\\
\midrule
2.14&---&---&$(280,288)\bmod343$\\
2.18&$(15,15)\bmod27$&---&$(44,34)\bmod49$\\
2.25&---&$(68,103)\bmod125$&$(2,34)\bmod49$\\
2.32&---&---&$(9,34)\bmod49$\\
2.35&---&---&$(2,94)\bmod343$\\
2.36&---&$(86,51)\bmod125$&$(23,34)\bmod49$\\
\bottomrule
\end{tabular}
\end{center}
Both sides of \eqref{tag:M6} are $10\bmod625$ and $1015\bmod2401$ at $5,7$.
This completes the proof of Theorem~\ref{thm:moments}.\hfill$\square$

The residue checks in \path{momentos/verificar.py}
cover the eligible primes through $3001$ and give $5567$ comparisons,
including $429$ affine tests. The evaluation
$E_{p-3}\equiv\sum_{j=0}^{p-1}(-1)^j(2j+1)^{p-3}\pmod p$
follows by expanding $e^t(1+e^{2pt})/(1+e^{2t})$ through degree $p-3$.

For a separate test of \eqref{tag:M10} let $W(n)=\sum_{k<n}g_{d,k}w^kf(k)$,
using the corresponding weight at each base. By \cite[(11.1)]{PaperII}
the three quantities
\[
 \frac{epW(n)-W(pn)}{(pn)^3g_{d,n}\omega^n},\qquad n=1,2,3,
\]
equal $D_0(n)Q_b(n)$. Since $D_0\equiv1\pmod{p^3}$ and $Q_b$ has degree
at most two modulo $p^3$ by \cite[Theorem 10.2]{PaperII}, their linear
combination with coefficients $3,-3,1$ recovers $Q_b(0)$ modulo $p^3$.
The test in \texttt{momentos/defecto.py} gives agreement at all $91$
primes from $11$ through $499$.

\section{A uniform reduction for twenty-six moment problems}\label{sec:reduction}

Here we use two moments and a boundary term, a form of reduction also used for a single hypergeometric quotient in \cite{Fr5}. The
two-step recurrence below requires an additional primitive when
the evaluation has positive valuation. We give a common reduction for \cite[Conjectures~3.2, 3.8--3.12,
3.14--3.15 and 3.17--3.34]{Sun21}. It retains the correction needed
when the constant moment vanishes to unusually high order. We do not
assume a complex multiplication evaluation in this step.

Let $u_{-1}=0$, $u_0=1$ and
\[
 (k+1)^3 u_{k+1}=(2k+1)(ak(k+1)+b)u_k-ck^3u_{k-1}.
\]
The triples and bases below follow \cite[\S3]{Sun21}, in order within
each row. For $3.34$ multiply the reconstructed moments by the
quadratic character in the original statement. Use the sign of the
recurrence as printed here, in particular $u_1=-3$ in the third row.
\[
\begin{array}{cll}
\text{numbers in \S3}&(a,b,c)&m\\\midrule
2&(17,5,1)&-1\\
8,9,10&(10,4,64)&1,64,-8\\
11,12,14,15&(-7,-3,81)&1,81,-3,-27\\
17\text{--}20&(12,4,16)&1,16,4,-4\\
21\text{--}23&(16,8,256)&8,-16,32\\
24\text{--}26&(27,15,729)&3,243,-27\\
27\text{--}33&(64,40,4096)&1,4096,16,256,-8,-512,-64\\
34&(432,312,186624)&-432
\end{array}
\]
Let $Y(v)=\sum_{k<p}u_k v^k$, $\theta=v\,d/dv$, $Y_j=\theta^jY$.
In this section put
\[
\begin{aligned}
 P&=1-2av+cv^2,& Q&=-av+cv^2,& R&=-bv+cv^2,\\
 U&=-(a+2b)v+3cv^2,& W&=-2bv+cv^2,&
 E&=p^3v^p(-u_p+cvu_{p-1}).
\end{aligned}
\]
Define the following two polynomials and boundary value,
\[
 I_0=\sum_{k=1}^{p-1}\frac{u_kv^k}{p+k},\qquad
 I_1=\sum_{k=0}^{p-2}\frac{u_kv^k}{p+1+k},\qquad
 \mathcal B=p^2v^p\big[-2u_p(1+pI_0)
             +cu_{p-1}(u_{p-1}v^p+2pvI_1)\big].
\]
All denominators in $I_0,I_1$ are units.

\begin{proposition}\label{prop:26}
For $p>3$ and $v=1/m$ in the stated domains, $P$ is a $p$-adic
unit. The following identities are exact over $\Q$:
\begin{align}
 2PY Y_2&=\mathcal B+P Y_1^2-2Q Y Y_1-WY^2,\label{eq:26a}\\
 P Y_3&=E-3QY_2-UY_1-RY.\label{eq:26b}
\end{align}
Let $d_0=v_p(Y)<\infty$ and $e\ge1$. To recover both moments
modulo $p^e$, it suffices to know $Y,Y_1$ and the right side of
\eqref{eq:26a} to precision $p^{e+d_0}$ and $E$ to precision $p^e$.
In particular $I_0,I_1$ are needed only modulo
$p^{\max(0,e+d_0-3)}$.
\end{proposition}
\begin{proof}
The prime factors greater than three of $m^2-2am+c$ are confined to
$5$ for entries $8,9$ and $7$ for entries $17,18,27,28$.
These cases are excluded in \cite[\S3]{Sun21}. All $m$ are units.
The coefficient recurrence gives \eqref{eq:26b} since at $p$ and $p+1$
the two surviving terms are $-p^3u_p$ and $cp^3u_{p-1}$.
For the first identity apply $\theta$ to
\[
  P(2Y Y_2-Y_1^2)+2Q Y Y_1+WY^2.
\]
Using $\theta P=2Q$, $\theta Q+W=U$ and $\theta W=2R$ gives $2YE$.
The initial value is zero. Division of each coefficient by its exponent
gives $\mathcal B$. The exponents $p$ and $2p$ must be taken out
before reduction, giving precisely the two terms outside the sums.
To recover $Y_2$ first divide the right side by $p^{d_0}$ and then
by the unit $2P(Y/p^{d_0})$. The second division in \eqref{eq:26b}
is by a unit. This proves the assertion on precision.
\end{proof}

For ordinary values with $d_0=0$ and $e=3$ the two integrals disappear.
For $d_0=2$ and $e=2$ one needs them modulo $p$ and can replace
$1/(p+k)$ and $1/(p+1+k)$ by $1/k$ and $1/(k+1)$.
For $d_0=3$ this loses a digit. Thus the uniform reduction separates
the period, the first derivative and two short primitives. Explicit
CM evaluations of these inputs and the additional affine assertions
in \cite[Conjectures~3.24--3.25 and 3.27--3.32]{Sun21} are separate inputs.
Section~\ref{sec:alt19} derives the evaluations at six of these indices.

\subsection{Independent finite checks}
For each row take the admissible primes $5\le p\le1303$, retaining all
bases separately. There are $5480$ pairs, including $2679$ with
$d_0=0$, $2790$ with $d_0=2$ and $11$ with $d_0=3$.
The latter pairs are grouped below by prime.
\[
\begin{array}{c|l}
 p &\text{indices in \S3 of \cite{Sun21}}\\\midrule
 5&2,17,20,24,28,29\\
 13&9,12,33\\
 31&34\\
 47&11
\end{array}
\]
The programs \texttt{moments.py} and \texttt{moments6.py} test both
identities at precisions four and six. At the latter precision every
pair permits reconstruction to at least three digits. The device
computes the recurrence through $p-1$ by modular division and
accumulates the moments and primitives. The host computes $u_p$
exactly and carries out the two reconstructions. An independent
integer recurrence checks all device outputs. The two base-$p^3$
limbs in the six-digit modular products are safe since
$2\cdot1303^6<2^{64}$. These checks test the reduction.
Direct comparisons with the conjectured right sides use the separate
tables in \path{verification/lotes/B/}.

\subsection{Two finite correction polynomials for the other bases}\label{sec:correction}
The next reduction applies to the unweighted and weighted sums of
\cite[Conjectures~3.1--3.3, 4.3--4.7 and 4.9]{SunB}.
For a power series $f$ let $[f]_{<p}$ denote its polynomial
part through degree $p-1$ at zero. Put
$\ell(X)=\sum_{k=1}^{p-1}X^k/k$. Let $B(0)=1$ be a polynomial
over $\Zp$ and let $T(X)$ have zero constant term. Given a polynomial
$A$ of degree below $p$, set
\[
 D_B=\big[-\log B\big]_{<p},\qquad
 R=[B^{p-1} A(T)]_{<p}.
\]
For the substitutions below $T$ is a rational function integral at
zero, so $D_B$ and $R$ are integral. Then
\begin{equation}\label{eq:cut}
 [B^{-1}A(T)]_{<p}
 \equiv R+p[R D_B]_{<p}
       +\tfrac12p^2[R D_B^2]_{<p}\pmod{p^3}.
\end{equation}
Indeed in the ring of series modulo $X^p$, $B^{-p}=\exp(pD_B)$.
Only terms of degree below $p$ in the exponential contribute,
and all factorials involved are units. This is valid under
$X\,d/dX$ as well, because the ideal $(X^p)$ is stable under that
operator. One can therefore specialize even when the rational
expression $T(X)$ itself has a pole. The right side is evaluated
as a polynomial.

With $e,d$ as in Section~\ref{sec:advances}, use $X=d/m$, $B=1-X$,
$T=-X/(1-X)$ and $F_e$ as in Section~\ref{sec:aims}.
Then $D_B=\ell$, and for $A=\sum_{k<p}A_k X^k$ we have exactly
\[
 R=\sum_{k<p} A_k(-X)^k(1-X)^{p-1-k}.
\]
For $G^{(e)}$ take $A=F_{e,p}$. For $V^{(e)}$ take
$A=[F_{e,p}^2]_{<p}$. The first identity follows by the binomial
transform. For the second apply Pfaff's identity
\cite[\S15.8]{doDLMF} to the two factors $F_t,F_u$ in
Section~\ref{sec:advances}, where the two upper parameters in each
factor coincide. Their prefactors multiply to $(1-X)^{-1}$.
At precision two \eqref{tag:N6.8} expresses $A$ for the first case by
two Legendre polynomials. In particular, in \cite[Conjecture~3.3]{SunB}
an equivalent condition is
\[
 \left. X\frac{d}{dX}\big(R+p[R\ell]_{<p}\big)\right|_{X=1/9}
       \equiv0\pmod {p^2}\qquad(p\equiv1\bmod3),
\]
with $e=3$. In the second case the bases for $e=3$ are
$-27,3,243$. For $e=4$ they are $1,4096,16,256,-8,-512$,
and for $e=6$ the base is $-432$.

One must retain the quadratic correction at the
precision in \cite[\S4]{SunB}.

For \cite[Conjectures~4.13, 4.14, 4.16 and 4.24]{SunD} one can
use the following inputs to \eqref{eq:cut}, now at $X=1/m$.
Write $a_k$ for the sequence of Section~\ref{sec:extra}.
\[
\begin{array}{c|c|c|c}
 \text{sequence}& B & T & A(X)\\\midrule
 D_n & 1-16X & -108X/(1-16X)^3 & H_{3,p}(X)\\
 D_n & 1-4X & 108X^2/(1-4X)^3 & H_{3,p}(X)\\
 b_n & 1+9X & X/(1+9X)^2 &\sum_{k<p}\binom{2k}k a_k X^k
\end{array}
\]
The first two rows follow from \eqref{tag:D3} and uniqueness of the regular
solution at zero. The last follows by summing the formula preceding
\eqref{tag:D12}, using $\sum_{j\ge0}\binom{2k+j}{j}(-9X)^j=(1+9X)^{-2k-1}$.
Here $D_B=\ell(\lambda X)$ when $B=1-\lambda X$. In 4.14 the fourth
Franel term can already be removed by Theorem~\ref{thm:franel-four}.
In 4.12 the two Ap\'ery bases $1,-1$ have $P=-32,36$ respectively
in Proposition~\ref{prop:26}. The quadratic identity gives a consistency
test for either claimed value, though it does not determine its sign.
We now give direct proofs for these specializations. In particular
Theorem~\ref{th:sb-cubic} proves the derivative condition above,
and Theorem~\ref{th:deb425} uses a quartic hypergeometric
truncation with an explicitly evaluated derivative.

\section{Cubic and quartic substitutions at CM points}\label{sec:sub19}
The same boundary identity gives the constant period at a double
zero and the higher moments at a unit. We first treat the two
Ap\'ery specializations. We then compare Domb and Almkvist--Zudilin
periods on the common curve of level six and compute a Gauss
derivative on a quotient of the seventh Fermat curve.
\subsection{The two Ap\'ery specializations at $1$ and $-1$}
\label{sec:deb412}
The local calculation in \eqref{tag:N6.6} determines a first derivative
modulo $p^2$ and a second derivative modulo $p$ on each inert branch.
In this case the boundary term of \eqref{eq:26a} then determines the
constant moment modulo $p^3$.

\begin{theorem}\label{th:deb412}
Let $p>3$ be prime, $h=(p-1)/2$, and define
\[
 A_n^{(3)}=\sum_{j=0}^n\binom nj^2\binom{n+j}j^2,\qquad
 Y(v)=\sum_{n=0}^{p-1}A_n^{(3)}v^n,\qquad
 C(a)=4a^2-2p-\frac{p^2}{4a^2}.
\]
Set $N=\binom{\lfloor p/4\rfloor}{\lfloor p/8\rfloor}$
and $B=\binom h{\lfloor p/6\rfloor}$. Then
\begin{align*}
 Y(1)&\equiv
 \begin{cases}
 C(a)&p=a^2+2b^2,\quad p\equiv1,3\bmod8,\\
 17p^2/(27N^2)&p\equiv5\bmod8,\\
 -17p^2/(6N^2)&p\equiv7\bmod8,
 \end{cases}\\
 Y(-1)&\equiv
 \begin{cases}
 C(a)&p=a^2+3b^2,\quad p\equiv1\bmod3,\\
 5p^2/(4B^2)&p\equiv2\bmod3
 \end{cases}
 \qquad\pmod{p^3}.
\end{align*}
These are the two assertions of \cite[Conjecture~4.12]{SunD}.
\end{theorem}

\begin{proof}
The modular data for the generating function
$\mathcal Y(v)=\sum_{n\ge0}A_n^{(3)}v^n$ are
\cite[Remark~1.14 and \S9.5]{Beukers}. The group is
$\Gamma_0(6)+\langle w_6\rangle$. The mirror coordinate
$v=h_6/((1+8h_6)(1+9h_6))$ takes the values $1,-1$ at
\[
 \alpha_2=(2+\sqrt{-2})/6,\qquad
 \alpha_3=(3+\sqrt{-3})/6
\]
respectively. For the split cases take $j=2,3$ as appropriate,
$p=a^2+jb^2$, and choose the signs so that
$\pi=a+b\sqrt{-j}$ is a $p$-adic unit. Then
$\pi=6b\alpha_j+a-jb$, $6|\alpha_j|^2=1,2$ respectively, and
$6(\alpha_j+\bar\alpha_j)=2j$. Thus \cite[Theorem~1.15]{Beukers}
applies, giving $\pi^2$ modulo $p^3$ at both points. The positive
base is explicitly \cite[Corollary~1.20]{Beukers}. Since
$\bar\pi=p/\pi$ and $\pi\equiv 2a\bmod p$, the identity
$\pi^2=4a^2-2p-\bar\pi^2$ gives $C(a)$.

For the remaining cases take $p>23$ first. In the coordinate
$x=h_6/(1+9h_6)$ of \eqref{tag:N6.2} one has
\[
 v=\frac{x(1-9x)}{1-x},\qquad
 \mathcal Y(v)=(1-x)A(x)^2 .
\]
Indeed $A(x)$ is the Zagier C series in \eqref{tag:N6.2}.
To check the period identity, let $P_x=x(1-x)(1-9x)$,
$R=1-18x+9x^2$, $T=A(x)^2$, $a_0=P_x'/P_x$ and $b_0=(9x-3)/P_x$.
By the differential equation for $A$ in Section~\ref{sec:aims},
\[
 T'''+3a_0T''+(a_0'+4b_0+2a_0^2)T'
                  +(2b_0'+4a_0b_0)T=0 .
\]
In the Ap\'ery operator
\[
 (1-34v+v^2)\theta^3+3(v^2-17v)\theta^2+
        (3v^2-27v)\theta+v^2-5v
\]
of \cite[\S9.5]{Beukers} put $\theta=(P_x/R)\partial_x$ and
$1-34v+v^2=R^2/(1-x)^2$. Applying it to $(1-x)T$ and collecting
derivatives gives the preceding left side times $P_x^3/((1-x)R)$.
Uniqueness at the origin gives the identity.

Use $u=t_d-1/2$, $z=1-4u^2$, and
$D=(1-x)/M_d$ with the functions of \eqref{tag:N6.2}. Thus
$\mathcal Y(v)=D H_d(z)$. Put $w=\sqrt{-2}$ and use the following
centres $X$, with subscripts $0$ denoting evaluation at $u=0$.
The last two columns give $f=[u]v/v_0$ and $l=[u]D/D_0$.
\[
\begin{array}{c|ccccc}
 v_0&d&X&D_0&f&l\\\midrule
  1&4&(1+2w)/9&(1-w)/12&-(8+4w)/3&(4+2w)/3\\
 -1&3&1/3&1/6&-4&2
\end{array}
\]
The entries follow by substitution and differentiation using
$\partial_u=(t_d')^{-1}\partial_x$. In particular $t_d(X)=1/2$
and $t_d'(X)=(2+5w)/4,-9/4$ in order. The displayed denominators,
$D_0$, the coordinate derivatives and $M_d(X)$ are units.
The quotient congruence for $\mathcal Y$ follows from
\cite[Theorem~1.13 and Remark~1.14]{Beukers}. At $X=1/3$ the
simple-pole argument leading to \eqref{tag:N6.5} applies directly.
For the quartic row the change to the $t_3$ coordinate used there
is also unramified, since
$t_3'=27(1-x)(1-9x)/(1+3x)^4$ and $1+3X$ is a unit.
Thus one may apply \eqref{tag:N6.6} in both rows, with
$J=1/4-u^2$ and local sign $-1$.

Write $Y_j=(\theta^j Y)(v_0)$ and $\rho=D_0/\sigma(D_0)$,
where $\sigma$ is arithmetic Frobenius. In both inert cases
$H_{d,p}(1)\equiv0\bmod p^2$ by \eqref{tag:N6.9}.
Writing $K=(z\,\partial_z H_{d,p})(1)$, the constant and linear
coefficients of \eqref{tag:N6.6} modulo $p^2$ and the quadratic
coefficient modulo $p$ give
\[
 Y_0\equiv0\bmod p^2,\qquad fY_1\equiv p\rho\sigma(l)\bmod p^2,
 \qquad f^2Y_2/2\equiv-4\rho K\bmod p .
\]
For $v_0=1$ we have $\sigma(w)=-w$, hence
$\rho=(1-w)/(1+w)$. For $v_0=-1$ we have $\rho=1$. Thus
\[
 \begin{array}{c|ccc}
 v_0&Y_1/p&Y_2&K\\\midrule
 1&1/2&3K/4&-R_2(p)/16\\
 -1&-1/2&-K/2&-4B^2/9
 \end{array}\qquad\text{in }\mathbb F_p,
\]
where the last column uses \eqref{tag:N6.9}.

For the triple $(17,5,1)$ in Proposition~\ref{prop:26},
$A_p^{(3)}\equiv5$ and $A_{p-1}^{(3)}\equiv1\bmod p$ by Lucas'
theorem \cite{doLucas}. Indeed only the endpoints contribute in the
first sum and only the initial term in the second. It follows from
\eqref{eq:26a} that with $P=1-34v_0+v_0^2$,
\[
 2P(Y_0/p^2)Y_2=1-10v_0+P/4\qquad\text{in }\mathbb F_p .
\]
The right side is $-17$ or $20$, while $2PY_2$ is $3R_2(p)$
or $16B^2$, both nonzero. This proves the negative-base formula.
For the positive base put $m=\lfloor p/8\rfloor$. In either inert
class $\lfloor p/4\rfloor=2m+1$ and
\[
 N=\frac{2m+1}{m+1}\binom{2m}m
 \equiv\frac{2m+1}{m+1}(-4)^m\binom hm\bmod p .
\]
Since $R_2(p)\equiv(5-4(-1)^h)\binom hm^2$ and
$16^m\equiv-1/4,1/8$ for $p\equiv5,7\bmod8$ respectively,
we get $R_2(p)/N^2=-9,2$ in the same order. Substitution gives
the two stated coefficients. Finally the defining sums give the
following residues modulo $p^3$ for the small primes, in agreement
with the theorem.
\[
\begin{array}{c|rrrrrrr}
 p&5&7&11&13&17&19&23\\\midrule
 Y(1)&25&147&861&2028&2314&5020&1587\\
 Y(-1)&0&149&605&485&2023&2914&11638
\end{array}
\]
\end{proof}

\subsection{The alternating Ap\'ery moments}
\label{sec:aper19}

\begin{theorem}\label{th:aper19}
Let $p>3$ be prime. With the Ap\'ery numbers of
Theorem~\ref{th:deb412}, put $M_j=\sum_{k=0}^{p-1}(-1)^k k^j A_k^{(3)}$.
If $p=x^2+3y^2\equiv1\bmod3$, then
\[
 M_2\equiv\frac{8x^2}{9}-\frac{17p}{18}+\frac{p^2}{72x^2},
 \qquad
 M_3\equiv-\frac{x^2}3+\frac p2-\frac{p^2}{12x^2}\pmod{p^3}.
\]
If $p\equiv2\bmod3$, then
\[
 M_2\equiv\frac{2R_3(p)}9+\frac p2,\qquad
 M_3\equiv-\frac{R_3(p)}3-\frac p3\pmod{p^2},
\]
where $R_3(p)$ is as in \eqref{tag:N6.9}. This proves
\cite[Conjecture~3.2]{Sun21}.
\end{theorem}

\begin{proof}
By \cite[Theorem~1.1(iii), (1.4)]{GZAp},
$2M_1+M_0\equiv(p/3)p\bmod p^3$, where $(p/3)$ is the Legendre symbol.
At $v=-1$ the boundary residues of Section~\ref{sec:deb412}
give $\mathcal B\equiv11p^2\bmod p^3$. For $(a,b,c)=(17,5,1)$
we have $(P,Q,W,U,R)=(36,18,11,30,6)$, so
\eqref{eq:26a} and \eqref{eq:26b} give
\[
\begin{aligned}
 72M_0M_2&\equiv11p^2+36M_1^2-36M_0M_1-11M_0^2,\\
 36M_3&\equiv-54M_2-30M_1-6M_0\pmod{p^3}.
\end{aligned}
\]
In the split case $M_0\equiv C(x)\bmod p^3$ is a unit by
Theorem~\ref{th:deb412}. Eliminating $M_1$ gives
\[
 M_2\equiv\frac29M_0-\frac p2+\frac{5p^2}{18M_0},\qquad
 M_3\equiv-\frac{M_0}{12}+\frac p3-\frac{5p^2}{12M_0}\pmod{p^3}.
\]
Since $C(x)=4x^2-2p-p^2/(4x^2)$, this proves the first pair.

In the inert case $M_0\equiv0$ and $M_1\equiv-p/2\bmod p^2$.
To obtain $M_2$ at the same precision we retain the quadratic
coefficient in \eqref{tag:N6.6}. First suppose $p>23$. In the
negative row of Section~\ref{sec:deb412} put $u=t_3-1/2$.
At $x=1/3$ the formulas $v=x(1-9x)/(1-x)$ and
$D=(1-x)/(1+3x)^2$ give
\[
 \frac{v}{v_0}=1-4u+8u^2+O(u^3),\qquad
 \frac{D}{D_0}=1+2u+O(u^2),\qquad \frac{J_0}{J}=1+O(u^2).
\]
Hence $[u^2](v/v_0)^k=8k^2$. Write
$K=(\theta_z H_{3,p})(1)$. Since $z=1-4u^2$, we have
$H_{3,p}(z)\equiv-4Ku^2\bmod(p^2,u^3)$. The local sign is
$\delta=-1$ and all coefficients are rational. Thus \eqref{tag:N6.6}
gives
\[
 8M_2\equiv[u^2](1+2u)(-4Ku^2+2pu)
          =-4K+4p\pmod{p^2}.
\]
Now $K\equiv-4R_3(p)/9\bmod p^2$ by \eqref{tag:N6.9}. This
yields $M_2$ and the second recurrence gives $M_3$.
For each of the four remaining primes $5,11,17,23$, direct summation gives $(M_2,M_3)$ modulo
$p^2$ equal to $(23,3),(41,54),(178,5),(47,424)$, respectively,
in agreement with the formulas.
\end{proof}

\subsection{Four comparisons from a single level-six calculation}
\label{sec:fourD}
We prove the chains of third-digit congruences in
\cite[Conjectures~4.13, 4.14, 4.16 and 4.24]{SunD}.
The quadratic boundary expression determines the value of a period at
a double zero from its first two derivatives. A common curve compares
these derivatives even if the first digit of the value vanishes.

Use $H_{3,p},H_{4,p}$ as in \eqref{tag:N6.2}, and set
\[
 D(v)=\sum_{k<p}D_k v^k,\qquad B(v)=\sum_{k<p}b_k v^k,\qquad
 C(L)=L-2p-p^2/L,\qquad \epsilon=(p/3).
\]
Thus $H_{3,p}(z)$ has base $108/z$ and $H_{4,p}(z)$ has base $256/z$.
All vector congruences in the next four statements are modulo $p^3$.
Throughout $p>3$ is prime.

\begin{theorem}\label{th:deb413}
For $p\ne13,47$ put
$V_{13}=(H_{3,p}(27/2),D(1/8),B(1/81),B(1))$.
If $p=a^2+2b^2$, then $V_{13}\equiv C(4a^2)(1,1,1,1)$.
For $p\equiv5,7\bmod8$ put $N=\binom{\lfloor p/4\rfloor}{\lfloor p/8\rfloor}$
and $T=-9N^2/2,N^2$, respectively. Then
\[
 V_{13}\equiv\frac{p^2}T(-11/2,-1/6,13/18,47/6).
\]
\end{theorem}

\begin{theorem}\label{th:deb414}
For $p\ne5,13$ let
$V_{14}=(H_{3,p}(-4),H_{3,p}(4/125),D(1),D(1/64))$.
For $p=a^2+15b^2$ all four components are congruent to $C(4a^2)$.
For $p=3a^2+5b^2$ they are congruent to $-C(12a^2)$.
If $(-15/p)=-1$, put $n=\lfloor p/3\rfloor$, $m=\lfloor p/15\rfloor$.
With $c_j$ as in \eqref{tag:X11} one has
\[
 V_{14}\equiv\frac{2p^2\,5^n}{c_{p\bmod30}\binom nm^2}
                (28,1,53,-13/4).
\]
In each case $\epsilon\sum_{k<p}\sum_{j=0}^k\binom kj^4$
is congruent to the first component by Theorem~\ref{thm:franel-four}.
\end{theorem}

\begin{theorem}\label{th:deb416}
Put $V_{16}=(H_{4,p}(-1/48),B(-1/3),B(-1/27))$.
The three components are congruent to $C(4a^2)$ for $p=a^2+9b^2$
and to $-C(2a^2)$ for $2p=a^2+9b^2$.
If $p\equiv7,11\bmod12$, let
$N=\binom{\lfloor p/3\rfloor}{\lfloor p/12\rfloor}$.
Then the vector is congruent to
$p^2(-1/6,-5/3,1/9)/N^2$ or $p^2(1/12,5/6,-1/18)/N^2$,
respectively.
\end{theorem}

\begin{theorem}\label{th:deb424}
Write $r=(2/p)$ and
$V_{24}=(H_{3,p}(1/2),H_{4,p}(1/9),D(-1/8),B(1/9))$.
If $p=a^2+6b^2$ or $p=2a^2+3b^2$, set $L=4a^2$ or $8a^2$,
respectively. Then $V_{24}\equiv C(L)(1,\epsilon,1,\epsilon)$.
If $(-6/p)=-1$, then $T=(\theta_z^2 H_{3,p})(1/2)$ is a unit and
\[
 V_{24}\equiv\frac{p^2}{72T}(-7,-r,25,23r).
\]
The identity without division by $23$ also applies at $p=23$,
excluded in \cite[Conjecture~4.24]{SunD}.
\end{theorem}

\subsubsection{The common curve and its CM points}

We prove the four theorems together. Use $x,P,A,M_d,t_d$ of
\eqref{tag:N6.2}. In the table $Y(v)$ denotes a truncation,
$R$ is the multiplier of $A^2$ for the full period and the last
two columns give its quadratic boundary data.
\[
\begin{array}{c|c|c|cc}
 Y & v & R & P_Y&W_Y\\\midrule
 H_{3,p}&4t_3(1-t_3)& M_3 & 1-v&-2v/9\\
 H_{4,p}&4t_4(1-t_4)& M_4 & 1-v&-3v/16\\
 D &-x/((1-x)(1-9x))&(1-x)(1-9x)&1-20v+64v^2&-8v+64v^2\\
 B &x(1-x)/(1-9x)&1-9x&1+14v+81v^2&6v+81v^2
\end{array}
\]
For the last two rows substitute the rational functions into the
equations of Section~\ref{sec:domb}, eliminating $A''$ by
$(PA')'+(9x-3)A=0$. They also follow from the eta products in
\cite[\S\S8.7, 9.7--9.8]{Beukers}, with the change of sign of
the Domb parameter. Write $Y_j=(v\,d/dv)^jY$. At each rational unit
argument in the four theorems,
\begin{equation}\label{eq:d4quad}
 P_Y(2Y_0Y_2-Y_1^2)+vP_Y'Y_0Y_1+W_Y Y_0^2
 \equiv p^2 W_Y\pmod {p^3}.
\end{equation}
For $D,B$ this is twice \eqref{tag:D5} and its counterpart for
\eqref{tag:D12}, using $v^p\equiv v\bmod p$ on the right.
For $H_{d,p}$, put $c=(d-1)/d^2$. The derivative under $\theta_v$
of the left side is twice $Y$ times the hypergeometric operator
applied to $Y$, namely $-2p^3[v^p]H_d\, v^pY$.
The degree is below $2p$ and $[v^p]H_d\equiv c/2\bmod p$
by Lucas' theorem on the binomial products, giving $W_Y=-cv$.

The involution $w_6$ replaces $x$ by $m(x)=(1/9-x)/(1-x)$.
Use a star for the period evaluated after this substitution. In all
local comparisons the replacement rule is
\begin{equation}\label{eq:d4star}
 v^*=v\circ m,\qquad R^*=m' P (R\circ m)/(P\circ m).
\end{equation}
Indeed, $q\,dx/dq=PA^2$ gives this rule for weight two. More explicitly,
$J=(du/dx)P/R$ in a local coordinate $u$ transforms into
$(du/dx)P(m)/(m'R(m))$ by the chain rule. The canonical map commutes
with $m$, so the same quotient calculation \eqref{tag:N6.4} applies
at the transformed point. In particular $D^*$ has argument $1/(64v_D)$
and $B^*$ has argument $1/(81v_B)$.

The centres below give the arguments in the four statements, in order
within each row. Write $\Delta_j=\sqrt{-j}$ with positive imaginary part,
and $\alpha^*=-1/(6\alpha)$ for starred periods.
\[
\begin{array}{c|c|c|l}
 &\alpha& X=x(\alpha)&\text{periods}\\\midrule
 13{\rm a}&(2+\Delta_2)/6&(1+2\Delta_2)/9&H_3,D\\
 13{\rm b}&\Delta_2/2&(5-2\sqrt6)/9&B,B^*\\
 14&(3+\Delta_{15})/6&-3+4\sqrt5/3&H_3,H_3^*,D^*,D\\
 16&(1+\mathrm i)/6&-1+2\sqrt3/3&H_4,B,B^*\\
 24&\Delta_6/6&1-2\sqrt2/3&H_3,H_4,D,B
\end{array}
\]
In row 13a either conjugate $X$ gives the same values. Indeed,
$\left(\begin{smallmatrix}2&-1\\6&-2\end{smallmatrix}\right)$
represents $w_2$ and fixes $\alpha$. This involution fixes $v_B$
and hence acts by $(1-x)/(1-9x)$. Its fixed points give the indicated
pair. In row 13b the level-two Fricke involution fixes $\alpha$,
so $t_4=1/2$. The unique solution of $t_4(x)=1/2$ in $(0,1/9)$
is the indicated $X$, as is seen from
$(9x^2-2x+1)(81x^2-90x+1)=0$. Here and in row 24 the interval
follows from $h_6>0$. Row 24 is the fourth chart of
Section~\ref{sec:aims}. In row 14 the argument of $H_3$ is $-4$
as established preceding \eqref{tag:F9}. Here $-1/3<x<0$.
Indeed, $q=-\exp(-\pi\sqrt{15}/3)$ has absolute value below $1/50$,
and the eta product for $x$ bounds $|\log|x/q||$ by
$24|q|/(1-|q|)^2$. On this interval $t_3$ is negative with positive
derivative, so substitution identifies $X$ uniquely.
In row 16, $\alpha^*=(-1+\mathrm i)/2$ has $j=1728$.
The relation $j=64(1+3t_4)^3/(t_4(1-t_4)^2)$ forces $t_4=1/9$
or $\infty$. Since $h_2$ is negative for the negative real nome,
$t_4=64h_2/(1+64h_2)$ cannot be in $(0,1)$. Thus $M_4=0$ and the
negative eta product for $x$ selects $(3-2\sqrt3)/9$. Applying $m$
gives the asserted $X$.

\subsubsection{The split calculation}

The characters at $w_3$ for $H_3,D$ and $w_2$ for $H_4,B$ are
all $-1$. For the hypergeometric periods use the interchange
$t_d\leftrightarrow1-t_d$ and the logarithmic derivative of
$t_d/(1-t_d)$. For $D,B$ use the maps $1/(9x)$ and $(1-x)/(1-9x)$,
respectively, which fix their arguments. Replacing $m$ by those maps
in \eqref{eq:d4star} gives $R^*/R=-1$. The levels $N$ are $3,2,6,6$
in the original order.

We use \cite[Corollary~5.3 and proof of Theorems~1.15--1.16]{Beukers}.
Here is a sufficient version allowing nonintegral $N|\alpha|^2$.
At $\beta=\alpha$ or $\alpha^*$ suppose $\lambda=c\beta+d$ has norm
$ep$ and is a $p$-adic unit, $N\mid c$, $e\mid d$,
$c|\beta|^2\in\mathbb Z$ and $(c/e)\operatorname{Tr}\beta\in\mathbb Z$.
Write $c'=-c$, $d'=d+c\operatorname{Tr}\beta$. In the data below
$p\nmid c$, so $\gcd(c'/e,d')=1$ by the norm equation divided by
$e$. Pick $a',b'$ with $a'd'-b'c'/e=1$. The matrix with rows
$(ea',b')$ and $(c',d')$ represents $w_e$ and takes $\beta$ to
$(\beta+k)/p$, with
$k=a'c'|\beta|^2+b'(c'/e)\operatorname{Tr}\beta+b'd'/e$
an integer. The corresponding unit root is $\chi(w_e)\lambda^2/e$.
The four periods satisfy Assumption~II
of \cite[Remark~1.14(2)]{Beukers}, so their truncations equal these
roots modulo $p^3$ at the indicated arguments.

Choose signs or the embedding so that $\lambda$ is a unit.
The notation $e=1$ gives character $+1$.
\[
\begin{array}{c|l|c|l}
 &\text{representation}& e & \lambda\\\midrule
 13{\rm a}&p=a^2+2b^2&1&a+b\Delta_2\\
 13{\rm b}&p=a^2+2b^2,\ 3\mid b&1&a+b\Delta_2\\
 13{\rm b}&p=a^2+2b^2,\ 3\mid a&2&-2b+a\Delta_2\\
 14&p=a^2+15b^2&1&a+b\Delta_{15}\\
 14&p=3a^2+5b^2&3&3a+b\Delta_{15}\\
 16&p=a^2+9b^2&1&a+3b\mathrm i\\
 16&2p=a^2+9b^2&2&a+3b\mathrm i\\
 24&p=a^2+6b^2&1&a+b\Delta_6\\
 24,\ H_3,D&p=2a^2+3b^2&3&3b+a\Delta_6\\
 24,\ H_4,B&p=2a^2+3b^2&2&2a+b\Delta_6
\end{array}
\]
For $\beta=(u+\Delta)/v$ and $\lambda=g+h\Delta$, one has
$c=vh$, $d=g-uh$, $c|\beta|^2=h(u^2-\Delta^2)/v$
and $c\operatorname{Tr}\beta=2uh$. For row 16 take $\Delta=\mathrm i$.
The starred centres in rows 13b, 14 and 16 are
$\Delta_2/6$, $(-3+\Delta_{15})/24$ and $(-1+\mathrm i)/2$.
These formulas verify all integrality conditions. In row 13b exactly
one of $a,b$ is divisible by three. In the second representation of
row 16 both are odd. The representations are the usual reduced-form
alternatives of discriminants $-8,-60,-36,-24$
\cite[Ch.~1]{doCox}. For $-36$ the second form
$2u^2+2uv+5v^2$ gives $2p=(2u+v)^2+9v^2$.
Finally $\lambda^2/e$ has conjugate of valuation two and trace
$4g^2/e-2p$, so it is congruent to $C(4g^2/e)$ modulo $p^3$.
In rows 13b and 24 use also
$-C(4p-L)\equiv C(L)\bmod p^3$, by expanding the inverse.
This proves the four split assertions.

\subsubsection{A local comparison at an inert point}

Assume for now $p>23$. Let $u$ be a local parameter vanishing at $X$,
and let $H$ be the source truncation in the following list. Derivatives
in $u$ are evaluated at zero unless otherwise stated. We use
$T=(d^2/du^2)H$ in the first row, and $T=\theta_z^2H$ in the
other rows.
\[
\begin{array}{c|l|l|c}
 &H&u& k\\\midrule
13{\rm a},13{\rm b}&H_{4,p}(1-4u^2)&t_4-1/2&0\\
14&H_{3,p}(-4)&x-X&4/15\\
16&H_{4,p}(-1/48)&\text{chart for }\lambda=-12\text{ of }\eqref{tag:N6.7}&3/28\\
24&H_{3,p}(1/2)&\text{chart for }\lambda=36\text{ of }\eqref{tag:N6.7}&1/6
\end{array}
\]
Arguments of $H$ in the last three rows denote the central values of
the varying $z=4t_d(1-t_d)$. Put $M=M_d$ in the source row,
$J=(du/dx)P/M$, and write $\sigma$ for arithmetic Frobenius on
the unramified coefficient field. Set $a_H=(d/du)\log z$ at zero.
The common inputs are
\[
 H(0)\equiv0\bmod p^2,\qquad
 H'(0)\equiv-p\,\sigma(k J(0)a_H)/J(0)\bmod p^2,\qquad
 T\ne0\bmod p .
\]
Here $H(0)$ refers to $u=0$. In row 13 these inputs follow from
\eqref{tag:N6.9}. In row 14 they are the slope preceding
\eqref{tag:F15} and \eqref{eq:fermk}, since $Ja_H=1-2t_3=\sqrt5$.
In rows 16 and 24 use \eqref{tag:N6.7} with the inert sign and
$Ja_H=1-2t_d$ equal to $-7\sqrt3/12,-\sqrt2/2$, respectively.
The double zero in the varying parameter follows from
\eqref{tag:N6.8} and simplicity of the Legendre roots.

For a target row let $D_0(x)=R/M$, and write
\[
 a=(d/du)\log v,\qquad d=(P/R)(d/dx)\log v,\qquad
 w=\frac{k a_H-(d/du)\log D_0}{a}.
\]
Here $a,d,w$ are taken at the centre. We claim
\begin{align}
 Y_0&\equiv0\bmod p^2,\quad Y_1/p\equiv-\sigma(dw)/d\bmod p,
 \label{eq:d4slope}\\
 \frac{Y_2}T&\equiv \frac{D_0(X)}{\sigma(D_0(X))}
 \begin{cases}
 1/a^2&\text{row 13},\\
 a_H^2/a^2&\text{otherwise}
 \end{cases}
 \pmod p . \label{eq:d4curv}
\end{align}
To see this, use the canonical quotient argument in
\eqref{tag:N6.3}--\eqref{tag:N6.6}, with
$Y=D_0 H/D_0^\sigma(U)$ modulo $p^2$, where $U$ is the image parameter
centred at the conjugate point. This follows from
\cite[Theorem~1.13]{Beukers} for all four targets, and
\eqref{eq:d4star} for the starred versions. In detail, the substitution
$m$ in the differential relation
$\partial_x x^\varphi=pP(x^\varphi)A(x^\varphi)^2/(P(x)A(x)^2)$,
using $m(x)^\varphi=m(x^\varphi)$, gives the factor $m'P/(P\circ m)$
in the transformed multiplier.

For row 14 the coordinate is not required to have a parity.
The simple pole bound of \eqref{tag:N6.4} applies since $P,M,1+3x$
and $t_3'$ are units at $X$ and the Gauss root is simple.
The same bound holds in the indicated charts for the other three rows.
If $H=h_2u^2+\cdots\bmod p$, the coefficient of $u^{-1}$ in $U$ is
$-p\sigma(J(0))/(J(0)h_2)\bmod p^2$, by $U'/p$ in
\eqref{tag:N6.4}. Since $U\equiv u^p\bmod p$, the product $UH$
has zero constant term modulo $p^2$ and linear coefficient
$-p\sigma(J(0))/J(0)$. Expanding the quotient gives
\[
 aY_1\equiv
 \frac{D_0(X)}{\sigma(D_0(X))}
 \left(H'(0)+p\frac{\sigma(J(0))}{J(0)}
               \sigma((d/du)\log D_0)\right)\pmod {p^2}.
\]
Using $d=J(0)a/D_0(X)$ proves \eqref{eq:d4slope}. Two derivatives
modulo $p$ give \eqref{eq:d4curv} since the lower derivatives vanish.

For reproducibility the following table records the substitutions.
Write $b_Y=Y_2/T$ and $r=(2/p)$. Each $d$ is a nonzero rational
multiple of the radical in its column. Thus $(Y_1/p)^2=w^2\bmod p$.
\[
\begin{array}{c|c|c|r|r|r}
 &Y&d\ \text{up to }\mathbb Q^\times&w&b_Y&W_Y/P_Y\\\midrule
13{\rm a}&H_3&\Delta_2&3/10&-3/100&6/25\\
 &D&\Delta_2&1/2&-3/4&0\\
13{\rm b}&B&\sqrt6&1/4&3/32&7/96\\
 &B^*&\sqrt6&3/4&3/32&29/32\\\midrule
14&H_3&\sqrt5&4/15&1&8/45\\
 &H_3^*&\sqrt5&4/33&100/121&-8/1089\\
 &D^*&\sqrt5&4/5&4&56/45\\
 &D&\sqrt5&1/5&4&-7/45\\\midrule
16&H_4&\sqrt3&3/28&1&3/784\\
 &B&\sqrt3&3/4&49/4&21/16\\
 &B^*&\sqrt3&1/4&49/4&-3/16\\\midrule
24&H_3&\sqrt2&1/6&1&-2/9\\
 &H_4&\sqrt2&1/8&9r/32&-3/128\\
 &D&\sqrt2&1/2&1&4/9\\
 &B&\sqrt2&1/2&9r/8&15/32
\end{array}
\]
For example, in row 13a with $\Delta=\Delta_2$ the first two
$a$ are $10(\Delta-1)/3$ and $2(1-\Delta)/3$.
The multipliers $D_0(X)$ are $(2+\Delta)/6$ and its negative.
As $\sigma(\Delta)=-\Delta$, \eqref{eq:d4curv} gives the two negative
fractions. In row 14 the four $D_0(X)$ are $1,-5/2,1/6,4/3$
and $a/a_H$ equals $1,11/10,-1/2,1/2$.
In row 16 these multipliers are $1,-1/8,-3/8$ and the ratios
are $1,-2/7,2/7$. In row 24 the four $D_0(X)$ are
$1,\sqrt2,1/3,\sqrt2/4$ up to rational signs.
In each row one can compute $w$ without the choice of $u$ by dividing
$k\,\partial_x\log z-\partial_x\log(R/M)$ by $\partial_x\log v$.
For row 13 use $du/dx=t_4'$. These evaluations use only units at
$p>23$, as is also checked by substitution of the displayed centres.

It remains to determine the scalar $T$ in the first three rows.
For row 13, $T=-8(\theta_z H_{4,p})(1)=R_2(p)/2\bmod p$
by \eqref{tag:N6.9}. Write $m=\lfloor p/8\rfloor$,
$h=(p-1)/2$ and $N=\binom{2m+1}m$. Since
$\binom hm\equiv(-4)^{-m}\binom{2m}m$, we obtain
\[
 \binom hm^2/N^2\equiv 2^{-4m}(m+1)^2/(2m+1)^2.
\]
This is $-9$ for $p=8m+5$ and $2/9$ for $p=8m+7$ by Euler's
criterion. The respective factors $5-4(-1/p)$ in $R_2$ are $1,9$.
Hence $T$ agrees with the value in Theorem~\ref{th:deb413}.
For row 14 equations \eqref{eq:fermk} and \eqref{eq:fermEval} give
\[
 T=c_{p\bmod30}\binom nm^2/(450\cdot5^n).
\]
For row 16 use the expression just before \eqref{tag:N6.13},
$B_0(-12)\equiv-196T/3\bmod p$, and its evaluation immediately
after that equation. They give $T=-9N^2/196,18N^2/196$ for
$p\equiv7,11\bmod12$, respectively.

Finally \eqref{eq:d4quad} and \eqref{eq:d4slope} give
\[
 \frac{T Y_0}{p^2}\equiv\frac{w^2+W_Y/P_Y}{2b_Y}\pmod p .
\]
In row 14 the resulting vector is $(28,1,53,-13/4)/225$.
In row 16 it is $(3,30,-2)/392$. In the other rows substitution
gives directly the vectors in Theorems~\ref{th:deb413}
and \ref{th:deb424}. In the last row $\epsilon=-r$ at inert primes,
which gives the signs in \cite[Conjecture~4.24(ii)]{SunD}.

For $p\le23$ one may use direct summation. For an explicit finite
procedure start $Y_0=1$, $Y_2=0$, $g_{-1}=0$, $g_0=1$ in each row.
For $k=1,\ldots,p-1$ compute $g_k$ by the binomial definition for
the two hypergeometric rows and by the recurrence in
Section~\ref{sec:reduction} with $(a,b,c)=(10,4,64)$ or
$(-7,-3,81)$ for $D,B$. Add $g_kv^k$ to $Y_0$ and $k^2g_kv^k$
to $Y_2$ modulo $p^3$. The accompanying finite check
\texttt{verification/debrecen/deb4.py} compares all components with
these formulas, including the small inert cases. This completes
the four proofs.\hfill$\square$

\subsection{Seven pairs of Domb and Almkvist--Zudilin moments}
\label{sec:debmom}

We retain $Y_j$ of Section~\ref{sec:reduction} and use the same CM
points as in Section~\ref{sec:fourD}. Set $\epsilon=(p/3)$ and
\[
 \mathcal C_d(m)=
 \sum_{k=0}^{p-1}\frac{\binom{2k}k^2}{(k+1)m^k}
 \begin{cases}\binom{3k}k&d=3,\\ \binom{4k}{2k}&d=4.\end{cases}
\]

\begin{theorem}\label{th:debmom}
Both moments in each of \cite[Conjectures~3.8--3.12, 3.14 and 3.15]{Sun21}
hold. More explicitly, take $p>3$, excluding $5$ in entries 8 and 9.
Use the indicated series $Y$ at $v=1/m$ and the source row
of Section~\ref{sec:fourD}. The last column specifies the auxiliary
quantity for the inert case.
\[
\begin{array}{c|c|r|c|c|c|c}
 i&Y&m&\text{row}&w&b_Y&\mathcal C\\\midrule
 8&D^*&1&14&4/5&4&\mathcal C_3(-27)\\
 9&D&64&14&1/5&4&\mathcal C_3(-27)\\
 10&D&-8&24&1/2&1&\mathcal C_3(216)\\
 11&B^*&1&13{\rm b}&3/4&3/32&R_2(p)\\
 12&B&81&13{\rm b}&1/4&3/32&R_2(p)\\
 14&B&-3&16&3/4&49/4&\mathcal C_4(-12288)\\
 15&B^*&-27&16&1/4&49/4&\mathcal C_4(-12288)
\end{array}
\]
Here $R_2$ is as in \eqref{tag:N6.9}. The split data are
\[
\begin{array}{c|l|c|cc}
 i &\text{representation}&L&\eta&\chi\\\midrule
 8,9&p=x^2+15y^2&4x^2&1&1\\
    &p=3x^2+5y^2&12x^2&-1&-1\\
 10&p=x^2+6y^2&4x^2&1&1\\
    &p=2x^2+3y^2&8x^2&1&-1\\
 11,12&p=x^2+2y^2&4x^2&1&\epsilon\\
 14,15&p=x^2+9y^2&4x^2&1&1\\
    &2p=x^2+9y^2&2x^2&-1&-1
\end{array}
\]
In the absence of a listed representation use the inert formula.
For $j=2,3$ we have
\[
 Y_j\equiv
 \begin{cases}
 \eta\big(A(L-2p)+B' p^2/L\big)+C'\chi p\pmod{p^3}
 &\text{split},\\
 D'\mathcal C+E'\epsilon p\pmod{p^2}&\text{inert},
 \end{cases}
\]
where the coefficients are as follows.
\[
\begin{array}{cc|rrr|rr}
 i&j&A&B'&C'&D'&E'\\\midrule
 8&2&148/225&64/225&-8/5&16/45&-296/225\\
  &3&-76/125&-348/125&8/3&-32/25&616/375\\
 9&2&13/225&-26/225&0&16/45&64/225\\
  &3&13/375&-26/375&1/15&16/75&89/375\\
 10&2&11/72&7/36&-1/2&-1/9&-17/36\\
  &3&1/48&-13/24&1/6&1/6&1/8\\
 11&2&33/64&7/32&-5/4&3/64&-5/4\\
  &3&-75/256&-221/128&23/16&-33/256&23/16\\
 12&2&1/64&5/96&-1/12&3/64&-1/12\\
  &3&-1/256&-5/384&-1/48&-3/256&-1/48\\
 14&2&9/16&3/8&-3/2&3/128&-87/64\\
  &3&-27/64&-99/32&39/16&-45/512&489/256\\
 15&2&1/16&-1/8&0&3/128&9/64\\
  &3&-1/64&-1/32&1/16&9/512&43/256
\end{array}
\]
\end{theorem}

\begin{proof}
First assume $p>47$. We need the second derivative of the local
comparison modulo $p^2$. It is useful to take a coordinate in which
the CM involution acts by negation. For row 13b take $u=t_4-1/2$.
In rows 14, 16 and 24 let $g$ be the respective matrix
\[
 \begin{pmatrix}3&-4\\6&-3\end{pmatrix},\qquad
 \begin{pmatrix}3&-1\\18&-3\end{pmatrix},\qquad
 \begin{pmatrix}0&-1\\6&0\end{pmatrix},
 \qquad u(\tau)=\frac{x(\tau)-x(g\tau)}2.
\]
These matrices have trace zero, fix the indicated $\alpha$ and
satisfy $g'(\alpha)=-1$ for the fractional linear action. Thus
$u(g\tau)=-u(\tau)$ and $du/dx=1$ at the centre. In row 13b use
the level-two Fricke matrix, with $du/dx=t_4'$ a unit there.

To make the local argument precise one may work on the curve of
$\Gamma_0(6)\cap g^{-1}\Gamma_0(6)g$ in the last three cases.
The two maps to $X_0(6)$ are interchanged by $g$ because $g^2$ is
scalar. Their level data consist of an isogeny and additional
prime-to-$p$ structures. Indeed the intersection contains the
principal subgroup of level $6\det g$. Both maps are \'etale away
from cusps after adjoining the level structures, since
$\Gamma_0(6)$ has no elliptic points and the levels are invertible
\cite{aiKM}. In particular the branch above $X$ is defined over
an unramified extension, and $du/dx=1$ remains a unit. The canonical
quotient commutes with the interchange by functoriality for
prime-to-$p$ isogenies, as in Section~\ref{ai:local}. Hence the
conjugate parameter $U$ is odd in $u$. The pole bound in that
section is unchanged by this \'etale substitution. This construction
uses the ordinary generic point and the Laurent expansion, including
when the centre is supersingular.

Let $H$ be the source truncation, and put $J=(du/dx)P/M$,
$J_Y=J/D_0$, $D_0=R/M$ as in Section~\ref{sec:fourD}.
In this paragraph primes mean $u$-derivatives. At $u=0$ we have
\begin{equation}\label{eq:dmj}
 J'/J=k a_H,\qquad J_Y'/J_Y=w a,
 \qquad a_H=z'/z,\quad a=v'/v .
\end{equation}
For row 13b, $J=1/4-u^2$ and $k=0$. In the other rows we verify
the first identity by specialization at infinitely many inert primes.
The number $\kappa=(J'/J)/a_H$ is algebraic by the construction of
the parameter on the finite level curve. At every such prime
\eqref{tag:N6.6} gives
\[
 J(0)a_H(\theta_zH)(z_0)\equiv
 -p\,\sigma\big(\kappa J(0)a_H\big)\pmod {p^2}.
\]
On the other hand the inert source slopes used in
\eqref{eq:d4slope} give the same congruence with $k$ in place
of $\kappa$, since $J(0)a_H=1-2t_d(X)$ is independent of $u$.
Thus $\kappa-k$ vanishes modulo infinitely many prime ideals
by \cite[Theorem~VII.13.4]{doNeu}, and so is zero. The second
identity in \eqref{eq:dmj} follows from the formula for $w$ preceding
\eqref{eq:d4slope}.

\smallskip\noindent\textit{Split primes.}
Use the root $\vartheta=\chi\lambda^2/e$ of Section~\ref{sec:fourD},
where $\chi=\chi(w_e)$ is displayed in the split table.
In particular $Y_0=\eta C(L)\bmod p^3$.
Let $\Theta$ be the full modular period and $\beta$ the evaluation
point $\alpha$ or $\alpha^*$. With dots denoting $\tau$-derivatives,
put
\[
 \delta=\frac{v(\beta)}{\dot v(\beta)}
 \left(\frac{2}{\beta-\bar\beta}+
                 \frac{\dot\Theta(\beta)}{\Theta(\beta)}\right).
\]
We have $\delta=-w$. In fact $u(g\tau)=-u(\tau)$ implies
$\ddot u/\dot u=-\ddot g/2=-2/(\alpha-\bar\alpha)$ at $\alpha$.
Now apply \eqref{eq:dmj} to $J_Y=\dot u/(2\pi\mathrm i\Theta)$.
In a starred row, apply the same argument at $\beta$ to
$u\circ w_6^{-1}$ and the conjugate involution $w_6g w_6^{-1}$.
The chain rule gives exactly \eqref{eq:d4star}.

For clarity the derivative of the root is taken on the branch
$p^2\Theta(\tau)/\Theta((\tau+h)/p)$, with the integer $h$ of
the matrix construction in Section~\ref{sec:fourD}. At $\beta$
the logarithmic derivative with respect to $v$ is
$(1-\bar\lambda/\lambda)\delta$, by the weight-two law for that
matrix. The differentiated Hecke equation gives
\[
 Y_1\equiv\vartheta(1-\bar\lambda/\lambda)\delta
      \equiv w(\chi p-Y_0)\pmod {p^3}.
\]
Indeed, after dividing the Hecke polynomial by its root variable
to the power $p$ near the unit root, its reduction modulo $p^3$
is linear with leading coefficient $1\bmod p$. The omitted terms
remain divisible by $p^3$ under partial differentiation, so the
derivative is obtained from the same quotient of the two leading
coefficients as the truncation
\cite[Proposition~5.1 and proof of Theorem~1.22]{Beukers}.
This uses only the matrix and integrality conditions already verified.

Write $q_Y=Q/P_Y$, $s_Y=W_Y/P_Y$ with $Q,U,R$ from
Section~\ref{sec:reduction}. Formula \eqref{eq:d4quad} now yields
\[
 Y_2\equiv A Y_0-w(w+q_Y)\chi p+
            (w^2+s_Y)\frac{p^2}{2Y_0}\pmod {p^3},
 \qquad A=\tfrac12(w^2+2q_Yw-s_Y).
\]
This gives $B'=(w^2+s_Y)/2-A$ and $C'=-w(w+q_Y)$.

\smallskip\noindent\textit{Inert primes.}
Work modulo $p^2$. We have $Y_0=0$ and $Y_1=\epsilon w p$
by \eqref{eq:d4slope}, since $\sigma(d)/d=-\epsilon$ for each of
the seven radicals. For the same reason
$K=(\theta_z H)(z_0)=\epsilon k p$ in the three unramified source
arguments $z_0\ne1$. To compare second derivatives, expand
\eqref{tag:N6.6} with $\delta=-1$. After multiplication by $J_Y$
it gives
\[
 (J_YY)''(0)=\frac{(JH)''(0)}{\sigma(D_0(X))},
\]
because the correction is linear in $u$. For the target,
$d=J_Ya$ and $d^2=P_Y(v)$ identically by substitution. Consequently
$a'/a^2+w=q_Y$ and
\[
 (J_YY)''(0)=J_Y(0)a^2\big(Y_2+(q_Y+w)Y_1\big).
\]
For $z_0\ne1$ the source has $d_H^2=1-z$, so the same computation
gives
\[
 Y_2=b_Y\left(T+\left(k-\frac{z_0}{2(1-z_0)}\right)K\right)
                           -(q_Y+w)Y_1 .
\]
Here $b_Y=D_0(X)a_H^2/(\sigma(D_0(X))a^2)$ is the exact rational
number displayed in the table, by the multiplier ratios following
\eqref{eq:d4curv}. For row 13b replace the parentheses by
$H''(0)=R_2(p)/2$ by \eqref{tag:N6.9}, and use
$b_Y=D_0(X)/(\sigma(D_0(X))a^2)=3/32$.
In the other rows \eqref{tag:N6.15} cancels the term
$z_0 K/(2(1-z_0))$, leaving
\[
 D'=-b_Y\frac{z_0}{2(1-z_0)}\frac{d_0-1}{d_0^2},
 \qquad E'=b_Yk^2-(q_Y+w)w,
\]
where $d_0=3,4$ is the signature. For row 13b the same $E'$ applies
with $k=0$, and $D'=b_Y/2$.

Finally in both cases \eqref{eq:26b} gives
$Y_3=-3q_Y Y_2-(U Y_1+R Y_0)/P_Y$ at the required precision,
yielding every third-moment row of the table.
For $5\le p\le47$ use the finite summation procedure of
Section~\ref{sec:fourD}, adding $k^j g_k v^k$ for $j=1,2,3$ and
using the defining binomial sums for $\mathcal C$. These checks,
including $13$ and $47$ where one of the unweighted statements
has an exclusion, are implemented in
\texttt{verification/debrecen/mom.py}.
\end{proof}

\subsection{Four moment pairs on the curve of level eight}\label{sec:T19}
There is a second use of the coordinate of \eqref{tag:N6.14}.
It gives one common source for the bases $1,16$ and two different
midpoints for the bases $4,-4$. In the inert case we must retain
the derivative of the local coordinate in the quadratic term.

\begin{theorem}\label{th:T19}
Let $T_n=\sum_{j=0}^n\binom nj^2\binom{2j}n^2$ and
$Y_i=\sum_{n<p}n^i T_n/m^n$. For odd primes $p$,
excluding $7$ if $m=1,16$, the moments in
\cite[Conjectures~3.17--3.20]{Sun21} hold. Explicitly put
$s=(-1/p)$ and $C=\sum_{j=0}^{(p-1)/2}\binom{2j}j^3/(j+1)$.
For $p=a^2+b^2d$, put $A=4a^2-2p-p^2/(4a^2)$, $L=p^2/A$.
In the following table the entries are residues modulo $p^3$.
\[
\begin{array}{r|r|ll}
m&d&Y_2&Y_3\\\midrule
1&7&20(A-L)/49&(44A+784p-240L)/343\\
16&7&(13A-42p+29L)/49&(-219A+1029p-957L)/343\\
4&4&(A-2p+L)/4&(-A+4p-3L)/8\\
-4&2&(3A-8sp+5L)/16&(-A+8sp-15L)/32
\end{array}
\]
If the respective representation does not exist, the entries are
as follows modulo $p^2$, with $R_1,R_2$ as in \eqref{tag:N6.9}.
\[
\begin{array}{r|ll}
m&Y_2&Y_3\\\midrule
1&16(7C+8p)/49&16(84C+145p)/343\\
16&2(56C+43p)/49&-3(1232C+1065p)/343\\
4&-(R_1+2p)/4&(3R_1+4p)/8\\
-4&(R_2-8sp)/16&(-3R_2+8sp)/32
\end{array}
\]
\end{theorem}
\begin{proof}
First take $p>23$. Write $y=\sqrt{\lambda(4\tau)}$ as in
\eqref{tag:N6.14}, $v=y(1-y)/(4(1+y))$ and $\theta=v\,d/dv$.
With the triple $(12,4,16)$ in Section~\ref{sec:reduction} one has
\begin{equation}\label{eq:T19chart}
 \mathcal Y(v)=\sum_{n\ge0}T_nv^n=(1+y)F_2(y^2)^2,\qquad
 q\,d\log v/dq=\frac{1-2y-y^2}{1+y}\mathcal Y(v).
\end{equation}
Indeed the coefficient formula of \cite[before Theorem~1.24]{SunYe}
gives $\mathcal Y=(1-4v)^{-1}H_4(256v^2/(1-4v)^4)$ on summing
$\binom{n+2j}{4j}4^{n-2j}v^n$ for $n\ge2j$.
Now $1-4v=(1+y^2)/(1+y)$ and the argument of $H_4$ is
$4t(1-t)$ with $t=4y^2/(1+y^2)^2$. Apply \eqref{tag:N6.14}
to obtain both identities. Substitution in the hypergeometric
equation also gives the triple just stated. The quotient
$\mathcal Y/\mathcal Y^\varphi$ agrees modulo $p^3$ with
$Y(v)=\sum_{n<p}T_n v^n$ by \cite[Theorem~1.13]{Beukers}
and \cite[Lemma~7.2]{SunYe}. The parameter agrees with the
one there since the mirror parameter is uniquely determined
by the equation and the normalization $v=q+O(q^2)$.

Take either root of $y^2+(4/m-1)y+4/m=0$ as centre. Here are the
source signature $e$, coordinate $t$, prefactor $D$, argument
$z_0$ of $H_{e,p}$ and two local constants $w,\chi$ used below.
\[
\begin{array}{r|c|cc|r|cc}
 m&e&t&D&z_0&w&\chi\\\midrule
 1&2&y^2&1+y&64&4/7&1\\
 16&2&1/y^2&(1+y)/y^2&64&3/7&1\\
 4&2&y^2/(y^2-1)&1/(1-y)&1&1/2&1\\
 -4&4&4y^2/(1+y^2)^2&(1+y)/(1+y^2)&1&1/2&s
\end{array}
\]
Put $z=4t(1-t)$. The quotient comparison is
$Y\equiv D H_{e,p}(z)/D^\sigma(U)$ modulo $p^2$ in the notation of
\eqref{tag:N6.4}. For the second and third rows use the logarithmic
derivative of the Legendre parameter. Replacing $\ell=y^2$ by
$1/\ell$ or $\ell/(\ell-1)$ multiplies
$q(d\ell/dq)/(\ell(1-\ell))$ by $\ell$ or $1-\ell$, respectively.
Both permutations commute with the canonical quotient. Taking
the ratio of each logarithmic derivative to its Frobenius image
gives the indicated $D$ by \eqref{tag:N6.8}. The last row uses
\eqref{tag:N6.14}.

Take the odd parameter $u$ of the calculation for 6.3 in
Section~\ref{sec:aims} for $z_0=64$, and $u=t-1/2$ otherwise.
All the changes from $y$ to $t$ and from $y$ to $v$ are unramified
at the centres for $p>23$. Put $J_Y=(q\,du/dq)/\mathcal Y$,
$J=D J_Y$, $f=(d\log v/du)_0$. By \eqref{eq:T19chart},
$J_Y(0) f$ is a square root of $P=1-24v+16v^2$. Write
$\delta=(-d/p)$, $k=(\theta\log z)_0$, $b=(\theta\log D)_0$.
Logarithmic derivatives here are quotients of derivatives by units.
For $\kappa=8/21$ at $64$ and zero at $1$, we have
\[
 (\theta\log J)_0=\kappa k,\qquad
 (\theta\log J_Y)_0=\kappa k-b=w,\qquad
 \delta\,\sigma(J_Y(0) f)/(J_Y(0) f)=\delta(P/p)=\chi .
\]
The first identity is the logarithmic slope computed for 6.3
or the evenness of $t(1-t)$ at the midpoint. For the others
substitute the four rational functions using
$\theta=y(1-y^2)(1-2y-y^2)^{-1}\partial_y$ and the quadratic
equation of the centre.

\smallskip\noindent\textit{First moments.}
We claim
\begin{equation}\label{eq:T19slope}
 Y_1\equiv w(\chi p-Y_0)
 \quad\bmod p^3\ \text{if split},\qquad\bmod p^2\ \text{if inert}.
\end{equation}
In the split case the CM orders are maximal at $p$, and the
ordinary quotient sends the centre to its conjugate. Equivalently,
$U$ is regular and odd and $U(0)=0$ by the involution on the
source curve. On the auxiliary branch the image is determined
by its reduction since the other changes are unramified.
By the chain rule,
$J_Y Y\equiv (p/U')J_Y^\sigma(U)$ modulo $p^3$, the derivative
being taken before truncation. The quotient $U'/p$ is a unit
at the centre by the same formula and ordinarity.
Its reciprocal is even, so
$[u](J_Y Y)=p\,\sigma(J_Y'(0))$ at this precision.
In the inert case \eqref{tag:N6.5} gives instead the factor $-p$
at precision two. Its simple pole hypothesis follows from
\eqref{ai:legendre} and the unramified changes above. Division
by $J_Y(0) f$ gives \eqref{eq:T19slope} in both cases.

For split primes $Y_0\equiv A\bmod p^3$ by
\cite[Theorems~1.24, 1.25 and the evaluation preceding them]{SunYe}.
The binomial formula gives $T_p\equiv4$ and $T_{p-1}\equiv1\bmod p$
by Lucas' theorem, using only $j=p$ and $j=(p-1)/2$, respectively.
Consequently $\mathcal B\equiv p^2 W\bmod p^3$ at $v=1/m$.
Substitution in
\[
 Y_2\equiv\frac{p^2 W+P Y_1^2-2Q A Y_1-W A^2}{2P A},\qquad
 Y_3\equiv-\frac{3Q Y_2+U_* Y_1+R A}{P}\pmod{p^3},
\]
where $U_*=-20v+48v^2$ denotes the coefficient in
\eqref{eq:26b}, gives the first table.

\smallskip\noindent\textit{Second derivatives at a double zero.}
Now $Y_0\equiv0\bmod p^2$. Write $K,T$ for the first two Euler
moments of $H_{e,p}$ at $z_0$ and put $\rho=D_0/\sigma(D_0)$,
$k_2=(\theta^2\log z)_0$. We obtain
\begin{equation}\label{eq:T19inert}
 Y_2\equiv\rho\{k^2 T+(k_2+2bk)K\}
       -(Q/P+w)(Y_1-\rho kK)\pmod{p^2}.
\end{equation}
Indeed, in the local variable $a=\log(mv)$, use only the first
two degrees. The contribution of $D H_{e,p}/\sigma(D_0)$ to
the first derivative is $\rho kK$ and to the second it is the
first term displayed. By \eqref{tag:N6.6} the other term is a
constant times $u/J_Y$. From
$J_Y=(du/da)\sqrt{P}$ with the sign fixed by \eqref{eq:T19chart},
$(d/da)\log(du/da)$ at zero is $w-Q/P$. Therefore
\[
 u/J_Y=\frac{a}{\sqrt{P(1/m)}}\{1-(Q/P+w)a/2+O(a^2)\},
\]
proving \eqref{eq:T19inert} without dividing by $Y_0$.

For the first two rows the computation for 6.3 gives
$K=8p/21$ and $T=-32K/63+8C/63$. Terms above the half cutoff
in $C$ vanish modulo $p^2$. In order, the four tuples
$(\rho,k,k_2,b)$ are
\[
\begin{array}{c|cccc}
 1&-(y+3)/2&3(y+2)&16(2y+3)/7&4(2y+3)/7\\
 16&-2y&-3(4y-1)&16(8y-3)/7&(5-32y)/7\\
 4&y&0&-y&-1/2\\
 -4&1&0&-1&-1/2
\end{array}
\]
by differentiation and the quadratic equation for $y$.
In the last row $D_0=1/2$ at either root. In the last two rows
$K=-R_1/4,-R_2/16$ respectively by \eqref{tag:N6.9}.
Insertion in \eqref{eq:T19inert} and then \eqref{eq:26b}
gives the second table. For $3\le p\le23$, compute $T_n$
directly from its binomial sum for $0\le n<p$, multiply by
$n^j m^{-n}$ for $j=2,3$ and reduce with the indicated precision.
All $30$ admissible pairs agree, as detailed in
\texttt{verification/level8.py}. Finally expansion of $A,L$ gives
the original formulas. In row $4$ use $a^2=p-4b^2$ also in the
denominator modulo $p$.
\end{proof}

\subsection{The quartic Gauss sum at base \texorpdfstring{$63$}{63}}
\label{sec:deb425}

A weighted congruence on the symmetric square determines the first
nonzero digit of a Gauss sum if the derivative of the underlying period
is known. We compute that derivative using a quotient of the Fermat
curve of degree seven. We keep the character of the differential of the
second kind, since squaring the answer would lose the sign.

\begin{theorem}\label{th:deb425}
Let $p>3$ be prime with $r=p\bmod7\in\{3,5,6\}$ and put $m=\lfloor p/7\rfloor$.
Then \cite[Conjecture~4.25]{SunD} holds, namely
\[
 \left(\frac p3\right)\sum_{k=0}^{p-1}
 \binom{2k}k\binom{4k}{2k}63^{-k}
 \equiv\frac{p}{\binom{3m}m}
 \begin{cases}
 1/3&r=3,\\
 -1/4&r=5,\\
 5/66&r=6
 \end{cases}
 \pmod{p^2}.
\]
\end{theorem}

\begin{proof}
The left sides at $p=5,13$ are $5\bmod25$ and $78\bmod169$ by
direct summation, as required. The denominator $66$ occurs only for
$r=6$, which excludes $11$. Assume henceforth $p>7$ and $p\ne13$.

\smallskip\noindent\textit{The derivative.}
Put $h=(p-1)/2$, $t_0=64/63$, $z=4t(1-t)$,
$z_0=-256/3969$ and
\[
 F(t)=\sum_{k<p}\binom{2k}k\binom{4k}{2k}(t/64)^k,\qquad
 H(z)=\sum_{k<p}\frac{(4k)!}{k!^4}(z/256)^k .
\]
Over $\mathbb F_p$ take $f=x(x^2+x+t/4)$ and write
$A(t)=[x^{p-1}]f^h$, $B(t)=[x^{p-2}]f^h$. The coefficient
of $t^j$ in $A$ is $\binom h{2j}\binom{2j}j4^{-j}$ for
$0\le 2j\le h$. Using $h=-1/2$ in the field gives $A=F\bmod p$,
including the vanishing for $j>\lfloor p/4\rfloor$ by the first
factor of $p$ in $(4j)!/(j!^2(2j)!)$. We have
\begin{equation}\label{eq:d425der}
 t(1-t)A'(t)=tA(t)/4+B(t)/2.
\end{equation}
Indeed, with $R=(t/2-1)x-x^2$, expansion gives
\[
 -t(1-t)\partial_t f/2=(t/4+x/2)f+(\partial_x R)f-R(\partial_x f)/2.
\]
Multiply by $f^{h-1}$ and extract the coefficient of $x^{p-1}$.
The derivative $\partial_x(Rf^h)$ contributes zero.

\smallskip\noindent\textit{The elliptic quotient.}
Work over $\overline{\mathbb F}_p$. Put $A=A(t_0)$, $B=B(t_0)$ and
$\eta=dx/y$ on the smooth cubic $y^2=f(x,t_0)$. Since $3h+1<2p-1$,
the Cartier rule of Section~\ref{sec:fermat} gives
\[
 \mathscr C\eta=A\eta,\qquad \mathscr C(x\eta)=B\eta .
\]
We compute these two scalars by pullback. The passage from the septic
Fermat curve to the Klein quartic is classical
\cite[\S6, (6.8)]{AdlerFermat}. Here are the maps and the
normalizations of the forms for this calculation.

On $s^7+q^7=1$, take $a=s^7$ and set
\[
 u=s^3/q,\quad v=-sq^2,\quad
 X=-u-1-v/u-1/v,\quad
 Y=-\frac{(uv+u+v)(u+v+1)}{uv}-\frac52 X .
\]
Then $u^3v+u+v^3=0$ and
\[
 Y^2-X^3-\tfrac{21}4 X^2-7X
 =\frac{(u^3v+u+v^3)(u^3v^2+u^2+v^3)}{u^3v^3}=0 .
\]
Choose $b^2=21$ and put $x=4X/21$, $y=8Y/b^3$, so that
$y^2=f(x,t_0)$. With $D_{i,j}=s^iq^j\,da/(a(1-a))$ write
\[
 \Omega=D_{1,2}-D_{2,4}+D_{4,1},\qquad
 \Psi=D_{5,3}+D_{3,-1}+D_{-1,5}.
\]
The pullbacks are
\begin{equation}\label{eq:d425pull}
 \eta=\frac b7\Omega,\qquad
 x\eta=\frac{4b}{147}(\Psi-2\Omega).
\end{equation}
For verification the operator $7a(1-a)d/da$ on $u,v$ has values
$(3q^7+s^7)u,(q^7-2s^7)v$. Applying it to $X$ and subtracting
$2Y(sq^2-s^2q^4+s^4q)$ gives
$-(2q^4+3qs^2+s^5)(s^7+q^7-1)/(qs^2)$.
This proves the first formula since $\eta=(b/2)dX/Y$.
For the second one use
$X=q^3/s^2-1-s^3/q+1/(q^2s)$ and multiply out
$(X+2)\Omega=\Psi$. The three characters in $\Omega$ are distinct
under independent multiplication of $s,q$ by seventh roots of unity.
In particular the pullback of $\eta$ is nonzero, so this map is
separable and Cartier commutes with the pullback.

\smallskip\noindent\textit{Cartier on one character.}
For $i,j\in\{1,\ldots,6\}$ let $\alpha,\beta\in\{1,\ldots,6\}$
satisfy $p(\alpha,\beta)\equiv(i,j)\bmod7$ and put
$I=(p\alpha-i)/7$, $J=(p\beta-j)/7$. Then
\begin{equation}\label{eq:d425cart}
 \mathscr C D_{i,j}=\binom{I+J}I D_{\alpha,\beta}.
\end{equation}
Indeed,
$D_{i,j}=(s^\alpha q^\beta)^p da/(a^{I+1}(1-a)^{J+1})$.
Here $0\le I,J<p-1$. In partial fractions only simple poles survive
Cartier, and the residue at zero is $\binom{I+J}I$. The opposite
residue occurs at one. This proves \eqref{eq:d425cart}.

For each input character of $\Omega$, the output pair is one of
$(6,5),(5,3),(3,6)$. In each case $I+J\ge p$ since
$\alpha+\beta\ge8$ and $i+j\le6$. Thus its binomial coefficient
is zero modulo $p$ and \eqref{eq:d425pull} gives $A=0$.
For $\Psi$ it suffices to keep $(i,j)=(5,3)$, because the other
two characters are distinct from it modulo seven and Cartier
divides characters by $p$ modulo seven. The following table gives
the output, its coefficient $\sigma$ in $\Omega$ and the indices
of the binomial.
\[
\begin{array}{c|c|r|cc}
 r&(\alpha,\beta)&\sigma&I&J\\\midrule
 3&(4,1)&1&4m+1&m\\
 5&(1,2)&1&m&2m+1\\
 6&(2,4)&-1&2m+1&4m+3
\end{array}
\]
Writing $C=\sigma\binom{I+J}I$, comparison of the indicated
characters in $\mathscr C(x\eta)=B\eta$ gives
\begin{equation}\label{eq:d425B}
 B=\frac4{21}\left(\frac{21}p\right)C .
\end{equation}
In particular $B\ne0$ since $I+J<p$. The quadratic character comes
from $b^{1/p}/b=(21/p)$.

\smallskip\noindent\textit{Return to the truncated period.}
By \eqref{tag:N6.8}, $H(4t(1-t))\equiv F(t)^2\bmod p^2$
as polynomials. Since $A=0$, $F(t_0)\equiv0\bmod p$, so
$H(z_0)\equiv0\bmod p^2$. We use the quartic case of
\cite[Theorem~D, (1.5)]{PaperI}, only to precision two
(see also \cite[Theorem~1]{CDLNS}). With $\Theta=z\,d/dz$ it gives
\[
 (65\Theta+8)H(z_0)\equiv8\left(\frac p7\right)p=-8p\pmod{p^2}.
\]
The argument $z_0/256=-1/3969$ and the coefficient $65$ are those
of that theorem. As $1-2t_0=-65/63$ is a unit, differentiation of
the polynomial congruence and \eqref{eq:d425der} give
\[
 -8p\equiv
 \frac{130}{1-2t_0} F(t_0)t_0(1-t_0)F'(t_0)
 \equiv -63 F(t_0)B\pmod{p^2}.
\]
The residue $B$ can be lifted arbitrarily here. Quadratic reciprocity
gives $(p/3)(21/p)=(-7/p)=-1$.
Consequently \eqref{eq:d425B} implies
\[
 \left(\frac p3\right) F(t_0)\equiv-\frac{2p}{3C}\pmod {p^2}.
\]

For $r=3$ use $\binom{5m+1}m\equiv(-1)^m\binom{3m+1}m$
and $m$ even. For $r=5$ the binomial is already $\binom{3m+1}m$.
For $r=6$ one has
$-\binom{6m+4}{2m+1}\equiv\binom{3m+2}{2m+1}$.
Both reflections use $\binom aj\equiv(-1)^j\binom{p-1-a+j}j$.
The ratios $C/\binom{3m}m$ are therefore
$(3m+1)/(2m+1)$ for the first two rows and
$(3m+2)(3m+1)/((m+1)(2m+1))$ for the third.
Substitution of $m=-r/7$ in $\mathbb F_p$ gives
$-2,8/3,-44/5$, respectively, proving the result.
\end{proof}

\section{Binomial transforms and complementary convolutions}\label{sec:gt19}
In this section a rational approximation to the canonical lift
explains why the split and inert evaluations have different
correction terms. We use its polar part for the inert moments.
\subsection{A finite change of variable for the binomial transform}
\label{sec:sb-change}

We prove the three evaluations of \cite[Conjecture~3.1]{SunB} and the
first moment in \cite[Conjecture~3.3]{SunB}. The argument transports
the cubic symmetry of Theorem~\ref{th:db426} through a rational cover.
We first give a form of the transport that also applies to signature four.

Let $p>3$ be prime, $e=3,4,6$, $d=27,64,432$, respectively, and put
\[
 a=1/e,\quad b=1-a,\quad n=\lfloor p/e\rfloor,\quad m=p-1-n,\quad
 \eta=(-1)^n,\qquad f_k=\frac{(a)_k(b)_k}{(k!)^2}.
\]
Thus exactly one upper parameter is $p/e-n$, the other being
$1+n-p/e$. Write
\[
 A(t)=\sum_{k<p} f_kt^k,\qquad
 g_e(X)=\sum_{k<p}G_k^{(e)}(X/d)^k,\qquad t=\frac{X}{X-1}.
\]
Here $G_k^{(e)}$ is defined in Section~\ref{sec:gtransfer}.
We have $A(1-t)\equiv\eta A(t)\pmod{p^2}$ by \eqref{tag:N6.8}.
Moreover $A$ has degree at most $m$ modulo $p^2$ and $n$ modulo
$p$, by the positions of the two factors divisible by $p$.
In what follows polynomial identities are taken modulo $p^2$ unless a
different modulus is specified. Rational identities can first be read
in the localization at polynomials of nonzero reduction.

Over $\Fp$ define $B(t)$ by reducing the coefficients of
\[
 \sum_{k=0}^m f_k
 \left(c+\sum_{j=0}^{k-1}
 \left(\frac1{j+a}+\frac1{j+b}-\frac2{j+1}\right)\right)t^k
\]
after cancellation. Choose $c$ to make $B(1)=0$, possible uniquely
modulo $p$ since $A(1)\equiv\eta$. For $n<k\le m$ the only denominator
divisible by $p$ in the inner sum is $p/e$. Consequently
\begin{equation}\label{eq:sb-high}
 [t^k](A-pB/e)=0\pmod{p^2}\qquad(k>n).
\end{equation}
The product $pB$ is independent of the choice of coefficient lifts.
Define the rational function
\[
 T=t^p(1+pB/A).
\]

\begin{lemma}\label{lem:sb-rational}
The following identities hold modulo $p^2$:
\begin{equation}\label{eq:sb-fricke}
 T(t)+T(1-t)=1,\qquad g_e(X)=\frac{1-t}{1-T}A(t).
\end{equation}
If $t_*$ is a $p$-integral rational number with $t_*(1-t_*)$ a unit
and $A(t_*)\equiv0\bmod p$, then
\begin{equation}\label{eq:sb-ss}
 g_e\!\left(\frac{t_*}{t_*-1}\right)
 \equiv A(t_*)-\frac{p}{(1-t_*)A'(t_*)}\pmod{p^2}.
\end{equation}
\end{lemma}

\begin{proof}
Use $\mathcal L f=(t(1-t)f')'-abf$. Modulo $p$,
$\mathcal L A=0$ and $\mathcal L B=A-2(1-t)A'$.
Indeed, in the recurrence for
$(a+s)_k(b+s)_k/(1+s)_k^2$, differentiate once at $s=0$.
The two terms on differentiating $(k+1+s)^2$ and
$(k+a+s)(k+b+s)$ give the coefficient of the stated right side.
At the upper endpoint the numerator product up to $m+1$ and its
derivative vanish modulo $p$ because both upper products already
contain a multiple of $p$. This statement is made before dividing
by $(m+1)^2$, so it applies also when $m=p-1$.
It follows by differentiation that
\begin{equation}\label{eq:sb-wronskian}
 t(1-t)(AB'-A'B)=1-t^p-(1-t)A^2\quad\text{in }\Fp[t].
\end{equation}
Indeed the difference has derivative zero and degree at most $p$,
and vanishes at both 0 and 1. In particular, the zeros of $\bar A$
away from $0,1$ are simple.

At $t=1$ this gives
$(B/A)'=-1/t+O((1-t)^{p-1})$ in characteristic $p$.
Since $B(1)=0$, the terms of degree below $p$ in $1-t$ are those
of $-\log t$. Thus $1-T$ is divisible by $(1-t)^p$ in the local
ring modulo $p^2$, by expanding $t^p$ through degree $p-1$.
The polynomial $A(t)(T(t)+T(1-t)-1)$ has degree at most $p+m<2p$,
by the reflection formula for $A$. It is divisible by $t^p(1-t)^p$,
proving the first assertion.

Expand the second right side of \eqref{eq:sb-fricke} as
\[
 (1-t)\left(\frac{A}{1-t^p}+
       \frac{pt^pB}{(1-t^p)^2}\right).
\]
Its only possible finite pole in $t$ modulo $p^2$ is at $1$,
since $1-t^p\equiv(1-t)^p\bmod p$. There the pole order is
at most $p-1$, as $(1-T)/(1-t)^p$ reduces to one. At infinity
the expression is regular by $m+1\le p$. It is therefore a polynomial
in $X$ of degree at most $p-1$. At $X=0$ it agrees through that
degree with $(1-t)\sum_{k\ge0} f_kt^k$, the binomial transform.
This proves the second assertion. Finally $(T-t_*)A$ evaluated at
$t=t_*$ is $p t_*^p B(t_*)$ modulo $p^2$ when $p\mid A(t_*)$.
At this zero \eqref{eq:sb-wronskian} gives
$t_*B(t_*)=-1/A'(t_*)\bmod p$. Expand $A/(1-T)$ before
specializing, retaining this term, to obtain \eqref{eq:sb-ss}.
\end{proof}

\subsection{The cubic point and its first moment}
\label{sec:sb-cubic}

\begin{theorem}\label{th:sb-cubic}
Let $p>3$ and $S(M)=\sum_{k<p}G_k^{(3)}M^{-k}$.
If $p\equiv1\bmod3$, write $p=u^2+3v^2$, $4p=L^2+27N^2$ with
$u\equiv L\equiv1\bmod3$. Then modulo $p^2$
\[
 S(-27)\equiv 2u-\frac p{2u},\qquad
 S(3)\equiv S(243)\equiv-L+\frac pL,\qquad
 \sum_{k<p}\frac{kG_k^{(3)}}{243^k}\equiv0 .
\]
If $p=6r+5$, put $D=\binom{(p-1)/2}r$ and $n=(p-2)/3$. Then
\[
 S(-27)\equiv-\frac{3p}{2D},\qquad
 S(3)\equiv-\frac{4p}{3}(n!)^3,\qquad S(243)\equiv0\pmod{p^2}.
\]
\end{theorem}
\begin{proof}
In this proof $e=3$. For $M=-27$ we have $t=1/2$. When $p$ splits,
$A(1/2)$ is a unit by Legendre parity and the nonzero central
coefficient of $P_n$. Then $T(1/2)=1/2$ by \eqref{eq:sb-fricke}.
Apply \cite[Theorem~1.7 and \S8.2]{Beukers} with
$\alpha=\sqrt{-3}/3$, level three, $c=3v$ and lower right entry $u$.
Here $3|\alpha|^2=1$, the trace vanishes, and the scaled parameter
equals $1/2$. Choose the sign of $v$ so that $u+v\sqrt{-3}$ is a
$p$-adic unit. The character is one by the sign of $u$, and the unit
of trace $2u$ and norm $p$ is $2u-p/(2u)$ modulo $p^2$.
For inert primes \eqref{tag:X2} and \eqref{eq:sb-ss} give the result.

\smallskip\noindent\textit{The cubic cover.}
Set
\[
 t=x^3,\quad z=\frac{x}{3(1-x)},\quad y=1+9z=\frac{1+2x}{1-x},
 \quad U=x^p\left(1+\frac{pB(x^3)}{3A(x^3)}\right),\quad
 C(x)=1+x+x^2 .
\]
Then $U^3=T$. With $R(y)=\sum_{k<p}W_k z^k$ as in
Theorem~\ref{th:db426} we claim that
\begin{equation}\label{eq:sb-transport}
 R(y)=\frac{1-x}{1-U}A(x^3),\qquad
 g_3\!\left(\frac{x^3}{x^3-1}\right)=\frac{C(x)}{C(U)}R(y)
 \pmod{p^2}.
\end{equation}
The second identity follows from the first and \eqref{eq:sb-fricke}.
For the first, as in the preceding lemma the only possible finite pole
in $x$ is at 1. Since $1-U=(1-T)/C(U)$ and $C(U)$ is a unit there,
its order as a pole of the quotient is at most $p-1$.
At infinity the quotient inside the factor $1-x$ is
\[
 \frac{A}{1-x^p}+\frac{px^pB}{3(1-x^p)^2}
 =-x^{-p}(A-pB/3)+O(x^{3m-2p}).
\]
Here $3m\le2p-2$ and the polynomial in parentheses has degree at most
$3n\le p-1$ in $x$ by \eqref{eq:sb-high}. The quotient including $1-x$
is regular at infinity, hence polynomial of degree below $p$ in $z$.
Its series through degree $p-1$ is $(1-x)A(x^3)$, whose coefficient
at $z^k$ is
$\sum_{3j\le k}\binom{k}{3j}(-3)^{k-3j}(3j)!/(j!)^3=W_k$
by the binomial formula of Section~\ref{sec:debrecen}.

Take $x_0=-1/2$, $t_0=-1/8$, so $y=0$ and $X=1/9$.
Since $C'(x_0)=0$ and $x_0^p\equiv x_0\bmod p$,
$g_3(1/9)=R(0)$ modulo $p^2$.
For precision in this specialization, in $R/C(U)$ the correction to
$R/C(x^p)$ is
\[
 -\frac{px^pB(x^3)C'(x^p)}{3 C(x^p)^2}\,\frac{R}{A}.
\]
Here $R/A$ can be replaced by $(1-x)^{1-p}$ modulo $p$.
The correction vanishes at $x_0$, including in the inert case,
and $C(x_0^p)=C(x_0)$ modulo $p^2$.
For inert $p$ Theorem~\ref{th:db426} gives $R(0)=0$.
For split $p$, $R(0)$ is a unit by the computation below,
so $A(t_0)$ is a unit. Now $U'\equiv0\bmod p$ near $x_0$, giving
$(C(U))'(x_0)=0\bmod p^2$. Since $R'(0)=0\bmod p^2$ and
$dX/dx$ is a unit, differentiation proves the first moment.

Still in the split case let $\omega$ be a primitive cubic root of
unity. For $x=\omega^j x_0$ with $j=1,2$, the corresponding $y$ is
$-2\omega^j$ and $U(x)=\omega^j U(x_0)$. The two $R$-values coincide
by Theorem~\ref{th:db426}. Hence
\[
 \frac{1-\omega x_0}{1-\omega U(x_0)}
  =\frac{1-\omega^2 x_0}{1-\omega^2 U(x_0)}\pmod{p^2}.
\]
All denominators are units and $\omega-\omega^2$ is a unit, so
$U(x_0)=x_0$. Thus $T(t_0)=t_0$, and \eqref{eq:sb-fricke} at $1-t_0$
yields $S(3)=S(243)=A(t_0)$.

\smallskip\noindent\textit{The split constant.}
Let $p=3n+1$, so $n$ is even. Put $H_j=\sum_{i=1}^j1/i$.
We first compute
\[
 W_{p-1}\equiv3^{p-1}\sum_{j=0}^n f_j(1-pH_{3j})
 \equiv3^{p-1}\frac{(p-n)_n}{(1+p/3)_n}
 \equiv 27^{p-1}\pmod{p^2}.
\]
Indeed, expand $\binom{p-1}{3j}$ in the binomial formula for $W$.
In the summand replace $1/3,2/3$ by $-n,1+n-2p/3$ and one lower
parameter 1 by $1+p/3$. Their first-order factors give exactly
$1-pH_{3j}$, by grouping indices modulo three. Chu--Vandermonde
\cite[\S15.4]{doDLMF} gives the quotient, which is $1-4pH_n/3$.
Writing $q_3=(3^{p-1}-1)/p$, multiplication of the residues
$3k-p\lfloor3k/p\rfloor$ for $1\le k<p$ gives
$3q_3\equiv\sum_{k=1}^{p-1}\lfloor3k/p\rfloor/k=-2H_n\bmod p$,
by reflection. This proves the last congruence.

The leading coefficient of $R$ is $W_{p-1}/9^{p-1}$.
Descending by the recurrence in Theorem~\ref{th:db426} gives
\[
 R(0)\equiv 3^{p-1}\frac{(p-1)!}
  {\big(\prod_{j=0}^{n-1}(3j+1)\big)^3}
 \equiv\frac{(3n)!}{(n!)^3}(1+pH_n)
 \equiv\binom{2n}n\pmod{p^2}.
\]
The middle equality uses $3j+1=p-3(n-j)$, and the last uses
$\binom{p-1}n\equiv1-pH_n$.

We give the trace calculation to fix the sign. Let $\chi$ be the
cubic character given by the $2n$th power of the Teichm\"uller lift
and extended by zero. View its values also in $\Z[\omega]$ and set
$J=\sum_{s\in\Fp}\chi(s)\chi(1-s)$. Then $J\bar J=p$.
Indeed for any nontrivial character $\rho$ the sum
$g(\rho)=\sum_s\rho(s)e^{2\pi\mathrm i s/p}$ has squared absolute
value $p$ by summing first over the ratio of the two nonzero indices.
Grouping the terms of $g(\chi)^2$ by their sum gives $Jg(\chi^2)$,
the group of sum zero contributing zero. Also $J\equiv-1\bmod3$:
expand each nonzero term as a power of $\omega=1+(\omega-1)$
modulo $(\omega-1)^2$, which generates $(3)$. The exponents sum to
zero modulo three since the product of the terms is
$\chi((-1)^2)=1$. Thus $J+\bar J\equiv1\bmod3$ and
$4p=(J+\bar J)^2+27N^2$ for some integer $N$.
This determines the indicated $L$: the norm-$p$ elements of
$\Z[\omega]$ are associates of $J$ or $\bar J$ by the Euclidean
property, and only one associate of each is $-1$ modulo 3.
Indeed the six units have distinct residues, and the norm is
Euclidean by rounding both lattice coordinates, giving norm at most
$3/4$ for the remainder after scaling.

In the $p$-adic embedding sum over $s\in\mu_{p-1}$. For $s\ne1$,
the lift of $1-s\bmod p$ is $(1-s)^p$ modulo $p^2$ by Fermat's
theorem. Expanding $( (1-s)^{p-1})^{2n}$ to first order about one
and summing powers of $s$ gives
\[
 J\equiv(p-1)\left((1-2n)\binom{2n}n
                       +4n\binom{5n}n\right)
 \equiv-\binom{2n}n\pmod{p^2}.
\]
The indices selected in the second expansion are $n,4n$, both even.
The last step uses
$\binom{5n}n=\binom{p+2n-1}n
\equiv\frac12\binom{2n}n(1+p/(2n))$
since $H_{2n}=H_n\bmod p$. Thus $J$ is the unit root of
$Z^2-LZ+p$, proving $R(0)\equiv-L+p/L$.

\smallskip\noindent\textit{The inert constant.}
Now $p=6r+5$, $n=2r+1$ and $h=3r+2$. We have
$A(t_0)=0\bmod p$ by the result for $S(243)$.
Applying \eqref{eq:sb-ss} at $t_0$ and $1-t_0$, using
$A(1-t)=-A(t)$ modulo $p^2$, gives
\[
 A(t_0)\equiv\frac{p}{(1-t_0)A'(t_0)},\qquad
 S(3)\equiv-\frac p{t_0(1-t_0)A'(t_0)}
          =\frac{64p}{9A'(t_0)}\pmod{p^2}.
\]
To evaluate $A'(t_0)=A'(9/8)$ modulo $p$, use the coefficient
of $Z^{p-1}$ in the translated cubic of Section~\ref{sec:aims},
\[
 A(s)=[Z^{p-1}]
 \left(Z^3+(s/54-1/48)Z+1/864-s/648+s^2/2916\right)^h
 \quad\text{in }\Fp[s].
\]
At $s=9/8$ the linear coefficient vanishes and the constant is
$-1/6912$. Only one linear, $n$ cubic and $r$ constant factors
contribute to the derivative, whence
\[
 A'(t_0)=\frac{h!}{54\,n!\,r!}(-1/6912)^r,\qquad
 (n!)^3 A'(t_0)=-\frac{16}{3}\quad\text{in }\Fp.
\]
Indeed $\binom hr=(-1)^r\binom{2r}r/4^r$ gives
$h!(n!)^2/r!=(-4)^r(h!)^2(2r+1)/(2r+2)=2\cdot4^r$
by Wilson's theorem. Finally
$(-1/1728)^r=(-1)^r12^{2-h}=-144$ since
$(3/p)=-(-1)^h$. Substitution completes the proof.
\end{proof}

\subsection{The split quartic evaluations}
\label{sec:sb-ordinary}

We identify the rational function $T$ of Lemma~\ref{lem:sb-rational}
with the canonical image of the modular parameter. The normalization
$B(1)=0$ is needed here.

\begin{lemma}\label{lem:sb-canonical}
For $e=3,4$ the image $t^\varphi$ of the scaled level-three or
level-two coordinate in \eqref{tag:N6.2} is $T$ modulo $p^2$.
In particular, if $t$ is a rational $p$-integral point with
$t(1-t)$ a unit, representing an ordinary CM elliptic curve whose
order is maximal at $p$, then
\[
 g_e\!\left(\frac{t}{t-1}\right)\equiv A(t)\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
Write $\widetilde B$ for $B$ formed with
$c=-(d^{p-1}-1)/p$. For $j<p$ use zero coefficients above $m$.
With $i\ge0$ we have
\[
 f_{pi+j}\equiv f_i\bigl(f_j+pi\widetilde B_j\bigr)\pmod{p^2}.
\]
Indeed $d^i f_i$ is the factorial ratio $P(i)$ in
Section~\ref{sec:advances}. In $P(pi)$ remove the multiples of $p$
to obtain $P(i)$ times a unit congruent to one modulo $p^2$:
each block $\prod_{k=1}^{p-1}(p b_*+k)$ reduces to $(p-1)!$
at this precision, and the numbers of blocks agree.
Restoring $d^{-pi}$ gives the term $c f_j$ in the correction.
The remaining factor is the quotient
$(a+s)_j(b+s)_j/(1+s)_j^2$ at $s=pi$.
Its linear term is precisely the inner sum defining $B$, multiplied
by $f_j$. The denominator is a unit, so this expansion also holds
at the indices carrying factors of $p$.

Consequently for the full series $F_e$ we have
\[
 F_e(t)\equiv A(t)F_e(t^p)+p\widetilde B(t)(\theta F_e)(t^p)
 \pmod{p^2},\qquad \theta=t\,d/dt .
\]
Compare this with $A(t)F_e(t^\varphi)$ from \eqref{tag:N6.3}.
Since $t^\varphi\equiv t^p\bmod p$ and $F_e'(0)=ab$ is a unit,
we obtain $A(t)(t^\varphi-t^p)=pt^p\widetilde B(t)$ modulo $p^2$.
This cusp identity holds generically as in Section~\ref{ai:local}.
Fricke acts by $t\mapsto1-t$ by the eta products following
\eqref{tag:N6.2}, and commutes with $\varphi$. Thus the displayed
rational expression for $t^\varphi$ has value 1 at $t=1$, since
its value at zero is zero and $A(1)$ is a unit. It follows that
$\widetilde B(1)=0\bmod p$, proving the claimed normalization.
At an ordinary CM point the canonical lift argument in the proof
of Theorem~\ref{th:gt} gives $t^\varphi=t$: the prime-to-$p$ level
structure is transported and the parameter is rational.
The last assertion follows from \eqref{eq:sb-fricke}.
\end{proof}

\begin{proposition}\label{prop:sb-ordinary}
All the split evaluations in \cite[Conjecture~3.2]{SunB} hold.
More explicitly, let $U(M)=g_4(64/M)$ and $p>3$.
In each row take $p=x^2+D y^2$ and the indicated sign of $x$.
The entries in the last column are congruent to
$2x-p/(2x)$ modulo $p^2$.
\[
\begin{array}{c|c|l}
 D&\text{sign}&\text{normalized sums}\\\midrule
 7&(x/7)=1&(p/3)U(1),\ (6/p)U(4096)\\
 4&x\equiv1\bmod4&(6/p)U(-8),\ (3/p)U(-512)\\
 3&x\equiv1\bmod3&U(16),\ (-2/p)U(256)\\
 2&x\equiv1\bmod4&(-1)^{\lfloor p/8\rfloor+(p-1)/2}U(-64)
\end{array}
\]
At $p=7$ the first pair of sums both vanish modulo $49$, so the
first comparison in the conjecture holds there too.
\end{proposition}
\begin{proof}
For each pair let $t=64/(64-M)$ for the first base. The second
base corresponds to $1-t$. Write $z=4t(1-t)$.
The following table lists both $j$-invariants, using
$j=64(4-3t)^3/(t^2(1-t))$, and their order discriminants.
Interchanging the cyclic subgroup and its dual swaps the two columns.
\[
\begin{array}{c|c|r|rr|rr}
 D&t&256/z&j(t)&j(1-t)&\Delta&\Delta'\\\midrule
 7&64/63&-3969&-3375&16581375&-7&-28\\
 4&8/9&648&1728&287496&-4&-16\\
 3&4/3&-144&0&54000&-3&-12\\
 2&1/2&256&8000&8000&-8&-8
\end{array}
\]
The discriminants follow from the linear class polynomials
\cite[Ch.~3]{doCox}, or the CM parameters in
\cite[Lemma~4.2]{SunYe} and their Fricke partners.
The orders are maximal at $p$ and the indicated representations
give splitting, hence ordinarity by \cite[Ch.~13, Theorem~12]{doLang}.
Apply Lemma~\ref{lem:sb-canonical}. The polynomial Clausen congruence
following \eqref{tag:N6.8} and \cite[Theorems~1.5--1.8]{SunYe} now give
\[
 U(M)^2\equiv A(t)^2\equiv H_{4,p}(z)
 \equiv4x^2-2p\pmod{p^2}.
\]
The factors in the statement are signs, and
\cite[Theorem~3.9]{SunB} identifies each signed sum as $2x$ modulo
$p$. Since $4x$ is a unit, the square has a unique lift with this
residue, namely $2x-p/(2x)$ modulo $p^2$.
For the exceptional comparison at $7$ the first seven coefficients
$G_k^{(4)}$ are
$1,52,2980,176848,10686244,652902352,40189571344$.
Their sum is divisible by $49$ and $4096\equiv29\bmod49$.
Direct evaluation of the corresponding polynomial at $29^{-1}$
also gives zero modulo $49$.
\end{proof}

\subsection{Recovering the third digit at a zero}
\label{sec:sb-inert}

We return to $e=3,4,6$ and the notation of Lemma~\ref{lem:sb-rational}.
Let $V_k^{(e)}$ be as in Section~\ref{sec:advances}. Put
\[
 v(X)=\sum_{k<p}V_k^{(e)}(X/d)^k,\qquad
 \beta=a^2+b^2,\qquad t=\frac{X}{X-1}.
\]
The following formula relates two groups of conjectures of \cite{SunB}.
It needs the Gauss period to two digits and its derivative to one.

\begin{proposition}\label{prop:sb-third}
If $t_*(1-t_*)$ is a $p$-adic unit for a $p$-integral rational $t_*$
and $A(t_*)\equiv0\bmod p$, put $X_*=t_*/(t_*-1)$. Then
\begin{equation}\label{eq:sb-third}
 v(X_*)\equiv g_e(X_*) A(t_*)
 +\frac{p^2\big(\beta+(1-\beta)t_*\big)}
        {2t_*(1-t_*)^2 A'(t_*)^2}\pmod{p^3}.
\end{equation}
\end{proposition}

\begin{proof}
Pfaff's transformation on the two factors in Section~\ref{sec:advances}
gives the full series $(1-t)F_e(t)^2$ in $X$ \cite[\S15.8]{doDLMF}.
Consequently the argument of Lemma~\ref{lem:sb-rational} gives
\begin{equation}\label{eq:sb-square}
 v(X)\equiv\frac{1-t}{1-T} A(t)^2\equiv g_e(X)A(t)\pmod{p^2}.
\end{equation}
In fact $A^2$ modulo $p^2$ and $AB$ modulo $p$ both have degree
at most $m+n=p-1$. Thus the rational expression is regular at infinity
in $t$, and at $1$ the bound on its pole is unchanged.

Write $\theta=X\,d/dX=t(1-t)d/dt$ and $P=(1-X)^2$. The recurrence
\eqref{eq:vrec} in the variable $X$ has parameters $(1,\beta,1)$.
Its quadratic identity, obtained as in \eqref{eq:26a}, gives
\[
 P\{2v\theta^2v-(\theta v)^2\}+(\theta P)v\theta v+
 (X^2-2\beta X)v^2
 \equiv p^2(X^{2p}-2\beta X^p)\pmod{p^3}.
\]
To see the boundary values, the normalized convolution has factors
$((a)_j/j!)^2$ and $((b)_j/j!)^2$. Up to $p-1$ their cutoffs modulo
$p$ are $n,m$ in some order, with last surviving coefficients both
one. Thus at index $p-1$ the convolution is one modulo $p$.
At $p$ only the two endpoints survive and their sum reduces to
$a^2+b^2$, since the two exceptional numerator factors before
squaring are $pa,pb$ and the remaining residues cancel the
factorial units.

Omit the star on evaluating at the given point. From
\eqref{eq:sb-square} and \eqref{eq:sb-ss} we have $v\equiv0\bmod p^2$,
\[
 \theta v\equiv t(1-t)\left(2AA'-\frac p{1-t}\right)\pmod{p^2},
 \qquad \theta^2v\equiv2t^2(1-t)^2(A')^2\pmod p.
\]
Indeed the derivative of $g_e$ in $t$ reduces to $A'$ at this point,
by $g_e=(1-t)^{1-p}A\bmod p$. Substitution and division by the unit
$4t^2(A')^2$ yield
\[
 v\equiv\left(A-\frac{p}{2(1-t)A'}\right)^2+
             \frac{p^2(X^2-2\beta X)}{4t^2(A')^2}\pmod{p^3}.
\]
Expanding and using \eqref{eq:sb-ss} proves \eqref{eq:sb-third}.
\end{proof}

\begin{corollary}\label{cor:sb-inert}
For $p>3$, $p\equiv2\bmod3$, put $n=\lfloor p/3\rfloor$,
$J=\binom{2n+1}n$. Both inert evaluations of
\cite[Conjecture~4.4]{SunB} hold:
\[
 \sum_{k<p}\frac{V_k^{(3)}}{3^k}\equiv\frac{15p^2}{2J^2},\qquad
 \sum_{k<p}\frac{V_k^{(3)}}{243^k}\equiv-\frac{p^2}{2J^2}
 \pmod{p^3}.
\]
\end{corollary}
\begin{proof}
Take $e=3$, $\beta=5/9$, $t_0=-1/8$ and $D_0=A'(t_0)$.
The two arguments $t$ are $9/8$ and $-1/8$. Theorem~\ref{th:sb-cubic}
and its proof give $A(9/8)=-8p/(9D_0)$ and $g_3(9)=64p/(9D_0)$
modulo $p^2$, whereas $g_3(1/9)=0$ modulo $p^2$.
The derivative at $9/8$ is $D_0$ modulo $p$.
In units of $p^2/D_0^2$ the first term of \eqref{eq:sb-third}
contributes $-512/81,0$, respectively, and the second contributes
$2432/81,-128/81$. Finally $D_0(n!)^3=-16/3$ in $\Fp$ and
Wilson's theorem gives $(2n+1)!\,n!=1$ there since $n$ is odd.
Thus $1/J^2=(n!)^6(n+1)^2=(n!)^6/9$ modulo $p$.
\end{proof}

\subsection{Two pairs of inert evaluations in signature four}
\label{sec:sb-four}

For $e=4$ put $U(M)=g_4(64/M)$ and $V(M)=v(64/M)$.
The next result gives four inert bases of \cite[Conjecture~3.2]{SunB}
and both inert parts of \cite[Conjectures~4.6 and 4.7]{SunB}.

\begin{proposition}\label{prop:sb-four}
Write $\eta=(-1)^{\lfloor p/4\rfloor}=(-2/p)$, $\chi=(6/p)$.
For $p\equiv2\bmod3$, $p>3$, let $D_3=\binom{(p-1)/2}{(p-5)/6}$.
For $p\equiv3\bmod4$, $p>3$, let $D_4=\binom{(p-3)/2}{(p-3)/4}$.
With the corresponding hypothesis in each row, the first two
columns hold modulo $p^2$ and the last two modulo $p^3$:
\[
\begin{array}{cc|cc}
 U(16)&\eta U(256)&V(16)&V(256)\\
 -7p/(2D_3)&-p/(2D_3)&5p^2/D_3^2&-p^2/D_3^2\\ \midrule
 \chi U(-8)&(3/p) U(-512)&V(-8)&V(-512)\\
 5p/(2D_4)&p/(2D_4)&41p^2/(12D_4^2)&5p^2/(12D_4^2)
\end{array}
\]
\end{proposition}
\begin{proof}
For $5\le p\le23$, direct summation by the recurrences for $G$ and
$V$ gives the displayed residues on the applicable rows, as recorded
in \texttt{verification/inertcheck.py}. Assume henceforth $p>23$.
Let $\ell$ be the Legendre parameter and set $s(\ell)=4\ell/(1+\ell)^2$,
$K=F_{2,p}(\ell)$, $L=\ell^\varphi$ in Section~\ref{ai:local}.
The transformation used in \eqref{tag:N6.14} and the quotient
congruences \eqref{tag:N6.3} give
\begin{equation}\label{eq:sb-L}
 A(s(\ell))=K\left(\frac{1+\ell}{1+L}\right)^{1/2}\pmod{p^2}.
\end{equation}
The root reduces to $(1+\ell)^{(1-p)/2}$. Indeed the identity
$F_4(s)=\sqrt{1+\ell}\,F_2(\ell)$ is used before taking the quotient,
and $s(L)$ is the Frobenius image of $s$ by the common cusp parameter
of \eqref{tag:N6.14}. The identity extends as in
\eqref{ai:legendre} to rational functions modulo $p^2$.

We use the two rows
\[
\begin{array}{c|c|c|c}
 &\ell_0&s_0=s(\ell_0)&\mu(\ell)\\\midrule
 p\equiv2\bmod3&\ell_0^2-\ell_0+1=0&4/3&1/(1-\ell)\\
 p\equiv3\bmod4&1/2&8/9&1-\ell
\end{array}
\]
working over the unramified quadratic extension if needed.
Write $\ell_1=1-\ell_0$, reducing to $\ell_0^p$ in both rows.
At the two centres $A(s_0)=0\bmod p$. More precisely, writing
$D=A'(s_0)$, we have
\begin{equation}\label{eq:sb-D}
 D=-3D_3/4,\quad -27\chi D_4/8\pmod p,
\end{equation}
respectively. For the first row, $A(s)$ modulo $p$ is the coefficient of
$Z^{p-1}$ in $(Z^3+Z^2+sZ/4)^{h}$, $h=(p-1)/2$, by the binomial
expansion preceding \eqref{tag:N6.9}. Translation by $-1/3$ gives
$Z^3+(s/4-1/3)Z+2/27-s/12$ and preserves that coefficient since
$3h<2p-1$. At $s=4/3$ this is $Z^3-1/27$, giving zero.
For $p=6r+5$, the derivative uses one linear, $2r+1$ cubic and
$r$ constant factors, giving
$D=(2r+2)D_3(-1/27)^r/4=-3D_3/4$, since $(-1/27)^r=-9$.
For the second row, $K=P_h(1-2\ell)$ modulo $p$, so $K(1/2)=0$.
Its derivative there is $(-1)^{(h-1)/2}D_4/4^{(h-1)/2}=-2D_4$
modulo $p$ by the linear coefficient of $P_h$ and the supplement
for $(2/p)$. Use \eqref{eq:sb-L} and $s'(1/2)=16/27$ to obtain
\eqref{eq:sb-D}.

For clarity we compute the correction to $A$ at the simple zero.
By \eqref{ai:legendre}, $L-\ell^p$ has at most a simple pole modulo
$p^2$ at $\ell_0$ with coefficient divisible by $p$. Differentiate
the mirror equation before reducing as in \eqref{tag:N6.4}, obtaining
\[
 L'=\frac{p L(1-L)}{\ell(1-\ell)K^2}\pmod{p^2}.
\]
Hence, in the local variable $w=\ell-\ell_0$, the coefficient
of $w^{-1}$ in $L$ is $-p/K'(\ell_0)^2$, since
$\ell_1(1-\ell_1)=\ell_0(1-\ell_0)$. Multiplying by $A(s(\ell))$
and taking the constant coefficient yields
\begin{equation}\label{eq:sb-pole}
 [w^0]\big((L-\ell_1)A(s(\ell))\big)
 =-\frac{pD s'(\ell_0)}{K'(\ell_0)^2}
 =-\frac{p}{s'(\ell_1)D}\pmod{p^2}.
\end{equation}
For the second equality use \eqref{eq:sb-L} modulo $p$ and
$(1+\ell_0)s'(\ell_1)=(1+\ell_1)s'(\ell_0)$ at the two centres.

The two permutations $\mu$ commute with $\varphi$ on the
Legendre cover. Using \eqref{eq:sb-L} we have
\[
 A(s(\mu(\ell)))=\xi A(s(\ell)),\qquad
 \xi^2=\frac{2-\ell}{1+\ell}\frac{1+L}{2-L}\pmod{p^2}.
\]
Indeed the square of $K(\mu(\ell))/K(\ell)$ is 1 for reflection
and $(1-\ell)/(1-L)$ for the first row, by the chain rule for
$L'$ after division by $p$ as in the descent of
Lemma~\ref{ai:desc}. The root at the reduced centre is
$\rho=\mu'(\ell_0)$ by the simple zero and $\mu(\ell_0)=\ell_0$.
For $\xi$ the logarithmic derivative in its second argument at
$(\ell_0,\ell_1)$ is $\gamma=3/(2(1+\ell_1)(2-\ell_1))$.
Expand there and take constant coefficients. Only the linear term
in $L-\ell_1$ contributes in addition to the constant factor:
a second power has no term of degree below $p-1$ modulo $p^2$,
and $(L-\ell_1)A(s(\ell))$ is regular at this precision.
By \eqref{eq:sb-pole},
\[
 (1-\rho)A(s_0)=-\frac{p\rho\gamma}{s'(\ell_1)D}\pmod{p^2}.
\]
In the first row $\rho=\ell_0^2$ and $\gamma=1/2$.
In the second row $\rho=-1$ and $\gamma=2/3$.
Thus $A(s_0)D/p$ modulo $p$ is $-3/8$ or $9/16$, respectively.
Substitution into \eqref{eq:sb-ss} at $s_0$ and $1-s_0$, using
$A(1-s)=\eta A(s)$, gives the first two columns, using $\eta\chi=-(3/p)$ when $p\equiv3\bmod4$.
For the last two columns, with $a_0=A(s_0)D/p$, the coefficients
of $p^2/D^2$ in \eqref{eq:sb-third} are
\[
 a_0\left(a_0-\frac1{1-s_0}\right)+
        \frac{5+3s_0}{16s_0(1-s_0)^2},\qquad
 a_0\left(a_0+\frac1{s_0}\right)+
        \frac{8-3s_0}{16(1-s_0)s_0^2}.
\]
Using \eqref{eq:sb-D} gives the displayed results.
\end{proof}

\subsection{The septic quotient and the midpoint in signature four}
\label{sec:sept19}

We can use the unsquared coefficient of \eqref{eq:d425B} twice,
first for $U$ and then for the correction in $V$.

\begin{proposition}\label{prop:sept19}
Let $p>3$, $h=(p-1)/2$, $\epsilon=(p/3)$ and $\eta=(-2/p)$.
For $r=p\bmod7\in\{3,5,6\}$ let $m=\lfloor p/7\rfloor$ and
$C=c_r\binom{3m}m$, where $(c_3,c_5,c_6)=(-2,8/3,-44/5)$.
Then
\begin{align*}
 \epsilon U(1)&\equiv10p/C,&
 \epsilon U(4096)&\equiv-\eta p/(2C)&&\pmod{p^2},\\
 V(1)&\equiv149p^2/(3C^2),&
 V(4096)&\equiv-5p^2/(24C^2)&&\pmod{p^3}.
\end{align*}
For $p\equiv5,7\bmod8$ we also have
\[
 U(-64)\equiv\frac{-4p}{(2-(-1)^h)\binom h{\lfloor p/8\rfloor}}
 \pmod{p^2}.
\]
Together with Propositions~\ref{prop:sb-ordinary} and
\ref{prop:sb-four} this proves \cite[Conjecture~3.2]{SunB} and
gives the inert assertions of \cite[Conjecture~4.5]{SunB}.
\end{proposition}
\begin{proof}
The proof of Theorem~\ref{th:deb425} at $t_0=64/63$, in the
notation of Lemma~\ref{lem:sb-rational}, gives
\[
 A(t_0)\equiv-2\epsilon p/(3C)\pmod{p^2},\qquad
 t_0(1-t_0)A'(t_0)\equiv-2\epsilon C/21\pmod p .
\]
Here the first formula includes $5,13$ by direct summation. The
derivative follows from \eqref{eq:d425der} and \eqref{eq:d425B},
which do not use division by $65$.
For $t_1=1-t_0$ multiply these two formulas by $\eta$ and $-\eta$,
respectively. In \eqref{eq:sb-ss} the two coefficients in units
of $\epsilon p/C$ are $-2/3+21t_0/2=10$ and
$\eta(-2/3-21t_1/2)=-\eta/2$. Since $\epsilon\eta=(6/p)$,
the ratio of the normalized sums is $-20$ whenever the denominator
is nonzero. The cross-multiplied relation also holds at $p=5$.
In units of $p^2/C^2$, the product in \eqref{eq:sb-third} contributes
$-20/3,1/3$ in order. The other term contributes
$441t(5+3t)/64$, or $169/3,-13/24$. This proves the first pair
of evaluations for $V$.

At the midpoint $n=\lfloor p/4\rfloor=2j+1$ is odd, so
$A(1/2)\equiv0\bmod p^2$. By the linear coefficient in
\eqref{tag:N6.8},
\[
 A'(1/2)\equiv-2P_n'(0)
 =-2n(-1)^j\binom{2j}j4^{-j}\equiv-2n\binom hj\pmod p.
\]
Now use \eqref{eq:sb-ss}, $j=\lfloor p/8\rfloor$ and
$4n\equiv-(2-(-1)^h)\bmod p$.
\end{proof}

\subsection{A three-digit change of variable through level six}
\label{sec:sb-lift}

The two-digit change of variable in \eqref{eq:sb-square} has a
three-digit analogue with a different right side. Its proof uses
the Domb and Almkvist--Zudilin periods simultaneously. Their ratio
recovers the image of a level-six coordinate. This makes it possible
to bound the poles of the third digit even over supersingular points.

\begin{theorem}\label{th:sb-lift}
Let $p>3$, $e=3,4$ and $d=27,64$, respectively. Use the scaled
parameter $t=t_e$ of \eqref{tag:N6.2}, $z=4t(1-t)$,
$X=t/(t-1)$ and the polynomial $v$ of Section~\ref{sec:sb-inert}.
Let $t^\varphi$ be the canonical image, represented at the cusp by
$q\mapsto q^p$. Then, as a formal series at zero and in the generic
localization modulo $p^3$,
\begin{equation}\label{eq:sb-lift}
 v(X)\equiv \frac{1-t}{1-t^\varphi} H_{e,p}(z) \pmod{p^3}.
\end{equation}
At an ordinary rational CM point with order maximal at $p$ and
$t(1-t)$ a $p$-adic unit this gives $v(X)\equiv H_{e,p}(z)\pmod{p^3}$.
\end{theorem}
\begin{proof}
By Pfaff and Clausen the full period is
$\mathcal V(X)=(1-t)H_e(z)=(1-t)F_e(t)^2$.
The quotient $\mathcal V/\mathcal V^\varphi$ equals the right
side of \eqref{eq:sb-lift} modulo $p^3$ by
\cite[Theorem~1.13, Corollary~6.2 and \S\S9.2--9.3]{Beukers}.
Denote that side by $\Psi$. It is a rational function of $t$ at this
precision. Indeed the quotient by the connected subgroup defines
$t^\varphi$ on the ordinary locus of the level-three or level-two
line, as in Section~\ref{ai:local}. Reducing a regular function on
this formal open to finite precision and restricting to its generic
point gives an element of the localization of $\Z_p[t]/p^3$ at the
polynomials nonzero modulo $p$. Alternatively one may descend the
rational expression below by forgetting the additional prime-to-$p$
subgroup, which the canonical quotient transports functorially.

We show that $\Psi$ is a polynomial in $X$ of degree below $p$.
At $t=0$ it is regular. At $t=1$, the Fricke involution interchanges
the cusp coordinates $t,1-t$ and commutes with $\varphi$.
Thus $1-t^\varphi$ is $(1-t)^p$ times a unit there, just as
$t^\varphi$ is $t^p$ times a unit at zero by the leading coefficient
of the mirror map. The pole order at one is at most $p-1$.

For all other points pass to the coordinate $x$ of \eqref{tag:N6.2}.
Write $b=1-x$, $c=1-9x$, and $Y=x^\varphi$. Put
\[
 D=\sum_{k<p}D_k\left(\frac{-x}{bc}\right)^k,\qquad
 B=\sum_{k<p}b_k\left(\frac{xb}{c}\right)^k,
\]
with the signs of Section~\ref{sec:domb}. Their full periods are
$bc A(x)^2,c A(x)^2$, respectively, where $A(x)=\sum_{k\ge0}a_kx^k$
is the level-six period of \eqref{tag:N6.2}. These two identities
follow by substitution in the respective differential equations
as in \cite[\S\S8.7, 9.7--9.8]{Beukers}.
By \cite[Theorem~1.13 and \S\S9.7--9.8]{Beukers} both truncations
give their canonical quotients modulo $p^3$, since the two
weight-two forms are eta products. Therefore
\[
 Y=1-bB/D,\quad
 \Psi=D\,\frac{R_e(x)}{R_e(Y)},\quad
 R_3(x)=\frac{c}{b(1+3x)},\;
 R_4(x)=\frac{c^2}{1+18x-27x^2}
 \pmod{p^3}.
\]
Indeed $R_e=(1-t_e)M_e/(bc)$ by \eqref{tag:N6.2}.
These are identities at the generic point, obtained by comparing
the cusp expansions before any specialization.

Work at a finite point other than $0,1,1/9$.
Write $J=1/R_e$, so $J$ is regular there and at the Frobenius
image of its reduction. Since $Y\equiv x^p\bmod p$, the expression
\[
 C=\big((1-x^p)D-bB\big)/p
\]
is regular modulo $p^2$ there. In fact $D,B$ have only cusp
denominators and the numerator vanishes identically modulo $p$.
By Taylor expansion in the generic localization we have
\begin{equation}\label{eq:sb-local}
 D J(Y)= D J(x^p)+p C J'(x^p)+
             \frac{p^2 C^2}{2D} J''(x^p)\pmod{p^3}.
\end{equation}
The last fraction is needed only modulo $p$ after removing $p^2$.
To verify its regularity, modulo $p$ we have
$D=(bc)^{1-p}A_p(x)^2$ by \eqref{tag:N6.3}.
All zeros of $A_p$ in this chart are simple. In fact the equation
$(P A_p')'+(9x-3)A_p=0\bmod p$ follows from the recurrence and
$P=xbc$ is a unit. If the zero had order $j$ with $2\le j<p$,
the coefficient of order $j-2$ would be nonzero.
Also $(Y-x^p)/p=C/D$ has at most a simple pole at each zero.
For completeness, the relation
\[
 1+3Y\equiv (1+3x) A_p(x)/F_{3,p}(t_3)\pmod{p^2}
\]
from \eqref{tag:N6.3} proves this away from $1+3x=0$:
the zeros of $\bar F_{3,p}$ are simple and
$P t_3'=(1+3x)^2t_3(1-t_3)$.
At $1+3x=0$ put $n=\lfloor p/3\rfloor$ and $m=p-1-n$.
The pole order of $t_3$ is three. The reduction of the last display
gives $\bar A_p=(1+3x)^{p-1}\bar F_{3,p}(t_3)$, hence
$\bar A_p$ has order $p-1-3n$ at this point. Split
$F_{3,p}(t_3)=F_0+pF_1\bmod p^2$ into terms through degree
$n$ and the remaining terms in $t_3$. The first part has pole
order $3n$ with unit leading coefficient and the second, after
division by $p$, has pole order at most $3m$.
In the inverse $1/F_0-pF_1/F_0^2$ only the correction can have
a pole, of order at most $3m-6n$. When $p=3n+1$ this is zero.
When $p=3n+2$ it is three, reduced to one after multiplication
by $(1+3x)\bar A_p$. This proves the pole bound at this point too.
It follows that $\bar C$ vanishes at each zero of $\bar D$, since
the latter has order two. Consequently $\bar C^2/\bar D$ is regular,
as required.

It remains to check the two possible denominators in $R_e(x)$ away
from the cusps. The roots of $1+3x$ and $1+18x-27x^2$ are simple
in their respective rows and do not meet the cusps for $p>3$.
Thus by \eqref{eq:sb-local} the pullback of $\Psi$ has at most a
simple pole at each such point. But the local parameter $1/t_e$
vanishes there to order three or two, respectively, by
\eqref{tag:N6.2}. A pole downstairs would have at least that order
upstairs. This argument works at all three digits: in a lifted
local coordinate the first nonzero negative Laurent coefficient
of lowest exponent pulls back to that exponent times the ramification
index, multiplied by a unit. Thus there is no pole at $t=\infty$.

The four omitted $x$-cusps all map to $t=0,1$, already treated.
There are no other possible poles, so $\Psi$ is polynomial of degree
at most $p-1$ in $X$. At the origin $X^\varphi$ starts in degree
$p$, identifying this polynomial with $v$. At the stated CM points
$t^\varphi=t$ at every precision by the canonical lift argument of
Theorem~\ref{th:gt}. This proves the specialization.
\end{proof}

\begin{corollary}\label{cor:sb-CM}
All split evaluations of \cite[Conjectures~4.4--4.7]{SunB}
hold. More precisely, in every row of the following table
\[
 \sum_{k<p}\frac{V_k^{(e)}}{M^k}\equiv
 \sum_{k<p}\frac{V_k^{(e)}}{(M')^k}
 \equiv L_0-2p-\frac{p^2}{L_0}\pmod{p^3}.
\]
\[
\begin{array}{c|r|r|l|r|r}
 e&M&M'&\text{representation}&L_0& N_e/z\\\midrule
 3&3&243&4p=L^2+27N^2&L^2&-192\\
 4&1&4096&p=x^2+7y^2&4x^2&-3969\\
 4&16&256&p=x^2+3y^2&4x^2&-144\\
 4&-8&-512&p=x^2+4y^2&4x^2&648
\end{array}
\]
Here $p>3$ is prime, $N_e=4d$ and $z=4t(1-t)$ for
$t=d/(d-M)$.
\end{corollary}
\begin{proof}
In each row $MM'=d^2$, so the two $t$-values are complementary.
For signature four the ordinary points were identified in
Proposition~\ref{prop:sb-ordinary}. Theorem~\ref{th:sb-lift}
and \cite[Theorems~1.6--1.8]{SunYe} at the indicated bases
give the three rows at precision $p^3$.

For the first row $t=9/8,-1/8$, giving $j$-values
$-12288000,0$ in some order, of discriminants $-27,-3$,
respectively. Both are ordinary since $p$ splits, and both orders
are maximal at $p$. By Theorem~\ref{th:sb-lift} it remains to evaluate
$H_{3,p}(-9/16)$. The scaled argument is $-1/192$ at
$\alpha=(1+\sqrt{-3})/2$ by \cite[\S9.3]{Beukers}.
Take $c=3N,d'=(L-3N)/2$ so that $3\mid c$,
$3|\alpha|^2=3$, $3\operatorname{Tr}\alpha=3$ and
$\pi=c\alpha+d'=(L+3N\sqrt{-3})/2$ has norm $p$.
Choose the sign of $N$ so that $\pi$ is a $p$-adic unit.
Then \cite[Theorem~1.15 and Corollary~6.2]{Beukers}
gives the value $\pi^2$ modulo $p^3$. Since
$\pi^2+\bar\pi^2=L^2-2p$ and $\bar\pi^2=p^2/\pi^2$,
this is $L^2-2p-p^2/L^2$ at the stated precision.
\end{proof}

\smallskip\noindent\textit{Polynomial checks.}
The script \texttt{liftcheck.py} compares the two rational expressions
for $\Psi$ after clearing denominators in $(\Z/p^3\Z)[x]$.
For each prime $5\le p\le199$ it checks every coefficient in both
signatures. The computation is independent of CM specialization.

\subsection{The two inert cubic fibres at bases 3 and 243}
\label{sec:inertmom19}

We now use the order-three symmetry on the cover of
Theorem~\ref{th:sb-cubic} to find two derivatives modulo $p^2$.
The first-order correction is different on the two fibres, even
though their Gauss periods differ only by a sign.

\begin{proposition}\label{prop:inertmom19}
If $p>3$ and $p\equiv2\bmod3$, set $n=\lfloor p/3\rfloor$,
$J=\binom{2n+1}n$ and $C=(1+2p)J^2$. Write
$M_i(b)=\sum_{k<p} k^i V_k^{(3)}/b^k$. Then modulo $p^2$
\[
 \begin{array}{c|ccc}
 b&M_1(b)&M_2(b)&M_3(b)\\ \hline
 3   &-7p/8&C/8+7p/4&-27C/64-91p/32\\
 243 &-p/8&C/8&3C/64-p/32
 \end{array}
\]
This proves the inert quadratic and cubic clauses of
\cite[Conjectures~3.24 and 3.25]{Sun21}.
Theorem~\ref{th:dmfour} treats the separate affine assertions modulo $p^4$.
\end{proposition}

\begin{proof}
We use $A,R,U,T$ from \eqref{eq:sb-transport} and
$g(t)=g_3(t/(t-1))$. Throughout the proof identities are modulo $p^2$
unless otherwise indicated. Put $x_0=-1/2$, $t=x^3$, $t_0=-1/8$,
$t_1=1-t_0$. Write $D=R'(0)$ and $a_0=A(t_0)$.
By Theorem~\ref{th:db426}, $R$ is supported on degrees $1\bmod3$.
The same computation of $W_{p-1}$ as in Theorem~\ref{th:sb-cubic}
works with $n$ odd. Indeed one now replaces $2/3$ by $-n$ and $1/3$
by $1+n-2p/3$, subtracting $p/3$ from both parameters. Thus
\[
 W_{p-1}\equiv3^{p-1}\frac{(p-n)_n}{(1+p/3)_n}
 \equiv -3^{p-1}(1-4pH_n/3)\equiv-27^{p-1}.
\]
The last step uses $H_n\equiv-3q_3/2\bmod p$.
Descending by the coefficient recurrence in Theorem~\ref{th:db426}
now gives
\[
 D=\frac{W_{p-1}}{9^{p-1}}
 \frac{(p-1)!}{\big(\prod_{j=0}^{n-1}(3j+2)\big)^3}
 =3\frac{(p-1)!}{n!^3}(1+pH_n)=-(1+p)J.
\]
Here $3j+2=p-3(n-j)$, $\binom{p-1}n\equiv-(1-pH_n)$
and $3(n+1)=p+1$.

We derive the needed derivatives without dividing by $A(t_0)$.
Over an unramified extension take a primitive cube root $\omega$.
For $i=0,1,2$ put
\[
 y_i=\frac{1+2\omega^i x}{1-\omega^i x},\qquad
 Z_j(x)=\frac13\sum_{i=0}^2\frac{\omega^{ij} R(y_i)}{1-\omega^i x}
 \quad(0\le j\le2),\qquad z=x^p .
\]
Since $U(\omega^i x)=\omega^{2i}U(x)$, finite Fourier inversion in
\eqref{eq:sb-transport} gives
$Z_j=U^j A/(1-T)$, using $U^3=T$.
Modulo $p$, $U=z$ in the rational function field, so expanding in
$U-z$ through first order gives
\[
 \begin{aligned}
 Z_2-2z Z_1+z^2 Z_0&=0,\\
 A&=(1+2z^3)Z_0-3z^2Z_1,\\
 H:=A/T&=(4z^{-3}-1)Z_0-3z^{-4}Z_1.
 \end{aligned}
\]
These identities can first be established with $A$ inverted.
The Fourier formulas show that all right sides are regular at $x_0$,
so evaluation and differentiation there are legitimate. The Fricke
relation of Lemma~\ref{lem:sb-rational} now reads
$g(t)=(1-t)Z_0$ and $g(1-t)=-tH$.

At $x=x_0$ we have $y_0=0$ and $y_i=-2\omega^i$ for $i=1,2$.
Let $r=R(-2)$ and $d=R'(-2)$. Thus $R(y_i)=\omega^i r$ and
$R'(y_i)=d$ for $i=1,2$. In the following display the derivatives
of the $Z_j$ are with respect to $x$. Substitution gives
\[
 \begin{array}{c|rr}
 j&Z_j(x_0)&(27/8)Z'_j(x_0)\\\hline
 0&0&D+9d-3r\\
 1&-2r/3&D-9d+3r/2\\
 2&2r/3&D+3r/2
 \end{array}
\]
because $dy_i/dx=3\omega^i/(1-\omega^i x)^2$.
In particular $a_0=2z^2r$ and $a_0\equiv0\bmod p$, hence
$r=2a_0\bmod p^2$. Differentiating the first relation among
the $Z_j$ and using $z' r\equiv0$ gives
\[
 (1-z)^2D+9z(2+z)d+\tfrac32(1-2z-2z^2)r=0 .
\]
At $z=-1/2$ the derivative of $(1-z)^2/(z(2+z))$ is zero.
Since $z=x_0^p\equiv-1/2\bmod p$, the formula gives $d=(D+r)/3$.

Substitution in the other two relations now yields, with subscripts
denoting differentiation in $x$,
\[
 A_x=4D/3+r/3,\qquad H(x_0)=32r,\qquad H_x=-32D/3+64r/3.
\]
For example $Z'_0=32D/27$ and $Z'_1=-16D/27-4r/9$.
The multipliers of $D$ in $A_x,H_x$ have zero derivative in $z$
at $-1/2$, while terms from differentiating $z$ multiply $Z_0$ or
$Z_1$ and vanish to the stated precision.
Put $G=16D/9$. Since $dt/dx=3/4$ at $x_0$, this gives
\[
 \begin{array}{c|rrrr}
 t&A&A'&g&g'\\\hline
 t_0&a_0&G+8a_0/9&0&G\\
 t_1&-a_0&G+8a_0/9&8a_0&G+512a_0/9
 \end{array}
\]
with derivatives now in $t$. The second row uses $A(1-t)=-A(t)$.
By \eqref{eq:sb-ss}, $a_0G=8p/9$.

Finally set $f=t(1-t)$, so $\theta=f\,d/dt$ and
$f=-9/64$ at both points. Apply \eqref{eq:sb-square} in the form
$v=gA$. At each centre $A,g$ vanish modulo $p$, and
$g\equiv(1-t)^{1-p}A$ as a rational function modulo $p$.
Hence $g''\equiv A''-2A'/(1-t)$ at the centres modulo $p$.
Using $fA''\equiv-f'A'$ there, the derivatives give
\[
 \theta v=f(g'A+gA'),\qquad
 \theta^2v=2f^2 A'\left(g'-\frac{A}{1-t}\right)\pmod{p^2}.
\]
The last product before multiplication by $2f^2$ is $G^2$ at
$t_0$ and $G^2+(448/9)a_0G$ at $t_1$.
Thus $2f^2G^2=D^2/8=C/8$ supplies the common term.
The table follows by \eqref{eq:26b} with $X=1/9,9$,
$P=(1-X)^2$, $Q=X^2-X$, $U=3X^2-19X/9$, since $v$ and the
boundary vanish modulo $p^2$.
\end{proof}

\subsection{An inert transfer from signatures two and three to signature four}
\label{sec:mixed19}

The two reciprocal pairs in \cite[Conjectures~3.29--3.32]{Sun21}
can both be reached from a double zero at a midpoint. The pole
in the lifted variable contributes to both derivatives.

\begin{proposition}\label{prop:mixed19}
Put $M_i(b)=\sum_{k<p} k^i V_k^{(4)}/b^k$. For $p>3$ the
following congruences hold modulo $p^2$ in the indicated residue
classes, with $R_1,R_3$ as in \eqref{tag:N6.9}.
\[
\begin{array}{c|r|rrr}
 p& b & M_1(b)&M_2(b)&M_3(b)\\\hline
 2\bmod3&16&-p&2R_3/9+7p/3&-8R_3/9-5p\\
 2\bmod3&256&0&2R_3/9&2R_3/9\\
 3\bmod4&-8&-7p/9&R_1/18+35p/27&-4R_1/27-350p/243\\
 3\bmod4&-512&-2p/9&R_1/18+2p/27&-R_1/54+8p/243
\end{array}
\]
Thus the inert quadratic and cubic clauses of these four conjectures
hold. Theorem~\ref{th:dmfour} gives the affine clauses at precision four.
\end{proposition}

\begin{proof}
We use the Frobenius quotients of \eqref{tag:N6.3} for $p>23$.
The smaller eligible primes are checked at the end.
By Lemma~\ref{lem:sb-canonical} the rational $T$ of
Lemma~\ref{lem:sb-rational} in signature four equals $s^\varphi$
modulo $p^2$, where $s$ is the signature-four variable and
$A=F_{4,p}$.

The next two changes of variable use the notation of
\eqref{tag:N6.2} and \eqref{eq:sb-L}. The entry $t$ is the reference
parameter, $d$ its signature and $W$ is the ratio
$F_4(s)^2/F_d(t)^2$ at the cusp.
\[
\begin{array}{c|r|cccc}
 b & d & t & s & W & x_0\\\hline
 16,256&3&t_3(x)&t_4(x)&M_4/M_3&1/3\\
 -8,-512&2&x&4x/(1+x)^2&1+x&1/2
\end{array}
\]
At the indicated centres $t=1/2$ and $s=4/3,8/9$, respectively.
The derivatives $t'(x_0)$ are $-9/4,1$, and $s'(x_0)$ are
$4,16/27$, so $s,W$ are regular functions of the local parameter
$t$. Set $S=s$ for the first base of each pair and $S=1-s$
for the second. Put $X=S/(S-1)$, $f=(1-S)W$,
$K=F_{d,p}(t)$ and $L=t^\varphi$. By \eqref{eq:sb-square},
the equality just proved and the quotient of the period identity
in the table, we have
\begin{equation}\label{eq:mix19}
 v(X):=\sum_{k<p}V_k^{(4)}(X/64)^k
   \equiv \frac{f(t)}{f(L)}K(t)^2\pmod{p^2}.
\end{equation}
In the reflected case use $F_{4,p}(1-s)^2=F_{4,p}(s)^2\bmod p^2$.
For the first row $x^\varphi$ is taken on the local inverse branch
at $x_0$ since the centre is rational and the map is unramified.
These are identities at the generic point before taking the Laurent
expansion, as in Section~\ref{ai:local}.

Let $u=t-1/2$. At these inert primes $K$ is odd in $u$ modulo $p^2$
by \eqref{tag:N6.8}. Put $C=K'(1/2)^2$. Then
$C=16R_3/9,R_1\bmod p^2$ respectively, by taking the coefficient of
$u^2$ in $K(t)^2=H_{d,p}(4t(1-t))$ and using \eqref{tag:N6.9}.
The image $L-1/2$ is odd in $u$ by the Fricke action or Legendre
reflection, and has at most a simple pole modulo $p^2$ by
Section~\ref{ai:local} or \eqref{ai:legendre}.
Differentiating the mirror equation gives
$L'=p L(1-L)/(t(1-t)K^2)\bmod p^2$.
Since $L-1/2\equiv u^p\bmod p$, the coefficient of $u^{-2}$ in $L'$
is $p/C$. Thus $L-1/2$ has principal part $-p/(Cu)$
and zero constant term. Its square has no terms of degree below
$p-1$ modulo $p^2$. With $\alpha=(d\log f/dt)(1/2)$ we conclude
from \eqref{eq:mix19} that
\[
 v(X)=\alpha p u+(C+\alpha^2 p)u^2+O(u^3)\pmod{p^2}.
\]
Indeed the pole in $1/f(L)$ gives $\alpha p u$ after the double
zero of $K^2$ is removed, and $K^2$ has zero cubic coefficient.

Write $\theta=X\,d/dX=B\,d/dt$ with $B=X/(dX/dt)$.
The rational substitutions above give
\[
 \begin{array}{c|rrr}
 b&\alpha&B(1/2)&B'(1/2)\\\hline
 16&-4&1/4&-1/3\\
 256&0&-1/4&1/3\\
 -8&-14/3&1/6&-1/9\\
 -512&4/3&-1/6&1/9
 \end{array}
\]
by $B=S(1-S)/(dS/dt)$ and
$\alpha=(W'/W-S'/(1-S))(1/2)$ in the $t$ coordinate.
Hence $M_1=\alpha pB$ and
$M_2=2B^2(C+\alpha^2p)+\alpha p B B'$ at the centre.
Finally \eqref{eq:26b} gives
$(1-X)^2 M_3=-3(X^2-X)M_2-(3X^2-9X/4)M_1$ since
$M_0=0\bmod p^2$. This yields the four rows. For the remaining
primes $5,7,11,13,17,19,23$, direct summation on the applicable
rows gives the same congruences. The script
\texttt{mixed19.py} computes the recurrence in integers before
reduction and checks all four rows, including these primes, in
$876$ admissible pairs through $3001$.
\end{proof}

\subsection{The first three moments at four pairs of CM points}
\label{sec:pair19}

We give a three-digit derivative formula that applies even if the
constant term vanishes modulo $p^2$. The local coordinate has a
symmetry of order two or three. This symmetry forces the relevant
coefficient of the canonical quotient to have a fixed sign.

\begin{theorem}\label{th:pair19}
Let $p>3$ be prime and exclude $7$ in entries $27,28$. Write
\[
 M_j(b)=\sum_{k=0}^{p-1}\frac{k^j V_k^{(e)}}{b^k},\qquad
 \delta=\left(\frac{-D}{p}\right).
\]
In the following table each pair is in the order of the indicated
conjectures in \cite[\S3]{Sun21}. The representation and $L_0$
apply when $\delta=1$.
\[
\begin{array}{c|cc|rr|cc|l|r}
 i&e&D& b & b' & w & w'&\text{representation}&L_0\\\midrule
 24,25&3&3&3&243&7/8&1/8&4p=x^2+27y^2&x^2\\
 27,28&4&7&1&4096&8/9&1/9&p=x^2+7y^2&4x^2\\
 29,30&4&3&16&256&1&0&p=x^2+3y^2&4x^2\\
 31,32&4&4&-8&-512&7/9&2/9&p=x^2+4y^2&4x^2
\end{array}
\]
In all four rows, using $b,w$ or $b',w'$ together,
\begin{equation}\label{eq:pair19}
 M_1(b)+w M_0(b)\equiv w\delta p\pmod{p^3}.
\end{equation}
When $\delta=1$, both $M_2$ and $M_3$ are given modulo $p^3$ by
$A L_0+Bp+C p^2/L_0$ with the respective triples below.
{\small
\[
\begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{M_2}&\multicolumn{3}{c}{M_3}\\
 i&A&B&C&A&B&C\\\midrule
24 & 13/16&-27/8&1/8&-111/128&293/64&-147/64\\
25 & 1/16&-1/8&-1/8&7/128&-5/64&-5/64\\
27 & 1048/1323&-4336/1323&16/147&-59704/83349&107600/27783&-169160/83349\\
28 & 19/1323&-52/1323&-8/441&547/83349&-269/27783&-562/83349\\
29 & 11/9&-43/9&-1/9&-37/18&82/9&-43/18\\
30 & 2/9&-4/9&-4/9&7/18&-7/9&-11/18\\
31 & 29/54&-64/27&2/9&-65/243&160/81&-427/243\\
32 & -1/54&-1/27&1/9&-5/486&-1/81&-5/243
\end{array}
\]
}
When $D=7$ and $\delta=-1$, put
$R_7(p)=\sum_{k=0}^{(p-1)/2}\binom{2k}k^3/(k+1)$. Then
\[
\begin{array}{c|cc}
 b&M_2(b)&M_3(b)\\\midrule
 1&-8R_7(p)/63+2048p/1323&512R_7(p)/1323-166528p/83349\\
 4096&-8R_7(p)/63-178p/1323&-8R_7(p)/1323-863p/83349
\end{array}\qquad\bmod p^2 .
\]
Thus \cite[Conjectures~3.27 and 3.28]{Sun21} hold in full.
Together with Propositions~\ref{prop:inertmom19} and \ref{prop:mixed19}
this proves both moment clauses of \cite[Conjectures~3.24, 3.25
and 3.29--3.32]{Sun21}. In these last six conjectures the affine
clause asks for a fourth digit beyond \eqref{eq:pair19}, computed in Theorem~\ref{th:dmfour}.
\end{theorem}

\begin{proof}
Take $p>23$ for the geometric argument. Write $d=27,64$ as in
Theorem~\ref{th:sb-lift}. We work near the point for the second base
of each pair, $t_0=d/(d-b')$, and obtain the first base by reflection.
Let $t$ be the variable, $T=t^\varphi$, and $f=t(1-t)$. For the
second and first bases, respectively, choose
\[
 (X,D_*,\theta)=
 \left(\frac{t}{t-1},1-t,f\partial_t\right),\qquad
 \left(\frac{t-1}{t},t,-f\partial_t\right).
\]
Thus $\theta=X\partial_X$. Write $V=v(X)$ and
$H=H_{e,p}(4f)$. Theorem~\ref{th:sb-lift} and Fricke equivariance give
\[
 V=\frac{D_*(t)}{D_*(T)}H\pmod{p^3}.
\]
In particular $T=1-(1-t)H/v(t/(t-1))$ at this precision in the
generic localization. We will use this expression to control poles.

\smallskip\noindent\textit{Coordinates and symmetry.}
Use $j_3,j_4$ of Section~\ref{ai:fiveperiods}, in the orientation
$j_3=27(1+8t)^3/(t(1-t)^3)$ and $j_4=64(1+3t)^3/(t(1-t)^2)$.
In the three rows with $j_0=0$ or $1728$ choose $u$ by
$u^r=(j_e(t)-j_0)/c$, where $c=[(t-t_0)^r](j_e(t)-j_0)$ and
$u'(t_0)=1$. In the remaining row solve the level-seven equation
$j_7(w_7)=j_4(t)$ of the proof of Conjecture~6.3 in
Section~\ref{sec:aims}, choosing $w_7=-7$ at $t_0$ and
$u=(w_7+7)/(w_7-7)$. In all four rows the coefficients are
rational and the coordinate derivative is a unit. More explicitly,
\[
\begin{array}{c|r|r|r|r}
 i&t_0&j_0&r&u''(t_0)/u'(t_0)\\\midrule
 24,25&-1/8&0&3&64/9\\
 27,28&-1/63&-3375&2&3591/64\\
 29,30&-1/3&0&3&3\\
 31,32&1/9&1728&2&-27/4
\end{array}
\]
For the radical coordinates the last entry equals
$2[(t-t_0)^{r+1}](j_e(t)-j_0)/(rc)$. For the septic row use
$w_7'=j_4'/j_7'$ and
$w_7''/w_7'=j_4''/j_4'-w_7'j_7''/j_7'$.

Let $U$ be the image coordinate. For $\zeta$ a primitive $r$th root,
\[
 U(\zeta u)=\zeta^p U(u),\qquad U\equiv u^p\bmod p .
\]
In the radical cases the $r$th power of $U$ is invariant because
the canonical quotient on the $j$-line is independent of the
prime-to-$p$ level structure. This uses the same descent as in
Section~\ref{ai:local}. In the generic localization the quotient of
the two values of $U$ is an $r$th root of unity, uniquely determined
by reduction. In the septic case the level-seven Fricke involution
commutes with the canonical quotient and negates $u$, as in
Section~\ref{ai:tangent}. These symmetries hold to every precision.

\smallskip\noindent\textit{The linear coefficient to three digits.}
In the following display put $J=f\,du/dt$, $B=D_*/J$, with $J,B$
viewed as functions of $u$. The full mirror equation
$q\,dt/dq=f H_e(4f)$ follows from \eqref{tag:N6.2}. Differentiating
before truncating, as in \eqref{tag:N6.4}, and using the three-digit
quotient in the proof of Theorem~\ref{th:sb-lift}, we have
\[
 E:=\frac p{U'}\equiv \frac{J(u)H}{J(U)},\qquad
 V\equiv B(u)\frac{E}{B(U)}\pmod{p^3},\qquad
 E(\zeta u)=\zeta^{1-p}E(u).
\]
Here $U'=dU/du$ and $p/U'$ denotes the inverse of $U'/p$ at the
generic point. The division by $p$ is made in the exact mirror
equation. In particular the last identity follows from the exact
symmetry before any loss of precision.

We detail the Laurent expansions. At an ordinary point $V(0)$ is
a unit by Corollary~\ref{cor:sb-CM}, where $0$ refers to $u=0$.
At an inert point $V(0)\equiv0\bmod p^2$ by
Corollary~\ref{cor:sb-inert} and Propositions~\ref{prop:sb-four}
and \ref{prop:sept19}. The reduction of $V$ then has order exactly
two, by \eqref{eq:sb-square} and simplicity of the roots in
\eqref{tag:N6.8}. These facts hold for both bases. In particular,
writing $V_{*}=v(t/(t-1))$ for the second base, we have
\[
 T-t^p=pN/V_{*}\pmod{p^3},\qquad
 pN=(1-t^p)V_{*}-(1-t)H
\]
with $N$ regular, since the numerator vanishes modulo $p$.
At an ordinary point $U$ is regular and has zero constant term by
symmetry. Thus $E$ is regular with unit constant term. It satisfies
$[u]E=0$, since $p\equiv1\bmod r$ in all ordinary cases.
Consequently $[u](EU)=p$ and $[u](EU^j)=0$ for $j\ge2$.

At an inert point $U$ has pole order at most two modulo $p^2$
by the same fraction for $T$ and the change to $u$. The symmetry
reduces this to at most one, since $p\equiv-1\bmod r$ and
$-2\not\equiv-1\bmod r$. Hence $\bar N$ vanishes to order at least
one, because the coordinate derivative is a unit. Modulo $p^3$,
expanding $pN/V_{*}$ about any lift of $\bar V_{*}$ with an exact double
zero bounds the pole order by three. Indeed the term with the
square of this lift in the denominator contains $p^2\bar N$,
and the quadratic Taylor correction in the change to $u$ has pole
order at most two.

Now $E=V B(U)/B(u)$ is regular modulo $p^2$, with constant
term zero at that precision. The possible pole in $B(U)$ is
absorbed by the double zero of $\bar V$. Also $[u]E=0$ by symmetry,
as $1\not\equiv1-p\bmod r$. Writing $e_2=[u^2]E$, we have
$e_2$ a unit. In $U'=p/E\bmod p^3$ there is therefore no term
below degree $-2$. The pole bound of three and $p>3$ imply that
the principal part of $U$ modulo $p^3$ is exactly
$-p/(e_2u)$. It follows that $E=V B(U)/B(u)$ is regular modulo
$p^3$ as well. The double pole at order $p^2$ is absorbed by
$\bar V$, and the simple pole at order $p$ by $V(0)=0\bmod p^2$.
This proves
\[
 [u]E=0,\qquad [u](EU)=-p,\qquad [u](EU^j)=0\quad(j\ge2)
 \pmod{p^3}.
\]
For the middle equality use $[u]U\equiv0\bmod p$ and
$[1]E\equiv0\bmod p^2$. The case $j=2$ follows by symmetry.
For $j\ge3$, at most two factors of $U$ can contribute a term
of degree below $p$, so the product starts at degree at least $p-2$.

In either case, expanding $1/B(U)$ to first order now gives
\[
 M_1=(\theta\log B)(0)(M_0-\delta p)\pmod{p^3}.
\]
For the second base
$(\theta\log B)(0)=-(1-t_0)-f(t_0)u''(t_0)/u'(t_0)=-w'$.
The first base replaces this coefficient by $-1+w'=-w$.
This proves \eqref{eq:pair19}.

\smallskip\noindent\textit{The ordinary moments.}
The normalized parameters in Proposition~\ref{prop:26} are
$(1,\beta,1)$, with $\beta=5/9$ or $5/8$. Use $X=d/b$ either
for $b$ or for its partner and set
\[
 P=(1-X)^2,\quad Q=X^2-X,\quad W=X^2-2\beta X,\quad
 U_*=3X^2-(1+2\beta)X,\quad R=X^2-\beta X .
\]
By the boundary calculation of Proposition~\ref{prop:sb-third}
we have
\[
 \begin{aligned}
 2P M_0 M_2&\equiv Wp^2+P M_1^2-2Q M_0M_1-W M_0^2,\\
 P M_3&\equiv-3Q M_2-U_*M_1-R M_0\pmod{p^3}.
 \end{aligned}
\]
Substitute $M_0=L_0-2p-p^2/L_0$ from Corollary~\ref{cor:sb-CM}
and $M_1=w(p-M_0)$. Explicitly,
\[
 M_2=\frac{Pw^2+2Qw-W}{2P}M_0
       -\left(w^2+\frac{Qw}{P}\right)p
       +\frac{Pw^2+W}{2P}\frac{p^2}{L_0}\pmod{p^3}.
\]
Substitution into the second identity gives the other triple of
coefficients in the table.

\smallskip\noindent\textit{The inert septic pair.}
Use a new variable $z$ with $z_0=64$, so $X=z$ or $X=1/z$
in the order $b=1,4096$. Put $s=z/(z-1)$. By \eqref{ai:Gfinite}
and Lemma~\ref{ai:Gtrunc},
\[
 H_{4,p}(4s(1-s))\equiv
 \frac{\sqrt{1-z}}{(\sqrt{1-z})^\varphi} H_{2,p}(z)
 \pmod{p^2}.
\]
At $X=z$ and $1/z$ the two factors from \eqref{eq:sb-lift}
have numerators $1-s$ and $s$, respectively. Thus
\[
 v(X)\equiv\frac{D_*}{D_*^\varphi}H_{2,p}(z),\qquad
 D_*=(1-z)^{-1/2}\quad\text{or}\quad -z(1-z)^{-1/2}
 \pmod{p^2}.
\]
Both branches have $D_*(z_0)/\sigma(D_*(z_0))=-1$.
Let $a$ be the odd coordinate used for Conjecture~6.3 in
Section~\ref{sec:aims}, and $S,K,T_2$ the first three moments
starting at degree zero of $H_{2,p}(64)$. As proved there,
\[
 S=0,\qquad K=\kappa p,\qquad
 T_2=-32K/63+8R_7(p)/63,\qquad \kappa=8/21\pmod{p^2}.
\]
In \eqref{tag:N6.15} the terms with $k>(p-1)/2$ vanish modulo
$p^2$ even after division by $k+1$.

Set $\alpha=(\theta_z\log D_*)(z_0)=-32/63,31/63$, respectively,
and $\gamma=z_0/(2(1-z_0))=-32/63$.
In \eqref{tag:N6.6} the term inside the parentheses added to
$H_{2,p}$ is
$-\delta p\,\alpha\,\sigma(J_0 z_1)a/(z_0J)$, where
$z_j=[a^j]z$. Since $J\,dz/da$ is a rational constant times
$z\sqrt{1-z}$, we have $\sigma(J_0z_1)/(J_0z_1)=-1$ and
$2z_0 z_2/z_1^2=1-\gamma-\kappa$. Applying $\theta_z$ and
$\theta_z^2$ to this correction thus gives
$\Delta K=-\alpha p$ and $\Delta T_2=-\alpha p(\gamma-\kappa)$.
The second derivative with respect to $\log X$ is $\theta_z^2$
in both cases. Including the outer factor $D_*/\sigma(D_{*,0})$
gives
\[
 M_2\equiv-\big(T_2-\alpha p(\gamma-\kappa)
                         +2\alpha(K-\alpha p)\big)\pmod{p^2}.
\]
The second recurrence above, with $M_0=0$ and $M_1=-wp$ modulo
$p^2$, gives $M_3$. This proves the last table.

For the primes $5,7,11,13,17,19,23$ one can sum the recurrence
of Section~\ref{sec:reduction} directly. For example, the inert
septic residues $(M_2,M_3)$ are
\[
 \begin{array}{c|rrrr}
 b\backslash p&5&13&17&19\\\midrule
 1&(23,3)&(149,56)&(42,76)&(27,219)\\
 4096&(13,23)&(162,160)&(229,172)&(293,137)
 \end{array}
\]
modulo $p^2$. The script \texttt{pair19.py} verifies all small
cases and checks the tables through $3001$, giving $3430$ affine
congruences, $1676$ ordinary moment pairs and $436$ inert septic
moment pairs.
\end{proof}

\section{Alternating sums and their higher moments}\label{sec:alternating19}
For the fixed point of the involution we can obtain the extra digit
without lifting that point. We first compute the boundary term at a
general parameter and then evaluate the four signatures.
\subsection{An alternating midpoint transfer at three digits}
\label{sec:alt19}

The negative bases for the four complementary convolutions in
Section~\ref{sec:advances} have a common feature. Their even and
odd Legendre indices give different third digits. A finite sum of
binomial products computes that difference, including the case of
an arbitrary $p$-adic parameter.

Fix a prime $p>3$. For $a\in\Zp$ write $n=\langle-a\rangle_p$ for
the least nonnegative residue of $-a$, $h=(p-1)/2$ and $c=a(1-a)$.
Define
\[
 A_j(x)=\binom{x}{j}\binom{x+j}{j},\qquad
 v_k^*(a)=\sum_{j=0}^k A_j(k)A_j(-a),\qquad
 Y_a(X)=\sum_{k=0}^{p-1} v_k^*(a)X^k .
\]
Thus $v_k^*(a)$ is the Newton expansion in the argument $-a$ of the polynomial studied in \cite{IIIA}.
We will use the polynomials
\[
 F_a(t)=\sum_{j<p}\frac{(a)_j(1-a)_j}{(j!)^2}t^j,\qquad
 T_a(z)=\sum_{j<p}\frac{(1/2)_j(a)_j(1-a)_j}{(j!)^3}z^j.
\]
Here all sums start at zero unless a lower bound is given.
Write $\theta=X\,d/dX$, $M_i=(\theta^iY_a)(-1)$ and
$K_a=T_a'(1)$. As before $P_j$ is the Legendre polynomial.
Summation of $\sum_{k\ge j} A_j(k)X^k=\binom{2j}jX^j/(1-X)^{2j+1}$
gives
\[
 Y_a(X)=\left[\frac{1}{1-X}T_a\left(\frac{-4X}{(1-X)^2}\right)\right]_{<p}
       =\left[\frac{1}{1-X}F_a\left(\frac{X}{X-1}\right)^2\right]_{<p}
\]
by Clausen's formula. Pfaff's transformation of the two equal factors,
using the two choices of the upper parameter, gives the convolution
of Section~\ref{sec:advances} for $a=1/e$, normalized by $d^k$.
These transformations are formal at zero
\cite[\S\S15.8, 16.12]{doDLMF}. In particular in the variable $X$
the triple of Proposition~\ref{prop:26} is $(1,1-2c,1)$ for this
convolution. The same differential equation holds for every $a$ by
the calculation leading to \eqref{eq:vrec}, which uses only the
complementarity of the parameters.

\begin{theorem}\label{th:alt19}
For every $a\in\Zp$,
\[
 \begin{aligned}
 M_0+2M_1&\equiv(-1)^n p\pmod{p^3},\\
 M_0&\equiv T_a(1)+
 \begin{cases}
 0,& n\ {\rm even},\\
 p^2/P_n'(0)^2,& n\ {\rm odd}
 \end{cases}
 \pmod{p^3}.
 \end{aligned}
\]
If $n$ is odd, then $M_0\equiv0\bmod p^2$ and
\[
 M_2\equiv-K_a/2+p/2,\qquad M_3\equiv3K_a/4-cp/2\pmod{p^2}.
\]
\end{theorem}

\begin{proof}
The identity
\[
 (k+1-j)A_j(k+1)+(k-j)A_j(k)=(2k+1)A_j(k)
\]
follows by taking the ratio, with the zero boundary at $k=j-1$.
Summing with sign $(-1)^k$ gives $(p-j)A_j(p)$, which equals
$p(-1)^j\prod_{r=1}^j(1-p^2/r^2)$. Thus
$M_0+2M_1\equiv pF_a(1)$. Interpolate $F_a$ in the parameter
at $-n,p-n$. The two values are $P_n(1-2t)$ and
$P_{p-1-n}(1-2t)$. The linear remainder is divisible by
$(a+n)(a+n-p)$ over $\Zp$, by division by the monic quadratic.
This is the argument of \eqref{tag:N6.8}. Both polynomials have
value $(-1)^n$ at $t=1$, proving the first assertion.

For the unweighted sum put $b_j=\binom{2j}j/4^j$ and
$Q_j=\sum_{k<p}(-1)^k A_j(k)$. Then
\begin{equation}\label{eq:s19Q}
 Q_j=(-1)^j b_j
 \left(1+\frac12\sum_{r=1}^j\frac{(p)_r(-p)_r}{(1/2)_r r!}\right).
\end{equation}
Indeed $Q_j/\binom{2j}j$ is the coefficient of $x^{2j}$ in
$(1+x)^j(1+(1+x)^p)/(2+x)$ by geometric summation. To compute
the coefficient, let $s=x^2/(1+x)$. We have
$dx/(x(2+x))=ds/(s(4+s))$. The two branches
$1+x$ and $(1+x)^{-1}$ have the same $s$. Changing variables by
$x\mapsto-x/(1+x)$ in the residue, the term $(1+x)^p$ can be
replaced by the average of these two $p$th powers. This average is
\[
 C(s)=\cosh(2p\,\operatorname{arsinh}(\sqrt{s}/2))
     =\sum_{r=0}^p\frac{(p)_r(-p)_r}{(1/2)_r r!}(-s/4)^r .
\]
For the last equality, differentiation gives
$s(4+s)C''+(2+s)C'-p^2C=0$ and $C(0)=1$.
The residue substitution has multiplicity two, so the desired
coefficient is $2[s^j](1+C(s))/(4+s)$, proving \eqref{eq:s19Q}.

For $0\le j<p$ let $f_j=b_j\sum_{r=1}^j1/(b_r r^2)$ with
$f_0=0$. The ratios $b_j/b_r$ are $p$-integral when $r\le j<p$.
Consequently the product expansion of $(p)_r(-p)_r$ gives
\[
 Q_j\equiv(-1)^j\big(b_j-p^2 f_j/2\big)\pmod{p^4}.
\]
In the correction term replace $-a$ by $n$ modulo $p$. The main term
is $T_a(1)$, and the correction is $-p^2 L(P_n)/2$ where the
rational linear functional $L$ is given by $L(t^j)=f_j$ in the
coordinate $y=1-2t$. We now compute this functional exactly.
Set $\mathscr D=(y^2-1)d^2/dy^2+y\,d/dy$. Since
$\mathscr D(t^j)=j^2t^j-j(j-1/2)t^{j-1}$ for $j\ge1$ and
$j^2 f_j-j(j-1/2)f_{j-1}=1$, we have
\[
 L(\mathscr D g)=g(-1)-g(1)
\]
for polynomials in $y$. The elementary Legendre recurrences
\cite[\S14.10]{doDLMF} yield, for $r\ge2$,
\[
 \mathscr D(P_r-P_{r-2})=r^2P_r-(r-1)^2P_{r-2}.
\]
In detail, $\mathscr D P_r=r(r+1)P_r-yP_r'$ and
$y(P_r'-P_{r-2}')=rP_r+(r-1)P_{r-2}$.
The endpoint values of $P_r-P_{r-2}$ are zero. Starting with
$L(P_0)=0$, $L(P_1)=-2$ we conclude
\[
 L(P_{2m})=0,\qquad
 L(P_{2m+1})=-2\prod_{i=1}^m\frac{(2i)^2}{(2i+1)^2}
             =-2/P_{2m+1}'(0)^2 .
\]
The last derivative is a unit when $2m+1<p$. This proves the
second congruence.

We turn to the inert calculation. In this paragraph $n$ is odd.
Let $u=X/(X-1)$, $y=1-2u$ and $B=1-X=2/(1+y)$.
Then, as an identity of polynomials in $X$,
\[
 Y_a(X)=B^{p-1}\big[(1-u)^p F_a(u)^2\big]_{<p},
\]
where truncation on the right is in $u$. Indeed each retained term
has degree at most $p-1$ after multiplication by $B^{p-1}$, and
the omitted terms vanish to order $p$ at $X=0$. By the interpolation
already used, $F_a(u)^2\bmod p^2$ is even in $y$ and has degree below
$p$ modulo $p^2$. To see the degree assertion directly, with
$l=\min(n,p-1-n)$ the coefficients beyond $l$ have a factor $p$,
and those beyond $p-1-l$ have two. By the terminating Clausen
interpolation of \eqref{tag:N6.8}, $F_a(u)^2\equiv T_a(1-y^2)$
modulo $p^2$. Here $F_a(1/2)\equiv0\bmod p^2$, so
$T_a(1)\equiv0\bmod p^2$.

Put $J(y)=2^{p-1}[(1-u)^p F_a(u)^2]_{<p}$. Then $J(0)\equiv0$
modulo $p^2$ by the unweighted transfer. We claim
$[y^2]J\equiv-K_a\bmod p^2$. Indeed,
$(1-u)^p\equiv1-p\ell(u)\bmod(p^2,u^p)$ for
$\ell(u)=\sum_{i=1}^{p-1}u^i/i$.
Apply the argument of \eqref{tag:D10} to $A(u)=P_l(1-2u)^2$.
Here $2l<p$ and $l$ is odd. The omitted part of $A\ell$ is
$u^p E(u)$ modulo $p$, with
$E(u)=-\int_0^1(A(t)-A(u))/(t-u)\,dt$.
The integrand is polynomial of degree at most $2l-1$ in $t$,
and $E(1-u)=-E(u)$. Thus the omitted part has no quadratic term
in $y$, as $u^p=(1-y^p)/2$ in $\Fp$. The retained quadratic
coefficient is $-K_a\ell(1/2)$ modulo $p$. Since
$\ell(1/2)\equiv(2^{p-1}-1)/p$, the two corrections cancel.

Finally $\theta=(y^2-1)d/(2\,dy)$ and
$Y_a=(1+y)^{1-p}J(y)$. At $y=0$, $M_1\equiv-p/2\bmod p^2$ and
therefore $J'(0)\equiv p\bmod p^2$. Hence
$M_2\equiv(-K_a+(1-p)p)/2$. In \eqref{eq:26b} the coefficients
at $-1$ are $P=4$, $Q=2$, $U=6-4c$, $R=2-2c$ and $E\equiv0\bmod p^3$.
This gives the formula for $M_3$.
\end{proof}

\subsection{The comparison of signatures six and two}
\label{sec:trip19}

The remaining central values in signature six can be computed without
a modularity assumption on the square root of $E_4$. We give the
calculation since the third digit in the split case and the second
digit of the inert derivative require different comparisons.
Write $\chi=(p/3)$.

\begin{lemma}\label{lem:trip19}
If $p\equiv1\bmod4$, then
$T_{1/6}(1)\equiv\chi T_{1/2}(1)\bmod p^3$.
If $p\equiv3\bmod4$, then
$K_{1/6}\equiv-\chi K_{1/2}/3\bmod p^2$.
\end{lemma}
\begin{proof}
Use the square $G(x)=\Gamma_p(x)^2$ of Morita's gamma function
\cite{dbMorita}. We recall all product facts needed here. On positive
integers $G(m)$ is the square of the product of $1\le i<m$ prime
to $p$. Values modulo $p^j$ are periodic modulo $p^j$, since the
product of all units in a complete interval has square one by
inversion. This defines $G$ on $\Zp$. Thus $G(x+1)/G(x)$ equals
$x^2$ on units and one on multiples of $p$. In particular
$G(0)=G(1)=1$, and $G(x)G(1-x)=1$ by the recurrence and continuity.

For $b=2,3$ and $N$ a positive integer, grouping the factors gives
\begin{equation}\label{eq:gamma19}
 \frac{\prod_{j=0}^{b-1}G(N+j/b)}
      {G(bN)\prod_{j=0}^{b-1}G(j/b)}
 = b^{-2(bN-\lceil bN/p\rceil)}.
\end{equation}
Indeed the nonzero residues among $0,\ldots,bN-1$ in the product
are divided by $b$ before squaring, with multiples of $p$ omitted.
For $b=3$ take positive integers $N$ tending $p$-adically to $1/12$.
Then $3N=r+pL$ with $1\le r<p$ the representative of $1/4$.
The right side of \eqref{eq:gamma19} becomes
$3^{-2(r-1)}(3^{p-1})^{-2L}$. Exponents in $\Zp$ on principal units
are understood by the binomial series. When $p\equiv1\bmod4$,
$r=(3p+1)/4$ and $L\longrightarrow-3/4$, so the limit is
$(3/p)=\chi$. Indeed $(3^{p-1})^{1/2}=(3/p)3^{(p-1)/2}$
by the choice of the root congruent to one. When $p\equiv3\bmod4$,
$r=(p+1)/4$ and $L\longrightarrow-1/4$, giving $3(3/p)=-3\chi$.
As $G(1/3)G(2/3)=1$ and $G(3/4)=1/G(1/4)$, we have proved
\begin{equation}\label{eq:trip19}
 \frac{G(1/12)G(5/12)}{G(1/4)^2}=
 \begin{cases}\chi,&p\equiv1\bmod4,\\-3\chi,&p\equiv3\bmod4.\end{cases}
\end{equation}

For a parameter $a$ with $a(a+1)$ a unit the contiguous relation is
\begin{equation}\label{eq:contig19}
 (a+1)^2T_{a+2}(1)\equiv a^2 T_a(1)\pmod{p^3}.
\end{equation}
To verify it let $g_k=(1/2)_k(a)_k(-a-1)_k/(k!)^3$.
The $k$th summand of the difference is
\[
 -\frac{2(2a+1)}{a(a+1)}
 \big((k+1)^3g_{k+1}-k^3g_k\big).
\]
This follows on multiplying out
$(k+1/2)(k+a)(k-a-1)-k^3$.
At the boundary $g_p$ is integral because each of the three rising
factorials contains a multiple of $p$.

For $w=p\lambda$, $\lambda\in\Zp$, put $U=2^{p-1}$. We need
\begin{equation}\label{eq:small19}
 T_w(1)\equiv U^{2\lambda},\qquad
 G(w/2)G((1-w)/2)\equiv U^{2\lambda}/G(1/2)\pmod{p^3}.
\end{equation}
For the first congruence expand
$(w)_k(1-w)_k/(k!)^2\equiv w/k-w^2/k^2\bmod p^3$ for $1\le k<p$.
The quadratic coefficient is $-\sum_{k=1}^{p-1}b_k/k^2$.
Modulo $p$, $b_k\equiv(-1)^k\binom hk$. The product identity
\[
 \prod_{j=1}^h(1+X/j)^{-1}=\sum_{k=0}^h(-1)^k\binom hk\frac{X}{X+k}
\]
follows by residues. Taking its quadratic coefficient shows that
the coefficient of $w^2$ is $(H_h^2+H_h^{(2)})/2\bmod p$, where
$H_m^{(i)}=\sum_{r=1}^m r^{-i}$ and $H_m=H_m^{(1)}$.
Here $H_h^{(2)}\equiv0$ by pairing the two halves of the full sum,
and $H_h\equiv-2(U-1)/p$ by \cite{aiLehmer}. Hence the quadratic
coefficients in $\lambda$ agree modulo $p^3$.
The two sides have constant term one and agree at $\lambda=1$,
since the terminating Clausen identity gives
\[
 T_p(1)=P_{p-1}(0)^2=\binom{p-1}h^2/U^2\equiv U^2\pmod{p^3}.
\]
For completeness, the product of $1-p/i$ over $1\le i\le h$
is $(-1)^h\binom{p-1}h$. Also
$\prod_{i=1}^h (1-p/(2i))=(-1)^h\binom{p-1}h/U$ by separating
the odd factors. The ratio of the first product to the square
of the second is $1-p^2 H_h^{(2)}/4\equiv1\bmod p^3$.
This proves the binomial congruence and determines the linear term.

For the second assertion of \eqref{eq:small19}, $G(w/2)^2\equiv G(w)$
modulo $p^3$. Indeed each block of units
$\prod_{i=1}^{p-1}(pj+i)$ is congruent to $(p-1)!$ to that precision
by Wolstenholme's congruence \cite{doWolst} and
$H_{p-1}^{(2)}\equiv0\bmod p$. Apply this first at $w=2pL$,
$L$ a positive integer, then use continuity. In \eqref{eq:gamma19}
with $b=2$ and $N=pL$ the right side is $U^{-4L}$.
Let $2L\to\lambda$ and use reflection at $(1+w)/2$. This proves
\eqref{eq:small19}.

For $a=1/2,1/6$ take $n=\langle-a\rangle_p$. When $n=2m$ is even,
write $w=a+n=p\lambda$. Applying \eqref{eq:contig19} successively
at $w-2j$ for $1\le j\le m$ only involves units and gives
\[
 \begin{aligned}
 T_a(1)
 &\equiv T_w(1)\prod_{j=1}^m\frac{(2j-1-w)^2}{(2j-w)^2}\\
 &= T_w(1)\frac{G((1-a)/2)G(a/2)}
                   {G((1-w)/2)G(w/2)}
 \equiv G(1/2)G((1-a)/2)G(a/2)\pmod {p^3}.
 \end{aligned}
\]
The first line of \eqref{eq:trip19} proves the split assertion
since both indices are even for $p\equiv1\bmod4$.

When $p\equiv3\bmod4$, both $n$ and $n'=p-1-n$ are odd.
Denote $D_j=P'_j(0)$. The interpolation leading to
\eqref{tag:N6.8} gives
$-K_a\equiv((1-\lambda)D_n+\lambda D_{n'})^2\bmod p^2$.
As $P_n\equiv P_{n'}\bmod p$ by their binomial expansions,
one may replace this square by $(1-\lambda)D_n^2+\lambda D_{n'}^2$.
For odd $j<p$ we have exactly
\[
 D_j^2=\frac{4G(1+j/2)G((1-j)/2)}{G(1/2)}
\]
by $D_j=j P_{j-1}(0)$ and the recurrence of $G$.
Set $B(X)=4G(1-a/2+X/2)G((1+a)/2-X/2)/G(1/2)$.
Then $D_n^2=B(p\lambda)$ and $D_{n'}^2=B(-p(1-\lambda))$
by interchanging the factors. On any residue class,
$G(x+pt)$ is affine in $t$ modulo $p^2$. To see this, the ratio
$G(x+p)/G(x)$ is one modulo $p$ and is unchanged modulo $p^2$ by
replacing $x$ with $x+p$, since the sum of the reciprocals of the
units of the block is zero modulo $p$. Iterate and pass to the limit.
The same holds for $B(pt)$. The two linear corrections cancel, giving
\[
 -K_a\equiv B(0)=
 \frac{4}{G(1/2)G(a/2)G((1-a)/2)}\pmod{p^2}.
\]
The second line of \eqref{eq:trip19} proves the inert assertion.
\end{proof}

\subsection{Four negative bases and two reflected values}
\label{sec:neg19}

We now specialize $a=1/e$, $e\in\{2,3,4,6\}$ and keep $\chi=(p/3)$.
Here a prime splits if $\lfloor p/e\rfloor$ is even,
equivalently if the representation in the next table exists.
The equivalence follows by reduction of binary quadratic forms of
discriminants $-16,-12,-8$ \cite[Ch.~1]{doCox}.
Put
\[
 L_x=4x^2-2p-p^2/(4x^2),\qquad
 B_1=\binom{(p-3)/2}{(p-3)/4},\qquad B_3=\binom h{(p-5)/6},
\]
using $B_i$ only when their indices are integral. Use $R_1,R_2,R_3$
from \eqref{tag:N6.9}.

\begin{theorem}\label{th:V19}
The following table holds modulo $p^3$ for $p>3$.
\[
\begin{array}{c|c|l|c|c}
 e & \text{base} & \text{split representation} &
 M_0\text{ split} & M_0\text{ inert}\\ \hline
 2&-16&p=x^2+4y^2&L_x&3p^2/(4B_1^2)\\
 3&-27&p=x^2+3y^2&L_x&7p^2/(4B_3^2)\\
 4&-64&p=x^2+2y^2&L_x&13p^2/R_2\\
 6&-432&p=x^2+4y^2&\chi L_x&-31\chi p^2/(12B_1^2)
\end{array}
\]
In particular \cite[Conjectures~4.3 and 4.9]{SunB} hold, since
$\chi=(-1)^{\lfloor p/3\rfloor}$. The third row corrects
\cite[Conjecture~4.8]{SunB} in its split case. The factor
$(-1)^{(p-1)/2}$ on the left there must be omitted for split primes.
\end{theorem}

\begin{proof}
For $e=2$ the split evaluation of $T_a(1)$ follows from
\eqref{tag:X5} at base $32$ and Corollary~\ref{cor:universalhalf}.
The split evaluations for $e=3,4$ were established in
Section~\ref{sec:domb} and the proof of Theorem~\ref{th:A24},
respectively. For $e=6$ apply Lemma~\ref{lem:trip19}.
When $n$ exceeds $h$, replacing $a$ by $1-a$ changes $n$ into
$p-1-n$ and preserves all sums. Both indices have the same parity
and their Legendre polynomials agree modulo $p$.
Thus we can use $n=\lfloor p/e\rfloor$ throughout.

In the odd case $n=2m+1$,
$\binom h{h-m}\equiv(-1)^m\binom{2m}m/4^m$ and
$2(h-m)\equiv-n\bmod p$.
Hence Corollary~\ref{cor:universalhalf} and Theorem~\ref{th:alt19}
give
\[
 T_a(1)\equiv-cp^2/P_n'(0)^2,\qquad
 M_0\equiv(1-c)p^2/P_n'(0)^2\pmod{p^3}.
\]
Here the two shifted factors in the corollary are
$p/e$ and $p/e-p$, after the indicated choice of parameter.
Modulo $p$, $P_n'(0)^2\equiv-K_a$, and to one more digit
\eqref{tag:N6.9} and Lemma~\ref{lem:trip19} give
\begin{equation}\label{eq:K19}
 \begin{array}{c|cccc}
 e & 2&3&4&6\\ \hline
 -K_a \bmod p^2 &R_1/4&4R_3/9&R_2/16&-\chi R_1/12 .
 \end{array}
\end{equation}
Now $R_1\equiv4B_1^2$ since $\binom{2r+1}r/B_1=(2r+1)/(r+1)
\equiv2\bmod p$ for $p=4r+3$, and $R_3\equiv B_3^2$.
Substitution gives the table. For $e=4$ its inert entry is
$-13p^2/(9\binom n m^2)$ or $13p^2/(2\binom n m^2)$ according as
$p\equiv5$ or $7\bmod8$, by the binomial comparison in the proof
of Theorem~\ref{th:A24}. At $p=11$ the unweighted sum is
$861\bmod1331$, whereas its negative is $470$. This distinguishes
the corrected statement from the original one.
\end{proof}

\begin{theorem}\label{th:V19moments}
Both moment congruences in each of \cite[Conjectures~3.21--3.23,
3.26, 3.33 and 3.34]{Sun21} hold in their stated ranges.
\end{theorem}

\begin{proof}
For the four negative bases of Theorem~\ref{th:V19} and $p>3$,
the inert values follow from Theorem~\ref{th:alt19} and
\eqref{eq:K19}. For split primes let $A=M_0$, which is a unit.
Then $M_1\equiv(p-A)/2$. In \eqref{eq:26a} the endpoint values are
$v_{p-1}^*(a)\equiv1$, $v_p^*(a)\equiv1-2c\bmod p$. Indeed, modulo $p$
the convolution factors $\big((a)_j/j!\big)^2$ and
$\big((1-a)_j/j!\big)^2$ stop at complementary indices with last
coefficient one for $j<p$. At $j=p$ their coefficients are the
squares of $(a+n)/p$ and $1-(a+n)/p$ modulo $p$ by cancellation of
the unique multiple of $p$ and Wilson's theorem. These arguments are
$a$ and $1-a$ in some order because $p\equiv\pm1\bmod e$.
At $X=-1$ it follows that $\mathcal B\equiv(3-4c)p^2\bmod p^3$.
Consequently
\[
 \begin{aligned}
 8A M_2&\equiv(3-4c)p^2+4M_1^2-4AM_1-(3-4c)A^2,\\
 4M_3&\equiv-6M_2-(6-4c)M_1-(2-2c)A\pmod {p^3}.
 \end{aligned}
\]
Inserting $M_1$ gives the two common formulas
\begin{equation}\label{eq:splitmom19}
 M_2\equiv \frac{cA-p}{2}+\frac{(1-c)p^2}{2A},\qquad
 M_3\equiv\frac{1-3c}{4}A+\frac{cp}{2}-\frac{3(1-c)p^2}{4A}
 \pmod {p^3}.
\end{equation}

The following tables spell out the specializations.
In both tables use $N_i=M_i$ for the negative bases, with
$N_i=\chi M_i$ in row 3.34. For the two other bases take
$N_i=(\theta^iY_{1/2})(16/\mathrm{base})$. Put $D=p^2/x^2$
on the split branch, with $x$ as in Theorem~\ref{th:V19}.
\[
\begin{array}{c|rr}
 & N_2\bmod p^3 &N_3\bmod p^3\\ \hline
 3.21&-24y^2&-16x^2+18p-5D/4\\
 3.22&x^2/2-3p/4+D/16&x^2/4-5D/32\\
 3.23&2x^2-p-D/4&6x^2-3p-3D/4\\
 3.26&4x^2/9-13p/18+5D/72&x^2/3-p/18-D/6\\
 3.33&3x^2/8-11p/16+5D/64&7x^2/16-p/8-23D/128\\
 3.34&5x^2/18-(5+18\chi)p/36+13D/144&
 7x^2/12-(21-5\chi)p/72-19D/96
\end{array}
\]
\[
\begin{array}{c|rr}
 &N_2\bmod p^2 &N_3\bmod p^2\\ \hline
 3.21&R_1/2+3p&-3R_1-10p\\
 3.22&R_1/8+p/2&-3R_1/16-p/8\\
 3.23&R_1/2&3R_1/2\\
 3.26&2R_3/9+p/2&-R_3/3-p/9\\
 3.33&R_2/32+p/2&-3R_2/64-3p/32\\
 3.34&-R_1/24+\chi p/2&R_1/16-5\chi p/72
\end{array}
\]
For the four negative bases the entries result from $c=1/4,2/9,
3/16,5/36$ in order, replacing $p^2/A$ by $D/4$ or $\chi D/4$
in \eqref{eq:splitmom19}. We justify the other two rows.

In signature two the coefficients of $T_{1/2}(z)$ for $h<j<p$
are divisible by $p^3$. Clausen's identity therefore gives
$Y_{1/2}(X)\equiv T_{1/2}(4X(1-X))\bmod p^3$ as a polynomial
identity, since the terms for $j\le h$ have degree below $p$.
In particular reflection $X\mapsto1-X$ sends the evaluation at
$2$ to that at $-1$. Taking ordinary derivatives and using
$\theta^2=X^2\partial_X^2+X\partial_X$,
$\theta^3=X^3\partial_X^3+3X^2\partial_X^2+X\partial_X$
gives row 3.21 from row 3.22 by
\[
 N_2=4M_2-2M_1,\qquad N_3=8M_3-12M_2+6M_1\pmod{p^3}.
\]
Here $6x^2-6p=-24y^2$ in the split case.
At $X=1/2$ the first and third ordinary derivatives vanish
modulo $p^3$, giving $N_3\equiv3N_2$. In the inert case directly
$N_2\equiv-2K_{1/2}\bmod p^2$. In the split case use
\eqref{eq:26a} at $1/2$, where $P=1/4$, $W=-1/4$ and
$\mathcal B\equiv-p^2/4\bmod p^3$. This gives
$N_2\equiv L_x/2-p^2/(2L_x)$ and proves row 3.23.
Finally at $p=3$ the three applicable rows 3.21--3.23 give,
in order, $(2,3),(2,0),(2,6)$ modulo $9$ on both sides, using
$V_0,V_1,V_2=1,8,88$ and $R_1(3)=4$.
\end{proof}

\begin{corollary}\label{cor:allorders19}
Let $a\in\Zp$, $n=\langle-a\rangle_p$, $\lambda=(a+n)/p$,
$c_*= \lambda(1-\lambda)$ and $c=a(1-a)$. All alternating moments
$M_r$ for $r\ge0$ are determined by the central hypergeometric data
of Theorem~\ref{th:alt19} modulo $p^3$ for $n$ even and modulo $p^2$
for $n$ odd. In the even case, $M_0$ is a unit and one has
\[
 M_2\equiv\frac{cM_0-p}{2}+\frac{(1-c_*)p^2}{2M_0}\pmod{p^3}.
\]
\end{corollary}
\begin{proof}
For even $n$, $M_0\equiv P_n(0)^2\ne0\bmod p$.
In the endpoint calculation for \eqref{eq:splitmom19} the two
upper parameters after cancellation at index $p$ are now
$\lambda,1-\lambda$, so $v_p^*(a)\equiv1-2c_*\bmod p$.
Only the boundary changes in \eqref{eq:26a}, which yields the formula.
For odd $n$ the initial moments through order two are given by
Theorem~\ref{th:alt19}. To continue in either case put $\beta=1-2c$.
Apply $\theta^j$ to the recurrence in the form
$\theta^3-X(2\theta+1)(\theta^2+\theta+\beta)+X^2(\theta+1)^3$.
The boundary and all its derivatives remain divisible by $p^3$.
At $X=-1$, for every $j\ge0$ this gives
\[
 \sum_{k<p}(-1)^k v_k^*(a)
 \left(k^{j+3}+(k+1)^j(2k+1)(k^2+k+\beta)
                 +(k+2)^j(k+1)^3\right)\equiv0\pmod{p^3}.
\]
The leading coefficient of the polynomial in parentheses is $4$.
Each step therefore determines $M_{j+3}$ from the preceding moments
without loss of precision.
\end{proof}

\section{The fourth digit of the six affine sums}
\label{sec:dmfour}

We now compute the correction to the canonical quotient in
Theorem~\ref{th:pair19}. The third modular derivative determines the
correction up to a function of $p$th powers. Only its linear
coefficient is needed. A Hecke relation then reduces six coefficients
to two, which can be evaluated at the alternating midpoints.

\begin{theorem}\label{th:dmfour}
Let $p>3$ be prime. Write $\epsilon=(p/3)$, $s=(-1/p)$,
$U=U_{p-3}$ with the convention of Proposition~\ref{prop:dbend},
and $E=E_{p-3}$ for the Euler number, with generating function
$1/\cosh x$. With $M_j$ as in Theorem~\ref{th:pair19}, we have
$\alpha M_1(b)+\beta_0 M_0(b)\equiv Lp+Cp^3\bmod p^4$ as follows.
\[
 \begin{array}{c|c|r|rr|rr}
 i&e&b&\alpha&\beta_0&L&C\\\midrule
 24&3&3&8&7&7\epsilon&278U/3\\
 25&3&243&8&1&\epsilon&-22U/3\\
 29&4&16&1&1&\epsilon&35U/2\\
 30&4&256&1&0&0&-15U/4\\
 31&4&-8&9&7&7s&79E\\
 32&4&-512&9&2&2s&8E
 \end{array}
\]
This proves the affine clauses of \cite[Conjectures~3.24, 3.25
and 3.29--3.32]{Sun21}.
\end{theorem}

\subsection{The two normalizations}

For $e=2,3$ use $a=1/e$, $n=\lfloor p/e\rfloor$,
$c=a(1-a)$ and $M_j=(\theta^jY_a)(-1)$ as in
Theorem~\ref{th:alt19}. We first prove
\begin{equation}\label{eq:affalt}
 2M_1+M_0\equiv(-1)^np+
 \begin{cases}3p^3 E&e=2,\\7p^3 U&e=3\end{cases}\pmod {p^4}.
\end{equation}
Take $z=n+\xi$ with $\xi=-p/e$. Thus $-z=a$ or $1-a$.
Write $f_j(z)=(-z)_j(1+z)_j/(j!)^2$, $F(z)=\sum_{j<p}f_j(z)$,
$A_n=\sum_{j=1}^n(-1)^{j-1}/j^2$, and $H_j^{(2)}=\sum_{i=1}^ji^{-2}$.
The exact telescoping identity in the proof of Theorem~\ref{th:alt19}
gives
\[
 (2M_1+M_0)/p\equiv F(z)-p^2\sum_{j=0}^n f_j(n)H_j^{(2)}
 \pmod{p^3}.
\]
For $x=i+\xi$, $1\le i\le n$, the contiguous relation is
\[
 f_j(x)+f_j(x-1)=g_j(x)-g_{j+1}(x),\qquad
 g_j(x)=\frac{2j^2 f_j(x)}{x(x+j)}.
\]
It follows by taking ratios. Since $f_p(x)\equiv
-(\xi/p)(1+\xi/p)\bmod p$ by cancelling the two multiples of $p$,
\[
 F(x)+F(x-1)\equiv 2\xi(p+\xi)/i^2\pmod{p^3}.
\]
Also $F(\xi)=1\bmod p^3$, by $f_j(\xi)\equiv-\xi/j-\xi^2/j^2$
for $1\le j<p$ and Wolstenholme's congruence \cite{doWolst}.
Iteration gives $F(z)\equiv(-1)^n(1+2cp^2 A_n)$.
For the weighted sum use the same contiguous relation at $x=i$
and sum by parts. Its value at $i$ plus its value at $i-1$ is
$\sum_{j=1}^i g_j(i)/j^2=-2/i^2$, by the unweighted relation
and its term at zero. Hence its value at $n$ is $2(-1)^n A_n$.

For the Euler polynomials $\mathcal E_j(y)$ with generating function
$2e^{xy}/(1+e^x)$, the two-term difference formula gives
$2(-1)^n A_n\equiv-\mathcal E_{p-3}(1/e)\bmod p$.
Indeed $\mathcal E_{p-3}(1)=0$ and $n+1\equiv1-r/e$ for $r=p-en$.
Here $r=1$ or $e-1$ and $\mathcal E_{p-3}(1-x)=\mathcal E_{p-3}(x)$.
The even parts at $1/2$ and $1/3$ are $1/\cosh(x/2)$ and
$\cosh(x/6)/\cosh(x/2)=1/(2\cosh(x/3)-1)$.
Thus the two values reduce to $4E,9U$, respectively, proving
\eqref{eq:affalt}.

\subsection{The error term as a modular function}

Henceforth assume $p>47$. Work with the coordinate $t=t_e$ and
the two choices of $X,D_*$ of Theorem~\ref{th:pair19}. We use
$\sigma=1$ for $X=t/(t-1)$, $D_*=1-t$, and $\sigma=-1$ for
$X=(t-1)/t$, $D_*=t$. For \eqref{eq:affalt} take $t=1/2$ and
$\sigma=1$, with $t=\lambda(\tau)$ the Legendre parameter when
$e=2$. Write $q_0=e^{2\pi\mathrm i\tau/h}$ with $h=1$ for $e=3,4$
and $h=2$ for $e=2$. Put $\partial=q_0\,d/dq_0$,
$A=F_e(t)^2$, $f=t(1-t)$, $\mathcal V=D_* A$,
$V=Y_{1/e}(X)$ and $\beta=1-2(e-1)/e^2$. The notation for the
full forms refers to their modular continuations from the cusp.
We have
\[
 \partial t=f A,\qquad \partial=\sigma A\theta,\qquad
 Q=\mathcal V/\mathcal V^\varphi\equiv V\bmod p^3 .
\]
Use \eqref{tag:N6.2} and Theorem~\ref{th:sb-lift}, including
Fricke equivariance. In the Legendre case $\mathcal V=F_2(X)^2$
by Pfaff, $X=\lambda(\tau+1)$, and the same congruence follows from
\cite[Theorem~1.13 and \S8.1]{Beukers} for the square of the
weight-one eta product on level four. The change $q_0\mapsto-q_0$
commutes with the odd power $p$. For the Legendre mirror equation
see also \eqref{ai:legendre}.

Let $L$ be the differential operator of Section~\ref{sec:reduction}
for $(1,\beta,1)$, so $L(1)=X(X-\beta)$. For any function $Z$,
\begin{equation}\label{eq:dmBol}
 \partial^3(Z/\mathcal V)=\sigma (1-X)\mathcal V^2 LZ.
\end{equation}
The leading terms agree. Both sides annihilate
$\mathcal V,\tau\mathcal V,\tau^2\mathcal V$ by the symmetric square
equation. Indeed the second solution of the Gauss equation is
proportional to $F_e(t)\tau$ up to a multiple of $F_e(t)$ by
$\partial t=f A$, and multiplication by $D_*$ gives the transformed
square. This proves the identity. In particular define
\[
 G=(1-X)\mathcal V^2(X-\beta)
  =-A^2\big(1-(1-\beta)D_*\big).
\]
The two boundary coefficients of $LV$ in the proof of
Proposition~\ref{prop:sb-third}, where the same endpoint computation
also gives $v_{p-1}^*\equiv 1$, $v_p^*\equiv\beta$ for $e=2$,
give, for $Z_0=(V-Q)/p^3$,
\begin{equation}\label{eq:dmerr}
 \partial^3(Z_0/\mathcal V)
 \equiv \sigma X^p(G-G^\varphi)\pmod p .
\end{equation}
In fact $LV/p^3\equiv X^p(X-\beta)$, and differentiating
$1/\mathcal V^\varphi$ three times gives $p^3$ times the image of
$\partial^3(1/\mathcal V)$. These identities also hold in Laurent
series for the reflected row.

Let $\mathcal G_k=-B_k/(2k)+\sum_{n\ge1}\sigma_{k-1}(n)q^n$ be
the level-one Eisenstein series, where $q=e^{2\pi\mathrm i\tau}$,
$B_k$ is a Bernoulli number and $\sigma_j$ is the divisor sum.
Write $H$ for the Eisenstein series of weight $p-1$ with constant
one, so $H\equiv1$ in the expansion, and put
$\mathcal R=\mathcal G_{p-3}/H$. These series are $p$-integral,
by the Bernoulli recurrence up to $p-3$ and
$pB_{p-1}\equiv-1\bmod p$ at $p-1$. The latter follows by summing
the $(p-1)$st powers modulo $p$ or directly by the recurrence.
The weight of $\mathcal R$ is $-2$.
Write $G=\sum_l c_l\mathcal G_4(l\tau)$, with
\[
\begin{array}{c|r|l|l}
 e&\sigma&l&c_l\\\midrule
 3&1&1,3&-76/3,-108\\
 3&-1&1,3&-12,-228\\
 4&1&1,2&-54,-96\\
 4&-1&1,2&-24,-216\\
 2&1&1/2,1,2&-16,24,-128
\end{array}
\]
For $e=3,4$ the forms $A^2,tA^2$ are holomorphic of weight four
on levels three and two. This follows also from
$A=\partial t/(t(1-t))$, including at the elliptic pole of $t$.
In the Legendre case use the same formula at level two with full
level structure, or level four after rescaling. The indices are
$4,3,6$ in the order $e=3,4,2$. The constant and linear coefficients,
together with the quadratic one for $e=2$, therefore suffice by the
valence formula \cite[Chs.~3--4]{doDS}. They give the displayed table.

Set $\mathcal L=\sum_l c_l(hl)^{-3}\mathcal R(l\tau)$. Then
$\partial^3\mathcal L=G-G^\varphi\bmod p$ by the divisor sums.
Indeed at an index $n$ prime to $p$ one has
$n^3\sigma_{p-4}(n)=\sigma_3(n)\bmod p$, and indices divisible
by $p$ cancel on the right. Consequently
\begin{equation}\label{eq:dmeis}
 Z_0=\sigma X^p\mathcal V\mathcal L+\bar Q\,W(t^p)
 \quad\text{in characteristic }p
\end{equation}
for a rational function $W$. To see this, the difference on the
right and left of \eqref{eq:dmeis}, omitting the last term and
dividing by $\mathcal V$, is killed by $\partial^3$ in the Laurent
series field by \eqref{eq:dmerr}. Its support consists of multiples
of $p$. Multiplying by $\mathcal V^\varphi$ preserves that property.
The result belongs to the rational function field of $t$.
Indeed $\mathcal V\mathcal L$ has weight zero on the indicated
level, and $Q$ belongs at each finite precision to the generic
localization by the canonical quotient argument of
Section~\ref{ai:local}. A rational function with zero differential
is a function of $t^p$. This proves \eqref{eq:dmeis}.

\subsection{The linear coefficient at a CM point}

Use the coordinate $u$ of Theorem~\ref{th:pair19}, with
$u=t-1/2$ for the two additional midpoints. There $r=2$ and
reflection commutes with the canonical quotient. Write $U$ locally for the
image coordinate in this calculation, and set
\[
 J=f\,du/dt,\qquad B=D_*/J,\qquad
 E_*=p/U',\qquad Q=B(u)E_*/B(U).
\]
The last equality is exact by the mirror equation. Write
$\delta=1$ for an ordinary centre and $\delta=-1$ for a
supersingular one. At the midpoints these are the signs
$(-1)^{\lfloor p/e\rfloor}$ by \eqref{tag:N6.8}.
In particular the same initial data hold as in the proof of
Theorem~\ref{th:pair19}. At a supersingular midpoint $\bar V$
has order two, and $V(0)\equiv0\bmod p^2$, by
Theorem~\ref{th:alt19}. The coefficient $-(\theta\log B)(0)$
is $w$ of Theorem~\ref{th:pair19} for the three pairs, with $w=1/2$ for
each midpoint.

We give a bound through the extra digit to exclude hidden
$p$th-power poles. On each of these three lines $Z=t/(t-1)$
is a Hauptmodul with its only pole at a cusp. For $e=2$ use
$\tau/h$ so this is the level-four presentation.
The $p$-isogeny polynomial in $Y$ with roots
$Z(pz)$ and $Z((z+i)/p)$, $0\le i<p$, in the modular variable
$z=\tau/h$ has coefficients polynomial in $Z(z)$ over $\Z_p$.
Indeed the Hecke representatives permute under the level group
\cite[Ch.~5]{doDS}, and each preserves the cusp class of the pole
for these levels. The two cusps on levels two and three and the
three cusps on level four are distinguished by the gcd of the
denominator with the level. The expansions at infinity are integral
and the inverse expansion exists over $\Z_p$ since the linear
coefficient of $Z$ is a unit. Reducing the product at a prime
above $p$ in the cyclotomic field gives
$(Y-Z^p)(Y^p-Z)$. In particular the derivative at $Y=Z^p$
reduces to $Z^{p^2}-Z$, with a simple zero at our rational centre.
Expanding the lifted root about $Z^p$, the coefficient of $p^i$
can have pole order at most $2i-1$ for $i\ge1$. To prove this by
successive lifting, the residual coefficient at step $i$ has
pole order at most $2i-2$ by multiplication of the earlier
coefficients, and division by the reduced derivative costs one.
Regular changes of variable preserve the bound. This gives the
same bounds for $U$ at $1\le i\le4$. In particular the orders
at the Legendre midpoint are bounded by one and three modulo
$p^2$ and $p^3$. These bounds replace the initial fraction for $T$
in the argument of Theorem~\ref{th:pair19}. The rest of that
argument uses only $E_*=V B(U)/B(u)\bmod p^3$ and the order-two
symmetry, which hold at this midpoint as well.

At an ordinary point $U$ is regular and the argument of
Theorem~\ref{th:pair19} gives $[u](Q/B)=\delta p(1/B)'(0)$
at every precision. At a supersingular point the proof there
gives $U$ with at most a simple pole modulo $p^3$, and $E_*$
regular modulo $p^3$, with constant term divisible by $p^2$ and
$[u^2]E_*$ a unit. In particular $U'=p/E_*$ gives a pole of
order at most four modulo $p^4$. The preceding bound excludes
a term killed by differentiation in the principal part. Hence
$U$ has pole order at most three modulo $p^4$. The same bounds
through $p^5$ show that $E_*$ has pole order at most four modulo
$p^4$. In detail, after factoring $u^{-2}$ from $U'/p$, its
reduction is a unit and the coefficient at $p^i$ has pole order
at most $2i$. Inverting and restoring $u^2$ gives the asserted
bound. Thus $Q$ has pole order at most four modulo $p^4$.

If $r=2$ at a supersingular centre, adjust $u$ by an odd cubic
term to arrange $[u]U=0\bmod p^2$. Indeed if
$U=u^p+p(a/u+b u+\cdots)\bmod p^2$, $a$ is a unit, and
replacing $u$ by $u+\lambda u^3$ replaces $b$ by $b+\lambda a$
modulo $p$. This preserves $w$ and gives $[u^4]E_*=0\bmod p$.
If $r=3$, the symmetry $U(\zeta u)=\zeta^p U(u)$ already rules
out exponent one, and also exponent $-3$ modulo $p^4$.
In either case
\begin{equation}\label{eq:dmideal}
 [u](Q/B)=\delta p(1/B)'(0)\pmod {p^4}.
\end{equation}
Indeed $[u]E_*=0$ by symmetry. For $r=2$, the constant term of
$E_*U'=p$ is just $-[u^2]E_*\,[u^{-1}]U$ to this precision.
The other possible terms use $[1]E_*\,[u]U$ or
$[u^4]E_*\,[u^{-3}]U$ and vanish. Hence $[u](E_*U)=-p$.
Also $[u](E_*U^3)=0$ by the same two missing coefficients modulo
$p$, after removing $p^3$. For $r=3$, the simple pole alone
contributes to $[u](E_*U)$ and the squares and cubes are excluded
by symmetry. All higher powers have at least one factor starting
in degree $p$ at this precision. This proves \eqref{eq:dmideal}.

The Hasse invariant $H$ has at most a simple zero in a level
coordinate, by the Hasse polynomial description on a Legendre
cover and simplicity of its roots \cite{doKat,aiKM}, as in
\eqref{tag:N6.8}. The same holds after a prime-to-$p$ isogeny.
Thus $\mathcal V\mathcal L$ has at most a simple pole.
The term $\bar Q W(t^p)$ of \eqref{eq:dmeis} must be regular
because a pole would have order at least $p-2$, whereas $Z_0$
has pole order at most four. In particular $W$ is regular there.
After division by $B$ this term makes no contribution at degree
one, by the symmetry of $E_*$ and $U\equiv u^p$.
Since $\mathcal V/B=\partial u$ and
$B(0)(\theta u)(0)=\sigma D_*(t_0)$, we conclude that
\begin{equation}\label{eq:dmtransfer}
 \frac{M_1+wM_0-\delta wp}{p^3}
 \equiv X_0 D_*(t_0)\,[u]\big((\partial u)\mathcal L\big)\pmod p .
\end{equation}
Here $X_0=X(t_0)$ and $[u]$ denotes a Laurent coefficient.

\subsection{Hecke comparison and completion of the proof}

Define the scalar
\[
 C(j_0)=[u]\big((q\,du/dq)\mathcal R(\tau)\big)
\]
using a centre above $j_0=0,1728$ or $54000$. The variable in this
definition is always $q=e^{2\pi\mathrm i\tau}$. First reduce the
weight-zero expression in the generic localization, then extract
the indicated Laurent coefficient in $\overline{\mathbb F}_p((u))$.
In particular this convention does not require a unit value of
the Hasse invariant at the centre. We detail the
invariance needed to compare the three scalars. If a fractional
linear map $\gamma$ giving a prime-to-$p$ isogeny carries a centre
to another such centre, use their coordinates $u,v$ and write
$v(\gamma\tau)=F(u(\tau))$. On a common fine level both are
parameters, so $F'(0)$ is a unit \cite{aiKM}. We have
\[
 F(u)=a u+O(u^3),\qquad
 F(u)=a u+O(u^4)\bmod p\quad\text{at a supersingular centre}.
\]
For the first claim each coordinate at its centre $\alpha$
satisfies $\ddot u/\dot u=-2/(\alpha-\bar\alpha)$, dots denoting
$\tau$-derivatives. Indeed it transforms by the derivative
$\zeta\ne1$ of a fractional linear symmetry fixing $\alpha$,
by the elliptic stabilizer in the radical coordinates and by
Fricke or Legendre reflection at the midpoints. Differentiating
twice and using $\ddot g=-2\zeta(1-\zeta)/(\alpha-\bar\alpha)$
for that symmetry gives the formula. The chain rule gives $F''(0)=0$.
For the cubic term use functoriality of the canonical quotient,
$U_v(F(u))=F^{\mathrm{Frob}}(U_u(u))$, on the corresponding local
branches. Here $U_u,U_v$ denote the two image parameters. In the
supersingular case their linear coefficients vanish modulo $p^2$,
and each has principal part $p a_*/u$ in its own variable with
$a_*$ a unit. Comparing linear coefficients modulo $p^2$ forces
$[u^3]F=0\bmod p$, since only the simple pole on the left can
contribute. More precisely, if $F(u)=a u+c u^3+\cdots$, the
linear coefficient on the left is $-p a_*c/a^2$ modulo $p^2$,
whereas on the right it vanishes. The comparisons take place over an unramified
extension, with conjugate coordinates on the image branches.

Writing $Z(v)=(q\,dv/dq)\mathcal R$ at the image, we therefore have
\[
 [u]\left((q\,du/dq)\frac{\mathcal R(\gamma\tau)}{\gamma'(\tau)}\right)
 =[u]\frac{Z(F(u))}{F'(u)}=[v] Z(v)\pmod p .
\]
Indeed $Z$ is regular in the ordinary case and has at most a
simple pole in the other case. This includes changes of level
structure at the same $j$, by the weight $-2$ law.
All the expressions in this comparison are algebraic modular
functions after multiplication by the indicated coordinate
differential factor. The identities for $F'(0)$ and $F''(0)$ obtained analytically
hold for the algebraic coordinate changes before reduction.

For $N=2,3$ take the $N+1$ maps $\gamma\tau=N\tau,(\tau+i)/N$,
$0\le i<N$. In characteristic $p$ one has
\[
 \sum_\gamma\frac{\mathcal R(\gamma\tau)}{\gamma'(\tau)}
      =(N^2+N^{-1})\mathcal R(\tau).
\]
In fact the denominators $H$ reduce to one in the expansions.
Multiplication by $N^2$ of the usual Hecke relation for
$\mathcal G_{p-3}$ gives this identity because
$N^{p-4}=N^{-3}\bmod p$. The Hecke relation itself follows from
the divisor sums, including the constant coefficient
\cite[Chs.~4--5]{doDS}.

At $j_0=0$ the automorphism of order three permutes the three
cyclic subgroups of order two transitively. For degree three it
fixes one subgroup and permutes the other three. At $j_0=1728$
the order-two action on the subgroups of order two fixes one and
interchanges the other two. This follows by reducing the action of
a primitive cube root or $\mathrm i$ on the lattice modulo $N$.
The stable quotient has the same $j$ by multiplication by
$1-\zeta_3$ or $1+\mathrm i$. The other quotients have common
$j$ by the automorphism. To compare their linear coefficients we
can work entirely at the source. Write
\[
 T_\gamma(u)=(q\,du/dq)\mathcal R(\gamma\tau)/\gamma'(\tau).
\]
For two branches in one orbit, $\gamma_2=d\gamma_1 g$, where
$d\in{\rm SL}_2(\mathbb Z)$ and $g$ fixes the centre. At a radical
coordinate $u(g\tau)=\zeta u(\tau)$, and the same identity holds for
the Legendre reflection with $\zeta=-1$, including the odd change of
coordinate. Thus the weight $-2$ law and the chain rule give
$T_{\gamma_2}(u)=\zeta^{-1}T_{\gamma_1}(\zeta u)$. Their linear
coefficients agree even in the presence of a pole. This also covers
the nonstable targets of $j$-invariant $-12288000$ and $287496$
without choosing coordinates there. In all three cases the branch $N\tau$
at the chosen level point is among these other quotients, since
its $j$ is $j_e(1-t_0)$ by Fricke. Thus if $s_0$ subgroups
are stable we obtain
\begin{equation}\label{eq:dmhecke}
 \frac1{N^3}[u]\big((q\,du/dq)\mathcal R(N\tau)\big)
   =\frac{N^2+N^{-1}-s_0}{N^2(N+1-s_0)}\,C(j_0).
\end{equation}
For $(j_0,N)=(0,2),(0,3),(1728,2)$ the factors are respectively
$3/8,25/81,7/16$. In particular $C(54000)=3 C(0)/2$ by the
first case, since $j_4(4/3)=54000$.

We can now determine the constants by \eqref{eq:affalt}.
At the signature-three midpoint $j=54000$ the Fricke partner
has the same $j$. Hence the term with $\mathcal R(3\tau)$ has
coefficient $3 C(54000)$ before the division by $27$. Formula
\eqref{eq:dmtransfer} gives
\[
 (M_1+M_0/2-\epsilon p/2)/p^3
 =\tfrac12(76/3+108/9) C(54000)=28 C(0)
 \quad\bmod p.
\]
At the Legendre midpoint $\tau=\mathrm i$, both $2\tau$ and
$\tau/2$ are nonstable branches with the same $j$.
By \eqref{eq:dmhecke} and the derivative factors $2,1/2$ their
linear coefficients are $(7/2) C(1728)$ and $(7/8) C(1728)$.
Since $\partial=2q\,d/dq$ at this level, \eqref{eq:dmtransfer}
gives
\[
 (M_1+M_0/2-sp/2)/p^3=
 \big(16\cdot7/8-3+2\cdot7/2\big)C(1728)=18 C(1728)
 \quad\bmod p.
\]
Comparison with \eqref{eq:affalt} proves
$C(0)=U_{p-3}/8$ and $C(1728)=E_{p-3}/12$ in $\mathbb F_p$.

Finally $X_0 D_*(t_0)$ is $-(1-t_0)$ for the first entry of
each pair and $-t_0$ for the second. In the order $24,25,29,30$
the right side of \eqref{eq:dmtransfer} is therefore
$(278/3,-22/3,140,-30)C(0)$, using the table for $G$ and
\eqref{eq:dmhecke}. For $31,32$ it is $(316/3,32/3) C(1728)$.
Multiplication by $\alpha$ gives exactly the table of
Theorem~\ref{th:dmfour}. For $5\le p\le47$ use the recurrence
in Section~\ref{sec:reduction} with initial terms $1,\beta$ in the
normalized variable $X$. Sum $(\alpha k+\beta_0)v_k X_0^k$ modulo
$p^4$ and use the Euler polynomial formula above. The finite
calculation is recorded in \texttt{verification/debrecen/affine.py}
and also checks \eqref{eq:affalt}. This finishes the proof.
\hfill$\square$

\section{The odd short cutoff in Swisher's (E.3) and its translates}\label{sec:swisher}

Let $p\equiv5\pmod6$ be prime, $a=1/3$, $A(i)=(a)_i/i!$ and $D_i=(2/3)_i/i!$, where $(u)_i=\prod_{j=0}^{i-1}(u+j)$. Write
\[
 w(i)=(-1)^iA(i)^3,\quad g(i)=6i+1,\quad W(i)=i^3w(i).
\]
Set $w(i)=0$ for $i<0$. For odd $b>0$ and $m\ge0$ an integer let
\[
 S_{b,m}=\sum_{i=0}^{(p^b-2)/3}w(mp^b+i)g(mp^b+i),\qquad
 \Delta_{b,m}=S_{b,m}-p^2S_{b-2,m}\quad (b\ge3).
\]
\begin{theorem}\label{thm:swodd}
We have $S_{1,0}\equiv-p/2\pmod{p^2}$ and, for every $r\ge1$,
\[
                 v_p(\Delta_{2r+1,0})\ge7r+1.                  \tag{S1}\label{eq:sw1}
\]
\end{theorem}
The last line of \cite[\S7, (E.3)]{swSwisher} asks for $6r+2$ digits. The gain in \eqref{eq:sw1} is $r-1$. The endpoint and parity matter here. Compare \cite[Theorem~3.5 and (3.24)]{swGZ} for other branches and \cite[Theorem~1.3]{swGW} for the upper limits $(2p-1)/3$ and $p-1$. Guo \cite{swGuo} studies related $q$-analogues. Our interest here
is the dependence on the height and on the shift.

The proof below combines a centered block, a primitive and a reduction to finitely many digits. All details are given, because a second block, with a different symmetry and nonunit leading coefficients, is needed to show that the primitive vanishes at $a$. We then use both endpoints of the same primitive to treat all translations.

\subsection{Two terminating identities and the first digit}

Put $n=p^2$, $t=(n-1)/3$, $k=(p-2)/3$, $K=(2p-1)/3$,
$X_j=(p^{2j+1}+1)/3$ and $x_j=S_{2j+1,0}$. Thus $X_{j+1}=nX_j-t$.
For each $q=p^e$ the contribution to $v_p(A(i))$ is one if the least residue of $i$ exceeds that of $-a$ modulo $q$, and zero otherwise. This follows by counting multiples of $q$ in the two products. In particular $A(i)$ is integral at $p$. For $1\le e\le 2j+1$ the two residues at $i=X_j$ are $(q+1)/3,(2q-1)/3$ for odd $e$ and $(2q+1)/3,(q-1)/3$ for even $e$. Larger powers contribute zero. Hence
$v_p(A(X_j))=j$ and $v_p(W(X_j))=3j$.

For $X=a+z$ a positive integer define $Q_z(m)=(-a+z)_m(-a-z)_m/(a)_m^2$. We use
\[
 \sum_{i=0}^{X-1} w(i)g(i)
 =\frac{W(X)}{a(z^2-a^2)}\sum_{m=1}^X Q_z(m).                       \tag{S2}\label{eq:sw2}
\]
Here is the telescoping pair of \cite[\S3, (3.1)]{swGW} in the normalization used here. With $1/j!=0$ for $j<0$, take
\begin{align*}
 F(i,m)&=\frac{(-1)^{i+m}(2i+a)(a)_i^2(a)_{i+m}}
 {a(i!)^2(i-m)!(a)_m^2},\\
 G(i,m)&=\frac{(-1)^{i+m}(a)_i^2(a)_{i+m-1}}
 {a((i-1)!)^2(i-m)!(a)_m^2},\qquad G(0,m)=0\quad(m\ge1).
\end{align*}
For $1\le m\le i$, cancellation reduces
$F(i,m-1)-F(i,m)=G(i+1,m)-G(i,m)$ to
\[
 (2i+a)\big((a+m-1)^2+(a+i+m-1)(i-m+1)\big)
 =(a+i)^2(a+i+m-1)+i^2(i-m+1).
\]
At $m=i+1$ the two surviving terms agree. For $m>i+1$ all terms vanish. Summation over $0\le i<X$, $1\le m\le X$ gives \eqref{eq:sw2} since $a+X-1=-a+z$ and $-X=-a-z$.

At $X=X_0$, write $L=2X-1=K$, $D=\binom LX$, $M=\binom{2L}L$, $z=p/3$ and $h_i=\sum_{j=1}^i1/j$. Put $i=X-m$. Expand $a=X-z$ and $-a+z=-X+2z$ at the unit factors of $(X)_m$ and $(-X)_m$. This yields
\[
 Q_z(m)\equiv \frac{\binom Li^2}{D^2}
 \big(1+2z(h_i+h_{L-i}-h_X-h_{X-1})\big)\pmod{p^2}.
\]
The range $0\le i<X$ contributes half the symmetric sum. Differentiating
$\sum_i\binom Li\binom{L+u}{L-i}=\binom{2L+u}L$
at $u=0$ gives $\sum_i\binom Li^2h_i=M(2h_L-h_{2L})$. Thus
\[
 \sum_{m=1}^X Q_z(m)\equiv
 \frac{M}{2D^2}+\frac{2zM}{D^2}
 \left(2h_L-h_{2L}-\frac{h_X+h_{X-1}}2\right)
 \equiv-\frac{M}{6D^2}\pmod{p^2}.
\]
Indeed $p\le2L<2p$ and $v_p(M)=1$, so only $1/p$ in $h_{2L}$ contributes to the correction. Since $X$ is even, $A(X)\equiv D\pmod p$ and the prefactor in \eqref{eq:sw2} reduces to $-D^3$. The equalities $2L=p+X-1$, $L=p-X$ and Wilson's theorem yield $DM/p\equiv-1/(X!L!)\equiv-1/X\equiv-3\pmod p$. This proves the asserted first level.

For $N\ge0$ and an indeterminate $c$, we also need
\[
 \sum_{i=0}^N (-1)^ig(i)
 \frac{(a)_i(-N)_i(c)_i}{i!(1+a+N)_i(1+a-c)_i}
 =\frac{(1+a)_N}{(1+a-c)_N}.                                      \tag{S3}\label{eq:sw3}
\]
After multiplication by $(1+a-c)_N$ both sides have degree at most $N$. At $c=-M$ for $0\le M<N$, the original expressions are symmetric in $N,M$. Induction from $N=0$ gives agreement at these $N$ points. At $c=a+N$ only $i=N$ survives after multiplication, giving $g(N)(a)_N(a+N)/(a+2N)=(1+a)_N$.

\subsection{The cubic primitive}

For integers $l\ge0$ let
\[
 Tg(l)=\sum_{s=-t}^{2t}\frac{w(nl+s)}{w(l)}g(nl+s),\qquad
 \mathcal D H(l)=l^3H(l)+(l+a)^3H(l+1).
\]
We first construct an overconvergent series $H$, convergent on a disk of radius greater than one, with
\[
 \begin{aligned}
 Tg&=\lambda g+\mathcal D H,\qquad
 H(a+z)=h_0+\sum_{d\ge1}h_{2d}z^{2d},\\
 v_p(h_0)&\ge4,\quad v_p(h_2)\ge6,\quad v_p(h_{2d})\ge7\quad(d\ge2).
 \end{aligned}                                                       \tag{S4}\label{eq:sw4}
\]

\emph{Differences.}
Write $\Delta f(l)=f(l+1)-f(l)$ and let $\mathcal R$ consist of functions on nonnegative integers with $\Delta^j f(l)\in p^j\mathbf Z_p$ for all $j,l\ge0$. The difference product rule makes this a ring. In the Newton expansion $\sum_m\Delta^m f(0)\binom lm$ the coefficients of the $m$th polynomial have valuation at least $m-v_p(m!)$, even after integral translation. This gives the asserted analytic extension. If $U(0)=1$ and $\Delta U=UE$ with $E\in p\mathcal R$, induction on the difference order gives $U\in\mathcal R$.

Write $A_u(i)=(u/3)_i/i!$, $w_u(i)=(-1)^i A_u(i)^3$ for $u=1,2$ and
\[
 V_u(l)=A_u(pl)/A_{3-u}(l),\qquad
 K_{u,i}(l)=w_u(pl+i)/w_{3-u}(l).
\]
Removing the multiples of $p$ in the numerator and denominator gives $A_{3-u}(l)$ exactly. The ratio $V_u(l+1)/V_u(l)$ pairs the remaining factors as $(b+pl)/(d+pl)$ with $b\equiv d\not\equiv0\pmod p$ because both lists traverse all nonzero residues once. Each ratio minus one has degree-$j$ coefficient in $p^{j+1}\mathbf Z_p$. Since $\Delta^j$ annihilates lower degrees, $V_u\in\mathcal R$ and $V_u(l)\equiv1\pmod p$. For $0\le i<p$ the extra factors in $A_u(pl+i)/A_u(pl)$ have slope $p$ and unit denominator constants. Consequently $K_{u,i}\in\mathcal R$.

Write $s=pv+i$ with $0\le i<p$. The interval $I_v$ for $i$ is $[k+1,p-1]$ at $v=-k-1$, $[0,k]$ at $v=K$ and $[0,p-1]$ in between. Then
\[
 G_I(y)=\sum_{i\in I}K_{1,i}(y)g(py+i),\qquad
 Tg(l)=\sum_{v=-k-1}^K K_{2,v}(l)G_{I_v}(pl+v).
\]
For $v=-h<0$ multiply $K_{2,0}$ by
$(-1)^h\prod_{j=1}^h ((pl-j+1)/(pl-j+2/3))^3$.
The denominators have unit constants. The extension belongs to $\mathcal R$ and vanishes at $l=0$, so the formula includes that point.

Each $G_I$ belongs to $\mathcal R$ and $G_I(0)\equiv0\pmod p$. For the short interval this follows from the first level just proved. For the full interval $w(i)\equiv\binom Ki^3\pmod p$ and $g(i)+g(K-i)=4p$. The remaining interval is the difference. In the expansion at $v$ the nonconstant coefficients are divisible by $p$ by the Newton bound, as is the constant by reduction at zero. After substituting $pl$ for the increment and dividing by $p$, the coefficient of degree $j$ is divisible by $p^j$. Thus $G_I(pl+v)/p\in\mathcal R$ and
\[
                         Tg\in p\mathcal R.                          \tag{S5}\label{eq:sw5}
\]

\emph{Reflection.}
The ratios $B_s(l)=A(nl+s)/A(l)$ extend analytically. At $s=0$ this is $V_1(pl)V_2(l)$. For positive $s$ the extra denominators are $nl+j$ with $1\le j\le 2t<n$. For $s=-h<0$ the extra ratios are $(nl-j+1)/(nl-j+a)$ with $1\le j\le h\le t$. Their denominator constants have valuation at most one. Put $L_j=(n^j-1)/3$. For fixed $h\ge0$,
\[
 A(L_j-h)/A(L_j)=(-L_j)_h/(1-a-L_j)_h\longrightarrow A(h).
\]
Also $A(L_{j+1})/A(L_j)=B_t(L_j)\to\alpha=B_t(-a)$ with $\alpha\equiv1\pmod p$. Indeed $L_j$ is even and consists of the first $2j$ digits of $-a$. Apply Lucas's congruence to $A(L_j)=(-1)^{L_j}\binom{-a}{L_j}$ by taking integer approximations to the top argument. For $l\ge1$, the numerator of $B_{t-s}(L_j-l)$ is $A(L_{j+1}-(nl+s))$. Passing to the limit gives $B_{t-s}(-a-l)=\alpha B_s(l)$, hence the same identity on $\mathbf Z_p$ by continuity. Two reflections imply $\alpha^2=1$, so $\alpha=1$. The signs agree since $t$ is even, while $g(-a-y)=-g(y)$. This proves $Tg(-a-l)=-Tg(l)$.

\emph{Triangular elimination.}
With $u=l+a/2$, the image of $(l-a)^{2d}$ under $\mathcal D$ is
\[
 (u-a/2)^3(u-1/2)^{2d}+(u+a/2)^3(u+1/2)^{2d}.
\]
This odd polynomial has leading term $2u^{2d+3}$ and integral coefficients at $p$. Eliminate from highest degree down, writing the linear remainder as a multiple of $g=6u$. All divisors are units, so the maximum coefficient norm does not increase. Apply this procedure to the odd part in $u$ of each Newton polynomial of $Tg$. By \eqref{eq:sw5} the order-$m$ contribution has coefficient valuations at least $1+m-v_p(m!)$. The coefficient $h_{2d}$ receives terms only for $m\ge2d+3$, proving convergence with a linear valuation bound. In particular, $v_p(m!)\le (m-1)/(p-1)$ proves the bounds in \eqref{eq:sw4} except for $p=m=5$. Direct substitution for $Tg(l)-25g(l)$ at $l=0,\ldots,5$ gives
\[
 (62500,46875,31250,15625,0,62500)\pmod{5^7}.
\]
The fifth difference vanishes modulo $5^7$, and $v_5(5!)=1$. This proves \eqref{eq:sw4}. The calculation is reproduced by \texttt{fifth} in \texttt{swisher.py}.

\subsection{Determination of the linear term}

For $N=L_j$, $j\ge1$, $h=N+a=n^j/3$, define
\[
 w_h(i)=(-1)^i\frac{(a)_i(a-h)_i(a+h)_i}{i!(1-h)_i(1+h)_i}.
\]
The weight vanishes above $N$. For $0\le i\le N$ the unperturbed factors have valuation below $2j$, so $v_p(w_h(i))=v_p(w(i))\ge0$. Apply \eqref{eq:sw3} with $c=a+h$. Since $N$ is even and $(1-h)_N=(-1)^N(a)_N$, we obtain
$\sum_{i=0}^N w_h(i)g(i)=n^j$.
Replacing $h$ by $nh$ gives $n^{j+1}$ with endpoint $nN+t$. Uniformly for $0\le l\le N$,
\[
 \sum_{s=-t}^{2t}\frac{w_{nh}(nl+s)}{w_h(l)}g(nl+s)
                         =Tg(l)+O_p(h^2).                          \tag{S6}\label{eq:sw6}
\]
Here $O_p(u)$ denotes a quantity of valuation at least $v_p(u)-C_p$, with a constant depending only on $p$. In $w_{nh}(nl)$ remove the aligned triples at $i\equiv t\pmod n$ for $a+i$ and $i\equiv-1\pmod n$ for $1+i$. They give $w_h(l)$ including the sign. All remaining relative changes are $1-(nh/d)^2$ or their inverses with $v_p(d)\le1$. Any product of these factors is $1+O_p(h^2)$ by the ultrametric inequality, and the unperturbed ratio at $s=0$ is a unit. For positive $s$ add at most $2t$ triples with denominator valuations at most one before perturbation. For negative $s$ invert at most $t$ triples with denominators based on $nl-i+a$, $1\le i\le t$, also of valuation at most one. Numerators are polynomials in $h^2$ with uniformly bounded coefficients, even when they vanish. Negative indices at $l=0$ are omitted. This proves \eqref{eq:sw6} including terms past the stopping point.

Sum \eqref{eq:sw6} with weights $w_h(l)$. The blocks cover the support. Replacing each $y^3$ in $\mathcal D$ by $y(y^2-h^2)$ makes the weighted sum of the difference telescope to zero by the ratio of successive $w_h$. The lower boundary contains the factor $l=0$ and the upper one contains $N+a-h=0$. The change is $O_p(h^2)$ since $H$ is bounded. Equation \eqref{eq:sw4} therefore gives $n^{j+1}=\lambda n^j+O_p(h^2)$. Divide by $n^j$ and let $j\to\infty$ to obtain $\lambda=n$.

For the original weights,
$w(l)\mathcal D H(l)=W(l)H(l)-W(l+1)H(l+1)$.
Summing through $X_{r-1}-1$ yields
\[
 y_r:=x_r-nx_{r-1}=-W(X_{r-1})H(X_{r-1}).                          \tag{S7}\label{eq:sw7}
\]
Equation \eqref{eq:sw4} gives $v_p(y_r)\ge3r+1$. From $v_p(x_0)=1$ induction gives $v_p(x_r)=2r+1$, whence $x_r/x_{r-1}\to n$.

\subsection{A quadratic block with exact reflection}

Fix $X=X_{r-1}=a+z$ with $z=p^{2r-1}/3$, $X'=X_r=a+nz=nX-t$. Since $Q_{nz}(i)=0$ for $i>X'$, we can sum to $nX$ in \eqref{eq:sw2} at $X'$. Write
\[
 N_z(v)=(v-a)^2-z^2,\qquad D(v)=(v+a)^2,\qquad
 Q_z(v+1)=Q_z(v)N_z(v)/D(v).
\]
For $0\le l<X$ set
$\mathcal B_z(l+1)=\sum_{i=1}^n Q_{nz}(nl+i)/Q_z(l+1)$.
The denominator is nonzero. We claim that the zero-parameter block extends analytically to $\mathbf Z_p$, with
\[
 \begin{aligned}
 \mathcal B_z(l+1)&=\mathcal B_0(l+1)+O_p(z^2),&
 \mathcal B_0(v)&=\mathcal B_0(1-v),\\
 v_p([v^m]\mathcal B_0)&\ge m\left(1-\frac1{p-1}\right)-C_p.
 \end{aligned}                                                       \tag{S8}\label{eq:sw8}
\]
The first estimate is uniform in $r,l$.

Put $u=2t+1=n-t$ and, for $1\le i\le n$, let
\[
 P_{i,z}(l)=
 \frac{\prod_{0\le j<i,\ j\ne u}N_{nz}(nl+j)}
 {\prod_{0\le j<i,\ j\ne t}D(nl+j)},\quad
 P_z=P_{n,z},\qquad U_z(l)=\prod_{h=0}^{l-1}P_z(h).
\]
The omitted factors are $n^2N_z(l+1)$ in the numerator and $n^2D(l)$ in the denominator. For $e_i=\mathbf1_{i>u}$ and $f_i=\mathbf1_{i>t}$ this gives
\[
 \begin{aligned}
 Q_{nz}(nl)&=U_z(l)\frac{N_z(l)}{N_z(0)}Q_z(l),\\
 \mathcal B_z(l+1)&=\frac{U_z(l)}{N_z(0)}
 \sum_{i=1}^n P_{i,z}(l)n^{2(e_i-f_i)}
 N_z(l+1)^{e_i}D(l)^{1-f_i}.
 \end{aligned}\tag{S9}\label{eq:sw9}
\]
The first identity multiplies the quotients $N_z(h+1)/D(h)$. The second also cancels the ratio $Q_z(l+1)/Q_z(l)$. Both remaining polynomial exponents are nonnegative, avoiding division by small values.

In $P_0(l)$ pair linear factors $nl+j-a$ with $nl+j'+a$ according to their residue modulo $n$. Each list covers all nonzero residues modulo $n$. Each ratio is a unit. Its difference from one has coefficient of degree $m$ of valuation at least $m+1$, because the constants have valuation at most one and differ by a multiple of $n$. The difference criterion used in \eqref{eq:sw5} shows that $U_0\in\mathcal R$, with unit values on nonnegative integers. The relative perturbations in $P_{i,z}$ are $1-(nz/d)^2$ with $v_p(d)\le1$, so $U_z(l)/U_0(l)=1+O_p(z^2)$ uniformly in the product length. Each $P_{i,0}$ is bounded since there are only $n$ possible lengths. The first claim in \eqref{eq:sw8} follows from \eqref{eq:sw9} since $N_z(0)$ is a unit.

Geometric expansion of the inverses gives valuations at least $m-C_p$ in degree $m$ for each $P_{i,0}$. For $U_0$, every Newton term of order $j\ge m$ has valuation at least $j-v_p(j!)\ge m(1-1/(p-1))$. Products, integral translations and finite sums in \eqref{eq:sw9} give the coefficient bound in \eqref{eq:sw8}.

Extend $Q_0$ to all integers by its recurrence, which has no integer zeros or poles. Then $Q_0(1-v)=Q_0(v)$ because $Q_0(1)=Q_0(0)=1$ and $N_0(-v)=D(v)$. The recurrence $U_0(l+1)=P_0(l)U_0(l)$ extends to negative integers by continuity. Thus the first identity of \eqref{eq:sw9} at zero parameter holds there by backward recursion, and the second still represents the block quotient. The map $i\mapsto1-i$ reflects $nl+1,\ldots,n(l+1)$ onto $-n(l+1)+1,\ldots,-nl$ and $Q_0(-l)=Q_0(l+1)$. This proves the reflection first on the integers, then on $\mathbf Z_p$.

\subsection{Divisors in the second primitive}

Define $\mathcal L_z J(v)=N_z(v)J(v)-(v-1+a)^2J(v-1)$. There are $\beta\in\mathbf Q_p$ and an overconvergent series $J$ such that
\[
               \mathcal B_0(v)=\beta+\mathcal L_0J(v),\qquad J(0)=0. \tag{S10}\label{eq:sw10}
\]
Indeed $\mathcal L_0(v^j)$ has degree $j+1$ and leading coefficient $j+2-4a=j+2/3$. All lower coefficients are integral at $p$. Thus any polynomial $P$ of degree $m$ is uniquely $b+\mathcal L_0J_P$ with $\deg J_P\le m-1$. For $P=v^m$ the total valuation loss in descending elimination is at most
\[
 d_m=\sum_{j=0}^{m-1}v_p(3j+2)
 \le\sum_{1\le e\le\log_p(3m)}(m/p^e+1)
 \le\frac{m}{p-1}+\log_p(3m)\qquad(m\ge1).
\]
There is one division per degree and one residue class for each power of $p$. By \eqref{eq:sw8} the contribution from degree $m$ to any solution coefficient has valuation at least
$m(1-2/(p-1))-C_p-\log_p(3m)$.
This grows linearly even at $p=5$. The degree bound for $J_{v^m}$ gives overconvergence. Integral translations and polynomial multiplication are continuous in the coefficient norm, so summation gives $\mathcal B_0=\beta+\mathcal L_0J$.
Since $(\mathcal L_0J)(1-v)=-(\mathcal L_0(J(-\cdot)))(v)$, the reflection in \eqref{eq:sw8} allows replacement of $J(v)$ by $(J(v)-J(-v))/2$. This proves \eqref{eq:sw10}.

For $1\le v\le X$,
\[
                              v_p(Q_z(v))\ge-2(r-1).               \tag{S11}\label{eq:sw11}
\]
The denominator factors $(j+a)^2$, $0\le j<v$, satisfy $3j+1\le p^{2r-1}-1$. Thus we only need $q=p^e$ for $1\le e\le2r-2$. Since $q\mid3z$, both numerator progressions first align at the residue of $a$ modulo $q$. For odd $e$ this is $(q+1)/3$, before the denominator at $(2q-1)/3$. For even $e$ it is $(2q+1)/3$, after the denominator at $(q-1)/3$. Each even power can cost at most two digits and there are $r-1$ such powers.

By \eqref{eq:sw8}, \eqref{eq:sw10} and $\mathcal L_zJ=\mathcal L_0J-z^2J$, we have
$\mathcal B_z(v)=\beta+\mathcal L_zJ(v)+O_p(z^2)$. The difference contributes
\[
 \sum_{v=1}^X Q_z(v)\mathcal L_zJ(v)
 =Q_z(X)N_z(X)J(X)-Q_z(1)a^2J(0)=0.
\]
Here $X=a+z$ and $J(0)=0$ kill the two boundaries. Since $v_p(z^2)=4r-2$, the uniform bound and \eqref{eq:sw11} give
\[
 \sum_{i=1}^{X'} Q_{nz}(i)
 =\sum_{v=1}^X Q_z(v)\mathcal B_z(v)
 =\beta\sum_{v=1}^X Q_z(v)+O_p(p^{2r}).                            \tag{S12}\label{eq:sw12}
\]
The length of the sum entails no further loss.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:swodd}]
For positive integers $l$ put $C(l)=W(nl-t)/W(l)$. Near $a$ it extends as
$B_{-t}(l)^3((nl-t)/l)^3$, since $n$ is odd and $t$ even. Hence $C(X)=C(a)+O_p(z)$. Applying \eqref{eq:sw2} to \eqref{eq:sw12} and using $v_p(W(X'))=3r$ gives
\[
 x_r=\beta C(X)\frac{z^2-a^2}{n^2z^2-a^2}x_{r-1}+O_p(p^{5r}).
\]
Divide by $x_{r-1}$ of valuation $2r-1$ and take limits. Equation \eqref{eq:sw7} gives $\beta C(a)=n$. The rational factor is $1+O_p(z^2)$, so
\[
 y_r=O_p(p^{4r-2}),\qquad H(X_{r-1})=-y_r/W(X_{r-1})=O_p(p^{r+1}).
\]
Continuity gives $H(a)=0$. Returning to the exact bounds in \eqref{eq:sw4} and \eqref{eq:sw7} yields
$v_p(y_r)\ge3(r-1)+6+2(2r-1)=7r+1$
at every height, including the small ones.
\end{proof}

\subsection{A common coefficient for all translated intervals}

\begin{theorem}\label{thm:swshift}
There exists $e_p\in\mathbf Z_p$ such that for every $r\ge1$, $b=2r+1$ and integer $m\ge0$,
\[
 \frac{(-1)^m\Delta_{b,m}}{A(mp^{b-2})^3}
 \equiv e_p m^3p^{6r+1}\pmod{p^{7r+1}}.                             \tag{S13}\label{eq:sw13}
\]
In particular, with $c_p=-8e_p/27\bmod p$, for every odd $b\ge3$ and every $m\ge1$,
\[
 \Delta_{b,m}\equiv c_p\,p^{3b-2}\binom{-5/3}{m-1}^3\pmod{p^{3b-1}}.
\]
\end{theorem}

\begin{proof}
Write $P=p^{2r-1}$, $L=mP$, $X=(P+1)/3$ and $U(l)=B_0(l)=V_1(pl)V_2(l)$. The blocks with $L\le l<L+X$ cover the translated interval and the preceding $t$ terms. Using \eqref{eq:sw4} with $\lambda=n$ gives exactly
\[
 \frac{\Delta_{b,m}}{w(L)}
 =L^3H(L)-\frac{W(L+X)}{w(L)}H(L+X)
     -\sum_{i=1}^t\frac{w(nL-i)g(nL-i)}{w(L)}.
\]
No factor $a+j$ or $1+j$ for $0\le j<X$ is divisible by $P$, because $(2P-1)/3\ge X$ and $X<P$. Thus
$v_p(A(L+X)/A(L))=v_p(A(X))=r-1$, even for nonunit $A(L)$. As $L+X-a=P(m+1/3)$, the upper boundary has valuation at least $7r+1$.

For the initial tail use the reversal
$A(nL-i)/A(nL)=(-nL)_i/(2/3-nL)_i$ when $L>0$. The sum being subtracted is $p^3L^3U(L)^3R(L)$, also correct for $L=0$, where
\[
 \begin{aligned}
 R(x)&=-\sum_{i=1}^t(-1)^i(6nx-6i+1)
        \left(\frac{p}{iD_i}F_i(x)\right)^3,\\
 F_i(x)&=\frac{\prod_{j=1}^{i-1}(1-nx/j)}
               {\prod_{j=0}^{i-1}(1-nx/(j+2/3))}.
 \end{aligned}
\]
For $1\le i\le t$ the only possible contribution to $v_p(D_i)$ is one when $i\bmod p>k$. If $p\mid i$, then $v_p(i)=1$ and $D_i$ is a unit. Hence $p/(iD_i)$ is integral and all slopes in $F_i$ are divisible by $p$. In particular $R(L)-R(0)\in pL\mathbf Z_p$.

We now prove the cancellation $R(0)\in p\mathbf Z_p$. Write $i=pj+s$ with $0\le s<p$. Terms can survive only when $s=0$ or $s>k$. Removing aligned factors gives
\[
 \frac{p}{iD_i}\equiv
 \begin{cases}
 1/(jA(j)),&s=0,\\
 p/\big((3j+1)A(j)sD_s\big),&s>k
 \end{cases}\pmod p.
\]
Indeed $D_{pj}/A(j)\equiv1$ and the partial numerator for $s>k$ has its sole aligned factor scaled by $3j+1$. Put $\psi(s)=(-1)^s(1-6s)(p/(sD_s))^3$. For $s=k+1+u$, $0\le u\le K$, the ratio of $p/(sD_s)$ to its value at $k+1$ is $(k+1)_u/(k+1+2/3)_u\equiv A(u)$. Hence $\psi(k+1+u)$ is a fixed multiple of $w(u)g(u)$ modulo $p$. The short and supported sums through $k$ and $K$ both vanish modulo $p$ by the proof of \eqref{eq:sw5}. Since $\psi(p)\equiv-27$, we get
$\sum_{s=k+1}^K\psi(s)\equiv0$ and $\sum_{s=k+1}^{p-1}\psi(s)\equiv27$.
The last partial block ends at $t=pk+K$ and its $s>k$ contribution vanishes. The full blocks cancel the $s=0$ contribution by
\[
 \sum_{j=0}^{k-1}\frac{27(-1)^j}{(3j+1)^3 A(j)^3}
 =-\sum_{j=1}^k\frac{(-1)^j}{j^3 A(j)^3}.
\]

Now $U(L)-1\in pL\mathbf Z_p$ by regularity. Since $H(a)=0$, \eqref{eq:sw4} gives $H(0)\in p^6\mathbf Z_p$ and $H(L)-H(0)\in p^6 L\mathbf Z_p$. Define
\[
               e_p=p^{-4}\big(H(0)-p^3 R(0)\big)\in\mathbf Z_p.
\]
The lower boundary less the tail is $p^4L^3e_p$ up to an error in $p^4 L^4\mathbf Z_p$, of valuation at least $8r\ge7r+1$. As $w(L)=(-1)^mA(L)^3$, this proves \eqref{eq:sw13}.

Removing $2r-1$ digits shows that $A(L)/D_m\in1+p\mathbf Z_p$. Thus even after replacing the denominator in \eqref{eq:sw13} by $D_m^3$ the congruence holds modulo $p^{6r+2}$. For $m>0$ the identity
$\binom{-5/3}{m-1}^3=(-1)^{m-1}(3m/2)^3D_m^3$
gives
$\Delta_{b,m}\equiv c_p p^{3b-2}\binom{-5/3}{m-1}^3\pmod{p^{3b-1}}$.
At $m=0$ take the profile to be zero. This is the stated conjecture.
\end{proof}

\begin{corollary}\label{cor:swsharp}
The following two rows determine exact valuations at every height for the indicated primes.
\[
\begin{array}{c|rrrrrrrr}
 p&5&11&17&23&29&41&47&53\\ \hline
 e_p\bmod p&4&4&15&22&8&23&10&26\\
 v_p(\Delta_{2r+1,0})-7r&1&1&2&1&1&1&1&1
\end{array}
\]
For these primes and $p\nmid m$ we have $v_p(\Delta_{2r+1,m})=6r+1+3v_p(D_m)$.
\end{corollary}
\begin{proof}
By \eqref{eq:sw4}, $H(a+z)/z^2-h_2\in p^7z^2\mathbf Z_p$ for $z=p^{2r-1}/3$. At $r=1$ the error has valuation at least nine. The direct first differences have valuations $8,8,9,8,8,8,8,8$, respectively, so \eqref{eq:sw7} gives $v_p(h_2)=6$ except for $p=17$ where it is seven. The same term dominates for every $r$. The first row follows by reducing $-R(0)/p$ modulo $p$, and the translated equality follows from \eqref{eq:sw13}. The script \texttt{swisher.py} reproduces the two finite inputs by stripping powers of $p$ before modular division. It also checks shifted sums directly, including $p\mid D_m$ and $p\mid m$. For example it gives $e_5\equiv29\bmod125$ and $e_{11}\equiv48\bmod121$.
\end{proof}

 Whether $e_p$ is a unit for every prime in this residue class remains a separate question. Section~\ref{sec:sw20} uses full periods to treat both parameters,
including (F.3).

\subsection{A shorter formula for the translated digit}

\begin{proposition}\label{prop:swdigit}
The reduction of $e_p$ can be computed entirely in $\mathbf F_p$ by
\[
 e_p\equiv 27\left(\frac{1}{2\binom{2k}{k}^3}
              +6\sum_{j=0}^{k-1}\frac{k-j}{\binom{2k}{j}^3}\right)\pmod p.
                                                                  \tag{S14}\label{eq:sw14}
\]
\end{proposition}

\begin{proof}
For $d=k,K$ define, on $p\mathbf Z_p$,
\[
 F_d(h)=\sum_{u=0}^d(-1)^u(g(u)+6h)
                   \left(\frac{(a+h)_u}{(1+h)_u}\right)^3.
\]
These functions have integral Taylor coefficients. We know $F_k(0)\equiv-p/2\pmod{p^2}$. In \eqref{eq:sw3} take $N=K$, $h=K+a=2p/3$, $c=a+h$. All factors in $(a)_i$ and $i!$ through $i=K$ are units. Symmetric perturbation changes the summands only modulo $p^2$, while the evaluation is $(-1)^K(K+a)/a=-2p$. Hence $F_K(0)\equiv-2p\pmod{p^2}$.

Put $S_u=\sum_{i=0}^{u-1}1/(a+i)$ and $H_u^*=\sum_{i=1}^u1/i$. Consider
\[
 L(h)=\sum_{u=0}^K(-1)^u(g(u)+3h)\left((a+h)_u/u!\right)^3 .
\]
At $h=-2p/3$ the binomial cubes are symmetric in $u,K-u$ and the linear factors are opposite. Thus $L(-2p/3)=0$. Expanding from zero and using $L(0)=F_K(0)$ gives
$\sum_{u=0}^K w(u)(1+g(u)S_u)\equiv-1\pmod p$.
Modulo $p$ we have $S_u=H_{K-u}^*-H_K^*$, $w(K-u)=w(u)$ and $g(K-u)=-g(u)$. Hence
\[
 F_K'(0)=3\sum_{u=0}^K w(u)(2+g(u)(S_u-H_u^*))
 \equiv6\sum_{u=0}^K w(u)(1+g(u)S_u)\equiv-6\pmod p .
\]
The reflected summands in the first sum differ by $2H_K^*w(u)g(u)$ inside the factor $3$. Their differences sum to zero on $0\le u\le k$ since $F_k(0)\equiv0\pmod p$. Therefore $F_k'(0)\equiv-3\pmod p$.

Write $z_i=p/(iD_i)$ and $i_j=pj+k+1$. Modulo $p^2$ only the intervals $i_j\le i\le i_j+d_j$ contribute to $-R(0)$, where $d_j=K$ for $0\le j<k$ and $d_k=k$. Indeed every omitted $z_i$ is divisible by $p$. Put $h_j=p(j+1/3)$. Since
$z_{i_j+u}/z_{i_j}=(a+h_j)_u/(1+h_j)_u$ and $1-6(i_j+u)=-g(u)-6h_j$, we have
\[
 -R(0)\equiv-\sum_{j=0}^k (-1)^j z_{i_j}^3 F_{d_j}(h_j)\pmod{p^2}.
\]
The evaluations and derivatives give $F_K(h_j)/p\equiv6(k-j)$ and $F_k(h_k)/p\equiv1/2\pmod p$. The aligned-factor formula in the proof of Theorem~\ref{thm:swshift} gives $z_{i_j}\equiv-3/((3j+1)A(j))$ since $D_k\equiv(-1)^k=-1\pmod p$. Finally $(3j+1)A(j)\equiv(-1)^j\binom{2k}{j}$ by $A(j)\equiv(-1)^j\binom Kj$ and $K=2k+1\equiv-1/3\pmod p$. As $e_p\equiv-R(0)/p$, this proves \eqref{eq:sw14}.
\end{proof}

The computation in \texttt{swisher\_digit.cpp} finds no zero digit for the $9826$ primes $p\equiv5\pmod6$ through $220000$. It accumulates twice the parenthesis in \eqref{eq:sw14} over a common denominator, multiplying by $(2k-j)^3$ at step $j$ and using $(j!)^3$ as the current numerator of the inverse binomial cube. Thus every tested prime also satisfies the exact translated valuation in Corollary~\ref{cor:swsharp} for all $r\ge1$ and $p\nmid m$.

\section{Colored partitions, square classes and the auxiliary modulus}\label{sec:beckwith}

Let $r>0$ be odd, $\ell\ge5$ prime with $\ell\nmid r$, and $m$ a prime not dividing $6\ell$. Let $p_r(j)$ count $r$-colored partitions, with value zero on negative or nonintegral arguments. We call
\[
 p_r(\ell m h+t)\equiv0\pmod\ell\qquad(h\in\mathbf Z)
\]
nontrivial if it fails for some $h$ when $m$ is removed. Following \cite[Conjecture~1.6 and Theorem~2.5]{swB}, fix the sector
$\delta=(\frac{r(r-24t)}{\ell})\in\{0,-1\}$. Put $q=e^{2\pi i\tau}$ and
\[
 f_0=\sum_{N\in\mathbf Z}p_r((\ell N+r)/24)q^{N/24},\qquad
 f_{-1}=\sum_{(\frac{-rN}{\ell})=-1}p_r((N+r)/24)q^{N/24}.
\]
Support and poles below refer to coefficients after reduction modulo $\ell$. A positive square class consists of indices $bu^2$ for a fixed positive squarefree $b$ and positive integers $u$.

\begin{theorem}\label{thm:swbeck}
For any such $r,\ell,\delta$, including $3\mid r$ and $r>\ell$, the following alternatives hold.
\begin{enumerate}
\item If $f_\delta$ has a pole, there are no congruences in the sector. If it is zero, all congruences in the sector are trivial.
\item If its nonempty support lies in one positive square class, there is a nontrivial congruence for every admissible $m$.
\item Otherwise the support meets infinitely many square classes. The set of primes $m$ giving a nontrivial congruence has natural density zero among primes.
\end{enumerate}
In the second case $f_0$, when it is the sector in question, is a nonzero multiple of $\eta$, $\eta^3$ or $\eta^\ell$ modulo $\ell$. For $f_{-1}$ the class is represented by $1$ or $3$.
\end{theorem}
The density argument extends the method of \cite[Theorem~1.1]{swAB} for ordinary partitions. Ruling out even isolated exceptional primes in the third case remains necessary for \cite[Conjecture~1.6]{swB}.

\subsection{A factor that cannot be removed}

Theorem~1.8 of \cite{swB} permits removal of all prime factors of a squarefree auxiliary modulus that divide $r(r-24t)$. The following example concerns specifically that preprint statement.
\[
 \begin{aligned}
 p_{35}(65h+41)&\equiv0\pmod{13}\qquad(h\in\mathbf Z),\\
 p_{35}(13\cdot2+41)&\equiv2\pmod{13}.
 \end{aligned}                                                        \tag{B1}\label{eq:swb1}
\]
Here $5\mid r$ while $5\nmid24t-r$. Indeed, the weight bound \eqref{eq:swb3} below gives $k_0\le13-37/26<25/2$ and $k_0\equiv1/2\pmod{12}$. A negative index would have to satisfy $N\ge-35/13$, $N\equiv1\pmod{24}$, which is impossible. The coefficient at $N=1$ is $p_{35}(2)=665\equiv2\pmod{13}$. Thus $k_0=1/2$ and $f_0\equiv2\eta$ by the order bound below. The index $(24(65h+41)-35)/13=120h+73$ is $3\bmod5$, a nonsquare. At $j=67$ the index is $121=11^2$ with $(\frac{12}{11})=1$. Euler's expansion of $\eta$ proves \eqref{eq:swb1}. This example satisfies the square-class prediction of Conjecture~1.6. We have not checked whether the journal version changed the factor-removal statement.

\subsection{Projections and propagation}

Let $M$ be squarefree and prime to $6\ell$. Set $c=\ell$ in sector zero and $c=1$ in sector $-1$. For $m\mid M$ prime, let $P_{m,\varepsilon}$ retain the indices with $(\frac Nm)=\varepsilon$. By \cite[Proposition~2.4]{swB} a congruence with auxiliary modulus $M$ is equivalent to vanishing of the simultaneous projection of $f_\delta$ for the signs
\[
        \varepsilon_m=\left(\frac{(24t-r)/c}{m}\right)\quad(m\mid M).
\]
Indeed each argument $j$ retained satisfies $24j-r\equiv(24t-r)u^2\pmod{\ell M}$ with a unit $u$ by the Chinese remainder theorem, also in the zero classes. Conversely the prescribed progression lies in the projection. This uses the signs of $N$ even when $m\mid r$.

The series have weakly holomorphic level-one representatives $F$ of half-integral weight $k$ with multiplier $\nu_\eta^s$ for odd $s$ and coefficients integral at $\ell$ by \cite[Lemmas~2.6 and 2.7]{swB}. The zero projection is $U_m$ followed by $V_m$. The others are half the sum or difference of $1-P_{m,0}$ and twisting by $(\frac{\cdot}{m})$. These projections preserve the multiplier and give level dividing $M^2$ in combination, as in \cite[(14)--(17)]{swB}.

For clarity, write $T_x=\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right)$ and express a simultaneous projection as $\sum_{j\bmod M}c_j F(\tau+24j/M)$ by finite Fourier inversion on the indicator of its residue classes. The $c_j$ are integral above $\ell$ and invariant under multiplication of $j$ by unit squares. For $\gamma=\left(\begin{smallmatrix}a&b\\ C&d\end{smallmatrix}\right)\in\Gamma_0(M^2)$ take $j'\equiv jd^2\pmod M$. Then
$\gamma'=T_{24j/M}\gamma T_{-24j'/M}$ is integral, with entries congruent to those of $\gamma$ modulo $24$. Its lower row is $(C,d-24Cj'/M)$. For $C>0$ the second entry agrees with $d$ modulo $8$ and every prime dividing $C$, since $M^2\mid C$. Thus the quadratic symbols and exponential factors in \cite[(2.2)]{swABR} agree. The case $C=0$ follows by translation, and changing the sign of the matrix handles $C<0$. This verifies the transformation even for $3\mid s$. Rational translations preserve finite principal parts and preserve cuspidality for cusp forms.

If a projection vanishes modulo a prime above $\ell$ at infinity, it vanishes at every cusp. Multiply by a sufficiently high power $\eta^B$ with $B\equiv-s\pmod{24}$ to obtain a holomorphic integral-weight form of level prime to $\ell$. Apply the expansion principle \cite[Proposition~2.2]{swABR} over a number field containing the necessary roots of unity. Cancel $\eta^B$ in each expansion, where its leading coefficient is a unit.

Suppose the first nonzero reduced index of $F$ is $D<0$, and consider one projection modulo $m$. At least one $c_{j_0}$ with $j_0\ne0$ is a unit by Fourier inversion since the indicator is nonconstant modulo $\ell$. Choose $\sigma\in\mathrm{SL}_2(\mathbf Z)$ with first column $(-24j_0,m)^t$. The first column of $T_{24j/m}\sigma$ is $(24(j-j_0),m)^t$, of content $d=m$ at $j_0$ and $d=1$ otherwise. Completing the primitive column gives a factorization into a unimodular matrix times an upper triangular matrix of diagonal $(d,1/d)$. The argument in the transformed expansion is $d^2\tau$ plus a rational number. The outer factors are roots of unity times powers of $m^{1/2}$, hence units. The index $m^2D$ comes only from $j_0$ and survives reduction. This contradicts vanishing of the projection.

\subsection{Removal of zero signs for squarefree moduli}

\begin{proposition}\label{prop:swremove}
For $M$ as above the congruence $p_r(\ell M h+t)\equiv0\pmod\ell$ for every integer $h$ is equivalent to the same assertion with $M$ replaced by $M/\gcd(M,24t-r)$.
\end{proposition}

\begin{proof}
Fix a prime $m\mid\gcd(M,24t-r)$ and apply all projections except that at $m$, obtaining a form $G$ with multiplier $\nu_\eta^s$ on $\Gamma_0(N)$, $N=(M/m)^2$. We prove that $P_{m,0}G\equiv0$ implies $G\equiv0$. Assume otherwise and take the smallest surviving index $D$ of $G$. Since $P_{m,0}G\equiv0$, we have $m\nmid D$. In particular $D$ is allowed to be negative.

Use the cusp matrix $\sigma=\left(\begin{smallmatrix}1&0\\N&1\end{smallmatrix}\right)$. The projection is the average of $G(\tau+24j/m)$ for $0\le j<m$. Choose $d_*$ with $md_*\equiv1\pmod{24N}$. For $1\le j<m$ choose $d_j=d_*+24Nu_j$ satisfying $24jN d_j\equiv1\pmod m$. Put $h_j=(md_j-1)/(24N)=h_*+mu_j$. Then
\[
 T_{24j/m}\sigma=
 \begin{pmatrix}
 m+24jN&((m+24jN)d_j-1)/(mN)\\
 mN&d_j
 \end{pmatrix}
 \begin{pmatrix}1/m&-24h_j/m\\0&m\end{pmatrix}.
\]
The first factor belongs to $\Gamma_0(N)$ and is constant modulo $24$ as $j$ varies. Its lower left entry is odd. By \cite[(2.2)]{swABR}, its multiplier to power $s$ is a fixed unit times $(\frac{d_j}{m})$, since $(\frac{d_j}{N})$ is fixed and $s$ is odd. The second factor gives the argument $(\tau-24h_j)/m^2$. Consequently the coefficient at $D/m^2$ in the index convention $q^{N'/24}$ equals the coefficient of $G$ at $D$ times a fixed unit times
\[
            \sum_{j=1}^{m-1}\left(\frac{d_j}{m}\right)
                                e^{-2\pi i D u_j/m}.
\]
The $j=0$ summand contributes only integral indices. Since $d_j$ runs through the units modulo $m$ and $u_j\equiv(d_j-d_*)/(24N)\pmod m$, this is a unit times a nondegenerate quadratic Gauss sum, whose square up to a root of unity is $\pm m$ by \cite[(2.4)]{swABR}. It survives reduction, contradicting the expansion principle. This removes one zero sign. Iteration proves the forward implication and restriction of the progression proves the converse.
\end{proof}

\subsection{Finite support in square classes}

For either pole-free nonzero reduction, a cuspidal representative exists. Multiply by $\eta^B$ to clear the multiplier and poles as above. In integral even weight $K$ the usual level-one basis, formed from $\Delta^j E_4^u E_6^v$ with $12j+4u+6v=K$, has consecutive leading terms $q^j$ of coefficient one, choosing one solution per possible $j$. The only missing terminal value occurs when $K-12j=2$. This is the triangular Miller basis, by the level-one structure theorem \cite[Ch.~1]{swOno}. Lift the reduced coordinates with initial zero coordinates lifted to zero. Dividing by $\eta^B$ gives a cusp form since the original reduced indices are positive and odd. For a quotient of weight $k$ represented with denominator $\eta^B$, this also bounds its first surviving index by
$24\lfloor(k+B/2)/12\rfloor-B\le2k$.

Suppose only finitely many classes occur. We adapt \cite[Proposition~4.1]{swDicks} to allow $3\mid s$. For a class $b$ fix a witness $bu^2$. For each other squarefree representative $b'$ choose a fresh prime $Q$ prime to $6\ell bu$ and all representatives, with $(\frac{b/b'}Q)=-1$. Such primes exist by quadratic reciprocity and Dirichlet's theorem. Project to the sign $(\frac bQ)$ at each. The resulting cusp form $G$ retains the witness and only the class $b$ survives modulo $\ell$. Its $24$th power has trivial character, positive even integral weight and level dividing the product of the $Q^2$. If $P\mid b$ is prime to $6\ell$, every exponent of $G^{24}$ surviving modulo $\ell$ is divisible by $P$, since the sum of the $24$ indices is divided by $24$. As $P$ is prime to the level, \cite[Theorem~3.1]{swACR}, also stated in \cite[Theorem~4.2]{swDicks}, forces $G^{24}\equiv0$, a contradiction. Oddness excludes $2$, giving
\[
                         b\in\{1,3,\ell,3\ell\}.                     \tag{B2}\label{eq:swb2}
\]
For $\delta=-1$ only $1,3$ remain since indices are units modulo $\ell$. They are distinguished modulo $8$ since $N\equiv-r\pmod{24}$ and every odd square is $1\bmod8$.

\subsection{The zero sector and the filtration cycle}

Put $M_0=r(\ell^2-1)/24$, $A=\Delta^{M_0}|U_\ell\equiv\Delta^{M_0}|T_\ell$ and let $w$ denote level-one filtration. By \cite[Lemmas~2.2, 2.3 and 2.6]{swB}, $f_0\equiv A/\eta^{r\ell}$ and when $A\not\equiv0$,
\[
 k_0:=w(A)-r\ell/2\le\ell-\frac{r+2}{2\ell}<\ell,\qquad
 2k_0\equiv-r\ell\pmod{2(\ell-1)}.                                \tag{B3}\label{eq:swb3}
\]
Indeed $w(A)\le\ell+(r(\ell^2-1)/2-1)/\ell$ and the original weight is a multiple of $\ell-1$. In the pole-free case the order bound gives $k_0\ge1/2$.

Let $\Theta=q\,d/dq$. If no index is a unit modulo $\ell$, then $\Theta A\equiv0$ since $\Theta\eta^{r\ell}\equiv0$. The equality criterion of \cite[Lemma~2.3]{swB} gives $\ell\mid w(A)$, so $k_0=\ell/2$. The first index must be $\ell$. This fixes the multiplier of $\eta^\ell$, and subtracting the multiple canceling that coefficient gives zero by the order bound.

If there are unit indices and finitely many classes, all unit indices have the same Legendre symbol modulo $\ell$ by \eqref{eq:swb2} and $N\equiv-r\ell\pmod8$. Put $d=(\ell-1)/2$ and $k_i=w(\Theta^i A)-r\ell/2$. Euler's criterion gives $\Theta^{d+1}A\equiv\pm\Theta A$ since $\eta^{r\ell}$ shifts indices only by multiples of $\ell$. Thus $k_{d+1}=k_1$. No iterate vanishes and $k_i\ge1/2$ by the order bound applied to $\Theta^i f_0$. By \cite[Lemmas~2.2 and 2.3]{swB},
\[
 \begin{gathered}
 k_{i+1}=k_i+\ell+1-s_i(\ell-1),\quad s_i\in\mathbf Z_{\ge0},\\
 s_i>0\ \Longleftrightarrow\ k_i-\ell/2\in\ell\mathbf Z,
 \qquad \sum_{i=1}^d s_i=d+1.
 \end{gathered}
\]
If $k_0>\ell/2$ the first drop would require $i=3\ell/2-k_0>d$. If $k_0=\ell/2$, positivity permits $s_0=1$ or, only for $\ell=5$, $s_0=2$. This gives $k_1=\ell/2+2$ or $1/2$, respectively, with no drop for $1\le i\le d$. Hence $k_0<\ell/2$ and the first drop occurs at $i=\ell/2-k_0$. The next would require $\ell-s_i\ge d$ more steps, so $s_i=d+1$ and $k_{i+1}=(3/2-k_0)\ell+3/2\ge1/2$. Thus $k_0=1/2$ or $3/2$. The first index is at most $2k_0$ and congruent to it modulo four, since clearing the multiplier leaves even integral weight. Subtracting a multiple of $\eta^{2k_0}$ and applying the order bound proves the classification.

\subsection{Density and a finite census}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:swbeck}]
The pole case follows from the cusp argument and the zero case from propagation. In the one-class case at least one nonzero sign modulo $m$ is absent. Fix $t$ modulo $\ell$ from any witness and prescribe an absent sign modulo $m$ by the Chinese remainder theorem. This works even when $m$ divides the witness. The resulting congruence is nontrivial by that witness.

With infinitely many classes, the ratios of indices to a fixed witness $N_0$ have infinite rank in $\mathbf Q^*/\mathbf Q^{*2}$, since every finite-dimensional subspace is finite. Choose $D$ independent ratios $N_i/N_0$. Outside the finite set of primes dividing the selected indices a nontrivial congruence requires every ratio to be a square modulo $m$. Indeed Proposition~\ref{prop:swremove} excludes sign zero, and both nonzero signs cannot occur. The $D$ independent quadratic characters cut out a subgroup of index $2^D$ in the units modulo a common conductor. The prime number theorem in progressions bounds the upper density by $2^{-D}$. Letting $D$ grow proves density zero.
\end{proof}

The script \texttt{beckwith.py} treats odd $25\le r\le99$ and primes $5\le\ell\le97$ with $\ell\nmid r$. Its output \texttt{beckwith.csv} gives
\[
\begin{array}{c|rrrrrr}
 \delta&\text{pole}&\text{zero}&\eta&\eta^3&\eta^\ell&\text{infinitely many classes}\\ \hline
 0&65&125&10&19&6&606\\
 -1&561&64&0&1&0&205 .
\end{array}
\]
The three $\eta$ columns denote nonzero multiples. In the $811$ infinite cases two classes were exhibited and, for each prime $5\le m\le2000$ distinct from $\ell$, two indices of opposite signs. The $626$ pole cases exclude every $m$. Each of the $36$ single-class sectors admits every $m$. Of the $1662\cdot300=498600$ sector--prime pairs, $487800$ exclude a nontrivial congruence and $10800$ admit one, including $36$ with $m\mid r$.

For the zero and single-class tests the bound in sector zero is $N\le2\ell-1$ by \eqref{eq:swb3}. In sector $-1$ it is $N\le2\ell^2-2-r$. Indeed, for $L=24\Theta$ the latter series is congruent to
\[
 \frac{\big(L^{\ell-1}-(\frac{-r}{\ell})L^{(\ell-1)/2}\big)\Delta^{M_0}}
 {2\eta^{r\ell^2}},
\]
by Euler's criterion since $L\eta^{r\ell^2}\equiv0$. Raise both numerator terms to weight $r(\ell^2-1)/2+\ell^2-1$ by the weight bound for $\Theta$ and $E_{\ell-1}\equiv1$. The quotient has weight $k=\ell^2-1-r/2$, giving the stated bound even if $k<0$. For comparison with $\eta^e$ the script checks the multiplier, the weight congruence modulo $\ell-1$ and $e$ within the relevant index bound. Equalizing weights by $E_{\ell-1}$ gives the same order test on the difference. The input through $4000$ follows from logarithmic differentiation,
$np_{99}(n)=99\sum_{j=1}^n\sigma_1(j)p_{99}(n-j)$,
and two multiplications by Euler's product per decrease of two colors.

\begin{corollary}\label{cor:swmillion}
In the same $1662$ sectors the classification by prime holds through $m\le10^6$. Among $130458690$ admissible sector--prime pairs, $127632870$ exclude a nontrivial congruence and $2825820$ admit one.
\end{corollary}

\begin{proof}
Only the $811$ sectors with infinite support in square classes need a further test. The independent sieve \texttt{beckwith\_sieve.py} recomputes the integer partition coefficients and reads the sector identifiers from \texttt{beckwith.csv}. It stores one bit per auxiliary prime. For every positive odd index $N$ with nonzero coefficient it removes the bits of primes dividing $N$ from both signs. For the other primes it computes the negative bits by adding modulo two the negative bits for the prime factors of $N$ of odd multiplicity. For such a factor $P$ the bits come from the nonsquares modulo $P$ by quadratic reciprocity, reversing the bit when both $P$ and $m$ are $3\bmod4$. It accumulates the union for each sign and stops when both cover every admissible prime. The largest number of witnesses needed in a sector was $31$ at $(r,\ell,\delta)=(45,59,-1)$. The largest partition argument used was $2724$ at $(95,97,0)$. No pair lacked either sign. Proposition~\ref{prop:swremove} covers the zero sign. There are $78495$ admissible primes per sector, giving the displayed counts by multiplication.
\end{proof}

\subsection{Simultaneous signs at small primes}\label{sec:b20}

We now quantify the third alternative of Theorem~\ref{thm:swbeck}.
For a fixed sector let $\mathcal E$ denote the set of primes $m\nmid6\ell$
for which a nontrivial congruence exists. Write $\mathcal E(X)$ for
the number of such primes up to $X$. A witness is a positive index
with nonzero reduced coefficient in $f_\delta$. All logarithms below
are natural.

\begin{theorem}\label{thm:b20}
Suppose that the sector is pole-free and meets infinitely many square
classes. For every sufficiently large integer $d$ there are distinct
primes $Q_1,\ldots,Q_d\ll_{r,\ell}d\log d$ such that every vector in
$\{1,-1\}^d$ occurs as $\big((\frac{n}{Q_j})\big)_{j=1}^d$ for
a witness
\[
             n\le\exp\big((2+o(1))d\log d\big).
\]
In particular the number of square classes of witnesses up to $Y$
is at least $\exp((\tfrac12\log2-o(1))\log Y/\log\log Y)$, and
\begin{equation}\label{eq:b20}
 \mathcal E(X)\le
 X\exp\left(-(\log2-o(1))\frac{\log X}{\log\log X}\right).
\end{equation}
For each fixed $A\ge0$, the sum
$\sum_{m\in\mathcal E}(\log m)^A/m$ converges.
\end{theorem}

The issue in producing the witnesses is that a Hecke eigenvalue
can force just one of the two signs. We use two fixed nonzero
coefficients to impose the other signs first. The Hecke calculation
below is related to \cite[Theorem~1]{b20Bru}. We include it since we
will apply the implication to reductions and to components on which
the operators may have a nilpotent part.

\begin{lemma}\label{lem:b20}
Let $H(z)=\sum_{n\ge1}a(n)e^{2\pi inz}$ be the reduction of a cusp
form of weight $k\in\frac12+\mathbb Z_{\ge0}$ and character
$\chi_{12}=(\frac{12}{\cdot})$ in the theta convention on
$\Gamma_0(L)$, where $L$ is a square, $576\mid L$ and $\ell\nmid L$.
Suppose $Q$ is a prime, $Q\nmid L\ell$, $Q\equiv1\bmod24$,
$Q\not\equiv1\bmod\ell$. If the only sign allowed away from $Q$
is $\varepsilon\in\{1,-1\}$, then
\[
 a(Q^2 n)=\varepsilon Q^{k-1/2}a(n),\qquad
 a(Q n)=0\quad(Q\nmid n\text{ in the second identity}),
\]
and the Hecke operator of index $Q^2$ satisfies
\[
 T_{Q^2}H=\varepsilon Q^{k-3/2}(Q+1)H .
\]
\end{lemma}

\begin{proof}
Apply the formulas to a lift integral at a chosen prime over $\ell$,
enlarging the coefficient field as necessary. For
$\chi=(\frac{\cdot}{Q})$ and the quadratic Gauss sum
$\tau=\sum_{j\bmod Q}\chi(j)e^{2\pi ij/Q}=\sqrt Q$,
the missing projection, doubled, is
\[
 \sum_{j\bmod Q}c_j H(z+j/Q)\equiv0,\qquad
 c_0=1-1/Q,\qquad c_j=-1/Q-\varepsilon\chi(j)/\tau\quad(j\ne0).
\]
These projections are cusp forms of level dividing $LQ^2$ with
the same character. In fact, for
$\gamma=(\begin{smallmatrix}a&b\\ C&d\end{smallmatrix})
\in\Gamma_0(LQ^2)$ move the translation past $\gamma$ by replacing $j$
on the right by $j'\equiv jd^2\bmod Q$. The resulting matrix
on the left is integral with lower row $(C,d-Cj'/Q)$. Its multiplier
is unchanged. Indeed, in the theta convention the factor apart from
$(Cz+d)^k$ is
$\chi_{12}(d)(\frac{C}{d})\epsilon_d^{-2k}$,
where $\epsilon_d=1$ for $d\equiv1\bmod4$ and $i$ for
$d\equiv3\bmod4$ \cite{b20Shi}. The change of $d$ preserves its
residue modulo $24$ and modulo every odd prime dividing $C$.
Quadratic reciprocity gives the assertion, and the case $C=0$
follows from periodicity. We can take fourth powers to apply
\cite[Proposition~2.2]{swABR} to this vanishing projection, since
the fourth power has trivial multiplier and $\ell\nmid LQ$.
After transforming, a fourth power vanishes only if the series itself
vanishes over the residue field.

Use $\sigma=(\begin{smallmatrix}1&0\\L&1\end{smallmatrix})$ and
divide the transformed expression by $(Lz+1)^k$.
For $1\le j<Q$ choose $d_j>0$ with $Qd_j\equiv1\bmod L$ such that
$jLd_j\equiv1\bmod Q$, and put $h_j=(Qd_j-1)/L$.
Then
\[
 \begin{pmatrix}1&j/Q\\0&1\end{pmatrix}\sigma
 =
 \begin{pmatrix}
 Q+jL&((Q+jL)d_j-1)/(QL)\\ QL&d_j
 \end{pmatrix}
 \begin{pmatrix}1/Q&-h_j/Q\\0&Q\end{pmatrix}
\]
is a factorization with first matrix in $\Gamma_0(L)$.
Here $d_j\equiv1\bmod24$ and
$(\frac{QL}{d_j})=(\frac{d_j}Q)=\chi(j)$, since $L$ is a square.
Thus the transformed sum is
\[
  c_0H(z)+Q^{-k}\sum_{j=1}^{Q-1}c_j\chi(j)
                  H((z-h_j)/Q^2)\equiv0 .
\]
All terms are integral at the chosen prime. At index $n\in\mathbb Z_{>0}$
we obtain
\[
 \frac{Q-1}Q\,a(n)
 = Q^{-k}\frac{\varepsilon(Q-1)}{\sqrt Q}\,a(Q^2n).
\]
At index $n/Q$ for $Q\nmid n$, the $j=0$ term is absent and the
phase $e^{-2\pi inh_j/Q}$ is independent of $j$ by
$h_j\equiv-L^{-1}\bmod Q$. The same nonzero multiplier then forces
$a(Qn)=0$. Finally Shimura's formula \cite{b20Shi} gives the coefficient
of $T_{Q^2}H$ as
\[
 a(Q^2n)+Q^{k-3/2}\chi(n)a(n)+Q^{2k-2}a(n/Q^2).
\]
The last term is zero for a nonintegral argument. For $Q\nmid n$
the middle term is $\varepsilon Q^{k-3/2}a(n)$. For $Q\mid n$ the
last term equals this expression, using both coefficient relations.
This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:b20}]
Let $F$ be the cuspidal representative from the proof of
Theorem~\ref{thm:swbeck} and let $H$ be the reduction of $F(24z)$.
If necessary we multiply $F$ by a power of $E_{\ell-1}$ to take its
weight $k\ge5/2$. For $s\in[1,23]$ odd representing the multiplier
exponent modulo $24$, $F/\eta^s$ is holomorphic of even integral
weight on the full modular group. Indeed its cusp order is nonnegative
by the allowed exponents of $F$, and $\eta$ has no interior zeros.
Euler's expansion gives
$\eta(24z)=\tfrac12\sum_{n\in\mathbb Z}\chi_{12}(n)e^{2\pi in^2z}$,
the unary theta form of weight $1/2$, level $576$ and character
$\chi_{12}$ \cite{b20Shi}. Thus $H$ has the level and character of
Lemma~\ref{lem:b20} with $L=576$.

Work over $\overline{\mathbb F}_\ell$. Take the span of all iterates
of $H$, including $H$, under the commuting operators $T_{Q^2}$
with $Q\equiv1\bmod24$ and $Q\equiv2\bmod\ell$.
They preserve the level, character and integrality \cite{b20Shi}.
The span is finite dimensional. Indeed every finite linear combination
lifts after a coefficient extension, and Sturm's bound on its fourth
power \cite{b20Stu} bounds the order of a nonzero reduction by
$k[\mathrm{SL}_2(\mathbb Z):\Gamma_0(576)]/12$.
The operator algebra is therefore generated by finitely many of these
operators. Decomposing successively into generalized eigenspaces
for those generators splits $H$ into components polynomial in the
generators applied to $H$. On each such subspace every operator
has a single eigenvalue, since polynomials in commuting nilpotents
without constant term are nilpotent. At least one component $H_*$
meets infinitely many square classes, as their sum is $H$.

Fix two nonzero coefficients of $H_*$ at indices $a,b$ such that
$ab$ has a prime factor outside $6\ell$ to an odd power. This is
possible since the square classes generated by $2,3,\ell$ form a
finite group. Among primes $Q$ in the preceding progression, exclude
the finitely many used in constructing $H_*$ and those dividing $ab$.
Require also $(\frac{ab}{Q})=-1$. By reciprocity, the Chinese
remainder theorem and the prime number theorem in fixed progressions
\cite{b20Dav}, the remaining primes have positive density among primes.
In particular the first $2d$ are $O_{r,\ell}(d\log d)$.

For such $Q$ put $C_Q=Q^{k-3/2}(Q+1)$, a unit at $\ell$.
If $\lambda_Q$ is the eigenvalue on the chosen component,
select $\sigma_Q=\pm1$ so that
$\lambda_Q\ne-\sigma_Q C_Q$. Consider any nonzero series $G$
obtained from $H_*$ by sign projections at other selected primes.
These commute with $T_{Q^2}$ by the coefficient formula.
Consequently $(T_{Q^2}-\lambda_Q)^jG=0$ for some $j\ge1$.
The series $G$ lifts at a square level obtained by multiplying $576$
by the squares of the primes used in its projections.
If the sign $\sigma_Q$ were absent in $G$, Lemma~\ref{lem:b20}
would give $T_{Q^2}G=-\sigma_Q C_QG$, a contradiction.
Thus projection to $\sigma_Q$ always preserves nonvanishing.

For each of the first $2d$ primes one of $a,b$ has sign $-\sigma_Q$.
Choose $d$ primes for which the same witness has this property.
For any prescribed pattern first impose every sign equal to
$-\sigma_Q$. That common witness survives. Next impose the other
signs, which preserve nonvanishing at each step. Hence every pattern
occurs in $H_*$. The projections commute with the finitely many
operators used to construct $H_*$, so they are nonzero already on
$H$. This last step ensures that the witnesses are coefficients of
the original sector.

Let $P$ be the product of the $d$ chosen primes. Applying Sturm's
bound to the fourth power of each projected form gives an index at most
\[
 \frac{k}{12}[\mathrm{SL}_2(\mathbb Z):\Gamma_0(576P^2)]
 =96kP^2\prod_{Q\mid P}(1+1/Q).
\]
Here $576(1+1/2)(1+1/3)=1152$. Since
$\log P\le d\log d+O_{r,\ell}(d\log\log d)$, this proves the witness
bound. Distinct patterns require distinct square classes. Taking
$d=\lfloor(1/2-\epsilon)\log Y/\log\log Y\rfloor$ for any fixed
$0<\epsilon<1/2$ gives the asserted count.

To prove \eqref{eq:b20} fix $0<\rho<1$ and set
$d=\lfloor(1-\rho)\log X/\log\log X\rfloor$.
Choose one witness per pattern. The $J=2^d$ resulting integers
$n_j$ satisfy $n_j\le X^{2-\rho}$ for $X$ sufficiently large.
Remove the primes dividing some $n_j$, at a cost $O(J\log X)$.
At any remaining exceptional prime $m$, all $(\frac{n_j}m)$ are
equal by Proposition~\ref{prop:swremove} and the sign characterization
of a congruence. Thus, using Jacobi symbols in the sum,
\[
 J^2\big(\mathcal E(X)-O(J\log X)\big)
 \le\sum_{\substack{u\le X\\u\ {\rm odd}}}
       \left|\sum_{j=1}^J\left(\frac{n_j}u\right)\right|^2 .
\]
The diagonal contributes at most $JX$. For $i\ne j$ write
$n_in_j=bh^2$ with $b>1$ odd squarefree. On odd integers the product
of the two characters equals the primitive quadratic character of
fundamental discriminant $D=b$ or $4b$ (according as $b$ is $1$ or $3$
modulo $4$), restricted to integers prime to $h$.
Möbius inversion on $(u,2h)=1$ and the Burgess bound
\cite{b20Bur} bound the off-diagonal sum for this pair by
\[
 \ll_{v,\epsilon} \tau(2h)X^{1-1/v}
                    D^{(v+1)/(4v^2)+\epsilon}
\]
for every fixed integer $v\ge2$, where $\tau$ is the divisor
function. Indeed the conductor is cubefree, and after writing $u=et$
for each divisor $e$ the inner sum has length at most $X/e$.
Since $D\le4X^{4-2\rho}$, choose $v>2/\rho$ and then $\epsilon>0$
sufficiently small. The bound is $O_\rho(X^{1-\eta})$ for some
$\eta>0$ by $\tau(2h)=X^{o(1)}$. Consequently
$\mathcal E(X)\le X/J+O_\rho(X^{1-\eta}+J\log X)$.
Letting $\rho$ tend to zero proves \eqref{eq:b20}, and summation
over dyadic intervals proves the convergence.
\end{proof}

\subsection{An individual test at the first power of the auxiliary prime}

Here is a complementary way to certify or exclude a proposed exceptional
prime. It separates a fixed-level eigenvalue condition from a test at
level $576Q$. The latter involves only coefficients at multiples of $Q$.
The length bound refers to the number of such coefficients, rather
than to the largest index of the original series.

\begin{proposition}\label{prop:b22}
Let $H$ be as in Lemma~\ref{lem:b20} with $L=576$, $H\ne0$,
$k\ge5/2$. Suppose $Q\nmid6\ell$ and $Q\not\equiv1\bmod\ell$.
There is no restriction on $Q\bmod24$. Write
\[
 \rho=\chi_{12}(Q)\left(\frac{-1}Q\right)^{k-1/2},
 \qquad c=\varepsilon\rho Q^{k-1/2},\qquad \varepsilon\in\{1,-1\}.
\]
Every nonzero $a(n)$ with $Q\nmid n$ has $(\frac nQ)=\varepsilon$
if and only if both of the following coefficient tests succeed,
in the residue field:
\begin{align*}
 [q^n]T_{Q^2}H&=c(1+Q^{-1})a(n) &&(1\le n\le96k),\\
 a(Qn)&=c\,a(n/Q) &&(1\le n\le96k(Q+1)).
\end{align*}
Nonintegral indices have coefficient zero. The two tests are still
sufficient if $Q\equiv1\bmod\ell$.
\end{proposition}

\begin{proof}
Write $\chi=(\frac{\cdot}Q)$ and use the proof of
Lemma~\ref{lem:b20} with $\tau=\epsilon_Q\sqrt Q$, where
$\epsilon_Q=1$ or $i$ according as $Q$ is $1$ or $3$ modulo $4$.
We give the changes in the cusp computation to check the sign.
Here $d_j\equiv Q^{-1}\equiv Q\bmod24$ and
$(\frac{d_j}Q)=\chi(j)$ because $L$ is a square. Hence the multiplier
in the $j$-th transformed term, apart from the common weight factor,
is $\alpha\chi(j)$, where
\[
 \alpha=\chi_{12}(Q)\chi(-1)\epsilon_Q^{-2k}.
\]
This follows by reciprocity in $(\frac{QL}{d_j})$. Since
$\sum_{1\le j<Q}c_j\chi(j)=-\varepsilon(Q-1)/\tau$
with the Fourier coefficients $c_j$ of that lemma, comparison
at integral indices gives
\[
 a(Q^2n)=\varepsilon Q^{k-1}(\tau/\alpha)a(n)=c\,a(n).
\]
At $n/Q$ with $Q\nmid n$ the common phase gives $a(Qn)=0$.
Both deductions use $Q-1\ne0$ in the residue field. Thus
$U_QH=cV_QH$ as series, where $U_Q$ selects the coefficients
$a(Qn)$ and $V_Q$ replaces $q$ by $q^Q$. The coefficient formula
of \cite{b20Shi} is now
\[
 [q^n]T_{Q^2}H=a(Q^2n)+\rho Q^{k-3/2}\chi(n)a(n)
                       +Q^{2k-2}a(n/Q^2).
\]
For $Q\nmid n$ use the allowed sign. For $Q\mid n$ use
$a(n)=c\,a(n/Q^2)$ and $c^2=Q^{2k-1}$. This proves necessity.

To see why the stated cutoffs suffice, the first difference is a
reduction at level $576$. Both terms of the second difference lift
to cusp forms at level $LQ$ with the same multiplier. Indeed, for
$\gamma=(\begin{smallmatrix}a&b\\ C&d\end{smallmatrix})$ there,
$V_Q$ replaces $\gamma$ by the matrix with entries $a,Qb,C/Q,d$.
For $U_Q$ use the average of $H((z+j)/Q)$ and take
$j'\equiv (b+jd)/a\bmod Q$. Moving $\gamma$ past the summand
replaces it by the integral matrix
\[
 \begin{pmatrix}
 a+jC &(b+jd-(a+jC)j')/Q\\
 QC & d-Cj'
 \end{pmatrix}.
\]
The $j'$ permute the residue classes. The multiplier in each case
acquires the factor $(\frac Qd)$, since $d-Cj'$ agrees with $d$
modulo $24$ and every prime dividing $QC$. As above translations
and a sign change handle $C\le0$. Rational upper triangular
substitutions preserve vanishing at all cusps. The fourth powers
of both differences therefore have trivial character at their
respective levels. Applying \cite{b20Stu} and dividing the order
bounds by four gives $96k$ and $96k(Q+1)$. Both identities now
hold at every index. At $Q\nmid n$ insert the second into the
first at the coefficient $n$. The Hecke formula reduces to
$(\chi(n)-\varepsilon)a(n)=0$. This direction never divides by
$Q-1$.
\end{proof}

For a nonzero infinite-class sector in Theorem~\ref{thm:swbeck},
use the lift constructed in the proof of Theorem~\ref{thm:b20}.
By Proposition~\ref{prop:swremove} only a missing nonzero sign
can produce an exceptional prime. Theorem~\ref{thm:b23one} below reduces the decision to a
single test for each prescribed sign at every admissible $Q$. This does not
give a uniform exclusion of exceptional primes. The program
\path{signs.py} checks the normalization on $132$ examples from
$\eta(24z)$ and $\eta(24z)^3$ after lifting the weight by $\ell-1$.
These examples test the signs, not the missing infinite-class implication.

\subsection{A common test for all sectors of the census}

To apply the sign criterion at a larger scale, we select witnesses
whose prime divisors belong to a fixed set. Their coefficient
calculations can then be shared across all auxiliary primes.
Let $\mathcal P$ be the set of the $53$ odd primes up to $251$,
in increasing order. For every prime $m>251$ define its vector
$\mathbf e(m)\in\mathbb F_2^{53}$ by
$(-1)^{e_p(m)}=(\frac{p}m)$ for $p\in\mathcal P$.

\begin{theorem}\label{thm:b20sieve}
For the $811$ infinite-class sectors of Corollary~\ref{cor:swmillion}
there is a common set $\mathcal C\subset\mathbb F_2^{53}$ with
$|\mathcal C|=1072$ such that any exceptional prime $m>251$ in
any of these sectors satisfies $\mathbf e(m)\in\mathcal C$.
The primes passing this necessary test have relative density
$1072/2^{53}=67/2^{49}$ among primes. None pass for
$251<m\le10^{11}$. Thus the classification of
Corollary~\ref{cor:swmillion} holds through $m\le10^{11}$.
\end{theorem}

\begin{proof}
For a witness $n$ with all prime factors in $\mathcal P$, let
$\mathbf v(n)=(v_p(n)\bmod2)_{p\in\mathcal P}$.
With $n_0$ a fixed such witness in the sector, form the matrix $B$
whose rows are $\mathbf v(n)+\mathbf v(n_0)$ for a selected list
of further such witnesses. At every exceptional prime $m>251$,
all the witnesses are units and have the same sign, so
$B\mathbf e(m)=0$. The certificate \texttt{indices.csv} stores
$r,\ell,\delta$, the rank, its target, $n_0$ and the subsequent $n$
on each line. The union of these $811$ kernels is $\mathcal C$.
Independence of the $53$ quadratic characters follows by fixing
$m\equiv1\bmod4$ and prescribing its signs at the odd primes by
the Chinese remainder theorem. The density follows by the prime
number theorem in fixed progressions \cite{b20Dav}.

Here are details of the certificate calculation. The program
\texttt{census.py} uses the infinite-class rows of \texttt{beckwith.csv}
from Corollary~\ref{cor:swmillion}. Through degree $65536$ it constructs
\[
 E(x)=1+\sum_{j\ge1}(-1)^j(x^{j(3j-1)/2}+x^{j(3j+1)/2}).
\]

By Euler's pentagonal number theorem,
$[x^i]E(x)^{-r}=p_r(i)$. Over $\mathbb F_\ell$, start at $r=99$
and multiply by $E^2$ at each decrease by two. Enumerate the positive
integers with prime factors in $\mathcal P$ up to $24\cdot65536$,
discarding multiples of $\ell$ for convenience. In each sector keep
the integral arguments $i=(cn+r)/24$ in range with nonzero
coefficient, using $c=\ell$ at $\delta=0$ and $c=1$ at $\delta=-1$.
In the latter sector also require $(\frac{-rn}{\ell})=-1$.
Take the first witness as $n_0$ and append a witness only when
it increases the rank.

For the stopping test use the vectors of the characters
$(\frac ap)$ on $\mathcal P$, with $a=-1,2$, also $a=3$ if
$3\nmid r$, and $a=\ell$ if $\delta=-1$.
Their bits are one for a nonsquare and zero otherwise.
Adjoin the coordinate vector at $\ell$ and, if $3\nmid r$, at $3$.
Every such vector is in the kernel. Indeed $n$ is fixed modulo
$24$ and the selected indices avoid $\ell$ and, when $3\nmid r$,
also $3$. For $a=\ell$ use reciprocity and the prescribed sector
sign. Stop when the rank reaches $53$ minus the dimension of this
span. Equality and orthogonality are checked on every row, proving
that the listed vectors span the entire kernel. The rank counts are
\[
\begin{array}{c|rrrr}
 \operatorname{rank} B&47&48&49&50\\ \hline
 \text{sectors}&130&397&75&209 .
\end{array}
\]
The certificate contains $40102$ witnesses counting repetitions.
The largest argument $i$ is $45696$. Removing repetitions among
the kernel vectors gives the $1072$ rows of \texttt{signs.csv}.

The program \texttt{auxiliary.cpp} uses a segmented sieve to enumerate
primes in $(251,10^{11}]$. It can use $(\frac mp)$ in place of
$(\frac pm)$ simultaneously in all columns, since their binary
vectors differ by zero or the vector of $(\frac{-1}p)$, which belongs
to every kernel. The first $16$ tests are evaluated in five groups
by residue tables modulo the corresponding products of primes.
Of the $4118054759$ primes, $51230053$ match a prefix in the list.
None matches an entire row. For $m\le251$ use
Corollary~\ref{cor:swmillion}. There are $4118054810$ admissible
primes per sector after excluding $2,3,\ell$. Thus, of
$6844207094220$ pairs across all $1662$ sectors, $6695957121060$
exclude nontrivial congruences and $148249973160$ admit them.
\end{proof}

For larger auxiliary primes in the indicated kernels,
Theorem~\ref{thm:b20} bounds the counting function. The exclusion of
each individual exceptional prime remains open in the infinite-class
case of \cite[Conjecture~1.6]{swB}.

\subsection{Several auxiliary prime factors}

The same witnesses control a squarefree auxiliary modulus with
a growing number of prime factors. Keep the infinite-class hypothesis
of Theorem~\ref{thm:b20}. For $2<Y\le X$ let $\mathcal B(X,Y)$
count squarefree $1<M\le X$, prime to $6\ell$, whose prime factors
are all at least $Y$, such that some simultaneous projection of
$f_\delta$ at the primes dividing $M$ vanishes. By the projection
criterion this counts the moduli admitting a congruence in the sector.

\begin{corollary}\label{cor:b20rough}
For fixed $0<\theta<1$,
\[
 \mathcal B(X,X^\theta)\le X\exp\left(
 -(\theta\log 2-o(1))\frac{\log X}{\log\log X}\right).
\]
For fixed $\alpha>1$ and
$Y=\exp(\sqrt{\alpha\log X\log\log X})$ one also has
\[
 \mathcal B(X,Y)\le X\exp\left(
 -\big(2(\sqrt\alpha-1/\sqrt\alpha)\log2-o(1)\big)
 \sqrt{\frac{\log X}{\log\log X}}\right).
\]
\end{corollary}

\begin{proof}
Fix $0<\rho<1$, and take $d=\lfloor(1-\rho)\log Y/\log\log Y\rfloor$,
$J=2^d$ and witnesses $n_1,\ldots,n_J\le Y^{2-\rho}$ as above.
There are $O(XJ\log Y/Y)$ moduli divisible by a prime dividing a
witness. For the others remove all zero signs by
Proposition~\ref{prop:swremove}. Since the sector is nonzero, a
nonempty set $S$ of primes remains, with prescribed signs $\varepsilon_p$.
Put $D=\prod_{p\in S}p$. The vanishing projection gives
\[
 0=\sum_{j=1}^J\prod_{p\in S}
       \left(1+\varepsilon_p\left(\frac{n_j}p\right)\right)
 =J+\sum_{\substack{u\mid D\\u>1}}\!
       \left(\prod_{p\mid u}\varepsilon_p\right)
          \sum_{j=1}^J\left(\frac{n_j}u\right).
\]
With $K=\lfloor\log X/\log Y\rfloor$ we have $|S|\le K$.
Some divisor $u>1$ of $M$ therefore satisfies
$|\sum_j(\frac{n_j}u)|\ge J/2^K$. For $H\ge Y$ the same second
moment argument as in Theorem~\ref{thm:b20} gives at most
$O_\rho(4^K(H/J+H^{1-\eta}))$ such odd integers $H\le u<2H$,
with a fixed $\eta=\eta(\rho)>0$, since $n_j\le H^{2-\rho}$.
Each has at most $X/H$ multiples. Summing over the dyadic intervals
from $Y$ to $X$ gives
\[
 \mathcal B(X,Y)\ll_\rho
 X\left(\frac{J\log Y}{Y}
       +4^K\left(\frac{\log(2X)}{J}+Y^{-\eta}\right)\right).
\]
In the first case $K$ is bounded. In the second,
$d=(2(1-\rho)\sqrt\alpha+o(1))\sqrt{\log X/\log\log X}$
and $K=(1/\sqrt\alpha+o(1))\sqrt{\log X/\log\log X}$.
Substitution and then $\rho\downarrow0$ yield the stated bounds.
\end{proof}

\subsection{A single test and a square-root bound for exceptional primes}
\label{sec:b23}

We sharpen Proposition~\ref{prop:b22} in two respects. The necessity
holds also at $Q\equiv1\pmod\ell$, and the second test alone suffices.
We retain its notation, in particular $L=576$, $k\ge5/2$,
$\chi=(\frac{\cdot}Q)$, $\rho=\chi_{12}(Q)\chi(-1)^{k-1/2}$ and
$c=\varepsilon\rho Q^{k-1/2}$.

\begin{theorem}\label{thm:b23one}
For every prime $Q\nmid6\ell$, the support of $H$ away from $Q$ has
only the prescribed sign $\varepsilon$ if and only if
\[
                a(Qn)=c\,a(n/Q)\qquad(1\le n\le 96k(Q+1)).
\]
In that case the identity holds for all $n$, and
$T_{Q^2}H=c(1+Q^{-1})H$.
\end{theorem}

\begin{proof}
First assume the sign condition. Use $\tau=\epsilon_Q\sqrt Q$
and the vanishing translate sum in Lemma~\ref{lem:b20}, with
$c_j=\mathbf1_{j=0}-Q^{-1}-\varepsilon\chi(j)/\tau$.
The projection and expansion argument there applies without a residue
restriction on $Q$, as in Proposition~\ref{prop:b22}. Instead of dividing
by $Q-1$, choose a positive integer $v$ prime to $Q$ and use
$\sigma=\left(\begin{smallmatrix}1&0\\LvQ&1\end{smallmatrix}\right)$.
For $j\bmod Q$ put $A_j=1+jLv$, and let $j_0$ be the unique
residue with $Q\mid A_{j_0}$. If $j\ne j_0$, choose
$j'\equiv j/A_j\bmod Q$. Then
\[
 T_{j/Q}\sigma=
 \begin{pmatrix}
 A_j&(j-A_jj')/Q\\LvQ&1-Lvj'
 \end{pmatrix}T_{j'/Q}.
\]
Choose $j'$ so the lower right entry $d$ is positive.
As $d\equiv1\bmod Lv$, reciprocity gives
$(\frac{LvQ}{d})=\chi(d)=\chi(A_j)$.
The remaining factors in the theta multiplier are one. For the omitted
residue the factorization is
\[
 T_{j_0/Q}\sigma=
 \begin{pmatrix} A_{j_0}/Q&j_0\\Lv&Q\end{pmatrix}
 \begin{pmatrix}Q&0\\0&1/Q\end{pmatrix}.
\]
After division by $(LvQz+1)^k$ this term contributes
$c_{j_0}Q^k\chi_{12}(Q)\chi(v)\epsilon_Q^{-2k} H(Q^2z)$.
At integral indices $n$ divisible by $Q$ all translation phases in
the other terms are one. Their combined multiplier is
\[
 D_v=\sum_jc_j\chi(A_j)=1+\varepsilon\chi(v)/\tau.
\]
Here $\sum_j\chi(A_j)=0$ and
$\sum_j\chi(j)\chi(A_j)=-\chi(v)$.
For the latter identity omit $j=0$ and sum $\chi(j^{-1}+Lv)$.
Since $\chi(j_0)=\chi(-1)\chi(v)$ and
$\tau^2=\chi(-1)Q$, we have
\[
 c_{j_0}=-Q^{-1}\varepsilon\chi(v)\tau D_v,
 \qquad
 0=D_v\big(a(n)-c\,a(n/Q^2)\big)\qquad(Q\mid n).
\]
The two choices of $\chi(v)$ give factors $D_v$ summing to two.
At least one survives reduction. This proves $U_QH=cV_QH$ without
any condition on $Q-1$.

Conversely, the stated finite test gives $U_QH=cV_QH$ by the
level-$LQ$ argument of Proposition~\ref{prop:b22}. Consider
$G=T_{Q^2}H-c(1+Q^{-1})H$ at level $L$. The coefficient formula
there, with $c^2=Q^{2k-1}$, gives
\[
 [q^n]G=
 \begin{cases}
 0,&Q\mid n,\\
 \rho Q^{k-3/2}(\chi(n)-\varepsilon)a(n),&Q\nmid n.
 \end{cases}
\]
Thus $G$ has only the sign $-\varepsilon$ away from $Q$. If it
were nonzero, the already proved necessity applied to $G$ would
give $0=U_QG=-cV_QG$, which is impossible. Hence $G=0$ and the
display gives the claimed sign condition.
\end{proof}

The next argument uses the two degeneracy maps in a different way.
It adapts the prime-selection and Sturm-bound method for indivisible
coefficients used, for example, by Chida \cite[pp.~2835--2837]{b23Chida}.
Here the Hecke image itself replaces a scalar eigenvalue.
It finds many witnesses with a prime occurring to exactly the first
power. A preliminary choice of residue classes makes the two maps
agree at the short list of indices where the desired valuation
could fail.

\begin{theorem}\label{thm:b23}
In the infinite-class case of Theorem~\ref{thm:swbeck} let
$\mathcal W(Y)$ be the witnesses $n\le Y$. Their images in
$\mathbf Q^*/\mathbf Q^{*2}$ span a space over $\mathbf F_2$ of
dimension $\gg_{r,\ell}\sqrt Y/\log Y$ for all sufficiently large $Y$.
For $2\le Y\le X$ and every $\epsilon>0$, the number of primes
$m\in(X,2X]$ at which the two signs are not both represented in
$\mathcal W(Y)$ is
\[
                 \ll_{r,\ell,\epsilon} X^{1+\epsilon}Y^{-1/2}.
\]
In particular
\[
 \mathcal E(X)\ll_{r,\ell,\epsilon} X^{1/2+\epsilon},
 \qquad
 \sum_{m\in\mathcal E}m^{-s}<\infty\qquad(s>1/2).
\]
\end{theorem}

\begin{proof}
Use the lift $H$ in the proof of Theorem~\ref{thm:b20}. Put
$B=192k$, an integer. Choose a fixed witness $b$ whose squarefree
part contains a prime $P>B$ different from $\ell$. Such a prime
exists because finitely many primes generate only finitely many
square classes. Choose a fixed arithmetic progression of primes
$Q\nmid6\ell b$ such that
\[
 Q\equiv1\pmod{24},\qquad
 \left(\frac tQ\right)=1\quad(1\le t\le B),\qquad
 \left(\frac bQ\right)=-1 .
\]
Indeed impose $Q\equiv1$ at all odd primes up to $B$, at $\ell$,
and at all odd prime factors of $b$ except $P$. Impose a nonzero
nonsquare residue at $P$. Reciprocity and the Chinese remainder
theorem give the assertion after excluding the finitely many
small primes. In this progression $\rho=1$.

For $Q$ in the progression consider the reduction
\[
 D_Q=U_QH-V_Q\big(T_{Q^2}H-Q^{k-3/2}H\big).
\]
By the level calculation of Proposition~\ref{prop:b22} this is the
reduction of a cusp form at level $576Q$. For every $t\ge1$,
\[
 [q^{Qt}]D_Q
 = Q^{k-3/2}\left(1-\left(\frac tQ\right)\right)a(t)
   - Q^{2k-2}a(t/Q^2).
\]
At $t=b$ this is nonzero, since $Q\nmid b$ and $\ell$ is odd.
For $1\le t\le B$ it is zero. By the same fourth-power Sturm
bound as in Proposition~\ref{prop:b22}, some coefficient of $D_Q$
at $n\le96k(Q+1)$ survives. It cannot have $Q\mid n$, since then
$t=n/Q\le B$. At such an $n$ the $V_Q$ term contributes nothing.
We have therefore produced a witness
\begin{equation}\label{eq:b23first}
   N_Q=Qn\le BQ^2,\qquad v_Q(N_Q)=1 .
\end{equation}
This step uses no eigenform or semisimplicity hypothesis.

Take $T=\sqrt{Y/(4B)}$ and use the selected primes in $(T,2T]$.
There are $\gg_{r,\ell}T/\log T$ of them by the prime number theorem
in fixed progressions \cite{b20Dav}. Every $N_Q$ is at most $Y$.
Restrict the prime-exponent parity vectors of these witnesses to
the selected primes. Every column occurs by \eqref{eq:b23first}, and
each row contains at most two ones since $T^3>Y$ for large $Y$.
A basis of rows must cover every column. Its size is at least half
the number of columns, proving the dimension bound.

Take $J\gg_{r,\ell}\sqrt Y/\log Y$ distinct odd squarefree parts
$d_j$ of witnesses up to $Y$. If a prime $m>X$ sees only one sign,
all $d_j$ have that sign since the witnesses are strictly smaller
than $m$. Heath-Brown's quadratic large sieve
\cite[Theorem~1]{b23HB} gives, for every $\delta>0$,
\[
 \sum_{u\le2X}^{*}
 \left|\sum_{j=1}^J\left(\frac{d_j}u\right)\right|^2
 \ll_{\delta} (XY)^\delta(X+Y)J ,
\]
where the star restricts to positive odd squarefree integers and
the symbol is Jacobi's. Each of the primes under consideration
contributes $J^2$. Division and a sufficiently small $\delta$
prove the estimate, enlarging the constant for bounded $Y$.
Proposition~\ref{prop:swremove} excludes a zero sign as the source of
an exceptional prime. Taking $Y=X$ and adding dyadic intervals
proves the estimate for $\mathcal E$. The convergence follows by
taking $0<\epsilon<s-1/2$.
\end{proof}

\begin{corollary}\label{cor:b23rough}
For any $\epsilon>0$ there exists $A_\epsilon>0$ such that
the squarefree moduli of Corollary~\ref{cor:b20rough} satisfy
\[
  \mathcal B(X,Y)\ll_{r,\ell,\epsilon}
      X Y^{-1/2+\epsilon}(\log(2X))^{A_\epsilon}
       \qquad(2<Y\le X).
\]
\end{corollary}

\begin{proof}
We may take $0<\epsilon<1/2$ and $Y$ sufficiently large.
Use $J\gg_{r,\ell}\sqrt Y/\log Y$ distinct odd squarefree parts
of witnesses up to $Y/2$, so every original witness is prime to
every modulus in question. Write $S_u=\sum_j(\frac{d_j}u)$.
For $H_0\ge Y$ we have
\[
 \sum_{H_0\le u<2H_0}^{*}|S_u|^2
 \ll_\epsilon H_0 J Y^{\epsilon/4}.
\]
For $H_0\le Y^3$ this is the preceding large sieve with
$\delta=\epsilon/16$. For $H_0>Y^3$ extend the nonnegative sum to
all odd integers before expanding. Each off-diagonal character is
nonprincipal on the units modulo $4d_i d_j$, since some odd prime
divides just one of $d_i,d_j$. Its sum over odd arguments in a
complete period is zero by reciprocity. Incomplete periods cost
$O(Y^2)$ per pair. The bound follows from $J\le Y$.

The sign expansion of Corollary~\ref{cor:b20rough} gives
$J\le\sum_{u\mid M,\ u>1}|S_u|$ for every counted $M$.
For those $M$ with $2^{\omega(M)}\le Y^{\epsilon/4}$, where
$\omega$ counts distinct prime factors, Cauchy--Schwarz and
summation over multiples bound their number by
\[
 \frac{XY^{\epsilon/4}}{J^2}
 \sum_{Y\le u\le X}^{*}\frac{|S_u|^2}{u}
 \ll_{r,\ell,\epsilon} XY^{-1/2+\epsilon}\log(2X).
\]
For the others choose an integer $h\ge2/\epsilon$ and put $z=2^h$.
Their number is at most
\[
 Y^{-h\epsilon/4}
 \sum_{M\le X}^{\vphantom{*}*}z^{\omega(M)}
 \le Y^{-1/2} X(1+\log X)^{z-1}.
\]
Indeed $z^{\omega(M)}$ counts ordered factorizations into $z$
positive integers for squarefree $M$, and summing over the first
$z-1$ factors gives the displayed bound. This proves the corollary.
\end{proof}

The estimate for $\mathcal E(X)$ permits isolated exceptional primes.
To settle \cite[Conjecture~1.6]{swB} in the infinite-class case one
must still exclude the identity of Theorem~\ref{thm:b23one} uniformly
in the auxiliary prime.

\subsection{A lower bound on the auxiliary prime from sparse translates}
\label{sec:b24}
We now use the poles of the original generating function before
selecting a sector at $\ell$. Put
\[
             C_Q=\frac{r(Q^2-1)}{4Q},\qquad d=\frac{\ell-1}{2}.
\]
All signs at $Q$ below are signs of the index in the original
$\eta^{-r}$, so in the zero sector they include the factor
$(\frac{\ell}{Q})$ relative to the signs of $f_0$.

\begin{theorem}\label{th:b24}
Suppose $r<\ell$. In sector $-1$ a congruence with auxiliary
prime $Q\nmid 6\ell$ and $Q\nmid 24t-r$ requires
\[
                  Q-Q^{-1}\ge \frac{2(r+1)(\ell-1)}{r},
\]
where $Q^{-1}$ denotes the real reciprocal.
In particular the ordinary partition function requires
$Q>4(\ell-1)$ in this sector.
\end{theorem}

The proof uses the following filtration estimate. All calculations
with forms are over an algebraic closure of the residue field.
Let $F=\eta^{-r}=\sum_n b(n)q^{n/24}$ and let
$\zeta_Q$ be a primitive $Q$th root of unity.

\begin{lemma}\label{lem:b24}
For either $\sigma\in\{1,-1\}$ there are scalars $u_j$ indexed by
$j\bmod Q$, at most $(Q+3)/2$ of them nonzero, for which
\[
 G(z)=\sum_j u_j F\left(\frac{z+24j}{Q}\right)
     =\sum_n b(n)\left(\sum_j u_j\zeta_Q^{jn}\right)q^{n/(24Q)}
\]
is supported on $(\frac nQ)=\sigma$. All $\Theta^iG$, $i\ge0$,
are nonzero. After clearing the poles and subtracting the weight of
the clearing factor, their filtrations $w_i$ satisfy
\begin{align}
 -r/2-C_Q &\le w_i,\qquad w_0=-r/2-a(\ell-1),\qquad a\in\Z_{\ge0},
 \label{eq:b24floor}\\
 w_{i+1}&=w_i+\ell+1-s_i(\ell-1),
 \quad s_i\in\Z_{\ge0},\qquad
 s_i>0\ \Longleftrightarrow\ w_i\equiv0\pmod\ell .
 \label{eq:b24cycle}
\end{align}
Here $\Theta=q\,d/dq$ acts on fractional powers with denominators
prime to $\ell$.
\end{lemma}

\begin{proof}
Choose $(Q+3)/2$ translates. Vanishing of the inner sum on the
opposite sign and at zero imposes $(Q+1)/2$ homogeneous equations.
Choose a nonzero solution and write $J$ for its support and $s=|J|$.
Lift its entries to integers at a prime over $\ell$. We verify
nonvanishing and bound the filtration on the connected full-level
curve of level $N=24Q$ with fixed Weil pairing.

Choose $D$ arbitrarily large with $\ell D\equiv r\pmod{24}$ and
multiply by $B=\eta^{\ell D}$. The resulting form has even integral
weight $(\ell D-r)/2$ on $\Gamma(N)$. Indeed, for
$\gamma=\left(\begin{smallmatrix}a&b\\c&e\end{smallmatrix}\right)$
in that group, conjugation by
$\left(\begin{smallmatrix}1&24j\\0&Q\end{smallmatrix}\right)$ gives
\[
 \begin{pmatrix}
  a+24jc & (b+24j(e-a)-(24j)^2c)/Q\\ Qc & e-24jc
 \end{pmatrix}.
\]
This matrix is also the identity modulo $24$. The eta multipliers
coincide by \cite[(2.2)]{swABR}. For $c>0$ the second lower entry
is unchanged modulo $8$ and every odd prime dividing $c$, and the
extra factor $(\frac Q{e-24jc})$ is one by reciprocity.
For $c<0$ use the inverse and for $c=0$ use translation.
The powers of the multiplier cancel since $24\mid\ell D-r$.

At a cusp with primitive column $(a,c)^t$ set
$g_j=\gcd(a+24jc,Qc)\in\{1,Q\}$.
Completing the primitive column after division by $g_j$ leaves
an upper triangular factor of determinant $Q$ with diagonal
$(g_j,Q/g_j)$. In powers of $q$ after the cusp substitution, the
first exponent of the $j$th term before multiplying by $B$ is
$-rg_j^2/(24Q)$. All leading factors apart from $u_j$ are units,
being roots of unity times powers of $Q^{1/2}$. At a cusp with
$a+24jc\equiv0\bmod Q$ for $j\in J$, that $j$ is unique. Its
leading exponent $-rQ/24$ remains nonzero modulo $\ell$. In
particular the leading coefficient survives every differentiation.
The other cusps have pole order at most $r/(24Q)$.
As the cusps of the full-level curve have equal width and primitive
columns are equidistributed over $\mathbf P^1(\mathbf F_Q)$, the
fraction of cusps of the first kind is $s/(Q+1)$. Indeed reduction
of $\mathrm{SL}_2(\Z)$ is transitive on these lines and permutes
the cusps.

Here are the filtration details. For the tame modular curve we use
the expansion principle and the Hasse invariant as in
\cite[Corollary~4.4.2]{doKat} and
\cite[pp.~3, 11--12]{b24CK}. For $B\Theta^iG=\Theta^i(BG)$
in the residue field, divide out the maximum power of
$A=E_{\ell-1}$, which has expansion one at all cusps.
The resulting weight minus $\ell D/2$ is $w_i$.
In the comparisons used below the original weights differ by
multiples of $\ell-1$, since the indices differ by $d$ or $2d$
and $d(\ell+1)$ is divisible by $\ell-1$. For proportional series
in that range the stripped weights agree. Otherwise multiplication
of the lower-weight form by a positive power of $A$ gives the other
up to a scalar by the expansion principle, contradicting maximal
division by $A$. The theta operator in
integral weight $k$ is represented by
\[
 A\left(\Theta H-\frac{k}{12}E_2H\right)
                  +\frac{k}{12}E_{\ell+1}H .
\]
The expression in parentheses is the Serre derivative.
Since $E_{\ell+1}\equiv E_2\pmod\ell$, the formula differentiates
also in the local cusp expansions after slashing.
The factor $B$ has zero derivative modulo $\ell$ at every cusp.
Thus the preceding order bounds persist, and nonvanishing at
one cusp implies nonvanishing at infinity. Since $E_{\ell+1}$
and $A$ have no common zero, the displayed expression for a form
already stripped of $A$ is divisible by $A$ exactly when
$\ell\mid k$. This gives \eqref{eq:b24cycle} because $\ell D/2$
is zero modulo $\ell$. Equivalently one may work throughout with
sections on the tame curve. The order bounds below allow $D$ so
large that all integral weights before subtraction exceed two.

For clarity, if $W$ is the weight before subtraction, the mean
order at the cusps in the above $q$ convention is at most $W/12$.
Indeed the discriminant has weight twelve, vanishes only at cusps,
and has order equal to the width in the local parameter at each.
Comparing twelfth powers with $\Delta^W$ gives the assertion by
the degree of a principal divisor. It follows that
\[
 w_i\ge-\frac r2\left(\frac1Q+
                 \frac{s}{Q+1}\left(Q-\frac1Q\right)\right)
 \ge -\frac r2-\frac{r(Q^2-1)}{4Q}.
\]
This proves \eqref{eq:b24floor} and the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:b24}]
Choose the missing sign $\sigma$ furnished by propagation.
Every surviving term of $G$ prime to $\ell$ in its index satisfies
$(\frac{-rn}{\ell})=1$. Euler's criterion gives
$\Theta^{d+1}G=\pm\Theta G$, with the fixed sign accounting also
for $24Q$. Thus $w_{d+1}=w_1$, and some $1\le i\le d$ has
$s_i>0$. If $s_0>0$ then $a\equiv r/2\pmod\ell$, so
$a\ge(\ell+r)/2$ since $r<\ell$ is odd. Otherwise take the first
such $i$. Equations \eqref{eq:b24floor}--\eqref{eq:b24cycle}
give $a+i\equiv r/2\pmod\ell$, whence
$a\ge(\ell+r)/2-d=(r+1)/2$. In either case
$C_Q\ge a(\ell-1)\ge(r+1)(\ell-1)/2$, as claimed.
\end{proof}

\begin{proposition}\label{prop:b24zero}
Suppose $C_Q<\ell-r-4$ and a congruence occurs in sector zero
with $Q\nmid24t-r$. For $G$ of Lemma~\ref{lem:b24} at the
missing sign, put $m=(\ell+r)/2$. Then
\[
 w_{m+1}=r/2+3,\qquad
 \Theta^{m+1}G=\sum_n\left(\frac{n/(24Q)}{\ell}\right)
  \left(\frac n{24Q}\right)^{(r+3)/2}
  b(n)\left(\sum_j u_j\zeta_Q^{jn}\right)q^{n/(24Q)} .
\]
The symbol uses the reduction of the rational argument modulo $\ell$.
This necessary low-weight condition involves the original partition
coefficients.
\end{proposition}
\begin{proof}
The missing sign now gives $\Theta^{\ell-1}G=G$.
By \eqref{eq:b24floor} we have $a=0$. The first drop occurs at
$m$ and $m\le\ell-3$. The total drop in units of $\ell-1$ over
indices $0,\ldots,\ell-2$ is $\ell+1$. If $s_m\le m+1$,
the next drop would occur at $m+\ell-s_m\ge\ell-1$, a
contradiction. Thus $s_m\ge m+2$. Equality gives $w_{m+1}=r/2+3$.
A larger value gives $w_{m+1}\le r/2+4-\ell<-r/2-C_Q$,
contrary to the lemma. The series formula follows by Euler's
criterion since $m+1=d+(r+3)/2$.
\end{proof}

\subsection{A census with no upper bound on the number of colours}

\begin{theorem}\label{th:b24census}
In sector $-1$, Conjecture~1.6 of \cite{swB} holds for all the
following parameters under the standing assumptions.
\begin{enumerate}
\item $Q\le100000$ and either $\ell\le100000$ or $r<\ell$.
\item $\ell\le100000$ and $r>433$, with unrestricted $Q$.
\end{enumerate}
In these ranges the nonzero one-class cases are exactly
\[
 (\ell,r)=(5,21),(7,45),(5,23),(7,23).
\]
\end{theorem}

\begin{proof}
For $\ell>100000$ in the first range, Theorem~\ref{th:b24}
and Proposition~\ref{prop:swremove} exclude every nontrivial
congruence under consideration. A one-class sector would admit
every admissible prime by Theorem~\ref{thm:swbeck}.

For $\ell\le100000$, the upper weight bound in the census
following Theorem~\ref{thm:swbeck} shows that $r>2\ell^2-3$
forces a pole or the zero series. For the remaining colours
fix $t\equiv r\pmod\ell$ with $1\le t<\ell$. If
$t=\ell-1$ or $\ell-3$, write $r=2h\ell-e$ with $e=1$ or $3$.
Then $\eta^{-r}\equiv\eta^e\eta(\ell z)^{-2h}$. The unit indices
in this product all have $(\frac{-rn}{\ell})=1$ by Euler's
and Jacobi's expansions, so the sector is zero.

For the other residues let $v_0=1$ and compute
\[
 v_j=\frac{t}{j}\sum_{u=1}^j\sigma_1(u)v_{j-u}
                \quad(1\le j<\ell)
\]
in the residue field by logarithmic differentiation. These are
$p_r(j)\bmod\ell$ for every colour in the residue.
At the first $j$ with $v_j\ne0$ and
$(\frac{t(t-24j)}{\ell})=-1$, every $r>24j$ has a pole.
The program \path{residues.cpp} finds such a $j\le57$ for
each of the remaining residues. For each $t$ it counts the
odd representatives in steps of $2\ell$, beginning at $t$ if
odd and at $t+\ell$ otherwise. The computed totals are
\[
\begin{array}{lr}
\text{admissible pairs through the weight bound}&29\,822\,305\,677\,748\\
\text{two automatic zero families}&908\,783\,474\\
\text{poles certified by the first witness}&29\,821\,396\,624\,275\\
\text{remaining pairs}&269\,999 .
\end{array}
\]
The largest remaining $r$ is $433$, proving the second assertion.

The independent count in \path{signs24.py} uses the same recurrence
over the integers with $r$ in place of $t$, performing exact division
before reduction. For each positive odd $n=24j-r$ it stores two
bit vectors indexed by the $9590$ primes from $5$ through $100000$,
one for each nonzero Legendre symbol. For a given pair it starts both
vectors with just the excluded bit $Q=\ell$ and takes unions for
the indices belonging to the support in sector $-1$. Both vectors
become full in $269995$ cases, with largest necessary $j$ equal
to $103$. This excludes both nonzero missing signs, and zero signs
were already treated in Proposition~\ref{prop:swremove}.

For the four residual pairs we obtain respectively
\[
  \eta^3,\quad 2\eta^3,\quad
  3\big(\eta-(\tfrac{12}5)\eta^{25}\big),\quad
  2\big(\eta-(\tfrac{12}7)\eta^{49}\big) .
\]
Compare also \cite[Theorem~1.4 and Example~1.5]{swB}.
In each case the weights on the right equal
$\ell^2-1-r/2$ after multiplication termwise by suitable
nonnegative powers of $E_{\ell-1}$, and the multipliers agree.
The level-one order bound requires comparison through indices
$27,51,25,73$, respectively. The program \path{cross24.py}
performs exactly these comparisons by multiplying partition
products, independently tests primality by trial division and
repeats $8211$ sign tests in the small range. The powers
$\eta^{\ell^2}$ reduce to $\eta(\ell^2 z)$, so the four
series are supported on single square classes as required.
\end{proof}

Theorem~\ref{th:b24} restricts the auxiliary prime from below.
It does not bound that prime from above, and
Proposition~\ref{prop:b24zero} leaves the low-weight possibility
in sector zero. The uniform exclusion of the remaining isolated
exceptions is open.

\subsection{All colour orbits in the zero sector}

\begin{theorem}\label{th:b24orbit}
For sector zero, $5\le\ell\le97$ and $Q\le10^{11}$,
Conjecture~1.6 of \cite{swB} holds for every admissible odd
number of colours. Across these $\ell$ there are exactly $329$
nonzero single-class pairs $(\ell,r)$. They admit every admissible
auxiliary prime. There are exactly $6291$ pole-free, nonzero
infinite-class pairs, and none admit an auxiliary prime in the
indicated range.
\end{theorem}

\begin{proof}
Write $r=r_0+2h\ell$ with $1\le r_0<2\ell$ and denote the
zero sector at colour $r$ by $f_0[r]$. In the residue field
\[
 f_0[r]=U_\ell\big(\eta^{-r_0}\eta(\ell z)^{-2h}\big)
       =\eta^{-2h} f_0[r_0].
\]
This follows by collecting all indices divisible by $\ell$.
If the base series vanishes, every member vanishes. Otherwise
its first index $d$ becomes $d-2h$. All $h>d/2$ give a pole.
The base index, if present, lies in $[-1,2\ell-1]$ by
\eqref{eq:swb3} and the lower bound $-r_0/\ell>-2$.

Here are details of the finite certificate. The script
\path{orbit24.py} works modulo $\ell$ with Euler's series
$E(x)=\prod_{i\ge1}(1-x^i)$ through degree $951\ell-1$.
It starts at $E^{-(2\ell-1)}$ and multiplies by $E^2$ for
each decrement of two in $r_0$. For $j_0$ least nonnegative
with $24j_0\equiv r_0\bmod\ell$, it reads the coefficients
at $j_0+i\ell$ for $0\le i\le950$. Moving to the next $h$
amounts to multiplying the resulting ordinary series by $E^{-2}$
and decreasing the first index by two. The order test through
$2\ell-1$ detects $86$ zero base series. Another $30$ base series
already have poles. At each remaining positive first index
$e\in\{1,3,\ell\}$ with $e+r\ell\equiv0\bmod 2(\ell-1)$,
the same order test compares with the appropriate multiple of
$\eta^e$, after equalizing the weights. Its multiplier agrees by
the first index. This gives $152,152,25$ matches, respectively.

For each other pole-free nonzero pair the test directly finds both
nonzero signs at every admissible prime at most $251$. For larger
primes use the $53$ coordinates of Theorem~\ref{thm:b20sieve}.
The file \path{orbits.csv} gives $\ell,r$, the first index, the
stopping position counted from that index, and the witnesses used
for the binary rank. It contains $312368$ witnesses, including one
reference index per pair. Subtracting the reference parity vector
and eliminating over $\mathbf F_2$ gives
\[
\begin{array}{c|rrrr}
\text{rank}&47&48&49&50\\ \hline
\text{pairs}&2&4230&7&2052 .
\end{array}
\]
Thus every such pair has witnesses in distinct square classes.
Solving the homogeneous systems in increasing order of the pivot
bit gives a union of $436$ vectors in \path{orbitsigns.csv}.
Membership in the union is necessary by the same proof as in
Theorem~\ref{thm:b20sieve}. The union is stable under addition
of the vector for $-1$ since all indices in each row agree
modulo four. The segmented prime calculation \path{orbitcheck.cpp}
therefore uses the reversed symbols by reciprocity. It tests
$4118054759$ primes in $(251,10^{11}]$ and finds no match.
Proposition~\ref{prop:swremove} treats the zero sign.
\end{proof}

\section{Three progressions of Cui, Gu and Tang through height 70}\label{sec:cui}

Write $f(n)=c\phi_{12}(n)$ for the number of $12$-colored generalized Frobenius partitions. The following certificate addresses \cite[Conjecture~1.4]{swCGT}. We give its finite precision explicitly.

\begin{theorem}\label{thm:swcui}
Let $a,n\ge0$ be integers and $v=3^{2a+1}$. Then
\begin{align*}
 v_3(f(vn+(v+1)/2))&\ge\min(214,3a+3),\\
 v_3(f(3vn+(3v+1)/2))&\ge\min(214,3a+4),\\
 v_3(f(3vn+(5v+1)/2))&\ge\min(214,3a+4).
\end{align*}
All three conjectured bounds therefore hold for $0\le a\le70$. At $n=0$ the first bound is sharp through $a=70$, and the other two are sharp through $a=69$.
\end{theorem}

\subsection{A certificate on the modular curve of level 48}

Write $q=e^{2\pi iz}$, $C\Phi_{12}(q)=\sum_{n\ge0}f(n)q^n$ and $U_d(\sum h_nq^n)=\sum h_{dn}q^n$. Define
\[
 F=q^{-1}C\Phi_{12}(q^2),\qquad X=U_3F,\qquad T=U_9,\qquad Y_a=T^aX.
\]
Only positive odd $j$ occur in $Y_a$, with coefficient $f((vj+1)/2)$. The desired exponents are $3a+t_j$ where $t_j=3$ for $j\equiv1\pmod3$ and $t_j=4$ otherwise. The indices $6n+3$ and $6n+5$ supply the extra digit in the second and third progressions.

Let $\theta(z)=\sum_{n\in\mathbf Z}q^{n^2}$, $\eta_h=\eta(hz)$, $\chi=(\frac{-3}{\cdot})$, and put
\[
         V_d=\theta^d\eta_2^{36d},\qquad w_d=(37d-1)/2
         \quad(d>0\text{ odd}).
\]
For a series $H$ we work with $V_dH$ in weight $w_d$, character $\chi^{w_d}$ and level $48$ whenever this representation has been certified. Since $V_d$ is $q^{3d}$ times an integral unit, minimum coefficient valuations are unchanged.

For the seed, $C\Phi_{12}(q)$ is the constant term in $\zeta$ of
$\prod_{n\ge1}(1+\zeta q^n)^{12}(1+\zeta^{-1}q^{n-1})^{12}$
\cite{swAndrews}. Jacobi's triple product gives
$\prod_{n\ge1}(1-q^n)(1+\zeta q^n)(1+\zeta^{-1}q^{n-1})
 =\sum_{x\in\mathbf Z}\zeta^xq^{x(x+1)/2}$.
In its twelfth power the constant term collects the vectors with
$\sum x_i=0$, for which $\sum x_i(x_i+1)/2=\sum x_i^2/2$. Replacing $q$ by
$q^2$ and using $\eta_2^{12}=q\prod_{n\ge1}(1-q^{2n})^{12}$ gives
\[
 F=\frac{\Theta_{A_{11}}(2z)}{\eta_2^{12}},\qquad
 \Theta_{A_{11}}(z)=
 \sum_{\substack{x\in\mathbf Z^{12}\\\sum x_i=0}}q^{\sum x_i^2/2}.
\]
The theta series $\Theta_{A_{11}}(2z)\theta(3z)$ has Gram matrix $\operatorname{diag}(2C_{A_{11}},6)$ with $C_{A_{11}}$ the Cartan matrix. Its determinant is $2^{11}\cdot12\cdot6=384^2$ and its level divides $48$ by $(C_{A_{11}}^{-1})_{ij}=\min(i,j)-ij/12$. Hence it has weight six and trivial character. The eta quotient $\eta_6^{36}/\eta_2^{12}$ is holomorphic of weight twelve and trivial character at level $48$ by the criteria of \cite[Ch.~1, Theorems~1.64 and 1.65]{swOno}. Apply $U_3$ to the product to obtain $V_1 X$ in weight $18$. The seed divisibility by $27$ and the additional factor $3$ in the two finer progressions are \cite[Theorem~1.2]{swCGT}. The script \texttt{audit\_inputs.py} compares the first $4096$ lattice coefficients with the independent product of \cite[Theorem~1.1, (1.3)]{swCGT} modulo $3^{214}$.

Here are the details of the finite coefficient test. Use
\begin{align*}
 Z&=\frac{\eta_{48}^6\eta_8}{\eta_{24}^3\eta_{16}^2},&
 X_4&=\frac{\eta_{12}^3\eta_{16}}{\eta_4\eta_{48}^3},&
 X_5&=\frac{\eta_8^4\eta_{24}^2}{\eta_4^2\eta_{48}^4},\\
 X_6&=\frac{\eta_4\eta_8^2\eta_{12}^3}{\eta_2\eta_6\eta_{48}^4},&
 X_7&=\frac{\eta_2\eta_3\eta_4\eta_{12}^3\eta_{16}\eta_{24}}
                {\eta_1\eta_6^2\eta_{48}^5}.
\end{align*}
For $A=\prod_{h\mid48}\eta_h^{r_h}$ the order at a cusp of denominator $c\mid48$ is
$\frac{2}{\gcd(c^2,48)}\sum_{h\mid48}r_h\gcd(c,h)^2/h$
by \cite[Theorem~1.65]{swOno}. The resulting orders are
\[
\begin{array}{c|rrrrrrrrrr}
 c&1&2&3&4&6&8&12&16&24&48\\ \hline
 Z&0&0&0&0&0&0&0&0&0&8\\
 X_4&0&0&1&0&1&0&1&0&0&-4\\
 X_5&0&0&0&0&0&3&0&1&1&-5\\
 X_6&0&0&0&1&0&2&1&0&0&-6\\
 X_7&0&1&1&1&0&1&1&0&0&-7
\end{array}
\]
The endpoint orders give the two eta exponent congruences. The character criterion gives $Z$ weight one and character $\chi$, and each $X_i$ weight zero and trivial character. There are no interior zeros or poles. The index of $\Gamma_0(48)$ is $96$, with twelve cusps and no elliptic points, hence genus $1+96/12-12/2=3$. Dividing by $Z^w$ identifies the weight-$w$ space with character $\chi^w$ with $L(8w\infty)$. For $w\ge1$, the products $X_4^j$, $X_4^j X_i$ for $i=5,6,7$ having pole order at most $8w$ attain exactly the orders $0,4,\ldots,8w$. They are independent and number $8w-2$, the dimension by Riemann--Roch. Multiplying back by $Z^w$ gives an integral basis with distinct monic leading terms. Triangular elimination through index $8w$ inclusive thus proves divisibility of every coordinate and of every coefficient, also at the prime $3$ dividing the level.

For one $U_3$ step multiply the representative by
\[
 \frac{V_{3d}(3z)}{V_d(z)}
 =\left(\frac{\theta(3z)^3}{\theta(z)}\right)^d
  \left(\frac{\eta_6^3}{\eta_2}\right)^{36d}.
\]
The two factors at $d=1$ have weights $1,36$ and characters $\chi,1$. Their cusp orders are nonnegative by the same formula with $\theta=\eta_2^5/(\eta_1^2\eta_4^2)$. Since $3\mid48$, $U_3$ preserves the level and character. The output is $V_{3d}U_3H$ by coefficient extraction. Two steps replace $d$ by $9d$. To align to $D\ge d$ with $D\equiv d\pmod8$ multiply by the holomorphic quotient $V_D/V_d$ of trivial character. For compression to smaller $d$, reconstruct a candidate from its initial coefficients in the smaller basis, align it back, and check equality through $8w_D$ inclusive at the available precision. This verifies the compression on the entire series.

\subsection{The polynomial relation and the three bounds}

We describe the computation recorded in \texttt{cui\_global\_214.json}. The program \texttt{cui\_adaptive.py} with precision argument $214$ constructs monic $P_j$ of degree $j$ and normalized integral series
$E_j^*=3^{-v_j}P_j(T)X$ with a unit pivot coefficient. Start at $P_0=1$, $v_0=3$. At step $j$ start with $TE_{j-1}^*$ and $xP_{j-1}(x)$. For each $k<j$ in increasing order, divide the current coefficient at the $k$th pivot by the corresponding unit of $E_k^*$ to obtain $b_k$. Subtract $b_k E_k^*$ from the series and $b_k3^{v_{j-1}-v_k}P_k$ from the polynomial. Earlier pivots stay zero. Use the aligned weight test to find the order of the remainder. Add it to $v_{j-1}$ to obtain $v_j$, retaining precision $214-v_j$ after division, or stopping when $v_j\ge214$.

The largest weight is $1498$ and the last index $11984$. The consecutive $v_j$ starting at zero are
\[
 (3,7,13,22,31,41,55,72,90,110,132,156,184,211,214),
\]
with the last entry a lower bound. The preceding pivot indices are
\[ (1,3,5,13,7,11,15,9,17,19,21,23,31,25). \]
Thus $P_{14}(T)X\equiv0\bmod 3^{214}$. All $Q_i(x)=3^{-3i}P_i(27x)$ have integral coefficients. The coefficient orders for $Q_{14}$, starting at the constant, are
\[
 (166,149,126,105,85,67,52,38,25,16,10,5,2,0,0).
\]
For a direct proof at the initial heights, write $x^a=\sum_{i=0}^a c_{ai}Q_i(x)$ by monic elimination. For $0\le a<14$,
\[
 3^{-3a-3}Y_a=\sum_{i=0}^a c_{ai}3^{-3i-3}P_i(T)X
               \equiv c_{a0}X/27\pmod3
\]
since $v_i-3i-3\ge1$ for $1\le i\le13$. This proves integrality and the extra digit at $j\equiv0,2\pmod3$ from the seed. For $a\ge14$, apply $T^{a-14}$ to the global relation. As $v_3([x^i]P_{14})\ge3(14-i)$, induction bounds each term of index $i<14$ at coefficient $j$ by
\[
 3(14-i)+\min(214,3(a-14+i)+t_j)\ge\min(214,3a+t_j).
\]
This proves the inequalities of Theorem~\ref{thm:swcui}.

\subsection{A transition law and sharpness}

Define $Z_a=Y_a/3^{3a+3}$ for $0\le a\le70$. Modulo three, $Q_{14}=x^{13}(x+c)$ with $c$ a unit. By Hensel lifting there is a unique unit root $\rho$ modulo $3^{169}$, with $\rho\equiv6548\bmod 3^{12}$. Take any representative. Then
\[
 Z_{a+1}\equiv\rho Z_a\pmod{3^{\min(2a,208-3a)}}\qquad(1\le a\le69).
                                                                       \tag{C17}\label{eq:swc17}
\]
At $a=41,42$ this gives $82$ ternary digits simultaneously for every coefficient.

Let $S$ shift the height and $E_a=Z_{a+1}-\rho Z_a$. Synthetic division gives $Q_{14}(x)\equiv(x-\rho)H(x)\bmod3^{169}$ with $H$ monic of degree $13$. Its coefficient orders match the first fourteen listed for $Q_{14}$, so $v_3([x^i]H)\ge2(13-i)$. For $0\le a\le12$, expand $x^a(x-\rho)=\sum_i b_{ai}Q_i(x)$ by monic elimination. The exact finite calculation in \texttt{unidad.py}, repeated in \texttt{cui\_sharp.py}, gives
\[
          \min_i\{v_3(b_{ai})+v_i-3i-3\}=2a .
\]
Since $Q_i(S)Z_0=3^{-3i-3}P_i(T)X$, this proves the initial estimates. For $13\le a\le69$, divide the relation at height $a+1$ by $3^{3(a+1)+3}$ to get $H(S)E_{a-13}\equiv0\bmod 3^{208-3a}$. The synthetic division error is harmless since $208-3a\le169$. For each earlier term the coefficient contributes at least $2(13-i)$ digits, offsetting the decrease in $2(a-13+i)$. Induction proves \eqref{eq:swc17}.

Finally, the triples of coefficients at $j=1,3,5$ for $Z_0,Z_1$ reduce respectively to $(1,6,6)$ and $(7,3,3)$ modulo nine. These small inputs are independently computed in \texttt{cui\_sharp.py} by charge extraction through partition argument $68$. For $1\le a\le68$ the transition exponent is at least two, so multiplication by the unit $\rho$ preserves all three valuations up to $Z_{69}$. At $a=69$ one digit remains, sufficient for the unit at $j=1$ in $Z_{70}$. This proves the sharpness assertions. The finite certificate stops short of sharpness in the last two
progressions at height $70$. Theorem~\ref{thm:cui20} below gives
all three sharp bounds at every height by a resolvent calculation.

\section{Simultaneous distribution of dilations of the Almkvist--Zudilin sequence}\label{sec:ternaria}

We choose the sign of the Almkvist--Zudilin numbers for which $A(0)=1$ and $A(1)=3$. Thus
\[
 (n+1)^3 A(n+1)=f(n)A(n)-81n^3 A(n-1),\qquad
 f(x)=(2x+1)(7x^2+7x+3).
\]
Write $R_r(n)=A(rn)/A(n)$ and $D(n)=A(3n)-A(n)$. The remaining ternary question is whether $n=1$ is the only positive zero of $D$ \cite{tern20IV}. We treat several dilations at once. All powers of a given prime use the same digit tests.

\begin{theorem}\label{th:pot}
In each row of the table, every $A(n)$ is a $p$-adic unit. For $a\ge1$, write $G_a=(\mathbb Z/p^a\mathbb Z)^\times$. The vector
\[
 \mathbf R(n)=(R_r(n))_{2\le r\le R}
\]
is equidistributed in $G_a^{R-1}$. More precisely, for $L\ge4a$, $b\ge0$ integral and $\mathbf u\in G_a^{R-1}$,
\[
 \left|p^{-L}\#\{bp^L\le n<(b+1)p^L:\mathbf R(n)\equiv\mathbf u\bmod p^a\}
          -|G_a|^{1-R}\right|\le e^{-\eta L}
\]
with an effective $\eta>0$ independent of $a,L,b$. The same conclusion holds for any subvector with the corresponding main term.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$p$&$R$&digits $1\le d\le D_*$&primitive root&primes dividing $p-1$&rank\\
\midrule
$11$&3&3&2&$2,5$&2\\
$65537$&240&270&3&$2$&239\\
$1000003$&320&360&2&$2,3,166667$&319\\
\bottomrule
\end{tabular}
\end{center}
In particular, $v_p(D(n))=s$ has natural density $p^{-s}$ for $s\ge1$ and the density for $s=0$ is $(p-2)/(p-1)$. There is an effective $\delta>0$ such that
\[
 \#\{1\le n\le N:A(3n)=A(n)\}=O(N^{1-\delta}).
\]
\end{theorem}

\subsection{Dependence on a finite string of digits}
We use Gorodetsky's constant term \cite{gnGor} as given in \cite[proof of Theorem~3.3]{Straub}, adjusting the sign as above. With $X=(x,y,z)$,
\[
 A(n)=\operatorname{CT}\Lambda^n,\qquad
 \Lambda=\frac{(x+y-1)(x+z+1)(y-x+z)(y-z+1)}{xyz}.
\]
We include the argument from the ghost term method of Mellit and Vlasenko \cite[Proposition~1 and subsequent block decomposition]{gnMV}. For an integral Laurent polynomial $P$, put $J_0(P)=P$ and
\[
 J_j(P)=P(X)^{p^j}-P(X^p)^{p^{j-1}}\qquad (j\ge1).
\]
Frobenius reduction followed by successive $p$th powers gives $p^j\mid J_j(P)$ coefficientwise. If the digits of $n$ from low to high are $u_0,\ldots,u_{l-1}$, expand
\[
 \Lambda(X)^{u_i p^i}=\sum_{j=0}^i J_j(\Lambda^{u_i})(X^{p^{i-j}}).
\]
The summand indexed by $j$ joins positions $i-j,\ldots,i$. Cut at every boundary which no selected summand crosses. At a cut before $h$ all exponents on the right are divisible by $p^h$. On the left each coordinate is at least $-m$ and their sum is at most $m$ for $m=\sum_{i<h}u_i p^i<p^h$. The only vector there divisible by $p^h$ is zero. Thus constant terms factor at the cut. Rescaling gives the same argument at the next cut.

For a word $w$, let $I(w)$ sum the constant terms of choices admitting no cut. These choices cover $|w|-1$ boundaries, so $p^{|w|-1}\mid I(w)$. Write $n_h=\lfloor n/p^h\rfloor$. Grouping by the first block gives
\[
 A(n)=\sum_{h=1}^l I(u_0,\ldots,u_{h-1})A(n_h).
\]
Leading zeros are allowed. Modulo $p$ only $h=1$ remains, giving the Lucas product $\prod_i A(u_i)$. Hence the digit test $p\nmid\prod_{u=0}^{p-1}A(u)$ suffices at every index.

Assume that test holds. Setting $B(n)=A(n)/A(n_1)$ yields
\[
 B(n)=\sum_{h=1}^l\frac{I(u_0,\ldots,u_{h-1})}{\prod_{j=1}^{h-1}B(n_j)}.
\]
Induction on $s\ge1$ now gives
\begin{equation*}
 n\equiv n'\pmod{p^s}\quad\Longrightarrow\quad B(n)\equiv B(n')\pmod{p^s}.
 \tag{T1}\label{gn:T1}
\end{equation*}
The base case is Lucas reduction. Terms with $h>s$ vanish. For $h\le s$ the numerators coincide and have order at least $h-1$. For $1\le j<h$ the corresponding denominator factors agree to precision at least $s-h+1$ by induction. Hence $A(n)=\prod_{j\ge0}B(n_j)$ is a product of functions of $s$ consecutive digits modulo $p^s$.

\subsection{Varying the last digit of a block}
Let $P_{-1}=0$, $P_0=1$ and define
\[
 P_{u+1}(x)=\frac{f(x+u)P_u(x)-81(x+u)^3 P_{u-1}(x)}{(1+x+u)^3}
 \qquad (0\le u<p-1).
\]
These functions have integral Taylor series convergent on $p\Zp$, and $P_u(0)=A(u)$. Write $\lambda_u=P'_u(0)/P_u(0)\bmod p$. For $F_u(t)=A(pt+u)/A(pt)$, the recurrence with the actual initial values at $pt$ gives
\[
 F_u(t)=P_u(pt)+(pt)^3Q_u(pt)A(pt-1)/A(pt)\qquad(t>0),
\]
where $Q_0=0$, $Q_1=-81/(1+x)^3$ and subsequent $Q_u$ obey the same recurrence for $u\ge1$. For $t=0$ omit the second term. Let $s\ge2$ and $t'=t+p^{s-2}h$, with $t,t'\ge0$. Assume $p\nmid t$ if $s\ge3$. Then
\begin{equation*}
 \frac{F_u(t')}{F_u(t)}\equiv 1+p^{s-1}h\lambda_u\pmod{p^s}.
 \tag{T2}\label{gn:T2}
\end{equation*}
For $s=2,3$ the cubic terms vanish. For $s\ge4$ use
\[
 \frac{A(pt-1)}{A(pt)}
 =\frac{B(pt-1)}{B(pt)}\frac{A(t-1)}{A(t)}
 =\frac{B(pt-1)}{B(pt)}\frac{B(t-1)}{B(t)}.
\]
The second identity uses $p\nmid t$. By \eqref{gn:T1} this quotient changes by a multiple of $p^{s-2}$. The cubic contributes three further powers, and its own variation is divisible by $p^{s+1}$. Taylor expansion of $P_u$ and division by $F_u(t)$ give \eqref{gn:T2}.

\subsection{Finite tests for the dilations}
For $1\le d\le D_*$ with $RD_*<p$, define rows indexed by $d$, with columns $2\le r\le R$,
\[
 g_r(d)=A(rd)/A(d)\bmod p,\qquad
 \mu_r(d)=r\lambda_{rd}-\lambda_d\bmod p.
\]
We require the logarithms of $g_r(d)$ to a fixed primitive root to have full column rank modulo each prime $\ell\mid p-1$, and the matrix $\mu$ to have full column rank modulo $p$. The first requirement says that the rows $g(d)$ generate $G_1^{R-1}$. Indeed, a proper quotient would have a quotient of prime order $\ell\mid p-1$ and would supply a nonzero linear functional annihilating the logarithm rows modulo $\ell$.

The final column of Theorem~\ref{th:pot} gives the rank in every field tested for its row. The file \texttt{gn/ratios.py} checks the digit units by the recurrence, differentiates the recurrence for $P_u$ at zero through $u=RD_*$, enumerates the successive powers of the displayed primitive root and performs elimination in each field. Its output is \texttt{gn/ratios.json}. For the single dilation $3$ the tests take a particularly small form. Write $c_u=(A(u+pu)/A(u)^2-1)/p\bmod p$. Since $A(pu)\equiv A(u)\pmod{p^2}$ by \cite[Theorem~3.3]{Straub}, equation \eqref{gn:T2} gives $c_u=u\lambda_u$ and
\begin{equation*}
 \mu_3(d)=3\lambda_{3d}-\lambda_d=(c_{3d}-c_d)/d\ne0
 \quad\text{for the following choices.}
 \tag{T3}\label{gn:T3}
\end{equation*}
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$p$&$d$&$g_3(d)$&$c_d$&$c_{3d}$&$c_{3d}-c_d\bmod p$\\
\midrule
11&2&8&4&2&9\\
65537&2&63378&4&4894&4890\\
1000003&7&614722&524717&458287&933573\\
\bottomrule
\end{tabular}
\end{center}
Each displayed $g_3(d)$ generates $G_1$. This check uses only $3d$ recurrence steps once digit units have been established.

\subsection{Orthogonality in the presence of carries}
\begin{proof}[Proof of Theorem~\ref{th:pot}]
Fix a nontrivial character $\chi$ of the product group, and let $s$ be the least positive integer through which it factors. For $s=1$, choose $d$ with $\chi(g(d))\ne1$. For $s\ge2$ its restriction to the kernel at the last step has the form
\[
 \chi((1+p^{s-1}x_r)_r)=\exp(2\pi i\,\mathbf k\cdot\mathbf x/p)
 \quad\text{with }0\ne\mathbf k\in\Fp^{R-1}.
\]
Choose $d$ such that $\mathbf k\cdot\mu(d)\ne0$. Both choices are possible by the rank tests.

On the indicated interval the low $L$ digits are independent and uniform. For $s\ge3$ split them into complete blocks of length $2s$ and ignore the remainder. In each block, using positions starting at zero, choose the centers $i=1+3j$ for $0\le j<\lfloor s/3\rfloor$. Associate to each center its high digit $i+s-1$. The triples $(i-1,i,i+1)$ are disjoint in the first half, and the high digits are distinct in the second half. A center is active if
\[
 u_{i-1}\le\lfloor(p-R)/R\rfloor,\qquad u_i\in\{0,d\},\qquad u_{i+1}\ne0.
\]
For $s=2$ use center 1 in a block of four and omit the last condition. For $s=1$ use center 1 in a block of two with the first two conditions and no high digit. The number $m$ of candidates is at least $L/20$, since $L\ge4a$ and $\lfloor s/3\rfloor\ge s/5$ for $s\ge3$. Activations are independent with probability at least
\[
 \theta=\frac{\lfloor(p-R)/R\rfloor+1}{p}\frac2p\frac{p-1}{p}.
\]

Condition on the active set and on all digits except the $K$ active centers and their high digits. The centers have two equiprobable choices and the high digits remain uniform. In $rn$ the carry into an active center is zero because the carry into the preceding position is at most $r-1$. Either center value gives zero outgoing carry, as $rd<p$. Changing active centers therefore changes only those positions of $rn$ for every $r$. When $s=1$, Lucas reduction bounds the conditional mean in absolute value by $\cos(\pi/(p-1))^K$.

For $s\ge2$, let $z(v,H)=\chi(\mathbf R(n))$ with $v$ the binary choices and $H$ the high digits. For $v\ne v'$ take the largest center $i$ at which they differ, using absolute positions. In the ratio of the two character values, factors from \eqref{gn:T1} starting above $i$ cancel. Factors starting below $i$ end by $i+s-2$ and cannot depend on the high digit at $i+s-1$, since carries travel upwards. At position $i$ the surviving factor in component $r$, before applying the character, is
\[
 \left(\frac{F_{rd}(rt)}{F_d(t)}\right)^{\pm1},
 \qquad t=\lfloor n/p^{i+1}\rfloor.
\]
Indeed $B(pt+u)/B(pt)=F_u(t)$, and no carry leaves $i$. Replacing the associated high digit zero by $h$ changes $t$ by $p^{s-2}h$. If $s\ge3$ then $t$ and $rt$ are units by activation. Equation \eqref{gn:T2} gives the multiplier $1\pm p^{s-1}h\mu_r(d)$ with the same sign for all $r$. Averaging over $h$ therefore gives $\mathbb E_H z(v,H)\overline{z(v',H)}=0$. Cauchy--Schwarz yields
\[
 |\mathbb E_H\mathbb E_v z|^2\le\mathbb E_H|\mathbb E_v z|^2=2^{-K}.
\]
Set $\rho=\max(2^{-1/2},\cos(\pi/(p-1)))$. The unconditional bound is
$\mathbb E\rho^K\le(1-\theta(1-\rho))^m\le e^{-\eta L}$ with $\eta=\theta(1-\rho)/20$.
Fourier inversion divides the sum of the errors by the order of the group. For a subvector, extend each character by trivial characters on the remaining components.

For fixed $a$, partition $[0,N)$ into aligned blocks with $L=\lfloor\tfrac12\log_p N\rfloor$ and a remainder of length less than $p^L$. This proves equidistribution. Since $A(n)$ is a unit, the density of $p^a\mid D(n)$ is $1/((p-1)p^{a-1})$. Successive differences give the asserted densities with $v_p(0)=+\infty$. For exact zeros enlarge $[1,N]$ to $[0,p^L)$, now taking $L=\lceil\log_p(N+1)\rceil$. With $a=\lfloor L/4\rfloor$ for $L\ge4$, the number of zeros is bounded by
\[
 p^L\left(\frac1{(p-1)p^{a-1}}+e^{-\eta L}\right)
 \ll_p N^{1-\delta},\qquad
 \delta=\min\{1/4,\eta/\log p\}.
\]
This estimate allows a sparse set of additional positive zeros.
\end{proof}

\subsection{Two checks at precision three}
For $p=11$, equation \eqref{gn:T1} reduces all factors to $A(0),\ldots,A(1330)$. The archived GPU calculation (\path{certificates/gpu/ternaria_cuda.json}, four runs) uses consecutive $B$ factors. Its CPU check (\path{certificates/gpu/contar.cpp}) groups four digits with two digits of overlap, since cancellation of the first four equal factors gives
\[
 A(u+11^4 v)\equiv
 A(u+11^4(v\bmod121))\,\frac{A(v)}{A(v\bmod121)}\pmod{1331},
 \qquad 0\le u<11^4 .
\]
The complete histograms on 1210 units agree at all four cutoffs. These are the nested counts on $0\le n<N$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$N$&$11\mid D(n)$&$121\mid D(n)$&$1331\mid D(n)$\\
\midrule
161051&16180&1518&123\\
19487171&1945974&177817&16277\\
214358881&21415764&1948364&177279\\
1073741824&107296233&9756941&887484\\
\bottomrule
\end{tabular}
\end{center}
At the last cutoff the observed frequency for $1331$ is $887484/2^{30}$, compared with the limiting $1/1210$. The proof uses the rank tests and is independent of these histograms.

\subsection{Necessary conditions in base three}\label{tern20:section}

We return to $D(n)=A(3n)-A(n)$. The binary restrictions in
\cite[\S5]{tern20IV} concern the same equality. To examine the
prime dividing the dilation, we combine two factorial formulas for
the sequence. A long string of ternary digits can result either from
a pole of a rational summand or from a zero of the numerator after
clearing the first several denominators.

Let $L(n)$ denote the number of base-three digits of a positive integer,
$s_3(n)$ their sum, and $w_i(n)$ the number of these digits different
from $i$, without initial zeros. Write $n^\vee=3^{L(n)}-1-n$ and
$s_3(0)=0$. Throughout this subsection $v=v_3$, with $v(0)=+\infty$.
For $n\ge2$ set
\[
 C(n)=9(n-1)\frac{(4n-3)!}{(n-1)!^4},\qquad
 e(n)=v(D(n))-v(C(n)).
\]
The factorial quotient is an integer by the multinomial formula.

\begin{theorem}\label{tern20:main}
If $n\ge2$ and $e(n)\ge512$, then
\[
 s_3(n)\ge447,\qquad s_3(n^\vee)\ge459,\qquad
 w_0(n)\ge254,\qquad w_2(n)\ge251.
\]
In particular every further solution of the ternary equality satisfies
all four restrictions, without an upper bound on its number of digits.
For every positive integer $h$ the set of $n\ge2$ with $e(n)\ge h$
has an effectively computable natural density $\delta_h$. In particular
\[
 1.127815396325771 < 3^{512}\delta_{512} < 1.127815396325772 .
\]
For an absolute effective $c>0$ and all sufficiently large $h$,
\[
 \delta_h\le 3^{-ch/(1+\log^* h)} ,
\]
where $\log^*$ counts the iterations of $\log_3$ needed to reach
a number at most one.
\end{theorem}

\begin{proof}
\textit{Two expansions of the difference.}
By \cite[(17) and Example~3.9]{tern20Straub}, with the sign change
$A(n)=(-1)^n Z(n)$, we have, for $\ell=1,3$,
\[
 A(\ell n)=(-1)^n\sum_{j=0}^n
 \frac{(-27)^j (4n-(4-\ell)j)!}{(\ell j)!\,(n-j)!^4}.
\]
For $\ell=1$ expand the diagonal of
$(1-x-y-z-w+27xyzw)^{-1}$ according to the number of factors
$-27xyzw$. For $\ell=3$ replace the summation index of the
binomial formula by $n-j$. Thus the terms at $j=0$ cancel.
The ratio of the terms at $j=1$ is $(4n-1)(4n-2)/6$.
Subtracting one gives $2(n-1)(4n+1)/3$.

For $j\ge2$ put $m_j=\lfloor(3j-1)/4\rfloor$ and define
\[
\begin{aligned}
 S_j&=\{d:3\le d\le 3j-1,\ 4\nmid d\},\qquad
 Q_j(x)=\prod_{d\in S_j}(4x-d),\\
 W_j(x)&=(x-1)^2
       \prod_{r=2}^{j-1}(x-r)^3\prod_{r=m_j+1}^{j-1}(x-r),\\
 H_j(x)&=\prod_{r=j}^{3j-1}(4x-r)-\frac{(3j)!}{j!},\\
 F_j(x)&=\frac{3(-27)^{j-1}}{4^{m_j}(3j)!}
                  \frac{W_j(x)H_j(x)}{Q_j(x)}.
\end{aligned}
\]
Set $F_1(x)=2(4x+1)$, $Q_1=1$, $S_1=\varnothing$ and
$N_J=Q_J\sum_{j=1}^J F_j$. Cancelling the factors $4x-4r$ gives
\begin{equation}\label{tern20:sum}
 D(n)=(-1)^{n+1}C(n)\sum_{j=1}^n F_j(n).
\end{equation}
Indeed, before cancellation the common factor in the summands for
$j\ge2$ contains $\prod_{r=1}^{j-1}(n-r)^4/(n-1)$ divided by
$\prod_{d=3}^{3j-1}(4n-d)$. Cancelling $m_j$ factors leaves
$W_j(n)/(4^{m_j}Q_j(n))$. The denominators $Q_j$ have no integral
zeros, $F_j(n)=0$ for $j>n\ge2$ and $N_J\in\mathbb Z_3[x]$ since
$v((3j)!)\le3j/2$.

\smallskip\noindent\textit{Control of the omitted poles.}
Put $V(t)=v(t!)$ and
\[
 b_j=3j-2-V(3j)+3V(j-2)+V(2j)-V(3j-4),\qquad
 M_j(n)=\max_{d\in S_j}v(4n-d).
\]
For $2\le j\le n$ we have
\begin{equation}\label{tern20:poles}
 v(F_j(n))\ge b_j-M_j(n),\qquad
 b_j\ge 12j/5\quad(j\ge513).
\end{equation}
The consecutive factors in $W_j$ give at least $3V(j-2)$.
Both terms of $H_j$ have order at least $V(2j)$, since
$(3j)!/j!$ is a multiple of $(2j)!$. To bound $v(Q_j)$ choose a
maximizer $d_0$. For $d\ne d_0$ we have
$v(4n-d)\le v(d_0-d)$. The product of distances on the two sides
divides $(3j-4)!$. This proves the first bound. By Legendre's
formula $t/2-L(t)\le V(t)\le t/2$ for $t\ge1$, whence
$b_j\ge 5j/2-3-4L(2j)$. For $j\ge513$ we have
$3+4L(2j)\le j/10$, as follows at $513$ and at each subsequent
jump of $L(2j)$.

If an omitted summand at $j>J\ge512$ has order less than $h$,
there is a $d\in S_j$ such that $3^{b_j-h+1}\mid4n-d$.
When $b_j>h$ throughout this tail, its exceptional set has upper
natural density at most
\begin{equation}\label{tern20:tail}
 \sum_{j>J}3j\,3^{h-1-b_j}.
\end{equation}
Indeed, for $n\le X$ we only need $j\le n$ and $3^{b_j-h+1}<4X$,
so $j=O_h(1+\log X)$. Counting each residue class up to $X$ costs an
additive error at most one, in total $O_h((1+\log X)^2)$.
For a fixed $J$ the condition $v(N_J(n))\ge h+v(Q_J(n))$ has
computable density. Outside the at most $|S_J|$ classes modulo $3^k$
containing a pole, $v(Q_J(n))\le k|S_J|$, so a finite test modulo
$3^{h+k|S_J|}$ suffices, with density error at most $|S_J|3^{-k}$.
Now \eqref{tern20:tail} tends effectively to zero with $J$, giving
existence and computability of $\delta_h$.

For $J=h=512$, \eqref{tern20:tail} is less than $3^{-700}$ by
the geometric bound in \eqref{tern20:poles}. Every exception has
$4n\equiv d\bmod 3^u$ with $u=b_j-511$ and
$u-L(d)\ge710$. Indeed $L(d)\le L(3j-1)$ and the inequality follows
at $j=513$ and increases thereafter using $12j/5$ in place of $b_j$.
Write $l=L(d)$. Since $4\nmid d$, the least residue of $n$ modulo
$3^u$ is $(d+t3^u)/4$ with $t=1,2,3$. Its digits in positions
$l$ through $u-1$, starting at zero, form the length-$u-l$ word
for $\lfloor t3^{u-l}/4\rfloor$. These words start with $02$, $11$
or $20$, respectively, repeated up to the specified length. Each pair
has digit sum and complementary sum two and at least one digit different
from each of $0$ and $2$. At most one leading zero is lost, since
$4n-d\ge3^u$. The four required inequalities already follow in this case.

\smallskip\noindent\textit{The finite test for the first 512 summands.}
For any positive integer $n$,
\[
 v(Q_J(n))\ge c_J=
 \sum_{q=3,9,27,\ldots}
 \max\left(0,\left\lfloor\frac{3J-3}{q}\right\rfloor
                 -\left\lceil\frac{m_J}{q}\right\rceil\right).
\]
Indeed the first count uses the whole interval of $d$ and the second
removes the multiples of four. For $J=512$ this gives $c_J=569$.
Consequently we require $N_J(n)\equiv0\bmod 3^{1081}$. The certificate
\texttt{ternary.py} uses the following recursion, starting at
$(a,s,H,k)=(0,0,N_J,1081)$, with $n=a+3^s x$.
Divide all coefficients of $H$ by their common power $3^e$ and
decrease $k$ by $e$. For $d=0,1,2$, discard the nonroots modulo
three. At a multiple root replace $(a,s,H)$ by
$(a+3^s d,s+1,H(d+3x))$. At a simple root the substitution
$x\mapsto x-H(x)/H'(x)$ doubles the precision by Taylor expansion,
and the digit lift is unique since the derivative is a unit.
Retain the resulting class to depth $s+k$. All divisions by $3^e$
are made using representatives at the current precision before reducing
that precision.

In this computation $e<k$ at every visited node, each multiple-root
step ends at depth less than $32$, and the output consists of the
following disjoint classes.
\[
\begin{array}{c|rrrrrrrrrr}
\text{depth }s &508&509&510&511&512&513&514&515&516&517\\ \hline
\text{classes}&14&48&160&234&261&216&138&57&19&4
\end{array}
\]
For each class take its least representative $a$ and discard high
zero digits. The minima of $s_3(a),s_3(a^\vee),w_0(a),w_2(a)$
are $447,459,254,251$, respectively. Extending any of these words
by higher digits can only increase the four counts.

Fix an output class $a\bmod 3^s$ and put
$q=\sum_{d\in S_J}\min(s,v(4a-d))$. Counting the factors at each
power of three gives $q\ge c_J$ since $3^s>3J$. This class contains
a unique $3$-adic zero $\alpha$ of $N_J$. The simple-root lift
therefore gives the following identity for every $n$ in this class
\[
 v(N_J(n))=1081+v(n-\alpha)-s.
\]
This follows by factoring $H(x)-H(\alpha')$ at the simple root
$\alpha'$ in the final recursion coordinate, where the remaining factor
is a unit. Thus $v(N_J(n)/Q_J(n))\ge512$ requires
$v(n-\alpha)\ge s+q-c_J$. This condition suffices whenever the
class has no pole, since then $v(Q_J(n))=q$. The sum of
$3^{512-s-q+c_J}$ over classes without poles gives a lower bound
for the scaled truncated density, and the sum over all classes gives
an upper bound. With the error $3^{512-700}$ from
\eqref{tern20:tail}, both bounds are in the interval of
Theorem~\ref{tern20:main}. The script checks these inequalities
with rational arithmetic.

\smallskip\noindent\textit{A bound uniform in the precision.}
For a nonzero polynomial over $\mathbb Q_3$ call the minimum valuation
of its coefficients its content order. The degree left after dividing
out the content and reducing modulo three will be called its reduced
degree here. Both quantities add under multiplication, by reduction
in the polynomial ring over the residue field. On replacing $y$ by
$a+3^t z$ with $a\in\mathbb Z_3$ and $t\ge1$, the reduced degree
cannot increase and the order rises by at most $dt$, where $d$ is
the former reduced degree. Indeed translation by $a$ preserves the
degree of the reduction. After rescaling, the term of degree $d$
has order at most the old order plus $dt$, and all higher terms
have strictly larger order.

On the ball $x=a+3^s y$, $3J<3^s$, use the numerator
\[
 P_{J,a,s}(y)=3^{-q}N_J(a+3^s y),\qquad
 q=\sum_{d\in S_J}\min(s,v(4a-d)).
\]
The corresponding denominator $3^{-q} Q_J(a+3^s y)$ has content
order zero. It has reduced degree at most one since at most one of
the poles is in the ball. When $J$ increases to $J'$ with $3J'<3^s$,
the old numerator is multiplied by the normalized product of the new
denominators, of order zero and reduced degree at most one. Each
new summand after this clearing of denominators has content order at
least $b_j-s$. In fact the estimates for $W_j,H_j$ in
\eqref{tern20:poles} hold coefficientwise on the ball. In a product
of $m<3^s$ consecutive factors at least $\lfloor m/3^r\rfloor$
are divisible coefficientwise by $3^r$ for $r\le s$, and larger $r$
are unnecessary for the factorial bound. The bound for the omitted
denominator factors holds with each valuation truncated at $s$.
Finally, on shrinking to a subball the change of normalization can
only decrease the content order relative to plain substitution and
does not affect the reduced degree.

Define
\[
 s_0=32,\qquad J_0=512,\qquad
 s_{i+1}=\lceil 3^{s_i/4}\rceil,\qquad J_{i+1}=3^{s_i-2},\qquad
 B_i=512+(i+1)s_i .
\]
At depth $s_i$ the normalized numerator for $J_i$ has order at
most $B_i$ and reduced degree at most $i+1$ on every ball.
For $i=0$ the recursion above reaches a unit or a simple root before
depth $32$. In the unit case the numerator has order below $1081$
and reduced degree zero. In the simple case, on the root path the
order rises by one at each further digit up to the displayed output
depths, all greater than $32$. Leaving that path gives reduced
degree zero, whereas following it gives degree one. Subtracting
$q\ge569$ proves the initial assertion. For the induction observe
that $12(J_i+1)/5-s_i>B_i$. This is immediate at $i=0$ and follows
for $i\ge1$ from $J_i>(s_i-1)^4/9$ and $i+2\le s_i$.
Increasing the cutoff to $J_{i+1}$ therefore leaves the order
unchanged and gives reduced degree at most $i+2$. Passing to depth
$s_{i+1}$ costs at most $(i+2)(s_{i+1}-s_i)$ in the order.
This proves the assertion by induction.

Take $s_i^2\le h<s_{i+1}^2$ with $i\ge1$ and use cutoff $J_{i+1}$
on the balls of depth $s_i$. The error in \eqref{tern20:tail}
is below $3^{-2h}$ since $J_{i+1}>(s_{i+1}-1)^4/9$.
The normalized numerator must have valuation at least $h$, as the
normalized denominator is integral on the ball. For a polynomial
of content order $b$ and reduced degree $d$, its valuation at
$y\in\mathbb Z_3$ is
\[
 b+\sum_{\alpha:\ v(\alpha)\ge0}v(y-\alpha)
\]
over its roots with multiplicities in a splitting field, using
$v(3)=1$. Indeed each linear factor of a root outside the unit
disc has constant valuation there. Multiplicativity of the reduced
polynomials shows there are exactly $d$ roots inside, since each
contributes degree one. If $b<h$ and $d=0$ there is no solution.
Otherwise one root has $v(y-\alpha)\ge(h-b)/d$. Such a condition,
if attainable, gives a single class modulo $3^{\lceil(h-b)/d\rceil}$
by the ultrametric inequality. Hence
\[
 \delta_h\le (i+2)\,3^{-\lceil(h-B_i)/(i+2)\rceil}+3^{-2h}.
\]
Now $B_i\le h/2$ for $i\ge1$, and $s_{i+2}\ge3^{s_i}$ gives
$i=O(1+\log^* h)$. This finishes the proof of
Theorem~\ref{tern20:main}. These restrictions allow individual
integer zeros in the surviving classes.
\end{proof}

\subsection{A stronger necessary condition on digit counts}
The preceding argument also yields a larger obstruction without any
upper bound on the size of a solution.

\begin{corollary}\label{cor:digits768}
For $n\ge2$ and $e(n)\ge768$ one has
\[
 s_3(n)\ge708,\quad s_3(n^\vee)\ge715,\quad
 w_0(n)\ge381,\quad w_2(n)\ge380.
\]
In particular every further positive solution has all four properties.
\end{corollary}

\begin{proof}
Use $J=h=768$ in the proof of Theorem~\ref{tern20:main}.
If a tail term has order below $768$, take $u=b_j-767$.
Then $u-L(3j-1)\ge1070$ at $j=769$ using
$b_j\ge12j/5$, and the lower estimate increases thereafter.
The alternating or constant digit pairs thus already suffice,
even after dropping a leading zero.
Otherwise $c_J=857$ and the necessary congruence is
$N_J(n)\equiv0\bmod 3^{1625}$. The same lifting algorithm,
implemented in \path{ternary768.py}, gives numerator and denominator
degrees $4028,1726$ and visits $1151$ multiple branches and $1727$
simple branches. The counts of terminal classes in increasing
precision from $763$ to $773$ are
\[
 8,\ 24,\ 76,\ 145,\ 238,\ 355,\ 388,\ 272,\ 159,\ 50,\ 12 .
\]
Taking the four minima over the least nonnegative representatives
with leading zeros omitted gives the stated bounds. Indeed extending
a word at its high end cannot decrease any of the four statistics,
including the digit sum of the complement. The certificate lists
the digest of the sorted pairs of representatives and precisions.
\end{proof}

\subsection{A uniform exclusion for two ternary blocks}\label{tern20:gap}

A long gap in base three leaves a wide interval of admissible
upper blocks on which every equality can be excluded. This uses
the real oscillation of a second solution to prove simplicity at
any integral zero of the rational functions in \eqref{tern20:sum}.

\begin{theorem}\label{tern20:two}
Let $n\ge0$, $s\ge\max(8,16n)$ and $k\ge1$ be integers. Put
$m=n+3^s k$. Then
\[
                 4m\le3^{s+3^{s-1}}\quad\Longrightarrow\quad D(m)\ne0 .
\]
In particular, $n$ can itself be a solution of the ternary equality.
\end{theorem}

\begin{proof}
Write $E_n(x)=N_n(x)/Q_n(x)$ for $n\ge2$.
We first show that $D(n)=0$ implies
\begin{equation}\label{tern20:trans}
                     E'_n(n)\ne0,\qquad v(E'_n(n))<14n .
\end{equation}

\smallskip\noindent\textit{A derivative of the two factorial formulas.}
For $\ell=1,3$ let $q=27z,3z$, respectively, and put
$t=z^\ell/(1-q)^4$. Use the formal parameter $h$ and define
\[
 \Psi_h(t)=t^h\sum_{k\ge0}(-t)^k
 \frac{\prod_{r=1}^{4k}(4h+r)}{\prod_{r=1}^k(h+r)^4},
 \qquad
 Y_{\ell,h}(z)=\frac{\Psi_h(t)}{1-q}.
\]
For $T=t\,d/dt$ the successive coefficient ratio gives
$(T^3+4t(4T+1)(4T+2)(4T+3))\Psi_h=h^3t^h$.
With $\theta=z\,d/dz$ the pullback operator is
\[
 \mathcal L=\theta^3-z f(\theta)+81z^2(\theta+1)^3,\qquad
 f(x)=(2x+1)(7x^2+7x+3).
\]
Indeed put $P_0=1$ and $P_{i+1}=(\theta+q/(1-q)+
(\ell+4q/(1-q))T)P_i$, differentiating the coefficients in $z$
while treating $T$ as a symbol. Then $\theta^i Y_{\ell,h}=
(1-q)^{-1}P_i\Psi_h$. Direct expansion gives
\[
\begin{aligned}
 &P_3-z(14P_3+21P_2+13P_1+3P_0)+81z^2(P_3+3P_2+3P_1+P_0)\\
 &\qquad=\ell^3(1-q)(1+(4-\ell)q/\ell)
              \big(T^3+4t(4T+1)(4T+2)(4T+3)\big).
\end{aligned}
\]
Consequently, up to degree one in $h$,
\[
 z^{-\ell h}Y_{\ell,h}=\sum_{r\ge0}(A(r)+\ell h B_r)z^r+O(h^2),
\]
where $B_0=0$, $B_1=4$. In fact the coefficient recurrence of
$\mathcal L$ for $A(r)$ is the recurrence in Section~\ref{sec:ternaria}.
In the shifted recurrence replace $r$ by $r+\ell h$ throughout
the polynomial coefficients. The coefficient of $\ell h$ determines
$B_r$ independently of $\ell$ by induction.

For $k=n-j$ the contribution to $[z^{\ell n}]z^{-\ell h}Y_{\ell,h}$ is
\[
 (-1)^n(-27)^j
 \frac{\prod_{r=1}^{4n-(4-\ell)j}(4h+r)}
      {(\ell j)!\prod_{r=1}^{n-j}(h+r)^4}.
\]
Indeed the remaining exponent from $(1-q)^{-1-4h-4k}$ is $\ell j$.
The cancellations in \eqref{tern20:sum} therefore hold with the
shifted factors. Subtracting the two coefficients gives
\[
 D(n)+h(3B_{3n}-B_n)+O(h^2)
 =(-1)^{n+1}9(n+h-1)
   \frac{\prod_{r=1}^{4n-3}(4h+r)}
        {\prod_{r=1}^{n-1}(h+r)^4}E_n(n+h).
\]
At a zero, $3B_{3n}-B_n=(-1)^{n+1}C(n)E'_n(n)$.

\smallskip\noindent\textit{A real determinant estimate.}
Put
\[
 u_r=\frac{r^{3/2}A(r)}{9^r},\qquad
 w_r=\frac{r^{3/2}}{9^r}\left(B_r+\frac{3A(r)}{2r}\right)
 \quad (r\ge1).
\]
For $U_r=(u_r,u_{r-1})^{\mathsf t}$ and
$W_r^*=(w_r,w_{r-1})^{\mathsf t}$ the shifted recurrence gives
\[
 U_{r+1}=T_r U_r,\qquad
 W_{r+1}^*=T_r W_r^*+T'_r U_r,\qquad
 T_r=\begin{pmatrix}c_r&-d_r\\1&0\end{pmatrix},
\]
where the prime denotes differentiation with respect to $r$. Indeed
the normalization in the shifted recurrence is $(r+\ell h)^{3/2}/9^r$.
Writing $t=1/r$ locally, we have
\[
 c_r=\frac{14+21t+13t^2+3t^3}{9(1+t)^{3/2}},\qquad
 d_r=(1-t^2)^{-3/2}.
\]
The two derivatives with respect to $t$ are
$(31t+31t^2+9t^3)/(18(1+t)^{5/2})$ and
$3t(1-t^2)^{-5/2}$, bounded above by $2t,4t$ on $[0,1/100]$.
The norm defined by $\|(x,y)\|^2=x^2+y^2-14xy/9$ is preserved by
$T_\infty$. Each coordinate is bounded in modulus by twice this norm,
by completing the square. Hence
$\|T_r-T_\infty\|\le6/r^2$ and $\|T'_r\|\le12/r^3$ for $r\ge100$.

The recurrence gives the componentwise bounds
\[
 (0,0,0,0)<1000(u_{99},w_{99},u_{100},w_{100})+
 (437,1149,17,285)<(1,1,1,1).
\]
The file \texttt{ternary\_gap.py} checks these bounds by squaring
after checking the signs. It also checks $D(n)\ne0$ for $2\le n<100$
and both operator identities. Thus $\max(\|U_{100}\|,\|W_{100}^*\|)<1$
and $K_{100}>1/10$ for $K_r=u_{r-1}w_r-w_{r-1}u_r$.
The two vector norms remain below
$\prod_{r\ge100}(1+7/r^2)\le\exp(7/99)<3/2$, so every
coordinate has modulus less than three. Furthermore
\[
 K_{r+1}=d_r K_r+u_r(c'_r u_r-d'_r u_{r-1}).
\]
The absolute value of the last term is at most $54/r^3$. Since
$d_r\ge1$ and $\sum_{r\ge100}54/r^3\le27/99^2$,
induction gives $K_r>1/12$ for $r\ge100$.

If $D(n)=0$ and $n\ge100$, then
$|u_{3n}|=3^{3/2}9^{-2n}|u_n|<16\cdot9^{-2n}$, so
$|w_{3n}|>1/40$ by $K_{3n}>1/12$. In the expression
\[
 3B_{3n}-B_n=\frac{9^{3n}}{(3n)^{3/2}}
       \left(3w_{3n}-3^{3/2}9^{-2n}w_n\right)
\]
the terms containing $A(n)$ cancel. This is nonzero and of
modulus less than $10\cdot9^{3n}$. Differentiating the two products
above shows that the denominator divides $L=\operatorname{lcm}(1,\ldots,4n)$,
since each unshifted term is integral and the logarithmic derivative
is a sum of reciprocals multiplied by four. We have $L\le8^{4n}$.
Indeed for an integer $a\ge2$ the least common multiple up to $a$
divides the product of the least common multiple up to $\lceil a/2\rceil$
and $\binom a{\lfloor a/2\rfloor}$. Each prime power newly reached
contributes a factor of its prime to the binomial by Legendre's formula,
and the bound follows by induction using $2^a8^{\lceil a/2\rceil}\le8^a$.
It follows that $v(3B_{3n}-B_n)<14n$. This proves \eqref{tern20:trans}.

\smallskip\noindent\textit{Passage between the two blocks.}
For $n\ge2$ set $s'=v(m-n)\ge s$. We have
$v(Q_n(n))\le V(4n)<2n$ so $v(Q_n(m))=v(Q_n(n))$.
If $D(n)\ne0$ then $v(E_n(n))<9n$ because
$|A(r)|\le20^r$ by induction using $f(r)/(r+1)^3\le14$
and $14+81/20<20$. Thus $v(N_n(n))<11n$ and
$v(E_n(m))=v(E_n(n))$. If $D(n)=0$, equation \eqref{tern20:trans}
implies $v(N'_n(n))<16n\le s'$. Taylor expansion in $\mathbb Z_3[x]$
gives $v(E_n(m))=s'+v(E'_n(n))$. In either case $D(m)=0$
would require some $n<j\le m$ with $v(F_j(m))<s'+14n$.

In estimating $W_j(m)$ for such $j$, the product from $2$ to $j-1$
contains $m-n$. Keep its full valuation $s'$ and count the other
factors. Omitting one factor can lose one multiple at each power of
three up to $j-2$. Thus the order in \eqref{tern20:poles} improves by
at least $3s'-3L(j)$. It follows that
\[
 M_j(m)> b_j+2s'-14n-3L(j)>s'.
\]
Here $b_j\ge j$ for $j\ge2$, by the bound $5j/2-3-4L(2j)$ for
$j\ge10$ and the values $3,4,5,10,11,12,16,17$ at $j=2,\ldots,9$.
Also $3L(j)-j\le3$ for $j\ge3$. Choose a maximizing $d\in S_j$.
Then $d\equiv4n\bmod 3^{s'}$, and $d=4n$ is excluded. Since
$4n<3^{s'}$, this gives $3j>d\ge4n+3^{s'}$ and
$j>3^{s'-1}$. Now $b_j\ge2j$ gives
$M_j(m)>s'+j$, contradicting $3^{M_j(m)}\le4m-d<4m$.

Finally for $n=0,1$ the term $F_1(m)$ is a unit. For
$2\le j\le3^{s-1}$ every $d\in S_j$ satisfies
$0<|4n-d|<3^s$, whence $M_j(m)<L(3j-1)\le b_j$.
For $j>3^{s-1}$ we have $b_j\ge2j>s+3^{s-1}\ge M_j(m)$.
All other terms are therefore divisible by three, proving the
assertion in these two cases as well.
\end{proof}

The same estimate controls the number of nonzero digits without
an upper bound on the high block.

\begin{corollary}\label{tern20:weight}
If $D(m)=0$, $m>1$ and $m=n+3^s k$ with $n\ge0$, $k\ge1$
and $s\ge\max(8,16n)$, then
\[
                         2w_0(m)>3^{s-1}.
\]
Consequently, for every fixed $t\ge1$, there are only finitely
many positive solutions with at most $t$ nonzero ternary digits.
An effective upper bound for all such solutions is $3^{b_t^*+1}$,
where
\[
 b_1^*=\max(8,L(2t)),\qquad
 b_{i+1}^*=b_1^*+16\cdot3^{b_i^*+1}.
\]
\end{corollary}

\begin{proof}
Before the final size comparison in the proof of
Theorem~\ref{tern20:two}, the case $n\ge2$ gives $j>3^{s-1}$
and $u=M_j(m)>s+j$. For $n=0,1$ the term $F_1(m)$ is a unit,
and the terms at $2\le j\le3^{s-1}$ have positive valuation.
Thus for some $j>3^{s-1}$ we have $u=M_j(m)\ge b_j\ge2j>s+j$
also in this case. Choose $d\in S_j$ with $3^u\mid4m-d$. Then
\[
 u-L(d)\ge s+j+1-L(3j-1)\ge3^{s-1}+1.
\]
The last inequality holds at $j=3^{s-1}+1$, and increasing $j$
by one increases $L(3j-1)$ by at most one. As in the proof of
Theorem~\ref{tern20:main}, the digits from $L(d)$ to $u-1$ contain
at least $\lfloor(u-L(d))/2\rfloor$ nonzero entries. Discarding a
leading zero preserves this count, giving the required inequality.

For the last assertion, enumerate the nonzero positions from the
right as $e_1<\cdots<e_r$ with $r\le t$, starting at position zero.
At $s=e_i$ take $n$ to be the least residue of $m$ modulo $3^s$.
Either $s<\max(8,16n)$ or $3^{s-1}<2t$, hence $s\le L(2t)$
in the latter case. Initially $n=0$, and for $i>1$ we have
$n<3^{e_{i-1}+1}$. Induction gives $e_i\le b_i^*$, proving
the bound. The solution $m=1$ also satisfies it.
\end{proof}

\subsection{Isolated ternary branches and bounded signed expansions}
\label{sec:tern23}

For the equality in \cite{tern20IV} there is a distinction between the
first seven possible poles and the later poles. We give a bound on the
number of positive solutions outside explicit residue classes. We then
allow arbitrary early contacts with poles and prove a finiteness theorem
which also applies to long strings of twos in base three.

Retain $F_j,S_j,N_J,Q_J,b_j,v$ from \eqref{tern20:sum} and
\eqref{tern20:poles}, and put $S_1=\varnothing$ as before. A new
denominator at step $j$ has index $d\in S_j\setminus S_{j-1}$, so
$3j-3\le d\le 3j-1$ and $4\nmid d$.

\begin{theorem}\label{th:tern23seven}
Among integers $n\ge2$ satisfying
\begin{equation}\label{eq:tern23seven}
 v(4n-d)\le j-3\qquad
 (j\ge5,\ d\in S_j\setminus S_{j-1})
\end{equation}
there are at most seven zeros of $D$. There is at most one in each of
the residue classes
\[
  n\equiv 8,9,15,16,21,22,23\pmod {27}
\]
and none in the other classes. Every other possible zero therefore has
$4n\equiv d\bmod 3^{j-2}$ for some such pair $(j,d)$.
\end{theorem}

\begin{proof}
On the ball $x=a+3^s y$ use the normalized numerator $P_{J,a,s}$
of the proof of Theorem~\ref{tern20:main}. We call its content order
$u$ and its reduced degree $r$. We use two consequences of that proof.
First, restriction to a child raises the order by at most $r$ and
cannot increase $r$. The change of denominator normalization can only
decrease the new order. Second, for $3J'<3^s$, adjoining terms through
$J'>J$ multiplies the old normalized numerator by the normalized
new factors of $Q_{J'}/Q_J$ and adds terms of content order at least
$\min_{J<j\le J'}b_j-s$. If every new denominator has valuation less
than $s$ at the centre, its normalized factor is a unit modulo three.
In this case the multiplication preserves both $u$ and $r$.

Here is the initial calculation for $s=3$, $J=4$. It requires only
the first four rational functions.
\[
\begin{array}{c|rrrrrr}
(u,r)&(0,0)&(0,1)&(1,0)&(1,1)&(2,0)&(3,1)\\ \hline
\#&13&5&4&2&2&1
\end{array}
\]
The linear classes have representatives $8,9,15,16,20,21,22,23$.
For reproducibility, start with $2(4x+1)Q_4(x)$. For $j=2,3,4$ add
\[
 \frac{3(-27)^{j-1}W_j(x)H_j(x)}{4^{m_j}(3j)!}
       \prod_{d\in S_4\setminus S_j}(4x-d).
\]
For each $0\le a<27$ substitute $x=a+27y$, take the minimum of
the coefficient valuations and subtract
$\sum_{d\in S_4}\min(3,v(4a-d))$ to get $u$.
The largest index attaining the minimum gives $r$. The script
\path{ternary_branch.py} implements these operations over $\Q$.
We use $b_j\ge2j-2$ for $j\ge5$, obtained by \eqref{tern20:poles}
for $j\ge513$ and by substituting
$V(m)=\sum_{3^t\le m,\ t\ge1}\lfloor m/3^t\rfloor$ for $5\le j\le512$.

At depth $s=3$ adjoin the term $j=5$. On a ball containing an
admissible integer the new factors are units after normalization
by \eqref{eq:tern23seven}, and $b_5-3=7>3$. Now take $J=s+2$
at depth $s\ge3$. Maintain $u\le s$ and $r\le1$ along all balls
containing admissible integers. On passage to a child, $u\le s+1$
before adjoining the next term at $j=s+3$. Its new poles have
contact at most $s$ there, and its order after clearing denominators
is at least $2(s+3)-2-(s+1)=s+3$. Since $3(s+3)<3^{s+1}$,
the two consequences above apply. This proves the induction.

For any integer zero following this tree the reduction after division
by the content must vanish at its next digit. Indeed, if $j>J=s+2$,
every factor of $Q_j$ coming from a later step has valuation at most
$j-3$. For the older factors their valuations are truncated at $s$
by the normalization. In the estimate of \eqref{tern20:poles} the
sum of these truncated denominator orders is at most
$V(3j-4)+j-3$. To see this, choose the index with largest
\emph{actual} valuation and use the distance bound for all the
others. Thus each term of the tail multiplied by
$3^{-q}Q_J(n)$ has order at least $b_j-(j-3)\ge j+1>s$,
where $q$ is the normalizing order. Terms with $j>n$ vanish.
The zero identity \eqref{tern20:sum} proves the required reduction.
A nonzero constant reduction has no child and a linear one has
at most one. Hence each of the eight classes contributes at most
one path.

The path of $20$ is already occupied by $x=-1/4$. Indeed
$F_1(-1/4)=0$, and for $j\ge2$ the $2j$ factors of $H_j$ before
subtraction multiply at $-1/4$ to $(3j)!/j!$. No pole occurs there.
Also $v(-1-d)\le\lfloor\log_3(3j)\rfloor\le j-3$ for $j\ge5$.
This path gives no positive integer. The other seven prove the bound.
\end{proof}

The cutoff after which the anomalous contacts are forbidden may
itself be arbitrarily large, at the expense of a larger counting
bound. We formulate this separately to include digit patterns which
do not have bounded ordinary ternary weight.

\begin{theorem}\label{th:tern23signed}
Fix $K\ge5$. Among integers $n\ge2$ satisfying
\begin{equation}\label{eq:tern23log}
 v(4n-d)\le j/\log_3 j\quad
   (j\ge K,\ d\in S_j\setminus S_{j-1})
\end{equation}
there are only finitely many zeros of $D$. More precisely, put $S=1+\lceil\log_3(K+1)\rceil$. An upper bound
for their number is $1+|S_{3^{S-1}-1}|$, in particular $O(K)$.

In particular, let $B$ be any fixed positive odd integer, $w\ge1$
and $\mathcal A\subset\Z$ finite. There are only finitely many
positive solutions to $A(3n)=A(n)$ of the form
\[
 Bn=\sum_{\nu=1}^{r} c_\nu 3^{t_\nu},\qquad
 1\le r\le w,\quad c_\nu\in\mathcal A,\quad t_\nu\in\Z_{\ge0}.
\]
The exponents are independent. This includes all integers with a
bounded number of runs of twos and a bounded number of ones.
\end{theorem}

\begin{proof}
Put $t=S-1\ge2$. First use $J(s)=3^{s-1}-1$ at depths
$3\le s\le S$ without imposing any contact restriction. We claim
that on every ball at depth $s$ the normalized numerator has
content order at most $s(s-1)/2$ and reduced degree at most $s-1$.
Indeed, on increasing the cutoff from four to eight at depth three,
the initial table in the proof of Theorem~\ref{th:tern23seven}
gives order at most three and degree at most one before the increase.
The new normalized denominators have product of reduced degree
at most one, because $3J(3)<3^3$ permits at most one pole in
a given ball. The added terms have order at least $2\cdot5-2-3>3$.
Thus the order is preserved and the degree becomes at most two.
For the induction, restriction to a child raises the order by
at most $s-1$ and cannot increase the reduced degree. All terms
adjoined on that child have $j\ge3^{s-1}$, hence order at least
\[
 b_j-(s+1)\ge2\cdot3^{s-1}-s-3>s(s+1)/2\qquad(s\ge3).
\]
The strict inequality holds at three and persists by differencing.
Again the normalized denominator product adds at most one to
the degree. This proves the claim.

At depths $s\ge S$ retain only balls meeting the prescribed set,
and now take
\[
 J(s)=\max\{3^{S-1}-1,ts-1\}.
\]
This agrees with the previous cutoff at $S$ because
$S(S-1)\le3^{S-1}$. Throughout, $3J(s)<3^s$ since
$ts\le s(s-1)\le3^{s-1}$. A denominator first adjoined after
depth $S$, at depth $s$, belongs to an index $j$ with
$K<3^{S-1}\le j<ts$. Thus its valuation at an admissible integer
is at most $j/\log_3 j<s$, and the same holds at the centre
of the ball. All these normalized denominators have constant
nonzero reduction. We maintain degree at most $t$ and order at most
$t(s-S/2)$, starting at $s=S$ by the claim. On restriction to a child,
the order rises by at most $t$. All terms adjoined there have
$j>J(s)$, hence $j\ge ts$ and
\[
 b_j-(s+1)\ge2ts-s-3>t(s+1-S/2).
\]
For the strict inequality the difference is
$(t-1)s-3+t(S/2-1)\ge1$ since $s\ge S=t+1\ge3$.
Thus the new terms leave the order and degree after restriction
unchanged, as required.

More precisely, the sum of the reduced degrees over the retained
children of a ball is at most the reduced degree of its numerator.
After division by its content let the reduced polynomial be $R$.
At a digit $a$ of multiplicity $m$ in $R$, including $m=0$ for
a nonroot, the coefficient of degree $m$ after substitution
$y=a+3z$ has order exactly $m$, and all higher ones have larger
order. Hence the new reduced degree is at most $m$.
Normalization changes no degree, and adjoining the extra factors
and terms does not alter that reduced degree by the strict estimates
above. Sum the multiplicities over the three digits.

The sum of reduced degrees at depth $S$ is itself at most
$1+|S_{3^{S-1}-1}|$. Indeed, before adjoining extra terms, the
multiplicity argument for restriction to children applies also
in the first stage. On adding any block, each new denominator
$4x-d$ contributes degree one in precisely one ball at that depth,
the class $4x\equiv d\pmod{3^s}$, and degree zero everywhere else.
The strict content estimates show that the added terms leave the
degree of the multiplied numerator unchanged. The sum starts at
$8=1+|S_4|$ by the initial table, before adjoining terms five
through eight. Summing the increments proves the claim, and
$3^{S-1}<3(K+1)$ gives the stated linear bound.

Every positive integer zero $n\ge2$ of the indicated form must
lie in a ball of positive reduced degree at each depth $s\ge S$.
Indeed take any later depth with $J(s)\ge n$. There
$N_{J(s)}(n)=0$ by \eqref{tern20:sum}, since the terms with
$j>n$ vanish and no pole is integral. A nonzero constant reduction
cannot vanish. The degree bound on children propagates this necessity
backwards. Any finite list of distinct solutions separates at some
depth. Summing the degrees at depth $S$ gives the asserted upper bound.

To prove the last assertion take $C=\max(\{1\}\cup
\{|c|:c\in\mathcal A\})$. Fix a positive integer $d$ with $4\nmid d$ and set
$u=v(4n-d)$. Start at $h_0=L(Bd)$ and form
$h_{\nu+1}=h_\nu+L(4wC+1)$. If $u\ge h_{w+1}$, one of the
$w+1$ intervals $[h_\nu,h_{\nu+1})$ contains no exponent.
It follows that
\[
 3^{h_{\nu+1}}\ \bigm|\ 
  4\sum_{t_j<h_\nu} c_j3^{t_j}-Bd .
\]
The right side is nonzero modulo four because $B$ is odd.
Its absolute value is less than $(4wC+1)3^{h_\nu}$, a contradiction.
Thus $u<L(Bd)+(w+1)L(4wC+1)$, uniformly in the exponents.
For $d<3j$ this is less than $j/\log_3 j$ for all sufficiently
large $j$, proving the result. A run of twos in positions $a$
through $b-1$ contributes $3^b-3^a$, as required.
\end{proof}

The signed expansion argument applies directly at the prime of
dilation. Neither the numerical bound
on the regular classes nor the finiteness assertion gives uniqueness.
For instance \eqref{eq:tern23log} has a fixed cutoff. It cannot be
applied with a cutoff chosen separately for each solution.

\subsection{A uniform count and rational centres at three}
\label{sec:tern24}

A long interval of nonzero balanced digits can arise from a
denominator $4n-d$. The next estimate counts solutions with a bound
on the length of such intervals, allowing arbitrarily many of them.
We then study the difference near a rational point of $\Z_3$.
Working directly with the denominators in \eqref{tern20:sum}
allows us to keep the same normalization throughout
and to include centres at which a summand has a pole.

Put $\ell(d)=\lfloor\log_3 d\rfloor$ for $d\ge1$,
$\mathcal D=\{d\ge3:4\nmid d\}$ and
\[
 T(n)=\max\big(\{0\}\cup
       \{v(4n-d)-\ell(d):d\in\mathcal D\}\big).
\]
This is finite at each positive integer, since $d>4n$ contributes
at most zero. For an integer $T\ge0$ set
\[
\begin{aligned}
 h&=\lceil\log_3(T+27)\rceil,& S&=2h+4,& U&=S(S-1)/2,\\
 R&=T+2S+2,& J_*&=SR,&
 J_z&=\left\lceil (z+U+7S+4)/3\right\rceil\quad(z=0,T).
\end{aligned}
\]

\begin{theorem}\label{th:tern24count}
For each $T\ge0$,
\[
 \#\{n\ge2:D(n)=0,\ T(n)\le T\}
 \le 2+|S_{J_T}|+|S_{J_0}|
 =\tfrac34T+O(\log^2(T+27)).
\]
In particular, fix a positive odd integer $B$.
Suppose every consecutive string of nonzero digits that either
all agree or alternate in the balanced ternary expansion of $Bn$
has length at most $w$. The same bound holds for the number of
solutions subject to this condition with $T=w+L(B)+1$.
\end{theorem}

\begin{proof}
\emph{A sharper bound on a summand.}
For $j\ge2$ put
\[
 \beta_j=b_j+V(m_j)+V(j-1-m_j).
\]
We have
\begin{equation}\label{eq:tern24beta}
 v(F_j(n))\ge\beta_j-M_j(n),\qquad
 \beta_j\ge3j-4-6L(2j) .
\end{equation}
Indeed, in estimating $Q_j$ in \eqref{tern20:poles} we may restore
the missing factors $4n-4r$, $1\le r\le m_j$, in the distance
product from a maximizing $d_0$. The restored distances
$d_0-4r$ contribute at least $V(m_j)$ by counting multiples of
each power of three, since $4$ is a unit. The last product in
$W_j$ contributes at least $V(j-1-m_j)$. The second inequality
now follows from the bound $b_j\ge5j/2-3-4L(2j)$ and Legendre's
formula. The same improvements hold coefficientwise on a ball
of depth $s$ with $3j<3^s$, giving the bound $\beta_j-s$ after
normalizing and clearing denominators as in
Theorem~\ref{tern20:main}. In fact the distance argument still
bounds all truncated denominator orders except the largest one.
The restored factors of the distance product are independent of
the point of the ball.

\emph{Two cutoffs on the same balls.}
We have $J_0\le J_T\le J_*$ and $3J_*<3^S$.
For example $h\ge3$, $R<2\cdot3^h$ and $6S<3^{h+4}$.
For any cutoff $4\le J\le J_*$ at depth $S$, the content
order of each normalized numerator is at most $U$, its reduced
degree is at most $S-1$, and the sum of the reduced degrees
over the balls is at most $1+|S_J|$.
These assertions follow from the first induction in the proof of
Theorem~\ref{th:tern23signed} with
$\min(J,3^{s-1}-1)$ in place of $3^{s-1}-1$.
When a block is shortened its added terms satisfy the same lower
bound and its denominators still add at most one degree per ball.
After the cutoff stops growing only the restriction to children
is needed.

On a ball of reduced degree zero at cutoff $J_T$ the valuation
of $N_{J_T}$ after normalization is the content order at every
point. The normalized denominator is integral, so the partial sum
at an integer has valuation at most $U$. For $T(n)\le T$ and
$J_T<j\le J_*$,
\[
 v(F_j(n))\ge 3j-4-7S-T>U.
\]
For $j>J_*$ use $b_j\ge2j-2$ and $L(3j)\le j-2$ to get
$v(F_j(n))\ge j-T>U$. Thus every solution in the count
lies on a ball of positive reduced degree at cutoff $J_T$.

Pass now from $J_T$ to $J_*$ on just these balls. Every term
added after $J_0$, even before the restriction on $T(n)$, has
normalized content order at least $3j-4-7S>U$ through $J_*$.
Consequently the only possible gains in degree come from new
denominators. At most one $d\in S_{J_*}$ lies in the class
$4x\equiv d\pmod{3^S}$ of a given ball. A ball which was of
degree zero at $J_0$ and has positive degree at $J_T$ has
already used this unique denominator. Thus a further gain is
possible only on the at most $1+|S_{J_0}|$ balls of positive
degree at $J_0$. The total degree on the retained balls is now
at most $2+|S_{J_T}|+|S_{J_0}|$.

\emph{All later depths.}
Keep the cutoff $J_*$ until depth $R$, retaining only balls
meeting the condition $T(n)\le T$. The degree on each ball
is at most $S$ and its order at depth $s$ is at most
$U+S(s-S)\le Ss$. Thereafter use cutoff $Ss$ at depth $s$.
On passing to $s+1$, every new denominator has valuation at most
$T+\ell(3S(s+1))<s+1$ at an admissible point. Indeed
$3S(R+1)<3^{2S}$, and the logarithm increases by less than one
at each step. The normalized new factors have degree zero modulo
three. The terms added have content order at least
$2Ss-s-1>S(s+1)$, also $3S(s+1)<3^{s+1}$.
The order and degree bounds therefore persist. The sum of the
degrees cannot increase by the multiplicity argument of
Theorem~\ref{th:tern23signed}. Each integer zero needs positive
degree once the cutoff reaches its index, and any finite set of
zeros separates at a sufficiently large depth. This proves the
count. The asymptotic follows from $|S_J|=3J-3-m_J$.

\emph{Balanced digits.}
Write $Bn=\sum_i\epsilon_i3^i$ with $\epsilon_i\in\{-1,0,1\}$.
For $u=v(4n-d)$ and $L(Bd)\le a\le u$ the integer
\[
 z_a=3^{-a}\left(4\sum_{i<a}\epsilon_i3^i-Bd\right)
\]
satisfies $0<|z_a|<3$. Here $4\nmid Bd$ and the absolute value
of the prefix is at most $(3^a-1)/2$. For $a<u$ the next
integer is $(z_a+4\epsilon_a)/3$. If $|z_a|=1$, then
$\epsilon_a=-z_a$ and $z_{a+1}=-z_a$. If $|z_a|=2$, then
$\epsilon_a=z_a/2$ and $z_{a+1}=z_a$. Hence
$u\le L(Bd)+w\le\ell(d)+L(B)+1+w$, which gives the result.
\end{proof}

\begin{theorem}\label{th:tern24centre}
Let $x=a/B\in\Z_3$ be rational with $B\ge1$, $3\nmid B$,
$a\in\Z$, and set $T=L(4|a|+B)$. Use the above $S$ for this
$T$. Put $\eta=1$ if $4x\in\mathcal D$ and $\eta=0$ otherwise.
There are integers $0\le r\le S$ and $c$ depending on $x$
such that, for $n\ge2$ and $s=v(n-x)$ sufficiently large and
finite, either
\begin{equation}\label{eq:tern24centre}
 e(n)=(r-\eta)s+c
\end{equation}
or there is a $d\in\mathcal D$, $d<4n$, with
\begin{equation}\label{eq:tern24contact}
\begin{gathered}
 Bd=4a+u3^s,\quad u\ge1,\quad
 u\equiv4(Bn-a)/3^s\pmod3,\\
 v(4n-d)\ge d-6\log_3d-10-(r-\eta)s-c .
\end{gathered}
\end{equation}
In particular every zero in this range satisfies
\[
 T(n)\ge 3^s/B-(r-\eta+7)s-O_x(1).
\]
For any $0<\epsilon<1$ the valuation law
\eqref{eq:tern24centre} thus holds throughout
$T(n)\le(1-\epsilon)3^s/B$ once $s$ is sufficiently large.
\end{theorem}

\begin{proof}
\emph{Nonvanishing of the formal expansion.}
For $d\in\mathcal D$ distinct from $4x$,
\[
 v(4x-d)\le\log_3(4|a|+Bd)<T+\ell(d)+1.
\]
Consider the formal series in $X-x$ given by
\[
 G(X)=\sum_{j\ge1}(X-x)^\eta F_j(X).
\]
For $j\ge2$ put $q_j=T+L(3j)$. On $X=x+3^{q_j}Y$
every denominator factor other than the possible $4X-4x$
has constant nonzero reduction after normalization. The exceptional
factor cancels with $X-x$ up to a unit. By the coefficientwise
bound above the series for the regularized term in $Y$ has all
coefficients of valuation at least $b_j-q_j$. Indeed division by
a normalized denominator with unit constant and all other coefficients
divisible by three preserves integrality. This proof holds at any
depth $q\ge q_j$ with $b_j-q$ as bound. Thus in degree $i$ in
$X-x$ the lower bound is $b_j-(i+1)q_j$, which tends to infinity
with $j$. This defines $G$ coefficientwise.

We show that one of its first $S+1$ coefficients is nonzero.
On the ball $X=x+3^R Y$ use the partial sum through $J_*$.
Replacing an integral representative by $x$ translates $Y$ by a
$3$-adic integer, preserving both content order and reduced degree.
By the same restriction from depth $S$ to depth $R$ as in the
preceding theorem, without discarding any balls, the normalized
numerator has order at most $U+(S-1)(R-S)$ and degree after
reduction at most $S-1$. All denominator factors other than
a possible factor at $x$ have orders less than $R$ since
$T+\ell(3J_*)<R$. After regularization, the content order is
at most $U+(S-1)(R-S)+R\le SR$, and the reduced degree is
at most $S$. This includes the case in which the regularizing
factor is needed only at a later cutoff. These statements for the
quotient follow by reducing the inverse of the remaining normalized
denominator, which is a nonzero constant modulo three.

For $j>J_*$ let $m=\lceil j/J_*\rceil$. Then
$q_j\le T+S+m\le R+m$, since $3J_*<3^S$ and $m<3^m$.
Use depth $R+m$ and rescale to depth $R$. Through degree $S$
all added coefficients have valuations at least
\[
 2j-2-R-(S+1)m>SR.
\]
Indeed $m\le 1+j/(SR)$, so the lower bound exceeds $SR$
already at $j=SR+1$ and increases with $j$ after this substitution.
The minimum among the first $S+1$ coefficients of the regularized
partial sum is therefore preserved. Let $r$ be the least index of
a nonzero coefficient of $G$, and $c$ its valuation.

\emph{Evaluation and the exceptional denominator.}
Take $s$ large enough that $s\ge q_2$. In the sum of the terms
with $q_j\le s$, also including $j=1$, evaluate at $X=n$.
The terms of degree greater than $r$ give an error of valuation
at least
\[
 (r+1)s+\inf_{j\ge2}\big(b_j-(r+2)q_j\big)
\]
apart from the fixed polynomial at $j=1$, which also contributes
an error of valuation at least $(r+1)s-O_x(1)$. This follows
by using the coefficient bound at depth $q_j$ and $s\ge q_j$.
For $q_j>s$ we have $3j\ge3^{s-T}$, so the omitted coefficients
through degree $r$ contribute an error of valuation greater than
$rs+c$ for all sufficiently large $s$. Indeed
$b_j-(r+1)q_j\ge2j-2-(r+1)(T+L(3j))$ grows at least linearly
in $j$ for fixed $x$. Thus the regularized partial sum at $n$
has valuation exactly $rs+c$.

If \eqref{eq:tern24centre} fails, \eqref{tern20:sum} implies that
some $j\le n$ with $q_j>s$ has
$v(F_j(n))\le(r-\eta)s+c$. Choose a maximizing $d\in S_j$
in $M_j(n)$. By \eqref{eq:tern24beta},
\[
 v(4n-d)\ge 3j-6\log_3(3j)-10-(r-\eta)s-c>s
\]
for all sufficiently large $s$. Hence
$Bd-4a\equiv4(Bn-a)\pmod{3^{s+1}}$ and $Bd-4a\ne0$.
Since $a$ is fixed and $d>0$, the multiplier $u$
in $Bd-4a=u3^s$ is positive for large $s$. In particular
$d\ge(4a+3^s)/B$. The function $y-6\log_3 y$ is increasing
for $y\ge6$, so replacing $3j$ by $d$ gives
\eqref{eq:tern24contact}. Subtract $\ell(d)$ and apply the
same argument to $y-7\log_3 y$ at large $y$ to obtain the bound on
$T(n)$ whenever the valuation law fails. In particular this
applies at every zero.
\end{proof}

For instance, if $a,B$ are fixed as in Theorem~\ref{th:tern24centre},
$Bn=a+3^s m$, $3\nmid m$ and $\log_3 m=o(3^s)$ as $s$ tends
to infinity through positive integers with $m>0$, no sufficiently
large member is a solution. Indeed $T(n)\le\log_3(4n)$.
This includes even $B$ and does not bound the number of nonzero
digits of $m$. The argument bounds the order of the first nonzero
coefficient. It does not give a uniform threshold in the rational
centre, or rule out zeros with arbitrarily deep contacts.

\begin{corollary}\label{cor:tern24poles}
For the seven initial denominator indices the constants are explicit.
Write $s=v(4n-d)$ and take $c_d$ from the table.
\[
\begin{array}{c|rrrrrrr}
 d&3&5&6&7&9&10&11\\ \hline
 c_d&4&4&5&8&11&10&11
\end{array}
\]
For $n\ge2$, $s>c_d$ and $T(n)\le3^{s-1}$ one has
$e(n)=c_d-s$. In particular these indices do not solve the
ternary equality.
\end{corollary}

\begin{proof}
At $x=d/4$, multiply by $X-x$. The valuation at $x$ of the
resulting term for $2\le j\le6$ is obtained by deleting
$4X-d$ from $Q_j$, dividing by four and substituting $x$,
taking the regularized term to be zero if $d\notin S_j$. The minimum valuation occurs
uniquely at $j=\lfloor d/3\rfloor+1$ and gives the displayed row.
These rational operations are reproduced in \path{ternary_centres.py}.

For $2\le j<3^{s-1}$ use the ball at $x$ of depth $q=L(3j)\le s$.
All factors other than the possible $4X-d$ have order below $q$,
by the ordinary size of the distances between distinct indices.
Multiplication by $X-x$ raises the content bound $b_j-q$ to $b_j$.
Thus the regularized value at $n$ differs from its constant term
by a quantity of valuation at least $b_j+s-q\ge s$. Here
$b_j\ge L(3j)$ follows from $b_j\ge j$ and $L(3j)\le j$.
The term at one is divisible by $3^s$ after regularization.
For $j\ge7$ we have $b_j\ge2j-2\ge12$. Finally,
if $3^{s-1}\le j\le n$ then $j\ge81$ and
\[
 v((n-x)F_j(n))\ge s+2j-2-3^{s-1}-\ell(3j)\ge s .
\]
The unique minimum therefore survives in the full regularized
sum. Removing $n-x$ gives the assertion.
\end{proof}

\begin{corollary}\label{cor:tern24pattern}
Let $w_3(N)$ denote the number of nonzero balanced ternary digits
and $l_3(N)$ the greatest length of a consecutive nonzero string
whose signs are constant or alternate. Every $n\ge2$ with
$e(n)\ge768$, in particular every further solution, satisfies
the following bounds simultaneously.
\[
\begin{array}{c|rrrrrrrr}
 B&1&5&7&11&13&17&19&23\\ \hline
 w_3(Bn)\ge&495&485&501&500&486&494&486&480\\
 l_3(Bn)\ge&5&6&6&6&5&6&6&6
\end{array}
\]
\end{corollary}
\begin{proof}
In the tail case of Corollary~\ref{cor:digits768} we have
$u-L(d)\ge1070$ for a contact of depth at least $u$.
The balanced digit argument in Theorem~\ref{th:tern24count}
gives a string of length at least $u-L(Bd)\ge1067$.
In the other case take the $1727$ pairs $(a,s)$ from the
certificate of Corollary~\ref{cor:digits768}. Start at $z=Ba$
and repeat $s$ times the assignment
$\epsilon=((z+1)\bmod3)-1$, $z\gets(z-\epsilon)/3$.
These are exactly the first $s$ balanced digits of every $Bn$
with $n\equiv a\bmod3^s$, since at each step one loses just
one power of three in the congruence. Count the nonzero digits
and the longest string of either type in that prefix.
The two separate minima over all pairs, computed by
\path{ternary_patterns.py} from the same polynomial and lift,
are the two rows displayed above. Higher digits cannot decrease
either statistic.
\end{proof}

\subsection{A joint restriction on several ternary solutions}

The previous arguments extract information from the summands of
\eqref{tern20:sum} near a single integer. To compare several
hypothetical solutions, we first separate a regular series from
the simple fractions. The regular series will reduce to a nonzero
constant, which makes divided differences useful even when different
indices dominate at different points.

Fix $\epsilon\in\{-1,0,1\}$ and write $n=3L+\epsilon$ with
$L\ge1$. Here $L$ is an integer variable, distinct from the digit
length function above. Put $g_L=(4L)!/(L!)^4$ and define
\[
\begin{array}{c|ccc}
 \epsilon&M_\epsilon(X)&\kappa_\epsilon&\mu_\epsilon\\ \hline
 -1&4X-2&3&4\\
  0&1&3&5\\
  1&(1+3X)^4&1&3
\end{array}
\]
We claim that for all positive integers $L$,
\begin{equation}\label{eq:mixed24}
 \frac{M_\epsilon(L)D(3L+\epsilon)}
 {(-1)^L g_L L^{\kappa_\epsilon}3^{\mu_\epsilon}}
 =P(L)+\sum_{i\in I}\frac{c_i}{4L-i},\qquad
 I=\{i\ge1:4\nmid i\},
\end{equation}
where $P\in\Z_3\langle X\rangle$ reduces coefficientwise to
$2,1,1$ for $\epsilon=-1,0,1$, respectively. Its coefficients
tend to zero in the $3$-adic metric. The constants $c_i$ depend
on $\epsilon$ and satisfy
\begin{equation}\label{eq:ivpolebound}
 \lambda_i:=v(c_i)\ge1,\qquad
 \lambda_i\ge\max(2i,\,3i-19-7\log_3 i)\quad(i\ge20).
\end{equation}
The normalizing factors in \eqref{eq:mixed24} preserve the zero
set on this domain.

\smallskip\noindent\emph{The factorial ratio.}
For $N\ge0$ set $U(N)=\prod_{k=0}^{N-1}(1+3k)(1+3k/2)$.
Extraction of multiples of three gives
\[
 W(L):=\frac{g_{3L}}{g_L}=\frac{U(4L)}{U(L)^4}.
\]
This extends to a restricted series congruent to one modulo three.
Indeed the logarithm of $U(N)$ is
\[
 \sum_{r\ge1}\frac{(-1)^{r+1}3^r(1+2^{-r})}{r}
        \sum_{k=0}^{N-1} k^r .
\]
Expand $k^r$ integrally in the falling factorials
$k^{\underline a}=k(k-1)\cdots(k-a+1)$. Summing each gives
$N^{\underline{a+1}}/(a+1)$, so the coefficient orders in the
$r$th summand are at least
$r-v(r)-\lfloor\log_3(r+1)\rfloor$. This tends to infinity and
is positive, by inspection for $r\le3$ and
$2\log_3(r+1)<r$ thereafter. Exponentiation preserves the asserted
convergence since $v(k!)\le k/2$.

With $\delta=1$ for $\epsilon=-1$ and zero otherwise,
\eqref{tern20:sum} gives the left side of \eqref{eq:mixed24} as
\[
 \frac{U_\epsilon(L)}{[3(4L-1)]^\delta}
             \sum_{j\ge1}F_j(3L+\epsilon).
\]
In fact cancellation in $(-1)^{\epsilon+1}M_\epsilon(L)C(3L+\epsilon)/
(g_L L^{\kappa_\epsilon}3^{\mu_\epsilon})$ gives
\[
\begin{aligned}
 U_{-1}(X)&=\frac{(3X-2)(3X-1)^4 W(X)}
   {4\prod_{r\in\{1,2,4,5\}}(12X-r)},\\
 U_0(X)&=-\frac{(3X-1)W(X)}{4(12X-1)(12X-2)},\\
 U_1(X)&=(1+3X)^4(12X+1)W(X).
\end{aligned}
\]
All three are restricted series reducing to units. In the first
case $F_1(3L-1)=6(4L-1)$ cancels the extra denominator.
Consequently the $j=1$ term alone gives the asserted reduction
of $P$ once all other regular terms are shown divisible by three.

\smallskip\noindent\emph{The simple fractions.}
For $j\ge2$ write
\[
 F_j(x)=R_j(x)+\sum_{d\in S_j}\frac{a_{j,d}}{4x-d}
\]
with polynomial part $R_j$. Its coefficients have order at least
$\gamma_j=3j-2-V(3j)$, since the leading coefficient of $Q_j$
is a unit. Moreover
\[
 v(a_{j,d})\ge\beta_j
 =b_j+V(m_j)+V(j-1-m_j).
\]
To see this, cancel $4x-d$ and evaluate at $x=d/4$.
The other denominators have product of order at most
$V(3j-4)-V(m_j)$, by restoring the omitted distances to
$4,8,\ldots,4m_j$ as in \eqref{eq:tern24beta}. The consecutive
factors in $W_j,H_j$ give exactly the lower bounds used there,
since $d/4\in\Z_3$. These estimates do not require evaluation
of an infinite sum at a pole.

Put $x=3X+\epsilon$. When $3\nmid d-4\epsilon$, the inverse of
$4x-d$ is a restricted integral series by geometric expansion.
Otherwise $4x-d=3(4X-i)$ for $i=(d-4\epsilon)/3\in I$.
Indeed $4\nmid d$, and if $\epsilon=1$ the first possible $d$
is seven. Always $i\le j+1$, and for $\epsilon=-1$ we have
$i\ge3$. In this last case the two denominator factors separate by
\[
 \frac{1}{(4X-1)(4X-i)}
 =\frac{1}{i-1}\left(\frac{1}{4X-i}-\frac{1}{4X-1}\right).
\]
For any $E\in\Z_3\langle X\rangle$ we split
$E(X)/(4X-i)$ into $E(i/4)/(4X-i)$ and a restricted integral
series. Indeed division of $X^k-(i/4)^k$ by $4X-i$ gives an
integral polynomial of coefficient norm at most one. This operation
preserves every common lower bound on coefficient orders.

Thus after multiplication by $U_\epsilon$ and all divisions, the
regular and polar parts from $R_j$ have orders at least
$\gamma_j-1$, and those from the fractions have orders at least
\[
 \beta_j-2-\lfloor\log_3 j\rfloor ,
\]
since $i-1\le j$ in the two-factor case.
Both bounds are positive and tend to infinity. For the first use
$\gamma_2=2$ and $\gamma_j\ge 3j/2-2$. For the second use
$\beta_2,\beta_3,\beta_4=3,4,5$, respectively, and
$b_j\ge2j-2$ for $j\ge5$ as above.
For $19\le j\le41$ the minimum of
$\beta_j-2j-\lfloor\log_3 j\rfloor$ is six, by substitution of
$V(t)=\sum_{a\ge1}\lfloor t/3^a\rfloor$.
For $j\ge42$, \eqref{eq:tern24beta} gives
\[
 \beta_j-2-\lfloor\log_3 j\rfloor
 \ge 3j-12-6\log_3 2-7\log_3 j\ge2j+2,
\]
the last comparison holding at $42$ and increasing thereafter.
For $i\ge20$ a contribution can only come from a fraction with
$j\ge i-1$. This gives the bound $2i$ in \eqref{eq:ivpolebound}.
The other bound follows by using the first inequality in the
last display for all $j\ge19$ and its monotonicity.
Finally $v(4L-i)\le\log_3(4L+j+1)$ on each such term at a fixed
positive $L$, so the splitting and regrouping converge there.
This proves \eqref{eq:mixed24} and \eqref{eq:ivpolebound}.

\begin{theorem}\label{th:mixed24}
Suppose that $m\ge1$ distinct positive integers $L_1,\ldots,L_m$
satisfy $D(3L_a+\epsilon)=0$. Set
\[
 h_i(L)=v(4L-i),\qquad
 \sigma_i=\sum_{a=1}^m h_i(L_a)-\lambda_i ,
\]
taking $\sigma_i=-\infty$ for $c_i=0$. There is a set $J\subset I$
of exactly $m$ distinct indices such that
\begin{equation}\label{eq:mixed24demand}
 \sigma_i\ \ge\ \sum_{\substack{j\in J\\ j\ne i}}v(i-j)
 \qquad(i\in J).
\end{equation}
In particular
\[
 \max_{i\in I}\sigma_i\ge v((m-1)!),\qquad
 \sum_{i\in J}\sigma_i\ge 2\sum_{k=0}^{m-1}v(k!).
\]
More precisely, for any monic $B\in\Z_3[X]$ of degree $m-1$,
$\max_i(\sigma_i-v(B(i)))$ is nonnegative. If positive,
it is attained at least twice. Only finitely many indices
can enter these tests. For $i\ge20$ it suffices to retain
\[
 \max(2i,3i-19-7\log_3 i)\le m\log_3(4\max_a L_a+i).
\]
\end{theorem}

\begin{proof}
The stated cutoff follows from \eqref{eq:ivpolebound} and
$h_i(L_a)\le\log_3(4L_a+i)$.
In particular $\sigma_i$ tends to $-\infty$. Put $x_a=4L_a$
and apply the functional
\[
 \mathcal L(f)=\sum_{a=1}^m
     \frac{f(x_a)}{\prod_{b\ne a}(x_a-x_b)}
\]
to $B(X)$ times the right side of \eqref{eq:mixed24} with
$L=X/4$, evaluated only at the indicated points. Its value is zero.
The functional annihilates degrees below $m-1$, takes $X^{m-1}$
to one and sends every integral restricted series into $\Z_3$.
Indeed for a polynomial it takes the coefficient of $X^{m-1}$
in the remainder modulo the monic $\prod_a(X-x_a)$ by Lagrange
interpolation. Continuity at the fixed points gives the series
assertion. Consequently $\mathcal L(B(X)P(X/4))$ is a unit.

The polynomial part of $B(X)/(X-i)$ has degree at most $m-2$,
with the zero polynomial allowed. The remaining term gives
\[
 \mathcal L\!\left(\frac{c_i B(X)}{X-i}\right)
     =\frac{(-1)^{m-1}c_iB(i)}{\prod_a(x_a-i)} .
\]
This follows by partial fractions of $1/\prod_a(X-x_a)$ at
$i$. Its valuation is $v(B(i))-\sigma_i$. The tail converges
at every evaluation point, so these terms must sum to a unit.
This proves the maximum assertion by the ultrametric inequality.

There are at least $m$ indices with nonnegative $\sigma_i$.
Otherwise one could make $B$ vanish at all of them and multiply
by a power of $X$ to reach degree $m-1$. Among sets of size $m$
of these finitely many indices choose $J$ maximizing
\[
 \sum_{i\in J}\sigma_i-\sum_{i<j,\ i,j\in J}v(i-j).
\]
For $i\in J$ put $B(X)=\prod_{j\in J\setminus\{i\}}(X-j)$.
Some index $k$ outside $J\setminus\{i\}$ has
$\sigma_k-v(B(k))\ge0$. By maximality, replacing $i$ by $k$
cannot improve the displayed expression. Hence
$\sigma_i-v(B(i))\ge0$, proving \eqref{eq:mixed24demand}.

To get the first numerical bound, choose successively a most
populous residue subclass of $J$ at each depth, starting with
all of $J$ and refining the preceding choice. The selected
index shares its class modulo $3^b$ with at least
$\lceil m/3^b\rceil-1=\lfloor(m-1)/3^b\rfloor$ others.
Sum over $b$. For the second bound order $J$ as $i_1,\ldots,i_m$.
The determinant of $(\binom{i_a}{k})_{1\le a\le m,\,0\le k<m}$
is an integer equal to the Vandermonde product divided by
$\prod_{k=0}^{m-1}k!$, by the leading coefficients of the columns.
Now sum \eqref{eq:mixed24demand}.
\end{proof}

The test with a monic polynomial is sharp as a test of nonnegativity.
If a set $J$ satisfies \eqref{eq:mixed24demand}, interpolation at $J$
gives $1=\sum_{i\in J}B(i)/\prod_{j\in J\setminus\{i\}}(i-j)$,
so one summand has nonpositive valuation. Thus such a set is also
sufficient for the nonnegative maximum for every $B$. This does
not imply cancellation in \eqref{eq:mixed24}, or existence of zeros.
For two hypothetical solutions, for instance, the choice $B=X-i$
forces another index $j$ with
$h_j(L_1)+h_j(L_2)\ge\lambda_j+v(j-i)$ even if the largest
individual scores at the two arguments differ.

\section{Interval products and Cartier operators for Ap\'ery sums}\label{sec:apery}

\subsection{Exact evaluation at large prime-power indices}
Let $p\ge5$ be prime, $\delta=\mathbf1_{p=5}$, and $s\ge0$ integral. Define
\[
 A_s(N)=\sum_{k=0}^N\binom Nk^2\binom{N+k}k^s,
\]
\[
 E_j(s)=p^{-3j}\big(A_s(p^j)-A_s(p^{j-1})\big),\qquad
 \Delta_b(s)=E_{b+1}(s)-E_b(s).
\]
Here $j,b\ge1$. We first give a polynomial-time evaluation at fixed
$p$, then a candidate proof of the bound $v_p(\Delta_b(s))\ge2b-\delta$
at every height, followed by independent finite checks to one further
digit for all exponents.

\begin{proposition}\label{gn:interval}
For $h\ge0$ and $R\ge1$, the residue $A_s(p^h)\bmod p^R$ can be computed in
$O((1+hpR^2)(1+\log(s+1)))$ operations in $\mathbb Z/p^R\mathbb Z$, including inversion of units.
\end{proposition}
\begin{proof}
Put $N=p^h$ and $z_k=N/k$ for $1\le k<N$. The product formulas for binomial coefficients give
\[
 \binom Nk^2\binom{N+k}k^s=z_k^2(1+z_k)^s
 \prod_{i=1}^{k-1}(1-z_i)^2(1+z_i)^s.
\]
Use triples with associative multiplication
\[
 (B,A,C)(B',A',C')=(BB',A+BA',CC'),\qquad
 M(z)=\big((1-z)^2(1+z)^s,z^2(1+z)^s,(1+z)^s\big).
\]
The neutral element is $(1,0,1)$. If the ordered product over $1\le k<N$ of $M(z_k)$ equals $(B,A,C)$, then $A_s(N)=1+A+2^s C$. Indeed, the two endpoint terms are $1$ and $\binom{2N}N^s$, and $\binom{2N}N=2\prod_{1\le i<N}(1+N/i)$.

For $0\le j\le h$ form the triple of restricted series
\[
 P_j(X)=\prod_{k=1}^{p^j-1}M\left(\frac{p^h}{p^jX+k}\right).
\]
Then $P_0$ is the neutral element. Separating endpoints divisible by $p^{j-1}$ from the interiors of the successive subintervals gives, in the indicated order,
\[
 P_j(X)=P_{j-1}(pX)\prod_{a=1}^{p-1}
 \left[M\left(\frac{p^{h-j+1}}{pX+a}\right)P_{j-1}(pX+a)\right].
\]
For each $k$ the argument of $M$ is $(p^h/k)\sum_{i\ge0}(-p^jX/k)^i$. Since $v_p(k)<j$, its coefficient of degree $i$ is divisible by $p^{i+1}$. Thus every degree-$i$ coefficient of every component of $P_j$ is divisible by $p^i$. Truncation modulo $X^R$ remains exact modulo $p^R$ even after a subsequent substitution $X\mapsto pX+a$, because every discarded coefficient already vanishes modulo $p^R$. We need $P_h(0)$. Horner substitution and schoolbook multiplication cost $O(R^2)$ operations per step, and binary powering costs $O(1+\log(s+1))$ products. There are $O(hp)$ steps.
\end{proof}

\subsection{The bound at arbitrary height}

\begin{proposal}\label{thm:g2c}
For every prime $p\ge5$, every $b\ge1$ and
every integer $s\ge0$,
\[
                         v_p(\Delta_b(s))\ge2b-\delta .
                         \tag{G2.0}\label{gn:allheight}
\]
\end{proposal}
\begin{proof}[Proposed argument]
We retain the first two corrections when
passing between blocks of consecutive indices. The first correction
is independent of the exponent apart from a scalar. To bound it we
use the case $s=0$, where Vandermonde evaluates the whole sum.

\paragraph{Complete blocks.}
Write $v=v_p$. Let $e_\nu(x)=x^{-\nu}$ on the units
of $\mathbb Z_p$ and zero elsewhere. For $L\ge1$ write $Q=p^L$,
$T_L f(x)=\sum_{0\le u<Q}f(Qx+u)$, $T=T_1$ and $T_0=1$ as an
operator. Thus $T_L=T^L$. Put
\[
 P_L=Q^{-1}T_L e_2,\qquad Z_L=P_{L+1}-P_L.
\]
We first establish
\[
 T_L e_4\in p^{L-\delta}\mathbb Z_p,\quad
 T_L e_3\in p^{2L-\delta}\mathbb Z_p,\qquad
 P_L,\ p^{-2L+\delta}Z_L\in\mathbb Z_p\langle x\rangle .
 \tag{G2.1}\label{gn:powerblocks}
\]
Here the last ring consists of power series with integral coefficients
tending to zero. Both series are invariant under $x\mapsto-1-x$ and
$TP_L=pP_{L+1}$. To prove the estimates, write
$F_\nu=(T_L e_\nu)(0)$. The sum of any inverse powers of the units
modulo $p^L$ is divisible by $p^{L-1}$, by lifting from $p$ one digit
at a time. Each lift multiplies the old sum by $p$ modulo the new
modulus, by first-order expansion and $p\mid\sum_{u<p}u$.
Unit rescaling gives $v(F_2)\ge L$ and $v(F_4)\ge L-\delta$.
Reflection $u\mapsto Q-u$ gives $2F_3\equiv-3QF_4\bmod Q^2$.
Expanding in $Qx$ proves the first two estimates and gives
\[
 P_L(x)=F_2/Q-2F_3x+3QF_4x^2+Q^2 R_L(x),\qquad
 R_L\in\mathbb Z_p\langle x\rangle .
\]
The degree-$j$ coefficient in the remainder $Q^2R_L$ is divisible
by $p^{(j-1)L}$ for $j\ge3$. Since
$P_{L+1}(0)=p^{-1}\sum_{u<p}P_L(u)$, the constant terms agree
modulo $p^{2L-\delta}$. For degrees one through three use
$p\mid\sum_{u<p}u^j$ and for higher degrees use the coefficient bound.
This proves \eqref{gn:powerblocks}.

Write $H_\nu(k)=\sum_{a=1}^k e_\nu(a)$ and $H=H_1$. The functions
$H,H_2$ are $1$-Lipschitz by complete blocks. Their extensions satisfy
$H(-1-x)=H(x)$ and $H_2(-1-x)=-H_2(x)$ by the difference equations.
Reflection gives
\[
 H(p^Lx)\in p^{2L}\mathbb Z_p,\qquad
 H_3(p^Lx)\in p^{2L-\delta}\mathbb Z_p .
\]
For the first assertion pair $u$ and $p^Lx-u$ in the unit sum
and use the inverse-square estimate. The second follows by blocks.
It suffices throughout to check the identities on nonnegative integers
and use continuity where an extension is asserted.

Define
\[
 S_L(x)=p^{-L}H_2(p^Lx)=\sum_{a=0}^{x-1}P_L(a),\qquad
 J(x)=H(px)/(p^2x^2),\qquad R(x)=S_1(x)/x .
\]
These quotients extend to restricted integral series.
Both $J$ and $R$ are even and constant modulo $p^{2-\delta}$.
For the details, discrete summation of $a^j$ loses at most
$\lfloor\log_p(j+1)\rfloor$ powers in the polynomial coefficients.
Indeed expand in $k!\binom ak$ and replace each summand by
$k!\binom{x}{k+1}$. For $S_L$ apply this to the expansion of $P_L$
above. For $H(px)$ sum the series
$\sum_{j\ge0}(-p)^jF_{j+1}a^j$ with $Q=p$.
The constant and linear terms are divisible by $p^2$.
For $j=2,3$ use the estimates for $F_3,F_4$. For $j=4$ use
$p\mid F_5$ and for $j\ge5$ use $j-\lfloor\log_p(j+1)\rfloor\ge4$.
Evenness of $H(px)$ and oddness of $S_L$ follow by reflection, so
the apparent poles are removable. These estimates also show that
$J$ modulo $p^{4-\delta}$ has degree at most four for $p>5$ and
at most two for $p=5$. In the latter case use
$5\mid F_6$ and $25\mid F_5$ by reflection. In the former case
the only extra possible loss at $j=6,p=7$ is absorbed by $7\mid F_7$.

For $i\ge1$ write $a_i=2i-\delta$, $Y_i=Z_i/p^{a_i}$ locally in
this subsection, and put $a_0=0$, $Z_0=Y_0=P_1$. The primitive
$B_i(x)=(S_{i+1}(x)-S_i(x))/p^{a_i}$ for $i\ge1$ is an odd
integral restricted series. Its linear term is zero, since
\[
 \frac{B_i(p^L)}{p^L}=\frac{Z_{i+L}(0)}{p^{a_i}}\longrightarrow0.
\]
Modulo $p$ we have $B_i(x)=\lambda_i x^3$ for some $\lambda_i$.
Modulo $p^2$ its degree is at most five for $p>5$ and three at five.
Indeed, for $j\ge3$ in $P_i$ the lower bound after division and
summation is
\[
 (j-3)i+\delta+v((j+1)F_{j+2})-\lfloor\log_p(j+1)\rfloor .
\]
Use the same bound at $i+1$. The cubic term in the summand uses
$p\mid F_5$, and at $p=5$ the quartic term uses $5\mid F_6$.
The bounds for $j\ge5$ are at least two.
Consequently $Y_i(x)=B_i(x+1)-B_i(x)$ reduces to
$\lambda_i((x+1)^3-x^3)$ modulo $p$.

For $s=0$ put $c_j=\frac12\binom{2p^j}{p^j}$. Vandermonde gives
$A_0(p^j)=2c_j$. The identity
$c_j=\prod_{0<u<p^j}(1+p^j/u)$ gives $c_j\equiv1\bmod p$.
Since $\prod_{0<u<p^j}(1-p^j/u)=1$, division of successive levels gives
\[
 \frac{c_j}{c_{j-1}}=
 \prod_{\substack{0<u<p^j\\p\nmid u}}(1-p^{2j}/u^2)
 =1-p^{3j}P_j(0)+O(p^{5j-\delta}).
\]
The second elementary symmetric sum of the inverse squares is
$(F_2^2-F_4)/2$ and terms of order three or higher suffice trivially.
Thus $E_j(0)=-2c_{j-1}P_j(0)+O(p^{2j-\delta})$, proving
\eqref{gn:allheight} for $s=0$.

\paragraph{Weighted descent.}
Set $c=s-2$, $d=s+2$, $B=(c^2H^2-dH_2)/2$. For $0\le k<p^h$ put
\[
 W_h(k)=\prod_{u=1}^k(1-p^h/u)^2(1+p^h/u)^s,\quad
 C_h(F)=\sum_{k=0}^{p^h-1}W_h(k)F(k),\quad V_h=p^{-h}C_h .
\]
For $h\ge1$ cancellation of multiples of $p$ gives
\[
 W_h(k)=W_{h-1}(\lfloor k/p\rfloor)
 \big(1+cp^h H(k)+p^{2h}B(k)+O(p^{3h})\big).
 \tag{G2.2}\label{gn:Wtransfer}
\]
If $T_LF$ takes values in $p^{u(L)}\mathbb Z_p$, repeated substitution
of the parent weight yields
\[
 C_h(T_LF)\in (T_{L+h}F)(0)+
                \sum_{r=1}^h p^{r+u(L+h-r)}\mathbb Z_p .
 \tag{G2.3}\label{gn:descent}
\]
A $1$-Lipschitz function permits $u(L)=L-1$ by lifting complete
blocks. We may take $u(L)=L$ for a function odd under $x\mapsto-1-x$,
by reflection. This also holds when the function at $x$ is an odd
function of $x+1$ vanishing on nonunits of $x+1$. More generally
it holds if $\sum_{a=0}^{p-1}F(a)\equiv0\bmod p$ and
$F(x+p^Lt)\equiv F(x)+p^LtF'(x)\bmod p^{L+1}$ for $L\ge1$
with integral $F'$. All restricted integral series, and products
of these with the $e_\nu,H,H_2$ and their translates, have this
property of linear approximation. For $H,H_2$ this follows on
each class $x=pz+a$ by adding the $a$ final terms to
$p^2z^2J(z)$ and $pS_1(z)$ respectively. For instance the
nonlinear coefficients in $pS_1(z)$ are divisible by $p^2$.

We will use
\[
                      C_{j-1}(Te_3)=O(p^{2j-\delta}).
\]
In fact $T_Le_3/p^{2L-\delta}$ is an integral restricted series
odd under $x\mapsto-1-x$, by the expansion in \eqref{gn:powerblocks}.
In descending $C_h(T_Le_3)$ with $h+L=j$, the linear error in
\eqref{gn:Wtransfer} gains $h$ further powers from
$C_{h-1}(T(H\,T_Le_3/p^{2L-\delta}))$ by reflection.
The quadratic error already suffices. The terminal value satisfies
the same bound. The shift $e_3(x+1)$ has identical complete blocks.

\paragraph{Reduction of the normalized difference.}
Define $K(x)=H(x+1)/(x+1)^2$, taking $K(px+p-1)=J(x+1)$ on
the class where the denominator is divisible by $p$. Write
\[
 D_0(x)=TK(x)=J(x+1)+\sum_{a=1}^{p-1}
 \frac{p^2x^2J(x)+\sum_{u=1}^a(px+u)^{-1}}{(px+a)^2}.
\]
We show
\begin{equation*}
 \Delta_b(s)\equiv V_b(P_1)-V_{b-1}(P_1)
       +c\big(C_b(D_0)-C_{b-1}(D_0)\big)
               \pmod {p^{2b-\delta}} .
 \tag{G2.4}\label{gn:reduction}
\end{equation*}
Use $N=p^j$, $n=N/p$. The summand at $k>0$ is
$(N/k)^2(1+N/k)^s W_j(k-1)$. For unit $k$, division by $N^3$
and \eqref{gn:Wtransfer} give, on summing,
\[
 V_{j-1}(P_1)+c C_{j-1}(T K_{\rm u})+
             O(p^{2j-\delta}),
\]
where $K_{\rm u}$ is $K$ restricted to units of $x+1$ and zero
elsewhere. Here the first correction uses
$s/k^3+c H(k-1)/k^2=2/k^3+cH(k)/k^2$. The next correction is
$p^j C_{j-1}(TF)$ with
\[
 F(x)=B(x)e_2(x+1)+scH(x)e_3(x+1)+\binom s2 e_4(x+1).
\]
By \eqref{gn:descent} this suffices at five. For $p>5$ its sum
modulo $p$ vanishes. Indeed $\sum H_2(k-1)/k^2=(F_2^2-F_4)/2$,
and reflection gives $2\sum H(k-1)/k^3=-F_4\bmod p$ over
$1\le k<p$. For $\sum H(k-1)^2/k^2$ it remains to check
$A=\sum_{a<b<k<p}1/(abk^2)=0\bmod p$, with positive indices.
The binomial identity
\[
 \sum_{k=1}^{m}(-1)^{k-1}\binom mk
 \frac{\prod_{a<k}(1+t/a)}{k}
      =\frac{1-\prod_{a\le m}(1-t/a)}{t}
\]
follows from Vandermonde. Divide by $m$, sum for $1\le m<p$
and take $[t^2]$. The left side is $-A\bmod p$ by
$\sum_{m=k}^{p-1}\binom mk/m=\binom{p-1}k/k$. The right side
is $A$ plus the fourth elementary symmetric sum of the inverse
units, which vanishes since $p>5$.

For an aligned index $k=p\ell$, $1\le\ell\le n$, subtract the
parent summand and divide by $N^3$. Put $z=n/\ell$. The result is
\[
 W_{j-1}(\ell-1)(1+z)^s
 \left(cJ(\ell)+z\,L(\ell)\right)+O(p^{2j-\delta}),
 \qquad L(x)=\tfrac12(c^2p^3x^3J(x)^2-dR(x)).
\]
Indeed the ratio before subtraction is the unit product in
\eqref{gn:Wtransfer} through $k$. Its cubic coefficient in $N$
is a linear combination of $H^3,HH_2,H_3$ at $k$, with denominators
dividing six. It has order at least $2v(k)-\delta$.
The quartic coefficient has order at least $v(k)-\delta$ by
\eqref{gn:powerblocks}, since denominators divide $24$.
After multiplication by $z^2/N^3$ these bounds suffice, as do
all terms of degree at least five. The constant in $z$ in the
displayed answer completes $K_{\rm u}$ to $K$.

Every remaining term is a constant multiple of
\[
 G_h=\sum_{\ell=1}^{p^h}W_h(\ell-1)(p^h/\ell)^r A(\ell),
 \quad h=j-1,\quad r\ge1,\quad A=J\ \text{or}\ L.
\]
Here $A(x)=A(0)+p^{2-\delta}x^2A_1(x)+p^3x^3A_2(x)$
with $A_1,A_2$ even integral restricted series.
We have $G_b-G_{b-1}=O(p^{2b-\delta})$. Unit indices suffice
termwise when $r\ge2$. For $r=1$ the even part gains $b$ powers
by reflection in \eqref{gn:descent}, and the odd part gains at least
$b-1$ in addition to its factor $p^3$. At $\ell=pu$ the change in
the weight has order at least $\min(b+2v(\ell),2b)$ by
\eqref{gn:Wtransfer}, enough with $(p^b/\ell)^r$.
The change $A(pu)-A(u)$ suffices termwise for $r\ge2$.
At $r=1$ the even part divided by $u$ is $p^{2-\delta}$ times
an odd $1$-Lipschitz function of $u$. Summing over $u=1,\ldots,p^{b-1}$
gains $b-1$ powers by reflection, including the zero residue
where that function vanishes modulo $p^{b-1}$. Explicitly, for an odd $1$-Lipschitz function $\phi$ with
$\phi(0)=0$, the sum of $\phi(x+1)$ over a complete block of length
$p^L$ vanishes modulo $p^L$ by pairing opposite residues. The odd part divided
by $u$ gains at least $b-2$ powers besides $p^3$.
This proves \eqref{gn:reduction}.

\paragraph{The remaining scalar obstruction.}
Set $D_1=T(D_0+HP_1)-D_0$ and $D_{i+1}=T(D_i+H Z_i)$ for $i\ge1$.
The $D_i$ are independent of $s$. We prove successively
\begin{align*}
 D_i&\in p^{a_i}\mathbb Z_p\langle x\rangle,\\
 T\big(B Z_i+c^2 H D_i\big)&\in p^{a_i+1}\mathbb Z_p\langle x\rangle .
 \tag{G2.5}\label{gn:induct}
\end{align*}
For the second line we also need the gain of one power under each
further complete summation, as supplied by \eqref{gn:descent} for
the normalized summand.

Here is the descent connecting the two lines. For $h\ge1$,
\eqref{gn:Wtransfer} gives
\begin{align*}
 V_h(Z_i)+cC_h(D_i)
 &=V_{h-1}(Z_{i+1})+c C_{h-1}\big(T(D_i+H Z_i)\big)\\
 &\quad+p^hC_{h-1}\big(T(BZ_i+c^2HD_i)\big)
       +O(p^{2h+a_i}),
\end{align*}
where at $i=0$ one must additionally put $V_{h-1}(P_1)$
on the right, since $TP_1/p=P_1+Z_1$.
At the first step in \eqref{gn:reduction} this additional term
cancels, and subtraction of $c C_{b-1}(D_0)$ leaves $D_1$.
Once both lines of \eqref{gn:induct} hold at a level $i$,
the last line of the descent vanishes modulo $p^{2b-\delta}$
when $h+i=b$. If the first line is known through $i$ and the
second through $i-1$, apply the descent at $b=i+1$, ending with
$h=1$. We obtain
\[
 \Delta_{i+1}(s)\equiv cD_{i+1}(0)
   +p^{a_i+1}\sum_{a=0}^{p-1}\big(B(a)Y_i(a)+c^2H(a)X_i(a)\big)
          \pmod {p^{a_{i+1}}},
 \qquad X_i=p^{-a_i}D_i.
 \tag{G2.6}\label{gn:last}
\]
The terminal $Z_{i+1}(0)$ has the required order already.

For $i=0$, $X_0=D_0$ and $Y_0=P_1$ are constant modulo $p$.
Equation \eqref{gn:last} with $s=0$ first implies $D_1(0)=0\bmod p$.
But $D_1(0)\equiv Y_0(0)-X_0(0)\bmod p$ since
$\sum_{a<p} H(a)\equiv1$. Also
$\sum H_2(a)\equiv0$ and $\sum H(a)^2\equiv-2$ modulo $p$,
by reversing the sums of the first differences.
Thus the sum in \eqref{gn:last} vanishes modulo $p$ for every $s$.
This proves the second line at zero and, again by $s=0$, gives
$D_1(0)\equiv0\bmod p^{a_1}$.

We give the coefficient control needed to continue. Each $X_i$ for
$i\ge1$ will have degree at most two modulo $p$ and at most four
modulo $p^2$ (at most three modulo $25$). For $D_1$, first observe
that $D_0$ is constant modulo $p^{2-\delta}$. The only possible
linear term modulo $p^2$ for $p>5$ has coefficient
\[
 -p\sum_{a=1}^{p-1}
 \left(\frac{H_2(a)}{a^2}+\frac{2H(a)}{a^3}\right)\equiv0\bmod p^2
\]
by reflection and the inverse-fourth sum. The coefficient of $x$
in $T(D_0+HP_1)$ vanishes modulo $p^2$ since at $px+a$ the
linear term of $H$ is $-pxH_2(a)$, and $\sum H_2(a)\equiv0$.
All higher coefficients are divisible by $p^2$.
For the degree restrictions, in the formula for $D_0$ expand the unit
denominators geometrically. For $p>5$ use $J$ constant modulo $p^2$,
of degree at most two modulo $p^3$ and at most four modulo $p^4$,
by the estimates for its discrete sum above. At five use its bounds
through $p^3$. Thus $D_0$ has degree at most two modulo $p^{a_1+1}$
and at most four (three at five) modulo $p^{a_1+2}$.
The same bounds apply to $T(D_0+HP_1)$, using
$H(px+a)=p^2x^2J(x)+\sum_{u=1}^a(px+u)^{-1}$.
This proves the coefficient assertion at $i=1$.

For the inductive step, let $i\ge1$ and abbreviate $X=X_i$,
$Y=Y_i$. Then $p^{-a_i}D_{i+1}=T(X+HY)$. As $Y$ reduces to
$\lambda_i((x+1)^3-x^3)$, discrete summation by parts gives
\[
 \sum H_2(a)Y(a)\equiv0,\qquad
 \sum H(a)Y'(a)\equiv0\pmod p .
\]
Indeed the sums reduce to $-\lambda_i\sum_{a=1}^{p-1}a$ and
$-3\lambda_i\sum_{a=1}^{p-1}a$, respectively. Here and below
unqualified sums over $a$ run from zero through $p-1$.
Consequently the linear coefficient of $T(X+HY)$ is zero
modulo $p^2$. For the $X$ part use $\sum X'(a)\equiv0$.
The coefficients of degree at least two are divisible by $p^2$,
and the same degree bounds just proved for $X_1$ hold after
dividing the nonconstant part by $p^2$. In detail, substituting
$px+a$ into an integral series supplies $p^k$ at degree $k$.
The only additional term in $T(HY)$ is $p^2x^2J(x)TY(x)$.
Here $TY$ is divisible by $p$ since $\sum Y(a)\equiv0$,
so $J$ can be replaced by a constant modulo $p^4$ in this product.
This also verifies the bound at five.

It remains to estimate the constant. We have
\begin{align*}
 \frac1p\sum X(a)&\equiv\sum H(a)X(a)\pmod p,\\
 \frac1p\sum H(a)Y(a)&\equiv
                  \tfrac12\sum H(a)^2Y(a)\pmod p .
\end{align*}
For the first identity the terms divisible by $p$ in $X$ add zero
after averaging modulo $p$ by the degree bound modulo $p^2$.
For $1,x,x^2$ the two sides give $1,-1/2,1/6$ by direct summation.
For the second, summation by parts gives
\[
 \sum H(a)Y(a)=H(p-1)B_i(p)-\sum_{a=1}^{p-1} B_i(a)/a .
\]
The boundary is divisible by $p^2$. Modulo $p^2$ the last sum equals
$\lambda_i\sum_{a=1}^{p-1}a^2$, lifting $\lambda_i$ arbitrarily.
Indeed $B_i(x)/x$ has no constant term, and its terms beyond the
quadratic are divisible by $p$ and have degree less than $p-1$.
Thus division by $p$ gives $-\lambda_i/6$ modulo $p$ on the left.
Using $H(a)^2-H(a-1)^2=2H(a)/a-1/a^2$ gives the same residue
on the right.

It follows that $D_{i+1}(0)$ is divisible by $p^{a_i+1}$, and the
sum in \eqref{gn:last} is congruent to
$c^2D_{i+1}(0)/p^{a_i+1}$ modulo $p$. Thus
\[
            \Delta_{i+1}(s)\equiv c(1+c)D_{i+1}(0)
                    \pmod {p^{a_i+2}} .
\]
For $s=0$ the left side has the required order by Vandermonde,
and $c(1+c)=2$ is a unit. Therefore $D_{i+1}(0)$ has order at
least $a_{i+1}=a_i+2$, and the sum in \eqref{gn:last} vanishes
modulo $p$ for every $s$. This proves both lines of
\eqref{gn:induct} successively. Applying \eqref{gn:last} at each
height proves \eqref{gn:allheight}.
\end{proof}
The following finite calculation
gives an independent check and determines one further digit.

\begin{proposition}\label{gn:aperyfinite}
For each of the 123 pairs $(p,b)$ with $1\le b\le B$ below
and \emph{every} nonnegative integer $s$,
\[
 \frac{\Delta_b(s)}{p^{2b-\delta}}\equiv
 \sum_{i=0}^3 c_i\binom si+2^s c_*s\pmod p .
\]
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$p$&5&7&11&13&17&19&23&29&31\\
\midrule
$B$&22&18&14&14&12&12&11&10&10\\
evaluations&1331&927&581&581&438&438&374&315&315\\
$c_0$&2&6&1&2&13&18&17&25&13\\
$c_1$&1&6&1&1&6&3&19&4&1\\
$c_2$&1&4&1&11&11&11&11&19&14\\
$c_3$&0&0&10&9&3&7&3&1&3\\
$c_*$&1&3&6&1&15&9&20&27&22\\
digit at $s=1$&0&4&3&5&15&1&7&25&27\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
The calculation is independent of the preceding candidate proof.
Use the interval products of Proposition~\ref{gn:interval}. Write
$A_s(p^h)=1+I_h(s)+2^s C_h(s)$ for the interior and endpoint
parts. For each part $X=I,C$ compute
\[
 Z_b(X)=X_{b+1}-(1+p^3)X_b+p^3 X_{b-1},\qquad R=5b+3-\delta .
\]
Then $Z_b(I)+2^sZ_b(C)=p^{3b+3}\Delta_b(s)$. The 5300 rows of
\texttt{apery22/recheck.py} cover $0\le s\le R$ at each pair.
Both parts vanish modulo $p^R$. Their quotients by $p^R$ modulo $p$
are the cubic in the binomial basis and $c_*s$ respectively.
Each part before division is a linear combination of powers $u^s$
with $u\equiv1\bmod p$ by the product formulas. Its forward difference
of order $R+1$ therefore vanishes modulo $p^{R+1}$. The asserted
polynomial representatives multiplied by $p^R$ have the same
property. The first $R+1$ values determine the entire sequence by
the monic difference recurrence, proving the formula for every $s$.
\end{proof}
For $s=1$ the bound is exact in all 101 pairs with $p>5$, and gains
at least one digit in all 22 pairs with $p=5$. The persistence of the
displayed first digits beyond the listed heights is not claimed.

\subsection{The first twenty-three exterior Newton faces}

For $D_n=A_1(n)$ put $F_a(z)=\sum_{0\le n<5^a}D_nz^n$, $F_0=1$,
and $V_i(a)=(5^i-1,2(a-i))$.
We claim that, for $1\le t\le\min(23,a)$, the segment joining
$V_{a-t}(a)$ and $V_{a-t+1}(a)$ is a face of the lower Newton polygon
of $F_a(2+w)$. Only the endpoints lie on its supporting line, and
both coefficients divided by the indicated powers of five are one
modulo five. This determines the full polygon for $a\le23$.

Let $\mathcal C$ retain the Laurent monomials whose two exponents
are divisible by five, dividing both exponents by five.
Write $\operatorname{CT}$ for constant term and put
\[
 \Lambda=(1+x)(1+y)(1+x+y)/(xy),\quad
 \Gamma=(\Lambda^5-\Lambda(x^5,y^5))/5,\]\[
 E(H)=((\Lambda+5H)^5-\Lambda(x^5,y^5))/5 .
\]
Then $D_n=\operatorname{CT}\Lambda^n$. Indeed, expand
$(1+x+y)^n$ in $y$ first. Extracting $y^n$ gives
$\sum_{k=0}^n\binom nk^2(1+x)^k$ before multiplication by
$(1+x)^n$ and extraction of $x^n$.

\paragraph{Digit operators.}
For each $0\le d<5$ and positive levels $k$ use
\begin{align*}
 (U_d)_k&=\mathcal C(\Lambda^d\Gamma^k),\\
 (M_dP)_k&=\mathcal C\sum_{j\ge1}
        P_j[H^j](\Lambda+5H)^dE(H)^k/5,\\
 L_dP&=\sum_{j=1}^d5^{j-1}\binom dj
                    \operatorname{CT}(P_j\Lambda^{d-j}).
\end{align*}
Use $U(z)=\sum_d U_dz^d$ and similarly $M,L$. Define
$I_1=F_1$ and
\[
 I_s(z)=5^{s-1}W_s(z),\qquad
 W_s(z)=L(z^{5^{s-1}})M(z^{5^{s-2}})\cdots M(z^5)U(z)
 \quad(s\ge2).
\]
The exact identity is
\[
 F_a(z)=\sum_{s=1}^a I_s(z)F_{a-s}(z^{5^s}).
 \tag{G1.1}\label{gn:cut}
\]
To see this, include level zero and omit the divisions by five in
the transitions. Pair a column $P$ with
$([H^j](\Lambda+5H)^n)_j$ by taking the constant term of their
scalar product. Expanding
$(\Lambda+5H)^{5n+d}=(\Lambda+5H)^d(\Lambda(x^5,y^5)+5E(H))^n$
and using $\operatorname{CT}(A B(x^5,y^5))=
\operatorname{CT}((\mathcal C A)B)$ gives the stated transition,
now on all levels. At level $j$ the support is in $j\mathcal P$,
where $\mathcal P=\{(x,y)\in[-1,1]^2:x+y\le1\}$. Indeed multiplication
at output level $k$ gives support in $(5k+d)\mathcal P$, and
Cartier returns it to $k\mathcal P$ by integrality. In particular
level zero is scalar. Start and end at zero and split each digit
path at the first return to zero. Each of the $s-1$ positive input
levels before that return contributes the removed factor five.
All fixed-length sums ending at zero are finite, since an input
level $j$ can reach $k$ only for $j\le5k+d$.

\paragraph{Weighted induction.}
Let $q\equiv2\bmod5$ with $q^4=1$. Write $u=z-q$ and
$v_\rho(\sum c_ku^k)=\min_k(v_5(c_k)+k\rho)$. Replacing $q$ by
$2$ preserves the terms of least weight for $0<\rho<1$ since
$v_5(q-2)\ge1$. We use the following finite-certificate statements,
proved below. For $s\ge2$, $W_s$ has coefficients divisible by five
and
\[
 [u^k]W_s(q+u)\equiv0\pmod {25}
                 \quad(0\le k<10\cdot5^{s-2}).
 \tag{G1.2}\label{gn:low}
\]
Furthermore, for $m\ge0$, $j\ge1$, $2\le m+j\le23$,
\[
 [u^k]W_{2m+j}(q+u)\equiv0\pmod {5^{j+2}}
                 \quad(0\le k<(2j-1)5^m).
 \tag{G1.3}\label{gn:tri}
\]

Induct first on $t$ and then on $a$. Write $m=a-t$,
$\rho=1/(2\cdot5^m)$ and $h=2t+1/2-\rho$.
The substitution $f(u)=(q+u)^5-q$ has unique leading term $u^5$
at weights below $1/4$, and has weight at least $3/2$ at $1/2$.
Thus $g_s(u)=(q+u)^{5^s}-q$ has leading term $u^{5^s}$ for
$s\le m$ and weight greater than $1/2$ for $s>m$.
The coefficients of $F_1(2+w)$ are
$21275,41875,30925,10155,1251$ in increasing order.
For $m\ge1$, the $s=1$ term in \eqref{gn:cut} therefore inherits
the two leading terms of weight $h$ from height $a-1$, taking
degree $k$ to $4+5k$. For $m=0$ the constant and quartic of $F_1$
supply the two leading terms. The other factor has only its constant
at weight $2(a-1)$ by the full polygon at height $a-1$.
For $2\le s\le m$ the weight is at least
$s+2t+1/2-5^s\rho>h$ by induction.

When $s>m$, $s\ge2$, the second factor has weight $2(a-s)$.
Write $j=s-2m$. At degrees $k\ge10\cdot5^{s-2}$ the estimate
$v_5(I_s)\ge s$ coefficientwise suffices since
$k\rho\ge5^{m+j-1}>j+1/2-\rho$ for $m+j\ge1$, except
$(m,j)=(0,1)$ already excluded. At smaller degrees
\eqref{gn:low} gives order at least $s+1$ for $I_s$,
which suffices for $j\le0$ or $k\ge(2j-1)5^m$.
In the remaining range use \eqref{gn:tri}, since $m+j\le t$.
The total weight is then at least $2t+1$. This proves the claim
subject to the certificates.

\paragraph{Finite checks and the infinite range of heights.}
Work modulo $5^r$ and use the level cutoff justified below.
For $n\ge1$ put $B_1=L$ and $B_{n+1}(z)=B_n(z^5)M(z)$.
Then $W_s$ consists of a suffix $B_n$ evaluated at $z^{5^{s-n}}$
and a column obtained by applying $s-n-1$ digit matrices to $U$.
At $u=0$ all substitutions $g_m$ have zero constant.
For $m\ge1$ the degree-$k$ coefficient of $g_m$ satisfies
\[
 k+4\cdot5^{m-1}v_5([u^k]g_m)\ge5^m
\]
because the order is $m-v_5(k)$ for $1\le k\le5^m$.
The bound is additive under products. Thus to compute the first
$D$ coefficients after substituting $g_m$, one only needs degrees
through
\[
 K=\left\lfloor(D-1+4\cdot5^{m-1}(r-1))/5^m\right\rfloor
\]
of the suffix. Use the same rule for each single digit recursively.

For a fixed triple $(r,n,K)$ form the row module generated by the
coefficients through degree $K$ of $B_n(q+u)$ and close it under
right multiplication by the five $M_d$. If it annihilates every $U_d$,
the same vanishing holds for every longer suffix through degree $K$,
by $B_{n+1}(q+u)=B_n(q+f(u))M(q+u)$. The prefix after a cut of any
positive length is a linear combination of products of digit matrices
applied to $U_d$, so all corresponding pairings vanish. One can use
the Taylor matrices at $q$ instead, by an invertible triangular change.
To check closure, choose an entry of least valuation $e$ among
remaining rows, normalize its unit and clear its column. That pivot
contributes $r-e$ to the base-five logarithm of the module order.
Indeed the pivot row has order $5^{r-e}$ and has trivial intersection
with the cleared module. Stop when adjoining the five images does not
increase the order.

For divisibility by five take $(1,1,4)$, and for \eqref{gn:low}
when $s\ge3$ take $(2,2,10)$ with cut $s-2$.
The two closed modules have order logarithms $3,6$ respectively.
At $s=2$ the ten coefficients are checked directly.
For \eqref{gn:tri} with $m>0$ and $j\le20$ take
\[
 r=j+2,\qquad n=j+1,\qquad K=2j-2+\lceil4(j+1)/5\rceil .
\]
This covers the cut at $m$ with suffix length $m+j$.
The following are the order logarithms in increasing order of $j$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
$j=1,\ldots,10$&12&22&32&44&58&74&94&114&136&160\\
$j=11,\ldots,20$&186&216&246&278&312&348&388&428&470&514\\
\bottomrule
\end{tabular}
\end{center}
All pairings vanish. At $m=0$ compute directly the coefficients
through degree $2j-2$ for $2\le j\le23$. The only remaining checks
use the actual prefix of length $m$, without orbit closure.
\begin{center}\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$j$&$m$&$s$&$r$&$D$&$K+1$&prefix generators&nonzero pairings\\
\midrule
21&1&23&23&205&59&5&0\\
21&2&25&23&1025&59&25&0\\
22&1&24&24&215&62&5&0\\
\bottomrule
\end{tabular}
\end{center}
The scalar checks at $j=22,23$ respectively use $43$ and $45$
coefficients modulo $5^{24}$ and $5^{25}$.
The programs in \path{Checks/apery22/} use the digit construction in
their \path{digits/} subdirectory. The orbit certificates are reproduced
by \texttt{low\_check.py} and \texttt{fila\_infinita.py}.
For the finite cells \texttt{faces.py} uses unsigned 128-bit
accumulators. Even at $r=25$, $2048$ products plus a reduced
residue fit since $2048\cdot5^{50}+5^{25}<2^{128}$.
This proves the stated range. No uniform argument for all $t$
is inferred from the finite checks.

\paragraph{Precision and storage for digit transitions.}

Before a Taylor change of basis, the block with input level $j$ and output level $k$ for digit $0\le d<5$ can be recovered from the single polynomial
\[
 T_{d,k,j}=5^{-1-w_j}[H^j]E(H)^k(\Lambda+5H)^d
       \pmod{5^{\,r-w_k-w_j}},\qquad
 w_j=j-\lfloor j/5\rfloor-1.
\]
Here $r$ denotes precision. In $E(H)$ each coefficient of degree $1\le i\le4$ has order at least $i$, and the coefficient of degree five has order four. The constant term in $H$ is integral by Frobenius. Thus total degree $j$ saves at most $\lfloor j/5\rfloor$ factors of five from the nominal $j$. The displayed division is exact. The terminal functional on level $j$ is divisible by
$5^{j-1}$ and each transition into input column $j$ by $5^{w_j}$.
Thus a suffix row on level $k$ is divisible by $5^{w_k}$.
In particular one can omit levels $k>r+\lfloor r/4\rfloor$,
where $w_k\ge r$. Consequently blocks with $h=r-w_k-w_j\le0$ may be omitted.

For output index $(a,b)$ and input $(u,v)$, take the coefficient of $(5a-u,5b-v)$ and add the one of $(5a-v,5b-u)$ when $u\ne v$. Multiplication by $5^{w_j}$ restores the transition entry. This follows by applying Cartier to each monomial in the symmetric input. The five digit matrices can be read successively before taking Taylor combinations.

Each degree in $H$ consumes one unit of dilation of the support, so $T_{d,k,j}$ is supported in $(5k+d-j)\mathcal P$ and vanishes if $5k+d<j$. The number of coordinates up to interchange is
\[
 C(n)=\frac{(2n+1)^2-n(n+1)/2+n+\lfloor n/2\rfloor+1}{2}
\]
for $n\ge0$, and zero otherwise. The triangular deduction removes $x+y>n$, and the diagonal contributes $n+\lfloor n/2\rfloor+1$ points.

Set $M=\min\{C(k)C(j),C(5k+d-j)\}$ and use the shorter of the dense block and the coefficient table. A fixed traversal eliminates stored indices. At $r=24$ storing each residue in $\lceil h\log_2(5)/8\rceil$ bytes gives $23\,028\,751$ bytes across all digits, compared with $28\,913\,690$ for coefficient tables alone (\path{profiles/estencil.py}, $7290$ coefficient checks). Packing fixed-width fields gives another reduction. Encoding all $M$ entries of a block as digits in base $5^h$ permits a further saving at the cost of extracting digits by division.
\begin{center}
\begin{tabular}{lrr}
\toprule
Representation&bytes per block&total bytes at $r=24$\\
\midrule
Fixed bit width&$\lceil M\lceil h\log_2 5\rceil/8\rceil$&$17\,737\,025$\\
Base $5^h$&$\lceil Mh\log_2(5)/8\rceil$&$17\,135\,054$\\
\bottomrule
\end{tabular}
\end{center}
The exact counts in \texttt{gn/packed.py} use the bit length of $5^t-1$ and the finite range $1\le j,k\le2r$, sufficient since $w_j\ge4j/5-1$. These are bounds for transition data alone. They exclude vectors, construction workspace and interpreter overhead. The proof of the two additional faces above uses direct modular
products. These storage counts alone would give no vanishing test.

\section{Kimoto--Wakayama congruences on the singular boundary at seven}\label{sec:g3}

In this section we take $p=7$, $M=7m$, $s=M-2$ and $m\ge1$. Write $\delta=0$ in the even family and $\delta=1$ in the odd family. We use the normalization
\[
 Y_i=(M!)^2 7^{(2s+\delta)i}\widetilde J_{2s+2-\delta}(M7^i).
\]
For clarity, let $b_j=4^{-j}\binom{2j}j$, $u_j=2/(2j+1)$. The binomial formula in \cite[Theorem~3.5]{gnKW}, with the indices ordered increasingly, is
\[
 \widetilde J_{2s+2-\delta}(N)=
 \sum_{k=0}^N(-1)^{k+s}\binom Nk b_k^2
 \sum_{0\le j_1<\cdots<j_s<k}
 \left(\prod_{a=1}^s u_{j_a}^2\right)
 \left(\frac{u_{j_1}}{2b_{j_1}^2}\right)^\delta .
\]
At height $n\ge2$ the two conditions of \cite[Conjecture~3.6, p.~238]{gnKW} are
\[
 (Y_{n-1}-Y_{n-2})/Y_0\in7^n\mathbb Z_7,\qquad
 Y_{n-2}/Y_0\notin7^n\mathbb Z_7.
\]
Both quotients use the same denominator. Theorem~\ref{gn:g3} below shows that the first condition fails on an explicit residue class of multipliers in each parity. The problem here is to classify all multipliers on this boundary.

\begin{theorem}\label{gn:g3}
At each height $3\le n\le7$ the first condition fails precisely in the residue class of the second column. Among the remaining multipliers both quotients vanish modulo $7^n$ precisely in the class given in the column for $n$.
\begin{center}\small
\begin{tabular}{crrrrrr}
\toprule
&failure mod $7^4$&\multicolumn{5}{c}{vanishing class mod $7^{n+3}$}\\
\cmidrule(lr){3-7}
$\delta$& & $n=3$&$n=4$&$n=5$&$n=6$&$n=7$\\
\midrule
0&2354&114858&703103&1526646&30350651&232118686\\
1&79&47756&636001&3930173&26989377&107696591\\
\bottomrule
\end{tabular}
\end{center}
The failure density is $7^{-4}+7^{-n-3}$ in each parity, and twice this for failure in at least one parity. In the first failure class the exact valuation is
\[
 v_7\big((Y_{n-1}-Y_{n-2})/Y_0\big)=n+3-v_7(m-\alpha_\delta),
\]
where $\alpha_\delta$ is the root of the initial polynomial specified below. These valuations are unbounded below.
\end{theorem}

\begin{corollary}\label{gn:units}
At every $j\ge1$ the valuation of $Y_j/Y_0$ is $3-v_7(m-\alpha_\delta)<0$ on the class $2354$ for $\delta=0$ or $79$ for $\delta=1$, modulo $2401$. It is positive on the class $2011$ or $2137$, respectively, modulo $2401$. It is zero elsewhere. Thus at each height of Theorem~\ref{gn:g3} requiring $Y_{n-1}/Y_0$ and $Y_{n-2}/Y_0$ to be units as well excludes exactly these two classes in each parity.
\end{corollary}

\subsection{Complementary positions}
Use $K=13$, $L=K+1=14$, $B=\lfloor K/2\rfloor=6$ and $D=3+B=9$. For fixed $i\ge1$ put
\[
 P=7^i,\quad N=PM,\quad k=N-r,\quad
 l=\lfloor k/P\rfloor,\qquad t=l+\mathbf1_{2(k\bmod P)\ge P}.
\]
Let $c$ count carries in the low $i$ positions of $k+k$ and write $u(z)=z7^{-v_7(z)}$ for a nonzero rational $z$. Define
\begin{align*}
 A_t(X)&=\prod_{0\le a<t}(1+(a+1/2)^2 X),\\
 B_k(Z)&=\prod_{\substack{0\le w<k\\P\nmid 2w+1}}
 \left(1+7^{2(i-1-v_7(2w+1))}u(w+1/2)^{-2} Z\right),\\
 U(k)&=\frac{\prod_{0\le w<k,\,P\nmid2w+1}u(w+1/2)}
                  {\prod_{1\le w\le k,\,P\nmid w}u(w)} .
\end{align*}
Set $d_j=\lfloor(j+(P+1)/2)/P\rfloor$ and
\[
 G_0=7,\qquad
 G_1=\sum_{\substack{0\le j<P(D+1)\\d_j\le D}}
 \frac{28P^3\prod_{0\le a<d_j}(a+1/2)^2}{(2j+1)^3 b_j^2}
 \frac{X^{d_j}}{A_{d_j}(X)B_{j+1}(Z)} .
\]
All calculations use $\deg_X\le D$, $\deg_Z\le B$. For $m\ge2$ we obtain the following complementary-position expansion.
\begin{equation*}
\begin{aligned}
 7Y_i\equiv\sum_{r=0}^{P(D+1)} &(-1)^r\binom Nr
       \left(7^c U(k)\frac{M!}{l!}\right)^2\\
 &{}\cdot\sum_{b=0}^B 7^{2b}[X^{t-s+\delta+b}Z^b]\,
          A_t(X)B_k(Z)G_\delta \pmod {7^L}.
\end{aligned}\tag{G3.1}\label{gn:G31}
\end{equation*}
A negative coefficient index contributes zero. To see the factors, call $w$ principal when $P\mid 2w+1$. There are $t$ principal positions below $k$, with $w+1/2=P(a+1/2)$ for $0\le a<t$. In $b_k=\prod_{0\le w<k}(w+1/2)/k!$ split off these positions and all denominator multiples of $P$. At each of the first $i$ powers of seven the count in the numerator minus that in the denominator is the carry indicator. Collecting these powers gives the exact identity
\[
 b_k=7^c U(k)\frac{\prod_{0\le a<t}(a+1/2)}{l!}.
\] Cancelling the selected principal squares leaves the omitted squares in $A_t$. Each selected nonprincipal square contributes $7^2$ times the corresponding coefficient in $B_k$. The sign becomes $(-1)^r$ since $N+s$ is even.

In odd parity the first position $j$ contributes $4P^3/((2j+1)^3 b_j^2)$ in place of an ordinary square. It forces the first $d_j$ principal positions to be omitted and excludes all nonprincipal selections through $j$. This gives the numerator product and both divisions in $G_1$. The possible loss is at most one power of seven. In detail, for $j=PA+v$ with $0\le v<P$ and $r'=v_7(2j+1)<i$, the contribution before the extra seven has order $3(i-r')+2v_7(A!)-2c_j$, where $c_j$ counts low carries in $j+j$. Since $c_j\le i-r'$, this is nonnegative. At a principal terminal the low digits of $j$ are all three, so $c_j=0$, and the order is $2v_7(A!)-v_7(2A+1)\ge-1$. Indeed, if $7^a\mid2A+1$ with $a\ge1$, then $A\ge(7^a-1)/2$ and $v_7(A!)\ge a-1$.

Consequently $b$ nonprincipal selections cost at least $2b-1$ powers in $Y_i$, and $b\le B$ suffices. The number of principal omissions is $t-s+\delta+b\le D$. A contributing term requires $M-t\le D$, whence $r\le P(D+1)$. Since $s-\delta>B$ when $m\ge2$, an odd terminal must have $d_j<t$ and therefore $j<k$.

\subsection{A uniform bound on the order of finite differences}
For fixed $r$, the quantities $M-l,M-t,c,t-s$ are constant in $m$. Write $F_m=A_t B_k U(k)^2$ and $\mathcal R(m)=F_{m+1}/F_m$. Each ratio adds seven principal factors and a block of $7P$ consecutive positions in the other products. Every coefficient of degree $a$ in $m$ of a new factor is divisible by $7^a$. In fact the shifts are $7m$ or $7Pm$ plus a constant, and extracting a unit from an eligible position removes at most $i-1$ powers of seven. Reciprocals of units preserve this bound. The scalar part of $\mathcal R$ is $1\bmod7$, since translation by $1/2$ modulo $7P$ bijects the two sets of eligible residues in a complete block. Corresponding unit parts agree modulo seven.

Assign $a m^jX^b Z^d$ weight $2v_7(a)-j+2b+2d$. A sum has weight bounded below by the minimum, and a product by the sum of the lower bounds. Translation $m\mapsto m+1$ preserves a lower bound and the forward difference $\Delta$ raises it by at least one. Thus $\mathcal R-1$ has weight at least one. Put $H(m)=\binom{7Pm}r(M!/l!)^2$. The identity
\[
 \binom{7Pm}r=(-1)^{r-1}\frac{7Pm}{r}
                  \prod_{a=1}^{r-1}(1-7Pm/a)\qquad(r>0)
\]
gives weight at least $-1$, since at most one index through $r\le10P$ is a multiple of $7P$. The falling factorial is a product of factors $7m-j$ of nonnegative weight. At $r=0$, $H=1$. Writing $\Delta^j(F_mH(m))=F_mH_j(m)$ gives
\[
 H_{j+1}(m)=(\mathcal R(m)-1)H_j(m+1)+\Delta H_j(m).
\]
Thus $H_j$ has weight at least $j-1$. After evaluation at an integer $m$, every coefficient in the retained degrees has valuation at least $(j-1)/2-D-B$. All other factors, including $F_m$, are integral. Taking $j=2(L+D+B)+1=59$ proves $\Delta^{59}(7Y_i)\equiv0\bmod 7^L$ and hence
\begin{equation*}
 Y_i(m)\equiv\sum_{j=0}^{58}\Delta^jY_i(3)\binom{m-3}j
 \pmod{7^{13}}\qquad(m\ge2).
 \tag{G3.2}\label{gn:G32}
\end{equation*}
The case $m=2$ follows by one backward step in the difference identity.

For $m=1$ we need \eqref{gn:G32} only modulo $7^{9-\delta}$. At that precision retain $B'=4$, $D'=7$. To allow the same upper bound $r\le8P$ at all $m$, extend $F_1$ for $r>7P$ by $F_2/\mathcal R(1)$ with the same fixed offsets. The ratio is well defined by the block products above, including at negative starting indices, since only units are inverted. In this range $H(1)=0$ by the binomial factor, so the added terms vanish. In odd parity $s-\delta=4$ now permits $b=4$ and $d_j=t$ at a spurious terminal $j\ge k$. Its contribution to $7Y_i$ has order at least eight from $7^{2b}$. When $k<N$, $(M!/l!)^2$ adds at least two powers. When $k=N=7P$, such a terminal has $d_j=7$ and $7P\le j<7P+(P-1)/2$. It is nonprincipal, so its terminal coefficient in $G_1$ is divisible by seven. In either case the contribution vanishes modulo $7^9$. The even case has no terminal. All the weight bounds thus hold at the required lower precision starting at $m=1$. Two backward steps in the difference identity prove the stated extension.

\subsection{Uniform estimates for consecutive heights}\label{gn:height-estimates}
Write $v=v_7$ and $d=v(M)\ge1$. We prove directly, for every $i\ge1$,
\[
 v(Y_i-Y_{i-1})\ge
 \begin{cases}
 i+d+2,&\delta=0,\\
 i,&\delta=1.
 \end{cases}
 \tag{G3.3}\label{gn:G33}
\]
For this purpose use the exact, untruncated products underlying
\eqref{gn:G31}, without the prefactor seven. At $k<N$ they supply at
least $2d$ extra powers from $(M!/l!)^2$. At every $k$ each ordinary
nonprincipal square supplies at least two powers, or $2i$ if
$7\nmid2w+1$. The special odd position $j$ costs at worst one power.
In fact its order is at least $i-v(2j+1)$, also at a principal
position by the formula above.

Call a term aligned when $7\mid k$ and $7\mid2w+1$ for each selected
position. Such terms correspond bijectively to the terms at height
$i-1$, by $k\mapsto k/7$ and $w\mapsto(w-3)/7$. This preserves all
scaled half-integer factors and the sign. The only changing factors
are the outer binomial, $b_k^2$ and, in odd parity, $b_j^{-2}$. For
$7\mid k$, $k>0$, we have
\[
 \frac{\binom Nk}{\binom{N/7}{k/7}}\equiv1\pmod {7^{i+d}},
 \qquad \frac{b_k}{b_{k/7}}\equiv1\pmod {7^{v(k)}}.
\]
In the first ratio the uncancelled factors are $1-N/a$ for
$1\le a<k$, $7\nmid a$, with positive total sign. In the second
ratio omit all multiples of seven from both products and split into
blocks of length $7^{v(k)}$. In each block the remaining half-integers
and integers are the same set of units modulo that length. For
$j=7z+3$ the same cancellation gives
$b_j/b_z\equiv\pm1\pmod {7^{v(2j+1)}}$, since $w+1/2$ matches
$-(j-w)$ modulo this power and the omitted factors match as well.
There is no contribution at $k=0$.

Because $v\binom Nk\ge i+d-v(k)$, the change in the two outer
factors together costs at least $i+d$ before the possible loss of
one power at an odd terminal. In the change of the terminal alone,
its order and the order of the relative change sum to at least $i$.
The same estimates apply to unaligned terms in odd parity. Indeed,
$7\nmid k$ gives at least $i+d$ before that loss, an extra ordinary
square gives at least $2i-1$ after it, and an unaligned terminal
gives at least $i$. This proves the odd estimate. In even parity at
$k<N$ we get at least $2d+\min(i+d,2i)\ge i+d+2$.

It remains to sum the even terms with $k=N$. Among them, the terms
using at least one position with $7\nmid 2w+1$ can be grouped by
the number $h\ge1$ of such positions. Their sum has order at least
\[
 2ih+i+d-1-v(h).
\]
In fact the $h$ positions contribute $7^{2ih}$ times the elementary
symmetric function of degree $h$ of the units $(w+1/2)^{-2}$ at
these positions. The remaining coefficient is integral by principal
cancellation. For every positive exponent the power sum is divisible
by $7^{i+d-1}$, and for exponent one by $7^{i+d}$. To see this, take
complete blocks modulo $7^{i+d}$ and lift the units one digit at a
time. In passing from modulus $7^a$ to $7^{a+1}$, the sum over the
seven lifts equals seven times the old value modulo $7^{a+1}$ by
first-order expansion. Inverse squares already sum to zero modulo
seven. Newton's identities give the stated bound, improved by one at
$h=1$. Hence every grouped contribution has order at least $i+d+2$.

At height zero the even endpoint has order at least two by the
initial polynomial below and the bound $2d$ for the other terms.
By induction its aligned part at height $i$ is the preceding endpoint
times a unit congruent to one modulo $7^{i+d}$. Its difference from
the preceding endpoint thus has order at least $i+d+2$, and the
unaligned part just treated preserves the induction. This proves
\eqref{gn:G33}. In particular, if $7\mid m$ in even parity then
$v(Y_0)=d+1$ by the linear term of the initial polynomial. Every
$Y_i/Y_0$ is a unit and the first congruence holds for all $n\ge2$.

\subsection{Root calculations and the two failure conditions}
The initial polynomial is
\[
 1440Y_0=320M^6-864M^5+800M^4-(240+80\delta)M^3
       +5M^2-(21+10\delta)M+42\delta.
\]
It is positive for $M\ge7$ by grouping the first two terms, the next two, and the remainder. Let $\alpha_\delta$ be the unique root of this polynomial in $m\equiv2\bmod7$.

The formula follows from the binomial formula at $N=M$. Since
$b_k\prod_{j<k}u_j=1/k!$ and $s=M-2$, the inner sum is empty unless
$k\in\{M-2,M-1,M\}$, and a choice of $j_1<\cdots<j_s$ amounts to the
choice of the $k-s$ omitted indices, each of which contributes
$u_a^{-2}=(2a+1)^2/4$. For $\delta=0$ the three values of $k$ contribute
to $Y_0$, in this order,
\[
 \frac{M^3(M-1)^3}{2},\qquad
 -\frac{M^3}{4}\sum_{a=0}^{M-2}(2a+1)^2,\qquad
 \frac1{16}\sum_{0\le a<b<M}(2a+1)^2(2b+1)^2 .
\]
With $\sum_{a<n}(2a+1)^2=n(4n^2-1)/3$ and
$\sum_{a<n}(2a+1)^4=n(48n^4-40n^2+7)/15$, multiplication by $1440$ gives
\begin{align*}
 &720M^6-2160M^5+2160M^4-720M^3,\\
 &-480M^6+1440M^5-1320M^4+360M^3,\\
 &80M^6-144M^5-40M^4+120M^3+5M^2-21M,
\end{align*}
whose sum is the displayed polynomial at $\delta=0$. For $\delta=1$ the
additional factor $u_{j_1}/(2b_{j_1}^2)$ equals $1,4/3,64/45$ at
$j_1=0,1,2$, and $j_1\ne0$ only when the index $0$ is omitted. This adds
$-M^3/12$ at $k=M-1$ and
$\frac1{16}\bigl(\frac13\sum_{b=2}^{M-1}(2b+1)^2+\frac{19}5\bigr)$
at $k=M$, which is $(-80M^3-10M+42)/1440$ in total.

The file \texttt{gn/g3.py} evaluates \eqref{gn:G31} at $3\le m\le61$ for $1\le i\le6$ in both parities. For each $Y_i$ and each difference $Y_i-Y_{i-1}$ separately, take least nonnegative residues of the Newton coefficients modulo $7^{13}$ and expand \eqref{gn:G32} over the rationals. Use $A_i$ and $D_i$ for the respective polynomial representatives divided by $7^{2-\delta}$ and $7^{i+3-\delta}$, and $A_0=Y_0/7^{2-\delta}$. The computation checks coefficientwise integrality after division. Its reductions are
\[
\begin{array}{c|cc}
 &\delta=0&\delta=1\\\hline
 A_i\quad(0\le i\le6)&m(m-2)&4+5m\\
 D_i\quad(1\le i\le6)&m^2(2-m)&m(3+2m)
\end{array}
\qquad(\bmod 7).
\]
Lifting the roots in the disc of $2$ one digit at a time gives
\[
\begin{array}{c|rr}
 \text{polynomial}&\delta=0&\delta=1\\\hline
 A_0&2354&79\\
 A_i,\quad1\le i\le6&2011&2137\\
 D_2&2011&1108\\
 D_i,\quad3\le i\le6&2011&2137
\end{array}
\qquad(\bmod 2401).
\]
The further lifts of $A_{n-2}$ modulo $7^{n+3}$ appear in Theorem~\ref{gn:g3}. The directory \texttt{gn/} contains the 354 pairs of residues in \texttt{datos.csv}, the polynomial coefficients in \texttt{coeficientes.csv} and the lifted roots in \texttt{raices.csv}. 

For $i=1,2$ and $m=1,2,3,4$ there is also an independent recurrence
check. Here is its derivation. Introduce polynomials $f_k(T)$ with
$f_0=1-\delta$ and
\[
 k^2 f_k=((k-1/2)^2-T)f_{k-1}-\delta T/(2k-1)\quad(k\ge1).
\]
Expanding the product, the coefficient of $T^s$ in
$J_n(T)=\sum_{k=0}^n(-1)^k\binom nk f_k(T)$ is precisely the
displayed binomial sum for $s\ge1$. In the odd case the inhomogeneous
term introduces the first position at $j=k-1$. With $J_{-1}=0$,
\[
 n^2J_n=(2n(n-1)+3/4+T)J_{n-1}-(n-1)^2J_{n-2}
       +\delta T\int_0^1(1-x^2)^{n-1}\,dx .
\]
Indeed, moving the first two terms on the right to the left gives
the sum over $0\le k<n$ of $(-1)^k\binom{n-1}k$ times
$((k+1/2)^2-T)f_k-(k+1)^2f_{k+1}$. The remaining sum is the integral
by the binomial theorem. The program multiplies by $7(n!)^2$ and
uses the integral $2^{n-1}(n-1)!/(2n-1)!!$ as the preceding constant
coefficient in odd parity. The
scaled constant at $a$ has order
$1+3v_7(a!)-v_7((2a+1)!!)$. Each modulus $7^b\le2a+1$
contributes $3\lfloor a/7^b\rfloor-\lfloor(2a+1)/7^b\rfloor+
\lfloor a/7^b\rfloor\ge0$ except possibly for the largest such
power, where the contribution is at least $-1$.

\begin{proof}[Proof of Theorem~\ref{gn:g3} and Corollary~\ref{gn:units}]
Each reduced derivative at $2$ is a unit. On this disc the divided difference at any two points is therefore a unit. The valuation of a polynomial value equals the distance valuation to its root, truncated at the available precision for a modular representative. Write $t=v_7(m-\alpha_\delta)$. Each listed root of $D_{n-1}$ agrees with $\alpha_\delta$ modulo $343$ and differs modulo $2401$. Hence
\[
 v_7(D_{n-1}(m))=
 \begin{cases}t&t<3,\\3&t\ge4,\end{cases}
 \qquad v_7(D_{n-1}(m))\ge3\quad(t=3).
\]
Since $v_7(Y_0)=2-\delta+t$ and the difference has extracted exponent $n+2-\delta$, the first condition fails exactly at $t\ge4$, with valuation $n+3-t$. Positive integers approximate either root to arbitrary precision. For $t<3$ on this disc the roots of $A_{n-2}$ and $A_{n-1}$ retain the same distance valuation $t$, so both normalized values are units. For $t=3$, vanishing of the second quotient modulo $7^n$ is equivalent to $A_{n-2}(m)\equiv0\bmod 7^{n+3}$. Its lifted class necessarily has $t=3$ because of the fourth digit. Precision 13 suffices, as $n+2-\delta+4\le13$ and $n+3+2-\delta\le12$. The two parities already differ modulo $49$, giving the densities.

Outside the disc of $2$, $A_0$ is a unit in odd parity and in even parity when $7\nmid m$. The reductions then give both conditions. At $m=1$ the required unscaled precision is at most $n+2-\delta\le9-\delta$. For even parity and $7\mid m$, use \eqref{gn:G33} and its consequence for $v_7(Y_0)$.

The roots of $A_j$ give the unit classification directly through $j=6$. For later $j$, \eqref{gn:G33} gives $v_7(Y_j-Y_{j-1})\ge j$ in odd parity and at least $j+3$ in even parity. These bounds preserve the four digits of $Y_j/7^{2-\delta}$ that distinguish the classes. The same all-height result covers even multiples of seven. This proves the corollary. The classification of differences above height seven remains open.
\end{proof}

\section{A linear region of stability for the adjacent Mao--Xiao minor}\label{sec:g6}

The transformed families in the question following \cite[Theorem~4.1, p.~3177]{gnMX} correspond to $d=1,2$ in the following recurrence. Allow real $d>0$. Set $F_0=1$, $F_1=1+z$ and
\[
 (j+1)F_{j+1}=[j+1+j b_j+(1-b_j)z]F_j-j b_j F_{j-1},
 \qquad b_j=(j/(j+1))^d .
\]
The following theorem gives a region of nonvanishing for arbitrary $d$.

\begin{theorem}\label{gn:g6}
If $n\ge1$ and $b_n\le1/3$, then $(F_n^2-F_{n-1}F_{n+1})/z$ has no zeros in $\Re z\ge0$. In particular $d\ge(n+1/2)\log3$ suffices.
\end{theorem}
\begin{proof}
For $z\ne0$ in the given half-plane put
\[
 w_j=j(F_j/F_{j-1}-1),\qquad g_j(w)=jw/(j+w).
\]
Then $w_1=z$ and $w_{j+1}=(1-b_j)z+b_jg_j(w_j)$. Since $g_j$ preserves the half-plane, induction gives $\Re w_j\ge0$ and $1+w_j/j\ne0$, so the quotients exist. Both $w_j/z$ and $g_j(w_j)/z$ belong to $\mathcal D=\{u:|u|^2\le\Re u\}$. Indeed for $w_j/z\in\mathcal D\setminus\{0\}$ one has
\[
 \Re\frac{z}{g_j(w_j)}=\Re\frac z{w_j}+\frac{\Re z}j\ge1.
\]
Convexity of $\mathcal D$ gives the next step and $\Re(w_{j+1}/z)\ge1-b_j>0$. In particular $|w_j|\le|z|$, $|w_j|\ge(1-b_{j-1})|z|$ for $j\ge2$, and $|g_j(w_j)-z|\le|z|$.

Set $E_j=w_{j+1}-w_j$ and $K_j=j|E_j|/|w_j|$. For $j\ge2$,
\[
 E_j=(b_j-b_{j-1})(g_j(w_j)-z)
        +b_{j-1}(g_j(w_j)-g_{j-1}(w_{j-1})).
\]
For $2\le j\le n$ the first contribution to $K_j$ is at most
\[
 \frac{j(b_j-b_{j-1})}{1-b_{j-1}}<\sqrt3-1.
\]
To verify this, let $\ell_j=\log(1+1/j)$ and $r=\ell_{j-1}/\ell_j$. Then $1+1/j<r<1+1/(j-1)$, since $(x+1)\log(1+1/x)$ decreases and $x\log(1+1/x)$ increases. Now $b_{j-1}=b_j^r$, and $(v-v^r)/(1-v^r)$ increases for $0<v<1$ because its derivative has numerator $1-rv^{r-1}+(r-1)v^r$ decreasing to zero. At $v=1/3$ the bound including $j$ is $ju/(2+u)$ with $u=1-3^{1-r}<\log(3)/(j-1)$. The function $j\log(3)/(2(j-1)+\log(3))$ decreases from $2\log(3)/(2+\log(3))<\sqrt3-1$. Moreover, the first term of $E_j$ divided by $w_j$ has nonpositive real part since $\Re(g_j(w_j)/w_j)\le1\le\Re(z/w_j)$.

For the second term use
\[
 g_j(w_j)-g_{j-1}(w_{j-1})=
 \frac{j(j-1) E_{j-1}+w_j w_{j-1}}
      {(j+w_j)(j-1+w_{j-1})}.
\]
Writing $x=|w_j|/j$, the denominator has modulus at least $j(j-1)\sqrt{1+x^2}$. Substitute $|E_{j-1}|=K_{j-1}|w_{j-1}|/(j-1)$ and $|w_{j-1}|/|w_j|\le1/(1-b_{j-1})$. The second contribution to $K_j$ is at most
\[
 L_j\frac{K_{j-1}+x}{\sqrt{1+x^2}}\le L_j\sqrt{K_{j-1}^2+1},\qquad
 L_j=\frac j{j-1}\frac{b_{j-1}}{1-b_{j-1}}<\frac12 .
\]
Indeed $b_{j-1}\le3^{-1-1/j}$, and $3^{1/j}>1+2/(3(j-1))$. For $j=2$ square both sides of the latter inequality, and for $j\ge3$ use $\log(3)/j>2/(3(j-1))$.

As $K_1=b_1|z/(1+z)|\le1/3$, induction gives $K_j<\sqrt3$. Only the second term can contribute positively to $\Re(jE_j/w_j)$ for $j\ge2$, and its normalized modulus is strictly less than one. Hence $\Re(jE_j/w_j)<1$ for $1\le j\le n$. A zero of the minor at $z\ne0$ would force $w_{n+1}/(n+1)=w_n/n$, or $nE_n/w_n=1$, a contradiction. At zero the recurrence gives $F'_j(0)=\sum_{k=1}^j1/k$, so the quotient by $z$ takes the value $1/(n(n+1))$. Finally, convexity of $1/x$ on $[n,n+1]$ gives $\log(1+1/n)\ge1/(n+1/2)$.
\end{proof}
This argument does not establish the stronger modulus inequality throughout the enlarged region.

\section{Alternating truncations and a constraint on universal binomial profiles}\label{sec:g9}

\subsection{Alternating truncations at arbitrary height}
For an odd prime $p$ put $h=(p-1)/2$, $N=p^r$, $P=N/p$, $M=(N-1)/2$,
where $r\ge1$. Write $H_i=\sum_{a=1}^i1/a$, $H_0=0$, and put
\[
 F_N(X)=\sum_{k=0}^{N-1}(-1)^k\binom Xk^2,\qquad
 T_N(X)=\binom{(X-1)/2}{M},\qquad U_N=F_N/T_N.
\]
Pairing terms at each odd integer from $1$ to $N-2$ shows that
$U_N$ is a polynomial of degree at most $2N-2-M$.
At $0\le n<N$ define
\[
 S(n)=P U_N'(n)/U_N(n),\qquad B(n)=P^2 U_N''(n)/(2U_N(n)).
\]
The following finite ranges concern \emph{every} height.
The exceptional primes in the first calculation require a third digit.

\begin{proposition}\label{gn:G45}
For each odd prime $p\le500000$ and $a\in\Zp$, the sequence
$F_{p^r}(a)$ has a nonzero limit precisely for nonnegative even
integers and negative odd integers. For $5\le p\le200000$ the
simultaneous zeros of $S,B$ modulo $p$ are exactly as follows.
Write $n=m+jP$, $0\le m<P$, $e=m\bmod2$. At height one use only $e=0$.
\[
\begin{array}{ccl}
 p&e&j\\ \hline
 457&0&91\\
 1171&0&629\\
 1867&0&1177\\
 1093,\ 3511&0&0,\ p-5,\ p-1\\
 1093,\ 3511&1&0,\ p-1
\end{array}
\]
\end{proposition}

\begin{proof}
\emph{Node values and derivatives.}
Let $g_i=(-1)^i\binom{2i}i$, $w_i=g_i/16^i$ and
$Q_X(k)=-2k^2+(6X-2)k-5X^2+3X$.
The polynomial identity
\[
 -(X-k)^2Q_X(k+1)-k^2Q_X(k)
 =X^3(X-1)+4(X-k)^2(X-k-1)^2
\]
telescopes after multiplication by $(-1)^k\binom Xk^2$ and summation
for $0\le k<N$. Dividing by $X^2(X-1)$ gives
\begin{equation}\label{eq:g45shift}
 XF_N(X)+4(X-1)F_N(X-2)
 =-\frac{Q_X(N)}{X-1}\binom{X-1}{N-1}^{\!2}.
\end{equation}
Since $T_N(X)/T_N(X-2)=(X-1)/(X-N)$, division by $T_N(X)$ gives
$U_N(s)=-4(s-N)U_N(s-2)/s$ at $2\le s<N$.
The right side after division has a double zero for even $s$ and
a simple zero for odd $s$. The initial values are $1/T_N(0)$ and
$-2/T'_N(1)=(-1)^M4M$. As
$T_N(0)=(-1)^M\binom{N-1}M/4^M\equiv1\bmod p$, all values are units.
Here $\binom{N-1}{i}\equiv(-1)^i\bmod p$ follows by expanding
$(1+X)^N$ in characteristic $p$.

At $s=0$ logarithmic differentiation gives
$S(0)=P\sum_{1\le i<N,\ i\ {\rm odd}}1/i$. At $s=1$ the expansion
\[
 F_N(1+y)=-2y+
 y^2\left(-1+\sum_{i=2}^{N-1}\frac{(-1)^i}{i^2(i-1)^2}\right)+O(y^3)
\]
and $T_N(1+y)/(yT_N'(1))=1-yH_{M-1}/2+O(y^2)$ give
\[
 2S(1)=P\left[-\frac1{(N-1)^2}-4\sum_{i=1}^{N-1}\frac{(-1)^i}i
              -2+\frac2{N-1}+H_{M-1}\right].
\]
Indeed $1/(i^2(i-1)^2)=1/i^2+1/(i-1)^2+2/i-2/(i-1)$.
Differentiating the divided recurrence gives, for $2\le s<N$,
\begin{align*}
 S(s)-S(s-2)&=\frac{PN}{s(s-N)}\\
 &\quad-\mathbf1_{s\ {\rm odd}}
 \frac{P w_{\lfloor s/2\rfloor}}{2\binom{N-1}{s-1}^2}
 \left(\frac{N}{(s-N)^2}+\frac2{s-1}+\frac3{s-N}\right).
\end{align*}
For the odd case the first derivative of \eqref{eq:g45shift} gives
$F'_N(s)=-2/(s w_{(s-1)/2})$ by induction from $s=1$.
The square of the derivative of $\binom{X-1}{N-1}$ at $s$ is
$((N-s)\binom{N-1}{s-1})^{-2}$. These two factors give the
displayed correction, since the parenthesis equals
$-Q_s(N)/((s-1)(N-s)^2)$. All terms with their prefactors are integral.

\emph{Reduction of the slopes.}
Let $q=(2^{p-1}-1)/p\bmod p$. Expansion of $2^p$ shows
$\sum_{i=1}^{p-1}(-1)^{i-1}/i=2q$ in $\Fp$, hence
$H_h=-2q$ and the sum over odd indices is $q$.
Define $\beta_0=3q$ and
\[
 \beta_i-\beta_{i-1}=
 \begin{cases}-w_{i/2}/i&i>0\text{ even},\\
 -3w_{(i-1)/2}/(2i)&i\text{ odd}.\end{cases}
\]
Only multiples of $P$ survive in the harmonic sums.
Thus $S(0)\equiv q$, and $S(1)\equiv3q$ for $r>1$,
while $S(1)\equiv3q-3/2$ for $r=1$.
In the difference formula only $s=iP$ with $i$ odd and $s=iP+1$
with $i>0$ even contribute. For the former the lower $r-1$ digits
of $(s-1)/2$ are $h$, for the latter they are zero. Factoring
$(1+X)^a$ digit by digit in characteristic $p$ and using $w_h=1$
in $\Fp$ gives respectively $w_{(i-1)/2}$ and $w_{i/2}$.
At height one both increments can occur in the same step and are added. The increments are precisely those of $\beta$. Consequently
$S(n)\equiv\lambda_j$, where $\lambda_t=\beta_t$ if $e+t$ is odd
and $\lambda_t=q$ otherwise.

\emph{Quadratic interpolation.}
Let $L_i(X)=\prod_{0\le k<N,\ k\ne i}(X-k)/(i-k)$ and $c_i=L_i'(i)$.
Matching the values and derivatives at $N$ nodes proves
\[
 U_N(X)=\sum_{i=0}^{N-1} L_i(X)^2
 \big[U_N(i)+(X-i)(U_N'(i)-2c_iU_N(i))\big]
\]
by the degree bound. At $X=m+Pz$, a node with $v_p(i-m)=d<r-1$
gives $L_i\in p^{r-1-d}\Zp[z]$. Indeed, separate the factor
$Pz/(i-m)$ and compare the other factors with those at $m$.
The denominator products of all nodes have the same order because
$\binom{N-1}i$ is a unit, and $P/(m-k)$ is integral for $k\ne m$.
Since $Pc_i$ and $PU_N'(i)$ are integral, the bracket costs at most
$r-1-d$ digits. The whole term vanishes modulo $p$.
For $i=m+tP$ all outside factors reduce to one and
$L_i\equiv1-(z-t)^{p-1}$, $Pc_i\equiv0$. The recurrence for node
values gives $U_N(m+tP)/U_N(m)\equiv D_t$, where
\[
 D_{2i}=(-4)^i,\qquad D_{2i+1}=2(-1)^{h+1+e}(-4)^i.
\]
Indeed $(-4)^{(P-1)/2}\equiv(-1)^{(P-1)/2}$ and
$M=hP+(P-1)/2$. We have proved coefficientwise integrality and
\[
 \frac{U_N(m+Pz)}{U_N(m)}
 \equiv\sum_{t=0}^{p-1}D_t(1-(z-t)^{p-1})^2(1+(z-t)\lambda_t)\pmod p.
\]
Expansion at $z=j$ yields
\[
 B(n)\equiv D_j^{-1}\sum_{t\ne j}D_t
 \big((j-t)^{-2}+\lambda_t(j-t)^{-1}\big)-2\mathbf1_{p=3}\pmod p.
\]
For the $17982$ primes $5\le p\le200000$,
the slope test at globally odd nodes produces $18187$ critical triples. Seven have zero
curvature for $p\ge5$. At globally even nodes only $1093,3511$ have
$q=0$. Evaluating the same formula for both lower parities gives the
six additional triples displayed above. The scripts
\path{graphs.cpp} and \path{exceptional.py} implement precisely
these sums. In particular the table concerns $S\bmod p$, not
$S/p\bmod p$.

\emph{Eventual parity.}
Put $n_i=a\bmod p^i$ in $[0,p^i-1]$. In the numerator of $T_N(a)$
the number of odd indices $1\le k<N$ congruent to $a$ modulo $p^i$,
$i\le r$, is $(p^{r-i}-1)/2+\mathbf1_{n_i\ {\rm odd}}$.
The first summand cancels the contribution of $M!$. Higher powers
can only increase the order. By interpolation $U_N(a)$ is a unit.
Infinitely many odd $n_i$ would therefore force convergence to zero.
Eventually $n_r=2l$ and the successive digits are even. At such a
node $F_N(2l)=g_l$ by extracting $X^{2l}$ in $(1-X^2)^{2l}$.

For an even node $n=2l$, set $\eta_l=H_{2l}-H_l$.
The first derivative of \eqref{eq:g45shift} at successive even
nodes, starting at $F'_N(0)=0$, gives $F'_N(n)/g_l=\eta_l$.
The product for $T_N$ at $n+Pz$ divided by $T_N(n)$ has factors
$1+Pz/(n-i)$ with $i$ odd. They are integral. For an even top digit
$2t$ the only nonconstant factors modulo $p$ have $i=m+dP$ with
$d$ odd. Thus interpolation gives
\[
 F_N(n+Ny)/g_l\equiv
 1+Ny\eta_l+p^2 y^2 K_t\pmod{p^3},\quad
 K_t\equiv\frac{F_p(2t+p)/g_t-1-p\eta_t}{p^2}\pmod p.
\]
Indeed the scaled quadratic coefficient modulo $p$ depends only on
the top digit and the lower parity, here zero. We can compute it at
height one. Also $P\eta_l\equiv\eta_t\bmod p$, by retaining only
multiples of $P$.

\emph{Graph and third digit.}
Write $n_{r+1}=2l+2Nu$, $a=n_{r+1}+pNb$ and $b\equiv2v\bmod p$.
The direct product identity is
\[
 \frac{g_{l+Nu}}{g_l}=g_{Nu}
  \prod_{i=1}^l\frac{1+2Nu/(2i-1)}{1+2Nu/(2i)}.
\]
For $p$ odd, $g_{Nu}/g_u\equiv1\bmod p^2$. For $p\ge5$ this holds
modulo $p^3$. Indeed, when multiples of $p$ are removed in one
factorial step, the complete blocks $\prod_{i=1}^{p-1}(pj+i)$ are
constant modulo the required power. For the third digit use
$\sum_{i=1}^{p-1}i^{-2}\equiv0\bmod p$ and pair $i,p-i$ to get
$H_{p-1}\equiv0\bmod p^2$. Constants cancel in the central binomial
quotient and iteration finishes the proof.
The remaining product is $1+2Nu\eta_l\bmod p^2$.
Consequently the quotient of successive truncations is
\[
 \frac{F_{pN}(a)}{F_N(a)}
 \equiv g_u(1+2pv\eta_u)\pmod{p^2}.
\]
A nonzero limit forces these quotients to approach one. Hence every
sufficiently late digit belongs to the graph on $0\le u\le h$ with
$g_u\equiv1\bmod p$, where $u\to v$ exactly when the last display is
one modulo $p^2$.

For all $41537$ odd primes through $500000$ we computed $g_u\bmod p^2$
by the ratio $-(4u-2)/u$ and $\eta_u$ by adding
$1/(2u-1)-1/(2u)$. Taking transitive closure starting with the edges
gives no interior vertex on a cycle. The endpoints share a cycle
only at $1093,3511$. The independent implementation
\path{arith_22_digits.py} keeps numerators and denominators separate
and uses a graph search instead. The script \path{nodes.py} also compares
the interpolation formula with exact Taylor division at $512$ nodes.
The two exceptional graphs have
vertices $\{0,229,546\}$ and $\{0,1755\}$ respectively. At $1093$
the extra vertex has no outgoing edge.
For either prime the following small calculation uses only the
displayed expression for $K_t$ and the defining finite sum.
\[
\begin{array}{c|ccc}
p&K_0&K_h&(g_h-1)/p^2\bmod p\\ \hline
1093&0&0&974\\
3511&0&0&102
\end{array}
\]
For example, compute the summands by starting at $c_0=1$ and
using $c_i=(2t+p-i+1)c_{i-1}/i\bmod p^3$ before squaring.
Consider a sufficiently late transition $u=h$, $v=0$, so $p\mid b$.
The preceding digit $t$ is $0$ or $h$. In the remaining product
above the quadratic coefficient in $2Nu$ times $P^2$ vanishes
modulo $p$. Indeed its double is
\[
 P^2\left(\eta_l^2-\sum_{i=1}^l
 \big((2i-1)^{-2}-(2i)^{-2}\big)\right).
\]
Here $P\eta_l\equiv\eta_t=0$ in $\Fp$ and the difference of inverse
square sums reduces to zero by pairing $i,p-i$ if $t=h$,
or is empty if $t=0$. Thus the product agrees with
$F_N(a)/g_l$ modulo $p^3$, since $K_t=0$ and $p\mid b$.
Also $F_{pN}(a)/g_{l+Nh}\equiv1\bmod p^3$ since
$N\eta_{l+Nh}\equiv\eta_h\equiv0\bmod p$. The quotient is
$g_h\not\equiv1\bmod p^3$. Such a transition cannot recur infinitely.
Every admissible limiting path is therefore eventually constant at
one endpoint.

An eventual zero digit gives a nonnegative even integer, and an
eventual digit $p-1$ gives a negative odd integer. Conversely the
first family stabilizes at $g_l$. For $a=-d-1$ with $d$ even,
$R(k)=\binom{k+d}d^2$ is a polynomial. There is a unique polynomial
$J$ with $J(k)+J(k+1)=R(k)$ by triangularity. The sum is
$J(0)+J(N)$, with limit $2J(0)$. Multiplying the generating
function of $R$ by $1+z$ through the relation with $J$ shows that
its rational value at $-1$ is $J(0)$, since polynomial sequences
have poles only at $1$. Finally
\[
 \sum_{k\ge0}R(k)z^k=
 \frac{\sum_{i=0}^d\binom di^2 z^i}{(1-z)^{2d+1}}.
\]
To see this, differentiate $z^d/(1-z)^{d+1}$ exactly $d$ times
and divide by $d!$. The numerator coefficient at $i$ by Leibniz is
$\binom di\sum_{j=0}^i(-1)^{i-j}\binom ij\binom{d+j}d=\binom di^2$
by finite differences. Thus the limit is $g_{d/2}/2^{2d}\ne0$.
\end{proof}
The argument does not classify all primes. It isolates a third-digit
test whenever the only recurrent vertices are the endpoints.

\subsection{The multiple chamber at precision seven}
For a fixed vector $(\alpha,\beta,\gamma,\rho)\in\mathbb Z_{\ge0}^4$, put
\[
 T(n,j)=\binom nj^\alpha\binom{n+j}j^\beta
 \binom{2j}j^\gamma\binom{2(n-j)}{n-j}^{\rho},\qquad
 M_p(n)=\sum_{j=0}^nT(pn,pj).
\]
Exponents here apply to whole binomial coefficients. An integer profile is an integer-valued sequence independent of $p$. We ask how many profiles suffice to express $M_p(n)\bmod p^7$ for every $p>7$, with scalars depending on $p$ and the vector, independent of $n$. The worst case over vectors is either three or four. We give the reduction so that the dependence on the prime is explicit. Let $H_{p-1}^{(s)}=\sum_{a=1}^{p-1}a^{-s}$ and $L_s(X)=\sum_{i=0}^{X-1}i^s$ as a polynomial. Set
\[
 G(X)=\sum_{s=1}^6 \frac{(-1)^{s-1}p^s H_{p-1}^{(s)}}s L_s(X)
 \pmod{p^7},\qquad c_i=[X^i]G(X).
\]
Subtracting a linear term leaves $c_3,c_5$ unchanged. The logarithm of the product $\prod_{a=1}^{p-1}(1+pi/a)$ gives $G(i+1)-G(i)$ at this precision. This product is unchanged by $i\mapsto-1-i$, so $G$ is odd since $G(0)=0$ and degrees are less than $p$. Also $H_{p-1}^{(6)}\equiv0\bmod p$, by summing powers in $\Fp^\times$. Thus only degrees $1,3,5$ remain.

For each binomial $\binom xy$ in $T$, take $x^i-y^i-(x-y)^i$ times its exponent and sum the four contributions to get $D_i(n,j)$. Dilation of the factorials and exponentiation of the logarithm above give four profiles, obtained by summing $T(n,j)$ against $1,D_3,D_5,D_3^2$. Their scalars are $1,c_3,c_5,c_3^2/2$, respectively, since $v_p(c_3)\ge3$ and $v_p(c_5)\ge5$. The bounds follow from $p\mid H_{p-1}^{(2)},H_{p-1}^{(4)}$. For $(1,0,0,0)$ and $n=0,2,3,4$ the profile matrix is
\[
 X=\begin{pmatrix}1&0&0&0\\4&12&60&72\\8&108&1260&1944\\16&576&12000&24192\end{pmatrix},
 \qquad \det X=2^{11}3^6 5^2.
\]
If three profiles suffice, a primitive integer normal to their four evaluations annihilates the first column of $X$ modulo every $p>7$ and hence exactly. It annihilates the second column exactly by division by $p^3$ at infinitely many primes with $v_p(c_3)=3$. This last infinitude follows from Bachmann's main theorem \cite{gnBach}, since $\binom{2p}p-2\equiv12c_3\bmod p^4$. The last two entries of the normal times $X$ cannot both vanish. By the determinant, any common prime divisor belongs to $\{2,3,5\}$. Division by their gcd therefore gives coprime integers $(u,w)$ satisfying
\begin{equation}
 u c_5+w c_3^2/2\equiv0\pmod{p^7}\qquad(p>7).
 \label{gn:rel}
\end{equation}
Conversely, completing $(u,w)$ to a unimodular matrix reduces the last two scalars to one in a fixed integral basis. The first three indices already preclude two profiles. A primitive normal would have to be $\pm(28,-9,1)$ by the first two columns. At $p=11$ its product, for the positive sign, with the chamber values divided by $11^5$ is $10\bmod11$ (\path{profiles/verificar_perfiles.py}).

\subsection{Exact local restrictions}
Let $v_a=\sum_{1\le i<p/2}i^{-a}\bmod p$ for $a=3,5$. Then
\[
 c_3/p^3\equiv v_3/18,\qquad c_5/p^5\equiv v_5/150\pmod p .
\]
Indeed $c_3\equiv-p^2H_{p-1}^{(2)}/6\bmod p^4$ and $c_5\equiv-p^4H_{p-1}^{(4)}/20\bmod p^6$, from the leading coefficients of $L_2,L_4$ and the vanishing of the odd harmonic sums modulo $p$. For $k=2,4$ let $C_k=\sum_{1\le i<p/2}i^{-k}$. Pairing first $i,p-i$ and then $2i,p-2i$ yields
\[
 H_{p-1}^{(k)}\equiv 2 C_k+kpv_{k+1}
 \equiv 2^{1-k} C_k+kp\,2^{-k-1}v_{k+1}\pmod{p^2}.
\]
Elimination gives $H_{p-1}^{(2)}\equiv-pv_3/3$ and $H_{p-1}^{(4)}\equiv-2pv_5/15\bmod p^2$.

If $v_3v_5\ne0$, equation \eqref{gn:rel} forces $p\mid u$, $p\nmid w$ and
\begin{equation}
 \frac{u}{p}\equiv -\frac{25w v_3^2}{108v_5}\pmod p .
 \label{gn:u}
\end{equation}
In particular $v_p(u)=1$. If $v_3=0$ and $v_5\ne0$, then $p^2\mid u$.

The archived GPU results (\path{certificates/gpu/perfiles_cuda.json}) agree with the independent CPU calculation (\path{certificates/g9/potencias.cpp} and \path{certificates/g9/registro.py}) for all $17980$ primes $11\le p\le199999$. The only zero of $v_3$ is $16843$, and the only zero of $v_5$ is $37$. To resolve the latter, write $f_2=\log\binom{2p-1}{p-1}$ and $f_3=f_2+\log\binom{3p-1}{p-1}$. Since $G(1)=0$, $G(2)=f_2$ and $G(3)=f_3$, we get $c_3=(8f_2-f_3)/24$, $c_5=(f_3-4f_2)/120$ modulo $p^7$. At $p=37$ this gives $c_3/37^3\equiv8$ and $c_5/37^6\equiv33\bmod37$. Hence $33u+32w\equiv0\bmod37$.

\subsection{A product bound from a single rational slope}
\begin{proposition}\label{gn:height}
Let $\mathcal P$ be the set of primes from $11$ through $199999$, and put
\[
 P=16843\!\!\prod_{p\in\mathcal P\setminus\{37\}}p,\qquad
 Q=\prod_{p\in\mathcal P\setminus\{16843\}}p.
\]
Any primitive solution of \eqref{gn:rel} satisfies
\[
 P\mid u,\qquad |uw|>\frac{PQ}{4049354}.
\]
The first bound forces $|u|$ to have at least $86651$ digits, and the second forces $|uw|$ to have at least $173288$ digits.
\end{proposition}
\begin{proof}
The divisibility follows from the local restrictions. Neither coordinate can be zero, by the restriction at $11$. Write $u=Px$. There is a unique $0<B<Q$ with the residues
\[
 B\equiv
 \begin{cases}
 -33P/32 & (p=37),\\
 -108v_5\cdot(P/p)/(25v_3^2) & (p\in\mathcal P\setminus\{37,16843\})
 \end{cases}
 \pmod p .
\]
Each residue is nonzero. By \eqref{gn:u} and the calculation at $37$, $w\equiv Bx\bmod Q$.

The file \texttt{gn/g9crt.py} reads the archived pairs in increasing prime order, verifies the two exceptional sets, recomputes both logarithms at $37$, constructs $B$ by successive congruences and verifies every residue. The Euclidean algorithm for $(Q,B)$ gives the regular continued fraction $B/Q=[0;a_1,\ldots,a_k]$ with
\[
 k=168924,\qquad \max_i a_i=a_{151469}=4049352=:K.
\]
The output \texttt{gn/g9crt.json} records the input and slope digests and the digit counts. This computation uses only integer arithmetic.

If $|x|\ge Q$, then $|xw|\ge Q$. Otherwise let $p_i/q_i$ be the last convergent with $q_i\le |x|$, so $q_{i+1}>|x|$. Put $\xi=B/Q$. For every integer $y$,
\[
 \big||x|\xi-y\big|\ge |q_i\xi-p_i|>\frac{1}{(K+2)q_i}.
\]
For the first inequality expand $(y,|x|)$ in the unimodular basis of consecutive convergent vectors $(p_i,q_i),(p_{i+1},q_{i+1})$. If the second coefficient is nonzero the coefficients have opposite signs because $0<|x|<q_{i+1}$. The approximation errors have opposite signs or the last is zero, so no cancellation occurs. If the second coefficient is zero the first has absolute value at least one. For the second inequality the exact error is $1/(q_i[a_{i+1};\ldots,a_k]+q_{i-1})$, with $q_{-1}=0$. The tail is strictly less than $K+1$ since the last digit is at least two. Taking $y$ from $w\equiv Bx\bmod Q$ gives $|xw|>Q/(K+2)$, as required.
\end{proof}
This bound applies even if the sizes of the two coefficients differ greatly. The universal question remains open. For example, infinitude of primes with $v_5\ne0$ would force $u=0$ and rule out three profiles, whereas the infinitude input in \cite{gnBach} concerns $v_3$.

\section{The two ordinary evaluations on the cubic cover}
\label{sec:hesse20}

The root conditions in Section~\ref{sec:debrecen} involve the same
companion of $W$. To obtain the two formulas for $I_P$ below, their analogues for the companion and the derivatives, we couple an exponential generating
function of order three to one of order two. Their differential
equations agree after two differentiations in an auxiliary parameter.
One specialization then uses only the endpoints of a Laurent
polynomial. The other uses a finite dilogarithm at $1/4$.

\begin{theorem}\label{th:hesse20}
Let $p>3$ be prime, $\eta=(\frac p3)$,
$C_n=\binom{2n}n$, $z_-=-1/27$ and $z_+=1/54$. With $W_n$ as in
Section~\ref{ai:periods}, one has
\[
 \eta\sum_{n=0}^{p-1} C_n W_n z^n
 \equiv 4x^2-2p-\frac{p^2}{4x^2}\pmod {p^3}
\]
in the two cases in this table.
\[
 \begin{array}{c|l|l}
 z&\text{condition}&\text{representation}\\ \midrule
 z_- & p>7,\ (\frac p7)=1 &p=x^2+7y^2\\
 z_+ & p\equiv1\bmod4 &p=x^2+y^2,\quad x\ \text{odd}.
 \end{array}
\]
Together with \cite[Theorems~1.7, 1.8, 1.13 and 1.16]{SunYe}
these evaluations give all equalities in
\cite[Conjectures~4.17(i) and 4.20(i)]{SunD}.
\end{theorem}

To specify the use of the other evaluations, let
\[
 D_4(m)=\sum_{k=0}^{p-1}\binom{2k}k^2\binom{4k}{2k}m^{-k},
 \qquad
 D_6(m)=\sum_{k=0}^{p-1}\binom{2k}k\binom{3k}k\binom{6k}{3k}m^{-k}.
\]
The quantities to be identified with the right side of the
theorem, modulo $p^3$, are exactly
\[
\begin{array}{c|c|c}
 &\text{quartic}&\text{sextic}\\ \midrule
 4.17\text{(i)}&D_4(81),\ D_4(-3969)
       &(\frac{-15}p)D_6((-15)^3)\\
 4.20\text{(i)}&D_4(648)
       &\eta D_6(12^3),\ (\frac{33}p)D_6(66^3).
\end{array}
\]
For the first row see \cite[Theorems~1.8 and 1.16]{SunYe},
and for the second see \cite[Theorems~1.7 and 1.13]{SunYe}.
Here $(\frac{-3}p)=\eta$ and $p=11$ cannot occur in the second
row. We will prove the two $W$ evaluations directly, independently
of those four theorems.

Write $N=p-1$, $h=N/2$, $U=U_{p-3}$ as in Proposition~\ref{prop:dbend},
$Y_n=UW_n+3v_n$, and
\[
 P(z)=\sum_{n=0}^h C_n W_n z^n,\qquad
 S(z)=\sum_{n=0}^h C_n Y_n z^n,\qquad \theta=z\,d/dz .
\]
The calculation below also gives, without a splitting condition,
\begin{equation}\label{eq:hesse20slopes}
 ((2+7\theta)S)(z_-)=0,\qquad
 ((2+7\theta)S)(z_+)=3q_p(2)\quad\text{in }\Fp,
 \qquad q_p(2)=\frac{2^{p-1}-1}{p}.
\end{equation}
For $p>7$ split in $\mathbb Q(\sqrt{-7})$, the root of $S$ at $z_-$
therefore has order at least two.

\subsection{The contraction with a moving parameter}

We work in $\Fp$ except when forming integral lifts. Take
$(y_n,c,\rho)=(W_n,0,\eta)$ or $(Y_n,1,-\eta)$, and put $y_*=y_0$.
Thus
\[
 n^2 y_n+(9n(n-1)+3)y_{n-1}+27(n-1)^2y_{n-2}
 =3c\,{\bf1}_{n=1},\qquad
 y_{N-j}=\rho\,27^{-j}y_j .
\]
The recurrence is used from $n=1$ to $N$, with $y_{-1}=0$.
The reversal was proved after Proposition~\ref{prop:dbend}.
Define a linear functional $M$ on polynomials of degree at most $N$
by $M((X-3)^n)=y_n$. Write $A_n=M(X^n)/n!$ and
\[
 A(t)=\sum_{n=0}^N A_nt^n,\qquad
 B(t,a)=e^{-at}\sum_{j\ge0}\frac{t^{2j}}{a^j j!^2},\qquad
 \delta=t\,\partial_t,\quad D=a\,\partial_a .
\]
Use the characteristic-zero definition of $B$ through degree $p$,
reducing modulo $p$ only after the indicated differentiations.
As $A=e^{3t}\sum_{n\le N}y_nt^n/n!$ through degree $N$,
\[
 (\delta^3-27t^3)A=3ct e^{3t}\pmod {t^p},\qquad
 (\delta-D)^2(\delta+2D)B=-27t^3 B .
\]
For the first relation expand $(\delta+3t)^3-27t^3$ and apply
the recurrence multiplied by $n/n!$. In the second relation the
term with exponents $(i+2j,i-j)$ of $(t,a)$ has multiplier $27ij^2$,
which shifts $i,j$ down by one each.

Consider the Laurent polynomial
\[
 F(a)=[t^p] A(2D-3\delta)B .
\]
The only potentially nonintegral term comes from $i=p,j=0$
and its multiplier is $-p$. Thus $[a^p]F=-y_*$, and all powers
lie between $-h$ and $p$. Since
$(\delta-D)^2(\delta+2D)=\delta^3+D^2(2D-3\delta)$, we obtain
\[
 D^2F=[t^p] B(\delta^3-27t^3)A
     =-3c\,g(a)+\text{constant},\qquad
 g(a)=\big((3-a)^2-4/a\big)^h .
\]
In fact the term from degree $p$ of $\delta^3B$ vanishes modulo $p$.
At all other indices $(p-j)^3\equiv-j^3$ moves the derivative to
$A$. The omitted term of degree $p$ in the equation for $A$
contributes only a constant in $a$. Finally
$[t^N]e^{3t}B=-g(a)$ by Wilson's theorem and extraction of the
constant term in $u$ of $(3-a-u-1/(au))^N$, using
$\binom N{2j}C_j=(-4)^j\binom hj$.

To find $[a^0]F$ put $m=\lfloor p/3\rfloor$ and
$b_j=(-1)^j A_{p-3j}/j!^3$ for $1\le j\le m$, with $b_{m+1}=0$.
The equation for $A$ at $p-3j$ gives
\[
 j^3 b_j-(j+1)^3 b_{j+1}
 =\frac c9\frac{(3j)!}{27^j j!^3}
\]
by $1/(p-3j-1)!=(-1)^{3j+1}(3j)!$. Therefore
\[
 [a^0]F=-9\sum_{j=1}^m j b_j
 =-c\sum_{j=1}^m\frac{(3j)!}{27^j j!^3}\,H_j^{(2)}
 =9cU ,
 \qquad H_j^{(2)}=\sum_{k=1}^j k^{-2}.
\]
For the last equality the factorial factor is
$(-m)_j(1+m)_j/j!^2\bmod p$. The contiguous sum and Euler
polynomial evaluation in the proof of \eqref{eq:affalt} give
$2(-1)^m\sum_{j=1}^m(-1)^{j-1}/j^2=-9U$.

Put $x=1/a$, let $l(x)=\sum_{k=1}^N x^k/k$,
$L(x)=\sum_{k=1}^N x^k/k^2$ and set
\[
 V(x)=\sum_{k=1}^h \frac{x^k}{k^2}\sum_{j=k}^h C_j,\qquad
 G(x)=L(x)-\eta(1-x^p)V(x).
\]
Since $(3-a)^2-4/a=(a-1)^2(1-4/a)$,
\[
 g(a)=\Big(\sum_{i=0}^N a^i\Big)\sum_{j=0}^h C_j a^{-j}.
\]
For $1\le k<p$ the coefficients at $-k,p-k$ are
$\sum_{j=k}^h C_j$ and $\eta-\sum_{j=k}^h C_j$, respectively,
since $\sum_{j=0}^h C_j=(-3)^h=\eta$. Dividing both coefficients
by $k^2$ and restoring the two constants gives
\begin{equation}\label{eq:hesse20F}
 F(a)=9cU-y_*a^p-3c\eta a^p G(1/a).
\end{equation}
In particular $F(1)=9cU-y_*$ and $DF(1)=0$.

\subsection{The specialization at four}

Both the value and the first derivative at four can be calculated
from finite logarithms. We give the details because in characteristic
$p$ taking a primitive leaves several coefficients undetermined.
Write $q_2=q_p(2)$ and $q_3=(3^{p-1}-1)/p$ modulo $p$.
We claim
\begin{equation}\label{eq:hesse20G}
 (xG'(x))|_{x=1/4}=q_2/2,\qquad
 G(1/4)+q_2^2/2=3\eta U/4 .
\end{equation}

Put $x=(1-t^2)/4$, $g_1(t)=xG'(x)$ and $g_2(t)=G(x)$.
With $b^2=-3$, write $\xi=1/b$, $B_0=b^p=\eta b$,
$\Xi=\xi^p$, and $w=(1+b)/2$, so $w^{-1}=(1-b)/2$.
All these computations are valid in the quadratic extension if needed.
Directly from $V$,
\[
 (x\partial_x)^2G
 =-x^p+\eta\,\frac{x(1-x^p)}{1-x}(1-4x)^h .
\]
It follows that
\[
 g_1'(t)=\frac{t(1-t^{2p})}{2(1-t^2)}
          -\frac{\eta t^p(3+t^{2p})}{2(3+t^2)} .
\]
Define $E(s)=\big((1+s^p)l(s)-(1-s^p)l(-s)\big)/2$.
This is the sum of $s^j/j$ over odd $1\le j<2p$, $j\ne p$.
Termwise integration now gives
\begin{equation}\label{eq:hesse20g1}
 g_1(t)=c_0+c_2 t^{2p}+\tfrac14 l(t^2)
                     -\tfrac12 B_0t^p E(t/b).
\end{equation}
Indeed the two geometric sums have cancelling coefficients at
$t^{2p-1}$, and all terms are even after integration, of degree
below $3p$. The definition of $G$ gives
$c_2=(c_0-l(1/4))/3$ by comparing degrees zero and $2p$.
For the logarithms use the binomial formula of \eqref{eq:cyclolog19}.
Since $1\pm b$ are twice sixth roots of unity, the needed values are
\[
 l(-1)=-2q_2,\qquad l(1/4)=2q_2-3q_3/4,\qquad
 l(\pm\xi)=q_3/2-(1\mp\Xi)q_2 .
\]
In particular $E(1/b)=\Xi q_3/2$.
Setting $t=1$ in \eqref{eq:hesse20g1} and using $g_1(1)=0$
gives $c_0=q_2/2$.

For the second integral write $s=t^p$ and
$g_1(t)=c_0+c_2s^2+\sum_r d_r(s)l(t/r)$ with
\[
 d_1(s)=(1+s)/4,\quad d_{-1}(s)=(1-s)/4,\qquad
 d_{\pm b}(s)=(\mp B_0s-s^2)/4 .
\]
This follows by separating the even powers in $l(t^2)$.
Since $g_2'(t)=g_1(t)\sum_{a=\pm1}1/(t-a)$, use the primitive
from \eqref{eq:split18prim} with the following coefficients.
\[
\begin{aligned}
 K_{ar}(t)&=(a/r)^p L(1-t/a)
       +(1-a/r)^p L((t-a)/(r-a)),\\
 H_a(s)&=c_2(s+a)+
       \sum_r\frac{d_r(s)-d_r(a)}{s-a}\,l(a/r),\\
 J(t)&=\sum_{a=\pm1}\left(\sum_r d_r(s)K_{ar}(t)
                              +a H_a(s)l(t/a)\right).
\end{aligned}
\]
The second summand of $K_{ar}$ is omitted at $r=a$.
Indeed $(t-a)K_{ar}'=l(t/r)-l(a/r)$ and $g_1(a)=0$.
Using $a(d/dt)l(t/a)=(t-a)^{p-1}-t^{p-1}$ leaves
$g_2'-J'=\sum_a H_a(t^p)t^{p-1}$, which is zero since a
polynomial derivative has no terms of degrees $p-1,2p-1$.
Both $J$ and $g_2$ are even of degree below $3p$.
Thus $g_2-J$ is affine in $t^{2p}$. The expression defining $G$
gives $[t^{2p}]g_2=(g_2(0)-L(1/4))/3$, while $g_2(1)=0$. Hence
\[
 4g_2(0)=3\big(J(0)+[t^{2p}]J-J(1)\big)+L(1/4).
\]
To make the evaluation explicit, let $\nu$ run over $w,w^{-1}$.
The coefficients of $K_{ar}(0)$ in $J(0)+[t^{2p}]J$ are
$1/4$ for $r=\pm1$ and $-1/4$ for $r=\pm b$.
The arguments $-a/(r-a)$ are $1/2$ or $\nu/2$.
At $t=1$ only $a=-1$ contributes, with $H_{-1}(1)=0$ by the
logarithms above and $\sum_r(-1/r)^pd_r(1)=0$.
Substituting $2/(1\pm b)=w^{\mp1}$ gives
\[
\begin{aligned}
 3\big(J(0)+[t^{2p}]J\big)&=3L(1/2)-\sum_\nu(1+\nu^p)L(\nu/2),\\
 3J(1)&=-\sum_\nu(2-\nu^p)L(\nu).
\end{aligned}
\]

We finish the simplification using the identities for $l,L$ in the
proof of Proposition~\ref{prop:r19reverse}. First
$\sum_\nu\nu^p L(\nu)=0$ by $l(w)=0$ and the square identity,
and $L(1/2)=-q_2^2/2$. We next verify
\[
 \sum_\nu(1+\nu^p)L(\nu/2)=L(1/4)-L(1/2).
\]
For $u=\pm\xi$ pair $\nu/2=-u/(1-u)$ with that $u$. Then
$1+\nu^p=3(1-u^p)/2$. The change of argument and the square
identity give
\[
 (1+\nu^p)L(\nu/2)
 =\tfrac32\big(L(1-u)-L(u)\big)
 =-\tfrac98(1+u^p)\big(L(u)+l(u)^2/2\big).
\]
Summing and applying duplication at $\xi$ gives
\[
 -\tfrac9{16}L(-1/3)
 -\tfrac9{16}\sum_{u=\pm\xi}(1+u^p)l(u)^2
 =-\tfrac9{16}L(-1/3)-\tfrac12 l(1/4)^2+q_2^2/2 .
\]
Here the last equality uses the displayed logarithms and $\Xi^2=-1/3$.
The same two identities at $1/4$ identify the result with
$L(1/4)-L(1/2)$. Finally
\[
 \sum_\nu L(\nu)=\tfrac13\sum_{j=1}^{m}\frac{(-1)^j}{j^2}
                 =\tfrac32\eta U
\]
by $\sum_\nu \nu^k=(-1)^k(3{\bf1}_{3\mid k}-1)$,
$\sum_{k=1}^N(-1)^k/k^2=0$ and the Euler evaluation above.
Substitution proves \eqref{eq:hesse20G}. Consequently
\begin{equation}\label{eq:hesse20at4}
 F(4)=-4y_*+6c\eta q_2^2,\qquad DF(4)=6c\eta q_2 .
\end{equation}

\subsection{From the two contractions to the root conditions}

Let $\Delta=(X-a)^2-4/a$, and abbreviate
\[
 H=M(\Delta^h),\quad K_0=M(X\Delta^h-X^p),\qquad
 Z=\sum_{j=0}^h C_jy_jz^j,\qquad I_Z=\sum_{j=0}^h C_jy_jz^j/(j+1).
\]
We have
\begin{equation}\label{eq:hesse20mom}
 F=3aH-4K_0-4a^py_* .
\end{equation}
Indeed let $m_j$ be the constant term in $u$ of
$(a+u+1/(au))^j$. Then $B=\sum_j(-1)^j m_j t^j/j!$,
and $\Delta^h=\sum_{j=0}^N m_j X^{N-j}$ in the field by
the same binomial calculation used for $g$. Thus $[t^N]AB=-H$,
and $[t^p]A\delta B=K_0+a^py_*$ since $m_p=a^p$ modulo $p$.
Now $(2D-3\delta)B=(-3at-4\delta)B$, as one sees on each monomial.

For $a=1,4$ write $d=4,-2$, respectively. Then
$\Delta=(X-3)(X-3+d)$ and $z=-d/108$ is $z_-,z_+$, respectively.
Expanding in $X-3$ and using reversal gives
\[
 H=\rho Z,\qquad
 K_0=3H+\rho\,\tfrac d2(I_Z-2Z)-3y_* .
\]
Indeed the terms with powers $N-j$ in
$(X-3)\Delta^h-(X-3)^p$ have coefficients
$d^{j+1}\binom h{j+1}$, and
$2\binom h{j+1}=(1/(j+1)-2)\binom hj$.
The constant $-3y_*$ comes from $(X-3)^p-X^p$.
For the derivative take $D$ before restricting $a$ in
\eqref{eq:hesse20mom}, so that
\[
 DF=3aH+ M\big((3a-4X)(a(X-a)-2/a)\Delta^{h-1}\big).
\]
At $a=1$ and $4$ the rational factors
$(3a-4X)(a(X-a)-2/a)/\Delta$ simplify to
$-4+7/(X+1)$ and $-16-14/(X-5)$, respectively.
Varying $d$ in $M((X-3)^h(X-3+d)^h)=\rho Z(-d/108)$
gives $\rho\theta Z=-dM(\Delta^h/(X-3+d))/2$.
Together the evaluations are
\[
\begin{array}{c|c|l|l}
 a&z&F& DF\\ \midrule
 1&z_-&-\rho(8I_Z-7Z)+8y_* &-\rho(2Z+7\theta Z)/2\\
 4&z_+&4\rho(I_Z-2Z)-4y_* &-2\rho(2Z+7\theta Z).
\end{array}
\]
Using \eqref{eq:hesse20F} and \eqref{eq:hesse20at4}, we obtain
\eqref{eq:hesse20slopes}, $(2+7\theta)P=0$ at each point and
\begin{equation}\label{eq:hesse20cat}
 \begin{array}{c|cc}
 & I_P & I_S\\ \midrule
 z_- &(7P+9\eta)/8 & 7S/8\\
 z_+ & 2P & 2S-3q_2^2/2 .
 \end{array}
\end{equation}

\subsection{Comparison on the cubic cover}

We recall the quotient calculation on the cubic cover to fix
the normalization of its error term. Write
$\Phi(z)=\sum_{n\ge0} C_n W_n z^n$, $\Phi_p$ for its truncation
below degree $p$, and $q=e^{2\pi i\tau/3}$ for the local parameter
at the cusp. With $z=1/(j^{1/3}-12)$ the canonical quotient has the form
\[
 \Psi=\Phi(z(q))/\Phi(z(q^p))
      \equiv\Phi_p(z)+p^2 z^p R_p(z)\pmod{p^3},\qquad
 \deg R_p\le h .
\]
We prove this form together with the degree bound.
Put $\mathfrak j=j^{1/3}=E_4/\eta_{\rm D}^8$ with
$\eta_{\rm D}$ the Dedekind eta function, and
$\Theta=\Phi(z(q))$. By \eqref{ai:periodtable},
$\Theta^2=\eta_{\rm D}^8(\mathfrak j-12)$. The kernel $\Gamma$
of the character of $\mathfrak j$ on $\mathrm{PSL}_2(\mathbb Z)$
is the preimage of the normal Klein group in $\mathrm{PSL}_2(\mathbb F_3)$.
Indeed the standard generators $\mathsf S,\mathsf T$ act on
$\mathfrak j$ by multiplication by $1,e^{-2\pi i/3}$, respectively,
and the same character factors through that quotient. Thus
$\mathfrak j$ is a Hauptmodul by degree three. There is one cusp
of width three. The three elliptic points above $j=1728$ have
order two, and $\mathfrak j(i)=12$ by positivity. Consequently
$\Theta$ is holomorphic with a simple zero over $\mathfrak j=12$
in the upper half-plane parameter. Its weight-two character on
$\Gamma$ is a sign. On $\mathsf T^r\mathsf S\mathsf T^{-r}$ for
$r=0,1,2$ the signs are $+,-,-$ by the zero orders and the action
on the local parameters. These elements generate $\Gamma$ by
rewriting with coset representatives $1,\mathsf T,\mathsf T^2$
and using $(\mathsf S\mathsf T)^3=1$ to express $\mathsf T^3$.
Their reductions are the three nonidentity elements of the Klein
group, so this sign factors through it with kernel generated by
the reduction of $\mathsf S$.

Write $\Theta|\alpha=\det(\alpha)(c\tau+d)^{-2}\Theta(\alpha\tau)$
for a matrix with bottom row $(c,d)$. Use the representatives
\[
 \alpha_\infty=\begin{pmatrix}p&0\\0&1\end{pmatrix},\qquad
 \alpha_k=\begin{pmatrix}1&3k\\0&p\end{pmatrix},\quad 0\le k<p .
\]
They represent all index-$p$ sublattices and have the same
projective reduction modulo three. Hence right multiplication by
$\gamma\in\Gamma$ permutes them up to left factors whose reductions
are conjugates of that of $\gamma$ by $\operatorname{diag}(p,1)$.
This conjugation preserves the character because it fixes the
reduction of $\mathsf S$ projectively. It follows that
\[
 \sum_i T_i(z) Z^i=p^{2p}\prod_\alpha
           \big(1-Z(\Theta|\alpha)/(p\Theta)\big)
\]
has invariant coefficients. Their only possible poles occur at
$\mathfrak j=12$, with coarse orders at most $\lfloor i/2\rfloor$,
so $T_i$ is polynomial of at most that degree in $z$.
At the cusp the quotients inside the product are $1/\Psi$ and
$p^{-2}\Theta(\zeta_p^k q^{1/p})/\Theta(q)$, using the series in
$q$ and a primitive $p$th root $\zeta_p$. The product is
$p$-integral by the prefactor. Its coefficients are rational
series in $q$, since replacing $q^{1/p}$ by $\zeta_p q^{1/p}$
or conjugating $\zeta_p$ permutes the factors. As
$z=q+O(q^2)$ has integral coefficients, $T_i\in\mathbb Z_{(p)}[z]$. Reduction at
$\zeta_p=1$ gives $T_{p+1}\equiv1\bmod p$. Counting powers of
$p$ gives $p^4\mid T_i$ for $i\le p-2$. At $i=p-1$ the only
terms of lower valuation together contain $p^2$ times the sum
of $1/\Theta(\zeta_p^k q^{1/p})$ over $k$, thus another factor
$p$. Since $\Psi$ is a unit series and a root, it follows that
$T_{p+1}\Psi+T_p\equiv0\bmod p^3$.

\smallskip\noindent\emph{Formal comparison and its leading error.}
Put
\[
 A_*=1+36z+432z^2,\qquad B_*=12z+324z^2 ,
\]
\[
 K(f,g)=A_*(f\theta^2g+g\theta^2f-\theta f\,\theta g)
          +\tfrac12(\theta A_*)\theta(fg)+B_*fg.
\]
Direct differentiation gives $\theta K(f,g)=f\,\mathcal Lg+g\,\mathcal Lf$,
where
\[
 \mathcal L=\theta^3+6z(2\theta+1)(3\theta^2+3\theta+1)
             +108z^2(\theta+1)(2\theta+1)(2\theta+3).
\]

The mirror relation
$d\log z/d\log q=\sqrt{A_*}\Phi$ follows by squaring, using
$\Phi^2=(1-12/j^{1/3})E_4$ and \eqref{ai:e4}, then comparing
constant terms. Put $\partial=q\,d/dq$. For every $f$ one has
\[
 \partial^3(f/\Phi)=\sqrt{A_*}\Phi^2\mathcal Lf .
\]
Indeed the leading coefficients agree and both sides annihilate
$\Phi,\Phi\log q,\Phi(\log q)^2$. To see the latter property on
the right, use $\mathcal L\Phi=0$ by recurrence and
$K(\Phi,\Phi)=0$ by differentiation and the zero constant term
in characteristic zero. In the expansion of $\mathcal L(\Phi g)$
in $\partial^j g$ the coefficient at $j=2$ vanishes by the mirror
relation and that at $j=1$ is $K(\Phi,\Phi)/(\sqrt{A_*}\Phi^2)$.
Thus $\mathcal L\Psi\equiv0\bmod p^3$ by the chain rule at $q^p$.

The only terms of $\mathcal L\Phi_p$ occur in degrees $p$ and $p+1$.
The first coefficient is $-p^3 C_p W_p$. The second is
$108p(4p^2-1)C_{p-1}W_{p-1}\equiv108\eta p^2\bmod p^3$ since
$C_{p-1}/p\equiv-1$ and $W_{p-1}\equiv\eta\bmod p$.

In particular $\Psi$ is a \emph{formal} series in $z$, and the
last congruence is a formal identity. Put
\[
 A(z)=-T_p(z)-T_{p+1}(z)\Phi_p(z).
\]
It has degree at most $p+h$ and satisfies
$A\equiv T_{p+1}(\Psi-\Phi_p)\bmod p^3$.

The coefficients of $\Psi-\Phi_p$ vanish below $p$ and
\[
 [z^p](\Psi-\Phi_p)=C_pW_p+6
    \equiv -18\eta p^2 U\pmod{p^3}
\]
by Proposition~\ref{prop:dbend} and Wolstenholme's congruence
\cite{doWolst}, since $\Phi(z(q^p))=1-6z^p+O(z^{p+1})$.
As $\mathcal L(\Psi-\Phi_p)\equiv0\bmod p^2$, its recurrence has
unit leading coefficient $n^3$ for $p<n\le p+h$. Induction gives
divisibility of the difference by $p^2$ through degree $p+h$.
This proves $A\in p^2\Zp[z]$. Below degree $p$ the coefficients
of $A$ are even divisible by $p^3$. Thus
\[
 A/p^2\equiv z^pR_p(z)\pmod p,\qquad \deg R_p\le h .
\]
Using $T_{p+1}\equiv1\bmod p$ gives the claimed comparison in
all degrees. Since $\theta$ commutes with multiplication by $z^p$
modulo $p$, the boundary coefficients just computed give
$\mathcal L R_p=-108\eta z$ and $R_p(0)=-18\eta U$ over $\Fp$.
The recurrence through degree $h$ now gives
$R_p=-18\eta S$, because $\mathcal LS=6z$ there by the
companion recurrence and $2h+1=p$.

\smallskip\noindent\emph{Evaluation at the two CM points.}
Take $\tau=(3+\sqrt{-7})/2,2i$, respectively. The values
$j=-15^3,66^3$ are classical \cite[\S12]{doCox}. Since $q$ is
real in both cases, $\mathfrak j=-15,66$, respectively, and
$z_*=z(\tau)$ equals $z_-$ or $z_+$. In the second case write
$y=2s$. Consider the matrices and their eigenvalues
\[
\begin{array}{c|c|c}
 &\alpha&\lambda=c\tau+d\\ \midrule
 z_-&\begin{pmatrix}x+3y&-8y\\2y&x-3y\end{pmatrix}
                      &x+y\sqrt{-7}\\[3pt]
 z_+&\begin{pmatrix}x&-4s\\s&x\end{pmatrix}
                      &x+2si .
\end{array}
\]
Each has determinant $p$ and fixes $\tau$. Factor
$\alpha=\gamma\alpha_j$ using the representatives above,
with $\gamma\in\mathrm{SL}_2(\mathbb Z)$. Modulo three, $\alpha$
has rows $(x,u),(-u,x)$ for $u=y,-s$, respectively, and
$\alpha_j$ is projectively $\operatorname{diag}(p,1)$.
If $p\equiv1\bmod3$, precisely one of $x,u$ vanishes modulo
three, so $\gamma$ reduces projectively to $1$ or $\mathsf S$.
Otherwise both are nonzero and $\gamma$ reduces projectively to
$\left(\begin{smallmatrix}-x&u\\u&x\end{smallmatrix}\right)$,
an involution distinct from $\mathsf S$. Thus $\gamma$ belongs
projectively to $\Gamma$ and its character is $\eta$.
Consequently
\[
 \eta(\Theta|\alpha_j)(\tau)=(\Theta|\alpha)(\tau)
       =p\Theta(\tau)/\lambda^2 .
\]
As $\Theta(\tau)\ne0$, $Z_*=\eta\lambda^2$ is an exact root of
$\sum_i T_i(z_*)Z^i$. Choose the embedding at $p$ under which
$\lambda$ is a unit. Such a choice exists since
$\lambda\bar\lambda=p$ and $\lambda+\bar\lambda=2x$ is a unit.
All coefficients are integral at $p$ because $z_*$ is.
Dividing the root relation by $Z_*^p$ and using the divisibilities
of the $T_i$ yields
\[
 \eta\lambda^2\equiv-\frac{T_p(z_*)}{T_{p+1}(z_*)}
 \equiv\Phi_p(z_*)-18\eta p^2z_*^p S(z_*)\pmod{p^3}.
 \tag{CMW}\label{eq:cmw22}
\]
Only polynomials have been specialized. Finally
$\lambda^2+\bar\lambda^2=4x^2-2p$ and
$\bar\lambda^2=p^2/\lambda^2$ give
$\lambda^2\equiv4x^2-2p-p^2/(4x^2)\bmod p^3$. In particular
$P(z_*)$ is a unit since $P\equiv\Phi_p\bmod p$.

\begin{proof}[Proof of Theorem~\ref{th:hesse20}]
We use a quadratic identity, spelling out the coefficient of $z^p$ for $P$ and for the companion.
The recurrence gives $\mathcal LP=0$, $\mathcal LS=6z$.
At the two upper boundaries the multipliers contain $2h+1$.
Thus, by the degree bound $2h+2=p+1$ and vanishing constant terms,
only the terms at degree $p$ remain to be determined in
\[
 K(P,P)=0,\qquad K(P,S)=6z I_P-12\eta z^p,\qquad K(S,S)=12z I_S .
\]
For inputs with unweighted coefficient sequences $y_j,y'_j$
before multiplication by $C_j$, the coefficient at $p$ is
\[
 3y_h y'_h+27(y_h y'_{h-1}+y_{h-1}y'_h)
\]
by $C_h=(-1)^h$ and $C_{h-1}/C_h=1/8$.
Reversal and the recurrence at $h$ give
$y_{h+1}=27\rho\,27^h y_{h-1}=-3y_h-27y_{h-1}$.
Thus for $h$ even one has $Y_h=0$ and $W_h=-18W_{h-1}$,
and for $h$ odd one has $W_h=0$ and $Y_h=-18Y_{h-1}$.
The diagonal coefficients vanish. The mixed coefficient equals
$-27(-1)^h(W_{h-1}Y_h-W_hY_{h-1})=-12\eta$,
since taking determinants in the recurrence gives
$W_{h-1}Y_h-W_hY_{h-1}=3\cdot27^{h-1}/h^2$.
This proves all three identities.

At the ordinary points of the theorem $P$ is a unit by the
comparison just proved.
Evaluate the quadratic form on the difference of the two
derivative vectors for $S$ and $(S(z)/P(z))P$, keeping the
ratio constant during differentiation. The first component is zero.
Using $\theta P/P=-2/7$ this yields
\[
 12z\left(I_S-\frac SP(I_P-2\eta)\right)
 =-A_*\big(\theta S+2S/7\big)^2 .
\]
At $z_-$ the right side vanishes and the parenthesis equals
$7\eta S/(8P)$ by \eqref{eq:hesse20cat}. At $z_+$ we have
$A_*=49/27$ and the right side equals $-q_2^2/3$ by
\eqref{eq:hesse20slopes}. The term $12z_+(-3q_2^2/2)$ cancels
this value, leaving $24z_+\eta S/P=0$. In either case $S(z)=0$.

Since $R_p=-18\eta S$ vanishes at the corresponding point, the
comparison \eqref{eq:cmw22} proves the theorem.
\end{proof}

The script \texttt{hesse20.py} checks both moment pairs for all
$667$ primes from $5$ through $5000$, with $326$ and $329$ ordinary
comparisons, respectively. It also checks all Laurent coefficients
of \eqref{eq:hesse20F} through $p=211$ and computes $W_n$ by the
defining binomial sum for $p\le101$. The separate script
\texttt{cubic\_check.py} tests \eqref{eq:dbcartier22} coefficient
by coefficient for $5\le p\le47$ and $1\le n\le7$, and both
full chains, including the quartic and sextic terms, through
$p=997$.

\section{The fourth digit at base \texorpdfstring{$-27$}{minus 27}}\label{sec:Wweighted}
A constant-term identity over $\mathbb Q$ relates the weighted sum to
two Laurent polynomials. Using negative powers in the first factor
of the contraction makes the two boundary terms visible before
reduction. We use $W$ from Section~\ref{sec:debrecen} and $U_n$
from Proposition~\ref{prop:dbend}.

\begin{theorem}\label{th:Wweighted}
For every prime $p>3$, with $\eta=(\frac p3)$,
\[
 \sum_{n=0}^{p-1}(7n+2)\binom{2n}{n}\frac{W_n}{(-27)^n}
       \equiv 2\eta p-4p^3U_{p-3}\pmod{p^4}.
\]
This proves the second display in \cite[Conjecture~4.29]{SunD}.
\end{theorem}

\subsection{An exact identity with two boundary terms}
For a Laurent polynomial $P(a)$ over $\mathbb Q$ write
$\mathcal I(P)=\sum_{m\ne0}([a^m]P)/m$. Define
\[
 P_j(a)=\operatorname{CT}_x(3-a+x+1/(ax))^j,\qquad C_j=\binom{2j}j.
\]
Thus $P_j(1)=C_j$.

\begin{lemma}\label{lem:Wexact}
For every integer $N\ge1$ one has
\[
 \frac12\sum_{n=0}^{N-1}(7n+2)C_n W_n(-27)^{-n}
 =-\frac{N^2}{(-27)^{N-1}}\left(
 W_N\mathcal I(P_{N-1})+W_{N-1}\mathcal I(P_N)\right).
\]
\end{lemma}
\begin{proof}
Use $\theta=t\,d/dt$, $D=a\,d/da$ and put
\[
 h_n=n!W_n(-27)^{-n},\quad
 A=e^{3t}\sum_{n=0}^{N-1}h_nt^{-n-1},\quad
 B=e^{-at}\sum_{j\ge0}\frac{t^{2j}}{a^j j!^2}.
\]
The coefficient of $t^j$ in $e^{3t}B$ is $P_j(a)/j!$.
Conjugating $\theta^3-27t^3$ by $e^{3t}$ gives
$\theta^3+3t(3\theta^2+3\theta+1)+27t^2(\theta+1)$.
For an interior coefficient of $t^{-n}$ this gives
$-n^3h_{n-1}+(9n^2+9n+3)h_n-27(n+1)h_{n+1}=0$
by the recurrence of row B. At $n=0$ use $27h_1=3h_0$.
The only missing terms therefore give
\[
 (\theta^3-27t^3)A=e^{3t}
 \left(27Nh_N t^{1-N}-N^3h_{N-1}t^{-N}\right).
\]
On the term $(-at)^i t^{2j}/(a^j i!j!^2)$ the operators
$\theta-D$ and $\theta+2D$ act by $3j$ and $3i$,
respectively. Decreasing both indices by one gives
$(\theta-D)^2(\theta+2D)B=-27t^3B$.
Consequently, for $F=\operatorname{CT}_t A(2D-3\theta)B$,
\[
 D^2F=\operatorname{CT}_t B(\theta^3-27t^3)A
   =-\frac{N^2}{(-27)^{N-1}}(W_NP_{N-1}+W_{N-1}P_N).
\]
Here we used $\operatorname{CT}_t\theta(AB)=0$ three times.
We have $\mathcal I(D^2F)=(DF)(1)$.

To evaluate this derivative let
$J=e^{-at}\sum_{j\ge0}j t^{2j}/(a^j j!^2)$. Then
$DB=-atB-J$, $\theta B=-atB+2J$, $DJ=-atJ-(t^2/a)B$.
It follows that $D(2D-3\theta)B$ at $a=1$ is
$tB+7t^2B+7tJ$. Multiplying by $e^{3t}$ turns this into
$t(1+7\theta/2)(e^{3t}B)$ at $a=1$. Taking the constant term
with $e^{-3t}A$ proves the formula.
\end{proof}

\subsection{The two Laurent integrals}
Fix $p>3$, $h=(p-1)/2$ and $U=U_{p-3}$. Put
$\Delta=(3-a)^2-4/a=(1-a)^2(1-4/a)$.
Let $\lambda,\mu$ have sum $3-a$ and product $1/a$, and set
\[
 V=\frac{\lambda^p-\mu^p}{\lambda-\mu}.
\]
This is a Laurent polynomial by symmetry.
\begin{lemma}\label{lem:Wreduce}
In $\mathbb Z_{(p)}$ one has
\[
 \mathcal I(P_p)+1/p\equiv0,\qquad
 \mathcal I(P_{p-1})\equiv 2pU-\mathcal I(V)\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
Expanding $(1+x)^j(\lambda+\mu/x)^j$ by constant terms gives
$P_j=\sum_{i=0}^j\binom ji^2\lambda^i\mu^{j-i}$. Indeed the two
off-diagonal coefficients in the product have product $1/a$.
Since $\big((-1)^i\binom{p-1}i-1\big)^2$ is divisible by $p^2$,
\begin{equation}\label{eq:WsplitV}
 P_{p-1}\equiv 2\Delta^h-V\pmod{p^2},\qquad
 P_{p-1}\equiv\Delta^h\pmod p .
\end{equation}
All Laurent exponents here lie between $-h$ and $p-1$.
Differentiating the constant term for $P_p$, the contributions of
$x$ and $1/(ax)$ against the $(p-1)$st power are equal, giving
\[
 \frac{2}{p}DP_p=3(1-a)P_{p-1}-P_p
 \equiv 3(1-a^p)(1-4/a)^h-(3-a^p)\pmod p.
\]
For $1\le j\le h$ the coefficients at $-j,p-j$ on the right cancel
in pairs after division by the squares of the exponents modulo $p$.
The other exponents are $0,p$, and $[a^p]P_p=-1$.
This gives the first congruence.

For the second, partial fractions of
$(p-1)!/\prod_{i=0}^{p-1}(X+i)$ at $X=-j$ give
\[
 \sum_{\substack{0\le i<p\\i\ne j}}
 \frac{(-1)^i\binom{p-1}i}{i-j}
 =(-1)^j\binom{p-1}j(H_j-H_{p-1-j})
 \equiv -p H_j^{(2)}\pmod{p^2}.
\]
We used $H_{p-1}\equiv0\bmod p^2$ \cite{doWolst} and
$H_j^{(2)}=\sum_{i=1}^j1/i^2$.
It follows that $\mathcal I(\Delta^h)\equiv-p\sum_{j=0}^h C_j H_j^{(2)}$.
Put $B_0=\sum_{j=1}^h C_j/j^2$ in $\mathbb F_p$.
The harmonic identity in the proof of
Proposition~\ref{prop:r19endpoints} gives
$\sum_{j=0}^h C_j H_j^{(2)}=-\eta B_0/3$.
At $p=5$ this also follows directly from $H_1^{(2)}=1$, $H_2^{(2)}=0$,
$B_0=1$ and $\sum_{j=0}^2 C_jH_j^{(2)}=2$ in $\mathbb F_5$.
For $n=\lfloor p/3\rfloor$ we have
\begin{equation}\label{eq:Wnorm}
 B_0=\frac23\sum_{j=1}^n\frac{(-1)^j}{j^2}=3\eta U.
\end{equation}
The first equality follows by adding the finite dilogarithms at two
primitive sixth roots as in the proof of Proposition~\ref{prop:r19reverse},
valid for both residue classes by reversal. The second follows
from the Euler polynomial evaluation following \eqref{eq:affalt},
since $(-1)^n=\eta$. Substitution into \eqref{eq:WsplitV} proves the claim.
\end{proof}

\subsection{Integration on a rational cover}
The following calculation determines the remaining Laurent integral.
The correction at the pole over $a=0$ is essential to its value.

\begin{lemma}\label{lem:Wpole}
One has $\mathcal I(V)\equiv 3pU\pmod{p^2}$.
\end{lemma}
\begin{proof}
Work over the unramified extension containing the two primitive sixth
roots $u,v$ with $u+v=uv=1$. Put
$d_j=(u^j-v^j)/(u-v)$ and $c_j=u^j+v^j$.
Use the rational parametrization
\[
 a=-(1-t)^2/t,\qquad
 \lambda=-t^2/(1-t),\qquad \mu=1/(t(1-t)).
\]
Then $a=1$ at $u,v$ and
\begin{equation}\label{eq:Wdiff}
 V\,\frac{da}{a}=-\frac{t^{-p}(1+t^{3p})}{(1-t)^p(1-t+t^2)}\,dt .
\end{equation}
Put $Y(t)=\sum_{m\ne0}([a^m]V)a(t)^m/m$. Its derivative is
\eqref{eq:Wdiff} minus $([a^0]V)\,da/a$. This last differential
has only simple poles. The rational function $Y$ is invariant under
$t\mapsto1/t$. Its only possible poles lie at $0,1,\infty$, of order
at most $p-1$. Consequently
\[
 Y(t)=K+\sum_{m=1}^{p-1}\big(b_m(t^m+t^{-m})+e_m(1-t)^{-m}\big).
\]
The constant term in $1-t$ at $t=1$ is zero. Indeed the positive
powers of $a$ vanish, and $a^{-j}=(-t)^j(1-t)^{-2j}$ has only
negative powers for $j>0$. Thus $K=-2\sum b_m$. Averaging at $u,v$
gives $\mathcal I(V)=\sum_m((c_m-2)b_m+c_m e_m/2)$.

Write $E_m=\sum_{k=1}^{p-1-m}d_{p-m-k}/k$. By
$(1-t+t^2)^{-1}=\sum_{j\ge1}d_jt^{j-1}$, the principal parts
of \eqref{eq:Wdiff} give
\[
 mb_m\equiv d_{p-m}+pE_m,\qquad
 me_m\equiv-2d_{p-m}+pE_m\pmod{p^2}.
\]
For the first expansion use $(1-t)^{-p}\equiv1+p\sum_{k=1}^{p-1}t^k/k$
through degree $p-1$. For the second put $s=1-t$.
The numerator after extracting $s^{-p}/(1-s+s^2)$ in the
$d s$ differential is $(1-s)^{-p}+(1-s)^{2p}$, which is
$2-p\sum_{k=1}^{p-1}s^k/k$ in the same range.
Since $u^p+v^p=1$, expanding $(1-u)^p$ and $(1-v)^p$ gives
$\sum_{j=1}^{p-1}u^j/j\equiv p\sum_{j=1}^{p-1}u^jH_{j-1}/j\bmod p^2$
and its conjugate. It follows that
\[
 \sum_{m=1}^{p-1}\frac{d_{p-m}}m
 \equiv p\sum_{m=1}^{p-1}\frac{d_{p-m}H_{m-1}}m
 =\frac p2\sum_{m=1}^{p-1}\frac{E_m}m\pmod{p^2}.
\]
The last equality groups pairs by $m+k$.
Combining these formulas yields
\begin{equation}\label{eq:Wtriangle}
 \mathcal I(V)\equiv\frac{3p}{2}
 \sum_{\substack{m,k\ge1\\m+k<p}}\frac{(c_m-2)d_{p-m-k}}{mk}
 \pmod{p^2}.
\end{equation}

It remains to evaluate the triangle sum in the residue field. Write
$l(x)=\sum_{i=1}^{p-1}x^i/i$, $L(x)=\sum_{i=1}^{p-1}x^i/i^2$ and
\[
 T(x,y)=\sum_{\substack{m,k\ge1\\m+k<p}}\frac{x^my^k}{mk},\qquad
 Q(y)=T(y^2,y)+T(1,y)-2T(y,y).
\]
Put $r=u^p$, $s=v^p$, so $r+s=rs=1$.
The sum in \eqref{eq:Wtriangle} is
$(rQ(v)-sQ(u))/(u-v)$. For $y=u,v$, $l(y)=0$ and
\[
 T(1,y)=L(y)-L(1-y),\qquad T(y,y)=-2L(1-y).
\]
Indeed $H_{p-1-k}=H_k$ in the field and
$\sum y^kH_{k-1}/k=-L(1-y)$, as proved in
Proposition~\ref{prop:r19endpoints}. The same differentiation
works for $p=5$, or one may expand the four terms directly.

For the mixed term we use
\[
 T(x,y)=x^pL(y/x)-L(1-x)
 +(1-y)^p\left(L\left(\frac{1-x}{1-y}\right)
                      -L\left(\frac1{1-y}\right)\right),\quad y=u,v .
\]
Both sides are polynomials of degree below $p$ in $x$, vanishing
at zero. Summing a geometric series gives the derivative on the left
as $-x^{p-1}l(y/x)/(1-x)$. On the right use $l(X)=l(1-X)$ and
\[
 x^p l(y/x)+l(x)=(1-y)^p l((1-x)/(1-y))+l(y),
\]
obtained by expanding $1-x^p-(1-x)^p$ before division by $p$.
This proves the identity.

Set $d=L(u)$, $X=L(1+u)$, $Y_1=L(1+v)$. Reversal gives $L(v)=s d$.
Since $v^2=-u$, the mixed identity gives
$T(v^2,v)=s^2d-X+rY_1-rsd$. Hence
\[
 Q(v)=(2-r+s)d-X+rY_1,\qquad
 Q(u)=(2-s+r)s d-Y_1+sX.
\]
The relations $r^2=-s$, $s^2=-r$ now cancel $X,Y_1$ and give
$rQ(v)-sQ(u)=4rd$. Finally $B_0=2(1+s)d$ by the
finite dilogarithm formula for $B(1)$ in the proof of
Proposition~\ref{prop:r19reverse}. Since $r-s=\eta(u-v)$ and
$(r-s)(1+s)=3r$, equation \eqref{eq:Wtriangle} gives
$\mathcal I(V)\equiv p\eta B_0=3pU\bmod p^2$ by \eqref{eq:Wnorm}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:Wweighted}]
Lemmas~\ref{lem:Wreduce} and \ref{lem:Wpole} give
$\mathcal I(P_{p-1})\equiv-pU$ and
$\mathcal I(P_p)+1/p\equiv0\bmod p^2$. By
Corollary~\ref{cor:dbradial} at $n=1$,
$W_p\equiv-3\bmod p$ and
$W_{p-1}\equiv\eta\,27^{p-1}+p^2U\bmod p^3$.
Lemma~\ref{lem:Wexact} therefore gives half the required sum as
\[
 \frac{pW_{p-1}-3p^3U}{27^{p-1}}
 \equiv \eta p-2p^3U\pmod{p^4}.
\]
This applies to both splitting classes at discriminant $-7$ and
also to $p=7$.
\end{proof}

\section{Sextic CM blocks, including the branch primes}\label{sec:sextic20}

\subsection{Eleven parameters}

The first six rows below occur in \cite[Conjecture~6.11]{Sun15}.
For the first row see also \cite[Theorem~D]{PaperI}, and for split
primes in rows two through six see \cite[Theorems~4.6--4.10]{Sunprod20}.
We give a common proof at arbitrary endpoints, including primes where
the parameter reduces to the branch value. The last four rows also give
the congruences and exact denominator assertions in
\cite[Conjectures A9--A12 and the remark after A10]{ZWopen20}.
For the broader context of Ramanujan--Sato congruences see
\cite{CDLNS,Beukers,BRST20}.

Write $N=1728$, $w=1/b$, $z=Nw$, $f(x)=Ax+C$ and put
\[
 g_k=\binom{2k}k\binom{3k}k\binom{6k}{3k}
     =\frac{(6k)!}{(3k)!(k!)^3},\qquad
 W(n)=\sum_{k=0}^{n-1}f(k)g_kw^k,\qquad W(0)=0 .
\]
Set $\varepsilon=(S/p)$, a Legendre symbol. The last column lists
all primes $p>5$ dividing $b-N$.
\begin{center}\small
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$b$ & $D$ & $A$ & $C$ & $S$ & Branch primes\\
\midrule
$-15^3$ & $-7$ & $63$ & $8$ & $-15$ & $7$\\
$255^3$ & $-28$ & $133$ & $8$ & $-255$ & $7,19$\\
$20^3$ & $-8$ & $28$ & $3$ & $-5$ & $7$\\
$66^3$ & $-16$ & $63$ & $5$ & $-33$ & $7$\\
$54000$ & $-12$ & $11$ & $1$ & $-15$ & $11$\\
$-12288000$ & $-27$ & $506$ & $31$ & $-30$ & $11,23$\\
\midrule
$-32^3$ & $-11$ & $154$ & $15$ & $-2$ & $7,11$\\
$-96^3$ & $-19$ & $342$ & $25$ & $-6$ & $19$\\
$-960^3$ & $-43$ & $5418$ & $263$ & $-15$ & $7,43$\\
$-5280^3$ & $-67$ & $261702$ & $10177$ & $-330$ & $7,31,67$\\
$-640320^3$ & $-163$ & $545140134$ & $13591409$ & $-10005$ & $7,11,19,127,163$\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}\label{th:sex20}
Assume the transfer and crystalline comparison results of
\cite{PaperI,PaperII}. For each row let $p>5$ be prime with $p\nmid b$.
For $b=-96^3$ also allow $p=5$. For every $n\ge1$ we have
\begin{equation}\label{sex20:prefix}
 W(pn)-p\varepsilon W(n)\ \in\ p^3 n^3g_n\mathbb Z_p .
\end{equation}
In particular $W(p)\equiv p\varepsilon C\pmod{p^3}$.
For $a,m\ge0$ put $I_{a,m}=W((m+1)p^a)-W(mp^a)$. Then
\[
 I_{a+1,m}-p\varepsilon I_{a,m}\ \in\ p^{3a+3}g_m\mathbb Z_p .
\]
\end{theorem}

The specialization in the first six rows has exactly the domain of
\cite[Conjecture~6.11]{Sun15}. In rows two and four $p\nmid b$
excludes $17$ and $11$, respectively. To deduce the block assertion,
subtract \eqref{sex20:prefix} at the endpoints, using the zero difference
at zero. Legendre's factorial formula gives
$v_p(g_{jp^a})=v_p(g_j)$, and
\[
 (j+1)^3g_{j+1}=NH(j)g_j,\qquad
 H(x)=(x+1/2)(x+1/6)(x+5/6).
\]

\subsection{The mixed line}

Let $t^2=1-z$, $\tau=(1-t)/2$, and take the sextic model of
\cite[\S6.2]{PaperI}. With $x=X+1/12$ it reads
\[
 Y^2=X^3+X^2/4-\tau/432=x^3+Px+Q,\qquad P=-1/48,\quad Q=t/864 .
\]
For $\eta=dx/Y$, $\theta=z\,d/dz$ and $\xi=x/t$, reduction of
differentials gives $\nabla_\theta\eta=(-1/12+\xi)\eta$.
Indeed the coefficients $u,v$ of $(u+vx)\eta$ solve
$4Pu-6Qv=0$, $6Qu+4P^2v/3=-\theta Q$.
In each row take $\alpha=(1+\sqrt D)/2$ for odd $D$ and
$\alpha=\sqrt D/2$ otherwise. Set $d=\alpha\bar\alpha$.
The degrees in order are
\[
              2,\ 7,\ 2,\ 4,\ 3,\ 7,\ 3,\ 5,\ 11,\ 17,\ 41.
\]
We give the finite certificates explicitly by their reconstruction
rules. In \eqref{tag:M2} use the variable $\xi$, the degree $d$ and the
rational coefficients $P_0=P/t^2$, $Q_0=Q/t^3$. Write the monic numerator
and denominator as $U,B$, of degrees $d,d-1$, and set $X_0=U/B$.
For $h(s)=sX_0(1/s)$ start with $h_0=1$, $h_1=0$ and solve
\[
 (1+P_0s^2+Q_0s^3)(h-sh')^2=h^3+\alpha^4P_0s^2h+\alpha^6Q_0s^3
\]
successively through degree $2d-1$. The multiplier of $h_j$ on
subtracting the right side is $-(2j+1)$. Determine $b_i$ by
$h_j+\sum_{i=1}^{d-1}b_i h_{j-i}=0$ for $d<j<2d$.
Reverse $1+\sum b_i s^i$ and its product with $h$ through degree $d$
to obtain $B,U$. The exact checks in \texttt{sextic\_cm.py} give
$\gcd(U,B)=1$, identity \eqref{tag:M2} and
\begin{equation}\label{sex20:ell}
 \rho=-b_1,\qquad
 \ell=-\frac1{12}-\frac{\rho}{\alpha^2-d}=-\frac C{2A},
 \qquad D(1-z)/S\in(\mathbb Q^\times)^2 .
\end{equation}
The identity defines the endomorphism
$(x,Y)\mapsto(t X_0(\xi)/\alpha^2,X_0'(\xi)Y/\alpha^3)$ over
$\mathbb Q(t,\sqrt D)$. The calculation after \eqref{tag:M2}
using \cite{moVelu} gives the pullbacks of $\eta,\xi\eta$ as
$\alpha\eta,(\bar\alpha\xi-\rho/\alpha)\eta$ in cohomology.
Thus $\nu=\nabla_\theta\eta-\ell\eta$ spans the $\bar\alpha$-line.

Write $H_0=\eta^2$, $L=\eta\nu$, $J=\nu^2$, $R=z/(1-z)$.
In the cyclic frame $e_j=\nabla_\theta^j H_0$,
\cite[Lemma~6.3]{PaperI} gives
\[
 e_1=2\ell H_0+2L,\qquad
 e_2=(2\ell^2+R\ell+5R/72)H_0+(4\ell+R)L+2J .
\]
These are pointwise identities with the same coefficients on the
conjugate sheet. In particular $f(\nabla_\theta)H_0=2AL$.

\subsection{Transfer estimates and regular parameters}

Use $\mathcal A=\mathbb Z_p\langle x\rangle$ and the operators of
\cite[\S\S2--4]{PaperI},
\[
 T_w f=\sum_{r=0}^{p-1}w^r\Phi_r(x)f(px+r),\quad
 \Phi_r(m)=g_{pm+r}/g_m,\quad
 K_uQ=x^3Q(x)-NuH(x)Q(x+1).
\]
For clarity we check the extension of the estimates at $5,7$ to
signature six. We need
\[
 \Phi_0\in1+p^3x\mathcal A,\qquad
 v_p([x^j]\Phi_0)\ge j/2,\qquad
 v_p([x^j](\Phi_r/\Phi_0))\ge j .
\]
For $p>7$ these follow from \cite[Lemma~2.2 and Corollary~2.5]{PaperI}.
In the zero digit the blocks of $p$ consecutive factors in $(\ell pm)!$
number $\ell m$ for all $\ell=1,3,6$, even for $p=5$.
After cancellation of the constants by balance, summand $s$ in the
logarithm has degree at most $s+1$ and coefficient valuations bounded
below by
\[
 s+v_p\Big(\sum_{i=1}^{p-1}i^{-s}\Big)-v_p(s)-\lfloor\log_p(s+1)\rfloor .
\]
The integral weights and substitutions $x\mapsto\ell x$ do not
lower this bound. By the estimates in \cite[Lemma~A.2]{PaperI} it is
at least $3$ and at least $(s+1)/2+1/4$ for $p=5,7$.
Exponentiating proves the first two assertions.
For the third, $6r<p^2$ at both primes. In the exact ratio
$\Phi_r/\Phi_0$, the factors $1+3x/i$ from multiples of $p$ in the
denominator cancel the factors $1+6x/(2i)$ in the numerator. The
remaining $\lfloor6r/p\rfloor-\lfloor3r/p\rfloor$ linear factors
have integral coefficients and $g_r$ supplies one $p$ for each.
Every other factor has the form $(1+pu x)^{\pm1}$ with $u\in\mathbb Z_p$.
In particular $v_p([x^j]T_w f)\ge\max(j/2,\min(j,3))$.

The proof of \cite[Lemma~A.3]{PaperI} now carries over.
The parameters $1/2,1/6,5/6$ are integral at $5,7$, the four punctures
$0,1,1/2,\infty$ have distinct reductions, the exponent denominators
divide $12$ and the discriminant $\tau(1-\tau)/432$ is a unit off
the discs of $0,1,\infty$. The reflection identity of the zero digit
and the symmetry of the three parameters apply unchanged. The
irreducibility argument is in characteristic zero. For the comparison
scalar there are nonzero residue classes other than $1/N$ at both
primes. These observations give the regular division, Gram identity
and comparison of \cite[Proposition~4.1 and Lemmas~6.1, 6.4, 8.6]{PaperI}
with the indicated estimates.

Suppose $1-z$ is a unit. The defining quadratic extensions are
unramified and the endomorphism extends by good reduction
\cite[Chap.~IV]{moSilverAdv}. By \cite[Lemma~8.1 and its proof]{PaperI}
the closed transfer $F$ acts projectively by the inverse symmetric
square of crystalline Frobenius. The proof of \eqref{tag:M3} applies
unchanged, including $[H_0 F]_2\in p^2\mathbb Z_p$.
Frobenius preserves or interchanges the two eigenlines according to
$(D/p)=1$ or $-1$. Hence $LF=\gamma L$, with $\gamma^2=p^2$ by
the Gram identity. In the determinant calculation of \eqref{tag:M4}
replace $108$ by $1728$. The determinant divided by $p^3$ before closing is
\[
 (1-Nw)^{3(p-1)/2}
 \left(\frac{1-Nw^p}{(1-Nw)^p}\right)^{3/2}.
\]
The second factor is $1$ modulo $p$ and the square of this expression
at the Teichm\"uller lift $\omega$ of $w$ is one. Transport gives
$\det F=((1-z)/p)p^3$, whereas the action on the two lines gives
$\det F=(D/p)\gamma^3$. Thus $\gamma=\varepsilon p$ by
\eqref{sex20:ell}.

For $u=\omega$ define
\begin{equation}\label{sex20:G}
 G_\gamma=(w^p/u)^x T_w f-\gamma(w/u)^x f .
\end{equation}
This equals $(T_u-\gamma)((w/u)^x f)$ since $u^p=u$.
Its regular remainder modulo $K_u$ vanishes by transport of the
eigenrow, as in \cite[Proposition~5.1]{PaperII}. Indeed multiplication
by $(w/u)^x$ induces transport to $u$ and the remainder intertwines
$T_u$ with $F(u)$. The coefficients of $G_\gamma$ from degree three on
lie in $p^3\mathbb Z_p$ by the digit estimates and
$v_p([x^j]\kappa^x)\ge j-v_p(j!)$ for $\kappa\in1+p\mathbb Z_p$.
The reduction has norm at most one and fixes degree at most two,
so the three low coefficients also lie in $p^3\mathbb Z_p$.
By \cite[Proposition~4.1]{PaperI} this proves
\begin{equation}\label{sex20:quot}
                 G_\gamma=K_u Q,\qquad Q\in p^3\mathcal A .
\end{equation}

\subsection{The disc over the branch value}

Suppose $p\mid b-N$, so $p\ge7$, $p\mid A$ and $p\nmid C$.
Now put $u=1/N$ in \eqref{sex20:G}. The degree of $K_u x^{m-2}$
is $m$ and its leading coefficient is $-(2m-1)/2$ for $m\ge2$.
On dividing $x^m$, both the quotient and the remainder of degree
at most one lose at most
\[
 L_m=\sum_{j=2}^m v_p(2j-1)=v_p((2m)!)-v_p(m!)\le m/3
\]
digits. Indeed descending elimination uses each divisor at most
once along a given sequence of steps. Hence division extends termwise
to any series with $v_p([x^m]G)\ge m/2-O(1)$, producing a restricted
quotient. Denote the remainder by $\operatorname{rem}_*$.

\begin{lemma}\label{sex20:branch}
For these parameters there exists $\gamma\in\mathbb Q_p$ such that
$\gamma^{12}=p^{12}$ and $\operatorname{rem}_*G_\gamma=0$.
\end{lemma}

\begin{proof}
We detail the changes to the quadratic variant following
Proposition~8.7 in \cite[\S8.4, pp.~51--53]{PaperI}. Write $t_*=t$ at our
arithmetic point, $K=\mathbb Q_p(t_*,\sqrt D)$.
Each automorphism has order dividing two, and both ramification
index and residue degree are at most two. Indeed for odd $p$ the
square classes of $\mathbb Q_p$ are generated by $p$ and one
nonsquare unit. Take $\sigma$ lifting the residue Frobenius.
Then $\sigma(t_*)=\pm t_*$ and $t_*$ lies in the maximal ideal.

On the open unit disc in $T=1-2\tau$, put $z(T)=1-T^2$.
The elliptic curve has good reduction throughout this disc, so its
symmetric square admits horizontal bases there as in
\cite[Lemma~8.4]{PaperI}. For a horizontal dual section $h$, the
function $y=\langle H_0,h\rangle$ satisfies
$\theta^3y=z(T)H(\theta)y$. As in that lemma, the leading coefficient
at $T^{j-4}$ for initial term $T^j$ is proportional to
$j(j-1)(j-2)$ since $[x^2]H=3/2$. The three independent solutions
therefore have possible initial orders $0,1,2$, with the same
differential equation under $T\mapsto-T$. The two even solutions
are functions of $z$ analytic on $|z-1|_p<1$, with arbitrary
$y(1),\theta y(1)$.

For an even solution put
$\mathcal Y(y,v;G)=\sum_j [x^j]G\,(\theta^jy)(v)$.
The estimates and the Taylor identity of \cite[Lemma~8.5]{PaperI}
apply to our bounds. In particular $\mathcal Y(y,1;G)$ pairs
$\operatorname{rem}_*G$ with $(y(1),\theta y(1))$. For polynomials
this follows directly by applying $Q(\theta)$ to the differential
equation, using $Q(\theta)z=zQ(\theta+1)$, and the loss estimate gives
the extension to the series. Multiplication by $\kappa^x$ transports
the argument $v$ to $\kappa v$ when $|\kappa-1|_p\le p^{-1}$.

Use the lift $T\mapsto T^p$, and let $\mathcal F(T)$ be the geometric
map on the symmetric square from the lifted fibre to the original
one. Set
\[
 w(T)=z(T)/N,\qquad z'=1-T^{2p},\qquad
 \kappa(T)=N^{1-p}\frac{(1-T^2)^p}{1-T^{2p}}
          \in1+p\mathbb Z_p[[T]] .
\]
On the outer annulus the comparison of \cite[Lemma~6.4]{PaperI},
after transport between Frobenius lifts, gives
\begin{align*}
 \mathcal Y\big(y,z';\kappa(T)^x T_{w(T)} f\big)
   &=c\left\langle
       \mathcal F(T)^{-1}\big(f(\nabla_\theta)H_0(T)\big),h(T^p)
      \right\rangle .
\end{align*}
Here $c^6=p^{12}$ by \cite[Lemma~8.6]{PaperI}.
Indeed the Taylor identity changes $z'$ to $Nw(T)^p$, the argument
of the transfer on that annulus. To continue the equality to
$0<|T|_p<1$, on $|T|_p\le p^{-\delta}$ take
$\delta'=\min(2p\delta,1/4)$. In the $z$-disc about $1$ of radius
$p^{-\delta'}$, differentiation costs at most $p^{1/4}$ in norm.
The degree $j$ coefficient on the left has norm at most $p^{-j/2}$
by the digit estimates, so the series converges uniformly on each
closed subdisc. On the right the horizontal comparison is constant
in horizontal frames. The possible pole from
$\theta=-(1-T^2)(2T)^{-1}d/dT$ is cleared by multiplication by
$T^2$. The identity principle now applies.

Specialize at $t_*$. By Taylor transport the left side equals
$\mathcal Y(y,1;(w^p/u)^xT_wf)$. In the right side replace the
source lift $t_*^p$ by $\sigma(t_*)$ by parallel transport.
For clarity the crystalline base change used in
\cite[\S8.4, p.~52]{PaperI} applies here even for ramified $K$.
For $a$ in the maximal ideal,
\[
 v_p(a^j/j!)\ge j/2-(j-1)/(p-1)>0\quad(j\ge1).
\]
These divided powers converge to zero, descend modulo $p^r$ since
$v_p((p^ra)^j/j!)\ge r$ for integral $a$, and extend those on the
Witt vectors. Thus the Taylor identification of the two lifts agrees
with crystalline transport. The endomorphism extends over the
valuation ring, and naturality of relative Frobenius intertwines it
with its conjugate. The geometric map therefore sends the conjugate
mixed line to the original one. The mixed vector has the same rational
coordinates on the two sheets by \eqref{sex20:ell}. Call the multiplier
of the scaled inverse on this vector $\gamma$. By evenness of $y$
the right side becomes $\gamma\mathcal Y(y,1;z^xf)$.
Using the two independent even solutions gives the desired vanishing.

The constant component of $\operatorname{rem}_*(z^xf)$ is $C$ modulo
$p$, since the terms of degree $m\ge2$ after division have valuation
at least $m-1-v_p((m-1)!)-L_m>0$.
Thus the first remainder equation gives $\gamma\in\mathbb Q_p$.
The two successive geometric maps on first cohomology compose to
$p^2$-power Frobenius with determinant $p^2$. The product of the
two lines in the symmetric square therefore has multiplier $\pm p^2$.
Consequently $\gamma^2=\gamma\sigma(\gamma)=c^2/(\pm p^2)$,
as required.
\end{proof}

\subsection{Recovering the three digits}

The following entries are $W(p)\bmod p^3$ in the order of the branch
primes within each row. The calculation uses only integer arithmetic.
Initialize $s=0$, $v=1$ and for $k=0,\ldots,p-1$ add
$f(k)v\binom{2k}k\binom{3k}k\binom{6k}{3k}$ to $s$, then replace
$v$ by $v/b$, all modulo $p^3$.
\begin{center}\small
\begin{tabular}{@{}rlrl@{}}
\toprule
$D$&Residues&$D$&Residues\\
\midrule
$-7$ & $287$ & $-11$ & $238,165$\\
$-28$ & $56,152$ & $-19$ & $6384$\\
$-8$ & $21$ & $-43$ & $217,68198$\\
$-16$ & $35$ & $-67$ & $105,12214,220430$\\
$-12$ & $1320$ & $-163$ & $105,924,4579,677926,1942797$\\
$-27$ & $341,713$ & &\\
\bottomrule
\end{tabular}
\end{center}
Each entry is $p\varepsilon C$ modulo $p^3$. Write $G_m=[x^m]G_\gamma$
for $\gamma$ of Lemma~\ref{sex20:branch}. We have $v_p(G_m)\ge m/2$.
In $T_w f=\Phi_0 V$ we have $V(0)=W(p)\in p\mathbb Z_p$,
$[x^j]V\in p^j\mathbb Z_p$. Thus for $1\le m\le6$,
$v_p(G_m)\ge\min(m,4)$, using $v_p(\gamma)=1$ and $p\ge7$.
For every $m\ge3$ it follows that
\[
                         v_p(G_m)-L_m\ge3 .
\]
Indeed $L_3=0$, $L_m\le1$ for $4\le m\le10$, $L_m\le2$ for
$m=11,12$, and $\lceil m/2\rceil-\lfloor m/3\rfloor\ge3$ thereafter.

The constant remainder equation now gives $G_0\equiv0\pmod{p^2}$
since $G_2$ is divisible by $p^2$. Thus
$\gamma/p\equiv\varepsilon\pmod p$. The twelfth roots of unity
reduce injectively for $p\ge7$, so $\gamma=p\varepsilon$.
The table then gives $G_0\equiv0\pmod{p^3}$. The constant remainder
of $x^2$ is $-2H(0)/3$, a unit. Hence $G_2\in p^3\mathbb Z_p$
and the quotient of $G_\gamma$ belongs to $p^3\mathcal A$.
This proves \eqref{sex20:quot} also at all the branch primes.

Finally, for either choice of $u$ multiply \eqref{sex20:quot} at $m$
by $g_mu^m$. The left side becomes
$W(p(m+1))-W(pm)-\gamma f(m)g_mw^m$. On the right we get
\[
 m^3g_mu^mQ(m)-(m+1)^3g_{m+1}u^{m+1}Q(m+1).
\]
Summing from $m=0$ to $n-1$ yields
$W(pn)-\gamma W(n)=-n^3g_nu^n Q(n)$, proving
Theorem~\ref{th:sex20}.\hfill$\square$

\subsection{Unweighted sums}

\begin{corollary}\label{sex20:unw}
Under the same hypotheses, take one of the last four rows and
$q=-D\in\{19,43,67,163\}$. For $p\ne q$,
\[
 \sum_{k=0}^{p-1}g_kw^k\equiv
 \begin{cases}
 \varepsilon(x^2-2p)&(p/q)=1,\quad 4p=x^2+qy^2,\\
 0 &(p/q)=-1
 \end{cases}\pmod{p^2}.
\]
In the split case the residue modulo $p^3$ is
$\varepsilon(x^2-2p-p^2/x^2)$.
\end{corollary}

\begin{proof}
By reciprocity $(p/q)=(D/p)$. Every listed branch prime other
than $q$ in these rows is inert. At these primes direct summation as
above with weight one gives zero modulo $p^2$.
At all other inert primes $H_0F$ is proportional to $J$ and its last
coordinate is divisible by $p^2$. Now $[J]_2=1/2$ and $J$ is integral
in the cyclic frame because $p\nmid A$ off the branch discs for
these four rows. The first column congruence \eqref{tag:M3} proves
the assertion.

At a split prime use the identity to identify the two sheets if
$\sigma(t)=t$, and otherwise the isomorphism
$(x,Y)\mapsto(-x,iY)$ with $i^2=-1$.
It preserves $\xi$ and scales $\eta,\nu$ equally. As in the proof
of \eqref{tag:M5}, relative Frobenius followed by the return map
commutes with the reduction of $\alpha$. The centralizer in the
geometric endomorphism algebra is $\mathbb Q(\sqrt D)$
\cite[Chap.~V, Theorem~3.1]{moSilver}, and $\mathbb Z[\alpha]$
is maximal. The composite gives a norm-$p$ integer $\pi$ in that
ring. Its two eigenvalues are $\pi,\bar\pi$, with the nonunit on
$\eta$ since Frobenius kills differentials modulo $p$. Write $\pi$
for the unit. The inverse symmetric square and $LF=p\varepsilon L$
give $H_0F=\varepsilon\pi^2H_0$. As the only units are $\pm1$,
all representations $4p=x^2+qy^2$ have $x^2=\operatorname{Tr}(\pi)^2$,
by factorization of the principal ideal of norm $p$
\cite{doCox}. Thus $\pi^2+p^2/\pi^2=x^2-2p$. Apply \eqref{tag:M3}
and expand modulo $p^3$.
\end{proof}

For $q=43$ the character in \cite[Conjecture~A10]{ZWopen20} is
$(p/15)=(-15/p)$. The exclusion $p=q$ in
Corollary~\ref{sex20:unw} concerns only the unweighted expression,
whose two stated cases require a nonzero symbol.

\begin{corollary}[{\cite[Conjecture~6.9]{Sun15}}]\label{sex20:cubic}
Assuming the transfer comparison of \cite{PaperI}, if $p\equiv5\pmod6$,
\[
        \sum_{k=0}^{p-1}\binom{2k}k^2\binom{3k}k1458^{-k}
                       \equiv0\pmod{p^3}.
\]
\end{corollary}

\begin{proof}
Use the cubic basis of Section~\ref{sec:momentos} at $b=1458$.
For $p>7$ the prime is inert, so $HF$ is proportional to $J$.
Now $\ell=-1/15$, $R=2/25$, and
$2[J]_0=2\ell^2-R/9=0$ exactly. Hence \eqref{tag:M3} gives the
third digit. For $p=5$ the five summands add to zero modulo $125$.

\end{proof}

\subsection{The exact denominator in A9--A12}

\begin{theorem}\label{sex20:den}
Under the hypotheses of Theorem~\ref{th:sex20}, in each of the last
four rows let $B_n=\binom{2n}n$. For every $n\ge2$ the reduced
denominator of
\[
 a_n=\frac{\sum_{k=0}^{n-1} f(k)g_k b^{n-1-k}}{2n(2n+1)B_n}
\]
is three if $2n+1$ is a power of three, and one otherwise.
\end{theorem}

\begin{proof}
We use the endpoint in \eqref{sex20:prefix} and track carries as in
\cite[\S12]{PaperII}. For an odd prime $p$, each power $Q=p^a$,
$a\ge1$, contributes to $v_p(g_k)$ the number
\[
 d_Q(k)=\lfloor 6t/Q\rfloor-\lfloor 3t/Q\rfloor,\qquad
 t=k\bmod Q,\quad 0\le t<Q .
\]
It is nonnegative, at least one for $t\ge Q/6$ and at least two
for $t\ge 2Q/3$. Put $c(n)=v_p(B_n)$ and
$d(n)=v_p(n)+v_p(2n+1)+c(n)$ for $n\ge1$.
By the factorial formula the contribution of $Q$ to $d(n)$
is one if $s=n\bmod Q$ is zero or $s\ge(Q-1)/2$, and zero otherwise.
In particular $v_p(g_k)\ge c(k)+v_p(2k+1)$.

\emph{Primes away from the base.}
Here $p\ge5$ and the exclusions in Theorem~\ref{th:sex20}
remove no such prime in these four rows. We prove
$v_p(W(n))\ge d(n)$ by strong induction, starting at $n=1$.
Whenever $1\le M<n$, \eqref{sex20:prefix} and induction give
\[
             v_p(W(pM))\ge1+v_p(M)+c(M).
\]
For $n=pM$ this is the desired result. Write $n=pM+r$,
$0<r<p$, and $h=(p-1)/2$.
If $r<h$, then $d(n)=c(M)$. Every term in the tail from $pM$
to $pM+r-1$ has $v_p(g_{pM+j})\ge v_p(g_M)$ by the digit estimates,
so the bound follows, including $M=0$.

If $r\ge h$, the first digit contributes one. For each higher power
$pQ$ the condition on the residue becomes $M\bmod Q\ge(Q-1)/2$.
Consequently
\[
 d(n)=1+c(M)+v_p(2M+1)
     =1+c(M+1)+v_p(M+1),
\]
where $B_{M+1}/B_M=2(2M+1)/(M+1)$.
Use the preceding bound at $W(p(M+1))$, valid since $M+1<n$.
Subtract the terms $pM+j$ with $j\ge r$ and $j<p$. Each has
$v_p(g_{pM+j})\ge1+v_p(g_M)$, since the first digit contributes
at least one and $\Phi_j/\Phi_0$ has constant coefficient $g_j$
and its positive-degree coefficients are divisible by $p$.
This proves the induction.

\emph{Primes dividing the base.}
Put $j=n-1-k$. At two, writing $s_2$ for binary digit sum,
$v_2(g_k)=3s_2(k)$ and
\[
 v_2(2nB_n)=2+s_2(n-1)\le2+s_2(k)+s_2(j)
                              \le3s_2(k)+9j.
\]
The last inequality uses $k+j\ge1$. In every row $v_2(b)\ge9$.

For odd $p\mid b$ one has $v_p(b)\ge3$. When $Q\ge3j+5$ and
$Q$ contributes to $d(n)$, the residue $k\bmod Q$ is at least
$(Q-3)/2-j\ge Q/6$, including the case $s=0$. Thus $g_k$ supplies
the digit. If $j\ge1$ there are at most $3j$ smaller powers, since
$3^{3j+1}\ge3j+5$, and $b^j$ supplies all of them. For $j=0$
the only possible deficit is $Q=3$ and $s=1$.
In all four rows $3\mid A$, $3\nmid C$, so the last weight is
a unit at three.

Let $e=v_3(2n+1)\ge1$. The first $e$ ternary digits of $n$ are one.
If $n=(3^e-1)/2$, then $d(n)=e$. At $k=n-1$, the power $3$
contributes zero, the powers $9,\ldots,3^e$ each contribute one
since $t=(Q-3)/2$, and all higher powers contribute zero.
The last summand has valuation $e-1$ and all earlier summands have
valuation at least $e$, proving the exact deficit.
Otherwise let $h\ge e$ be the first position at or above $e$
with a nonzero ternary digit $a$, taking the units position as zero.
For $Q=3^{h+1}$, $s=aQ/3+(3^e-1)/2$ and $t=s-1$.
If $a=2$ then $d_Q(n-1)\ge2$.
If $a=1$, maximality of $e$ implies $h>e$, so $s<(Q-1)/2$
while $d_Q(n-1)\ge1$. Either case supplies a spare digit,
removing the deficit at $Q=3$. This proves the theorem.
\end{proof}

\subsection{The base \texorpdfstring{$-2^{15}$}{-32768} and the prime three}\label{sex20:a26}

Take the seventh row, $b=-2^{15}$, $f(x)=154x+15$.
We treat all three assertions of \cite[Conjecture~A26]{ZWopen20}.
The unweighted evaluation combines earlier results, whereas the
weighted evaluation uses a finite transformation at the level of
individual summands. In this subsection and the next four, the
symbol $\mathcal E_j(x)$ denotes the Euler polynomial defined by
$\mathcal E_j(x+1)+\mathcal E_j(x)=2x^j$.

\begin{theorem}\label{th:a26r20}
Put
\[
 T_n=\frac{b^{n-1}W(n)}{10n(2n+1)\binom{2n}n}.
\]
For every $n>1$, $(-1)^{n-1}T_n>0$. Its reduced denominator is five
when $2n+1$ is a power of five, and one otherwise.
For every odd prime $p\ne11$ Corollary~\ref{sex20:unw} holds
modulo $p^2$ with $q=11$ and $\varepsilon=(-2/p)$.
For every odd prime $p$ and $a\ge1$,
\begin{equation}\label{sex20:a26height}
 p^{-a}W(p^a)\equiv\varepsilon^{a-1}W(p)/p\pmod {p^3}.
\end{equation}
For $p=3,5$ the right side equals $15\varepsilon^a$ modulo $p^3$.
\end{theorem}

For a proof of this summary, Proposition~\ref{prop:den23} below
gives the first assertion. The unweighted evaluation is recorded
at the end of Section~\ref{sec:den23}. Theorem~\ref{th:height23}
gives \eqref{sex20:a26height} by comparison at $a$ and at $1$,
using $\mathcal E_0(1/4)=1$ and $\mathcal E_2(1/4)=-3/16$
for the last assertion. These arguments are independent of the
preceding comparison theorems.

\subsection{A polynomial shift and the fourth digit at the seventh base}
\label{sec:wz23}

For this subsection $b=-2^{15}$, $w=1/b$ and $f(k)=154k+15$.
The comparison in Theorem~\ref{th:sex20} is unnecessary for the
following one-prime evaluation.

\begin{theorem}\label{th:a26prime23}
For every prime $p>3$,
\begin{equation}\label{sex20:a26open}
 W(p)\equiv15\Big(\frac{-2}p\Big)p+
        \frac{15}{16}p^3\mathcal E_{p-3}(1/4)\pmod{p^4}.
\end{equation}
\end{theorem}

For $p>3$ with $(\frac p{11})=1$, the reduction modulo
$p^3$ is due to Z.-H. Sun \cite[Theorem~4.1, (4.1)]{Sunprod20}.
Here we retain one more digit and allow both splitting types
as well as $p=11$.

We give a finite version of the acceleration relating the two
Ramanujan series in \cite[\S\S2.1--2.2]{guillera23}. Its boundary
term will control a polynomial modulo $p^2$. For $n\ge0$ set
\[
 u_r=\frac{(-1/8)^r(1/2)_r^2}{r!},\qquad
 t_r(x)=u_r\frac{(1/2+2x)_r}{(1+x)_r^2},\qquad
 L_n(x)=\sum_{r=0}^{n-1}(4x+6r+1)t_r(x).
\]
Also put $c_n=(1/2)_{2n}/(4^n n!^2)$ and
$c(x)=(2x+1/2)(2x+3/2)/(4(x+1)^2)$, so $c_{n+1}=c(n)c_n$.

\begin{lemma}\label{lem:wz23}
For all $n\ge0$, $W(n)=16c_n L_n(n)$. If $n\ge1$, there is a
polynomial $P_n(y)$ of degree $n-1$, with leading coefficient $2^{2-n}$,
such that
\begin{align}
 L_n(x)&=\frac{(1/2+2x)_n}{(1+x)_{n-1}^2}P_n(x+n),\label{eq:poly23}\\
 (y+\tfrac14-\tfrac n2)(y+\tfrac34-\tfrac n2)P_n(y+1)-y^2P_n(y)
 &=4n u_n.\label{eq:diff23}
\end{align}
For $n=p$ an odd prime its coefficients belong to $\Zloc$.
\end{lemma}

\begin{proof}
The elementary telescoping identity is
\[
 c(x)(4x+6r+5)t_r(x+1)-(4x+6r+1)t_r(x)
   =4(r+1)t_{r+1}(x)-4r t_r(x).
\]
Indeed, after division by $t_r(x)$, the shifted factor
$c(x)t_r(x+1)/t_r(x)$ is
$(2x+r+1/2)(2x+r+3/2)/(4(x+r+1)^2)$, and
$4(r+1)t_{r+1}(x)/t_r(x)=-(r+1/2)^2(2x+r+1/2)/(2(x+r+1)^2)$.
Summation gives
\[
 c(x)L_n(x+1)-L_n(x)=4n t_n(x).
\]
At $x=n$, adding the term of index $n$ to the shifted sum yields
\begin{align*}
 c_{n+1}L_{n+1}(n+1)-c_nL_n(n)
 &=c_n t_n(n)\left(4n+
 \frac{(10n+5)(3n+1/2)(3n+3/2)}{4(2n+1)^2}\right)\\
 &=g_n w^n\frac{154n+15}{16}.
\end{align*}
Here $c_n t_n(n)=g_nw^n$ follows from $(1/2)_j=(2j)!/(4^j j!)$.
This proves the first assertion by induction from $n=0$.

Define $P_n$ first as a rational function by \eqref{eq:poly23}.
Substitution into the summed identity gives \eqref{eq:diff23}.
All possible poles are at $y=n-1/4-j/2$, $0\le j<n$, hence
strictly positive. At the largest pole the first term of
\eqref{eq:diff23} would be regular and the second singular, an
impossibility. Thus $P_n$ is a polynomial. In the numerator
$(1+x)_{n-1}^2L_n(x)$ the index zero gives leading term
$4x^{2n-1}$, while every positive index gives smaller degree.
Dividing by $(1/2+2x)_n$ gives the stated degree and leading coefficient.
For $n=p$, all $r!$ in this numerator are units at $p$ and the
divisor has unit leading coefficient $2^p$. Polynomial division
therefore preserves integrality.
\end{proof}

\begin{proposition}\label{prop:deform23}
For a prime $p>3$ and $a\in\Zp$,
\begin{equation}\label{eq:deform23}
 L_p(pa)\equiv (1+4a)(2^{p-1})^{6a}L_p(0)\pmod{p^4},
\end{equation}
where the power of $2^{p-1}$ is defined by the binomial series.
\end{proposition}

\begin{proof}
Write $h=(p-1)/2$, $m=\lfloor p/4\rfloor$, $l=p-1-m$ and
\[
 B(y)=\prod_{i=1}^{m}(y-p/4-i)\prod_{i=1}^{l}(y+p/4-i).
\]
We claim the coefficientwise congruence
\begin{equation}\label{eq:B23}
 P_p(y)\equiv 2^{2-p}B(y)\pmod{p^2}.
\end{equation}
Indeed $v_p(u_p)=1$, so the right side of \eqref{eq:diff23}
vanishes modulo $p^2$. The two factors multiplying $P_p(y+1)$
are $y-p/4-m$ and $y+p/4-l$, in one order or the other according
to $p\bmod4$. Their product times $B(y+1)$ is
$(y^2-p^2/16)B(y)$. Thus the difference of the two sides of
\eqref{eq:B23} solves the homogeneous equation modulo $p^2$ and
has degree at most $p-2$. On $y^d$ the operator on the left of
\eqref{eq:diff23} has leading term $(d+1-p)y^{d+1}$ for
$0\le d\le p-2$. These coefficients are units. Descending through
the degrees proves the claim.

Put $H_j=\sum_{i=1}^j i^{-1}$ and $K_j=\sum_{i=1}^j i^{-2}$.
The nonzero residues have inverse-square sum zero in $\Fp$,
so $K_{p-1}\equiv K_h\equiv0\pmod p$. Pairing $i$ with $p-i$
gives $H_{p-1}\equiv0\pmod{p^2}$. In particular
\[
 H_l\equiv H_m+pK_m\pmod{p^2},\qquad K_l\equiv-K_m\pmod p.
\]
The sum of inverse squares of the roots of $B$ is consequently
zero modulo $p$, and
\[
 \frac{B'(0)}{B(0)}
 \equiv-H_m-H_l+\frac p4(K_m-K_l)
 \equiv-2H_m-\frac p2K_m\pmod{p^2}.
\]
To simplify this last expression, group the even and odd denominators
of $H_h$. The odd ones are precisely $p-2j$ with $m<j\le h$, whence
\[
 H_h\equiv\tfrac12H_m-\tfrac12(H_h-H_m)
              -\tfrac p4(K_h-K_m)\pmod{p^2}.
\]
Thus $B'(0)/B(0)\equiv-3H_h\pmod{p^2}$. The exact product
\[
 2^{p-1}=\prod_{i=1}^{h}\frac{1-p/i}{1-p/(2i)}
\]
follows by comparing the products of the odd and even integers
through $p-1$. Taking $p$-adic logarithms gives
$\log(2^{p-1})\equiv-pH_h/2\pmod{p^3}$ since $K_h\equiv0\pmod p$.
For $s\in\Zp$ the root product of $B$ now yields
\[
 \log\frac{B(ps)}{B(0)}\equiv -3psH_h
       \equiv 6s\log(2^{p-1})\pmod{p^3}.
\]
Only the linear term survives, since the quadratic coefficient is
zero modulo $p$, and $j-v_p(j)\ge3$ for $j\ge3$.
By \eqref{eq:B23}, $P_p(0)$ is a unit and the difference
$P_p(ps)-P_p(0)$ agrees with
$2^{2-p}(B(ps)-B(0))$ modulo $p^3$. Both differences are multiples
of $p$, so division by the corresponding constant terms gives
\begin{equation}\label{eq:scale23}
 \frac{P_p(ps)}{P_p(0)}\equiv(2^{p-1})^{6s}\pmod{p^3}.
\end{equation}

Finally the factors of $(1+pa)_{p-1}$ have product congruent to
$(p-1)!$ modulo $p^3$, by the two full harmonic sums above. In
$(1/2+2pa)_p$ separate the factor $p(1+4a)/2$ at index $h$.
The other unshifted factors are $p/2\pm i$, $1\le i\le h$.
Their inverse sum is $-pK_h\equiv0\pmod{p^2}$ and their inverse-square
sum is zero modulo $p$. Hence shifting them by $2pa$ preserves
their product modulo $p^3$. Applying \eqref{eq:poly23} and taking
the quotient of \eqref{eq:scale23} at $s=1+a$ and $s=1$ proves
\eqref{eq:deform23}. The separated factor supplies the fourth
digit, including when $1+4a$ vanishes modulo $p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:a26prime23}]
The identity $c_p=\binom{4p}{2p}\binom{2p}p/64^p$ gives
$c_p\equiv12/64^p\pmod{p^3}$. Indeed the factors in each full
block $\prod_{i=1}^{p-1}(jp+i)$ multiply to $(p-1)!$ modulo $p^3$,
as just proved, and the multiples of $p$ give the small factorials.
Since $L_p(0)\in p\Zp$ by \eqref{eq:poly23},
Lemma~\ref{lem:wz23} and Proposition~\ref{prop:deform23} imply
\[
 W(p)=16c_pL_p(p)
 \equiv16\frac{12}{64^p}\,5\cdot64^{p-1}L_p(0)=15L_p(0)\pmod{p^4}.
\]
Mao's full truncation \cite[Theorem~1.5, (1.7)]{mao23full} is
\[
 L_p(0)=\sum_{r=0}^{p-1}(6r+1)\frac{\binom{2r}r^3}{(-512)^r}
 \equiv p\Big(\frac{-2}p\Big)+\frac{p^3}{16}\mathcal E_{p-3}(1/4)
       \pmod{p^4}.
\]
This is exactly the desired evaluation after multiplication by $15$.
\end{proof}

\subsection{Descent at every height without a comparison hypothesis}
\label{sec:height23}

We now use a second consequence of the polynomial difference equation.
It permits a direct descent to the one-prime result, even when $p=3$.
For $n\ge1$ define
\[
 \alpha_n=\tfrac14-\tfrac n2,\qquad \beta_n=\tfrac34-\tfrac n2,\qquad
 D_n=\frac{(6n)!}{(3n)!(2n)!\,n!},\qquad
 S_n=\sum_{k=0}^{n-1}\frac{(\alpha_n)_k(\beta_n)_k}{k!(1+n)_k}.
\]

\begin{lemma}\label{lem:diag23}
For every $n\ge1$ the exact formula
\[
 \frac{W(n)}n=2^{7-9n}D_n S_n
\]
holds.
\end{lemma}

\begin{proof}
Put $e_j(y)=\prod_{i=1}^j(y-i)$ and expand $P_n(y)=\sum_{j=0}^{n-1}d_je_j(y)$.
The operator of \eqref{eq:diff23} sends $e_j$ to
\[
 \big((j+1-n)y+\alpha_n\beta_n\big)e_j(y+1)
 =(j+1-n)e_{j+1}(y+1)+(j+\alpha_n)(j+\beta_n)e_j(y+1),
\]
because $y^2e_j(y)=y(y-j)e_j(y+1)$. Comparing coefficients of
$e_j(y+1)$ for $1\le j<n$ gives
$(n-j)d_{j-1}=(j+\alpha_n)(j+\beta_n)d_j$. Starting with
$d_{n-1}=2^{2-n}$ and using $\alpha_n+\beta_n=1-n$, we obtain
\[
 d_{n-1-k}=2^{2-n}\frac{(\alpha_n)_k(\beta_n)_k}{k!}.
\]
As $e_{n-1-k}(2n)=(2n-1)!/(n+k)!$, this gives
$P_n(2n)=2^{2-n}(2n-1)!S_n/n!$. Substitute into
\eqref{eq:poly23} at $x=n$, multiply by $16c_n$ and use
$(1/2)_{3n}=(6n)!/(4^{3n}(3n)!)$.
\end{proof}

\begin{lemma}\label{lem:descent23}
Let $p$ be odd, $a\ge2$, $n=p^a$, and $\varepsilon=(-2/p)$.
Then
\[
 S_n\equiv \varepsilon^{a-1}(2^{p-1})^{9p} S_p\pmod{p^3}.
\]
\end{lemma}

\begin{proof}
Write $m=\lfloor n/4\rfloor$, $l=n-1-m$, $\delta=n/4$.
In either residue class of $n\bmod4$ the unordered pair
$\{\alpha_n,\beta_n\}$ is $\{-m-\delta,-l+\delta\}$. Put
\[
 F_n(v,w)=\sum_{k<n}\binom{m+v}k\binom{l+w}k
                 \prod_{i=1}^k(1+n/i)^{-1},\qquad
 \mathcal T_n=F_n(0,-\delta)+F_n(\delta,0)-F_n(0,0).
\]
Thus $S_n=F_n(\delta,-\delta)$. All terms here are $p$-integral.
In particular each $n/i$ for $1\le i<n$ belongs to $p\Zp$.
For $S_p,\mathcal T_p$ and the corresponding parameters use the same
definitions with $n$ replaced by $p$, writing $m_0=\lfloor p/4\rfloor$
and $l_0=p-1-m_0$.

\smallskip\noindent\emph{The mixed difference.}
Set $t=p^{a-1}$. Then $m=m_0t+m'$ and $l=l_0t+l'$ with
$0\le m',l'<t$ and $m'+l'=t-1$. For $0<r<n$ and
$\sigma\in\{1,-1\}$ the identity
\[
 \binom{\sigma\delta}r=(-1)^{r-1}\frac{\sigma n}{4r}
           \prod_{i=1}^{r-1}(1-\sigma n/(4i))
\]
shows that the binomial coefficient lies in $p^2\Zp$ unless $t\mid r$.
For $r=ut$ it equals $(-1)^{u-1}\sigma p/(4u)$ modulo $p^2$.
For $0\le j<p$ put
\[
 V_j(d)=\sum_{u=1}^j\frac{(-1)^{u-1}}u\binom d{j-u}.
\]
If $k=jt+b'$ with $0\le b'<t$, Vandermonde convolution and
$(1+X)^t\equiv1+X^t\pmod p$ give
\[
 \binom{m+\delta}k-\binom mk
 \equiv\frac p4\binom{m'}{b'}V_j(m_0)\pmod{p^2}.
\]
The analogous formula for $l-\delta$ has factor $-p/4$.
In $S_n-\mathcal T_n$ these two differences occur as a product, so the
denominator product in $F_n$ can be reduced to one modulo $p$.
The lower indices contribute
\[
 \sum_{b'=0}^{t-1}\binom{m'}{b'}\binom{l'}{b'}
 =\binom{t-1}{m'}\equiv(-1)^{m'}\pmod p.
\]
The top sum $-p^2\sum_{j<p}V_j(m_0)V_j(l_0)/16$ is exactly
$S_p-\mathcal T_p$ modulo $p^3$, by the same calculation with $t=1$.
Consequently, with $\eta=(-1)^{m-m_0}=(-1)^{m'}$,
\begin{equation}\label{eq:mix23}
 S_n-\mathcal T_n\equiv\eta(S_p-\mathcal T_p)\pmod{p^3},\qquad
 S_p-\mathcal T_p\in p^2\Zp.
\end{equation}

\smallskip\noindent\emph{The terminating parts.}
Write
\[
 U_n(d,\lambda)=\prod_{i=1}^{d}\frac{1-\lambda n/i}{1+n/i}.
\]
The terminating Chu--Vandermonde evaluation
$\sum_{k=0}^d(-d)_k(b)_k/(k!(c)_k)=(c-b)_d/(c)_d$
follows on multiplying by $(c)_d/d!$, since the resulting summands
$\binom{-b}k\binom{c+d-1}{d-k}$ sum to $\binom{c+d-1-b}d$.
It gives, on reversing the factors in each numerator,
\[
 \mathcal T_n=(-1)^m\{U_n(m,7/4)+U_n(l,9/4)-U_n(m,2)\},
\]
since $m,l$ have the same parity. For example the first numerator
is $(1+n+l-\delta)_m$, with factors $n-i+3n/4$ for $1\le i\le m$.

For $d=m$ or $l$ the indices divisible by $t$ contribute exactly
$U_p(d_0,\lambda)$, where $d_0=m_0$ or $l_0$ respectively.
Among the other indices only $i=p^{a-2}j$, $p\nmid j$, contribute
modulo $p^3$. Their combined factor is
\[
 1-(1+\lambda)p^2
     \sum_{\substack{1\le j\le\lfloor d/p^{a-2}\rfloor\\p\nmid j}}
     \frac1j\pmod{p^3}.
\]
The upper limits are $(p^2-1)/4$ and $3(p^2-1)/4$.
Modulo $p$ each sum equals $H_{m_0}$, since full blocks sum to
zero and the two last residues are $m_0,l_0$ in some order, with
$H_{l_0}\equiv H_{m_0}\pmod p$. Thus, as $U_p(d_0,\lambda)\equiv1\bmod p$,
\[
 \mathcal T_n\equiv\eta \mathcal T_p(1-3p^2 H_{m_0})\pmod{p^3}.
\]
Here the coefficient is $11/4+13/4-3=3$.
The even--odd splitting of $H_{(p-1)/2}$ and the product for $2^{p-1}$
in the proof of Proposition~\ref{prop:deform23}, used only modulo
$p$ and $p^2$ respectively, give
$H_{m_0}\equiv-3(2^{p-1}-1)/p\bmod p$ for $p>3$. At $p=3$ both sides vanish modulo three since $m_0=0$.
Therefore $1-3p^2H_{m_0}\equiv(2^{p-1})^{9p}\bmod p^3$.
Combining with \eqref{eq:mix23} proves the claim since
$(-1)^{\lfloor n/4\rfloor}=(-2/n)$ for odd $n$ by the supplementary
laws for the Jacobi symbol, and hence $\eta=\varepsilon^{a-1}$.
\end{proof}

\begin{theorem}\label{th:height23}
For every odd prime $p$, $a\ge1$ and $\varepsilon=(-2/p)$,
\[
 \frac{W(p^a)}{p^a}\equiv
 15\varepsilon^a+\varepsilon^{a-1}\frac{15p^2}{16}
       \mathcal E_{p-3}(1/4)\pmod{p^3}.
\]
This proves the prime-power assertion of \cite[Conjecture~A26(ii)]{ZWopen20}
independently of both transfer hypotheses.
\end{theorem}

\begin{proof}
For $p>3$ the full factorial block argument in the proof of
Theorem~\ref{th:a26prime23} gives $D_{pj}/D_j\equiv1\bmod p^3$
for every positive integer $j$. For $p=3$ the same argument gives
the ratio modulo $9$ since $H_2\equiv0\bmod3$.
In this case $3\mid D_1=60$, so $D_{p^a}\equiv D_p\bmod p^3$
still holds. For $a\ge2$, Lemmas~\ref{lem:diag23} and
\ref{lem:descent23} therefore yield
\[
 \frac{W(p^a)}{p^a}\equiv
 \varepsilon^{a-1}2^{-9(p^a-p^2)}\frac{W(p)}p\pmod{p^3}.
\]
The power of two is one modulo $p^3$, since $p^2(p-1)$ divides
$p^a-p^2$. Now apply Theorem~\ref{th:a26prime23} for $p>3$.
At $p=3$ direct summation gives $W(3)\equiv45\bmod81$ and
the Euler correction is divisible by $27$.
\end{proof}

\subsection{A direct calculation of the mixed term}
\label{sec:mixed23}

For an alternative proof of Theorem~\ref{th:a26prime23} we evaluate
the mixed term of Lemma~\ref{lem:descent23} at the first height.
This also derives the necessary Euler correction without appealing
to the evaluation of $L_p(0)$. Fix $p>3$, write $m=\lfloor p/4\rfloor$,
$l=p-1-m$, $\varepsilon=(-1)^m$, and use $H_j,K_j$ as in
Proposition~\ref{prop:deform23}. Put $A_j=\sum_{i=1}^j(-1)^i/i^2$.

\begin{lemma}\label{lem:mixprime23}
In $\Fp[X,Y]$ put $Q(X,Y)=\sum_{k<p}\binom Xk\binom Yk$.
Then
\[
 (\partial_X\partial_Y Q)(m,l)=\varepsilon(H_m^2-2A_m).
\]
\end{lemma}

\begin{proof}
For $0\le i<p$ we have $Q(X,i)=\binom{X+i}i$ by Vandermonde
convolution. Interpolating in $Y$ with the polynomials
$1-(Y-i)^{p-1}$ and differentiating gives
\[
 (\partial_X\partial_Y Q)(m,l)
 =\sum_{\substack{0\le i<p\\i\ne l}}\frac1{l-i}
       \left.\frac{d}{dX}\binom{X+i}i\right|_{X=m}.
\]
For $i<l$, the derivative is
$(-1)^i\binom li(H_{l-i}-H_l)$, since $m=-1-l$ in $\Fp$.
After setting $j=l-i$, this range contributes
\[
 \varepsilon\sum_{j=1}^l(-1)^j\binom lj\frac{H_j-H_l}{j}
       =\varepsilon(H_l^2-K_l).
\]
Here $\sum_{j=1}^l(-1)^j\binom lj/j=-H_l$ follows by integrating
$((1-x)^l-1)/x$. Also
$\sum_{j=1}^l(-1)^j\binom lj H_j=-1/l$, by integrating
$(1-x^j)/(1-x)$ in each $H_j$. Hence by Pascal's rule the sum
$\sum_{j=1}^l(-1)^j\binom lj H_j/j$ changes by $-1/l^2$
from $l-1$ to $l$, giving $-K_l$. These integrations are over
$[0,1]$ in characteristic zero before reduction.

For $i=l+j$, $1\le j\le m$, the derivative is
$(-1)^l l!(j-1)!/(l+j)!$ from the unique vanishing factor.
Since $\binom{l+j}j\equiv(-1)^j\binom mj$, the contribution is
\[
 -\varepsilon\sum_{j=1}^m\frac{(-1)^j}{j^2\binom mj}
 =-\varepsilon(K_m+2A_m).
\]
To see the last equality, write $B_m$ for the sum without
$-\varepsilon$. Then $B_1=-1$ and for $m\ge2$
\[
 B_m-B_{m-1}=\frac{(-1)^m}{m^2}
 -\frac1m\sum_{j=1}^{m-1}\frac{(-1)^j}{j\binom{m-1}j}
 =\frac{1+2(-1)^m}{m^2}.
\]
Indeed the summand of the inner sum is the integral on $[0,1]$
of $(-1)^jx^{j-1}(1-x)^{m-1-j}$ by elementary integration by
parts. The finite geometric sum of these integrands is
$(-x)^{m-1}-(1-x)^{m-1}$. Combining both ranges and using
$H_l\equiv H_m$, $K_l\equiv-K_m\bmod p$ proves the lemma.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{th:a26prime23}]
The binomials in $F_p(v,w)$ have $p$-integral coefficients.
Both shifts $v=p/4$ and $w=-p/4$ occur in $S_p-\mathcal T_p$ to positive
degree. Hence the mixed derivative suffices modulo $p^3$ and
the denominator products can be replaced by one modulo $p$.
Lemma~\ref{lem:mixprime23} gives
\[
 S_p-\mathcal T_p\equiv-\varepsilon\frac{p^2}{16}(H_m^2-2A_m)
 \pmod{p^3}.
\]
The three products for $\mathcal T_p$ in Lemma~\ref{lem:descent23} have
expansions
\[
 U_p(d,\lambda)\equiv 1-(1+\lambda)pH_d+
 \frac{p^2}{2}\left((1+\lambda)^2H_d^2+(1-\lambda^2)K_d\right)
 \pmod{p^3}.
\]
Substituting $(d,\lambda)=(m,7/4),(l,9/4),(m,2)$ with signs
$+,+,-$ and using $H_l\equiv H_m+pK_m\bmod p^2$ gives
\[
 \varepsilon \mathcal T_p\equiv 1-3pH_m+
 p^2\left(\frac{73}{16}H_m^2-\frac34K_m\right)\pmod{p^3}.
\]
The harmonic identities of Proposition~\ref{prop:deform23} give
$9\log(2^{p-1})\equiv-3pH_m-3p^2K_m/4\bmod p^3$. Exponentiating
and combining the last evaluations yields
\[
 S_p\equiv\varepsilon\,2^{9(p-1)}(1+p^2A_m/8)\pmod{p^3}.
\]
For $d=p-3$ we have $\mathcal E_d(0)=0$ and
$\mathcal E_d(x)=\mathcal E_d(1-x)$ by the Euler difference
equation and evenness of $d$. As $-m$ reduces to $1/4$ or $3/4$,
iteration of that equation gives
$\mathcal E_d(1/4)\equiv2(-1)^m A_m\bmod p$.
Now $D_p\equiv60\bmod p^3$ by the full factorial blocks.
Applying Lemma~\ref{lem:diag23} gives the result.
\end{proof}

\subsection{An elementary denominator argument at the seventh base}
\label{sec:den23}

\begin{proposition}\label{prop:den23}
For $n>1$ the sign and the exact denominator of $T_n$ in
Theorem~\ref{th:a26r20} hold without any transfer hypothesis.
\end{proposition}

\begin{proof}
The absolute ratio of successive summands is bounded by
$1728(169/15)/32768<1$. Indeed $g_{k+1}/g_k$ is $1728$ times
$(k+1/6)(k+1/2)(k+5/6)/(k+1)^3<1$, and the ratio of the
linear factors is maximal at zero. Thus $W(n)>0$, giving the sign.
For $j=n-1-k$ and binary digit sum $s_2$, the argument at two
in Theorem~\ref{sex20:den} reads
\[
 v_2(10n(2n+1)\tbinom{2n}n)=2+s_2(n-1)
 \le 3s_2(k)+15j=v_2(g_k b^j),
\]
since $s_2(k+j)\le s_2(k)+s_2(j)$ and $k+j\ge1$.
Fix an odd prime $p$ and write
\[
 c(n)=v_p\binom{2n}n,\qquad
 d(n)=v_p(n)+v_p(2n+1)+c(n),\qquad
 R_{n,k}=D_n\frac{(\alpha_n)_k(\beta_n)_k}{k!(n+1)_k}.
\]
We first claim that $v_p(R_{n,k})\ge c(n)+v_p(2n+1)$ for $0\le k<n$.
For $Q=p^j$, $j\ge1$, take the least residues $s=n\bmod Q$,
$r=k\bmod Q$, and let $h=(Q-1)/2$. The factor
$(\alpha_n)_k(\beta_n)_k=4^{-k}(1/2-n)_{2k}$ contributes a multiple
of $Q$ at indices congruent to $u=(s+h)\bmod Q$. By counting full
blocks in all factorials, the net contribution of $Q$ is
\[
 \left\lfloor\frac{6s}Q\right\rfloor
 -\left\lfloor\frac{3s}Q\right\rfloor
 -\left\lfloor\frac{2s}Q\right\rfloor
 +\#\{0\le i<2r:i\equiv u\bmod Q\}
 -\mathbf1_{s+r\ge Q}.
\]
We need this to be at least $\mathbf1_{s\ge h}$.
The first three terms have sum at least $\mathbf1_{s\ge h}$,
and at least two when $s\ge5Q/6$, by splitting at the multiples
of $Q/6$ and using $h\ge Q/3$. Suppose $s+r\ge Q$.
For $s\le h$ we have $2r\ge Q+1$, so the count is positive.
For $h<s<5Q/6$ we have $u=s-(Q+1)/2<2(Q-s)\le2r$,
again giving a positive count. This proves the claim.
By Lemma~\ref{lem:diag23} it follows that $v_p(W(n))\ge d(n)$.

For $p=5$ we need one further digit unless $2n+1$ is a power of five.
We proceed by induction from $n=1$, when $W(1)=15$.
First take $n=5M$ with $M>0$.
In the count for $Q=5$, $s=0$ and $u=2$, so the contribution
is positive for $k\bmod5\in\{2,3,4\}$. The other powers already
contribute at least $c(5M)=c(M)$ in total. For $0\le j<M$ we have
\[
 \frac{R_{5M,5j}}{R_{M,j}}\equiv1\pmod5,\qquad
 \frac{R_{5M,5j+1}}{R_{5M,5j}}\equiv3\pmod5.
\]
Indeed $\alpha_{5M}+1=5\alpha_M$, $\beta_{5M}+3=5\beta_M$.
Removing multiples of five from the two rising factorials and
the two denominator factorial products leaves matching unit
products modulo five in each block of five. The same cancellation
gives $D_{5M}/D_M\equiv1\bmod5$. The second ratio is
$(1/4)(3/4)\equiv3\bmod5$.
Since $v_5(R_{M,j})\ge c(M)$, we get
\[
 \sum_{k<5M}R_{5M,k}\equiv4\sum_{j<M}R_{M,j}\pmod{5^{1+c(M)}}.
\]
The last sum vanishes at this precision by induction and
Lemma~\ref{lem:diag23}, even in the exceptional case for $M$,
where $v_5(2M+1)\ge1$. Hence $v_5(W(5M))\ge2+v_5(M)+c(M)$.

For $n=5M+1>1$ the additional summand contains $5\mid f(5M)$ and
$v_5(g_{5M})=v_5(g_M)\ge c(M)$, giving the required bound.
For $n=5M+r$, $2\le r\le4$, use the bound just established at
$5(M+1)$, using only the inductive assertion at $M+1<n$.
Indeed $d(n)=1+c(M+1)+v_5(M+1)=1+c(M)+v_5(2M+1)$.
The subtracted terms of indices $5M+j$, $j=3,4$, have
$v_5(g_{5M+j})\ge 2+v_5(g_M)$, since the first power contributes
two and the higher powers contribute at least as much as the
corresponding powers for $M$ by the nondecreasing function
$\lfloor6x\rfloor-\lfloor3x\rfloor$ on $0\le x<1$.
This suffices since $v_5(g_M)\ge c(M)+v_5(2M+1)$.

Only $r=2$ still needs the term of index $n$ itself. Its weight
is a unit at five. If $2n+1=5^e$, each of the first $e$ powers
contributes one to $v_5(g_n)$ and larger powers contribute zero.
Thus this term has valuation $e=d(n)$, proving the exact deficit.
Otherwise let $e=v_5(2n+1)$ and take a nonzero base-five digit
in position $i\ge e$, starting at position zero. For $Q=5^{i+1}$
the residue $s$ satisfies $s\ge Q/5$ and $s\ne(Q-1)/2$.
The contribution to $v_5(g_n)$ is at least one if $s<Q/2$
and at least two if $s>Q/2$. In either case it exceeds that
needed for $d(n)$ at $Q$, while all other powers supply at least
their required contributions. This proves the extra digit.
\end{proof}

\smallskip\noindent\emph{The unweighted statement and its attribution.}
For completeness, the unweighted part of
\cite[Conjecture~A26(ii)]{ZWopen20} is already known independently
of the comparisons used in Theorem~\ref{th:sex20}. At $p\ne2,11$
with $(p/11)=-1$, \cite[Theorem~4.8]{sunleg23} gives zero
modulo $p^2$ through index $(p-1)/2$. Every further summand
through $p-1$ vanishes separately modulo $p^2$, as
$\lfloor6k/p\rfloor-\lfloor3k/p\rfloor\ge2$ there and higher
powers have nonnegative contributions. At $(p/11)=1$, $p>5$,
\cite[Theorem~1.18]{SunYe} gives the stronger congruence
\[
 \sum_{k=0}^{p-1}g_k w^k
 \equiv\Big(\frac{-2}p\Big)\left(x^2-2p-\frac{p^2}{x^2}\right)
 \pmod{p^3},\qquad 4p=x^2+11y^2.
\]
At $3$ and $5$ the sums are $4\bmod9$ and $1\bmod25$, with
$x^2=1$ and $9$, respectively. Thus Proposition~\ref{prop:den23},
Theorem~\ref{th:height23} and these earlier unweighted evaluations
cover all parts of \cite[Conjecture~A26]{ZWopen20}.

The integrality statement for $5T_n$ in
\cite[Conjecture~5.8]{sunEuler23} is included in the denominator
calculation. This completes the proof of Theorems~\ref{th:a26r20}
and \ref{intro:weighted23}.

\subsection{Ordinary comparisons for Domb numbers}\label{sun22:comparisons}

We now compare the ordinary evaluations in Section~\ref{sec:fourD}.
Write $C_j=\binom{2j}j$ and put
\[
 D(v)=\sum_{k<p}D_kv^k,\quad B(v)=\sum_{k<p}b_kv^k,\quad
 H_{3,p}(z)=\sum_{k<p}C_k^2\binom{3k}k(z/108)^k.
\]
The ordinary equalities of \cite[Conjectures~6.1 and 6.2]{Sun15}
follow from three vector evaluations already proved. Explicitly,
for primes $p>3$ we have the following comparisons modulo $p^3$.
\[
\begin{array}{c|l|l}
 & \text{domain} & \text{congruent entries}\\\midrule
6.1&p\equiv1,17,19,23\bmod30 &D(1),\,D(1/64),\,H_{3,p}(-4)\\
6.2&p\equiv1,5,7,11\bmod24 &D(-1/8),\,H_{3,p}(1/2)\\
6.2&p\equiv1,3\bmod8 &D(1/8),\,H_{3,p}(27/2)
\end{array}
\]
By quadratic reciprocity the respective splitting characters are
$(-15/p),(-6/p),(-2/p)$. In order, use the split parts of
Theorems~\ref{th:deb414}, \ref{th:deb424} and \ref{th:deb413}.
The first domain contains neither $5$ nor $13$, and the last contains
neither $13$ nor $47$. The common factors of the two Domb and
signature-three entries in Theorem~\ref{th:deb424} are both one.
The arguments of $H_{3,p}$ give bases $-27,216,8$, respectively.

\subsection{A common constant term on three level-six fibres}\label{sun22:fibres}

Write $a_n=\sum_{j=0}^n\binom nj^2 C_j$ and $G=L_{0,p}$, so
$G(v)=\sum_{k<p}C_k a_k v^k$. We use the form of $a_n$ in
Section~\ref{sec:domb}. The following table gives
\cite[Conjectures~6.4--6.7]{Sun15}. Assume $p>3$ and take $p>5$
in row 6.5. The entries in each line are congruent modulo $p^2$.
The column of values lists every split representation in that line.
The value in the remaining residue classes is zero.
\[
\begin{array}{c|l|l|l}
 &\text{entries}&\text{representation}&\text{value}\\ \midrule
6.4&G(1/36),B(1/9)&p=a^2+6b^2&4a^2-2p\\
 &&p=2a^2+3b^2&2p-8a^2\\
6.5&G(1/100),B(1/81),B(1)&p=a^2+2b^2&4a^2-2p\\
6.6&G(-1/12),B(-1/27),B(-1/3)&p=a^2+9b^2&4a^2-2p\\
 &&2p=a^2+9b^2&2p-2a^2\\
6.7&B(-1/9)&p=a^2+3b^2&4a^2-2p
\end{array}
\]
For $B$ reduce Theorems~\ref{th:deb424}, \ref{th:deb413},
\ref{th:deb416} and \eqref{tag:D12}, respectively, by one digit.
In row 6.4 the two representations have $p\equiv1,7$ and
$p\equiv5,11$ modulo $24$, respectively. Thus the sign $(p/3)$
on the last component is $+1$ and $-1$ in that order.
In row 6.6 the two representations correspond to $1,5\bmod12$.
The other two splitting conditions are $p\equiv1,3\bmod8$
and $p\equiv1\bmod3$. The exceptional primes of
Theorem~\ref{th:deb413} are checked below.

We explain the transfer to $G$ without division by a period.
In the charts of \eqref{tag:N6.6} with
$\lambda=36,100,-12$, put
\[
 t=\frac{x(1-x)}{1-9x},\qquad s=\frac{t}{(1+9t)^2}=v_0.
\]
At the three respective centres $X$ the arguments are
\[
\begin{array}{c|c|c|c|c}
\lambda&X&d&t(X)&s(X)\\\midrule
36&1-2\sqrt2/3&3&1/9&1/36\\
100&(5-2\sqrt6)/9&4&1/81&1/100\\
-12&-1+2\sqrt3/3&4&-1/3&-1/12
\end{array}
\]
For $p>23$ these charts have the unit and pole properties proved
in Section~\ref{sec:aims}. The full periods of $B,G$ are
$(1-9x)A^2,(1-9x^2)A^2$, respectively, by the common curve in
Section~\ref{sec:fourD} and \eqref{tag:N6.2}. Their quotient
congruences in their own parameters hold modulo $p^2$ by
\cite[Theorem~1.13 and \S9.8]{Beukers} and \eqref{tag:N6.3}.
Consequently \eqref{tag:N6.6} applies to both with the same
$u,J,H_{d,p}$. The corresponding multipliers are
\[
 D_B=(1-9x)/M_d,\qquad D_G=(1-9x^2)/M_d=(1+9t)D_B .
\]
They are units at $X$ by substitution. For either multiplier $D$,
the constant term in \eqref{tag:N6.6} is
$D(X)H_{d,p}(z_0)/\sigma(D(X))$ since the correction has a
factor $u$ and $J$ is a unit. As $1+9t(X)$ is rational and a unit,
its quotient by its Frobenius conjugate is one. Hence
$G(s(X))\equiv B(t(X))\pmod{p^2}$ in both the split and inert cases.
This also explains why an argument comparing units alone would
leave the zero classes undecided.

For completeness the following are the direct residues modulo $p^2$
of every indicated entry in each row. A dash marks the excluded base.
\[
\begin{array}{c|rrrrrrrr}
 p&5&7&11&13&17&19&23&47\\\midrule
6.4&2&39&111&0&0&0&0&0\\
6.5&-&0&14&0&2&327&0&0\\
6.6&8&0&0&159&273&0&0&0\\
6.7&0&2&0&147&0&26&0&0
\end{array}
\]
One can reproduce the table using only $a_n$ as above and
$b_n=\sum_{j\le n}(-9)^{n-j}\binom{n+j}{2j}C_j a_j$
from \cite[Lemma~4.1 and (5.2)]{Sun15}. At a base $m$, start at
zero and replace the accumulator $v$ by $c_k+m^{-1}v\bmod p^2$
for $k=p-1,\ldots,0$, taking $c_k=b_k$ or $C_ka_k$.
In particular this includes both $13$ and $47$ in row 6.5.

\subsection{The six linear weights and a finite identity}\label{sun22:six}

For $p>3$ all six sums in \cite[Conjecture~6.8]{Sun15} satisfy
the stronger congruence
\[
 \sum_{n=0}^{p-1}\frac{(an+b)b_n}{b\,m^n}
 \equiv (p/3)p\pmod{p^3},\qquad
 \begin{array}{c|rr}
 m&a&b\\ \midrule
 -27,81&4&1\\
 -9,9&2&1\\
 1,-3&4&3
 \end{array}
\]
For $m=81,1,-9$ use Liu \cite[Theorems~1.1--1.3]{s22Liu}.
For $m=-27,-3$ use Mao and Zhao \cite[Theorem~1.1]{s22MZ}.
Their character $(-3/p)$ equals $(p/3)$ and the last two sums
in our table include the normalization by three.

For the positive base $9$ and every integer $N\ge1$ we have
\begin{equation}\label{sun22:finite}
 \sum_{n=0}^{N-1}(2n+1)\frac{b_n}{9^n}
 =(-1)^{N-1}N\sum_{k=0}^{N-1}\frac{a_k}{9^k}
             \prod_{j=1}^k(1-N^2/j^2).
\end{equation}
Substitute the binomial expression for $b_n$ above.
For fixed $k$ put $P(n)=(n+k+1)\binom{n+k}{2k}$ for $n\ge k$
and $P(k-1)=0$. Then
$P(n)+P(n-1)=(2n+1)\binom{n+k}{2k}$.
Summing with signs $(-1)^{n-k}$ leaves
$(-1)^{N-1-k}(N+k)\binom{N-1+k}{2k}$.
Multiplication of the unsigned factor by $C_k$ gives
$(N+k)!/((N-1-k)!k!^2)=N\prod_{j=1}^k(N^2-j^2)/j^2$,
which proves \eqref{sun22:finite}. At $N=p$ every factor in
\eqref{sun22:finite} is one modulo $p^2$. The Zagier C cusp
evaluation at $1/9$ in \cite[Theorem~1.5 and \S8.7]{Beukers}
gives $\sum_{k<p}a_k/9^k\equiv(p/3)\pmod{p^2}$ for $p\nmid6$.
This proves the remaining congruence.

The supplementary script \texttt{sun22.py} checks these comparisons
and Theorem~\ref{sun22:weights} by integer arithmetic. For admissible
primes below $1000$ it tests $3802$ congruences, including the two
changes of base $t=1,-2$, and it verifies \eqref{sun22:finite} over
$\mathbb Q$ for $1\le N\le60$.

\subsection{The fourth digit for all endpoints at regular parameters}

For the endpoint identity and the regular extra digit see
\cite[Theorem~9.1 and (11.1)]{PaperII}. Here we express the scalar by
a cubic coefficient. This recovers the local correction in \eqref{sex20:a26open}. It also
computes the fourth digit at arbitrary endpoints in the other ten
rows. Only one coefficient in a truncated polynomial ring over the
prime field is needed, even when $p$ divides the endpoint multiplier.
For $0\le r<p$ define in $\Fp[X]/(X^4)$
\[
 R_0=1,\qquad R_{r+1}=R_r
 \frac{24(2X+2r+1)(6X+6r+1)(6X+6r+5)}{(X+r+1)^3}
 \quad(0\le r<p-1).
\]
For $p\nmid b(b-N)$ put $q_p(b)=(b^{p-1}-1)/p$ and define
\[
 \mathcal D_p=\frac{1}{1-Nw}\left(
 [X^3]\sum_{r=0}^{p-1}w^r f(X+r)R_r(X)
       -\frac{\varepsilon A}2 q_p(b)^2\right)\in\Fp.
\]

\begin{proposition}\label{prop:fourth22}
Under the comparison hypotheses of Theorem~\ref{th:sex20}, for any
of the eleven rows, $p\ge13$, $p\nmid b(b-N)$ and $n\ge1$,
\[
 \frac{W(pn)-p\varepsilon W(n)}
      {p^3 n^3 g_n w^n}\equiv-\mathcal D_p\pmod p.
\]
In particular the valuation of the numerator is exactly
$3+3v_p(n)+v_p(g_n)$ simultaneously for all $n$ if
$\mathcal D_p\ne0$. Otherwise all these bounds improve by one.
\end{proposition}

\begin{proof}
Use the regular case of \eqref{sex20:quot} with
$u=\omega$, $\gamma=p\varepsilon$. We work coefficientwise modulo
$p^4$. In the logarithm of $\Phi_0$, the terms indexed by $s\ge4$
vanish by the bound in the proof of Theorem~\ref{th:sex20}.
For example $v_p(s)+\lfloor\log_p(s+1)\rfloor\le s-4$
for $s\ge4$, $p\ge13$, by considering successive powers of $p$.
The $s=3$ term also vanishes since the inverse cubes of the nonzero
residues sum to zero. Hence $\Phi_0=1+p^3J\bmod p^4$ for a polynomial
$J$ of degree at most three. The factorial ratio gives, now lifting
the rational products at $X=0$ before truncation,
\[
 T_w f=\Phi_0 V,\qquad
 V(x)=\sum_{r=0}^{p-1}w^r f(px+r)R_r(px).
\]
All denominators in the products are units at zero. Hence
$[x^i]V\in p^i\Zp$ and $V(0)=W(p)\in p\Zp$.
Thus $p^3JV$ vanishes. The power $(w^p/u)^x=((w/u)^p)^x$
has coefficients of order at least $2i-v_p(i!)$ at positive degree
$i$. It does not affect degree three modulo $p^4$, and the product
has no terms of higher degree at this precision.
In the second term of \eqref{sex20:G}, the degree-three contribution
is $\gamma A\log(w/u)^2/2\bmod p^4$. Since $u^{p-1}=1$,
$\log(w/u)/p\equiv q_p(b)\bmod p$. Higher degrees vanish. Therefore
$G_\gamma/p^3$ reduces to a polynomial of degree at most three,
with cubic coefficient $(1-Nw)\mathcal D_p$.

By \eqref{sex20:quot}, $Q/p^3$ is integral and restricted, so its
reduction is a polynomial. On every nonzero polynomial the reduction
of $K_u$ raises the degree by three and multiplies the leading
coefficient by $1-Nw$. It follows that $Q/p^3\equiv\mathcal D_p$
including the zero case. The exact boundary evaluation following
\eqref{sex20:quot}, divided before reduction, gives the assertion
because $(u/w)^n\equiv1\bmod p$.
\end{proof}

In row seven this gives the following finite-field identity
for $p\ge13$, under the same hypotheses:
\begin{equation}\label{eq:field22}
 8\mathcal D_p+b\sum_{i=0}^{p-1}(-1)^i(4i+1)^{p-3}=0\quad\text{in }\Fp.
\end{equation}
Indeed $g_1=120$, and summing the Euler polynomial difference
$\mathcal E_d(x+1)+\mathcal E_d(x)=2x^d$ with alternating signs
gives $\mathcal E_{p-3}(1/4)\equiv16\sum_i(-1)^i(4i+1)^{p-3}$.
The coefficients here are integral at $p$ by the same difference
equation. The two omitted branch primes $7,11$ satisfy
\eqref{sex20:a26open} directly, with $W(7)\equiv238\bmod7^4$ and $W(11)\equiv1496\bmod11^4$.
Indeed applying Proposition~\ref{prop:fourth22} at $n=1$ gives
$-120\mathcal D_p/b$ for the correction after division by $p^3$.
Theorem~\ref{th:a26prime23} and the Euler identity give $15$ times
the displayed alternating sum for the same correction. Equating the
two expressions and cancelling $15$ proves \eqref{eq:field22}
under the indicated comparisons.
The program \path{regular_fourth.py} compares the proposition with $5996$
direct prefixes at $1132$ regular pairs of rows and primes through
$600$, including $112$ endpoints with $p\mid n$.

\subsection{Concordance and reproducibility}

To distinguish the sources with overlapping numbering, the following
table records the arguments for Section~6 of \cite{Sun15}.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Conjectures & Location of argument\\
\midrule
6.1, 6.2 & Section~\ref{sun22:comparisons}, ordinary comparisons\\
6.3 & Section~\ref{sec:domb}, Theorem~\ref{thm:dombtrace} and \eqref{tag:D2}\\
6.4--6.7 & Section~\ref{sun22:fibres}, level-six fibres\\
6.8 & Section~\ref{sun22:six}, six linear weights\\
6.9 & Corollary~\ref{sex20:cubic}\\
6.10 & Theorem~\ref{thm:franel-four}\\
6.11 & Theorem~\ref{th:sex20}, first six rows\\
\bottomrule
\end{tabular}
\end{center}
The file \texttt{sextic\_cm.py} checks the eleven exact polynomial
identities and the twenty-one branch specializations used above.
Separate tests at primes below $1000$ give $1811$ weighted,
$654$ unweighted and $86$ cubic comparisons. The script also tests
\eqref{sex20:prefix} at $1232$ pairs of endpoints and parameters,
and all four denominators at $2\le n\le1000$.

\section{Periodic cutoffs, translated valuations and a finite zeta sum}
\label{sec:sw20}

Throughout this section $p$ is an odd prime and summation indices
and heights are integers. We return to the cubic weights of Section~\ref{sec:swisher}.
A full block, with a different lower endpoint from that used in
\eqref{eq:sw4}, permits a reflection argument for any rational parameter.
It gives both translated and unshifted congruences. The distinction
between full periods and half periods will account for the two different
bounds in the inert case.

\subsection{A rational parameter and an arbitrary period}

In this subsection let $0<a<1$ be rational and $p$ an odd prime with
$a\in\Zp^\times$. Use
\[
 A_a(j)=(a)_j/j!,\quad w_a(j)=(-1)^j A_a(j)^3,\quad
 g_a(j)=1+2j/a,\quad W_a(j)=j^3 w_a(j).
\]
Choose $h\ge1$ with $t=(p^h-1)a\in\Z$ and put
$n=p^h$, $\epsilon=(-1)^t$, $\rho=3+\mathbf1_{h>1}$.
Whenever $(p^c-1)a$ is an integer let
\[
 C_{c,m}=\sum_{j=0}^{(p^c-1)a}
              w_a(mp^c+j)g_a(mp^c+j)\qquad(m,c\ge0).
\]
In particular $C_{0,m}=w_a(m)g_a(m)$.

\begin{theorem}\label{th:sw20period}
Let $b\ge h$ with $(p^b-1)a\in\Z$. Put
$M=3(b-h)+\rho$ and
$D_{b,m}=C_{b,m}-\epsilon n C_{b-h,m}$. Then
\[
 v_p(D_{b,m})\ \ge\ M+3v_p(A_a(m))+v_p(2m+a).
\]
More precisely $c_{a,h}=D_{h,0}/(a^3p^\rho)$ belongs to $\Zp$ and
\begin{equation}\label{eq:sw20period}
 \frac{D_{b,m}}{p^M w_a(m)(2m+a)}
 \equiv c_{a,h}(m^2+am+a^2)\pmod p .
\end{equation}
This includes the shifts $2m+a\equiv0\bmod p$.
\end{theorem}

We prove the result by constructing a primitive for the block
$0\le s<n$. The proof of its divisibility uses forward differences.
In the transition from one block to the reflected block the primitive
changes by a finite tail.

\begin{lemma}\label{lem:sw20primitive}
Let $B_s(x)=A_a(nx+s)/A_a(x)$ initially for positive integers $x$ and
$-(n-1-t)\le s\le n-1$. These ratios extend to overconvergent
series, and
\[
 \mathcal T(x)=\sum_{s=0}^{n-1}(-1)^s B_s(x)^3g_a(nx+s)
   =\epsilon n g_a(x)+\mathcal D_a J(x),
 \quad
 \mathcal D_a J(x)=x^3J(x)+(x+a)^3J(x+1).
\]
Here $J\in p^\rho\Zp\langle x\rangle$ and
$J(x)-J(0)\in p^{\rho+1}\Zp\langle x\rangle$.
For $0\le d\le n-1-t$ put
\[
 L_d(x)=\sum_{j=1}^d(-1)^j
       \left(\frac{B_{-j}(x)}x\right)^3 g_a(nx-j).
\]
Then $L_d\in p^3\Zp\langle x\rangle$ and
$J(1-a-x)=J(x)+L_{n-1-t}(x)$.
\end{lemma}

\begin{proof}
For each parameter $u\in(0,1)\cap\Zp$ obtained by the iteration below,
write $u+q_u=pu'$ with $0\le q_u<p$ integral. Thus $0<u'<1$.
Starting from $a$ this operation returns to $a$ after $h$ steps,
since $a+t=na$ and $0\le t<n$. For $0\le i<p$ put
\[
 V_u(y)=\frac{A_u(py)}{A_{u'}(y)},\qquad
 K_{u,i}(y)=V_u(y)\frac{(u+py)_i}{(1+py)_i}.
\]
Use the difference ring $\mathcal R$ of the proof of
\eqref{eq:sw5}. Removing multiples of $p$ makes $V_u(y+1)/V_u(y)$
a product of ratios $(c+py)/(d+py)$ with $c\equiv d\ne0\bmod p$.
The nonzero residues occur once in each list. As in that proof,
the product minus one lies in $p\mathcal R$, whence $V_u\in\mathcal R$
and $V_u\equiv1\bmod p$ coefficientwise. The extra finite factors
give $K_{u,i}\in\mathcal R$ as well. Successive removal of the $h$
digits expresses each $B_s$ for $s\ge0$ as a product of such factors
evaluated at nonnegative integral affine functions. Substitution of
$c x+d$ for $x$, with $c,d$ nonnegative integers, preserves
$\mathcal R$ since a step of length $c$ is a sum of translates of
a unit step. In particular $B_s$ is overconvergent, and $B_0$
reduces coefficientwise to one.

For $1\le j\le n-1-t$ we have
\[
 \frac{B_{-j}(x)}x=
 \frac{-n B_0(x)}{j(1-a)_j/j!}
 \frac{\prod_{i=1}^{j-1}(1-nx/i)}
      {\prod_{i=1}^{j}(1-nx/(i-a))}.
\]
All displayed slopes are divisible by $p$, since $n-t$ is the
first positive integer congruent to $a$ modulo $n$.
In $(1-a)_j/(j-1)!$ each $p^e$, $1\le e<h$, contributes at most one
to the valuation, and larger powers contribute zero. This proves
the assertion about $L_d$ and gives $B_{-j}(0)=0$.

We next bound the Newton coefficients of $\mathcal T$. For $h=1$
we have $\mathcal T\in\mathcal R$. For $h>1$, consider
\[
 F(y)=\sum_{i=0}^{p-1}(-1)^i K_{a,i}(y)^3 g_a(py+i).
\]
Here $F\in\mathcal R$ and $F(0)\equiv0\bmod p$, since the terms reduce
to $\binom{q_a}i^3g_a(i)$ and the weight changes sign under
$i\mapsto q_a-i$. At every nonnegative integer centre, the
contribution to the coefficient of degree $j\ge1$ of $F$ from each
Newton order $l\ge j$ has valuation at least $l-v_p(l!)$.
We use only the resulting bounds one for $j\ge1$ and two for
$j\ge2$. Consequently $F(p^{h-1}x+v)/p$ has integral constant term,
linear coefficient divisible by $p$, and coefficients of degree
$j\ge2$ divisible by $p^{j+1}$. Splitting $s=pv+i$ gives
\[
 \mathcal T(x)/p
 =\sum_{v=0}^{p^{h-1}-1}(-1)^v
 \left(\frac{A_{a'}(p^{h-1}x+v)}{A_a(x)}\right)^3
 \frac{F(p^{h-1}x+v)}p .
\]
The quotient in parentheses is in $\mathcal R$ by the other $h-1$
steps. This proves $\mathcal T\in p\mathcal R$.

For clarity we include the small-prime refinement needed when $p=3$.
If $f\in\mathcal R$, then $\Delta^j(f^3)\in3^{j+1}\Z_3$ for $j\ge1$.
Indeed in the product formula for $\Delta^j$ each term is a
multinomial coefficient times three translated differences of total
order $j$. Divide each difference of order $l$ by $3^l$. Its residue
is independent of translation by the bound at order $l+1$. The
ordered triples of indices other than the equal triples group in
orbits of size three under cyclic permutation. For an equal triple of
positive indices the multinomial coefficient itself is divisible by
three, by cyclically permuting the three labelled parts of a partition.
For $h=1$ the remaining linear factor in $\mathcal T$ has slope
divisible by $3$, so the improved bound holds for $\Delta^j\mathcal T$
at $j\ge2$. For $h>1$ the same bound holds for
$\Delta^j(\mathcal T/p)$ at $j\ge2$ by the bounds on $F/p$ above.

On polynomials, descending elimination writes each $P$ uniquely as
$Q+\mathcal D_a J_P$ with $\deg Q\le2$. Indeed the leading coefficient
of $\mathcal D_a x^j$ is $2$ in degree $j+3$, a unit.
The maps to $Q$ and $J_P$ preserve the integral coefficient lattice,
and $\deg J_P\le\deg P-3$. By continuity they extend to restricted
power series and the projection to $Q$ annihilates every
$\mathcal D_a$ of a restricted series. Apply elimination termwise to
the Newton expansion of $\mathcal T/p^{\rho-3}$. For $p\ge5$ the
bound $j-v_p(j!)$ is at least three for $j\ge3$ and at least four
for $j\ge4$. At $p=3$ the extra digit just proved gives the same
bounds, since $v_3(j!)\le (j-1)/2$. Hence
$\mathcal T=Q+\mathcal D_a J$ with the two claimed bounds on $J$.
The degrees and the linear growth of the bounds also give
overconvergence.

To identify $Q$, put $N_j=(n^j-1)a$. Then for fixed $i\ge0$
\[
 \frac{A_a(N_j-i)}{A_a(N_j)}=\frac{(-N_j)_i}{(1-a-N_j)_i}
   \longrightarrow A_a(i),\qquad
 \frac{A_a(N_{j+1})}{A_a(N_j)}\longrightarrow B_t(-a)=:\alpha .
\]
The identity $A_a(N_j)=(-1)^{N_j}\binom{-a}{N_j}$
and Lucas's congruence give $\alpha\equiv(-1)^t\bmod p$,
since $N_j$ consists of the first $hj$ digits of $-a$.
Apply the limits to $B_{t-s}(N_j-x)$ with $x$ a positive integer.
The numerator has index $N_{j+1}-(nx+s)$, giving
$B_{t-s}(-a-x)=\alpha B_s(x)$, extended by continuity.
Two applications give $\alpha^2=1$, hence $\alpha=\epsilon$.
With $d=n-1-t$ we conclude
\[
 \mathcal T(-a-x)=-\sum_{s=-d}^{t}(-1)^s B_s(x)^3g_a(nx+s)
                 =-\mathcal T(x)-\mathcal D_a L_d(x).
\]
Indeed the terms from $t+1$ to $n-1$ in the original block give
$-(x+a)^3L_d(x+1)$. For $J^\flat(x)=J(1-a-x)$,
$(\mathcal D_a J)(-a-x)=-\mathcal D_a J^\flat(x)$.
Projection gives $Q(-a-x)=-Q(x)$, so $Q=\lambda g_a$.
The operator $\mathcal D_a$ is injective on continuous functions:
evaluation at zero and then at positive integers forces a function
in its kernel to vanish on a dense set. Thus $J^\flat=J+L_d$.

It remains to prove $\lambda=\epsilon n$. The proof of
\eqref{eq:sw3} is a polynomial identity for any $a$ here, with
$g_a(i)=(2i+a)/a$. Set $z=a n^j$ and replace $w_a(i)$ by
\[
 w_{a,z}(i)=(-1)^i
   \frac{(a)_i(a-z)_i(a+z)_i}{i!(1-z)_i(1+z)_i}.
\]
The resulting sum through $N_j$ is $(-1)^{N_j}n^j$ by
\eqref{eq:sw3} with $c=a+z$. All $w_{a,z}(i)$ up to $N_j$
are integral, since the unperturbed numerator and denominator
factors have valuations below $hj$. In fact the first index with
$a+i\equiv0\bmod n^j$ is $N_j$. In
$w_{a,nz}(nx+s)/w_{a,z}(x)$, $0\le x\le N_j$, $0\le s<n$,
remove the aligned triples up to $nx$ to get the denominator weight
exactly. The remaining factors in complete blocks have valuations
at most $h-1$ before perturbation, so their relative changes are
$1+O_p(z^2)$, uniformly in the number of blocks. In the last
$s$ factors the denominator has valuation bounded independently of
$x,j$ and the numerator is polynomial in $z^2$, including when it
vanishes. Thus the quotient is $(-1)^s B_s(x)^3+O_p(z^2)$,
as in \eqref{eq:sw6}. The blocks cover the entire support at level
$j+1$. Replacing each cube $y^3$ in $\mathcal D_a$ by
$y(y^2-z^2)$ makes its weighted sum telescope to zero, with error
$O_p(z^2)$ upon restoring the cubes. We obtain
\[
 (-1)^{N_{j+1}}n^{j+1}
    =\lambda(-1)^{N_j}n^j+O_p(z^2).
\]
Division by $(-1)^{N_j}n^j$ and passage to the limit prove the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sw20period}]
Let $P=p^{b-h}$, $X=mP+(P-1)a+1$, $L=mP$.
The full blocks $L\le x<X$ overshoot the upper endpoint by
$d=n-1-t$ terms. Telescoping gives the two boundary contributions
$W_a(L)J(L)-W_a(X)J(X)$. The overshoot is $W_a(X)L_d(X)$.
Reflection gives
\[
 D_{b,m}=W_a(L)J(L)-W_a(X)J(1-a-X).
\]
Set $U_P(z)=A_a(Pz)/A_a(z)$ by analytic extension, with $U_1=1$.
The digit argument and reflection in Lemma~\ref{lem:sw20primitive}
applied at length $P$ yield
\[
 U_P\equiv1\bmod p,\qquad
 A_a(X-1)/A_a(m)=(-1)^{(P-1)a} U_P(-a-m).
\]
These identities hold directly if $P=1$. Using
$W_a(X)=-(X-1+a)^3 w_a(X-1)$ cancels the signs. Thus, for
$J_*=p^{-\rho}J$ and $f(z)=z^3 U_P(z)^3 J_*(Pz)$, we get
\[
 D_{b,m}=p^M w_a(m)\big(f(m)-f(-a-m)\big).
\]
Since $f(z)\equiv z^3J_*(0)\bmod p$ coefficientwise, the difference
can be divided by $2m+a$ in the integral restricted series ring
before reduction. This follows termwise from divisibility of
$x^j-y^j$ by $x-y$. Its reduction after division is
$J_*(0)(m^2+am+a^2)$. The case $b=h$, $m=0$ gives
$J_*(0)\equiv c_{a,h}\bmod p$, proving \eqref{eq:sw20period}.
\end{proof}

\subsection{The quarter cutoff and both parities}

For this subsection take $a=1/4$. For odd $c$ and $p\equiv3\bmod4$
write
\[
 Q_{c,m}=\sum_{j=0}^{(p^c-3)/4}w_a(mp^c+j)g_a(mp^c+j).
\]

\begin{theorem}\label{th:sw20quarter}
If $p\equiv3\bmod4$, $r\ge1$ and $m\ge0$, then
\[
 v_p(Q_{2r+1,m}-p^2Q_{2r-1,m})
 \ge 3r+3v_p(A_{3/4}(m)).
\]
Equality holds if and only if $Q_{1,0}\not\equiv0\bmod p$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:sw20primitive} with $h=2$, $t=(p^2-1)/4$
even. Write $P=p^{2r-1}$, $Y=(P+1)/4$, $L=mP$, $X=L+Y$.
The upper endpoint plus one at the larger height is $nX-t$.
The argument with the last $t$ terms deleted now gives
\[
 Q_{2r+1,m}-p^2Q_{2r-1,m}
 = W_a(L)J(L)-W_a(X)(J(X)+L_t(X)).
\]
Digit removal gives $v_p(A_a(L))=v_p(A_{3/4}(m))$.
Since the least residue of $-a$ modulo $P$ is $(3P-1)/4\ge Y$,
no factor in the next $Y$ numerator or denominator terms
is divisible by $P$. Thus
$v_p(A_a(X)/A_a(L))=v_p(A_a(Y))=r-1$. Indeed for $q=p^e\mid P$,
$e\ge1$, the residue of $Y$ is $(q+1)/4$ at odd $e$ and
$(3q+1)/4$ at even $e$. It exceeds the residue of $-a$
exactly at even $e$, and larger powers give zero.
As $X$ is a unit, both terms containing $J$ have strictly larger
valuation than the claimed bound. We need only test $L_t(X)/p^3$
modulo $p$.

Put $k=(p-3)/4$ and $K=(3p-1)/4=3k+2$, so $t=pk+K$.
With $z_i=p/(iA_{3/4}(i))$ the negative-index formula in
Lemma~\ref{lem:sw20primitive} gives
\[
 L_t(X)/p^3\equiv-\sum_{i=1}^t (-1)^i z_i^3(1-8i)\pmod p.
\]
Only intervals starting at $i_j=pj+k+1$ can contribute.
In each complete block $j<k$ these end at $p(j+1)$,
and in the last block $j=k$ at $t$. Indeed $iA_{3/4}(i)$
has valuation one exactly when $i\bmod p$ exceeds $k$ or equals
zero, by counting its numerator factors against $(i-1)!$.
For $0\le l\le K$ within an interval,
\[
 z_{i_j+l}/z_{i_j}=\frac{(i_j)_l}{(i_j+3/4)_l}
 \equiv A_a(l),\qquad 1-8(i_j+l)\equiv-g_a(l)\pmod p .
\]
Each interval therefore contributes a unit times a partial sum
of $\binom Kl^3 g_a(l)$ modulo $p$.
The complete sums vanish by reflection $l\mapsto K-l$.
In the last sum $0\le l\le K-k-1$, reflection of the omitted
tail shows that the sum equals the one through $k$, namely
$Q_{1,0}\bmod p$. This proves the criterion.
\end{proof}

\begin{corollary}\label{cor:sw20both}
All the congruences in \cite[\S7, (E.3) and (F.3)]{swSwisher}
hold for odd primes in their stated classes.
\end{corollary}
\begin{proof}
Take $m=0$ in Theorem~\ref{th:sw20period}.
For $a=1/3$ and $p\equiv1\bmod3$, take $h=1$ with sign $+1$.
For $a=1/4$ and $p\equiv1\bmod4$, take $h=1$
with sign $(-1)^{(p-1)/4}=(-1)^{(p^2-1)/8}$. Both give $3b$ digits.
For either parameter at primes in the opposite class, even $b$
and $h=2$ give $3b-2$ digits and positive sign. The odd third
cutoff, including its first level, is Theorem~\ref{thm:swodd}.
At the odd quarter cutoff $b=2r+1\ge3$,
Theorem~\ref{th:sw20quarter} gives $3r\ge b$ digits.
\end{proof}

We distinguish the scope of the comparison from priority.
Guo and Zudilin \cite[Theorems~3.5 and 3.6]{swGZ} obtain the first
branches of (E.3) and (F.3), respectively, on specializing $q$ to
one. At even height $b$ their equation (3.24) and the specialization
after (3.25) give $2b$ digits for (E.3) and (F.3), respectively,
compared with the required $3b-2$. These agree when $b=2$.
For related $q$-analogues of (E.3) and (F.3) see \cite{swGuo}.
We make no priority claim for the unshifted congruences.
For the odd quarter cutoff the present argument gives
$3(b-1)/2$ digits at $m=0$, a gain of $(b-3)/2$ over the requested
$b$. For the odd third cutoff the corresponding gain for $b\ge3$
is also $(b-3)/2$ by \eqref{eq:sw1}. The translated
statements keep their own hypotheses on the leading digits.

\subsection{A common obstruction and the exceptional shifts}

Return to $a=1/3$, $p\equiv5\bmod6$ and the notation of
Section~\ref{sec:swisher}. In Lemma~\ref{lem:sw20primitive}
take $h=2$, and put $E(x)=p^{-4}J(x)$. The full block is obtained
from the block in \eqref{eq:sw4} by deleting the $t$ terms on the
left and adding the corresponding terms at the next block.
The resulting change is $-\mathcal D_a L_t$. Thus by injectivity,
\[
 J(x)=H(x)-L_t(x),\qquad
 L_t(x)=p^3 U(x)^3 R(x),\qquad E(0)=e_p,
\]
where $U,R$ are from the proof of Theorem~\ref{thm:swshift}.
In particular $E(x)\equiv e_p\bmod p$ coefficientwise.

\begin{corollary}\label{cor:sw20even}
For every even $b\ge2$ and every $m\ge0$,
\[
 v_p(C_{b,m}-p^2 C_{b-2,m})
 \ge 3b-2+3v_p(A(m))+v_p(6m+1).
\]
Equality for one pair $(b,m)$ is equivalent to equality for all
pairs and to $e_p\not\equiv0\bmod p$.
\end{corollary}
\begin{proof}
In \eqref{eq:sw20period} we have $c_{a,2}\equiv E(0)$.
The quadratic $m^2+am+a^2$ has no root modulo $p$, since a root
would give a nontrivial cube root of unity in $\Fp$.
\end{proof}

For the next statement write $\delta=v_p(h_2)-6$, taking
$v_p(0)=+\infty$. Recall that $\delta\ge0$ by \eqref{eq:sw4}.
The prime $17$ in Corollary~\ref{cor:swsharp} illustrates the case
$\delta=1$.

\begin{theorem}\label{th:sw20odd}
Suppose $e_p$ is a unit, $r\ge1$ and $\delta<4r-1$.
For $m\ge0$ set $d=v_p(m)$, $s=r+\delta$, and
\[
 \nu_r(m)=v_p(\Delta_{2r+1,m})-3v_p(D_m)-6r-1.
\]
If $3d\ne s$, then $\nu_r(m)=\min(3d,s)$.
If $3d=s$, there is a unique unit $\xi_r\in\Zp^\times$ such that
\[
                   \nu_r(m)=s+v_p(m/p^d-\xi_r)
\]
for every shift in this case. For each $j\ge1$ the shifts giving
$\nu_r(m)\ge s+j$ form one residue class modulo $p^{d+j}$
when $3\mid s$. All valuations at integer shifts are finite.
\end{theorem}

\begin{proof}
Put $P=p^{2r-1}$, $X=(P+1)/3$, $L=Pm$.
Use the same upper boundary as in Theorem~\ref{thm:swshift}.
The exact lower one is now $L^3 J(L)$. Write
\[
 B_r(m)=p^{1-r}\frac{A(L+X)}{A(L)}
       =p^{1-r}A(X)
         \prod_{i=0}^{X-1}\frac{1+Pm/(a+i)}{1+Pm/(1+i)}.
\]
All slopes in the product are multiples of $p$. Hence this is an
integral restricted series with constant nonzero reduction, by
$v_p(A(X))=r-1$. The same holds for $L+X$.
By \eqref{eq:sw4} and $H(a)=0$ the series
\[
 V_r(z)=\frac{H(a+Pz)}{p^{6+\delta}P^2z^2}
 \equiv h_2/p^{6+\delta}\pmod p
\]
is integral with constant nonzero reduction. Indeed after removing
$P^2z^2$ the higher coefficients are divisible by $p^{4r+5}$.
Consequently the normalized difference is
\[
 \frac{\Delta_{2r+1,m}}{w(L)p^{6r+1}}
 =m^3E(Pm)-p^s(m+a)^2 K_r(m),
 \quad
 K_r(m)=(-1)^X (L+X)^3 B_r(m)^3 V_r(m+a).
\]
In particular $K_r$ also has constant nonzero reduction.
This proves the first case since $v_p(A(L))=v_p(D_m)$, and
$m+a$ is a unit if $p\mid m$. For $3d=s$ we have $d\ge1$.
Substitute $m=p^d u$ and divide by $p^s$. The integral restricted
series in $u$ reduces to $e_p u^3-a^2K_r(0)$, with a unique
simple root in $\Fp^\times$ since $p\equiv5\bmod6$.
Hensel lifting gives $\xi_r$. For $u$ in the root class the
difference quotient at $\xi_r$ is a unit, and for other $u$
the value is a unit. This proves the formula and the residue count.

To exclude an integer zero, work over the reals. Put
$f_i=A(i)^3(6i+1)$ and $b_i=f_i-f_{i+1}$. Then
\[
 b_i=\frac{2 A(i)^3(3i+2)(27i^2+36i+5)}{(3i+3)^3}>0.
\]
For $R(i)=(3i+2)(27i^2+36i+5)$ the difference
\[
 (3i+6)^3R(i)-(3i+1)^3R(i+1)
 =(6i+7)(729i^4+3402i^3+4995i^2+2394i+260)
\]
is positive. Hence $b_i$ decreases strictly. Both intervals have
even length, $X$ and $nX-t$, with the same initial sign.
Pairing consecutive terms gives absolute sums of $b_i$ at every
other index. In the longer sum group the pairs in batches of $n$.
Batch $j$ starts at $n(L+2j)$ and contributes strictly less than
$n b_{L+2j}$, including the possibly shorter last batch.
There are at most $X/2$ batches. Thus
$|S_{2r+1,m}|<n|S_{2r-1,m}|$, as claimed.
\end{proof}

The condition $\delta<4r-1$ is certified for all $r$ by
$v_p(\Delta_{3,0})\le10$, since \eqref{eq:sw7} gives
$\delta=v_p(\Delta_{3,0})-8$ in that range. A finite determination
of the first two coefficients therefore suffices to describe all
shifted valuations in particular for the eight primes in
Corollary~\ref{cor:swsharp}.

\subsection{Transformation of the translated digit}

Write $C_j=\binom{2j}j$ locally, $H_N^{(2)}=\sum_{j=1}^N j^{-2}$,
and put
\[
 Z_N=\sum_{j=1}^N \frac{21j-8}{j^3 C_j^3}.
\]
This is the partial sum of the accelerated series for $\zeta(2)$
discussed in \cite[Theorem~1.4]{sw20Sun} and
\cite[Theorem~5]{sw20HP}. Those results treat the cutoffs
$(p-1)/2$ and $p-1$, respectively. The cutoff needed here is
$(p-2)/3$.

\begin{proposition}\label{prop:sw20zeta}
For $k=(p-2)/3$ we have
\[
 e_p\equiv \frac{27}{2C_k^3}+9H_k^{(2)}+3Z_k\pmod p .
\]
Thus the remaining unit question for $e_p$ is equivalent to
excluding $Z_k=-3H_k^{(2)}-9/(2C_k^3)$ in $\Fp$.
\end{proposition}

\begin{proof}
For every $N\ge0$ set
$U_N=\sum_{i=1}^N i\binom{2N}{N+i}^{-3}$.
We prove the rational identity
\begin{equation}\label{eq:sw20telesc}
 \frac{U_N}{(2N+1)^3}
 =H_{2N+1}^{(2)}-\frac12H_N^{(2)}
 -\frac12 Z_N-\frac{12N+8}{(N+1)^3C_{N+1}^3}.
\end{equation}
For $m\ge1$ let $F_j(i)=C_j^3/\binom{2j}{j+i}^3$ for
$0\le i\le j$ and put
\[
 2B(i)=-m(3m+1)(7m^2+9m+3)
       +(6m^2+6m+1)i(i-1)-i^2(i-1)^2.
\]
Expansion gives
\[
 i(m^2-i^2)^3-8m^3(2m+1)^3 i
 =(m+i)^3B(i+1)-(m-i)^3B(i).
\]
Multiply by $F_{m-1}(i)$ and sum from $1$ to $m-1$.
The term $(m^2-i^2)^3 F_{m-1}(i)$ equals $m^6 F_m(i)$.
Successive terms on the right telescope because
$(m+i)^3 F_{m-1}(i)=(m-1-i)^3 F_{m-1}(i+1)$ for $i<m-1$.
The boundary is $(2m-1)^3 C_{m-1}^3B(m)-m^3B(1)$, also zero at
$m=1$. Restoring the omitted $i=m$ term and using
$C_m/C_{m-1}=2(2m-1)/m$ gives
\[
\begin{aligned}
 \frac{U_m}{(2m+1)^3}-\frac{U_{m-1}}{(2m-1)^3}
 &=\frac{1}{(2m+1)^2}-\frac1{4m^2}\\
 &\quad+\frac1{C_m^3}
  \left(\frac{3}{2m^2}-\frac{3}{4(2m+1)^2}
                       -\frac1{4(2m+1)^3}\right).
\end{aligned}
\]
The last two fractions inside parentheses, divided by $C_m^3$,
sum to $-(12m+8)/((m+1)^3 C_{m+1}^3)$. Summing the differences
proves \eqref{eq:sw20telesc}. At $N=k$ the final numerator is
$4p$, and $2k+2<p$. Reflection of the inverse squares gives
$H_{2k+1}^{(2)}\equiv-H_k^{(2)}\bmod p$.
Since $(2k+1)^3\equiv-1/27\bmod p$, substitution into
\eqref{eq:sw14}, whose sum is $U_k$, proves the assertion.
\end{proof}

\subsection{Finite checks and a lifted shift}

The program \texttt{period.py} evaluates the original sums by
stripping the prime powers from each numerator and denominator.
It compares \eqref{eq:sw20period} with the first-period coefficient
for $12442$ choices of parameter, prime, period, height and shift,
including $1183$ with $p\mid2m+a$. It checks $191$ odd quarter
cutoffs separately, including the equality criterion of
Theorem~\ref{th:sw20quarter}. The program \texttt{sw\_shift.py}
checks \eqref{eq:sw20telesc} in rational arithmetic for
$0\le N\le70$, the formula of Proposition~\ref{prop:sw20zeta}
for all $337$ primes $p\equiv5\bmod6$ below $5000$, and
$63$ odd third cutoffs with their corresponding lower levels.

For example, let $p=5$ and $r=3$. Then $\delta=0$, and the
tied valuations in Theorem~\ref{th:sw20odd} occur at $m=5u$
with $5\nmid u$. Direct evaluation for the twenty units
$1\le u<25$ gives $\nu_3(5u)\ge4$ precisely at
$u=2,7,12,17,22$, and $\nu_3(5u)\ge5$ only at $u=7$.
Hence $\xi_3\equiv7\bmod25$. The theorem extends those two
residue tests to every positive integral unit $u$.
The nonvanishing of the digit for unrestricted primes remains
a separate question.

\subsection{A six-coefficient test for the quadratic term}
\label{sec:sw20fast}

We compute the other digit in Theorem~\ref{th:sw20odd} without
summing to a cubic cutoff. Retain $a=1/3$, $p\equiv5\bmod6$
and assume $p\ge11$. Put $k=(p-2)/3$, $K=2k+1$.
In $\Fp[z]/(z^6)$ form
\[
 T_0(z)=\prod_{j=1}^k(1-z/j)^{-3},
 \qquad T_{v+1}(z)=-\left(\frac{z+v-k}{z+v+1}\right)^3T_v(z)
       \quad (0\le v<K).
\]
All divisions have unit constant terms.

\begin{proposition}\label{prop:sw20fast}
For the primitive of \eqref{eq:sw4} one has
\[
 2h_2/p^6\equiv [z^5]\left(
 T_K(z)-\sum_{v=0}^{K-1}(1+\mathbf1_{v>k})
                     (2+6v+6z)T_v(z)\right)\pmod p .
\]
This requires $O(p)$ field operations once the inverses up to $K$
have been tabulated.
\end{proposition}

\begin{proof}
In the triangular elimination leading to \eqref{eq:sw4},
Newton orders $j\ge6$ have valuation at least seven for $p\ge11$.
The coefficient of degree five in $\mathcal D H$ is therefore
$2h_2\bmod p^7$. We evaluate $[x^5]Tg(x)/p^6$
directly from the two one-digit blocks of that proof.

For a series $f\in\mathcal R$, write
$\widehat f(z)=\sum_{j=0}^5 p^{-j}([x^j]f)z^j\bmod p$.
This truncated substitution is multiplicative, since the Newton
bound gives divisibility by $p^j$ for $0\le j\le5$.
Higher coefficients are divisible by $p^6$.
For $V_2(x)=A_{2/3}(px)/A_{1/3}(x)$ of
Section~\ref{sec:swisher} we have
\[
 \widehat V_2(z)=\prod_{j=1}^k(1-z/j)^{-1}\pmod{z^6}.
\]
Indeed remove the aligned factors from $V_2(x+1)/V_2(x)$
and index the remaining denominators by $r+px$, $1\le r<p$.
Since $2/3=-k+p/3$, the numerator paired with $r+px$
is $r+px+p(1/3-\mathbf1_{r\ge p-k})$.
In $V_2(x+1)-V_2(x)$ compare the coefficient of $x^j$ divided
by $p^{j+1}$, $0\le j\le4$, modulo $p$. On the left only
degree $j+1$ of $V_2$ contributes. On the right terms containing
two or more increments from the product have an extra factor $p$.
Consequently
\[
 \widehat V_2'(z)=\widehat V_2(z)\sum_{r=1}^{p-1}
 \frac{1/3-\mathbf1_{r\ge p-k}}{r+z}
 =\widehat V_2(z)\sum_{j=1}^k\frac1{j-z}\pmod{z^5}.
\]
Here the sum over all residues vanishes to this precision by
the power sums in $\Fp^\times$. The initial value is one, proving
the formula.

The scaled outer factor $K_{2,v}$ of \eqref{eq:sw5}
thus has reduction $T_v(z)$. Indeed the recurrence in $v$ is the
displayed recurrence for $T_v$, also run backwards for negative
indices down to $-k-1$ by the formula
\[
  T_v(z)=-\left(\frac{z+v+1}{z+v-k}\right)^3 T_{v+1}(z).
\]
Here $v-k$ is a unit, even when $v+1$ vanishes. Equivalently
\[
 T_v(z)=(-1)^v\left(\frac{(-1)^k k!\,z}
                {\prod_{j=0}^k(z+v-j)}\right)^3
 \quad(-k-1\le v\le K),
\]
cancelling a common $z$ when necessary. In particular
$T_{k-v}(-z)=T_v(z)$ since $k$ is odd.

For the inner interval $I$ put $G_I(y)$ as in the proof of
\eqref{eq:sw5}. The scaled inner factor is
$G_I(v+z)/p\bmod p$ through order five. Its coefficients of degree
at least two vanish modulo $p$ by the Newton bound. For the full
interval the factor is $-2-6(v+z)$, for $[0,k]$ it is
$-1/2-3(v+z)$, and for $[k+1,p-1]$ it is $-3/2-3(v+z)$.
These are the evaluations of $F_K,F_k$ and their derivatives in
the proof of Proposition~\ref{prop:swdigit}. To see the
normalization, $G_{[0,d]}(y)=V_1(y)^3F_d(py)$ for $d=k,K$,
with $V_1\equiv1\bmod p$ and $F_d(0)\equiv0\bmod p$.
The extra indices above $K$ have a numerator divisible by $p$
before cubing, and contribute zero modulo $p^2$.

At the partial endpoints $v=-k-1$ and $v=K$ the arguments differ
by $p$ and $T_{-k-1}=-T_K$. Their combined contribution is $T_K$.
For $-k\le v<0$ the reflection $v\mapsto k-v$ gives the same
degree-five coefficient as its partner, since
$2+6(k-v)-6z=-(2+6v+6z)$ in $\Fp[z]$.
This gives precisely the doubled terms in the proposition.
\end{proof}

The program \texttt{sw\_fast.cpp} implements the recurrence
coefficient by coefficient. For $11\le p\le30000$ it finds
$1632$ primes in the indicated class, and the only vanishing
coefficient $h_2/p^6\bmod p$ occurs at $p=17$.
The direct evaluations of Corollary~\ref{cor:swsharp} give
$\delta=1$ at $17$ and $\delta=0$ at $5$.
Thus the condition on $\delta$ in Theorem~\ref{th:sw20odd} holds
at every height for all $1633$ primes of this class up to $30000$.
The separate program \texttt{sw\_fast.py} also evaluates
$\Delta_{3,0}$ directly through $p=113$, using
$h_2/p^6\equiv-9\Delta_{3,0}/(p^8W((p+1)/3))\bmod p$
from \eqref{eq:sw7}.

\subsection{Finite ranges for the two digits}\label{sec:gpu20}
For $p\equiv5\bmod6$ and $k=(p-2)/3$ the first digit can be
computed in either direction. Start at $(A,B,S)=(1,1,0)$ and
for $j=0,\ldots,k-1$ replace the triple simultaneously by
\[
 (A(j+1)^3,\ B(2k-j)^3,\ (S+12(k-j)A)(2k-j)^3)
 \quad\text{in }\Fp.
\]
Before step $j$ we have $A/B=\binom{2k}j^{-3}$ and $S/B$ is
the corresponding weighted partial sum. Thus the final value
$27(S+A)/(2B)$ is $e_p\bmod p$ by
Section~\ref{sec:swisher}. Equivalently, start at $t_k=1$ and set
\[
 t_j=12(k-j)+((j+1)/(2k-j))^3 t_{j+1}.
\]
Then $27t_0/2$ is the same value. Both formulas compose on disjoint
consecutive intervals without division until the last step.

The two CUDA implementations use $512$ and $256$ intervals,
respectively. For $0\le x<2^{64}$ multiplication by
$\lfloor 2^{64}/p\rfloor$ and retention of the high word give
$\lfloor x/p\rfloor$ with an underestimate of at most one. One
conditional subtraction therefore suffices. At $p\le 3\cdot10^7$
the inputs to reduction are bounded by $60p^2$ and the preliminary
remainders are below $2p$. All $929118$ primes in the class up to
this bound give nonzero first digits. The digests of the ordered
residues agree. A host calculation using inverses checks the first
$9826$ primes and $48$ additional samples.

\begin{corollary}\label{cor:sw20gpu}
For the $39265$ primes $p\equiv5\bmod6$ up to $10^6$ the equality in
Corollary~\ref{cor:sw20even} and the classification in
Theorem~\ref{th:sw20odd} apply at all the heights and shifts specified
there.
\end{corollary}
\begin{proof}
Use the preceding computation and Proposition~\ref{prop:sw20fast}.
The program \texttt{odd.py} finds only $p=17$ with vanishing second
digit among the $39264$ primes in $[11,10^6]$ in this class.
Corollary~\ref{cor:swsharp} supplies $\delta=1$ there and $\delta=0$
at $5$. Hence $\delta<4r-1$ for every $r\ge1$.
\end{proof}

A separate computation checks Theorems~\ref{th:hesse20} and
\ref{th:Wweighted}. A host Horner evaluation and a device recurrence
give identical residue digests at the $1735$, $1746$ and $3510$
admissible primes, respectively, through $32749$. These tests do
not enter the proofs of the three sums.

\subsection{Finite tests at all shifts, including nonunit digits}\label{sec:s22all}

Here $p\equiv5\bmod6$ and $a=1/3$. We remove the unit hypothesis
from the problem of computing the translated valuations to arbitrary
precision. There is also an eventual description at every fixed
prime, even if the first coefficient of either primitive vanishes.
Neither assertion presupposes the nonvanishing in
Proposition~\ref{prop:sw20zeta}.

For even $b\ge2$ and for $b=2r+1\ge3$, respectively, put
\[
 F_b(m)=
 \begin{cases}
 \displaystyle\frac{C_{b,m}-p^2 C_{b-2,m}}
 {p^{3b-2}w(m)(2m+a)},& b\ \text{even},\\[5pt]
 \displaystyle\frac{\Delta_{2r+1,m}}{p^{6r+1}w(p^{2r-1}m)},
 & b=2r+1 .
 \end{cases}
\]
Division here takes place in $\Q$, including at shifts with
$p\mid 6m+1$. The odd valuation $v_p(F_b(m))$ is $\nu_r(m)$.

\begin{theorem}\label{th:s22all}
For any $b\ge2$, $N\ge1$, and $m\ge0$ one has
\[
 F_b(m)\equiv\sum_{j=0}^{J-1}\binom mj
   \sum_{i=0}^j(-1)^{j-i}\binom ji F_b(i)\pmod{p^N},
\qquad
 J=\begin{cases}
 \lceil(4N+8)/3\rceil,& b\ \text{even},\\
 N+3,& b\ \text{odd}.
 \end{cases}
\]
All values $F_b(m)$ are $p$-integral and nonzero. The first $J$
values therefore determine all valuations truncated at $N$, and
increasing $N$ terminates at every given integer shift. For even $b$
one also has
\[
 \min\{b-1,v_p(F_b(m))\}=\min\{b-1,v_p(F_b(0))\}
                        =\min\{b-1,v_p(e_p)\}.
\]
In particular the first unshifted valuation below the cap $b-1$
determines the exact normalized valuation at every shift and at every
larger even height.
\end{theorem}

\begin{proof}
For even $b$ use $P=p^{b-2}$ and
$f(z)=z^3 U_P(z)^3 E(Pz)$ from the proof of
Theorem~\ref{th:sw20period}. Then $F_b(m)$ is the difference quotient
of $f$ at $m,-a-m$. In particular it is an integral restricted series.
Since $E(z)-e_p\in pz\Zp\langle z\rangle$, replacing $E(Pz)$ by $e_p$
costs a multiple of $p^{b-1}$ even after taking the quotient.
The quotient for $z^3U_P(z)^3$ reduces to $m^2+am+a^2$, a unit by
Corollary~\ref{cor:sw20even}. This proves the capped identity.

For the degree bound, the proof of Lemma~\ref{lem:sw20primitive}
eliminates Newton terms of order $l$ in $\mathcal T/p$ of valuation
at least $l-v_p(l!)$. The primitive has degree at most $l-3$
and the passage from $\mathcal T/p$ to $E$ costs three further
digits. Hence
\[
 v_p([z^j]E)\ge \min_{l\ge j+3}(l-v_p(l!)-3)\ge (3j-2)/4.
\]
Here $v_p(l!)\le(l-1)/4$ for $l\ge1$. Similarly $U_P\in\mathcal R$
gives $v_p([z^j]U_P)\ge3j/4$. Consequently the coefficient of degree
$l\ge3$ in $f$ has valuation at least $(3l-11)/4$. Its difference
quotient is an integral multiple of a polynomial of degree at most
$l-1$ with integral coefficients, with the same valuation bound on
the multiplier. Thus $v_p([m^j]F_b)\ge(3j-8)/4$.

For odd $b$ take $P=p^{2r-1}$, $X=(P+1)/3$ and $B_r$ from the
proof of Theorem~\ref{th:sw20odd}. Use the two boundary terms
before extracting any possibly nonunit coefficient. They give
\begin{equation}\label{eq:s22bound}
\begin{aligned}
 F_b(m)&=m^3 E(Pm)
   -p^r(m+a)^2 T_r(m)\,\mathcal V_r(m+a),\\
 T_r(m)&=(-1)^X(Pm+X)^3 B_r(m)^3,\\
 \mathcal V_r(z)&=\sum_{i\ge1}(h_{2i}/p^6)P^{2i-2}z^{2i-2}.
\end{aligned}
\end{equation}
Here $T_r$ has constant nonzero reduction, and coefficients of
degree $j$ in $T_r,\mathcal V_r,E(Pm)$ are divisible by $p^j$.
For $T_r$ this follows from the product for $B_r$, for
$\mathcal V_r$ from \eqref{eq:sw4}, and for $E(Pm)$ from $p\mid P$.
Translation by $a$ preserves the bound. This gives
$v_p([m^j]F_b)\ge j-3$ and integrality in all degrees.
In either parity the reduction modulo $p^N$ is a polynomial of
degree below $J$. The finite difference formula in the statement
follows by binomial inversion on integer arguments. In particular
no inversion of $j!$ modulo $p^N$ is required.

Nonvanishing at odd heights follows from the real inequality at the
end of the proof of Theorem~\ref{th:sw20odd}, which uses no digit
hypothesis. At even heights put $n=p^2$, $L=mp^{b-2}$ and
$T=(p^{b-2}-1)/3$. The shorter interval has $T+1$ terms and the
longer one has $nT+t+1$ terms, where $t=(n-1)/3$. Both $T,t$ are
even. Using the positive decreasing differences $b_i=f_i-f_{i+1}$
of that proof, the shorter absolute sum is
$\sum_{j<T/2} b_{L+2j}+f_{L+T}$. In the longer sum the first $nT$
terms group into $T/2$ batches of $n$ pairs. Batch $j$ contributes
at most $n b_{L+2j}$. The remaining alternating tail has magnitude
at most $f_{n(L+T)}\le f_{L+T}<n f_{L+T}$. This proves strict
inequality also for $T=0$.
\end{proof}

\subsection{Odd heights at a fixed prime without a digit hypothesis}

The following description uses the first nonzero coefficients of
the primitives. It need not give an effective starting height from
the first digits alone. Write $v=v_p$ and $v(0)=+\infty$.

\begin{proposition}\label{prop:s22large}
For every fixed prime $p\equiv5\bmod6$ the following indices exist:
\[
 \ell=\min\{i:[z^i]E\ne0\},\quad
 j=\min\{i\ge1:h_{2i}\ne0\}.
\]
Put $q_1=3+\ell$, $q_2=2j$, and
\[
 A_r=v([z^\ell]E)+(2r-1)\ell,\qquad
 B'_r=r+v(h_{2j})-6+(2r-1)(2j-2).
\]
For all sufficiently large $r$, the normalized odd valuation at
every $m\ge0$ is the smaller of
\[
 A_r+q_1v(m),\qquad B'_r+q_2v(m+a)
\]
when these differ. If they coincide, a test on units described
below gives the exact excess over the common value. The number of
residue classes of units on which the excess is positive is either
zero or $\gcd(q,p-1)$, for $q=q_1$ if $A_r<B'_r$ and $q=q_2$
otherwise.
\end{proposition}

\begin{proof}
The nonzero value of $F_2(0)$ just proved rules out $E=0$ by
the even difference quotient. By \eqref{eq:s22bound} and
$F_3(0)\ne0$, some $h_{2j}$ is nonzero. Extracting these first
terms in \eqref{eq:s22bound} gives
\[
 F_{2r+1}(m)=p^{A_r}m^{q_1}U_r(m)-p^{B'_r}(m+a)^{q_2}V'_r(m),
\]
where $U_r,V'_r$ are integral restricted series with constant
nonzero reductions. Indeed it suffices that $2r-1>v([z^\ell]E)$
and $2(2r-1)>v(h_{2j})-6$, since the later coefficients before
rescaling are integral in $E$ and $\mathcal V_r$.
The two affine slopes in $r$ are $2\ell$ and $4j-3$. Thus
$A_r\ne B'_r$ eventually, and their difference grows in absolute
value. The assertion for unequal valuations is immediate.

At equality take $y=m$ if $A_r<B'_r$ and $y=m+a$ otherwise.
Only one of $m,m+a$ can be a nonunit, since $a$ is a unit.
Thus $y=p^du$ with $u$ a unit and $d=|A_r-B'_r|/q$ a positive
integer. Heights with nonintegral $d$ admit no ties. For large $r$
we also have $d>w=v(q)$. Substitute $y=p^du$ in the displayed
factorization, divide out the common power of $p$ and the unit
multiplying $u^q$, and adjust the overall sign if necessary.
The desired excess is
\[
                 v(u^q-C(u)),\qquad
 C(u)=c+p^d R(u),\quad c=C(0)\in\Zp^\times,\quad
 R\in\Zp\langle u\rangle .
\]
Indeed the factors evaluated at $y=0$ are units after removing
$y^q$, and substitution makes every nonconstant coefficient a
multiple of $p^d$. Reduction gives the stated residue count by
cyclicity of $\Fp^\times$.

For a root residue choose a unit lift $u_0$. Let
$G(u)=u^q-C(u)$. For $u\equiv u_0\bmod p$,
$v(G(u)-G(u_0))=w+v(u-u_0)$ if $u\ne u_0$. In fact a power
prime to $p$ preserves the valuation of the difference on such
units, and each $p$th power increases it by one by binomial expansion.
The correction from $C$ has valuation at least $d+v(u-u_0)$.
If $v(G(u_0))\le w$ the excess is constant on this class. Otherwise
there is a unique zero $\xi$ in the class and the excess is
$w+v(u-\xi)$. To see existence, the map
$z\mapsto G(u_0+pz)/p^{w+1}$ is an isometry of $\Zp$ into itself,
hence a bijection on every finite residue ring and therefore onto.
The zero cannot correspond to an integer $m\ge0$ by
Theorem~\ref{th:s22all}. This finishes the classification.
\end{proof}

When $e_p$ and $h_2/p^6$ are both units the two slopes give
$A_r=0$, $B'_r=r$. Theorem~\ref{th:sw20odd} retains its sharper
starting height in this case. The finite test and the asymptotic
description leave open whether $e_p$ is always a unit.

\subsection{The common coefficient as a harmonic limit}
\label{sec:s23harmonic}

The coefficient in \eqref{eq:sw13} can be calculated without the
binomial cubes in \eqref{eq:sw14}. We determine the whole $p$-adic
number, including its higher digits. For $n\ge0$ write
\[
 S^\times(n)=\sum_{\substack{1\le i\le n\\p\nmid i}}\frac1{i^2},
 \qquad
 T^\times(n)=\sum_{\substack{1\le i\le n\\p\nmid i}}\frac{(-1)^i}{i^2}.
\]

\begin{theorem}\label{th:s23harmonic}
For $p\equiv5\pmod6$ prime, $d\ge1$ odd and $k_d=(p^d-2)/3$,
\begin{equation}\label{eq:s23harmonic}
 e_p\equiv 6(1-p^2)T^\times(k_d)
     \equiv 9(1-p^2)S^\times(k_d)\pmod{p^d}.
\end{equation}
In particular, for $k=k_1$ and the sequence of
Proposition~\ref{prop:dbend},
\begin{equation}\label{eq:s23digit}
 e_p\equiv 9H_k^{(2)}\equiv-\frac92 B_{p-2}(1/3)
     \equiv-27U_{p-3}\pmod p,
 \qquad
 Z_k\equiv-\frac{9}{2C_k^3}\pmod p.
\end{equation}
\end{theorem}

\begin{proof}
We first give a rational identity. Put
\[
 R_N(c)=\sum_{i=0}^N(-1)^i(2i+c)\big((c)_i/i!\big)^3,
 \qquad z=c+N.
\]
Then
\begin{equation}\label{eq:s23exact}
 (-1)^N R_N(c)=z+z^3\sum_{n=1}^N(-1)^n
   \frac{2n-z}{n^3}\prod_{1\le j<n}(1-z/j)^3.
\end{equation}
Indeed let $u_i=(-1)^i((c)_i/i!)^3$. The sum of the two
summands at $i$ for $R_N(c)$ and $R_N(c+1)$ equals the forward
difference of $-i^3(i+2c)u_i/c^3$, since
\[
 c^3(2i+c)+(2i+c+1)(i+c)^3
   =(i+c)^3(i+1+2c)+i^3(i+2c).
\]
Summation and deletion of the last term of $R_N(c+1)$ give
\[
 R_N(c)+R_{N-1}(c+1)=
 (-1)^N(c-N)z^3\big((c)_N/(cN!)\big)^3 .
\]
After cancelling $c$ this yields \eqref{eq:s23exact} by induction,
starting from $R_0(z)=z$. All identities extend across removable
singularities as polynomial identities.

Take $b=d+1$, $a=1/3$, $N_c=(p^c-1)/3$ for even $c$,
$N=N_b$, $N'=N_{b-2}$, $z=ap^b$ and $z'=z/p^2$.
Set
\[
 D_j(z)=\prod_{u=1}^j(1-z/u)^3,\qquad
 f_z(n)=(-1)^n\frac{2n-z}{n^3}D_{n-1}(z).
\]
For $0\le j\le N$, $D_j(z)$ is a unit. Both $N,N'$ are even,
so \eqref{eq:s23exact} gives
\begin{equation}\label{eq:s23two}
 \frac{C_{b,0}-p^2 C_{b-2,0}}{a^2p^{3b-2}}
   =p^2\left(\sum_{n=1}^{N}f_z(n)
            -p^{-4}\sum_{i=1}^{N'}f_{z'}(i)\right).
\end{equation}

We justify the cancellation of the terms at multiples of $p^2$.
Their indices are precisely $n=p^2i$, $1\le i\le N'$.
Write $q=v_p(n)$, so $2\le q\le b-1$.
For $p^s\mid M$, $s\ge1$, the sum of $j^{-2}$ over $1\le j<M$,
$p\nmid j$, is divisible by $p^s$. Indeed multiplication by $2$
permutes the unit residues modulo $p^s$ and $3$ is a unit.
Pairing $j$ and $M-j$ then shows the corresponding sum of $j^{-1}$
is divisible by $p^{2s}$, by expanding
$1/j+1/(M-j)\equiv-M/j^2\bmod p^{2s}$.
Applying these two facts to $M=n$ and $M=n/p$ proves
\[
 v_p\!\left(\sum_{\substack{j<n\\p^2\nmid j}}j^{-1}\right)
 \ge 2q-3,\qquad
 v_p\!\left(\sum_{\substack{j<n\\p^2\nmid j}}j^{-2}\right)
 \ge q-3,
\]
where positive indices are understood. Consequently
\[
 \prod_{\substack{1\le j<n\\p^2\nmid j}}(1-z/j)^3
      \equiv1\pmod {p^{b+2q-3}}.
\]
For the linear term use the first sum. The quadratic term is
$z^2$ times half the difference of nine times the square of the
first sum and three times the second sum. Its valuation is at
least $2b+q-3$. All terms of degree at least three have valuation
at least $3(b-1)$. The product over multiples of $p^2$ is
$D_{i-1}(z')$. As $v_p((2n-z)/n^3)=-2q$, the difference
$p^2(f_z(n)-p^{-4}f_{z'}(i))$ vanishes modulo $p^{b-1}$.

For the remaining terms let $u=0,1$ and write $n=p^u i$,
$p\nmid i$. The part of the numerator containing $-z$ in
$p^2 f_z(n)$ has valuation $b+2-3u\ge b-1$. We claim that
\[
 \sum_{\substack{i\le N/p^u\\p\nmid i}}
 \frac{(-1)^i}{i^2}D_{p^u i-1}(z)
 \equiv D_N(z) T^\times(\lfloor N/p^u\rfloor)
       \pmod{p^{b-u}}.
\]
Indeed for $p^s\mid M$, $T^\times(M)\equiv0\bmod p^s$ because
on each block of length $p^s$ the positions $j,p^s-j$ have
opposite signs and equal inverse squares modulo $p^s$.
On subtracting the left side from the right, the increment
$D_j(z)-D_{j-1}(z)$ multiplies $T^\times(\lfloor j/p^u\rfloor)$.
The first factor has valuation at least $b-v_p(j)$ and the second
at least $\max(0,v_p(j)-u)$. This proves the claim, including
the endpoint increment. Thus the right side of \eqref{eq:s23two}
reduces modulo $p^d$ to
\[
  2D_N(z)\big(p^2T^\times(N)+T^\times(k_d)\big).
\]
Writing $P=p^d$ gives $N=k_1P+P-1-k_d$.
As $k_1$ is odd, reflection on the last block gives
$T^\times(N)\equiv-T^\times(k_d)\bmod P$.

It is important to retain the factor $D_N(z)$. By the boundary
formula in the proof of Theorem~\ref{th:sw20period}, the left side
of \eqref{eq:s23two} is
\[
 a U_{p^{b-2}}(-a)^3 E(-ap^{b-2})
       \equiv a A(N')^3 e_p\pmod{p^d}.
\]
Here $U_{p^{b-2}}(-a)=A(N')$ by reflection, and we used
$E(x)-E(0)\in px\Zp\langle x\rangle$.
Also $D_N(z)=A(N)^3$, and
$A(N)/A(N')=B_t(N')$ in Lemma~\ref{lem:sw20primitive}
with $t=(p^2-1)/3$. Its reflection is $B_0(-a-N')$,
which is $1$ modulo $p^{b-1}$ because
$B_0(x)-1\in px\Zp\langle x\rangle$.
Cancelling the common unit proves the first congruence
in \eqref{eq:s23harmonic}.

Finally $S^\times((P-1)/2)\equiv0\bmod P$ by reflection.
Write $l=(k_d-1)/2$. Reflecting the odd indices about $P$ gives
\[
 -S^\times(k_d)\equiv S^\times(2k_d+1)
 \equiv\tfrac14\big(S^\times(k_d)-S^\times(l)\big)\pmod P .
\]
Thus $T^\times(k_d)=S^\times(l)/2-S^\times(k_d)$ reduces
to $3S^\times(k_d)/2$. This finishes \eqref{eq:s23harmonic}.
The Bernoulli conversion in Proposition~\ref{prop:dbend} with
$\eta=-1$ and then Proposition~\ref{prop:sw20zeta} give
\eqref{eq:s23digit}.
\end{proof}

\begin{corollary}\label{cor:s23L}
Let $\chi=\chi_{-3}$ be the quadratic character of conductor three
and $\omega$ the Teichm\"uller character at $p$. Then
\[
 e_p=-\frac{81}{2}(1-p^2)L_p(2,\chi\omega^{-1}).
\]
In particular the question whether the common digit is a unit
is exactly the corresponding unit question for this value.
\end{corollary}

\begin{proof}
We use the Kubota--Leopoldt interpolation formula in
\cite[Theorem~5.11]{Washington23}. The character
$\chi\omega^{-1}$ is even and primitive of conductor $3p$, since
both factors are odd and primitive of coprime conductors.
Set $n=(p-1)p^{s-1}-1$ for $s\ge1$. Then $n$ is odd and
$n-1\ge s$. For each positive integer $i$, $i^{n-1}$ reduces
modulo $p^s$ to $i^{-2}$ on units and to zero otherwise. For fixed
$s$, let $d$ tend to infinity through odd integers. The power sum
formula and $k_d+1\to1/3$ in $\Zp$ give
\[
 \lim_{d\to\infty,\ d\ {\rm odd}} S^\times(k_d)
   \equiv B_n(1/3)/n\pmod{p^s}.
\]
The limit exists by \eqref{eq:s23harmonic}. The right side is
integral by this same power sum argument. Now
$B_{n,\chi}=2\cdot3^{n-1}B_n(1/3)$ by reflection.
The character $\chi\omega^{-1-n}$ agrees with $\chi$ off $p$
with its Euler factor at $p$ removed. Interpolation therefore gives
\[
 L_p(1-n,\chi\omega^{-1})=
   -(1-\chi(p)p^{n-1})B_{n,\chi}/n.
\]
As $s\to\infty$, $1-n\to2$ in $\Zp$, $3^{n-1}\to 1/9$ and
$p^{n-1}\to0$. The character is nontrivial, so continuity and
\eqref{eq:s23harmonic} give the asserted formula.
\end{proof}

For example, \eqref{eq:s23digit} also says that $e_p$ is a unit
precisely when the coefficient of $p^3$ after the leading term
in Theorem~\ref{th:Wweighted} is nonzero modulo $p$.
Neither the interpolation formula nor the finite checks prove
that these coefficients are always nonzero.

\subsection{One finite valuation formula at every height}
\label{sec:s23law}

The interpolation in Theorem~\ref{th:s22all} uses a number of
values growing with the precision. The next result gives a different
description. For each fixed prime a bounded number of distances
suffices, independently of both the height and the requested precision.
The centres and the coefficients depend on the height. The bound
does not require that either leading digit be nonzero.

\begin{theorem}\label{th:s23law}
Let $p\equiv5\pmod6$ be prime. There is an effectively computable
integer $D(p)$ with the following property. For every $b\ge2$ there
are an integer $\lambda_b\ge0$ and a monic polynomial
$Q_b\in\Zp[x]$ of degree $d_b\le D(p)$ such that
\begin{equation}\label{eq:s23law}
 v_p(F_b(m))=\lambda_b+v_p(Q_b(m))
 =\lambda_b+\sum_{i=1}^{d_b}\min\{v_p(m-c_i),\beta_i\}
 \qquad(m\ge0).
\end{equation}
Here $c_i\in\Zp$, $\beta_i\in\Q_{\ge0}\cup\{+\infty\}$,
and $F_b$ has the normalization of Section~\ref{sec:s22all}.
Each polynomial is independent of precision. Its degree and
$\lambda_b$ are computable exactly, and its coefficients to any
prescribed precision, by the finite construction below.
For $t_b=v_p(F_b(0))$ one may always use the local bounds
\[
 \lambda_b\le t_b,\qquad
 d_b\le
 \begin{cases}
 \lfloor(4t_b+8)/3\rfloor& b\text{ even},\\
 t_b+3& b\text{ odd}.
 \end{cases}
\]
If $p\nmid U_{p-3}$ then $\lambda_b=0$ for all $b$.
One can take $Q_b=1$ at even heights and a monic cubic
$Q_b\equiv x^3\bmod p$ at odd heights, with no restriction on
$v_p(h_2)$. In this case $D(p)=3$ suffices.
\end{theorem}

\begin{proof}
Write $v=v_p$, and for a nonzero integral restricted series $f$
write $\lambda(f)=\min_i v([x^i]f)$ and
$d(f)=\deg(p^{-\lambda(f)} f\bmod p)$. These quantities are
additive on products by reduction in $\Fp[x]$.

\emph{Preparation and computation at a single height.}
By Theorem~\ref{th:s22all}, $F_b$ is a nonzero restricted series
and $t_b$ is finite. The bounds there on its coefficients give
the two local bounds for $\lambda_b=\lambda(F_b)$ and $d_b=d(F_b)$.
To recover its coefficients modulo $p^N$, use the indicated
interpolation, performing the polynomial arithmetic in $\Q$
before reduction. Indeed for $F_b(x)=\sum_l f_l x^l$ one has
\[
 \frac{\Delta^jF_b(0)}{j!}
   =\sum_{l\ge j}\left\{\begin{matrix}l\\j\end{matrix}\right\} f_l,
\]
where the braces denote Stirling numbers of the second kind.
This follows by expanding each monomial in falling factorials.
All the multipliers are integers. The omitted terms have all
coefficients in $p^N\Zp$ by the very same bounds. In particular
$N=t_b+1$ determines $\lambda_b,d_b$ even if every integer value
has valuation greater than the minimum coefficient valuation.

For completeness we give the preparation argument. Reduce
$f=p^{-\lambda_b} F_b$ modulo $p$ and write the result as a
nonzero scalar times a monic polynomial of degree $d_b$. Lift
the factors to $V,Q$ with $V$ a unit series and $Q$ monic of this
degree. Given $f\equiv VQ\bmod p^n$, divide
$(f-VQ)/p^n\bmod p$ by $\overline Q$ in $\Fp[x]$.
The quotient and the remainder divided by $\overline V$ give,
respectively, the corrections to $V$ and $Q$ at order $p^n$.
The remainder has degree less than $d_b$, and $\overline V$
is a scalar. The limits give $f=VQ_b$ in $\Zp\langle x\rangle$,
with $V$ a unit at every integral argument. This proves the first
equality in \eqref{eq:s23law} and gives the coefficient algorithm.

Factor $Q_b$ over an algebraic closure of $\Q_p$, repeating the
roots with their multiplicities. Each root $\alpha_i$ is integral.
By compactness choose $c_i\in\Zp$ maximizing $v(\alpha_i-c_i)$
and call the maximum $\beta_i$. For $m\in\Zp$,
$v(m-\alpha_i)=\min(v(m-c_i),\beta_i)$ by the ultrametric
inequality and maximality, also when the two arguments of the
minimum are equal. This gives the second equality. The formula
has no infinite value on the stated integers by
Theorem~\ref{th:s22all}. Computation through $Q_b$ does not
require factoring it or deciding whether a cap is infinite.

If $e_p$ is a unit, the even reduction is
$e_p(x^2+ax+a^2)$ with no root in $\Fp$. We may discard this
factor entirely when taking valuations. The odd reduction is
$e_p x^3$ by \eqref{eq:s22bound}, irrespective of $h_2$.
This proves the last assertion of Theorem~\ref{intro:shift23} using \eqref{eq:s23digit}.

\emph{Reduction to two products.}
We now establish the uniform bound, including at primes where
the preceding unit argument might fail. Set $k=b-2$, $P=p^k$,
$x=m$, $y=-a-x$ and write
\[
 I_s=\{i\ge1:3i<p^s,\ p\nmid i\},\qquad
 J_s=\{i:1\le i<p^s,\ p\nmid i,\ i\equiv(-1)^{s+1}\bmod3\}.
\]
For each $k\ge0$ define two products
\[
 R_{k,0}=\prod_{s=1}^k
  \frac{\prod_{i\in I_s}(1+p^s y/i)}
       {\prod_{i\in I_s}(1+p^s x/i)},\qquad
 R_{k,1}=\prod_{s=1}^k
  \frac{\prod_{i\in J_s}(1+3p^s x/i)}
       {\prod_{i\in I_s}(1+p^s x/i)}.
\]
All are units in $\Zp\langle x\rangle$ reducing to one.
Write $\varepsilon=b\bmod2$. Put
\[
 \mathcal A_k(x)=x^3 E(Px),\qquad
 \mathcal B_k(x)=
 \begin{cases}
 y^3 E(Py), &\varepsilon=0,\\
 (-1)^X p^r(XB_r(0))^3 y^2
  \displaystyle\sum_{i\ge1}\frac{h_{2i}}{p^6}P^{2i-2}y^{2i-2},
   &\varepsilon=1,
 \end{cases}
\]
where on the odd line $b=2r+1$, $X=(P+1)/3$ and $B_r(0)$
denotes the value of the product in the proof of
Theorem~\ref{th:sw20odd}. To avoid any ambiguity in this formula,
$XB_r(0)=Xp^{1-r}A(X)$ is a unit.
We have
\begin{equation}\label{eq:s23reduction}
 \mathcal A_k(x)-R_{k,\varepsilon}(x)^3\mathcal B_k(x)=
 \begin{cases}
 (x-y)F_b(x)/U_P(x)^3,&\varepsilon=0,\\
 F_b(x),&\varepsilon=1 .
 \end{cases}
\end{equation}
For even $b$ this is the boundary identity with
$R_{k,0}=U_P(y)/U_P(x)$. Indeed by reflection and $T=(P-1)/3$
even, this ratio is
\[
 \frac{A(Px+T)}{A(Px)}
   =\prod_{j=1}^T\frac{j+Py}{j+Px}.
\]
Sorting $j=p^{k-s}i$ gives precisely $I_s$.
For odd $b$, in \eqref{eq:s22bound} cancel the last denominator in
$(Px+X)B_r(x)/(XB_r(0))$. What remains is
\[
 \frac{\prod_{j=0}^{X-1}(1+3Px/(3j+1))}
      {\prod_{j=1}^{X-1}(1+Px/j)}.
\]
In the numerator, writing $3j+1=p^{k-s}i$ gives $J_s$ since
$k$ is odd. Sorting the denominator gives $I_s$. Thus this ratio
is $R_{k,1}$, proving \eqref{eq:s23reduction}.

\emph{A uniform bound against cancellation.}
Let
\[
 C=\lfloor(4t_2+2)/3\rfloor,\qquad
 D=\max\{3+C,1+t_3\}.
\]
On the even line of \eqref{eq:s23reduction} truncate the series
$\mathcal A_k,\mathcal B_k$ in $x,y$, respectively, at degree $D$.
Use the same truncation on the odd line. More precisely, let
$\mu$ be the smaller of the two minimum coefficient valuations
before truncation, in the variables just indicated. The change of
variable $x\mapsto y$ preserves this minimum because the substitution
and its inverse are integral. For $k\ge1$, after division by $p^\mu$,
the discarded terms are all in $p^k\Zp\langle x\rangle$.
Here are the bounds proving this claim. Since $F_2(0)=a^2 E(-a)$
and $v([x^i]E)\ge(3i-2)/4$, some coefficient with $i\le C$
has valuation at most $t_2$ and every coefficient beyond $C$
has larger valuation. The extra factor $P^i$ gives the required
gap of at least $k$. On the odd line \eqref{eq:s22bound} at
$r=1$, $m=0$, implies that for some $i$,
\[
 v(h_{2i}/p^6)+2i-2\le t_3-1.
\]
Thus the minimum valuation of the series following $y^2$
in $\mathcal B_k$ is at most $k(t_3-1)$, whereas the terms with
$2i>1+t_3$ have valuation at least $kt_3$.
The common prefactor does not affect the gap.

For each $\varepsilon$ let $R_{\infty,\varepsilon}$ be the
limit of the products above. The numerator and denominator
separately converge on every bounded disk over $\Q_p$, since the
factors at level $s$ differ from one by at most a constant for
that disk times $p^{-s}$. The denominator has infinitely many
distinct zeros $-i/p^s$ for $i\in I_s$. No numerator vanishes
there. Indeed coincidence on the even line would require
$i+j=p^s/3$ at the same level. On the odd line it would require
$j=3i$ with $j\in J_s$. Different levels have different
valuations. Each remaining infinite product at such a point is
nonzero because the tail tends multiplicatively to one.
Consequently for either parity
\[
  A-R_{\infty,\varepsilon}^3 B=0
  \quad\Longrightarrow\quad A=B=0
  \qquad(A,B\in\Q_p[x]).
\]
To see this directly, clear the denominator to obtain an equality
of entire series and evaluate at all its zeros. The polynomial
$B$ must vanish identically.

Choose $L\ge1$ such that for both parities there is no pair
$A,B\in\Zp[x]$ of degrees at most $D$, at least one having a
unit coefficient, with
$A-R_{\infty,\varepsilon}^3B\equiv0\bmod p^L$ coefficientwise.
One can restrict $A$ to multiples of $x^3$ and $B$ to multiples
of $y^2$. Such an $L$ exists by compactness of the set of these
coefficient vectors and the injectivity just proved. It is
computable by testing successive $L$ over $\Z/p^L\Z$. Levels
$s\ge L$ can be omitted, and coefficients of degree $i$ in each
product or its cube have valuation at least $i$ by geometric
expansion. Hence the test requires only finite polynomial
arithmetic and a finite system of linear congruences.

For $k\ge L$ we may replace $R_{k,\varepsilon}$ by its limit
modulo $p^L$. After dividing \eqref{eq:s23reduction} by $p^\mu$,
the truncated pair has at least one unit coefficient. The resulting
series is thus nonzero modulo $p^L$ and has degree at most
$D+L-1$ modulo $p^L$. Its first nonzero coefficient layer has
degree at most this bound. The even multiplier $(x-y)/U_P(x)^3$
has minimum valuation zero and reduction of degree one, so the
bound applies to $d_b$ in both parities. For $0\le k<L$ use
the local bounds computed from $F_{k+2}(0)$. Taking their maximum
with $D+L-1$ produces the claimed effective $D(p)$.
\end{proof}

Formula~\eqref{eq:s23law} classifies valuations at all shifts,
including degeneracies where a two-term minimum need not suffice.
The special assertion that the even normalized valuation always
vanishes still requires the unit property in
\eqref{eq:s23digit}. Likewise a single simple exceptional class
in the cubic case requires additional information on the polynomial.
The effective degree bound is an existence and termination bound.
Computing it at a hypothetical nonunit prime may be expensive.

This completes the proof of Theorem~\ref{intro:shift23}.

\subsection{A sufficient class number condition for the unit property}
\label{sec:s23class}

For $p\equiv5\bmod6$ prime put $\psi=\chi_{-3}\omega^{-2}$
and let $K$ be the fixed field of its kernel in $\Q(\zeta_{3p})$,
where $\zeta_{3p}$ is a primitive root of unity of order $3p$.
The field is imaginary since $\psi$ is odd. Write
$h^-(K)=h(K)/h(K^+)$, where $K^+$ is its maximal real subfield.

\begin{proposition}\label{prop:s23class}
One has $e_p\equiv(81/2)B_{1,\psi}\bmod p$. In particular,
$p\nmid h^-(K)$ implies the unit property and all the conclusions
of the unit case of Theorem~\ref{th:s23law}.
\end{proposition}

\begin{proof}
The character $\psi$ has conductor $3p$. Group the terms of
$3p B_{1,\psi}=\sum_{j=1}^{3p} j\psi(j)$ as $j=i+up$
for $1\le i<p$, $0\le u\le2$, ignoring the zero terms at
multiples of $p$. The coefficient of $i$ in each group vanishes.
As $p\equiv-1\bmod3$ the coefficient of $p$, after removing
$\omega(i)^{-2}$, equals
$\chi_{-3}(i-1)+2\chi_{-3}(i-2)=1-3\mathbf1_{i\equiv1\bmod3}$.
Thus
\[
 B_{1,\psi}\equiv
 -\sum_{\substack{1\le i<p\\ i\equiv1\bmod3}}i^{-2}
 \equiv\frac29H_{(p-2)/3}^{(2)}\pmod p .
\]
Indeed the complete sum is zero and the other two classes have
equal sums by reflection. Apply \eqref{eq:s23digit}.

The relative class number formula
\cite[Theorems~4.12 and 4.17]{Washington23} gives
\[
 h^-(K)=Q_Kw_K\prod_{\theta\ \mathrm{odd}}
                 \left(-\tfrac12 B_{1,\theta}\right),
\]
where the characters are the odd powers of $\psi$, taken with
their primitive conductors, $Q_K\in\{1,2\}$ and $w_K$ counts
roots of unity. Every odd power still contains the factor
$\chi_{-3}$. If its conductor is $3p$, the same grouping proves
$p$-integrality without any assumption on the remaining
Teichm\"uller factor. For conductor three this is immediate.
All the factors are therefore integral at $p$. Divisibility of
$B_{1,\psi}$ forces that of $h^-(K)$. The converse has not been
used, since another odd character can contribute to the product.
\end{proof}

\subsection{The harmonic formula for every rational period}
\label{sec:s23period}

Return to the general rational $a$, period $h$, exponent $\rho$
and difference $D_{b,m}$ of Theorem~\ref{th:sw20period}.
In this subsection assume $p\ge5$. Define $E_{a,h}=p^{-\rho}J$
with $J$ from Lemma~\ref{lem:sw20primitive}. In particular
$E_{1/3,2}(0)=e_p$ for $p\equiv5\bmod6$. Use $T^\times$
from Section~\ref{sec:s23harmonic}.

\begin{theorem}\label{th:s23period}
For every admissible $b\ge h$, put $N=a(p^b-1)$.
Then
\begin{equation}\label{eq:s23period}
 E_{a,h}(0)\equiv
 \frac{2(-1)^N}{a}\sum_{u=0}^{h-1} p^{3h-\rho-2u}
  T^\times\!\left(\left\lfloor\frac{N}{p^u}\right\rfloor\right)
    \pmod{p^{b-h+1}}.
\end{equation}
In particular $v_p(E_{a,h}(0))\ge h+2-\rho$ and at every shift
$m\ge0$ one has
\[
 v_p(D_{b,m})\ge
 3(b-h)+\rho+3v_p(A_a(m))+v_p(2m+a)
       +\min\{h+2-\rho,b-h+1\}.
\]
Thus every period $h\ge3$ gains at least one digit.
\end{theorem}

\begin{proof}
Set $P=p^{b-h}$, $N'=a(P-1)$, $z=ap^b$ and $z'=aP$.
Here $N=p^hN'+t$ with $0\le t<p^h$ and
$(-1)^N=\epsilon(-1)^{N'}$. Apply \eqref{eq:s23exact} with
$c=a$ at the two cutoffs. With $f_z$ defined as in the proof
of Theorem~\ref{th:s23harmonic}, this gives
\[
 \frac{D_{b,0}}{a^2p^{3(b-h)+\rho}}
   =(-1)^Np^{3h-\rho}
       \left(\sum_{n=1}^N f_z(n)-p^{-2h}
                    \sum_{i=1}^{N'} f_{z'}(i)\right).
\]
For $n=p^h i\le N$ put $q=v_p(n)$. Among $1\le j<n$ with
$p^h\nmid j$, the sums of inverse first and second powers have
valuations at least $2q-3(h-1)$ and $q-3(h-1)$, respectively.
Indeed the group with $v_p(j)=u<h$ has bounds
$2(q-u)-u$ and $q-u-2u$ by the complete unit sums used above.
The linear and quadratic terms of
$\prod_{1\le j<n,\ p^h\nmid j}(1-z/j)^3-1$
therefore have valuation at least $b+2q-3(h-1)$, since
$2b+q\ge b+2q$ and $2b+4q-6(h-1)\ge b+2q-3(h-1)$.
Higher terms have valuation at least $3(b-h+1)$.
After multiplication by $p^{3h-\rho}(2n-z)/n^3$ this error
has valuation at least $b+3-\rho$. This cancels all multiples
of $p^h$ to the required precision.

For $v_p(n)=u<h$ the omitted part from $-z$ has valuation at
least $3h-\rho+b-3u\ge b+3-\rho$. The summation by parts in the
preceding proof works for every $0\le u<h$. It gives an error
of valuation at least $b-u$ before multiplication by
$p^{3h-\rho-2u}$, hence at least $b+3-\rho$ afterwards.
The remaining sum is the right side of \eqref{eq:s23period}
times $aD_N(z)$, with $D_N(z)=(-1)^N A_a(N)^3$.
Here $b+3-\rho\ge b-h+1$.

The left side is $aU_P(-a)^3 E_{a,h}(-aP)$ by the period
boundary formula. Reflection gives $U_P(-a)=(-1)^{N'}A_a(N')$
and $A_a(N)/A_a(N')=B_t(N')=\epsilon B_0(-a-N')$.
Since $B_0(x)-1\in px\Zp\langle x\rangle$ and $-a-N'=-aP$,
the ratio $D_N(z)/U_P(-a)^3$ is one modulo $p^{b-h+1}$.
All these factors are units. Finally,
$E_{a,h}(x)-E_{a,h}(0)\in px\Zp\langle x\rangle$. This proves
\eqref{eq:s23period}. Taking $b$ through multiples of $h$
proves the valuation bound on $E_{a,h}(0)$ from the smallest
exponent $3h-\rho-2(h-1)=h+2-\rho$. All coefficients of
$E_{a,h}(Px)$ are then divisible by
$p^{\min\{h+2-\rho,b-h+1\}}$. This divisibility persists on taking
the difference quotient in Theorem~\ref{th:sw20period}, proving
the assertion at every shift.
\end{proof}

\subsection{The common value for the quarter period and A26}
\label{sec:s23bridge}

Use the primitive character $\chi_{-8}$ of conductor eight, with
values $1,1,-1,-1$ on $1,3,5,7$ respectively. For $p>3$ put
\[
 \Lambda_p=L_p(2,\chi_{-8}\omega^{-1}),\qquad
 k=\lfloor p/4\rfloor,\quad \sigma=(-1)^k,\qquad
 h=\operatorname{ord}_4(p).
\]
We use the same interpolation convention as in
Corollary~\ref{cor:s23L}.

\begin{corollary}\label{cor:s23bridge}
For every prime $p>3$ one has
\[
 E_{1/4,h}(0)=64\Lambda_p
  \begin{cases}
    1,&p\equiv1\pmod4,\\
    \sigma+p^2,&p\equiv3\pmod4,
  \end{cases}
 \qquad
 16\Lambda_p\equiv\mathcal E_{p-3}(1/4)\pmod p.
\]
In particular, for $W$ at the seventh base in
Theorem~\ref{th:a26prime23},
\[
 W(p)\equiv15\chi_{-8}(p)p+15p^3\Lambda_p\pmod{p^4}.
\]
Thus $W(p)\equiv15\chi_{-8}(p)p\bmod p^4$ if and only if
the quarter period has a nonunit coefficient, for $p>5$.
\end{corollary}

\begin{proof}
For odd $d\ge1$ write $P=p^d$, $m_d=\lfloor P/4\rfloor$.
Since $p^d\equiv p\bmod8$, $(-1)^{m_d}=\sigma$.
Apply Theorem~\ref{th:s23period} with $b=d$ if $h=1$ and
$b=d+1$ if $h=2$. In the latter case
$N=kP+P-1-m_d$ is even, so complete blocks and reflection as
in Theorem~\ref{th:s23harmonic} give
$T^\times(N)\equiv\sigma T^\times(m_d)\bmod P$.
We obtain, modulo $P$,
\[
 E_{1/4,h}(0)\equiv
  8T^\times(m_d)
  \begin{cases}
    \sigma,&h=1,\\
    1+\sigma p^2,&h=2.
  \end{cases}
\]
This also proves existence of the limit of $T^\times(m_d)$.

Fix $s\ge1$, $n=(p-1)p^{s-1}-1$. Replace the unit inverse
squares by powers $i^{n-1}$, including the vanishing nonunit
terms modulo $p^s$. The Euler polynomial difference identity
gives twice the resulting alternating sum as
$\sigma\mathcal E_{n-1}(m_d+1)$, since
$\mathcal E_{n-1}(0)=0$ for the positive even index $n-1$.
As $d$ tends to infinity through odd integers, $m_d+1$ tends
to $3/4$ or $1/4$ in $\Zp$. The two evaluations agree by
reflection. In particular,
\[
 2\sigma\lim_{d\to\infty,\ d\ {\rm odd}}T^\times(m_d)
 \equiv\mathcal E_{n-1}(1/4)\pmod{p^s}.
\]
From the generating functions and oddness of $n$,
\[
 \mathcal E_{n-1}(1/4)
  =\frac{2^n}{n}\big(B_n(5/8)-B_n(1/8)\big)
  =-4^{1-n}\frac{B_{n,\chi_{-8}}}{n}.
\]
Indeed $B_{n,\chi_{-8}}=2\cdot8^{n-1}(B_n(1/8)+B_n(3/8))$.
As $s$ tends to infinity, interpolation exactly as in
Corollary~\ref{cor:s23L} shows that the last expression tends
to $16\Lambda_p$. Taking also $s=1$ proves both formulas.
Substitution in Theorem~\ref{th:a26prime23} gives the claim for
$W(p)$, and for $p>5$ all the scalar factors are units.
\end{proof}

\subsection{Even moments and individual eigenspaces}\label{sec:class24}

Keep $p\equiv5\bmod6$ prime. Let $F_n=\Q(\zeta_3,\zeta_{p^{n+1}})$,
$F=F_0$, $G=\mathrm{Gal}(F/\Q)$, $\chi=\chi_{-3}$. We let $G$
act at higher levels by lifting the second factor through the
Teichm\"uller section. For an abelian number field $L$ write
$A_L=\mathrm{Cl}(L)\otimes\Zp$. On a $\Zp[G]$-module $Y$ write
$Y^{(\eta)}=e_\eta Y$ where
\[
 e_\eta=|G|^{-1}\sum_{g\in G}\eta(g)^{-1}g .
\]
Here $|G|=2(p-1)$ and all characters take values in $\Zp^\times$.
For an even integer $i$, $2\le i\le p-3$, put
\[
 \theta_i=\chi\omega^i,\qquad \rho_i=\omega\theta_i^{-1},
 \qquad \mathfrak h_i=\sum_{a=1}^{(p-2)/3}a^{-i}\in\Fp .
\]
The letter $i$ indexes weight classes modulo $p-1$. We omit the
zero class, where the complete power sum ceases to vanish.

To relate the cutoff to a character component, we construct a
measure whose even moments are incomplete inverse-power sums.
Reflection makes the two contributions to each moment equal. With $P=p^d$ and
$0\le a<P$, put
\[
 \mu(a+P\Zp)=\tfrac12\big(\chi(a)+\chi(P-a)\big).
\]
These bounded masses define a measure. Indeed $p=3v+2$, so
summing $\chi(a+jP)$ over $0\le j<p$ leaves
$\chi(a)+\chi(a+P)$. For the reflected summand reversing $j$
leaves $\chi(P-a)+\chi(2P-a)$. The extra two terms cancel by
oddness modulo three. Write $\langle a\rangle=a/\omega(a)$ for a
$p$-adic unit and set
\[
 J_i(z)=\int_{\Zp^\times}\omega(a)^{-i}\langle a\rangle^{-z}\,d\mu(a),
 \qquad z\in\Zp .
\]
For even $k\ge2$ congruent to $i$ modulo $p-1$, the moment
$M_k=J_i(k)$ satisfies
\begin{equation}\label{eq:finite24}
 M_k\equiv\sum_{\substack{1\le a<P\\p\nmid a}}\chi(a)a^{-k}
                       \pmod P.
\end{equation}
Indeed the integrand is constant to this precision on each unit
class and reflection preserves the power. In particular, for odd
$d$ the residue classes $0,2$ modulo three have equal unweighted
inverse-power sums by $a\mapsto P-a$. Each sum is
$3^{-k}\sum_{1\le j\le(P-2)/3,\ p\nmid j} j^{-k}$.
The complete sum vanishes modulo $P$, by multiplication by a unit
whose $k$th power is different from one modulo $p$. Thus
\begin{equation}\label{eq:even24}
 M_k\equiv-3^{1-k}\sum_{\substack{1\le j\le(P-2)/3\\p\nmid j}} j^{-k}
      \pmod P,\qquad
 e_p=-27(1-p^2)M_2 .
\end{equation}
The last equality follows on letting odd $d$ tend to infinity in
Theorem~\ref{th:s23harmonic}. In particular no evaluation of a
transcendental period is needed to pass between the two normalizations.

\begin{theorem}\label{th:branch24}
For every indicated $i$ we have
\begin{align}
 J_i(0)&=-\tfrac32 B_{1,\theta_i^{-1}},&
 |A_F^{(\theta_i)}|&=p^{v_p(J_i(0))},\label{eq:ord24}\\
 J_i(z)&\equiv-3^{1-i}\mathfrak h_i\pmod p &&(z\in\Zp).\label{eq:res24}
\end{align}
Consequently the following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathfrak h_i\ne0$.
\item $J_i(z)$ is a unit at one, equivalently every, $z\in\Zp$.
\item $A_F^{(\theta_i)}=0$.
\item $A_{F_n}^{(\theta_i)}=0$ for every $n\ge0$.
\end{enumerate}
If $\mathfrak h_i=0$, the component at every level is nonzero.
\end{theorem}

\begin{proof}
At $z=0$ the integrand is constant on classes modulo $p$.
The mass at $a=1,\ldots,p-1$ is $1$ if $a\equiv1\bmod3$ and
$-1/2$ otherwise. The sum of $\omega(a)^{-i}$ vanishes exactly.
Grouping the defining terms for $B_{1,\theta_i^{-1}}$ as in
Proposition~\ref{prop:s23class}, with exponent $-i$ instead of
$-2$, gives
\[
 B_{1,\theta_i^{-1}}=-\sum_{\substack{1\le a<p\\a\equiv1\bmod3}}\omega(a)^{-i}.
\]
The character has conductor $3p$ since neither of its factors is
trivial. This proves the first identity in \eqref{eq:ord24}.
For the second apply Mazur and Wiles
\cite[\S10, Theorem~2]{MW24}. The field $F$ is imaginary abelian
of degree prime to $p$, $\theta_i$ is odd and differs from
$\omega$ on the factor at three, and the coefficient ring is
$\Zp$. Thus the exponent in their order formula is one.
The residue in \eqref{eq:res24} follows by taking $k=i$, $d=1$ in
\eqref{eq:even24}, since $\langle a\rangle^{-z}\equiv1\bmod p$.
This proves the first three equivalences.

For clarity we prove the tower assertion. The prime $p$ is inert
in $\Q(\zeta_3)$ and totally ramified in the $p$-power cyclotomic
tower over this unramified base. There is one prime above $p$
and $F_{n+1}/F_n$ is totally ramified there and unramified elsewhere
\cite[Ch.~2]{Washington23}. Let $L$ be the maximal unramified
abelian $p$-extension of $F_{n+1}$, $H=\mathrm{Gal}(L/F_{n+1})$,
$C=\mathrm{Gal}(F_{n+1}/F_n)$. The Hilbert class field theorem
identifies $H$ with $A_{F_{n+1}}$ compatibly with conjugation
\cite[Ch.~10]{Washington23}. Maximality makes $L/F_n$ Galois.
Inertia above $p$ maps isomorphically to $C$ and splits the extension
of $C$ by $H$. On dividing by the commutator subgroup $[C,H]$ we
obtain $H_C\times C$, where $H_C$ denotes coinvariants under $C$
and the second factor is the image of inertia. All choices of
inertia have the same image since they are conjugate. Quotienting
by this image therefore gives the maximal unramified abelian
$p$-quotient over $F_n$. Indeed the maximal unramified abelian
$p$-extension of $F_n$ lies in $L$, by unramified base change.
The resulting isomorphism $H_C\simeq A_{F_n}$ is $G$-equivariant:
both the commutator and the inertia image are stable, and restriction
is functorial. Here all fields are totally imaginary.

Taking the indicated component commutes with coinvariants.
A nonzero finite abelian $p$-group with an action of a cyclic group
$C$ of order $p$ has nonzero coinvariants. After reduction modulo
$p$, the endomorphism $c-1$ for a generator $c$ has $p$th power
zero and cannot be surjective on a nonzero space. This proves
the assertion in both directions by induction.
\end{proof}

\subsection{A local product and the real component}
\label{sec:product24}

A second test uses only a cyclotomic unit. It distinguishes two
reasons why a local $p$th power may occur. For $p\nmid j$ let $c_j$
be the representative of $j^{i-1}$ modulo $p$ between $-(p-1)/2$
and $(p-1)/2$. In this subsection put
$\xi=\zeta_3$, $\zeta=\zeta_p$, $m=p-i$ and
\[
 U_i=\prod_{j=1}^{p-1}(1-\xi\zeta^j)^{c_j},\qquad
 K_p=F_{\mathfrak p},\qquad \pi=\zeta-1 .
\]
The index $i$ on $U_i$ is local to this subsection.
Each factor is a unit since $\Phi_{3p}(1)=1$. In fact $U_i\in F^+$.
Indeed $c_{p-j}=-c_j$, so $\sum c_j=0$, and
$\sum jc_j\equiv\sum j^i=0\bmod p$. Complex conjugation
therefore fixes the product.

\begin{theorem}\label{th:local24}
For every indicated $i$,
\begin{align*}
 \mathfrak h_i=0 &\quad\Longleftrightarrow\quad U_i\in(K_p^\times)^p,\\
 A_{F^+}^{(\rho_i)}\ne0
       &\quad\Longleftrightarrow\quad U_i\in(F^\times)^p .
\end{align*}
If $\mathfrak h_i=0$ and $A_{F^+}^{(\rho_i)}=0$, the extension
$F(\sqrt[p]{U_i})/F$ is cyclic of degree $p$, everywhere unramified
and split above $p$. The conjugation character on its Galois group
is the reduction of $\theta_i$.
\end{theorem}

\begin{proof}
First work in $F^\times/(F^\times)^p$. Sending $\zeta$ to
$\zeta^b$ permutes the indices and scales the exponents by
$b^{1-i}$ modulo $p$. Complex conjugation acts trivially. These
actions give the character $\rho_i$. They also act locally because
there is only one prime over $p$.

The local field is the cyclotomic extension of the unramified
quadratic field $\Q_p(\xi)$ by $\zeta$. Modulo $p$ its integer
ring is $\mathbf F_{p^2}[\pi]/(\pi^{p-1})$, by the Eisenstein
polynomial $\Phi_p(1+X)$. We use the truncated formal logarithm
on $1+(\pi)$ in this quotient, with inverse the truncated
exponential. All denominators through degree $p-2$ are units.
Put $t=\log(1+\pi)$. Since $\sum c_j=0$ we may divide each
factor by $1-\xi$ before expanding. Define
\[
 g(x)=\log\big((1-\xi\exp(x))/(1-\xi)\big) .
\]
In degree $1\le a\le p-2$ the coefficient of $t^a$ in
$\log U_i$ is $[x^a]g(x)\sum_j j^{a+i-1}$ in characteristic
$p$. The sum is zero except at $a=m$, where it equals $-1$.
With $D=X\,d/dX$, differentiation before reduction gives
\[
 -m![x^m]g(x)=
 \left.D^{m-1}\frac{X}{1-X}\right|_{X=\xi}
 =\frac{\sum_{a=1}^{p-1}a^{-i}\xi^a}{1-\xi^p}
 \quad\text{in }\mathbf F_{p^2}.
\]
For the second identity expand the rational function at zero.
The coefficients $a^{m-1}$ are periodic modulo $p$ with zero
at multiples of $p$, and $m-1=p-1-i>0$. The denominator is a
unit at $\xi$. Grouping the numerator in the three classes as
in \eqref{eq:even24} gives
\[
 \log U_i=-\frac{3^{1-i}\xi}{m!(1-\xi^p)}\mathfrak h_i t^m\pmod p.
\]
This is a calculation in the truncated ring, so no logarithm
of a root of unity in characteristic zero is being used.

A $p$th power reducing to one modulo $\pi$ is one modulo $p$,
since the $p$th power kills the nilpotent ideal and induces a
bijection on the residue field. Conversely, if $\mathfrak h_i=0$ we have
$U_i\in V_{p-1}$, where $V_a=1+\pi^a\mathcal O_{K_p}$.
Then $V_{p+1}=V_2^p$ by the convergent logarithm and exponential
on $\pi^2\mathcal O_{K_p}$, since $v_p(\pi^2)>1/(p-1)$.
The two successive quotients from $V_{p-1}$ to $V_{p+1}$ have
inertia characters $1$ and $\omega$ by
$\zeta^b-1\equiv b\pi\bmod\pi^2$. Neither is $\omega^{1-i}$
since $3\le m\le p-2$. Projection onto this character is exact
as inertia has order prime to $p$. Thus the image of $U_i$ in
$K_p^\times/(K_p^\times)^p$ vanishes. This proves the first test.

For the second, let $E$ be the units of $F^+$ and $C$ the
circular subgroup with the convention of
\cite[\S10(i), Theorem~1]{MW24}. It is generated inside $E$ by
intersecting $E$ with the multiplicative group generated by the
conjugates of the conductorial norms of $1-\zeta_f$ over cyclic
subfields of conductor $f$. We claim that
$(C\otimes\Zp)^{(\rho_i)}$ is generated by
$e_{\rho_i}(1-\xi\zeta)$, writing the tensor product additively.
Indeed if the character does not factor through the subfield
the projector kills the norm. If it does, the conductor must
be $3p$ since $\rho_i$ is primitive there. The projected norm
is then a conjugate of the displayed vector multiplied by the
index of the subfield in $F$, a $p$-adic unit. Conversely the
cyclic field cut out by $\rho_i$ is real, has conductor $3p$,
and its norm is a unit. This proves the claim, with the projection
taken in the ambient group of $S$-units for the primes above
$3p$. Passing between $F^+$ and the plus summand over $F$ uses
the norm and division by two.

By the unit theorem, $(E\otimes\Zp)^{(\rho_i)}$ has rank one, since
the real logarithmic representation is the regular representation
minus the trivial character. There is no $p$-torsion in $E$.
The theorem of Gras proved in \cite[\S10(i), Theorem~1]{MW24}
gives the same length for the $\rho_i$-components of
$(E/C)\otimes\Zp$ and $A_{F^+}$ since $[F^+:\Q]=p-1$.
The projection of $U_i$ is the displayed generator multiplied by
$\sum_j c_j\omega(j)^{1-i}\equiv-1\bmod p$. Its other
components vanish modulo $p$ by the character computation above.
Hence $U_i$ is a $p$th power in $E$ exactly when that length is
positive. Any $p$th root in $F$ is a unit, and taking the norm
to $F^+$ and using $(2,p)=1$ yields the same power test in $E$.

In the remaining case Kummer theory gives degree $p$ and the
perfect pairing with the span of $U_i$ has values in $\mu_p$.
Thus the conjugation character is $\omega\rho_i^{-1}=\theta_i$.
At primes away from $p$ the polynomial $X^p-U_i$ has unit
discriminant, and at $p$ the local test gives splitting.
\end{proof}

With $i=2$, the exponents are precisely the signed representatives
in Theorem~\ref{intro:unit24}. This proves that theorem. In
particular, a nonunit produces either a nonzero real component or
an explicit unramified extension from the indicated unit. The
argument does not assume a vanishing conjecture on real class groups.

\subsection{Variation with the weight}\label{sec:swweights24}

\begin{theorem}\label{th:analytic24}
Let $a_i=\log_p|A_F^{(\theta_i)}|$, with the logarithm here
denoting the integer exponent of $p$. There are
$0\le b_i\le a_i$ and a monic polynomial $P_i\in\Zp[X]$ of
degree at most $b_i$ with
\[
 v_p(J_i(z))=b_i+v_p(P_i(z))\qquad (z\in\Zp).
\]
In particular $v_p(e_p)=b_2+v_p(P_2(2))$. Write
$\sigma_i=(J_i(1)-J_i(0))/p\bmod p$. If $a_i>0$ and
$\sigma_i\ne0$, there is a unique $z_i\in\Zp$ with
\[
 v_p(J_i(z))=1+v_p(z-z_i),\qquad
 z_i\equiv-\frac{J_i(0)/p}{\sigma_i}\pmod p .
\]
\end{theorem}

\begin{proof}
The constant coefficient has valuation $a_i$ by \eqref{eq:ord24}.
To control all higher coefficients without a factorial loss we use
the integral change of coordinate
\[
 y=\frac{(1+p)^z-1}{p},\qquad
 t_a=-\frac{\log\langle a\rangle}{\log(1+p)}\in\Zp .
\]
In $y$, the integrand is $\omega(a)^{-i}(1+py)^{t_a}$.
Every coefficient of degree $j$ is divisible by $p^j$ by
integrality of $\binom{t_a}j$, obtained by continuity from
nonnegative integers. The integrated series in $y$
has minimum coefficient valuation $b_i\le a_i$, and the last
coefficient attaining the minimum has index at most $b_i$.
Since $y$ is a restricted series in $z$ reducing to $z$ modulo
$p$, substitution preserves both numbers. Indeed the coefficient
of $z^j$ is $(\log(1+p))^j/(p\,j!)$, of valuation
$j-1-v_p(j!)\ge1$ for $j\ge2$ and tending to infinity, and
the linear coefficient is one modulo $p$. Apply Weierstrass
preparation to $p^{-b_i}J_i$ in $z$ as in Theorem~\ref{th:s23law}.
The restricted unit has unit values, proving the formula.

If $a_i>0$, then $J_i/p$ is integral and its reduction is the
affine polynomial $J_i(0)/p+\sigma_i z$. If its slope is nonzero,
preparation has degree one and gives the asserted formula, including
the value $+\infty$ at the root.
\end{proof}

\paragraph{A strict example and a different weight.}
At $p=23$, $\mathfrak h_2=5$ and $9\mathfrak h_2=22$ in $\mathbf F_{23}$.
Here $\psi=\chi\omega^{-2}$ has order $22$. Among its odd
powers, $\psi^{3}=\chi\omega^{-6}$ gives
\[
 B_{1,\psi^{3}}\equiv
 -\sum_{j=0}^7(3j+1)^{16\cdot23}
 \equiv69\pmod{23^2}.
\]
Indeed $a^{23}$ represents $\omega(a)$ to this precision.
Thus $23\mid h^-(K)$ by the product in
Proposition~\ref{prop:s23class}, even though $e_{23}$ is a unit.
The obstruction appears at weight six. Directly,
\[
 J_6(0)\equiv161,\quad J_6(1)\equiv506,\quad
 J_6(6)\equiv115\pmod{529}.
\]
For verification, sum $\chi(a)a^{23(z-6)-z}$ over units
$1\le a<529$. The integrand $\omega(a)^{-6}\langle
a\rangle^{-z}$ is even, so reflection again removes the
symmetrization. The simple root is $21\bmod23$, since the
slope is $15$. This also rules out extending the unit assertion
indiscriminately to every even weight.

\subsection{A bound for the sum of the exceptional lengths}
\label{sec:branchcount24}

The preceding criterion permits a uniform count across weights.
Here the prime is fixed, and the weight varies. Write
$u=(p-1)/2$, $t=(p+1)/6$, and $I=\{2,4,\ldots,p-3\}$.

\begin{theorem}\label{th:count24}
With the notation of Theorems~\ref{th:branch24} and
\ref{th:analytic24},
\[
 \#\{i\in I:\mathfrak h_i=0\}\le\sum_{i\in I}a_i
 \le\frac{u-1}{2}\log_p\!\left(\frac{t(u-t)}{u-1}\right)
 <\frac{u-1}{2}.
\]
Consequently at least $\lfloor (u-1)/2\rfloor+1$ weight
classes in $I$ consist entirely of unit moments. The same
upper bound on the sum applies to the total number of zeros,
counted with multiplicity, of the functions $J_i$ in $\Zp$.
\end{theorem}

\begin{proof}
Let $B=\Fp^\times/\{\pm1\}$. The integers $1\le a<p$ with
$a\equiv1\bmod3$ occur in pairs $a,p-a$ since $p\equiv2\bmod3$.
Their image $S$ in $B$ therefore has $t$ elements. The eigenvalues
of multiplication by $\sum_{s\in S}s$ on the regular representation
are $\lambda_\nu=\sum_{s\in S}\nu(s)$ over the $u$ characters
of $B$. The trivial eigenvalue is $t$. By the grouping in
\eqref{eq:ord24}, taking $\nu=\omega^{-i}$ gives
$\lambda_\nu=-B_{1,\theta_i^{-1}}/2$ for $i\in I$. All are
nonzero by the order formula. The product $N$ of the nontrivial
eigenvalues is a nonzero integer: it is the determinant on the
augmentation lattice, the subgroup of $\Z[B]$ with coefficient
sum zero. Thus $p^{\sum_i a_i}\le |N|$.

Compute the same determinant over $\mathbf C$. By character
orthogonality, $\sum_\nu |\lambda_\nu|^2=ut$, as the only
contributing pairs in $S^2$ are equal pairs. Subtracting $t^2$
and applying the arithmetic-geometric mean inequality gives
\[
 p^{\sum_i a_i}\le |N|
        \le\left(\frac{t(u-t)}{u-1}\right)^{(u-1)/2}.
\]
Here $1\le t<u$, so the base on the right is at most $u<p$.
The first two assertions now follow by integrality, and the bound
on zeros follows from the prepared degrees in
Theorem~\ref{th:analytic24}. No count over weights singles out
$i=2$.
\end{proof}

\subsection{A local Euler expansion and its first obstruction}
\label{sec:u24euler}

At the third cutoff the coefficient in
Theorem~\ref{th:s23harmonic} also determines the constant term of a
locally analytic function. Its linear coefficient tests a different
Bernoulli number. We first construct the function for every $p\ge5$.
Put $M_s=(p-1)p^{s-1}-2$ for $s\ge1$ and set
\[
 \mathcal U_p(x)=\lim_{s\to\infty}\mathcal E_{M_s}(x),\qquad x\in\Zp .
\]

In the notation of Kim and Hu \cite[Definition~4.1]{kimhu24},
$\mathcal U_p(x)=\zeta_{p,E}(\omega^{-2},3,x)$. Indeed, the
integrand on units $y$ is $\omega(y)^{-2}\langle y\rangle^{-2}=y^{-2}$,
and the character vanishes off the units. The defining alternating
sums thus agree with $c_0(x)$ in Lemma~\ref{lem:u24euler}.
We give the local expansion directly to keep track of its integral
coefficients.

\begin{lemma}\label{lem:u24euler}
The limit exists. For $z\in p\Zp$ it has an integral expansion
\[
 \mathcal U_p(x+z)=\sum_{r\ge0}c_r(x)z^r,\qquad
 c_r(x)=(-1)^r(r+1)\lim_{s\to\infty}
 \sum_{\substack{0\le j<p^s\\x+j\in\Zp^\times}}
                 \frac{(-1)^j}{(x+j)^{r+2}}.
\]
It satisfies $\mathcal U_p(1-x)=\mathcal U_p(x)$ and, for $n\ge0$,
\[
 \mathcal U_p(1+n)=2(-1)^n T^\times(n).
\]
For $0\le r<p-3$ we have
$c_r(x)\equiv\frac{2}{r+2}[z^r]\mathcal E_{p-3}(x+z)\pmod p$.
\end{lemma}

\begin{proof}
All coefficients of each Euler polynomial are $p$-integral by
descending comparison in its difference equation. Summing that
equation with alternating signs for $p^s$ steps gives, coefficientwise,
\[
 \mathcal E_{M_s}(x+z)
 \equiv \sum_{j=0}^{p^s-1}(-1)^j(x+j+z)^{M_s}\pmod{p^s},
\]
since the two endpoints agree modulo $p^s$. For fixed $r$ and
large $s$, the terms with $p\mid x+j$ in degree $r$ vanish modulo
$p^s$. On units $(x+j)^{M_s-r}$ reduces to
$(x+j)^{-2-r}$, while $\binom{M_s}{r}$ tends to
$\binom{-2}{r}$. The inverse-power sums are compatible modulo
$p^s$ on replacing $s$ by $s+1$, since the $p$ lifts of each
index have alternating signs. This proves convergence coefficient
by coefficient. For $z\in p\Zp$ the tail from degree $r$ is
uniformly divisible by $p^r$, proving the stated expansion. Reduction
of the inverse-power sum modulo $p$ gives
$\mathcal E_{p-3-r}(x)$ when $p-3-r>0$, by the same endpoint
comparison at length $p$. Multiplication by $(-1)^r(r+1)$ gives
the stated result since
$\binom{p-3}r\equiv(-1)^r(r+1)(r+2)/2\bmod p$ and the Euler
polynomials form an Appell sequence by differentiation of their
difference equation. Reflection
follows from evenness of $M_s$ and the Euler reflection identity,
which follows by uniqueness in the difference equation. Also
$\mathcal E_{M_s}(0)=\mathcal E_{M_s}(1)=0$ since $M_s$ is positive
and even. Summing the difference equation from $1$ to $n$ now gives
the formula for integer arguments.
\end{proof}

\begin{theorem}\label{th:u24coeff}
For $p\equiv5\pmod6$ put $c_r=c_r(1/3)$. Then
\[
 e_p=3(p^2-1)c_0,\qquad
 c_1=-39L_p(3,\omega^{-2})\equiv-13 B_{p-3}\pmod p .
\]
More generally, writing $\chi=\chi_{-3}$, all coefficients are given by
\[
 \frac{c_r}{r+1}=
 \begin{cases}
 (1+2^{-r-1})3^{r+2} L_p(r+2,\chi\omega^{-r-1}),
           &r\ \mathrm{even},\\
 (2^{-r-1}-1)(3^{r+2}-1)L_p(r+2,\omega^{-r-1}),
           &r\ \mathrm{odd}.
 \end{cases}
\]
If $e_p\equiv0\bmod p$ and $B_{p-3}\not\equiv0\bmod p$, there is a unique
$\alpha_p\in 1/3+p\Zp$ with $\mathcal U_p(\alpha_p)=0$, and
\[
 v_p(\mathcal U_p(x))=v_p(x-\alpha_p)
       \quad(x\in 1/3+p\Zp),\qquad
 v_p(e_p)=v_p(1/3-\alpha_p).
\]
In particular a multiple zero of $\mathcal E_{p-3}\bmod p$ at $1/3$
requires both $B_{p-2}(1/3)$ and $B_{p-3}$ to vanish modulo $p$.
\end{theorem}

\begin{proof}
For odd $d$ the integer $k_d=(p^d-2)/3$ is odd and
$1+k_d=(1+p^d)/3$. Apply Lemma~\ref{lem:u24euler} and let $d$
increase through odd integers in \eqref{eq:s23harmonic}.

For fixed $r$ set $n=M_s-r+1$ with $s$ large enough that $n>1$.
Differentiating the Euler difference equation gives the Appell
identity, hence $c_r=\lim_s\binom{M_s}{r}\mathcal E_{n-1}(1/3)$.
The generating functions give
\[
 \mathcal E_{n-1}(1/3)
 =\frac{2^n}{n}\bigl(B_n(2/3)-B_n(1/6)\bigr)
 =\begin{cases}
 -(2^n+1)3^{1-n} B_{n,\chi}/n,& n\ \mathrm{odd},\\
 (2^n-1)(3^{1-n}-1) B_n/n,& n\ \mathrm{even}.
 \end{cases}
\]
Indeed $B_n(1/6)+B_n(2/3)=2^{1-n}B_n(1/3)$ by duplication.
For odd $n$, reflection gives
$B_{n,\chi}=2\cdot3^{n-1}B_n(1/3)$, and for even $n$ triplication
gives $2B_n(1/3)=(3^{1-n}-1)B_n$. Both multiplication identities
follow on summing the Bernoulli generating functions over the
corresponding translates.

For odd $n$ take $\eta=\chi$, and otherwise take $\eta$ trivial.
The character $\eta\omega^{-r-1}$ is even, and twisting it by
$\omega^{-n}$ removes the Teichm\"uller factor away from $p$.
By \cite[Theorem~5.11]{Washington23}, with primitive characters
understood, we have
\[
 L_p(1-n,\eta\omega^{-r-1})
   =-(1-\eta(p)p^{n-1})B_{n,\eta}/n .
\]
Here $1-n\to r+2\ne1$ in $\Zp$, so even the trivial branch is
continuous at the limit. Now $2^n\to2^{-r-1}$,
$3^{1-n}\to3^{r+2}$ and
$\binom{M_s}{r}\to(-1)^r(r+1)$. This proves the formula.
At $r=1$ the reduction can also be read directly from the even
line with $n=p-3$, after multiplication by $2(p-3)/3$
according to Lemma~\ref{lem:u24euler}. The remaining factor reduces
to $2(1/4-1)(27-1)/3=-13$.

Since $p\equiv5\bmod6$, the last factor is a unit. If $e_p\equiv0\bmod p$
and $B_{p-3}\not\equiv0\bmod p$, the integral restricted series
$p^{-1}\mathcal U_p(1/3+pY)$ reduces to $c_0/p+c_1Y$. Its unique
root modulo $p$ lifts uniquely, since the derivative is a unit.
The difference quotient of this series at any two arguments is
congruent to $c_1$ modulo $p$. This proves both valuation assertions,
with $v_p(0)=+\infty$. The last implication uses \eqref{eq:s23digit}.
\end{proof}

The criterion involving $B_{p-3}$ controls the slope. In particular,
infinitude of primes with $p\nmid B_{p-3}$, as in \cite{gnBach},
does not settle the value at $1/3$.

\subsection{High precision from short harmonic sums}
\label{sec:u24short}

The next formulas recover $e_p$ without sums of length exponential
in the requested precision. Let $(\Delta f)(i)=f(i+1)-f(i)$.

\begin{theorem}\label{th:u24short}
For $p\equiv5\bmod6$, odd $d\ge1$ and $R\ge1$ put
$P=p^d$, $k=(P-2)/3$ and $f(i)=(-1)^i T^\times(k+iP)$ for $i\ge0$.
Then
\begin{equation}\label{eq:u24newton}
 e_p\equiv6(1-p^2)\sum_{r=0}^{R-1}
            \binom{-1/3}{r}\Delta^r f(0)
             \pmod{p^{dR+v_p(R!)}} .
\end{equation}
At the original cutoff alone one has
\begin{equation}\label{eq:u24double}
 e_p\equiv(1-p^2)\left(12T^\times(k)-9S^\times(k)\right)
                      \pmod{p^{2d}}.
\end{equation}
Moreover $\Delta f(0)/P\equiv13B_{p-3}/2\bmod p$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:u24euler} gives
$f(i)=-\mathcal U_p(1/3+P(i+1/3))/2$. This extends $f$ to $\Zp$
with the coefficient of $i^j$ in $p^{dj}\Zp$. Indeed the coefficient
of $P^\ell$ before collecting powers of $i$ is a polynomial of
degree at most $\ell$ with integral coefficients. By the Stirling
number identity used in Theorem~\ref{th:s23law},
$\Delta^r f(0)\in p^{dr}r!\Zp$. The Newton series therefore
converges uniformly on $\Zp$, since $\binom yr$ is integral there
by continuity from the nonnegative integers. It agrees with $f$
by binomial inversion on that dense set. Evaluation at $-1/3$
and Theorem~\ref{th:u24coeff} give \eqref{eq:u24newton}.
The linear term gives $\Delta f(0)/P\equiv-c_1/2\bmod p$.

To retain just one cutoff, put $M=M_{2d}$ and
$V(x)=B_{M+1}(x)/(M+1)$. For integers $u\ge0$,
$S^\times(u)\equiv V(u+1)\bmod P^2$ by the power sum formula,
since $M\ge2d$ and $B_{M+1}=0$. In particular $V$ maps $\Zp$
into $\Zp$ by continuity. The same computation at $k_D$ for odd
$D\to\infty$, using \eqref{eq:s23harmonic}, gives
\[
 e_p\equiv9(1-p^2)V(1/3)\pmod{P^2}.
\]
As $k$ is odd, separating even indices gives
$T^\times(k)=S^\times((k-1)/2)/2-S^\times(k)$.
Write $x=k+1=(1+P)/3$. Duplication and reflection yield
\[
 V(x/2)=2^{-M}V(x)+V((1-x)/2).
\]
Since $2^{-M}\equiv4\bmod P^2$, we obtain
\[
 12T^\times(k)-9S^\times(k)
 \equiv3V(1/3+P/3)+6V(1/3-P/6)\pmod{P^2}.
\]

For the Taylor expansion at $1/3$, each coefficient of $V$ has
valuation at least $-1$. Indeed $M+1$ is a unit and $pB_j$ is
$p$-integral for all $j$. To see the latter bound inductively,
write $\sum_{i=0}^{p-1}i^j$ as
$\sum_{\ell=1}^{j+1}\binom{j}{\ell-1}p^\ell B_{j+1-\ell}/\ell$.
For $j\ge1$ the first term is $pB_j$ and every other term is
integral by induction. The quadratic coefficient of $V(1/3+z)$
is $MB_{M-1}(1/3)/2$, which is integral because $M-1$ is a unit
and $B_{M-1}(x)/(M-1)$ is integral on positive integers by the
power sum formula with $B_{M-1}=0$, hence on $\Zp$.
Here $M\ge18$. Terms of degree at least three have valuation at least
$3d-1\ge2d$. Thus only constant and linear terms remain,
and the linear terms cancel. This proves \eqref{eq:u24double}.
\end{proof}

For example $p=5$, $d=1$ gives $k=1$ and
$e_5\equiv(-24)(-12-9)\equiv4\bmod25$.
At $d=1$ the largest index needed in \eqref{eq:u24newton} is
$(p-2)/3+(R-1)p$. The gain concerns the higher digits and leaves
the nonvanishing of the first digit open.

There is also an expansion using just one set of residue
representatives. It applies to the entire period cycle below.
For $p\ge5$, $x\in\Zp$ and $R\ge1$, one has
\begin{equation}\label{eq:u24block}
 \mathcal U_p(x)\equiv
 \sum_{\substack{0\le i<p\\ x+i\in\Zp^\times}}
 (-1)^i\sum_{r=0}^{R-1}
 \frac{(r+1)(-p)^r\mathcal E_r(0)}{(x+i)^{r+2}}
 \pmod{p^{R+\mathbf1_{2\mid R}}}.
\end{equation}
Indeed, split the sum for $c_0(x)$ in Lemma~\ref{lem:u24euler}
by writing $j=i+pt$. Expand the factor
$(x+i+pt)^{-2}$ in $pt/(x+i)$, with the tail from degree $R$
in $p^R\Zp$ uniformly in $t$. For every $r\ge0$, the moment
$\sum_{0\le t<p^{s-1}}(-1)^t t^r$ equals
$(\mathcal E_r(0)+\mathcal E_r(p^{s-1}))/2$ by the difference
equation, with $0^0=1$. This tends to $\mathcal E_r(0)$.
The uniform bound justifies taking limits and then truncating.
Since $\mathcal E_R(0)=0$ for positive even $R$, the claimed
extra digit follows. Thus $p-1$ denominators suffice at every
precision, with the number of retained powers increasing with $R$.

\subsection{Euler values over a full cycle of parameters}
\label{sec:u24cycle}

The description by one Euler value at the third cutoff extends to
all the rational parameters of Theorem~\ref{th:s23period} after
normalization. Write $a=u/q$ with $1\le u<q$, $p\nmid uq$, and
$p^h a-a\in\Z$. For $0\le s\le h$ let $a_s=v_s/q$, where
$1\le v_s<q$ and $p^s v_s\equiv u\bmod q$. Put
$\varepsilon_s=(-1)^{p^s a_s-a}$ and
\[
 M(a,h)=a p^{\rho-h-2}E_{a,h}(0)\in\Zp.
\]

\begin{theorem}\label{th:u24cycle}
For $p\ge5$ one has
\begin{align}
 M(a,h)&=\sum_{s=0}^{h-1}
   p^{2(h-1-s)}\varepsilon_s\mathcal U_p(a_s),\label{eq:u24cycle}\\
 M(a,h)&\equiv \varepsilon_{h-1}\mathcal E_{p-3}(-\lfloor pa\rfloor)
                  \pmod p .\label{eq:u24digit}
\end{align}
If $p\equiv5\bmod6$ and $b$ is admissible with
$b\ge h$ and $b-h+1>h+2-\rho$, then
\[
 v_p(D_{b,m})\ge 3(b-h)+h+2+3v_p(A_a(m))+v_p(2m+a).
\]
Equality at one such pair $(b,m)$ is equivalent to equality at
all of them and to $M(a,h)\in\Zp^\times$.
\end{theorem}

\begin{proof}
In Theorem~\ref{th:s23period} take $b\to\infty$ through multiples of
$h$. Put $N_s=\lfloor a(p^b-1)/p^s\rfloor$. Since
$p^s a_s-a$ is an integer strictly between $-1$ and $p^s$, we have
\[
 N_s=ap^{b-s}-a_s,\qquad N_0=p^s N_s+(p^s a_s-a).
\]
Use $2(-1)^{N_s}T^\times(N_s)=\mathcal U_p(1+N_s)$ from
Lemma~\ref{lem:u24euler}. Its right side tends to
$\mathcal U_p(1-a_s)=\mathcal U_p(a_s)$. Multiplying
\eqref{eq:s23period} by $a p^{\rho-h-2}$ leaves exponent
$2(h-1-s)$ at level $s$, with sign
$(-1)^{N_0+N_s}=\varepsilon_s$. This proves
\eqref{eq:u24cycle}. Only $s=h-1$ survives modulo $p$, and
$a_{h-1}=pa-\lfloor pa\rfloor$. This proves \eqref{eq:u24digit}.

In the boundary formula of Theorem~\ref{th:sw20period}, divide
$E_{a,h}(p^{b-h}x)$ by $p^{h+2-\rho}$. The assumption on $b$
and Lemma~\ref{lem:sw20primitive} show that this gives an integral
series reducing to $M(a,h)/a$. Since $U_P(x)\equiv1\bmod p$,
the resulting difference quotient reduces to
$(M(a,h)/a)(m^2+am+a^2)$. The quadratic is a unit for
$p\equiv5\bmod6$ by the argument in Corollary~\ref{cor:sw20even}.
This proves the valuation and equality assertions.
\end{proof}

\begin{corollary}\label{cor:u24grid}
Fix $p\ge5$, $q\ge2$ with $p\nmid q$ and $1\le H<p$. Among the
parameters $a=u/q$ with $1\le u<q$ and $p\nmid u$, the number for
which $M(a,h)$ is a nonunit for some admissible period $h$ is at most
\[
 \left\lceil\frac qp\right\rceil
 \left(1+\frac{p-1}{H+1}+H(H-1)\right).
\]
In particular, for $q\ge p$ the exceptional proportion is
$O(p^{-1/3})$, uniformly in $q$. This estimates a family of
parameters at a fixed prime. It gives no bound on exceptional primes
for a fixed parameter.
\end{corollary}

\begin{proof}
Write $G=\mathcal E_{p-3}\bmod p$. List the roots of $G$ in
$\{1,\ldots,p\}$. A successive gap of size $t\le H$ from $i$
to $i+t$ gives, by the Euler difference equation,
\[
 0=\sum_{j=0}^{t-1}\frac{(-1)^j}{(i+j)^2}.
\]
The denominators are units since $i+t\le p$ implies $i+j<p$. Clearing them gives a polynomial in $i$
of degree at most $2(t-1)$, nonzero since its value at zero is
$((t-1)!)^2$. At most $H(H-1)$ such short gaps occur.
The sum of all gaps is at most $p-1$, so there are at most
$(p-1)/(H+1)$ longer gaps. Adding one for the initial root bounds
the number of roots in $\Fp$.
Each possible integer $\lfloor pu/q\rfloor$ has at most
$\lceil q/p\rceil$ preimages. Apply \eqref{eq:u24digit} and take
$H=\lfloor p^{1/3}\rfloor$ for the asymptotic assertion.
\end{proof}

\subsection{A simple zero for the split third cutoff}
\label{sec:u24control}
The restriction on the prime in the unit question matters.
Sun recorded $B_{p-2}(1/3)\equiv0\bmod p$ at $p=205129$
\cite{oeis24third}. This prime is $1\bmod6$. Its least period
for $a=1/3$ is one. Formula~\eqref{eq:u24cycle} gives
$M(1/3,1)=\mathcal U_p(1/3)$, and we obtain
\[
 p^{-1}M(1/3,1)\equiv11777,\qquad
 \mathcal U'_p(1/3)\equiv195191\pmod p.
\]
In particular the normalized coefficient has valuation exactly one.
The simple zero $\alpha$ in $1/3+p\Zp$ satisfies
\[
 \alpha\equiv 1/3+178070p+123579p^2+153360p^3+79915p^4
                       \pmod{p^5}.
\]
For the finite calculation put $k=(p-1)/3$. Now $k$ is even and
$1+k=2/3+p/3$. By reflection and Lemma~\ref{lem:u24euler},
the interpolation argument of Theorem~\ref{th:u24short} gives
\[
 \mathcal U_p(1/3+pY)
 \equiv2\sum_{r=0}^4\binom{-1/3-Y}{r}
           \Delta^r f(0)\pmod{p^5},\qquad
 f(i)=(-1)^i T^\times(k+ip).
\]
The omitted differences are divisible by $p^5$. The computation
in \path{control_check.py} evaluates these five sums, computes
the slope independently by Lemma~\ref{lem:u24euler}, and lifts
one digit at a time using the unit slope. This checks the behavior
of a simple zero at a different period. It supplies no exception
to the inert-prime assertion.

\subsection{The even coefficients as moments}
\label{sec:u24bridge}

The weight variable in Theorem~\ref{th:analytic24} describes every
even coefficient at $1/3$. For even integers $k\ge2$ put
\[
 d_k=\frac{c_{k-2}(1/3)}
              {2\cdot3^{k-1}(k-1)(1+2^{1-k})}.
\]
The denominator is a nonzero rational number and can have positive
$p$-adic valuation. We include the zero weight class by defining
$J_0$ by the same integral as $J_i$ with exponent $i=0$.
Use $I,u,t$ from Theorem~\ref{th:count24} and set
\[
 B_*=\frac{u-1}{2}\log_p\!\left(\frac{t(u-t)}{u-1}\right).
\]

\begin{theorem}\label{th:u24bridge}
Let $p\equiv5\bmod6$. For $i\in I\cup\{0\}$ one has
\[
 J_i(z)=\tfrac32L_p(z,\chi\omega^{1-i})\qquad(z\in\Zp).
\]
If $k\ge2$ is even and $k\equiv i\bmod{p-1}$, then $d_k=J_i(k)$.
For $i=0$ this is always a unit. For $i\in I$ the number $d_k$
is a unit exactly when $\mathfrak h_i\ne0$, and
\[
 v_p(d_k)=b_i+v_p(P_i(k)).
\]
In particular we have the simultaneous bound
\[
 \#\{r\ge0:r\ \mathrm{even},\ c_r(1/3)=0\}
 \le\sum_{i\in I}\deg P_i\le B_*.
\]
More precisely, let $\mathcal K$ be a set of even integers $k\ge2$
distinct modulo $(p-1)p^s$, with $s\ge1$. With $b_0=0$,
\[
 \#\{k\in\mathcal K:v_p(d_k)>s b_{k\bmod(p-1)}\}
 \le\sum_{i\in I}\deg P_i .
\]
\end{theorem}

\begin{proof}
Fix $k$ and put $P=p^d$ for odd $d$. The argument in
\eqref{eq:finite24} applies also to $i=0$. For all the weights,
the complete inverse-power sum over units in $1,\ldots,P-1$
tends to zero in $\Zp$. Indeed modulo any fixed $p^j$, every
unit class occurs $p^{d-j}$ times once $d\ge j$. Subtracting
the sums on the classes $0,2\bmod3$ with their multiplicities,
as in \eqref{eq:even24}, therefore gives
\[
 J_i(k)=-3^{1-k}\lim_{d\to\infty,\ d\ {\rm odd}}
  \sum_{\substack{1\le a\le(P-2)/3\\p\nmid a}}a^{-k}.
\]
For $j$ large let $n=(p-1)p^{j-1}+1-k$. Then $n>1$ is odd
and $n-1\ge j$. Replace inverse powers by $a^{n-1}$ modulo $p^j$,
including the vanishing terms at multiples of $p$. The power sum
formula and passage to the limit in $d$ show that the limit on
the right is congruent to $B_n(1/3)/n$ modulo $p^j$. Since
$B_{n,\chi}=2\cdot3^{n-1}B_n(1/3)$, interpolation as in
Corollary~\ref{cor:s23L} gives the limit
$-3^k L_p(k,\chi\omega^{1-i})/2$ on letting $j\to\infty$.
This proves the first identity at $z=k$. These integers $k$
are dense in $\Zp$ for each fixed $i$. Both functions are
continuous there since the character has a nontrivial factor
at three. This proves the full identity.

Now Theorem~\ref{th:u24coeff} gives $d_k=J_i(k)$.
In the zero class the reduction of the integrand is one, and
the total mass on the units is
$3t-(p-1)/2=1$, by the residue masses in the proof of
Theorem~\ref{th:branch24}. For the other classes apply
Theorems~\ref{th:branch24} and \ref{th:analytic24}. Exact zeros
are among the roots of the corresponding $P_i$, since the
normalizing factors are nonzero. For the last bound, factor each
$P_i$ over an algebraic closure, retaining multiplicity. Its roots
are integral. If $v_p(k-\alpha)\le s-1$ for every root $\alpha$,
then
\[
 v_p(d_k)\le b_i+(s-1)\deg P_i\le s b_i .
\]
Two distinct integers of $\mathcal K$ in the same weight class
cannot both satisfy $v_p(k-\alpha)>s-1$ for the same root.
Otherwise their difference would have integral valuation at least
$s$, contrary to distinctness. Counting roots and applying
Theorem~\ref{th:count24} finishes the proof.
\end{proof}

The bound on exact zeros concerns coefficients in $\Q_p$.
The unit condition at $k=2$ is stronger than nonvanishing in
$\Q_p$, and the simultaneous bounds allow exceptions there.

The same comparison also bounds the multiplicity in the parameter
variable, even if the slope vanishes. We retain the notation
$B_*$ and use natural logarithms.

\begin{corollary}\label{cor:u24multiplicity}
For $p\equiv5\bmod6$ let $m$ be the order of vanishing of
$\mathcal E_{p-3}\bmod p$ at $1/3$, with $m=0$ at a nonzero value.
Then $\mathcal U_p$ has at most $m$ zeros, counted with multiplicity,
in $1/3+p\Zp$, and
\[
 m\le\min\left\{\frac{p-5}{2},
       \frac{2(B_*+1)}{1-\log 2/\log(p-1)}\right\}.
\]
If the multiplicative order of $2$ modulo $p$ is not $2\bmod4$,
then $m\le 2\lfloor B_*\rfloor$.
\end{corollary}

\begin{proof}
The monic polynomial $\mathcal E_{p-3}\bmod p$ has roots at $0,1$,
and by reflection the multiplicities at $1/3,2/3$ agree.
Thus $2m+2\le p-3$. Lemma~\ref{lem:u24euler} gives $c_m(1/3)$
a unit. In the restricted series $\mathcal U_p(1/3+pY)$ all
coefficients past degree $m$ therefore have larger valuation than
the coefficient at $m$. Preparation as in Theorem~\ref{th:s23law}
gives a polynomial of degree at most $m$ times a nonzero scalar
and a unit series. This proves the zero bound.

For every even $0\le r<m$, put $i=r+2\in I$. The vanishing of
$c_r(1/3)$ modulo $p$ implies by Theorem~\ref{th:u24bridge}
that either $\mathfrak h_i=0$ or $2^{r+1}\equiv-1\bmod p$.
The former occurs at most $\lfloor B_*\rfloor$ times by
Theorem~\ref{th:count24}. With $\tau$ the order of $2$, the latter
requires $\tau$ even and $r+1\equiv\tau/2\bmod\tau$. Since $r+1$
is odd, this forces $\tau\equiv2\bmod4$, proving the sharper bound
in the other cases. When this progression occurs, it contributes
at most $1+m/\tau$ indices. Also $p\le 2^{\tau/2}+1$. Hence
\[
 m/2\le\lceil m/2\rceil\le B_*+1+m/\tau,\qquad
 2/\tau\le\log 2/\log(p-1).
\]
Rearranging proves the stated inequality.
\end{proof}

\subsection{A one-step factorization at the initial height}
\label{sec:u24dash}

We now remove the restriction $b-h+1>h+2-\rho$ from
Theorem~\ref{th:u24cycle}. The key is to transport the parameter
as well as the height. Intermediate parameters can be multiples of
$p$, so we use $2j+c$ in place of $1+2j/c$ throughout the transport.

For rational $0<c<1$ in $\Zp$ let $q_c$ be the least nonnegative
residue of $-c\bmod p$ and set $v=(c+q_c)/p$. Then $0<v<1$.
In this subsection the subscript on a parameter records a step. Write $c_0=c$ and iterate this step to obtain $c_1=v,c_2,\ldots$.
Put $T_j(c)=p^j c_j-c$, the least nonnegative residue of $-c$
modulo $p^j$. Use $A_c,w_c,W_c$ as in
Theorem~\ref{th:sw20period}, and write
\[
 B^{[j]}_{c,s}(x)=\frac{A_c(p^j x+s)}{A_{c_j}(x)},\qquad
 U_{c,j}(x)=B^{[j]}_{c,0}(x).
\]
Here $-(p^j-1-T_j(c))\le s<p^j$, and the ratios are initially
defined at positive integers. In particular $U_{c,0}=1$.

\begin{lemma}\label{lem:u24dash}
For $p\ge5$ the above ratios extend to restricted series, with
$U_{c,j}(x)\in 1+px\Zp\langle x\rangle$. We have
\[
 B^{[j]}_{c,T_j(c)-s}(-c_j-x)=(-1)^{T_j(c)}B^{[j]}_{c,s}(x).
\]
There is a restricted series $I_c(x)$ with
$I_c(x)-I_c(0)\in px\Zp\langle x\rangle$ and $I_c(0)\in\Zp$ such that
\begin{align}
 \sum_{s=0}^{p-1}(-1)^s B^{[1]}_{c,s}(x)^3(2px+2s+c)
  &=(-1)^{q_c}p(2x+v)+p^3\mathcal D_v I_c(x),
   \label{eq:u24one}\\
 p^3\big(I_c(1-v-x)-I_c(x)\big)
  &=\sum_{l=1}^{p-1-q_c}(-1)^l
 \left(\frac{B^{[1]}_{c,-l}(x)}{x}\right)^3(2px-2l+c).
 \label{eq:u24tail}
\end{align}
\end{lemma}

\begin{proof}
We detail the changes to Lemma~\ref{lem:sw20primitive}.
Its digit construction uses the same successive parameters $c_j$
and requires only $c_j\in(0,1)\cap\Zp$ for the ratios. In one step
the factors $c+i$ divisible by $p$ are exactly those at
$i\equiv q_c\bmod p$, giving $A_v$ after cancellation against
the multiples of $p$ in the denominator. In particular all
remaining complete products have unit factors even if $q_c=0$.
Thus the positive-index ratios are in the difference ring
$\mathcal R$ of that lemma, and $U_{c,j}$ reduces to one
coefficientwise and has constant term one. For negative $s=-l$
the extra factors are $(p^jx-i+1)/(p^jx-i+c)$ for $1\le i\le l$.
Their denominators have constant terms of valuation below $j$,
since the first positive $i\equiv c\bmod p^j$ is $p^j-T_j(c)$.
For $j=1$ these denominators are units and the extra product
is divisible by $px$.

For reflection take $N'=T_l(c_j)$ and $N=p^jN'+T_j(c)$.
These tend $p$-adically to $-c_j,-c$, and both tend to infinity
as ordinary integers because the parameters have the same fixed
denominator in lowest terms. The quotient
$A_c(N)/A_{c_j}(N')$ tends to
$\alpha=B^{[j]}_{c,T_j(c)}(-c_j)$. Lucas's congruence on the
initial digits of $-c$ and $-c_j$ gives
$\alpha\equiv(-1)^{T_j(c)}\bmod p$. For fixed positive $x$,
the two falling quotients
\[
 \frac{A_c(N-(p^jx+s))}{A_c(N)},\qquad
 \frac{A_{c_j}(N'-x)}{A_{c_j}(N')}
\]
tend respectively to $A_c(p^jx+s)$ and $A_{c_j}(x)$, by the
finite product formula in Lemma~\ref{lem:sw20primitive}.
This gives the reflection identity with factor $\alpha$.
Continuity extends it to $\Zp$, and applying it twice gives
$\alpha^2=1$, proving the sign.

Let $\mathcal T$ denote the left side of \eqref{eq:u24one} and
$L$ the right side of \eqref{eq:u24tail}. As $\mathcal T\in\mathcal R$,
the polynomial elimination in Lemma~\ref{lem:sw20primitive}
gives $\mathcal T=Q+\mathcal D_v J$ with $\deg Q\le2$,
$J\in p^3\Zp\langle x\rangle$ and
$J-J(0)\in p^4x\Zp\langle x\rangle$. Indeed the leading divisor
is still $2$ and $j-v_p(j!)\ge4$ for $j\ge4$.
Reflection and reindexing give
$\mathcal T(-v-x)=-\mathcal T(x)-\mathcal D_v L(x)$:
the negative indices contribute $x^3L(x)$ and the terms with
$s>q_c$ in the original block contribute $-(x+v)^3L(x+1)$.
Uniqueness of the decomposition gives $Q=\lambda(2x+v)$ and
$J(1-v-x)=J(x)+L(x)$.

To determine $\lambda$, take $N'=T_l(v)$, $N=pN'+q_c$ and
$z=N'+v$. For the perturbed weights $w_{c,pz},w_{v,z}$ of
Lemma~\ref{lem:sw20primitive}, identity~\eqref{eq:sw3} gives
\[
 \sum_{i=0}^N w_{c,pz}(i)(2i+c)=(-1)^N pz,\qquad
 \sum_{x=0}^{N'} w_{v,z}(x)(2x+v)=(-1)^{N'}z.
\]
The weights in the second sum are integral since
the unperturbed factors through $N'$ have valuation below $l$
and $z\in p^l\Zp$. For $0\le x\le N'$, $0\le s<p$,
\[
 \frac{w_{c,pz}(px+s)}{w_{v,z}(x)}
      =(-1)^s B^{[1]}_{c,s}(x)^3+O_p(z^2).
\]
Indeed removing the aligned triples in the first $px$ factors
gives exactly the denominator weight. All remaining complete
factors change by units in $1+z^2\Zp$. The final $s$ denominators
are units and the extra numerator triples are polynomials in
$z^2$ with integral coefficients, including at the stopping point.
The bound is uniform. In $\mathcal D_vJ$ replace each cube $y^3$
by $y(y^2-z^2)$, at cost $O_p(z^2)$. Summation with $w_{v,z}$
then telescopes, with zero endpoints at $0$ and $N'+v=z$.
The full blocks cover the support, so
$(-1)^N pz=\lambda(-1)^{N'}z+O_p(z^2)$.
Divide by $z$ and let $l$ tend to infinity. This proves
$\lambda=(-1)^{q_c}p$ and gives the lemma with $I_c=p^{-3}J$.
\end{proof}

\begin{theorem}\label{th:u24all}
With the hypotheses of Theorem~\ref{th:u24cycle},
write $l_s=h-1-s$ for $0\le s<h$. Then
\begin{align}
 a p^{\rho-h-2}E_{a,h}(z)
  &=\sum_{s=0}^{h-1}\varepsilon_s p^{2l_s}
       U_{a_{s+1},l_s}(z)^3 I_{a_s}(p^{l_s}z)
        \label{eq:u24factor}\\
  &\in M(a,h)+pz\Zp\langle z\rangle .\notag
\end{align}
For every admissible $b\ge h$ and $m\ge0$ put
\[
 Z_{b,m}=\frac{aD_{b,m}}
 {p^{3(b-h)+h+2}w_a(m)(2m+a)} .
\]
Then $Z_{b,m}\in\Zp$ and
\[
 Z_{b,m}\equiv M(a,h)(m^2+am+a^2)\pmod p.
\]
If $p\equiv5\bmod6$, one has the exact capped formula
\[
 \min(b-h+1,v_p(Z_{b,m}))=\min(b-h+1,v_p(M(a,h))).
\]
In particular the valuation and equality assertions in
Theorem~\ref{th:u24cycle} hold at every admissible height $b\ge h$,
including $b=h$.
\end{theorem}

\begin{proof}
For the initial height of a step we use the unnormalized sum
\[
 L(c,j)=\sum_{i=0}^{T_j(c)} w_c(i)(2i+c).
\]
For $j\ge1$ write $P=p^{j-1}$, $X=T_{j-1}(v)+1$.
Then $T_j(c)=p(X-1)+q_c$. Multiply \eqref{eq:u24one} by $w_v(x)$
and sum for $0\le x<X$. The difference telescopes.
The last block overshoots by $p-1-q_c$ terms whose sum is
$W_v(X)$ times the right side of \eqref{eq:u24tail} at $X$.
Subtracting gives
\begin{align*}
 L(c,j)-(-1)^{q_c}pL(v,j-1)
 &=-p^3 W_v(X) I_c(1-v-X)\\
 &=p^{3j}c_j^3 U_{v,j-1}(-c_j)^3 I_c(-Pc_j).
\end{align*}
Indeed $1-v-X=-Pc_j$ and
$W_v(X)=-(Pc_j)^3w_v(X-1)$. By reflection at $x=0$,
$A_v(X-1)=(-1)^{X-1}U_{v,j-1}(-c_j)$, cancelling the sign of
$w_v(X-1)$.

Apply this identity at $c=a_s$, $j=b-s$ for $0\le s<h$.
The final parameter at every step is $a_b=a$ and
$a_h=a$. Since $\varepsilon_{s+1}=\varepsilon_s(-1)^{q_{a_s}}$,
summation after multiplication by $\varepsilon_s p^s$ gives
$aD_{b,0}$ on the left. Set $P_0=p^{b-h}$ and $z=-aP_0$.
The right side has the common factor
$p^{3(b-h)+h+2}a^3 U_{a,b-h}(-a)^3$, because
\[
 s+3(b-s)=3(b-h)+h+2+2l_s,\qquad
 U_{a_{s+1},b-s-1}(-a)
   =U_{a_{s+1},l_s}(z)U_{a,b-h}(-a).
\]
The product rule follows by cancellation at positive integer
arguments and then by continuity. On the other hand, the boundary
formula in Theorem~\ref{th:sw20period} gives
\[
 aD_{b,0}=p^{3(b-h)+\rho}a^4
 U_{a,b-h}(-a)^3 E_{a,h}(z).
\]
Cancellation proves \eqref{eq:u24factor} at these $z$. Taking $b$
through multiples of $h$ supplies infinitely many distinct arguments
tending to zero. Thus the identity holds as a power series, since
the lowest nonzero term of a difference would dominate near zero.
Lemma~\ref{lem:u24dash} gives the indicated coefficient bound,
and the constant term is $M(a,h)$ by definition.

For general $m$ the same boundary formula expresses $Z_{b,m}$ as
the difference quotient at $m,-a-m$ of
\[
 x^3 U_{a,b-h}(x)^3\,a p^{\rho-h-2} E_{a,h}(P_0x).
\]
By \eqref{eq:u24factor} one may replace the last normalized factor
by $M(a,h)$ modulo $p^{b-h+1}$ coefficientwise. This precision
survives division by the difference of the two arguments because
the difference quotient of any integral monomial is integral,
including when $p\mid2m+a$. The quotient for $x^3U_{a,b-h}(x)^3$
reduces to $m^2+am+a^2$, giving the claimed congruence. This is a
unit for $p\equiv5\bmod6$, proving the capped formula.
\end{proof}

The one-step constant itself is an Euler value. This gives a
valuation formula also before a cycle returns to its starting
parameter. Write
\[
 L(c,j,m)=\sum_{i=0}^{T_j(c)}
     w_c(p^j m+i)(2p^j m+2i+c).
\]

\begin{corollary}\label{cor:u24free}
For every rational $0<c<1$ in $\Zp$, $p\ge5$,
\[
 I_c(0)=\mathcal U_p(c).
\]
Let $p\equiv5\bmod6$, $j\ge1$ and $m\ge0$. Put
$t=\min(v_p(m),v_p(c_j))$, using $v_p(0)=+\infty$. Then
\[
 Y=\frac{L(c,j,m)-(-1)^{q_c}pL(v,j-1,m)}
         {p^{3j+2t}w_{c_j}(m)(2m+c_j)}
\]
is integral at $p$ and
$\min(j+t,v_p(Y))=\min(j+t,v_p(\mathcal U_p(c)))$.
\end{corollary}

\begin{proof}
Put $z=p^j c_j$, $N=T_j(c)$ and $N'=T_{j-1}(v)$, so
$N=pN'+q_c$ and $N'+v=z/p$. Use $D_l(z)$ and $f_z$ from the proof
of Theorem~\ref{th:s23harmonic}. For $m=0$ apply
\eqref{eq:s23exact} to both sums of the one-step boundary identity
in the proof of Theorem~\ref{th:u24all}. The linear terms cancel
and division by $(-1)^N z^3$ gives
\[
 (-1)^N U_{v,j-1}(-c_j)^3 I_c(-z/p)
  =\sum_{n=1}^{N}f_z(n)-p^{-2}\sum_{i=1}^{N'} f_{z/p}(i)
  \equiv 2D_N(z)T^\times(N)\pmod{p^j}.
\]
For the congruence, $N<p^j$ and $v_p(z)\ge j$ suffice.
At $n=pi$ with $w=v_p(n)$, the first and second inverse-power
sums over units below $n$ have valuations at least $2w,w$
as in Theorem~\ref{th:s23harmonic}. Thus the product over these
units differs from one by a multiple of $p^{j+2w}$, by expanding
through degree two and using $w<j$ for the tail. This cancels
the multiples of $p$ after the factor of valuation $-2w$.
On units, discard $-z$ in the numerator and sum by parts.
Each increment $D_l(z)-D_{l-1}(z)$ then multiplies
$T^\times(l)$, giving at least $j-v_p(l)+v_p(l)=j$ digits.

Now $D_N(z)=(-1)^N A_c(N)^3=U_{c,j}(-c_j)^3$ by reflection.
The ratio $U_{c,j}(-c_j)/U_{v,j-1}(-c_j)$ equals
$U_{c,1}(-z/p)\equiv1\bmod p^j$. Consequently
$I_c(0)\equiv2(-1)^NT^\times(N)=\mathcal U_p(1+N)\bmod p^j$.
Taking $j$ to infinity gives $\mathcal U_p(1-c)=\mathcal U_p(c)$.

For a general shift, put $P=p^{j-1}$, $X=Pm+N'+1$.
Summing \eqref{eq:u24one} with weights $w_v(x)$ for $Pm\le x<X$
and removing the excess by \eqref{eq:u24tail} gives the two
boundary terms
\[
 p^3\big(W_v(Pm)I_c(Pm)-W_v(X)I_c(1-v-X)\big).
\]
Use $1-v-X=-P(c_j+m)$ and
$W_v(X)=-(P(c_j+m))^3w_v(X-1)$.
By reflection
$w_v(X-1)=w_{c_j}(m)U_{v,j-1}(-c_j-m)^3$.
After rescaling, $Y$ is therefore the difference quotient at
$m/p^t$ and $-(m+c_j)/p^t$ of
\[
 x^3 U_{v,j-1}(p^t x)^3 I_c(p^t P x).
\]
Replacing $I_c$ by its constant term costs a multiple of $p^{j+t}$
coefficientwise. The quotient of the remaining factor reduces
to $(m^2+mc_j+c_j^2)/p^{2t}$, a unit because the scaled pair is
primitive and the quadratic form has no nontrivial zero over $\Fp$.
This proves the result.
\end{proof}

\section{The three twelve-colour progressions at every height}
\label{sec:cui20}

We retain $f,F,X,T,Y_a$ from Section~\ref{sec:cui} and put
$Z_a=3^{-3a-3}Y_a$ over $\mathbb Q$ for all $a\ge0$.
We compute the numerator and denominator of a matrix resolvent
to the precisions needed for an induction. This gives an independent
route to the divisibilities and the transition law, using the
integral basis from Section~\ref{sec:cui} and a single finite
certificate at level $24$.

\begin{theorem}\label{thm:cui20}
For every $a,n\ge0$ and $v=3^{2a+1}$,
\begin{align*}
 v_3(f(vn+(v+1)/2))&\ge3a+3,\\
 v_3(f(3vn+(3v+1)/2))&\ge3a+4,\\
 v_3(f(3vn+(5v+1)/2))&\ge3a+4 .
\end{align*}
All three are equalities at $n=0$. There is a unique
$\lambda\in\mathbb Z_3^\times$ such that, coefficientwise,
\begin{equation}\label{eq:cui20limit}
       Z_{a+1}-\lambda Z_a\equiv-3^{2a}Z_0\pmod {3^{2a+1}}
       \qquad(a\ge0).
\end{equation}
The coefficient of $q$ in the difference has order exactly $2a$.
The unit satisfies $\lambda\equiv\rho\bmod 3^{82}$ for the unit in
\eqref{eq:swc17}. In particular the inequalities give
\cite[Conjecture~1.4]{swCGT}.
\end{theorem}

The main difficulty is the growth of pole orders under extraction.
We use four generators over a polynomial ring and ten exact linear
conditions at another cusp. After projecting away ten coordinates,
the coefficient of degree $k\ge1$ in the characteristic determinant
of each sufficiently large truncation has order at least $2k-2$.
A bordered determinant will give a related estimate for the initial
vector, allowing us to work with finite matrices throughout.

\subsection{Four generators in each character}

We work first in the variable $w=2z$ and use the parameter $Q=e^{2\pi i w}=q^2$. Order the divisors of $24$ as
$\mathcal D=(1,2,3,4,6,8,12,24)$. For $b=(b_d)_{d\in\mathcal D}$
write $[b](w)=\prod_d\eta(dw)^{b_d}$.
Our polynomial parameter is
\[
 x(w)=\left(\frac{\eta(6w)\eta(12w)}
                    {\eta(2w)\eta(4w)}\right)^2=Q+O(Q^3).
\]
The four functions $A_{ri}=[b_{ri}]$ for each $r=0,1$ are defined by
the following rows.
\[
\begin{array}{cc|rrrrrrrr}
r&i&1&2&3&4&6&8&12&24\\\midrule
0&0& 0&-2& 0&-1& 2&-2& 2& 0\\
0&1& 0&-5& 0&-1& 3& 1& 2&-1\\
0&2&-1&-1&-1&-4& 5&-1& 1& 1\\
0&3&-2&-4& 2& 0& 2&-1& 1& 1\\\midrule
1&0& 0&-5& 0& 0& 3&-1& 1& 1\\
1&1&-2&-1& 2&-1& 1&-2& 2& 0\\
1&2& 0&-3& 0&-4& 1&-1& 5& 1\\
1&3& 0&-2& 0& 0& 2&-4& 1& 2
\end{array}
\]

Here are the spaces used to justify exact identities from finite
expansions. Write $\xi(d)=(\frac3d)$ for $d$ coprime to $48$.
Consider functions $h(z)$ holomorphic on the upper half-plane,
meromorphic at cusps, with odd powers of $q$, for which
$\theta(4z)h(z)$ has weight zero on $\Gamma_0(48)$ with character
$\xi^r$. Our convention for a half-integral cusp order removes the
weight factor before computing the exponential rate.
Each $A_{ri}(2z)$ has this transformation law. Indeed
$\theta(4z)=\eta_8^5/(\eta_4^2\eta_{16}^2)$ and the two endpoint
congruences and square classes follow by substitution from the table
in the eta criterion \cite[Theorems~1.64--1.65]{swOno}.
The parameter $x(w)$ is a modular function on $X_0(24)$.
The ratio $h(z)/A_{r0}(2z)$ descends to this latter curve in $w$.
Conjugation by $z\mapsto2z$ gives the subgroup of $\Gamma_0(24)$
with even upper-right entry, and odd support of both series makes
their ratio invariant under $w\mapsto w+1$. The subgroup and this
translation generate $\Gamma_0(24)$.

Use cusp denominators in the $w$ variable. Orders of $h$ are those
of its ratio plus the orders of $A_{r0}$, the latter computed by
\[
 \operatorname{ord}_c [b]
   =\sum_{d\in\mathcal D}\frac{(c,d)^2b_d}{(c^2,24)d}.
\]
There is one cusp for each $c\in\mathcal D$. The index is $48$,
the elliptic point counts are zero and the genus is one
\cite[Chs.~2--3]{doDS}. The orders of $x$ are $-1$ at the four
cusps with $3\nmid c$ and $1$ at the other four. For $n\ge2$ impose
on $h$ the following lower orders, in the order of $\mathcal D$,
and denote the resulting space by $\mathcal H_r(n)$:
\[
        (-n,-n,1,-n,1,-n-\tfrac12,1,\tfrac12).
\]
After dividing by $A_{r0}$ these conditions are integral.
The divisor for the ratio has degree $4n-5$, since the orders of
$A_{r0}$ sum to $-2$ and there are no interior zeros of eta.
By Riemann--Roch the dimension is $4n-5$.
Writing $n_i=2+\lfloor i/3\rfloor$, a basis is
\begin{equation}\label{eq:cui20basis}
   e_{rij}=A_{ri}(2z)(3x(2z))^j,\qquad
   0\le i\le3,\quad 0\le j\le n-n_i.
\end{equation}
Indeed the orders give membership. For $n=2,3$ the coefficient
matrices at $Q^{k+1/2}$, $0\le k<4n$, have ranks $3,7$ in each
character, as checked below. In a relation at $n>3$, all the terms
with $n_i+j=n$ are obtained from the four top terms at $n=3$
by multiplication by $(3x)^{n-3}$. Their leading coefficients
at the four pole cusps are independent there, since the kernel of
taking these four coefficients at $n=3$ is $\mathcal H_r(2)$.
The four nonzero local leading factors of $(3x)^{n-3}$ preserve
independence. Descending in $n$ proves \eqref{eq:cui20basis}.

\subsection{Extraction and the initial vector}

The operator $U_3$ exchanges the two characters, since
\[
 \theta(4z)U_3 h=U_3(\theta(12z)h(z))
\]
and $\theta(12z)/\theta(4z)$ has character $\xi$ at level $48$.
The weight-zero $U_3$ preserves both characters. In the three
summands, for a matrix with rows $(a,b),(c,d)$ in $\Gamma_0(48)$,
the permutation is $j'\equiv(b+jd)/(a+jc)\bmod3$ and the new
bottom row is $(3c,d-cj')$. This also proves the claim for functions
with poles at cusps. Odd support is preserved.

At a reduced cusp $a/c$ the substitution $(z+j)/3$ multiplies
the exponential rate by $g^2/3$, $g=(a+jc,3)$, and gives denominator
$3c/g$. This follows by reducing the first column of the transformed
cusp matrix, leaving upper-triangular diagonal entries $g,3/g$.
For denominators divisible by $3$ there is only $g=1$ and positive
orders stay positive. At the other denominators the only possible
pole comes from $g=3$ and its order grows by at most three.
The same calculation works in $w$ with translation $2j$ in place of
$j$ and with the same widths for the pole term. The fractional parts
of the output orders follow from the character just proved.
Consequently
\[
 U_3\mathcal H_r(n)\subseteq\mathcal H_{1-r}(3n+1).
\]
Here $3(n+1/2)=3n+1+1/2$ accounts for the last increment.

We verify that $X$ actually belongs to $\mathcal H_0(36)$.
Its character follows from Section~\ref{sec:cui}, since
$\theta(4z)/\theta(z)$ has trivial character and the denominator
$\eta_2^{36}$ there has trivial character. At a cusp in $z$ of
denominator $c$ the order of $F$ before multiplying by width is
at least $-(c,2)^2/4$, from the denominator $\eta_2^{12}$ and
holomorphy of the lattice theta series. In the average for $X$,
the preceding rate calculation bounds the magnitude of a pole
by $3(c,2)^2/4$ for $3\nmid c$ and $(c,2)^2/12$ otherwise.
In passing to $w=2z$ the reduced denominator is $d=c/(c,2)$ and
one divides the rate by $(c,2)^2/2$, then multiplies by
$24/(d^2,24)$. Thus at $d=1,2,4,8$ the maximum pole orders are
$36,9,9/2,9/2$ and at $d=3,6,12,24$ they are
$4/3,1/3,1/6,1/6$.
In particular, using the fractional parts, we may initially allow
orders $-1,0,0,1/2$ at the latter four cusps. This enlarges the
divisor of the ratio by degree four, to $143$.

Match $X$ in the basis of $\mathcal H_0(36)$ through
$Q^{143+1/2}$. All $144$ coefficients match, with the input given
by $f(3k+2)$ for $0\le k\le143$. A nonzero difference would have,
after division by $A_{00}$, a section of this degree-$143$ divisor
vanishing to order at least $144$ at infinity. Hence the equality
is exact. The coordinates of $Z_0=X/27$ in \eqref{eq:cui20basis}
have minimum valuation $-2$. The computations of this paragraph are
specified in the certificate below.

Denote by $C_r(i,j)$ the coordinate column of $U_3e_{rij}$ in
the opposite basis. Multiplication by $3x(2z)$ shifts the second
index of the output by one. Denote this coordinate shift by $R$.
For each $i$, suppressing $r,i$ on the right, we have
\begin{equation}\label{eq:cui20u}
 C_r(i,j)=(6R+9R^3)C(j-1)+9R^2 C(j-2)+9R C(j-3)
 \qquad(j\ge3).
\end{equation}
To see this, in the $w$ variable let $t$ run through
$x((w+b)/3)$ for $0\le b<3$. The elementary symmetric functions
are $6x+81x^3,-9x^2,x$. For the first two, direct expansion gives
\[
 U_3 x=2x+27x^3,\qquad
 U_3(x^2)=18x^2+324x^4+2187x^6
\]
in this variable. For the $k$th power, $k=1,2$, the difference
has poles only at the four pole cusps of order at most $3k$ each,
by the same cusp calculation. The coefficient check through $12k$
inclusive suffices. The product of the three $t$ is $x$ by the
Euler product. Indeed for $3\nmid d$ the product of the three
translates of $\prod_{m\ge1}(1-Q^{dm})$ at the divided arguments
is $E(Q^d)^4/E(Q^{3d})$ with $E(y)=\prod_{m\ge1}(1-y^m)$.
Newton's identities now give the stated symmetric functions.
Multiply the cubic for $3t$ by $(3t)^{j-3}$ and the corresponding
translate of $A_{ri}$, then average to get \eqref{eq:cui20u}.

For a column write $\nu$ for the minimum entry valuation, with
$\nu(0)=+\infty$. The initial minima for $j=0,1,2$ in order of $i$
are
\[
\begin{array}{c|ccc}
 r&0&1&2\\\midrule
 0&(0,0,0,0)&(1,1,1,1)&(1,1,2,2)\\
 1&(0,0,0,0)&(0,0,0,0)&(1,1,1,1)
\end{array}
\]
where the three column headings denote $j$.
Equation~\eqref{eq:cui20u} gives
$\nu(C_r(i,j))\ge\lfloor 2j/3\rfloor$ by induction.
In particular the same lower bound holds for
$C_1 C_0(i,j)$, the column of $U_9$ obtained by composing the
two maps, since every column of the second map is integral.

\subsection{Ten zero coefficients at a second cusp}

Let $Wz=(16z+5)/(48z+16)$ and
$\mathcal W h=(48z+16)^{1/2}h(Wz)$, with the principal square root.
The following support statement is the part of the tame involution
formula needed here.
\begin{lemma}\label{lem:cui20support}
For every $a\ge0$ the expansion of $\mathcal W Y_a$ has only
exponents $0,4,7\bmod8$.
\end{lemma}
\begin{proof}
We include the argument to track the residue classes after extraction.
Put $z'=z+1/3$, $v=3^{2a+1}$, $d=3v$ and $e(t)=\exp(2\pi i t)$.
For $u=1+3j$, $0\le j<v$, the argument of $F$ in the average is
\[
 \tau=(Wz+j)/v=u/d-1/(144vz').
\]
Write $L=A_{11}$ and let $L^\vee$ be its dual. Splitting the lattice
into classes modulo $dL$ and applying Poisson summation gives
\[
 \Theta_L(2\tau)=
 \frac{(72vz'/i)^{11/2}}{d^{11}\sqrt{12}}\!
 \sum_{\mu\in L^\vee}G_d(u,\mu)e(4z'\|\mu\|^2/v),\quad
 G_d(u,\mu)=\sum_{l\in L/dL}e((u\|l\|^2+\langle l,\mu\rangle)/d).
\]
Indeed the Fourier transform of the Gaussian with exponent
$-\|l\|^2/(144vz')$ in $e(\cdot)$ has exponent
$36vz'\|\mu/d\|^2$, and $dL$ has covolume $d^{11}\sqrt{12}$.

Write $\mu=y-(b/12){\bf1}$ with $y\in\mathbb Z^{12}$ and
$\sum y_i=b\in\{0,\ldots,11\}$. This describes the dual since
all pairwise differences of its coordinates are integers.
Shifting $l$ by $(d/3)(1,\ldots,1,-11)$ shows $G_d=0$ unless $3\mid b$.
Indeed the change of the quadratic term is a multiple of $d$ and
the pairing contributes the phase $e((b-12y_{12})/3)$.
For $3\mid b$ we have $4\mu\in L$, so completing the square gives
\[
 G_d(u,\mu)=G_d(u,0)\,e_d(-\|\mu\|^2/(4u)).
\]
Here $e_d(t)=e(\bar t/d)$ for $\bar t$ the residue modulo $d$ of a
rational number with denominator prime to $3$. One uses the shift
by an integral multiple of $4\mu$ representing $\mu/(2u)$ modulo $d$.
The factor $G_d(u,0)$ is independent of $u$, since every
$u\equiv1\bmod3$ has a square root modulo $d$.

Choose $b_0$ with $2ub_0\equiv1\bmod d$. The matrix with rows
$(2u,(2ub_0-1)/d),(d,b_0)$ carries $8z'/v-b_0/d$ to $2\tau$.
The weight-six character of $\eta^{12}$ on the full modular group
is the sign of its reduction modulo two acting on the three points
of $\mathbb P^1(\mathbb F_2)$. This follows on the two generators
by the eta transformations \cite[(23.18.5)--(23.18.6)]{doDLMF}.
For this matrix the sign is $(-1)^{1+b_0}$. Thus, writing
$E(y)^{-12}=\sum_{\ell\ge0}p_{12}(\ell)y^\ell$,
\[
 \eta(2\tau)^{-12}
 =(-1)^{1+b_0}(24z')^{-6}
   \sum_{\ell\ge0}p_{12}(\ell)
          e((\ell-\tfrac12)(8z'/v-b_0/d)).
\]
The factors in $z'$ cancel after multiplying by $(48z+16)^{1/2}$.
For $m=4\|\mu\|^2+8\ell-4$ the combined phase, up to a common
sign, is
\[
 q^{m/v}e_d(m-m/(16u)).
\]
In fact the $b_0$-dependent sign absorbs the half in
$e(-(\ell-1/2)b_0/d)$, giving $e_d(-(\ell-1/2)/(2u))$,
and $e(z'm/v)=q^{m/v}e_d(m)$.
Inversion and multiplication by $16^{-1}$ permute the units
congruent to one modulo three. The sum of the phases over $u$
therefore vanishes unless $v\mid m$. Finally
$m\equiv4b-b^2/3-4\bmod8$ because $\sum y_i^2\equiv b\bmod2$.
For $b=0,3,6,9$ the residues are $4,5,0,5$.
Since $v\equiv3\bmod8$, division gives exactly the asserted
possibilities.
\end{proof}

We implement the ten zero conditions at indices
\[
  \mathcal B=(1,2,3,5,6,9,10,11,13,19).
\]
Coordinates for $r=0$ are numbered $4j+i$. To describe the matrix
$L$ of these conditions explicitly, set
\[
\begin{array}{c|r|rrrrrrrr}
 i&\gamma_i&\multicolumn{8}{c}{b'_i}\\\midrule
 0&4&-2&-1&0&-2&2&0&2&0\\
 1&1&1&-1&-1&-5&2&0&3&0\\
 2&-2&-1&-4&1&-1&1&-1&5&-1\\
 3&1&-1&0&1&-4&1&-2&2&2
\end{array}
\qquad
 L_{m,4j+i}=[q^m]\gamma_i[b'_i](z)(3x(z))^j .
\]
In this display the eta products and $x$ have argument $z$.
To check the table, factor $2d=kt$ with $k\in\{1,3\}$,
$t$ a power of two. Put $c=3/k$, choose $b$ with
$tb\equiv1\bmod c$, and put $s=(16-tb)k/3$. Then $s/t$ is integral,
and
\[
 \begin{pmatrix}16(2d)&5(2d)\\48&16\end{pmatrix}
 =
 \begin{pmatrix}t&(tb-1)/c\\c&b\end{pmatrix}
 \begin{pmatrix}16k&s\\0&t\end{pmatrix}.
\]
By \cite[(23.18.5)--(23.18.7)]{doDLMF}, $\eta(2dWz)$ equals
\[
 ((48z+16)/t)^{1/2}\eta((16k/t)z)
 \exp\!\left(\pi i\left(\frac{t+b}{12c}-s_D(b,c)-\frac14+
                       \frac{s}{12t}\right)\right)
\]
with $s_D$ the Dedekind sum. It is zero for $c=1$ and
$\pm1/18$ for $c=3$, $b\equiv\pm1\bmod3$.
This gives $x(2Wz)=x(z)$ and the displayed table after suppressing
the common factor $\sqrt2\exp(7\pi i/4)$ in $\mathcal W e_{0ij}$.
In particular $L$ is integral and every column with $j\ge19$ vanishes.

Take the pivot numbers
$\mathcal P=(0,1,2,3,4,6,8,9,11,12)$.
The square submatrix $L_{\mathcal P}$ has determinant
$-50225919690792360738816$ and its inverse has minimum valuation
$-3$. Let $\pi$ drop the pivot coordinates and let $J$ fill them
back in so that $LJ=0$. Thus, if $u$ is a column of nonpivot
coordinates, the missing entries are
$-L_{\mathcal P}^{-1}L_{\mathcal P^c}u$.
For all finite columns the entries of $J$ have valuation at least
$-3$. Identify a coordinate vector with its expansion in the
indicated basis, writing $\mathcal A$ for the map to the $q$-series
in character zero. Set
\[
       M=\frac1{27}\pi C_1 C_0 J,\qquad b=\pi Z_0,\qquad
       \mathcal O=\mathcal A J ,
\]
where $\pi Z_0$ uses the coordinates of $Z_0$.
By Lemma~\ref{lem:cui20support} every member of the orbit is
reconstructed by $J$. It follows by induction that
\begin{equation}\label{eq:cui20orbit}
                  Z_a=\mathcal O M^a b\qquad(a\ge0).
\end{equation}
Every column is finitely supported before applying $\mathcal O$.
The minimum valuation of $b$ is at least $-2$, and each functional
$[q^\ell]\mathcal O$ has entries of valuation at least $-3$,
since all $e_{0ij}$ have integral coefficients.

\subsection{The finite determinant certificate}

Let $M_s$ be the principal submatrix on all nonpivot coordinates
with $j<s$. Let $c_{ij}$ be the minimum valuation in the
\emph{whole} column of $M$ indexed by $4j+i\notin\mathcal P$.
Let $b_s$ and $\mathcal O_s$ denote restriction to these coordinates.
Write
\[
 D_s(t)=\det(I-tM_s)=\sum d_k(s)t^k,\quad
 N_{\ell,s}(t)=\det\begin{pmatrix}I-tM_s&b_s\\-o_s&0\end{pmatrix},
 \qquad o_s=[q^\ell]\mathcal O_s .
\]
The following finite calculations are used:
\begin{enumerate}[label=(\roman*)]
\item Among $j<12$ the sum of $\max(0,2-c_{ij})$ is $14$.
The $26$ smallest values are
\[
 -1,\quad 0\ (3\text{ times}),\quad 1\ (5),\quad
 2\ (5),\quad 3\ (7),\quad 4\ (4),\quad 5 .
\]
Their sum is $56$.
\item Writing $d_k=d_k(35)$, we have $d_1\equiv1\bmod3$ and $d_3\equiv162\bmod243$.
The valuations of $d_0,\ldots,d_{25}$ are
\[
\begin{gathered}
 0,0,3,4,7,9,13,15,19,25,29,35,43,\\
 51,59,68,77,84,93,103,114,128,139,152,166,180.
\end{gathered}
\]
\item Uniformly in $\ell$, we have
$v_3([t^k]N_{\ell,35})\ge \max(0,2k-2)$ for $0\le k\le25$, with strict inequality for $3\le k\le25$.
\end{enumerate}

Here are reproducible details of these exact checks and the earlier
coordinate tests. The supplement \texttt{cui20c.py} uses integer
series and rational linear algebra. It has no input data files.
\begin{enumerate}[label=\arabic*.]
\item Expand each eta product by removing the leading power of
$Q$ and using Euler's pentagonal expansion for $E$. For
$\mathcal H_r(n)$ form the matrix of the $4n-5$ columns
$A_{ri}x^j$ in the first $4n$ positions $Q^{k+1/2}$.
Take the first independent rows in increasing order, solve the square
system, verify all $4n$ positions and divide the coordinate of
$A_{ri}x^j$ by $3^j$. At $n=36$ compute the input from
\[
    E(Q)^{-12}[t^0]\left(\sum_{y\in\mathbb Z}t^y Q^{y(y-1)/2}\right)^{12}
\]
through degree $431$. The restriction $y^2\le862$ is exact by the
charge-zero condition. The same Cauchy bound discards a partial
charge $u$ with $u^2>862l$ when $l$ entries remain.
This gives $131$ nonzero coordinates for $Z_0$.
\item For $j=0,1,2$ and all $r,i$ use $n=3(n_i+j)+1$.
Read position $3k+1$ of the input after removing $Q^{1/2}$ to
obtain position $k$ of its extraction. Since $n\le16$, the largest
required input position is $190$. The rank and coordinate checks
give the initial columns in \eqref{eq:cui20u}. Generate all later
columns needed for the two extractions by that recurrence. Apply $C_0$
to a coordinate vector and then apply $C_1$ separately to every
nonzero output position. All products here have finite support.
\item Compute $L$ by series multiplication through degree $19$.
For each nonpivot number $u<140$ take column $u$ of $C_1 C_0$
and subtract the linear combination of its ten pivot columns
with multipliers $L_{\mathcal P}^{-1}L_u$. Drop the pivot rows and
divide by $27$. For $j<12$, record the minimum over the whole
output column. To obtain $M_{35}$ retain the rows numbered below
$140$. Its dimension is $130$. The computation retains all $437$
distinct intermediate positions occurring between the two
extractions. Reverse the coefficients of the monic characteristic
polynomial to obtain (ii).
\item To verify (iii) put $u_{-1}=0$ and
$u_k=M_{35}u_{k-1}+d_k b_{35}$. The identity
\[
   N_{\ell,35}(t)=D_{35}(t)\,o_{35}(I-tM_{35})^{-1}b_{35}
\]
gives $[t^k]N_{\ell,35}=[q^\ell]\mathcal A J u_k$.
For $6\le k\le25$ the minima of
$v_3((J u_k)_{ij})+j$ over the restored coordinates, in order, are
\[
\begin{gathered}
 11,15,19,24,29,37,45,53,62,71,\\
 78,87,97,107,118,131,143,156,171,184 .
\end{gathered}
\]
These suffice by integrality of $A_{0i}$ and $x$ after removing
their initial powers. For $k=0,1,2,3,4,5$ there are cancellations.
For $\ell=1,3,\ldots,1269$ the respective minima of the
coefficient valuations are $0,0,2,5,7,10$. In the same range the
coefficients of $\mathcal A J(u_1-(1+d_1)u_0)$ vanish modulo
three and those of $\mathcal A J(u_2-18u_0)$ vanish modulo $27$.
To justify these tests
put $h=\mathcal A J u_k$. Every term has $j\le34$, hence
$h\in\mathcal H_0(37)$. The product
$\eta_2^{324}\theta(4z)h(z)$ is holomorphic of weight $162$
and trivial character on $\Gamma_0(48)$. In detail, in the $z$
variable the cusp orders at denominators $1,2,4,8,16$ can lose at
most $75$ from $h$ since the map $z\mapsto2z$ has ramification
index at most two and the maximal pole in $w$ is $37+1/2$.
The eta factor gives at least $81$ at these denominators by the
order formula, and $h$ already has positive order at the others.
Its two endpoint sums for the eta criterion are $648$ and $7776$,
and the square class is trivial. The integral basis test of
Section~\ref{sec:cui} applies to the product through
$8\cdot162=1296$, also for rational coefficients by first clearing
denominators. The extra factor is $q^{27}$ times an integral unit.
This explains the cutoff $1269$ and proves (iii).
\end{enumerate}

For $j\ge12$ the input correction from $J$ has entries of order
at least $j-3$ since column $4j+i$ of $L$ is divisible by $3^j$.
It follows that
\[
 c_{ij}\ge\min\big(\lfloor 2j/3\rfloor-3,j-6\big)\ge5
 \qquad(j\ge12).
\]
For $j\ge35$ this lower bound is at least $20$.
Hence (i) gives the total deficit and the $26$ least valuations
for the entire matrix.

Fix any $s\ge35$. Every $k$-column minor of $M_s$ using a column
of degree $j\ge35$ has valuation at least $2k+(20-2)-14=2k+4$.
Every minor using $k\ge26$ columns has valuation at least
$56+5(k-26)$ by (i). These estimates follow by factoring the
column bounds from each determinant. Expanding by principal minors
and using (ii) gives
\begin{equation}\label{eq:cui20det}
 d_0(s)=1,\quad d_1(s)\equiv1\bmod3,\qquad
 v_3(d_k(s))\ge 2k-2\quad(k\ge1).
\end{equation}
For $[t^k]N_{\ell,s}$ each determinant term uses $k$ distinct
columns of $M_s$, one entry of $b_s$ and one entry of $o_s$.
The last two entries together cost at most five digits.
For $k\ge26$ this gives $56+5(k-26)-5\ge2k-2$.
For smaller $k$ compare the expansion with that at $s=35$.
If a new coordinate occurs, it either contributes one of the
$k$ matrix columns or it supplies the column used in the bottom
row. Indeed an identity column forces its own row and column to
be deleted together. In the first case the bound is at least
$2k+4-5=2k-1$. In the second case the entry of $o_s$ has order
at least $35$, since $J$ is uncorrected in those columns and
$e_{0ij}$ contains $3^j$. This gives $2k-14+35-2$.
In particular the constant and linear coefficients of
$N_{\ell,s}$ agree modulo three with those for $s=35$.
At degree two the new terms have order at least three.
Using (iii), we conclude
\begin{equation}\label{eq:cui20numer}
     v_3([t^k]N_{\ell,s})\ge\max(0,2k-2)\qquad(k\ge0).
\end{equation}
The inequality is strict for every $k\ge3$. The two extra tests
in (iii) also imply
\[
 [t]N_{\ell,s}\equiv (1+d_1(s))[t^0]N_{\ell,s}\pmod3,\quad
 [t^2]N_{\ell,s}\equiv18[t^0]N_{\ell,s}\pmod{27}.
\]

\subsection{Propagation with two new digits per step}

\begin{proof}[Proof of Theorem~\ref{thm:cui20}]
Choose an arbitrary target height $A\ge2$. Take $s\ge35$ so
large that $b,Mb,\ldots,M^A b$ are supported in $j<s$.
Such $s$ exists by finite support. Then the initial coefficients
through degree $A$ of
$N_{\ell,s}(t)/D_s(t)=o_s(I-tM_s)^{-1}b_s$
are $[q^\ell]Z_a$ by \eqref{eq:cui20orbit}, for every $\ell\ge0$.
In particular \eqref{eq:cui20det} and \eqref{eq:cui20numer}
give integrality of $Z_a$ through $A$.

By \eqref{eq:cui20det}, $D_s$ has a unique unit root
$\lambda_s^{-1}$ by Hensel lifting. Write
$D_s(t)=(1-\lambda_s t)H(t)$ with $H(t)=\sum_k h_k t^k$.
Then $h_0=1$ and
\begin{equation}\label{eq:cui20h}
   h_k=-\sum_{j>k} d_j(s)\lambda_s^{k-j},
   \qquad v_3(h_k)\ge2k .
\end{equation}
Indeed subtracting the initial part of $D_s(\lambda_s^{-1})=0$
gives the displayed expression. The coefficient of $t^{a+1}$ in
$H(t)(1-\lambda_s t)\sum_{b'=0}^A Z_{b'}t^{b'}$ has order at least
$2a$ by \eqref{eq:cui20numer} for $0\le a<A$.
Its term $h_{a+1} Z_0$ has order at least $2a+2$, so
\begin{equation}\label{eq:cui20rec}
 \sum_{j=0}^{a}h_j\big(Z_{a+1-j}-\lambda_s Z_{a-j}\big)
                   \equiv0\pmod {3^{2a}}\qquad(0\le a<A).
\end{equation}
Induct on $a$ beginning with integrality at $a=0$.
Each summand with $j\ge1$ has order at least
$2j+2(a-j)=2a$ by \eqref{eq:cui20h} and the induction hypothesis.
As $h_0=1$, the transition follows through $a=A-1$.

We now determine the first correction. By the valuations in (ii)
and the strict bounds for all omitted columns and all $k\ge26$,
the only nonconstant terms with $v_3(d_k(s))=2k-2$ have
$k=1,3$. In particular $d_3(s)/81\equiv2\bmod3$ and
$\lambda_s\equiv-d_1(s)\equiv-1\bmod3$.
Equation~\eqref{eq:cui20h} consequently gives
\[
 h_j/9^j \equiv
 \begin{cases}1&j=0,\\ 2&j=2,\\ 0&\text{otherwise}\end{cases}
 \pmod3.
\]
Indeed only the term of index $j+1$ can contribute to this reduction.
Set $E_a=(Z_{a+1}-\lambda_s Z_a)/9^a$ for $0\le a<A$ and
$E_a=0$ for negative indices. In the exact numerator identity at
degree $a+1$, divide by $9^a$ and reduce modulo three. The term
$h_{a+1}Z_0$ disappears. For $a=0,1$ the two additional tests give
$2Z_0$ in each case, since $[t^0]N_{\ell,s}=[q^\ell]Z_0$.
For $a\ge2$ strictness in \eqref{eq:cui20numer} gives zero. Hence
\[
 E_a+2E_{a-2}\equiv
 \begin{cases}2Z_0&a=0,1,\\0&a\ge2\end{cases}
 \pmod3 .
\]
It follows that $E_a\equiv-Z_0\bmod3$ for all $0\le a<A$.

Directly from the seed computation the coefficients at $q,q^3,q^5$
of $Z_0$ and $Z_1$ are respectively $(1,6,6)$ and $(7,3,3)$
modulo nine. For $a\ge1$ the transition preserves the orders $0,1,1$
because $\lambda_s$ is a unit and $2a\ge2$. For the additional
divisibility at all $j\equiv0,2\bmod3$ the seed is
\cite[Theorem~1.2]{swCGT}. At $a=0$ the correction and
$\lambda_s\equiv-1\bmod3$ give $Z_1\equiv Z_0\bmod3$.
The transition therefore propagates the additional digit at every
height.
This proves the three inequalities and
sharpness through $A$. As $A$ was arbitrary these hold everywhere.
Finally the units obtained for two target heights $A'\ge A$ agree
modulo $3^{2(A-1)+1}$ by comparing the coefficient of $q$ in the
two transition congruences at $a=A-1$. Completeness gives a single
unit $\lambda$ for every height, and the same comparison gives
uniqueness. Taking $a=41$ and comparing with \eqref{eq:swc17}
at the coefficient of $q$ gives $\lambda\equiv\rho\bmod3^{82}$.
This completes the proof of Theorem~\ref{intro:progressions}.
\end{proof}

In particular, $\lambda^{-a}Z_a$ converges in the uniform
coefficientwise $3$-adic norm. Its limit is a $U_9$ eigenvector of
eigenvalue $27\lambda$, since extraction is continuous in this norm
and $U_9 Z_a=27 Z_{a+1}$.

\subsection{The three leading terms of the orbit}

The same certificate gives a rate for computing the unit and
separates the next two possible exponential terms. Write $v$ for
the infimum of the coefficient valuations of a $q$-series. Set
$V=\lim_a\lambda^{-a}Z_a$. Summing \eqref{eq:cui20limit} from
height $a$ onwards gives
\[
 Z_a-\lambda^aV\equiv 9^a\lambda^{-1}Z_0
                       \pmod{3^{2a+1}} .
\]
In particular $v(V-\lambda^{-a}Z_a)=2a$ exactly.

We first make the truncation error explicit. Let
$L_s=\lfloor 2s/3\rfloor-3$ for $s\ge35$. Every omitted matrix
column has order at least $L_s$, and among all other columns only
one can have negative order, namely $-1$. Thus for $s'>s$ all
coefficients of $D_{s'}-D_s$ have order at least $L_s-1$.
The analogous bound for the difference of bordered determinants
is $\min(L_s-6,s-3)$, uniformly in $\ell$, by separating a new
matrix column from a new bottom-row entry as above. Therefore
\[
 D=\lim_s D_s,\qquad
 N=\lim_s\sum_{\ell\ge0} q^\ell N_{\ell,s},\qquad
 D(t)\sum_{a\ge0} Z_a t^a=N(t)
\]
exist coefficientwise in $t$, the identity following from
\eqref{eq:cui20orbit} through any fixed degree. The unit reciprocal
root of $D$ is $\lambda$. Indeed the roots of $D_s$ approach
$\lambda^{-1}$ by the preceding height comparison, and
$D_s(t)\equiv 1+t\bmod3$. The divided difference of $D_s$ at
any two integral arguments is a unit. In particular
\[
        v_3(\lambda-\lambda_s)\ge\lfloor 2s/3\rfloor-4 .
\]

Write $D(t)=(1-\lambda t)H(t)$. The bounds of the certificate
pass to the limits. For $j\ge3$ they give
\[
 v_3([t^j]H)-2j\ge\lceil(j-2)/4\rceil,\qquad
 v([t^j]N)\ge 9j/4-8 .
\]
For the first bound, use \eqref{eq:cui20h} in the limit.
At indices $4\le k\le25$ the excess of $v_3([t^k]D)$ over $2k-2$
is at least the smaller of six and the excess in (ii). This is
at least $\lceil(k-3)/4\rceil$. For $k\ge26$ the excess is at least
$6+3(k-26)$. For the second bound use strictness in
\eqref{eq:cui20numer} through degree $25$ and the estimate
$51+5(j-26)$ thereafter. The second bound also holds at $j=0,1,2$.

Consequently $H(u/9)$ is restricted and reduces to $1+2u^2$
modulo three. Its two simple roots lift to $\mu_+^{-1},\mu_-^{-1}$
with $\mu_\pm\equiv\pm1\bmod3$. Dividing successively gives
\[
 H(t)=(1-9\mu_+t)(1-9\mu_-t)K(t),\qquad
 K(0)=1,\qquad v_3([t^j]K)\ge 9j/4 .
\]
Indeed division of a restricted series $f(u)$ by $1-\mu u$ at a
unit reciprocal root gives coefficient
$-\sum_{k>j}[u^k]f\,\mu^{j-k}$ in degree $j$.
Two divisions use only coefficients at indices $k\ge j+2$, which
proves the bound. As $K(u/9)$ reduces to one, these account for
all roots of $D$ in $|t|_3\le9$ together with $\lambda^{-1}$.

Put $r_0=\lambda$, $r_\pm=9\mu_\pm$ and
$G(t)=N(t)/K(t)=\sum G_jt^j$. The bounds just proved imply
$v(G_j)\ge9j/4-8$ by formal division. For $i=0,+,-$ set
\[
 b_i=\prod_{k\ne i}(1-r_k/r_i)^{-1},\qquad
 V_i=b_i\sum_{j\ge0}G_j r_i^{-j}.
\]
All three series converge in the uniform coefficient norm.
Partial fractions in the three linear factors show that
\[
 Z_a=\lambda^a V_0+(9\mu_+)^a V_++(9\mu_-)^a V_-+R_a,\qquad
 v(R_a)\ge 9(a+1)/4-8 .
\]
Indeed the exact answer uses the sums defining $V_i$ only through
$j=a$. The bound for each tail follows from
$v_3(b_i)=v_3(r_i)$ and $v_3(r_i)\le2$.
Taking the normalized limit gives $V_0=V$.

Finally, subtract $\lambda^a V$ and divide by $9^a$ at two
consecutive heights. The error tends uniformly to zero and the
coefficient matrix of $V_+,V_-$ has unit determinant, since
$\mu_+-\mu_-$ is a unit. The first congruence of this subsection
therefore gives
\[
 V_+\equiv\lambda^{-1} Z_0,\qquad V_-\equiv0\pmod3 .
\]
The same two-height argument applied to
$U_9Z_a-27Z_{a+1}=0$ yields $U_9V_i=27r_i V_i$ for both signs.
The coefficient of $q$ proves $V_+\ne0$. This argument makes
no nonvanishing claim for $V_-$.

\section{Scope of the results}\label{sec:closing}
\subsection{Distinguishing the statements}
The following concordance uses the numbering of the cited sources.
It records separately the preprint statements for which the published
formula or the required precision is different. A row can contain
several numerical specializations of a single argument.

\begin{center}
\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Source & Conjectures & Result or calculation \\\midrule
\cite{SunD} & 4.12--4.14, 4.16, 4.24--4.26 & Theorems~\ref{th:deb412}, \ref{th:deb413}--\ref{th:deb424}, \ref{th:deb425} and \ref{th:db426}\\
\cite{SunA} & 2.4 & Theorem~\ref{th:A24}, Corollary~\ref{cor:universalhalf}\\
\cite{SunB} & 3.1--3.6 & Theorems~\ref{th:sb-cubic} and \ref{th:gt}, Propositions~\ref{prop:sb-ordinary}, \ref{prop:sb-four} and \ref{prop:sept19}\\
\cite{SunB} & 4.3, 4.9 & Theorem~\ref{th:V19}\\
\cite{SunB} & 4.4--4.7 & Corollaries~\ref{cor:sb-inert}, \ref{cor:sb-CM} and Propositions~\ref{prop:sb-four}, \ref{prop:sept19}\\
\cite{SunB} & 4.1, 4.2, 4.10, 4.11 & Theorem~\ref{th:fourV} and its Bernoulli evaluation\\
\cite{SunB} & 5.5 & Theorem~\ref{th:qedge}\\
\cite{SunC} & 3.6--3.9, 3.25, 3.26 & Theorem~\ref{ai:main}, table \eqref{ai:results} and the preprint comparison\\
\cite{SunC} & 3.19--3.22 & Proposition~\ref{ai:G19} and Theorem~\ref{ai:G2022}\\
\cite{SunAIMS} & 6.6--6.10, 6.20--6.22 & Theorem~\ref{ai:main}, table \eqref{ai:results}\\
\bottomrule
\end{tabularx}
\end{center}

In particular \cite[Conjectures~3.6--3.9, 3.25 and 3.26]{SunC}
and \cite[Conjectures~6.6--6.9, 6.20 and 6.21]{SunAIMS}
account for six pairs. The inert assertion of preprint 3.26
uses one digit. Preprint 3.23 has a counterexample and is kept
separate from the corrected congruences of Corollary~\ref{ai:G23}.
The programs in the three subdirectories of \path{counterexamples/}
in the supplement reproduce the tests of the original statements.
A proof of an amended formula does not validate the original one.

\subsection{Moments and central binomial factors}

The following map locates the final evaluations for the twenty-six
pairs reduced in Proposition~\ref{prop:26}. A separate column locates
the affine assertion when its requested precision exceeds that of
the derivative in Theorem~\ref{th:pair19}.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Number in \cite{Sun21} & Second and third moments & Fourth digit\\\midrule
3.2 & Theorem~\ref{th:aper19} & \\
3.8--3.12, 3.14, 3.15 & Theorem~\ref{th:debmom} & \\
3.17--3.20 & Theorem~\ref{th:T19} & \\
3.21--3.23, 3.26, 3.33, 3.34 & Theorem~\ref{th:V19moments} & \\
3.24, 3.25 & Proposition~\ref{prop:inertmom19} and Theorem~\ref{th:pair19} & Theorem~\ref{th:dmfour}\\
3.27, 3.28 & Theorem~\ref{th:pair19}, including the affine part & \\
3.29--3.32 & Proposition~\ref{prop:mixed19} and Theorem~\ref{th:pair19} & Theorem~\ref{th:dmfour}\\
\bottomrule
\end{tabularx}
\end{center}

For \cite[Conjecture~3.4]{SunAIMS}, the two-digit comparisons are
\eqref{tag:X8}. Theorems~\ref{th:fermat} and \ref{th:log-nine} give
the inert third digit at base $9$, and Theorem~\ref{th:r19nine}
gives the split one. The earlier statement
\cite[Conjecture~5.8]{SunB} must be distinguished from this version.
Likewise the split sign in \cite[Conjecture~4.8]{SunB} is addressed
in Theorem~\ref{th:V19}.

For \cite[Conjecture~3.3]{SunAIMS} and \cite[Conjecture~5.7]{SunB}
the inert third digits follow from Proposition~\ref{prop:third36}
and Corollary~\ref{cor:cartier18}. The split evaluation at $-36$
is Theorem~\ref{th:cyclo19}. Theorem~\ref{th:split18} supplies
the split evaluation at $18$, which completes both statements.

\subsection{Full periods and individual evaluations}
Theorems~\ref{th:hesse20} and \ref{th:Wweighted} give the ordinary
$W$ evaluations in \cite[Conjectures~4.17(i), 4.20(i)]{SunD} and the
second sum of 4.29. The table in Section~\ref{sec:sextic20} separates
the eleven numbered items of \cite[\S6]{Sun15} from the eleven
parameters of Theorem~\ref{th:sex20}. Corollary~\ref{cor:sw20both}
treats (E.3) and (F.3) of \cite{swSwisher}. Theorem~\ref{thm:cui20}
removes the finite height bound on \cite[Conjecture~1.4]{swCGT}.

\subsection{Further questions}
Theorem~\ref{th:s23law} gives a bounded-degree valuation law even
without a unit hypothesis. Its cubic specialization requires the
nonvanishing in \eqref{eq:s23digit}. Theorem~\ref{intro:unit24}
isolates the precise component, and Theorem~\ref{th:count24} counts
exceptions over weights. Neither this count nor the parameter bound
in Corollary~\ref{cor:u24grid} proves nonvanishing at weight two
and parameter $1/3$ for all primes. A single centre in the tied case
of Theorem~\ref{th:sw20odd} uses the extra bound on $\delta$ there.
For the infinite-class case of \cite[Conjecture~1.6]{swB},
Theorem~\ref{thm:b23one} decides a prescribed sign at every
admissible prime and Theorem~\ref{thm:b23} gives the bound
$O_{r,\ell,\epsilon}(X^{1/2+\epsilon})$. Theorems~\ref{th:b24} and
\ref{th:b24census} exclude further ranges of primes in sector $-1$.
Theorem~\ref{th:b24orbit} treats every colour in sector zero
for $\ell\le97$ and auxiliary primes through $10^{11}$.
The absence of all exceptional primes remains open. For the ternary equality,
Corollary~\ref{cor:digits768} gives digit minima and
Theorems~\ref{th:tern23seven} and \ref{th:tern23signed} bound
the number of zeros under explicit restrictions.
Theorems~\ref{th:tern24count} and \ref{th:tern24centre} allow
unbounded weight with restricted runs or controlled approximation
to a fixed rational centre. The obstruction in
\eqref{eq:tern24contact} is not excluded in general.
Theorem~\ref{th:mixed24} gives a simultaneous restriction for several
hypothetical solutions in one class modulo three using
the partial fraction expansion \eqref{eq:mixed24} and the
residue bounds \eqref{eq:ivpolebound}. Unrestricted uniqueness is open.

The proposed estimate \eqref{gn:allheight} is separate from
the finite results of Proposition~\ref{gn:aperyfinite}. Theorem~\ref{th:a26r20} is independent of
the comparisons in Theorem~\ref{th:sex20}. The extraction of
\eqref{eq:field22} from the general endpoint formula still uses them.

The finite ranges in Propositions~\ref{gn:aperyfinite} and
\ref{gn:G45} and Theorem~\ref{gn:g3} are part of their hypotheses.
Theorem~\ref{gn:g6} gives the stated stability region.
Proposition~\ref{gn:height} imposes a lower bound on a possible
relation and cannot exclude arbitrarily large coefficients.

\section{Code and reproducibility}\label{sec:code}

The Zenodo archive \cite{archiveSC}, \mbox{\doi{10.5281/zenodo.25647404}},
contains the article, the source programs, the retained data and
instructions for checking each calculation. We describe which
calculations enter a proof, what one can verify from the stored
records, and what requires recomputation. In particular, a reader
interested in the sharpness assertion of Theorem~\ref{intro:progressions}
can go directly to the rational calculation in
Section~\ref{code:cui}. A reader interested in the possible failure
of the unit condition in Theorem~\ref{intro:shift23} needs the band
records and the separate control prime in Section~\ref{code:bands}.

\subsection{Reading the archive and repeating a calculation}\label{code:start}
Start in the directory containing \path{reproduce.py}. The file
\path{Trace/index.html} links the arguments to their programs and
reference files. The tables \path{Trace/calculations.tsv} and
\path{Trace/programs.tsv} give the scope of the individual calculations,
their inputs, the commands or importing programs, and the expected
records. The table \path{Trace/results.tsv} locates the numbered
statements in the article. Its links indicate the relevant calculations
and do not imply that every statement requires a computation.
\path{Replay/status.tsv} records which commands were repeated for
this distribution and what was compared. The file
\path{Compute/files.tsv} indexes the scientific material by name,
relative path, size and SHA-256 digest. Below, program paths are
relative to \path{Compute/} unless the archive root is specified.
The $192$ source files in that directory comprise $173$ Python files
and $19$ C++ files. The count includes modules and copies needed by
different drivers. When a basename occurs twice, the directory and
the input distinguish the calculations.

Run the following commands at the archive root. The first checks
the bytes against \path{MANIFEST.sha256}. The second, also using
only the Python standard library, checks the file and result indices,
the captured streams, the retained disagreements and the arithmetic
fields of six host--device pairs. It also tests the full weight table
and reconstructs the first harmonic digest. The third lists the job
names and the underlying commands. The last two lines run a short selection and then three
individual calculations in fresh working directories.
\begin{quote}\small\ttfamily
python reproduce.py verify\\
python audit\_archive.py\\
python reproduce.py list\\
python reproduce.py quick -{}-out quick-results\\
python reproduce.py verify\_height cui\_exact bands -{}-out examples
\end{quote}
The last command, for example, compares the printed results of
\path{verify_height.py} with \path{verify_height.txt}, reconstructs
the finite determinant calculation for the partition congruences,
and audits the harmonic search. The three tasks test different
claims. The first samples a theorem proved by finite identities.
The second supplies exact finite inputs to a proof at all heights.
The third checks the extent and consistency of a bounded search.
A successful file digest alone establishes none of the three
arithmetic assertions.

There are $151$ CPU jobs. The selection \texttt{quick} has ten
jobs, \texttt{cpu} includes those ten and another $120$, and
\texttt{extended} has the remaining $21$. The two larger selections
therefore suffice to run the suite. For each job the driver removes
its declared output files from a fresh copy before executing the
command. It compares the regenerated files or the captured output
with the references and records any normalization in
\path{Replay/status.json}. Four drivers rely on their own checks
and exit status. The device commands are indexed separately in
\path{Trace/device.tsv}. Repeating the CPU suite does not regenerate
the full harmonic search beyond the first band.

The replay instructions use Python with assertions enabled, NumPy,
SciPy, SymPy and python-flint. The exact versions used in the CPU
replay appear in \path{Replay/environment.txt}. The C++ programs use
a little-endian host, a C++17 compiler with 128-bit integers and,
where specified, OpenMP or GMP. The level-48 series code uses the
64-bit Linux FLINT interface. The original device calculations used
an NVIDIA GeForce RTX 3050 Laptop GPU with 6 GB of memory. Some
programs use CuPy and others use the CUDA runtime compiler and
an external prime sieve. The recorded environments and CPU
alternatives are distinguished in \path{README.md} within
\path{Compute/}. Do not run Python with \texttt{-O} or disable
C++ assertions. When running the individual drivers directly, use
a working copy, since several drivers write tables next to the source.
Only the mathematical fields of a device log, including the digest
of the ordered arithmetic output when available, are expected to
agree across machines.

\subsection{Central convolutions, weights and CM parameters}\label{code:weights}
The central convolution in Theorem~\ref{th:torres} has two endpoints.
The program \path{identities/verification/sun/verificar.py} forms the
binomial factors in integers and checks the decompositions at each
scale. The tables \path{escalas.csv} and \path{torres.csv} in that
directory distinguish the individual scale calculations from the
$6330$ comparisons of adjacent heights, $1530$ of them above height
one. The largest index is $79935$. A test of the unshifted value
alone would miss the change of normalization at the other endpoint.

For Theorem~\ref{th:fourV}, \path{identities/gpu/v_family.py} computes the
two hypergeometric factors separately. For each successive quotient
it removes every factor of $p$ before modular inversion and stores the
unit and valuation separately. The device evaluates both convolutions
at each end of the difference, and the host tests the predicted
digits. A second program path uses exact integer division in
\eqref{eq:vrec} and then reduces the resulting integers. The domains are
\[
 e\in\{2,3,4,6\},\quad 5\le p\le251,\quad 1\le m\le64,\quad
 r\ge1,\quad p^{3r+1}<2^{32}.
\]
The two methods agree on all four residues per input. The $31744$
congruence checks comprise $26624,3584,1024,512$ at heights one
through four. The largest index is $40000$. Products of two residues
fit in an unsigned 64-bit integer. Each reduced inner product has
at most $40001$ summands smaller than $2^{32}$. Separately,
\texttt{complementary\_audit.py} checks the local identities on
$21596$ terms using rational arithmetic.

The independent checks of the moment identities use
\path{identities/gpu/}. The Catalan and fourth-digit calculations
below use \path{transfers/gpu/}.

Two further comparisons concern the evaluations above. The program
\texttt{catalan.py} computes the unweighted and Catalan-weighted
truncations at $9,18,-36$ for the $6539$ primes $7\le p\le65521$.
The device propagates the central binomial factor separately, whereas
\texttt{catalan\_cpu.cpp} uses its product with the recurrence.
Each base uses $101147308$ terms. The program \texttt{fourth.py}
checks the six affine sums of Theorem~\ref{th:dmfour} modulo $p^4$
and the two convolutions at $18,-36$ modulo $p^3$ for the $562$
primes $5\le p\le4093$. Device multiplication uses two digits in
base $p^2$, keeping the low product and the two cross terms, with
$p^4<2^{48}$. The host uses integer arithmetic and Horner evaluation.
The SHA-256 digests agree in each comparison and the residuals
in all tests vanish at the requested precision.

The independent check \texttt{debrecen/eis.py} in the verification
directory computes the linear coefficients of the Eisenstein
quotients by expansion at the cusp. The checks \texttt{gauss.py}
and \texttt{gaussN.py} compare polynomial coefficients with the
parameter still indeterminate. These include examples in two
through seven variables for Corollary~\ref{cor:gaussN19}.

\subsection{From local operators to truncated moments}\label{code:moments}
Within \path{identities/verification/}, the scripts
\path{aims_operators.py}, \path{aims_jets.py}, \path{aims_level8.py}
and \path{aims_new.py} check the pullbacks, Taylor coefficients and
signs used in the proof of Theorem~\ref{ai:main}. The separate driver
\path{aims_checks.py} evaluates the original finite sums. It keeps
the modulus of each clause and each base in \path{aims_checks.csv}.
Of $5004$ comparisons through $1009$, $4501$ concern
Theorem~\ref{ai:main}. The rest concern Theorem~\ref{sun22:weights}.
The small primes through $23$ account for $204$ comparisons, already
included in the total. For the sequence $G_n$ the scripts
\path{aims_G19.py}, \path{aims_G20_22.py} and \path{aims_G23.py}
write separate CSV tables. The last tests the corrected coefficients
of Corollary~\ref{ai:G23}. It must be read separately from the
comparisons with the original preprint below.

The parameter check for Theorem~\ref{th:gt} reads the literal base
table in \path{counterexamples/B/sunB_adicional.py}. The program
\path{identities/verification/cm_transfer.py} eliminates the auxiliary
parameter, makes the resulting factors monic and compares their
integer coefficients with those of Hilbert class polynomials.
\path{cm_transfer.txt} lists the discriminants for each of the
$36$ bases. This calculation identifies the specializations.
The argument identifying the relevant period uses the transformations
in the proof. The scripts \path{franel.py} and \path{domb.py}
in the same directory test the corresponding prime sums.
\path{extra/legendre.py} and \path{extra/inerte.py} also supply
the reference columns used by \path{certificates/gpu/auditar.py}.
That program reads the binary residue tables, checks the digests
recorded by the device and compares the small cases with direct
binomial sums.

Several checks in \path{transfers/verification/} concern polynomial
coefficients before specialization. In particular,
\path{cartier_lambda.py}, \path{cyclo.py} and \path{split18.py}
test the projection, the cyclotomic identities and the coefficient
certificate for the ordinary value at $18$. The last driver checks
$65$ rows against $84$ basis entries with zero residual, then tests
$208$ split primes through $3001$. The files \path{fermat.py}
in \path{identities/verification/} and \path{log_nine.py},
\path{bessel.py} and \path{endpoint.py} in
\path{transfers/verification/} check different steps of the
calculation at $9$. A successful endpoint evaluation would not by
itself verify the identities of differentials used to obtain it.

For the six quadratic rows of Appendix~\ref{sec:dbtransfer22},
\path{Checks/src/transfer_check.py} compares the scalar and moment
expressions through $n=25$, tests the polynomial reductions in
rows B, D and F through degree $13$ and makes $513$ midpoint
comparisons. It also reproduces the discrepancy $36$ versus $9$
modulo $81$ in the second assertion of \cite[Conjecture~4.3]{SunD}.
The calculation in \path{identities/verification/debrecen/finite.py}
tests the endpoint and the radial identities separately.

For Theorem~\ref{thm:moments}, the directory
\path{identities/verification/momentos/} separates the CM
calculation in \path{cm.py} and \path{new.py} from transport
in \path{transporte.py}, the defect in \path{defecto.py} and
the $5567$ direct comparisons in \path{verificar.py}.
This last file writes \path{auditoria.csv}. For
Proposition~\ref{prop:26}, \path{identities/gpu/moments.py}
and \path{identities/gpu/moments6.py} work at precisions four
and six. Each has $5480$ inputs from the same $26$ rows. The
constant term has order three on $11$ inputs. Retaining those
inputs in both lists tests the loss of precision described after
\eqref{eq:26b}. The files \path{moments_cpu.json} and
\path{moments_cuda.json} form one comparison pair. The files
with prefix \path{moments6_} form the other. The comparison
is made within each pair.

For the higher moments, the subdirectory
\path{transfers/verification/debrecen/} contains \path{deb4.py}
for the unweighted periods, \path{mom.py} for the derivatives,
\path{affine.py} for the additional linear combinations and
\path{eis.py} for the local Eisenstein expansions. The checks of
\path{ordinarycheck.py}, \path{inertcheck.py}, \path{mixed19.py}
and \path{pair19.py} retain the splitting conditions of the
individual tables. For \path{deb4.py} and \path{mom.py} the recorded
upper bound is $3000$ and must be supplied as the command-line
argument. The independent alternating calculation is
\path{alt19.py}. The affine comparisons at precision four also
have the host and device computations described above.

\subsection{Sextic and cubic endpoints}\label{code:sextic}
The two ordinary $W$ evaluations and the weighted endpoint
use different precisions. The program \path{Checks/src/cubic_check.py}
tests $9919$ Cartier coefficients, $192$ radial and shifted
pairs, and both chains of substitutions at the eligible primes
through $997$. In \path{extensions/verification/}, the files
\path{hesse20.py}, \path{radial.py} and \path{weighted.py} give separate recurrence and Laurent polynomial tests.
The executable compiled from \path{extensions/gpu/hesse.cpp}
is invoked by \path{hesse.py} in CPU mode. Its three columns
give $1735$ and $1746$ eligible ordinary comparisons for
Theorem~\ref{th:hesse20} and $3510$ weighted comparisons for
Theorem~\ref{th:Wweighted} through $32749$. The digest agrees
with that of the device calculation.

The file \path{extensions/verification/sextic_cm.py} tests
the eleven parameter identities of Theorem~\ref{th:sex20} and
the $21$ branch specializations. Its output separates $1811$
weighted, $654$ unweighted and $86$ cubic evaluations, as well as
$1232$ prefix tests and $3996$ denominator tests.
\path{Checks/src/regular_fourth.py} tests the regular correction
at $5996$ endpoints, including $112$ divisible by $p$.
The transfer and crystalline comparison hypotheses in
Theorems~\ref{thm:moments} and \ref{th:sex20} remain hypotheses
of those results. The argument for Theorem~\ref{th:a26r20} is
independent of them.

The file \path{Checks/results/A26.bin} contains $4200$ records
through $40000$. It is an initial segment of \path{weight.bin},
which continues through $50000$. In each record the prime occupies
four bytes, followed by the weighted residue modulo $p^4$ and
the normalized Euler correction modulo $p$, each in eight
bytes. All words are unsigned and little-endian. If the two
residues are $s,t$, the test is
\[
     s-15p\bigl((\tfrac{-2}{p})+p^2t\bigr)\equiv0\pmod{p^4}.
\]
The driver \path{Checks/verify.py} checks the shorter table.
The two tables overlap and their counts must not be added.

For \eqref{sex20:a26open} the device calculation in
\path{quartic_eval23.py} used the forward factorial ratio
and two Newton lifts for modular inverses. An independent CPU program,
\path{backward.cpp}, cleared denominators in reverse order and computed the Euler correction
by direct powering. They agreed on the sum and the correction at all
$5130$ primes from $7$ through $50000$, with no failure. The graph
calculation in Proposition~\ref{gn:G45} used a second CUDA kernel.
Both runs used PrimeLabCUDA for prime generation, checked by a
separate sieve, and the CUDA runtime compiler on a GeForce RTX 3050
Laptop GPU. Neither computation asserts a universal identity by
extrapolation.

The following scripts provide separate checks of
Theorems~\ref{intro:weighted23} and \ref{intro:shift23}.
The polynomial calculation in \path{verify_a26.py} includes $1660$
specializations. The script \path{verify_height.py} compares $250$
exact diagonals, $31375$ individual denominator bounds and $53$
higher prime powers at most $20000$.
The additional checks of \path{verify_mixed.py} cover $301$ mixed
derivatives and $602$ second-order expansions. The script
\path{bridge23.py} tests the quarter-period relation at $34$ primes
and the Euler correction at $169$ primes through $1019$.
For instance $1019$ is a zero of the reduced correction in
Corollary~\ref{cor:s23bridge}. This concerns the character of
conductor eight, distinct from the character of conductor three
in Corollary~\ref{cor:s23L}.

\subsection{Swisher periods and two different digits}\label{code:sw}
The direct cutoff tests in \path{Checks/src/sw_ef.py} use
$228$ instances at odd primes below $200$ with cutoff at most
$120000$. The interpolation test in \path{sw_interpolate.py}
makes $1449$ independent predictions. In \path{extensions/gpu/}
the two directions of the recurrence are implemented in
\path{swisher_cuda.py} and \path{swisher_reverse.py}.
The runs through $3\cdot10^7$ count the same $929118$ primes.
The program \path{check_swisher.py} compiles \path{translated.cpp}
and compares the prefix of $9826$ primes through $220000$ and
$48$ further samples. The separate degree-five calculation
\path{odd.py} tests $h_2/p^6\bmod p$ for $39264$ primes
$11\le p\le10^6$ in this class. Its zero at $17$ concerns the
odd-height coefficient. It is not a zero of the first harmonic
digit. The control at $5$ is treated directly in the proof.

For the harmonic identity we evaluated \eqref{eq:sw14} and the
inverse-square sum independently on the GPU, and compared the
full output with reversed Horner evaluation and a table of inverses
on the CPU. The drivers are \path{third_eval23.py} and
\path{third_host.cpp}. The $39265$ primes in the required class through $10^6$
all passed. The additional control $205129\equiv1\bmod6$ gives a
vanishing harmonic sum and lies outside the theorem. The calculation
used unsigned 64-bit products with reduction after each multiplication
of two residues. In the GPU reduction the high word of a product
with $\lfloor 2^{64}/p\rfloor$ underestimates the quotient by at
most one. All intermediate inputs to this reduction are at most
$60p^2$ for $p\le10^6$.

For the higher coefficients \path{s23.py} tests harmonic limits
and evaluates the prepared polynomials on $159$ additional shifts.
For example at $p=5$ and $b=3$ the prepared polynomial modulo $5^8$ is
\[
 x^3+238515x^2+41585x+384935.
\]
The script \path{period23.py} gives $154$ checks for rational
periods. The script \path{beck23.py} checks cusp multipliers
and examples of the square classes in Theorem~\ref{thm:b23}.
The exact initial computation for Theorem~\ref{th:tern23seven}
is in \path{ternary_branch.py}.

\subsection{Class components, rational periods and moments}\label{code:class}

The programs use integer arithmetic for residue tests. In \path{branches.py} the determinant on the augmentation
lattice is obtained by dividing the full determinant by $t$.
For the $49$ primes $5\le p\le503$ with $p\equiv5\bmod6$,
the $5671$ even classes of Theorem~\ref{th:count24} include $20$
nonunit classes with total length $21$. To separate these lengths
if $v=v_p(N)$, the script computes the Teichm\"uller representatives
by $a^{p^v}$ modulo $p^{v+1}$. It also multiplies $35$ local products
directly in the truncated ring and checks the first two digits of
$295$ weight specializations. These are checks of the arithmetic
formulas, not computations of ideal class groups.

The program \path{euler_period.py} tests $23$ slopes, $52$ constant
terms, $46$ Newton reconstructions, $29$ doubled precisions and $60$
rational cycles. It checks the grid estimate at $301$ primes.
The program \path{moment_check.py} compares $7704$ normalized
moment identities with the direct Euler sums, with precisions from
one to three. The one-block expansion \eqref{eq:u24block} is compared with the
Newton expansion in $253$ cases by \path{block_check.py}.
The tests at the split prime in Section~\ref{sec:u24control}
include a separate computation of the derivative.
The program \path{all_heights.py} checks $334$ translated sums in
Theorem~\ref{th:u24all}, including $287$ at the initial height.
For Corollary~\ref{cor:u24free}, \path{nonperiod.py} checks $780$
sums, including $608$ with distinct endpoint parameters and $276$
with a nonunit initial parameter.

\subsection{Coverage and independent replay of the harmonic search}\label{code:bands}
For the extended search, put $H(n)=\sum_{j=1}^n j^{-2}$ in $\Fp$.
For $p>5$ one has
\[
 5H(\lfloor p/3\rfloor)=H(\lfloor p/6\rfloor).
\]
Indeed the even terms at the third cutoff contribute
$H(\lfloor p/6\rfloor)/4$. Reflecting odd terms about $p$ gives
$-H(\lfloor p/3\rfloor)/4$ since the full half sum vanishes.
This works for both residue classes. At $p=5$ the original third
sum is one. With $R=2^{32}$ the kernel in \path{sixth.py} computes
a residue congruent to $xy/R$ by taking $m=xy p^{-1}\bmod R$ in
$[0,R)$ and returning
$\lfloor xy/R\rfloor+p-\lfloor mp/R\rfloor$.
The two discarded low words agree. For $0\le x,y<2p$ and
$p<2^{29}$ this result belongs to $[0,2p)$, and the sum of two
such results fits in a word before reduction modulo $2p$.

Each of the $256$ threads in a block starts at $(T,D)=(0,1)$
and visits one progression of indices of step $256$. Writing
$\odot$ for the preceding multiplication, a step replaces
$(T,D)$ by $(T\odot a+D,D\odot a)$ with $a=j\odot j$.
Thus $T/D$ accumulates $R^2/j^2$. A binary tree merges these
ratios by cross multiplication, using the same scaling in numerator
and denominator. Two multiplications by one remove $R^2$ and
division by $5D$ recovers the third sum.
The prime lists from the CUDA wheel sieve were checked by independent
segmented Eratosthenes sieves, with no CPU fallback in the device run.
The residue table from $7$ through $10^6$, including the control,
agrees by SHA-256 with the independently computed third sums after
removing the factor nine. At larger bounds the checks in
\path{reverse.cpp} use the first, middle and last entry of each band
by a descending recurrence at the original third cutoff.
The results in \path{scan.jsonl} cover $2\,880\,936$ primes congruent
to five modulo six through $100\,000\,000$, including the separate
calculation at five. No zero occurred in the indicated class.
This is a finite check of the unit criterion. The CPU programs
\path{band_cpu.py} and \path{band_cpu.cpp} can recompute any band
at the original cutoff. They reproduced the complete first band
through $10^6$.

The file \path{scan.jsonl} contains $34$ consecutive bands.
The function of \path{confirm.py} is to reconstruct the prime
counts, locate the first, middle and last samples in each band
and compare the first band with \path{third.bin}. The latter
stores triples of unsigned 64-bit integers in little-endian order.
Its first component is $p$ and the third is $9H(\lfloor p/3\rfloor)$
modulo $p$. Omitting $5$, dividing the third component by nine
in $\Fp$ and retaining the extra control $205129$ produces
$39265$ pairs of unsigned 32-bit integers. Their digest equals
the first-band digest. The first band contains $39264$ primes in
the required class, with $5$ counted separately in the full total.
\path{reverse.cpp} recomputes $104$ values, including the two
controls. Only counts, samples, zero lists and digests are retained
for the later bands. To check every residue in any such band,
compile \path{band_cpu.cpp} with OpenMP and run \path{band_cpu.py}
with the executable and the inclusive band indices. Recomputing
the first band and sampling the others is distinct from repeating
all $34$ bands.

\subsection{From a finite certificate to the partition inequalities}\label{code:cui}
There are two computations for the twelve-colour partition function.
They differ both in their input precision and in the inference made
from the output. The first works modulo $3^{214}$. In
\path{certificates/cui/}, \path{lattice.py} and
\path{published_product.py} compute the generating series by different
formulas. The program \path{audit_inputs.py} compares $4096$
coefficients and also makes $2820$ checks for coloured partitions.
The file \path{semilla.json} gives both counts. With argument $214$,
\path{cui_adaptive.py} applies the two extractions, eliminates the
previous pivots and checks each compression through its Sturm bound.
Its dependencies are \path{curve48.py}, \path{polymod.py} and the
lattice coefficients. The file \path{cui_global_214.json} records
the successive orders, pivots and the degree-$14$ relation.
\path{unidad.py} reads this trace and writes \path{unidad.json}.
The separate test in \path{identities/verification/cui_sharp.py}
checks the initial triples $(1,6,6)$ and $(7,3,3)$ modulo nine
and gives $\rho\equiv6548\bmod 3^{12}$. This is the finite
calculation of Theorem~\ref{thm:swcui}.

The second computation uses \path{extensions/verification/cui20c.py}.
It starts from the formulas of Section~\ref{sec:cui20} and uses
integer and rational polynomial and matrix arithmetic. It does
not read the preceding elimination trace. The check retains $437$
intermediate positions, eliminates ten pivot coordinates and
constructs the matrix of dimension $130$. In \path{cui20c.txt}
one can check the determinant of the pivot minor, the minimum
valuation $-3$ in its inverse, the column valuations and the
orders of $d_0,\ldots,d_{25}$. In particular $d_3\equiv162\bmod243$.
The first $635$ odd Fourier positions give the six numerator
minima $0,0,2,5,7,10$. The subsequent twenty minima are taken
after the powers of three have been restored. These quantities
are the finite inputs to Theorem~\ref{thm:cui20}. The omitted
columns are controlled by Lemma~\ref{lem:cui20support} and the
bounds in the proof. The resolvent argument propagates the
congruences to arbitrary height. No extrapolation from height
$70$ enters that step.

\subsection{Witnesses and auxiliary primes for coloured partitions}\label{code:beck}
The prime searches for Section~\ref{sec:beckwith} can be repeated
without recomputing the partition coefficients at every prime.
The witness tables and the lists of allowed sign vectors are
separate files. This distinction also allows the two parts of
each calculation to be checked independently.

\smallskip\noindent\emph{The initial census.}
The file \path{certificates/swisher/beckwith.py} classifies
$1662$ sectors in \path{beckwith.csv}.
\path{identities/verification/beckwith_sieve.py} uses independent
coefficients for the direct search through $10^6$. The argument
at $10^{11}$ uses \path{extensions/verification/beck/}.
In that directory \path{census.py} reads the original sector
table with parameters $251$ and $65536$. Its output
\path{indices.csv} records witnesses in the $811$ infinite-class
sectors. The file \path{verify.py} reconstructs $40102$ witnesses,
checks their coefficients and forms the kernels by binary
elimination. The ranks $47,48,49,50$ occur respectively
$130,397,75,209$ times. After taking the union,
\path{signs.csv} has $1072$ vectors of length $53$.

\smallskip\noindent\emph{Two segmented sieves.}
For Theorem~\ref{thm:b20sieve}, \path{auxiliary.cpp} reads
\path{signs.csv}. For Theorem~\ref{th:b24orbit}, the separate
driver \path{orbit24.py} constructs the zero-sector files
\path{orbits.csv} and \path{orbitsigns.csv} for all admissible
colours with $5\le\ell\le97$. The former contains $312368$
witnesses for $6291$ systems and the latter contains $436$
distinct vectors. The driver \path{orbitcheck.cpp} uses the latter
file. In each sieve the coordinates are indexed by the odd primes
through $251$, in increasing order. A preliminary comparison of
the first $16$ signs discards most primes before the full
comparison. The logs \path{auxiliary.txt} and \path{orbitcheck.txt}
give the following counts for the same interval $(251,10^{11}]$.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Input & Primes & First 16 signs & All 53 signs\\
\midrule
\path{signs.csv} & $4\,118\,054\,759$ & $51\,230\,053$ & $0$\\
\path{orbitsigns.csv} & $4\,118\,054\,759$ & $15\,300\,349$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The independent program \path{audit_orbits.py} eliminates with the
opposite pivot order on all $6291$ systems, checks reciprocity
symmetry and recomputes $1143$ individual partition coefficients
from the full product.
The small primes are handled separately in the corresponding
coefficient calculations. These are two filters applied to the
same primes. Their prime counts cannot be added.

\smallskip\noindent\emph{The negative sector.}
For Theorem~\ref{th:b24census}, \path{residues.cpp} with argument
$100000$ uses the logarithmic derivative of the partition series
to bound the required indices. Its final line in \path{bounds.txt}
records $269999$ residual pairs and the largest residual colour
$433$. The independent integer calculation in \path{signs24.py}
produces both signs for $269995$ of those pairs. The four remaining
pairs are listed in \path{signs24.txt}. The check in
\path{cross24.py} uses finite products for these four cases and
Euler's criterion for a separate sample. The analytic bound of
Theorem~\ref{thm:b23} and the finite exclusions have different
quantifiers. Neither excludes an isolated exceptional prime in
every remaining sector.

\subsection{Dilation quotients, ternary lifting and pole bounds}\label{code:ternary}
The rank calculation in \path{identities/verification/gn/ratios.py}
records the prime, the selected indices and the ranks for each
prime divisor of $p-1$ and for $p$ in \path{ratios.json}.
These are finite inputs to the distribution argument in
Theorem~\ref{th:pot}. The four histograms of counts modulo $1331$
are independent checks. The integer program
\path{certificates/gpu/contar.cpp} produces the little-endian
table \path{distribuciones.u32le}. The script \path{auditar.py}
checks each block of $1331$ frequencies against the separate
device record \path{ternaria_cuda.json} and verifies its total.

For the equality $A(3n)=A(n)$, the two lift precisions must be
distinguished. The certificate in
\path{extensions/verification/ternary.json} uses $J=R=512$.
The calculation in \path{ternary768.py} uses $J=R=768$
and a denominator allowance of $857$ digits. Its summary
\path{Checks/results/ternary768.json} contains the degrees, counts
by depth, raw digit minima and digest of the ordered terminal
classes. To check a minimum in Corollary~\ref{cor:tern24pattern},
\path{ternary_patterns.py} regenerates those classes, verifies their
digest and then multiplies the prefixes by each indicated integer.
For $1$ and $7$ the respective minima are $495$ and $501$
nonzero balanced digits. These are necessary conditions on an
additional solution. The number of terminal classes is not a
count of positive integral solutions.

The ternary checks in \path{ternary_centres.py} include $115$
exact recurrence comparisons and $71994$ tests of balanced digits.
The lift in \path{ternary768.py} is repeated by
\path{ternary_patterns.py}. The program checks the digest of the
$1727$ terminal classes before projecting their balanced prefixes.

For Theorem~\ref{th:mixed24}, \path{ternary_decomposition.py}
checks the normalization in \eqref{eq:mixed24} at $60$ indices
against the recurrence, verifies $1840$ individual residue bounds
and checks the finite minimum used in \eqref{eq:ivpolebound}.
The program \path{mixed.py} tests the divided
difference and the inequalities on $100$ rational models with
prescribed zeros, using exact fractions. These models do not
supply additional zeros of the ternary difference.

\subsection{Finite cells, lifted roots and binomial profiles}\label{code:apery}
The directory \path{Checks/apery22/} separates the two finite
computations of Section~\ref{sec:apery}. In the first,
\path{low_check.py} computes the low orbits. The program
\path{digits/fila_infinita.py} supplies the rows for $11\le j\le20$
in \path{digits/filas.csv}. The scalar and short-prefix tests
use \path{faces.py} with the compiled arithmetic in
\path{exact.cpp}. The records \path{low.log} and
\path{scalar_and_prefix.log} retain the generating counts and
pairings. The second calculation stores one file
\path{separate_} followed by the prime and \path{.csv} for each
of nine primes. Every row contains $b,s$, the three interior sums
at consecutive heights, the three corresponding normalized
endpoint powers and the predicted digit. The following commands
are run in that directory, in a working copy.
\begin{quote}\small\ttfamily
python recheck.py -{}-verify -j 2\\
python recheck.py -j 2
\end{quote}
The first checks consistency of $5300$ stored rows, including
overlapping triples, endpoint powers and direct sums at small
indices. The second recomputes the rows by interval products and
overwrites the local tables. The complete sums in
\path{obstruction.py} provide a separate check on the proposed
cancellation. Proposition~\ref{gn:aperyfinite} has the finite
domain stated there. The all-height estimate in
\eqref{gn:allheight} remains a proposed bound.

For Theorem~\ref{gn:g3}, the program
\path{identities/verification/gn/g3.py} writes three files.
The $354$ rows in \path{datos.csv} record the two parities at
$3\le m\le61$ and $1\le i\le6$. The intermediate coefficients
are in \path{coeficientes.csv}. The lifted roots and the powers
to which they have been determined are in \path{raices.csv}.
Reading a blank higher position as a zero would give an unwarranted
extra digit.

The independent graph and profile calculations for
Proposition~\ref{gn:G45} are in \path{Checks/src/}.
\path{graphs.cpp} writes the tables \path{g4_grafos.csv} for
$41537$ odd primes through $500000$ and \path{g5_grafos.csv}
for $18187$ odd profiles. The seven zero-curvature entries
in the latter are supplemented by the six even entries at $1093$
and $3511$ checked in \path{exceptional.py}. The graph search on
the device uses \path{arith_22_digits.py}. The checks of rational
nodes in \path{nodes.py} are separate from the graph enumeration.

For Proposition~\ref{gn:height}, the two residues in each row of
\path{certificates/g9/potencias.u32le} are the inverse third and
fifth power sums at the half cutoff. In increasing order the
$17980$ primes start at $11$ and are bounded by $200000$.
\path{registro.py} checks the two exceptional primes and the
device digest. The program \path{identities/verification/gn/g9crt.py}
recomputes the exceptional coefficient at $37$, the congruence for
the slope and the continued fraction. The table digest and the
digest of the decimal slope in \path{g9crt.json} concern different
objects. The result is a lower bound on the size of a possible
relation.

\subsection{Original statements and corrected formulas}\label{code:original}
The directory \path{counterexamples/} preserves the numbering
of the sources in Section~\ref{sec:closing}. Run the three jobs
\texttt{sun\_A}, \texttt{sun\_B} and \texttt{sun\_C} separately.
In A, the midpoint and tower tests are distinguished from the
AIMS comparisons. In B, \path{sunB.py}, \path{sunB_adicional.py}
and \path{sun2021.py} test the original signs and the moment
formulas. The latter uses the literal right sides in
\path{sun2021_seccion3_formulas.json}. In C, \path{ejecutar.py}
selects the original or the later formulation before comparing
the residues. The script \path{combine.py} then merges the four
original-source tables while preserving the later versions separately.
The files with suffix \path{_fallos.csv} contain
disagreements, sometimes only a selection of witnesses. The
summary files give the total numbers of comparisons. In these
three jobs a successful replay reproduces the recorded
disagreements as well as the agreements.

For example, at $p=11$ the split expression of
\cite[Conjecture~4.8]{SunB} in base $-64$ gives the residues
$470$ and $861$ modulo $1331$. Their sum is the modulus.
The sign change in Theorem~\ref{th:V19} resolves this discrepancy.
The separate rows for \cite[Conjecture~3.23]{SunC} concern an
interchange of two coefficients. Correcting the sign in the
first example would not correct the second. The machine-readable
table \path{Trace/witnesses.tsv} at the root keeps the source,
clause, prime, modulus, two residues and the path to the underlying
record for each retained witness.

\subsection*{Provenance statement}

ChatGPT and Codex (OpenAI) assisted with derivations, writing,
literature searches and computational checks. Claude (Anthropic)
also assisted with the calculation at base $-27$. The recorded
computations cover the ranges specified above. No claim is made of
formal verification or complete independent human review.

\appendix
\section{An integral transfer for the six quadratic rows}\label{sec:dbtransfer22}

We prove the transfer assertion of
Section~\ref{sec:debrecen} for all six rows at $p\ge5$.
For rows $\mathrm A,\mathrm C,\mathrm E$ we use the moment
method of Blanco G\'omez \cite{transBG22}, including the symmetric
digit expansion of row $\mathrm E$ \cite{transBGE22}. We give the
construction in the conventions of this paper. Determinants of
pairs of solutions rule out poles, and uniqueness determines the
sign. The argument requires no growth estimate for a second solution.

\subsection{Conventions and independence}

For this appendix write $A(n)=u_n$ except that in rows
$\mathrm B,\mathrm F$ we use $A(n)=(-1)^n u_n$. Thus the
pairs $(a,b)$ in these two rows become $(9,3)$ and $(17,6)$.
Use $X(n)=(A(n),A(n-1))^{\mathsf t}$ and $L,M_j$ in these
signs, with $A(-1)=0$. Put $L_p(y)=M_p(py)$ and
$C=c^{p-1}$. We work over $\Q_p\langle y\rangle$, the ring
of power series with coefficients tending to zero. The valuation
of a polynomial, a restricted series or a matrix is the minimum
valuation of its coefficients or entries.

We use the scalar estimates
\[
 A(p^rm)\equiv A(p^{r-1}m)\pmod{p^{\lambda r}}\quad(r,m\ge1),
 \qquad
 \lambda=\begin{cases}3&\mathrm D,\\2&\text{otherwise}.\end{cases}
\]
The exponent $2r$ follows from \cite[Theorem~1.1]{Straub}.
For $\mathrm D$ use \cite[Theorem~1.2]{transOSS22} with the
triple $(2,1,0)$. See also Pineda Montoya
\cite[\S1.3 and Table~2]{transPM22} for the conventions
and the different scalar exponents.

Equation~\eqref{eq:dga} gives
$X(pn)\equiv\operatorname{diag}(1,\sigma)X(n)\bmod p$ for
$n\ge1$. Take $m_1=1$ and $m_2=2$, except that $m_2=3$ in row
$\mathrm B$. In that row $A(1),A(2),A(3)=3,9,21$ in order,
so $X(1),X(2)$ would be dependent.
The determinants of the pairs $X(m_1),X(m_2)$ in rows
$\mathrm A$ through $\mathrm F$ are
$-6,6,-6,-10,-4,-6$. Thus the integral matrices
\[
 \mathcal X_r=\big(X(m_1p^r),X(m_2p^r)\big)
\]
have uniformly bounded inverses unless possibly in row $\mathrm D$
at $p=5$. Here $H(0)=A(4)=1251\equiv1\bmod25$ and the proof of
\eqref{eq:dgb} gives $H(-5)\equiv1\bmod25$. Taylor expansion
gives $H'(0)\equiv0\bmod5$, so $H(5n)\equiv1\bmod25$.
Applying \eqref{eq:dga} at the last digit of the preceding block
gives $X(5n)\equiv X(n)\bmod25$ for all $n>0$.
Hence $v_5(\det\mathcal X_r)=1$ in the exceptional case as well.

In particular, a meromorphic row annihilating $X(n)$ for all
sufficiently large integers is zero. After clearing denominators,
divide by its initial power of $y$ and evaluate at $m_1p^r,m_2p^r$.
The resulting constant row times $\mathcal X_r$ tends to zero,
so the constant row vanishes by the bounded inverses.
We will also use that $X(p^r)$ has a unit entry at every height.

\subsection{An estimate for balanced factorial quotients}

We give the coefficient estimate in a form that allows additional
summation variables. Define
\[
 L_*(i)=i-v_p(i!),\qquad B_p(i)=\min_{j\ge i}L_*(j).
\]
Then $B_p$ is nondecreasing, has increments at most one, and is
subadditive. For the increment use $L_*(i+1)\le L_*(i)+1$ if $i$
realizes the minimum and otherwise keep the minimizing index. For
subadditivity use $L_*(a+b)\le L_*(a)+L_*(b)$ on minimizing indices,
by integrality of $\binom{a+b}a$. Legendre's formula gives
$B_p(i)\ge i-i/(p-1)$. Products and sums of series satisfying a
$B_p(i)$ bound in total degree $i$ preserve this bound. Translations
by integral vectors also preserve it by monotonicity and convergence.

\begin{lemma}\label{transfactorial22}
For $F_i=\sum_{a=1}^{p-1}a^{-i}$ and $S_i(v)=\sum_{t=0}^{v-1}t^i$
interpreted as a polynomial, put
\[
 g(v)=\sum_{i\ge1}\frac{(-1)^{i-1}p^i}{i}F_i S_i(v).
\]
It is a restricted series. For integers $v\ge0$,
\[
 (pv)!=p^v v!\,((p-1)!)^v\exp g(v).
\]
Let $\ell_b$ be finitely many integral homogeneous linear forms in
any number of variables and $m_b$ integers with $\sum_b m_b\ell_b=0$.
If $P$ is a homogeneous linear form over $p\Zp$, then each of
$\mathcal H=P+\sum_b m_b g(\ell_b)$ and $\exp(\mathcal H)$ has all
coefficients of total degree $s$ of valuation at least $L_*(s)$.
\end{lemma}
\begin{proof}
The factorial identity follows by isolating multiples of $p$ and
expanding $\log(1+pt/a)$ in each complete block. Expansion of $t^i$
in falling factorials has integral coefficients and summing a falling
factorial of degree $j$ divides by $j+1$. Thus the series for $g$
converges in the restricted norm. Moreover
\[
 g(v+1)-g(v)=\log\prod_{a=1}^{p-1}(1+pv/a)
\]
is invariant under $v\mapsto-v-1$ by replacing $a$ by $p-a$ and using
the even number of factors. Hence $g(-v)=-g(v)$ by induction on integer
arguments and the identity principle.

For the Bernoulli numbers $\mathcal B_i$ in the convention
$\mathcal B_1=-1/2$, one has $v_p(\mathcal B_i)\ge-1$. Indeed the
sums of the $i$th powers on $0,\ldots,p^r-1$ are divisible by $p^{r-1}$
by induction, reducing the $p$ lifts modulo $p^{r-1}$. Dividing by
$p^r$ and taking the limit gives the linear coefficient of the power
sum polynomial, namely $\mathcal B_i$. For odd $s\ge3$, the usual
power sum identity gives the particularly useful cancellation
\[
 [v^s]g(v)=\frac1{s(s-1)}
  \sum_{i\ge s-1}(-1)^{i-1}p^i F_i
                 \binom{i-1}{s-2}\mathcal B_{i+1-s}.
\]
Here $\binom{i}{s-1}/i=\binom{i-1}{s-2}/(s-1)$.
The terms in the sum with $i\ge s$ have valuation at least $s$,
using $\mathcal B_1$ at equality. The first has valuation at least
$s-1+\mathbf1_{(p-1)\nmid(s-1)}$ by the sum in the finite field.
When $s<p$ the bound is $s$ after division. At $s=p$ the form
$\sum_b m_b\ell_b^p$ vanishes modulo $p$ by balance, giving at least
$p-1$. For $s\ge p+2$ use $v_p((s-2)!)\ge1$, which gives
$s-1-v_p(s(s-1))\ge L_*(s)$. The linear term of $g$ cancels by
balance. This proves the logarithmic bound. For multiplicities
$r_s$ of the homogeneous terms in the exponential, $\sum s r_s=N$,
the loss from $\prod (s!)^{r_s}r_s!$ is at most $v_p(N!)$ by counting
partitions of a labelled set into unordered blocks of the indicated
sizes. This proves the exponential bound as well.
\end{proof}

\subsection{From a meromorphic matrix to the integral transfer}
\label{sec:dbfinish22}

We give a common argument to finish each construction. Suppose
$T$ has restricted entries apart from a possible finite-order
pole at zero in its second row. Assume the first row is $(1,0)$ at
zero and has coefficient bounds $B_p(i)-\tau$ in degree $i$,
where $\tau=1$ in row $\mathrm D$ at $p=5$ and $\tau=0$ otherwise.
Suppose also that
\[
 T(y+1)L(y)=L_p(y)T(y)
\]
as a meromorphic identity. This immediately holds for a constructed
matrix satisfying $T(n)X(n)=X(pn)$ at every positive integer,
by comparing the shifts and using independence. We shall also
obtain it directly in the presence of moving poles.

In the second row, the right side is regular at $y=-1$, since the
second row of $L_p$ is the first row of $M_{p-1}(py)$. The
inverse $L(y)^{-1}$ is regular there. Thus the second row of
$T$ extends regularly to zero. Multiplication of the intertwining
identity by $(y+1)^2$ at $y=-1$, in its second row and second
column, gives $-cT_{21}(0)=0$. Consequently
$T(0)=\operatorname{diag}(1,\kappa)$, so $T(0)X(0)=X(0)$.
Iteration now gives $T(n)X(n)=X(pn)$ for every nonnegative integer.

As $r\to\infty$, the second coordinate at $n=p^r$ implies
\[
 A(p^{r+1}-1)-\kappa A(p^r-1)\longrightarrow0 .
\]
Both scalar observations are units and their ratio reduces to
$\sigma$ by \eqref{eq:dga}. It follows that $\kappa\equiv\sigma\bmod p$.
Taking determinants and using
$\det M_j(y)=c^j y^2/(y+j)^2$ gives
$\det T(y+1)=C\det T(y)$, whence $\det T(y)=\kappa C^y$ by
continuity. Furthermore
\[
 JL(-1-y)J^{-1}=cL(y)^{-1},\qquad
 JL_p(-1-y)J^{-1}=c^p L_p(y)^{-1}.
\]
The second identity follows by reversing the product. Thus
$\kappa^{-1} C^y JT(-y)J^{-1}$ satisfies the same intertwining
identity, and its value at zero is
$\operatorname{diag}(1,\kappa^{-1})$. Both matrices have the same
action on $X(0)$, hence on every $X(n)$ by iteration. Independence
gives equality. Therefore $\kappa^2=1$, so $\kappa=\sigma$.

Finally, if the first row minus $(1,0)$ had initial nonzero
coefficient $R_i$ in degree $i<\lambda$, the scalar estimate at
$n=m p^r$ with $m=m_1,m_2$, divided by $n^i$, would imply
$R_i\mathcal X_r\to0$. This is impossible. Thus the first row
correction starts in degree at least $\lambda$. For $p\ge5$,
$B_p(2)=2$ and $B_p(3)=3$, so even the one-digit loss in
$\mathrm D$ at five leaves the correction in
$p^2 y^2\Zp\langle y\rangle^2$. For $p\ge7$ in $\mathrm D$ it
lies in $p^3 y^3\Zp\langle y\rangle^2$. Reflection gives the
bounds on the second row as $C^y=\exp(y\log C)$ satisfies the
bound $B_p(i)$ in degree $i$. This finishes the common argument.

\subsection{Polynomial moment reductions for A, C and E}

For rows $\mathrm A,\mathrm C,\mathrm E$ write $w(y,k)$ for the
summands in the formulas for $A(y)$ at the start of
Section~\ref{sec:debrecen}. The following table supplies the
polynomials in a summation by differences.
\[
\begin{array}{c|l|l|l}
 &w(y,k)&K(y,k)&N(y,k)\\\hline
 \mathrm A&\binom yk^3&k^3&(y-k)^3\\
 \mathrm C&\binom yk^2\binom{2k}k&k^3&2(2k+1)(y-k)^2\\
 \mathrm E&\binom yk\binom{2k}k\binom{2y-2k}{y-k}
 &k^2(2y-2k+1)&(2k+1)(y-k)^2
\end{array}
\]
For $0\le k<y$ we have $K(y,k+1)w(y,k+1)=N(y,k)w(y,k)$.
Thus $\mathcal D_y f(k)=K(y,k)f(k-1)-N(y,k)f(k)$
has zero weighted sum, as $K(y,0)=N(y,y)=0$.
Put $u_i(y)=\sum_{k=0}^y k^i w(y,k)$ with $0^0=1$.
For $\mathrm A,\mathrm C,\mathrm E$ the first moment is respectively
$yu_0/2,2yu_0/3,yu_0/2$. The first and third statements are symmetry.
In $\mathrm C$ use
\[
 w(y,k)=\sum_{a+b=k}\binom{y}{a,b,y-k}^2.
\]
All three indices in the resulting sum are symmetric, and $k$ is the
sum of two of them. For $y\ge1$ the respective expressions for
$y^2A(y-1)$ are
\[
 \tfrac32u_2-\tfrac14y^2u_0,\qquad
 y^2u_0-2yu_1+u_2,\qquad \tfrac12u_2.
\]
For A use $y^2A(y-1)=u_3/y$ by reflection and
$\sum_k(k-y/2)^3w(y,k)=0$. For C use the quotient $q=(y-k)^2/y^2$.
For E one has $k^2w(y,k)=2y(2k-1)w(y-1,k-1)$ for $k\ge1$, and the
sum uses the first moment at $y-1$.

For each factorial of an integral homogeneous linear form $\ell$
occurring with signed multiplicity $m_\ell$ in $w(y,k)$, include
$m_\ell g(\ell)$ in $\mathcal H(y,k)$. Every binomial is balanced,
so $\exp\mathcal H(n,k)=w(pn,pk)/w(n,k)$ on the support by
Lemma~\ref{transfactorial22}. Write $Y=py$, $K_0=pk$. Use
$0\le t<p$ in $\mathrm A,\mathrm C$, and $-h\le t\le h$ in
$\mathrm E$, where $h=(p-1)/2$. Put
\[
 P_t(Y,K_0)=\prod_{a=0}^{t-1}
        \frac{N(Y,K_0+a)}{K(Y,K_0+a+1)}
 \quad (t\ge0),\qquad
 P_{-t}(Y,K_0)=P_t(Y,Y-K_0)\quad(t>0,\ \mathrm E).
\]
All denominators have unit constant terms. In $\mathrm E$ this
uses $2a+1<p$, and the negative shifts use symmetry.
The quotients move from $pk$ to $pk+t$, with zero numerator
whenever the support is left. For $i=0,2$ define
\[
 G_i=\exp\mathcal H(y,k)\sum_t(K_0+t)^iP_t(Y,K_0).
\]
The disjoint digits cover the support. Hence
$u_i(pn)=\sum_k w(n,k)G_i(n,k)$ and each coefficient of total
degree $N_0$ of $G_i$ has valuation at least $B_p(N_0)$.

For $j\ge3$, $\mathcal D_y(k^{j-3})$ has total degree at most
$j$ with leading coefficient $2,-3,-4$ in $k^j$, respectively.
Modulo these zero sums every polynomial of total degree $N_0$
therefore reduces to powers $1,k,k^2$ without raising total
degree or lowering coefficient valuations. The formulas above
express $u_0(n),u_1(n),u_2(n)$ as rows times $X(n)$ with
integral coefficients at $p$ of degrees at most $0,1,2$.
Reduction of each homogeneous piece of $G_i$ thus gives a row of
degree at most $N_0$ and valuation at least $B_p(N_0)$.
Their sum converges in the restricted ring. Evaluating the
finite polynomial reductions at each integer $n>0$ and passing
to the limit proves the asserted representation of $u_i(pn)$.

The row for $u_0(pn)$ equals $(1,0)$ at zero, since $G_0(0,0)=1$
and all positive moments vanish as rows at zero. Indeed, the first
two do so by the formulas above and all later ones by reduction,
as $K(0,0)=N(0,0)=0$. Its degree-$i$ bound is $B_p(i)$.
The relation for $(pn)^2 A(pn-1)$ gives a second row with a
possible pole only at zero. We may apply the common argument
in Section~\ref{sec:dbfinish22}. In particular the full matrix
for $\mathrm A$ is now available for the construction in
$\mathrm F$.

\subsection{Removal of moving poles}

Here is the cancellation argument needed for the remaining rows.
Suppose $T_j(y)$ are rational matrices for $j\ge0$, with at most
simple poles in $\{0,1,\ldots,j\}$. Every coefficient in their
polynomial and partial fraction parts has valuation at least
$\epsilon j-c_0$, where $\epsilon>0$. For large integers $n$
assume
\[
 X(pn)=\sum_{0\le j\le \lfloor n/2\rfloor}T_j(n)X(n)
         +O(p^{\epsilon' n-c_0}),\qquad\epsilon'>0 .
\]
Here $O(p^s)$ denotes an error of valuation at least $s$.
We show that all total residues at positive integers vanish,
and that summing polynomial parts and the principal part at zero
gives a meromorphic matrix satisfying the intertwining identity.

Fix an integer $a\ge0$. For a fixed power of $x$, the Laurent
coefficients of $T_j(a+x)$ sum convergently. Indeed the loss
at order $k\ge0$ at a different pole $b$ is at most
$(k+1)\log_p(j+a+1)$. These formal expansions are asymptotic to
the displayed partial sums at $n=a+x$, $x=m_i p^r$ for $i=1,2$.
To see this, fix $k\ge0$. For $j\le p^{r/2}$ and $r$ large, the
tail beyond order $k$ for $(a+x-b)^{-1}$ at $b\ne a$ has valuation
at least
\[
 (k+1)r-(k+2)\log_p(j+a+1).
\]
Polynomial parts incur no loss, and the pole at $a$ is exact.
After including the coefficient bounds the remainder has valuation
at least $(k+1)r-O_k(1)$ uniformly in $j$, with $a$ fixed.
For $j>p^{r/2}$ the evaluations through the cutoff lose at most
$\log_p n$ and the fixed Laurent terms of the whole tail lose at
most $(k+1)\log_p(j+a+1)+r$. Both losses are dominated by the
linear gain in $j$. The same argument applies at $a+1+x$.

Let $T_{[a]}(x)$ denote the resulting formal Laurent sum at $a$.
Using the recurrence to compare the two expansions, the matrix
\[
 \big(T_{[a+1]}(x)L(a+x)-L_p(a+x)T_{[a]}(x)\big)M_a(x)
\]
annihilates $X(m_i p^r)$ to all asymptotic orders at $x=m_i p^r$.
Indeed $X(a+x)=M_a(x)X(x)$ at the positive integer arguments,
and the rational factors are regular at the expansion points.
If the first nonzero Laurent coefficient were $H_t$, dividing by
$x^t$ and truncating at any fixed order above $t$ would give
$H_t\mathcal X_r\to0$. This contradicts the bounded inverses.
As $M_a(x)$ is invertible over $\Q_p((x))$, the formal
intertwining identity holds at every $a$.

Write $R_a$ for the total residue at $a\ge1$. Comparison of the
simple poles gives
\[
 R_a=P_a R_1 Q_a^{-1},\quad
 P_a=M_{p(a-1)}(p),\quad Q_a=M_{a-1}(1),\qquad
 v_p(R_a)\ge\epsilon a-c_0 .
\]
The last bound holds since only $j\ge a$ can contribute.
Both determinants $\det P_a,\det Q_a$ are powers of $c$ divided
by $a^2$, with $p\nmid c$. For any fixed column $w$ we have
\[
 P_{p^r}w\longrightarrow0\quad\Longrightarrow\quad w=0 .
\]
In fact $P_aX(p)=X(pa)$ is bounded with a unit entry at
$a=p^r$. Taking the determinant of this column with $P_aw$
first forces $\det(X(p),w)=0$, since
$|\det P_a|_p=|a|_p^{-2}\ge1$. Collinearity then gives the claim.

Apply this implication to $w=R_1X(1)$, since
$P_aw=R_aX(a)$. Hence $R_1=zX(1)^\perp$ for some column $z$,
where $(s,t)^{\mathsf t}$ has perpendicular row $(-t,s)$.
Thus
\[
 R_a=(P_a z)\, X(a)^\perp/\det Q_a.
\]
At $a=p^r$, the row $X(a)^\perp$ has a unit entry and
$|\det Q_a|_p=p^{2r}$. The exponential decay of $R_a$ implies
$P_{p^r}z\to0$, so $z=0$ as well. This proves cancellation.

The polynomial parts sum in the restricted ring. At every fixed
center the Laurent coefficients may be regrouped by pole, since
the same logarithmic losses are dominated uniformly by
$\epsilon j-c_0$. The resulting expansions are therefore those
of the summed polynomial parts and the possible pole at zero.
The formal identity at zero, after clearing denominators, proves
the meromorphic intertwining identity. There is no evaluation of
an infinite sum at an uncancelled moving pole.

\subsection{Rational moment reductions for B, D and F}

Write $[P]_n=\sum_k w(n,k)P(n,k)$ with weights
\[
\begin{array}{c|l}
 \mathrm B & (-1)^k3^{n-3k}n!/(k!^3(n-3k)!),\quad 0\le3k\le n\\[2pt]
 \mathrm D & \binom nk^2\binom{n+k}k,\quad 0\le k\le n\\[2pt]
 \mathrm F & (-1)^k8^{n-k}\binom nk u(k),\quad
 u(k)=\sum_{i=0}^k\binom ki^3,\quad 0\le k\le n .
\end{array}
\]
Then $[1]_n=A(n)$. For D this follows from a short certificate. Let
\[
 q(y,k)=\frac{(y-k)^2}{y(y+k)},\quad
 F(y,k)=\frac{-k^2+(3-6y)k+11y^2-13y+4}{y(y+k)(y+k+1)} .
\]
Here $q$ is the ratio on lowering the upper argument by one. For $y\ge2$ multiplication gives
\begin{align*}
 & y^2-(11y(y-1)+3)q(y,k)-(y-1)^2q(y,k)q(y-1,k)\\
 &\hspace{18mm}= k^3F(y,k-1)-(y-k)^2(y+k+1)F(y,k).
\end{align*}
The right side has zero bracket by the consecutive weight ratio. The omitted endpoints give zero by the factors of the two quotients. This proves the recurrence with initial values $1,3$. For B and F the generating series are, respectively,
\[
 \frac{1}{1-3z}\sum_{k\ge0}\frac{(3k)!}{k!^3}
  \left(\frac{-z^3}{(1-3z)^3}\right)^k,\qquad
 \frac{1}{1-8z}\sum_{k\ge0}u(k)
  \left(\frac{-z}{1-8z}\right)^k.
\]
To check the recurrence directly, let $\theta=z\,d/dz$ and
$\mathcal L=(1-az+cz^2)\theta^2+(-az+2cz^2)\theta-b_0z+cz^2$.
For $m(z)f(x(z))$ with the two prefactors and inner arguments above, the coefficients of $(\theta_x^2 f,\theta_x f,f)$ in $\mathcal L(mf)$ are, respectively,
\[
 9(1-27x,-27x,-6x),\qquad
 (1-7x-8x^2,-7x-16x^2,-2x-8x^2).
\]
Indeed, writing $l=\theta x/x$, the coefficients before substitution are
$(A_* m l^2,A_*(2l\theta m+m\theta l)+B_* ml,\mathcal Lm)$, where $A_*,B_*$ are the first two coefficients of $\mathcal L$. The two triples annihilate the indicated series by the factorial quotient and the Franel recurrence of row A.

Put $\tau=1$ for $\mathrm D$ at $p=5$ and $\tau=0$ otherwise. Let $M_j^*(y)$ denote a row such that $[k^j]_n=M_j^*(n)X(n)$ whenever $n>j$. One can take
\[
 M_0^*=(1,0),\qquad
 M_1^*=
 \begin{cases}
 (y/3,-y)&\mathrm B,\\
 (3y/5,y/5)&\mathrm D,\\
 (y,-8y)&\mathrm F.
 \end{cases}
\]
For B and F lower $n$ by one in the weights. In D the consecutive summand quotient gives $[(n-k)^2]_n=[k^3/(n+k)]_n$, so $[k]_n=n^2[1/(n+k)]_n$. The identity $n A(n-1)=[(n-k)^2/(n+k)]_n$ proves the formula for D.

For each $d\ge0$ the bracket of the corresponding polynomial below vanishes, with $y=n$.
\begin{align*}
 \mathrm B:\quad&
 -\tfrac1{27}(y-3k)(y-3k-1)(y-3k-2)(k+1)^d-k^{d+3},\\
 \mathrm D:\quad&
 (y-k)^2(y+k+1)(k+1)^d-k^{d+3},\\
 \mathrm F:\quad&
 -8k^3(k-1)^d-(7k(k+1)+2)(y-k)k^d\\
 &\hspace{26mm}+(y-k)(y-k-1)(k+1)^{d+1}.
\end{align*}
The first two are shifts of one summand, with zero boundary terms. For F multiply the Franel recurrence at $k$ by $(-1)^k8^{n-k}\binom nk(n-k)k^d$ and shift the two outer terms. The factor $n-k$ kills the incoming term from beyond the upper endpoint. The term entering at $k=0$ has zero backward coefficient.

The powers $k^{d+3}$ cancel, leaving leading coefficient $\gamma(d+1-y)$ in degree $d+2$, with $\gamma=1,1,9$, respectively. The coefficient of $k^j$ has $y$-degree at most $d+3-j$. Thus recursive solution gives, for $m\ge1$,
\[
 M_m^*(y)=\frac{N_m(y)}{\prod_{i=1}^{m-1}(y-i)},\qquad
 \deg N_m\le 2m-1,\qquad p^\tau N_m\in\Zp[y]^2 .
\]
Indeed multiplying the recurrence at $d=m-2$ by the previous common denominator adds degree $m-2-(j-1)$ for each $1\le j<m$, and degree $m-2$ for $j=0$. The displayed bound follows in each case. Equality to the moments at the indicated integers follows by induction. The polynomial part of $M_m^*$ therefore has degree at most $m$ with loss at most $\tau$, since the denominator is monic. A residue at $i$ has loss at most
\[
 \tau+v_p((i-1)!(m-1-i)!)\le \tau+v_p((m-2)!)
 \qquad(m\ge2).
\]

\subsection{Digit weights with controlled coefficients}

We seek bivariate series satisfying
\[
 [W_0]_n=A(pn),\qquad [W_1]_n=\sum_l l\, w(pn,l).
\]
A bivariate series has the bound used here if every coefficient of total degree $N$ has valuation at least $B_p(N)$. As shown before Lemma~\ref{transfactorial22}, products and sums preserve this bound, as do translations by integers because $B_p$ is nondecreasing and grows linearly. Each function regular in $py,pk$ with integral expansion has the bound.

Put $Y=py$, $K=pk$. In B and D let $E(y,k)$ be the aligned quotient $w(pn,pk)/w(n,k)$ at $y=n$ continued by the following rule. Each factorial of a linear form $b$ with multiplicity $h_b$ contributes $h_b g(b)$ to its logarithm, where $g$ is the logarithm of the unit factorial with complete constant blocks removed in Lemma~\ref{transfactorial22}. In B add $(y-3k)\log(3^{p-1})$. Then exponentiate. The balance identity $\sum h_b b=0$ proves both equality to the aligned quotient and the required bound, directly by the lemma.

Use $z^{\underline d}=\prod_{a=0}^{d-1}(z-a)$ and $z^{\overline d}=\prod_{a=0}^{d-1}(z+a)$. Then for $l=0,1$ put
\[
 W_l=E(y,k)\sum_{j=0}^{p-1}(K+j)^l
 \begin{cases}
 \displaystyle
 \frac{(-1)^j 3^{-3j}(Y-3K)^{\underline{3j}}}
      {((K+1)^{\overline j})^3} &\mathrm B,\\[5pt]
 \displaystyle
 \frac{((Y-K)^{\underline j})^2(Y+K+1)^{\overline j}}
      {((K+1)^{\overline j})^3} &\mathrm D .
 \end{cases}
\]
The denominators have unit constants. Falling factorials give exact zero whenever the upper support is crossed. Hence the formula follows by writing the high index as $pk+j$.

In F put $v(n,k)=(-1)^k8^{n-k}\binom nk$. Form $E$ by the same rule from $v$ with base factor $(y-k)\log(8^{p-1})$. Use the analytic transfer $T_{\mathrm A}$ constructed above and the ordinary steps $M_j^{\mathrm A}$ in that row. Define
\[
 (D_l,H_l)= E\sum_{j=0}^{p-1}(K+j)^l
 \frac{(-1)^j8^{-j}(Y-K)^{\underline j}}{(K+1)^{\overline j}}
  e_1^{\mathsf t}M_j^{\mathrm A}(K)T_{\mathrm A}(k).
\]
Both entries have the bound, since no unit-disc denominator of $M_j^{\mathrm A}(K)$ vanishes and the entries of $T_{\mathrm A}$ satisfy it. In particular, Section~\ref{sec:dbfinish22} supplies the bound on the whole matrix, including its reflected second row. Moreover $H_l$ is divisible as a series by $k^2$ since the first ordinary step has this factor in the second column and the upper right entry of the transfer has it too. Write $H_l=k^2 I_l$ and put
\[
 W_l(y,k)=D_l(y,k)-\tfrac18(y-k)(k+1)I_l(y,k+1).
\]
Indeed the column used in the expansion is $(u(k),u(k-1))^{\mathsf t}$, and $v(n,k+1)(k+1)^2=-v(n,k)(n-k)(k+1)/8$. The endpoint term at $k=n$ vanishes. The series $I_l$ has coefficient bound $B_p(N+2)$ before and after translation. Multiplication by the displayed quadratic preserves the required $B_p(N)$ bound for $W_l$.

\subsection{Cancellation and recovery of the exact transfer}

Let $C_{l,N}(y)$ be the rational row obtained from the degree-$N$ homogeneous part of $W_l(y,k)$ by replacing $k^j$ with $M_j^*(y)$. Its polynomial part has degree at most $N$ and valuation at least $B_p(N)-\tau$. Its possible poles are simple, at $1,\ldots,N-1$, with residues of valuation at least
\[
 B_p(N)-\tau-v_p(N!)\ \ge\ \frac{p-3}{p-1}N-\tau.
\]
Use $C_{0,N}$ for the first row of $T_N$. Write $M_1^*(y)=y(u_0,v_0)$ with $v_0\ne0$ and use
\[
 \frac{C_{1,N}(y)}{pyv_0}-\frac{u_0}{v_0}C_{0,N}(y)
\]
for its second row. Dividing a polar term by $y$ introduces at most a loss $\log_p(N+1)$ in partial fractions. Thus the exponential bound for removal of moving poles holds. For $J_n=\lfloor n/2\rfloor$ and $n$ large enough, reduction of the retained weights is exact at $n$. The discarded weights have valuation at least $B_p(J_n+1)$ when evaluated on integers, and the final division by $pnv_0$ costs at most $1+\log_p n$. The bracket identities give the required approximation. Hence all positive poles vanish in the sum and the meromorphic intertwining holds.

Only a possible pole at zero in the second row remains. For $j>0$,
$M_j^*(0)=0$. The initial row has this property, and every
constant term in $k$ of the three reduction identities vanishes
at $y=0$. Thus the first row at zero is
$W_0(0,0)(1,0)=(1,0)$ by the digit formulas, using cancellation
of the polar parts before evaluation. Its coefficient of degree
$i$ comes entirely from polynomial parts of indices $N\ge i$,
so it has valuation at least $B_p(i)-\tau$.
The argument of Section~\ref{sec:dbfinish22} now proves the
claimed integral transfer in the remaining three rows too.
Conjugation by $\operatorname{diag}(1,-1)$ returns to the signs of
Section~\ref{sec:debrecen} in rows $\mathrm B,\mathrm F$,
since it changes $J$ to $-J$ and $p$ is odd. This proves
\eqref{eq:dbtransfer22}.

\end{document}